%% file: main.tex
\documentclass[11pt]{article}
\usepackage[a4paper,left=21mm,right=21mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb}
\usepackage{needspace}
\usepackage{multicol}
\usepackage{array}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage{colortbl}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{25A1}{\raisebox{-.08em}{\ensuremath{\square}}\hskip.06em plus .05em\relax}\DeclareUnicodeCharacter{25CB}{\raisebox{-.02em}{\ensuremath{\bigcirc}}}
\DeclareUnicodeCharacter{2070}{\textsuperscript{0}}\DeclareUnicodeCharacter{2074}{\textsuperscript{4}}\DeclareUnicodeCharacter{2075}{\textsuperscript{5}}\DeclareUnicodeCharacter{2076}{\textsuperscript{6}}\DeclareUnicodeCharacter{2078}{\textsuperscript{8}}\DeclareUnicodeCharacter{2080}{\textsubscript{0}}
\DeclareUnicodeCharacter{2153}{\ensuremath{\tfrac13}}\DeclareUnicodeCharacter{2159}{\ensuremath{\tfrac16}}\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\usepackage{tikz}
\usepackage{glyphsource}
\input{glyphs}

\input{style}
\GlyphFace{TC}
\begin{document}
\input{cover}
\input{contents}
\pagestyle{reading}
\input{text}
\clearpage\pagestyle{guide}
\input{appendix}
\end{document}

%% file: glyphs.tex
\GlyphSourceBegin{TC}{0}{GAELDB+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<0587> <300C>
<0588> <300D>
<0A0D> <3479>
<0A5E> <34C2>
<0ADD> <353C>
<0E44> <384C>
<0E65> <386C>
<0E92> <3898>
<0EEE> <38F2>
<0FCC> <39C5>
<1021> <3A17>
<10D6> <3AC1>
<11CB> <3BA3>
<1460> <3E03>
<1474> <3E14>
<1828> <4192>
<189C> <41FF>
<199D> <42F2>
<19DB> <432B>
<1B1A> <4453>
<1C73> <4576>
<1E61> <4749>
<2102> <49CF>
<2527> <4E00>
<2528> <4E01>
<252C> <4E03>
<2531> <4E08>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2540> <4E11>
<2545> <4E14>
<254A> <4E16>
<254D> <4E19>
<2557> <4E21>
<255B> <4E24>
<255D> <4E26>
<255F> <4E28>
<2565> <4E2D>
<256D> <4E32>
<2578> <4E3B>
<2583> <4E43>
<2585> <4E45>
<2586> <4E46>
<258E> <4E4B>
<2591> <4E4E>
<259D> <4E56>
<259E> <4E57>
<25A0> <4E58>
<25A1> <4E59>
<25A6> <4E5D>
<25A7> <4E5E>
<25A9> <4E5F>
<25C1> <4E73>
<25D0> <4E7E>
<25DE> <4E86>
<25E2> <4E89>
<25E4> <4E8B>
<25E5> <4E8C>
<25E7> <4E8E>
<25EC> <4E91>
<25EE> <4E92>
<25F0> <4E94>
<25F1> <4E95>
<260B> <4EA4>
<260D> <4EA5>
<260F> <4EA6>
<2619> <4EAC>
<261B> <4EAD>
<262E> <4EB7>
<2633> <4EBA>
<263A> <4EC1>
<2640> <4EC7>
<2647> <4ECA>
<264C> <4ECD>
<2657> <4ED6>
<265A> <4ED8>
<2668> <4EE3>
<266B> <4EE4>
<266C> <4EE5>
<267D> <4EF0>
<2687> <4EF6>
<268D> <4EFB>
<26A8> <4F0F>
<26AA> <4F11>
<26D2> <4F30>
<26DD> <4F38>
<26E2> <4F3C>
<26EE> <4F46>
<26F9> <4F4D>
<26FC> <4F4E>
<2702> <4F53>
<2704> <4F55>
<270A> <4F59>
<270E> <4F5C>
<2731> <4F75>
<2743> <4F7F>
endbfchar
100 beginbfchar
<274F> <4F86>
<2755> <4F8B>
<2759> <4F8D>
<2766> <4F96>
<276D> <4F9B>
<2771> <4F9D>
<278B> <4FAF>
<27A5> <4FBF>
<27AE> <4FC2>
<27D6> <4FDD>
<27DC> <4FDF>
<27DF> <4FE1>
<27EF> <4FEE>
<27F2> <4FEF>
<27F4> <4FF1>
<2809> <4FFE>
<280F> <5002>
<281A> <5009>
<281E> <500B>
<2822> <500D>
<282A> <5012>
<283A> <501A>
<2843> <501F>
<2849> <5023>
<2859> <502B>
<2874> <503C>
<2886> <5047>
<28A9> <505A>
<28AD> <505C>
<28DA> <5074>
<28DD> <5076>
<28E8> <507D>
<2902> <508D>
<2914> <5094>
<291D> <5099>
<2942> <50AC>
<2945> <50AD>
<2951> <50B3>
<2957> <50B7>
<2974> <50C5>
<29AF> <50E6>
<29D7> <50F9>
<29E2> <5100>
<29EB> <5104>
<29F3> <5109>
<2A04> <5112>
<2A52> <513B>
<2A5D> <5143>
<2A5E> <5144>
<2A61> <5145>
<2A62> <5146>
<2A65> <5148>
<2A6C> <514C>
<2A6E> <514D>
<2A92> <5165>
<2A96> <5167>
<2A99> <5169>
<2AA0> <516B>
<2AA3> <516C>
<2AA5> <516D>
<2AAB> <5171>
<2AB0> <5175>
<2AB1> <5176>
<2AB3> <5178>
<2AB5> <5179>
<2AB9> <517C>
<2AC5> <5185>
<2ACE> <518D>
<2ADE> <5197>
<2AEA> <51A0>
<2AF8> <51A9>
<2AFA> <51AA>
<2AFC> <51AC>
<2B0A> <51B5>
<2B0C> <51B6>
<2B36> <51CF>
<2B3A> <51D1>
<2B43> <51D6>
<2B56> <51E1>
<2B78> <51FA>
<2B82> <5200>
<2B8D> <5206>
<2B8F> <5207>
<2B9B> <5211>
<2BA2> <5217>
<2BAA> <521D>
<2BAD> <5220>
<2BBC> <5229>
<2BBD> <522A>
<2BBE> <522B>
<2BC5> <5230>
<2BCE> <5236>
<2BD2> <5239>
<2BD6> <523B>
<2BE6> <5247>
<2BEE> <524D>
<2BF3> <524F>
<2C20> <526A>
<2C28> <526F>
<2C29> <5270>
endbfchar
100 beginbfchar
<2C2F> <5272>
<2C35> <5275>
<2C57> <5289>
<2C78> <529B>
<2C7C> <529F>
<2C7D> <52A0>
<2CC8> <52D5>
<2CCE> <52D8>
<2CCF> <52D9>
<2CD8> <52DE>
<2CE1> <52E2>
<2D05> <52F8>
<2D07> <52FA>
<2D0C> <52FE>
<2D0D> <52FF>
<2D25> <530F>
<2D32> <5316>
<2D34> <5317>
<2D41> <531D>
<2D47> <5320>
<2D5B> <532A>
<2D78> <5339>
<2D7E> <533C>
<2D89> <533F>
<2D8D> <5341>
<2D8F> <5343>
<2D93> <5347>
<2D94> <5348>
<2D96> <534A>
<2DA2> <5352>
<2DA5> <5355>
<2DA7> <5357>
<2DAC> <535A>
<2DAF> <535C>
<2DB4> <5360>
<2DBA> <5366>
<2DBC> <5367>
<2DC7> <536F>
<2DCE> <5373>
<2DD0> <5374>
<2DD5> <5377>
<2DD7> <5378>
<2DDF> <537D>
<2E02> <5398>
<2E04> <539A>
<2E0C> <539F>
<2E13> <53A5>
<2E1F> <53AB>
<2E23> <53AD>
<2E26> <53AF>
<2E3D> <53BB>
<2E48> <53C2>
<2E4A> <53C3>
<2E52> <53C8>
<2E58> <53CD>
<2E5B> <53CE>
<2E64> <53D6>
<2E66> <53D7>
<2E68> <53D9>
<2E69> <53DA>
<2E7A> <53E3>
<2E7B> <53E4>
<2E7C> <53E5>
<2E7D> <53E6>
<2E81> <53EA>
<2E89> <53EF>
<2E8D> <53F2>
<2E8E> <53F3>
<2E95> <53F8>
<2E9F> <5401>
<2EA3> <5404>
<2EA7> <5408>
<2EA8> <5409>
<2EAB> <540C>
<2EAC> <540D>
<2EAF> <540F>
<2EB1> <5411>
<2EBF> <541B>
<2EFA> <543E>
<2F03> <5442>
<2F39> <5468>
<2F56> <547C>
<2F57> <547D>
<2F6A> <548C>
<2F6D> <548E>
<2FAB> <54B8>
<2FC1> <54C9>
<2FDE> <54E1>
<3029> <5510>
<3080> <5546>
<3082> <5547>
<308C> <554F>
<3105> <559C>
<3125> <55AC>
<3129> <55AE>
<317B> <55DA>
<3185> <55DF>
<31CC> <5609>
<31E7> <5617>
<3245> <5650>
endbfchar
100 beginbfchar
<3271> <5668>
<333D> <56D8>
<3342> <56DB>
<334A> <56E0>
<3351> <56E4>
<336E> <56F7>
<3373> <56FA>
<3379> <56FF>
<3390> <570B>
<3396> <570D>
<3397> <570E>
<339F> <5713>
<33A3> <5716>
<33A5> <5717>
<33B2> <571F>
<33BC> <5728>
<33BD> <5729>
<33C2> <572D>
<33C3> <572E>
<33C6> <5730>
<33D9> <5740>
<33E5> <5747>
<33EF> <574D>
<33F1> <574E>
<33F4> <5750>
<340E> <5764>
<343D> <5782>
<345E> <579C>
<348E> <57C2>
<349C> <57CB>
<34A0> <57CE>
<34BB> <57DF>
<34E8> <57F8>
<34EB> <57FA>
<34F8> <5802>
<34FD> <5805>
<34FF> <5806>
<351C> <5819>
<352C> <5822>
<352F> <5824>
<3549> <5831>
<354D> <5834>
<357F> <5854>
<3585> <5857>
<3592> <585E>
<35A2> <5869>
<35AF> <5872>
<35B5> <5875>
<35CA> <5880>
<35D4> <5886>
<35DC> <5889>
<35F3> <5897>
<35FD> <589E>
<3601> <589F>
<362E> <58BB>
<3637> <58C1>
<365C> <58D5>
<3661> <58D8>
<367C> <58E4>
<3684> <58E9>
<3686> <58EB>
<3688> <58EC>
<36A2> <5900>
<36BF> <590F>
<36CD> <5915>
<36CF> <5916>
<36D1> <5918>
<36D3> <591A>
<36D7> <591C>
<36DF> <5922>
<36E6> <5927>
<36EA> <5929>
<36EC> <592A>
<36ED> <592B>
<36F2> <592E>
<36F5> <5931>
<3706> <593E>
<3712> <5947>
<3723> <5951>
<372F> <5957>
<3744> <5960>
<3766> <5973>
<378D> <5982>
<37C4> <5999>
<3841> <59CB>
<3850> <59D1>
<3856> <59D3>
<3859> <59D4>
<3891> <59EB>
<3BEC> <5B50>
<3BF0> <5B54>
<3BF5> <5B57>
<3BF7> <5B58>
<3C14> <5B6B>
<3C2B> <5B78>
<3C47> <5B85>
<3C4B> <5B87>
<3C4D> <5B88>
<3C50> <5B89>
<3C54> <5B8B>
endbfchar
50 beginbfchar
<3C6F> <5B98>
<3C73> <5B9A>
<3C75> <5B9B>
<3C77> <5B9C>
<3C80> <5BA2>
<3C90> <5BAB>
<3CA9> <5BB5>
<3CAB> <5BB6>
<3CB2> <5BB9>
<3CB5> <5BBB>
<3CBB> <5BBF>
<3CC5> <5BC4>
<3CC7> <5BC5>
<3CC9> <5BC6>
<3CDB> <5BD0>
<3CE2> <5BD3>
<3CE4> <5BD4>
<3CF4> <5BDB>
<3CF5> <5BDC>
<3CFD> <5BDF>
<3D03> <5BE1>
<3D0E> <5BE6>
<3D13> <5BE8>
<3D37> <5BF8>
<3D3A> <5BFA>
<3D44> <5C01>
<3D4C> <5C06>
<3D4F> <5C07>
<3D50> <5C08>
<3D57> <5C0B>
<3D59> <5C0D>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3D6C> <5C1A>
<3D7D> <5C24>
<3D94> <5C31>
<3DA5> <5C3A>
<3DAA> <5C3E>
<3DB5> <5C45>
<F236> <504F>
<F243> <5168>
<F246> <5177>
<F25F> <52C7>
<F263> <5305>
<F273> <53CA>
<F27B> <5448>
<F283> <5553>
<F64C> <3001>
<F64D> <3002>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3001}{F64C}{1000}\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{300C}{0587}{1000}%
\GC{300D}{0588}{1000}\GC{3479}{0A0D}{1000}\GC{34C2}{0A5E}{1000}\GC{353C}{0ADD}{1000}\GC{384C}{0E44}{1000}%
\GC{386C}{0E65}{1000}\GC{3898}{0E92}{1000}\GC{38F2}{0EEE}{1000}\GC{39C5}{0FCC}{1000}\GC{3A17}{1021}{1000}%
\GC{3AC1}{10D6}{1000}\GC{3BA3}{11CB}{1000}\GC{3E03}{1460}{1000}\GC{3E14}{1474}{1000}\GC{4192}{1828}{1000}%
\GC{41FF}{189C}{1000}\GC{42F2}{199D}{1000}\GC{432B}{19DB}{1000}\GC{4453}{1B1A}{1000}\GC{4576}{1C73}{1000}%
\GC{4749}{1E61}{1000}\GC{49CF}{2102}{1000}\GC{4E00}{2527}{1000}\GC{4E01}{2528}{1000}\GC{4E03}{252C}{1000}%
\GC{4E08}{2531}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}\GC{4E0D}{2536}{1000}%
\GC{4E11}{2540}{1000}\GC{4E14}{2545}{1000}\GC{4E16}{254A}{1000}\GC{4E19}{254D}{1000}\GC{4E21}{2557}{1000}%
\GC{4E24}{255B}{1000}\GC{4E26}{255D}{1000}\GC{4E28}{255F}{1000}\GC{4E2D}{2565}{1000}\GC{4E32}{256D}{1000}%
\GC{4E3B}{2578}{1000}\GC{4E43}{2583}{1000}\GC{4E45}{2585}{1000}\GC{4E46}{2586}{1000}\GC{4E4B}{258E}{1000}%
\GC{4E4E}{2591}{1000}\GC{4E56}{259D}{1000}\GC{4E57}{259E}{1000}\GC{4E58}{25A0}{1000}\GC{4E59}{25A1}{1000}%
\GC{4E5D}{25A6}{1000}\GC{4E5E}{25A7}{1000}\GC{4E5F}{25A9}{1000}\GC{4E73}{25C1}{1000}\GC{4E7E}{25D0}{1000}%
\GC{4E86}{25DE}{1000}\GC{4E89}{25E2}{1000}\GC{4E8B}{25E4}{1000}\GC{4E8C}{25E5}{1000}\GC{4E8E}{25E7}{1000}%
\GC{4E91}{25EC}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4E95}{25F1}{1000}\GC{4EA4}{260B}{1000}%
\GC{4EA5}{260D}{1000}\GC{4EA6}{260F}{1000}\GC{4EAC}{2619}{1000}\GC{4EAD}{261B}{1000}\GC{4EB7}{262E}{1000}%
\GC{4EBA}{2633}{1000}\GC{4EC1}{263A}{1000}\GC{4EC7}{2640}{1000}\GC{4ECA}{2647}{1000}\GC{4ECD}{264C}{1000}%
\GC{4ED6}{2657}{1000}\GC{4ED8}{265A}{1000}\GC{4EE3}{2668}{1000}\GC{4EE4}{266B}{1000}\GC{4EE5}{266C}{1000}%
\GC{4EF0}{267D}{1000}\GC{4EF6}{2687}{1000}\GC{4EFB}{268D}{1000}\GC{4F0F}{26A8}{1000}\GC{4F11}{26AA}{1000}%
\GC{4F30}{26D2}{1000}\GC{4F38}{26DD}{1000}\GC{4F3C}{26E2}{1000}\GC{4F46}{26EE}{1000}\GC{4F4D}{26F9}{1000}%
\GC{4F4E}{26FC}{1000}\GC{4F53}{2702}{1000}\GC{4F55}{2704}{1000}\GC{4F59}{270A}{1000}\GC{4F5C}{270E}{1000}%
\GC{4F75}{2731}{1000}\GC{4F7F}{2743}{1000}\GC{4F86}{274F}{1000}\GC{4F8B}{2755}{1000}\GC{4F8D}{2759}{1000}%
\GC{4F96}{2766}{1000}\GC{4F9B}{276D}{1000}\GC{4F9D}{2771}{1000}\GC{4FAF}{278B}{1000}\GC{4FBF}{27A5}{1000}%
\GC{4FC2}{27AE}{1000}\GC{4FDD}{27D6}{1000}\GC{4FDF}{27DC}{1000}\GC{4FE1}{27DF}{1000}\GC{4FEE}{27EF}{1000}%
\GC{4FEF}{27F2}{1000}\GC{4FF1}{27F4}{1000}\GC{4FFE}{2809}{1000}\GC{5002}{280F}{1000}\GC{5009}{281A}{1000}%
\GC{500B}{281E}{1000}\GC{500D}{2822}{1000}\GC{5012}{282A}{1000}\GC{501A}{283A}{1000}\GC{501F}{2843}{1000}%
\GC{5023}{2849}{1000}\GC{502B}{2859}{1000}\GC{503C}{2874}{1000}\GC{5047}{2886}{1000}\GC{504F}{F236}{1000}%
\GC{505A}{28A9}{1000}\GC{505C}{28AD}{1000}\GC{5074}{28DA}{1000}\GC{5076}{28DD}{1000}\GC{507D}{28E8}{1000}%
\GC{508D}{2902}{1000}\GC{5094}{2914}{1000}\GC{5099}{291D}{1000}\GC{50AC}{2942}{1000}\GC{50AD}{2945}{1000}%
\GC{50B3}{2951}{1000}\GC{50B7}{2957}{1000}\GC{50C5}{2974}{1000}\GC{50E6}{29AF}{1000}\GC{50F9}{29D7}{1000}%
\GC{5100}{29E2}{1000}\GC{5104}{29EB}{1000}\GC{5109}{29F3}{1000}\GC{5112}{2A04}{1000}\GC{513B}{2A52}{1000}%
\GC{5143}{2A5D}{1000}\GC{5144}{2A5E}{1000}\GC{5145}{2A61}{1000}\GC{5146}{2A62}{1000}\GC{5148}{2A65}{1000}%
\GC{514C}{2A6C}{1000}\GC{514D}{2A6E}{1000}\GC{5165}{2A92}{1000}\GC{5167}{2A96}{1000}\GC{5168}{F243}{1000}%
\GC{5169}{2A99}{1000}\GC{516B}{2AA0}{1000}\GC{516C}{2AA3}{1000}\GC{516D}{2AA5}{1000}\GC{5171}{2AAB}{1000}%
\GC{5175}{2AB0}{1000}\GC{5176}{2AB1}{1000}\GC{5177}{F246}{1000}\GC{5178}{2AB3}{1000}\GC{5179}{2AB5}{1000}%
\GC{517C}{2AB9}{1000}\GC{5185}{2AC5}{1000}\GC{518D}{2ACE}{1000}\GC{5197}{2ADE}{1000}\GC{51A0}{2AEA}{1000}%
\GC{51A9}{2AF8}{1000}\GC{51AA}{2AFA}{1000}\GC{51AC}{2AFC}{1000}\GC{51B5}{2B0A}{1000}\GC{51B6}{2B0C}{1000}%
\GC{51CF}{2B36}{1000}\GC{51D1}{2B3A}{1000}\GC{51D6}{2B43}{1000}\GC{51E1}{2B56}{1000}\GC{51FA}{2B78}{1000}%
\GC{5200}{2B82}{1000}\GC{5206}{2B8D}{1000}\GC{5207}{2B8F}{1000}\GC{5211}{2B9B}{1000}\GC{5217}{2BA2}{1000}%
\GC{521D}{2BAA}{1000}\GC{5220}{2BAD}{1000}\GC{5229}{2BBC}{1000}\GC{522A}{2BBD}{1000}\GC{522B}{2BBE}{1000}%
\GC{5230}{2BC5}{1000}\GC{5236}{2BCE}{1000}\GC{5239}{2BD2}{1000}\GC{523B}{2BD6}{1000}\GC{5247}{2BE6}{1000}%
\GC{524D}{2BEE}{1000}\GC{524F}{2BF3}{1000}\GC{526A}{2C20}{1000}\GC{526F}{2C28}{1000}\GC{5270}{2C29}{1000}%
\GC{5272}{2C2F}{1000}\GC{5275}{2C35}{1000}\GC{5289}{2C57}{1000}\GC{529B}{2C78}{1000}\GC{529F}{2C7C}{1000}%
\GC{52A0}{2C7D}{1000}\GC{52C7}{F25F}{1000}\GC{52D5}{2CC8}{1000}\GC{52D8}{2CCE}{1000}\GC{52D9}{2CCF}{1000}%
\GC{52DE}{2CD8}{1000}\GC{52E2}{2CE1}{1000}\GC{52F8}{2D05}{1000}\GC{52FA}{2D07}{1000}\GC{52FE}{2D0C}{1000}%
\GC{52FF}{2D0D}{1000}\GC{5305}{F263}{1000}\GC{530F}{2D25}{1000}\GC{5316}{2D32}{1000}\GC{5317}{2D34}{1000}%
\GC{531D}{2D41}{1000}\GC{5320}{2D47}{1000}\GC{532A}{2D5B}{1000}\GC{5339}{2D78}{1000}\GC{533C}{2D7E}{1000}%
\GC{533F}{2D89}{1000}\GC{5341}{2D8D}{1000}\GC{5343}{2D8F}{1000}\GC{5347}{2D93}{1000}\GC{5348}{2D94}{1000}%
\GC{534A}{2D96}{1000}\GC{5352}{2DA2}{1000}\GC{5355}{2DA5}{1000}\GC{5357}{2DA7}{1000}\GC{535A}{2DAC}{1000}%
\GC{535C}{2DAF}{1000}\GC{5360}{2DB4}{1000}\GC{5366}{2DBA}{1000}\GC{5367}{2DBC}{1000}\GC{536F}{2DC7}{1000}%
\GC{5373}{2DCE}{1000}\GC{5374}{2DD0}{1000}\GC{5377}{2DD5}{1000}\GC{5378}{2DD7}{1000}\GC{537D}{2DDF}{1000}%
\GC{5398}{2E02}{1000}\GC{539A}{2E04}{1000}\GC{539F}{2E0C}{1000}\GC{53A5}{2E13}{1000}\GC{53AB}{2E1F}{1000}%
\GC{53AD}{2E23}{1000}\GC{53AF}{2E26}{1000}\GC{53BB}{2E3D}{1000}\GC{53C2}{2E48}{1000}\GC{53C3}{2E4A}{1000}%
\GC{53C8}{2E52}{1000}\GC{53CA}{F273}{1000}\GC{53CD}{2E58}{1000}\GC{53CE}{2E5B}{1000}\GC{53D6}{2E64}{1000}%
\GC{53D7}{2E66}{1000}\GC{53D9}{2E68}{1000}\GC{53DA}{2E69}{1000}\GC{53E3}{2E7A}{1000}\GC{53E4}{2E7B}{1000}%
\GC{53E5}{2E7C}{1000}\GC{53E6}{2E7D}{1000}\GC{53EA}{2E81}{1000}\GC{53EF}{2E89}{1000}\GC{53F2}{2E8D}{1000}%
\GC{53F3}{2E8E}{1000}\GC{53F8}{2E95}{1000}\GC{5401}{2E9F}{1000}\GC{5404}{2EA3}{1000}\GC{5408}{2EA7}{1000}%
\GC{5409}{2EA8}{1000}\GC{540C}{2EAB}{1000}\GC{540D}{2EAC}{1000}\GC{540F}{2EAF}{1000}\GC{5411}{2EB1}{1000}%
\GC{541B}{2EBF}{1000}\GC{543E}{2EFA}{1000}\GC{5442}{2F03}{1000}\GC{5448}{F27B}{1000}\GC{5468}{2F39}{1000}%
\GC{547C}{2F56}{1000}\GC{547D}{2F57}{1000}\GC{548C}{2F6A}{1000}\GC{548E}{2F6D}{1000}\GC{54B8}{2FAB}{1000}%
\GC{54C9}{2FC1}{1000}\GC{54E1}{2FDE}{1000}\GC{5510}{3029}{1000}\GC{5546}{3080}{1000}\GC{5547}{3082}{1000}%
\GC{554F}{308C}{1000}\GC{5553}{F283}{1000}\GC{559C}{3105}{1000}\GC{55AC}{3125}{1000}\GC{55AE}{3129}{1000}%
\GC{55DA}{317B}{1000}\GC{55DF}{3185}{1000}\GC{5609}{31CC}{1000}\GC{5617}{31E7}{1000}\GC{5650}{3245}{1000}%
\GC{5668}{3271}{1000}\GC{56D8}{333D}{1000}\GC{56DB}{3342}{1000}\GC{56E0}{334A}{1000}\GC{56E4}{3351}{1000}%
\GC{56F7}{336E}{1000}\GC{56FA}{3373}{1000}\GC{56FF}{3379}{1000}\GC{570B}{3390}{1000}\GC{570D}{3396}{1000}%
\GC{570E}{3397}{1000}\GC{5713}{339F}{1000}\GC{5716}{33A3}{1000}\GC{5717}{33A5}{1000}\GC{571F}{33B2}{1000}%
\GC{5728}{33BC}{1000}\GC{5729}{33BD}{1000}\GC{572D}{33C2}{1000}\GC{572E}{33C3}{1000}\GC{5730}{33C6}{1000}%
\GC{5740}{33D9}{1000}\GC{5747}{33E5}{1000}\GC{574D}{33EF}{1000}\GC{574E}{33F1}{1000}\GC{5750}{33F4}{1000}%
\GC{5764}{340E}{1000}\GC{5782}{343D}{1000}\GC{579C}{345E}{1000}\GC{57C2}{348E}{1000}\GC{57CB}{349C}{1000}%
\GC{57CE}{34A0}{1000}\GC{57DF}{34BB}{1000}\GC{57F8}{34E8}{1000}\GC{57FA}{34EB}{1000}\GC{5802}{34F8}{1000}%
\GC{5805}{34FD}{1000}\GC{5806}{34FF}{1000}\GC{5819}{351C}{1000}\GC{5822}{352C}{1000}\GC{5824}{352F}{1000}%
\GC{5831}{3549}{1000}\GC{5834}{354D}{1000}\GC{5854}{357F}{1000}\GC{5857}{3585}{1000}\GC{585E}{3592}{1000}%
\GC{5869}{35A2}{1000}\GC{5872}{35AF}{1000}\GC{5875}{35B5}{1000}\GC{5880}{35CA}{1000}\GC{5886}{35D4}{1000}%
\GC{5889}{35DC}{1000}\GC{5897}{35F3}{1000}\GC{589E}{35FD}{1000}\GC{589F}{3601}{1000}\GC{58BB}{362E}{1000}%
\GC{58C1}{3637}{1000}\GC{58D5}{365C}{1000}\GC{58D8}{3661}{1000}\GC{58E4}{367C}{1000}\GC{58E9}{3684}{1000}%
\GC{58EB}{3686}{1000}\GC{58EC}{3688}{1000}\GC{5900}{36A2}{1000}\GC{590F}{36BF}{1000}\GC{5915}{36CD}{1000}%
\GC{5916}{36CF}{1000}\GC{5918}{36D1}{1000}\GC{591A}{36D3}{1000}\GC{591C}{36D7}{1000}\GC{5922}{36DF}{1000}%
\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{592A}{36EC}{1000}\GC{592B}{36ED}{1000}\GC{592E}{36F2}{1000}%
\GC{5931}{36F5}{1000}\GC{593E}{3706}{1000}\GC{5947}{3712}{1000}\GC{5951}{3723}{1000}\GC{5957}{372F}{1000}%
\GC{5960}{3744}{1000}\GC{5973}{3766}{1000}\GC{5982}{378D}{1000}\GC{5999}{37C4}{1000}\GC{59CB}{3841}{1000}%
\GC{59D1}{3850}{1000}\GC{59D3}{3856}{1000}\GC{59D4}{3859}{1000}\GC{59EB}{3891}{1000}\GC{5B50}{3BEC}{1000}%
\GC{5B54}{3BF0}{1000}\GC{5B57}{3BF5}{1000}\GC{5B58}{3BF7}{1000}\GC{5B6B}{3C14}{1000}\GC{5B78}{3C2B}{1000}%
\GC{5B85}{3C47}{1000}\GC{5B87}{3C4B}{1000}\GC{5B88}{3C4D}{1000}\GC{5B89}{3C50}{1000}\GC{5B8B}{3C54}{1000}%
\GC{5B98}{3C6F}{1000}\GC{5B9A}{3C73}{1000}\GC{5B9B}{3C75}{1000}\GC{5B9C}{3C77}{1000}\GC{5BA2}{3C80}{1000}%
\GC{5BAB}{3C90}{1000}\GC{5BB5}{3CA9}{1000}\GC{5BB6}{3CAB}{1000}\GC{5BB9}{3CB2}{1000}\GC{5BBB}{3CB5}{1000}%
\GC{5BBF}{3CBB}{1000}\GC{5BC4}{3CC5}{1000}\GC{5BC5}{3CC7}{1000}\GC{5BC6}{3CC9}{1000}\GC{5BD0}{3CDB}{1000}%
\GC{5BD3}{3CE2}{1000}\GC{5BD4}{3CE4}{1000}\GC{5BDB}{3CF4}{1000}\GC{5BDC}{3CF5}{1000}\GC{5BDF}{3CFD}{1000}%
\GC{5BE1}{3D03}{1000}\GC{5BE6}{3D0E}{1000}\GC{5BE8}{3D13}{1000}\GC{5BF8}{3D37}{1000}\GC{5BFA}{3D3A}{1000}%
\GC{5C01}{3D44}{1000}\GC{5C06}{3D4C}{1000}\GC{5C07}{3D4F}{1000}\GC{5C08}{3D50}{1000}\GC{5C0B}{3D57}{1000}%
\GC{5C0D}{3D59}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C16}{3D68}{1000}\GC{5C1A}{3D6C}{1000}%
\GC{5C24}{3D7D}{1000}\GC{5C31}{3D94}{1000}\GC{5C3A}{3DA5}{1000}\GC{5C3E}{3DAA}{1000}\GC{5C45}{3DB5}{1000}%
\GlyphSourceBegin{TC}{1}{EBBECC+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<3DBE> <5C4B>
<3DD0> <5C55>
<3DDD> <5C5E>
<3DE5> <5C62>
<3DEA> <5C64>
<3DED> <5C65>
<3DFB> <5C6C>
<3E00> <5C6F>
<3E04> <5C71>
<3E23> <5C80>
<3E45> <5C90>
<3E64> <5CA1>
<3E9D> <5CB8>
<3F07> <5CEF>
<3F18> <5CF6>
<3F22> <5CFB>
<3F38> <5D07>
<3F5F> <5D19>
<3F66> <5D1B>
<3FEC> <5D57>
<40A6> <5DAE>
<410D> <5DDD>
<410F> <5DDE>
<411B> <5DE5>
<411C> <5DE6>
<411E> <5DE7>
<4127> <5DEE>
<412C> <5DF1>
<412D> <5DF2>
<412E> <5DF3>
<412F> <5DF4>
<4138> <5DFB>
<413B> <5DFD>
<4142> <5E02>
<4143> <5E03>
<4165> <5E1B>
<417E> <5E2B>
<4185> <5E2F>
<4190> <5E36>
<4193> <5E38>
<41A4> <5E45>
<41BB> <5E55>
<41ED> <5E72>
<41EE> <5E73>
<41EF> <5E74>
<41F3> <5E76>
<41F7> <5E78>
<4200> <5E7D>
<4203> <5E7E>
<4208> <5E80>
<4222> <5E8F>
<422B> <5E95>
<4234> <5E9A>
<4238> <5E9C>
<4248> <5EA6>
<424A> <5EA7>
<4251> <5EAB>
<4268> <5EB6>
<426B> <5EB7>
<427A> <5EBE>
<428E> <5EC9>
<4290> <5ECA>
<42CD> <5EE3>
<42DB> <5EE9>
<42F6> <5EF6>
<42F9> <5EF7>
<42FF> <5EFA>
<4301> <5EFB>
<430F> <5F03>
<431D> <5F0A>
<4324> <5F0F>
<432B> <5F13>
<432F> <5F15>
<4333> <5F17>
<4344> <5F1F>
<4353> <5F26>
<4356> <5F27>
<436C> <5F31>
<4373> <5F35>
<4377> <5F37>
<437C> <5F3A>
<43CD> <5F62>
<43E7> <5F71>
<43F6> <5F79>
<43F9> <5F7C>
<4402> <5F80>
<4403> <5F81>
<4405> <5F83>
<4409> <5F85>
<4410> <5F8B>
<4413> <5F8C>
<4419> <5F90>
<441A> <5F91>
<441B> <5F92>
<4422> <5F97>
<442D> <5F9E>
<4433> <5FA1>
<443B> <5FA7>
<443E> <5FA9>
<444D> <5FAE>
endbfchar
100 beginbfchar
<445B> <5FB7>
<4467> <5FBD>
<446F> <5FC3>
<4471> <5FC5>
<4489> <5FD7>
<44CC> <5FFD>
<44F8> <601D>
<4509> <6027>
<4543> <6050>
<4566> <6064>
<4573> <606D>
<4578> <606F>
<4579> <6070>
<459F> <6089>
<45CB> <60A3>
<45DB> <60AE>
<4607> <60C5>
<461A> <60D1>
<462D> <60DC>
<4633> <60DF>
<466B> <6106>
<4671> <6108>
<4680> <610F>
<4694> <611A>
<469F> <611F>
<46D1> <613D>
<4734> <616E>
<4746> <6176>
<4762> <6182>
<477E> <6191>
<47E0> <61C7>
<47E4> <61C9>
<483E> <61F8>
<4846> <61FC>
<4860> <620A>
<4865> <620D>
<4869> <6210>
<486A> <6211>
<4870> <6216>
<488E> <622A>
<4897> <6230>
<48A2> <6237>
<48A4> <6238>
<48B2> <623F>
<48B4> <6240>
<48D0> <624B>
<48D3> <624D>
<48E8> <625B>
<48EB> <625E>
<491D> <627F>
<4924> <6284>
<492E> <628A>
<493E> <6295>
<4942> <6298>
<4945> <629B>
<4966> <62B5>
<496D> <62BC>
<496E> <62BD>
<497C> <62C6>
<4999> <62D8>
<499B> <62D9>
<499E> <62DB>
<49B3> <62EC>
<49CA> <62FD>
<49CF> <6301>
<49D0> <6302>
<49D7> <6307>
<49DD> <6309>
<4A4A> <6350>
<4A89> <637B>
<4AA5> <638C>
<4AAE> <6392>
<4AB9> <6398>
<4ABE> <639B>
<4ACA> <63A2>
<4AD0> <63A5>
<4AD6> <63A8>
<4AD8> <63A9>
<4B04> <63C6>
<4B13> <63D0>
<4B29> <63DB>
<4B34> <63E1>
<4B4B> <63EE>
<4B53> <63F2>
<4B57> <63F4>
<4B7C> <640D>
<4BBD> <642C>
<4BBF> <642D>
<4C06> <6458>
<4C43> <6478>
<4C58> <6485>
<4C91> <64A5>
<4CA1> <64AE>
<4CA5> <64B0>
<4CC0> <64BF>
<4CD1> <64C7>
<4CD5> <64CA>
<4CE8> <64D4>
<4CF7> <64DA>
<4D1D> <64EC>
endbfchar
100 beginbfchar
<4D2F> <64F4>
<4D3B> <64FA>
<4D47> <64FE>
<4DB1> <652F>
<4DBB> <6536>
<4DBE> <6538>
<4DC0> <6539>
<4DC3> <653B>
<4DC8> <653E>
<4DC9> <653F>
<4DD0> <6545>
<4DD4> <6548>
<4DEC> <6559>
<4DF7> <6562>
<4DFA> <6563>
<4E07> <656C>
<4E0C> <6570>
<4E11> <6574>
<4E13> <6575>
<4E18> <6577>
<4E1B> <6578>
<4E35> <6587>
<4E51> <6597>
<4E54> <6599>
<4E56> <659B>
<4E58> <659C>
<4E65> <65A4>
<4E72> <65AF>
<4E75> <65B0>
<4E84> <65B7>
<4E88> <65B9>
<4E8C> <65BC>
<4E90> <65BD>
<4E97> <65C1>
<4EA0> <65C5>
<4EDD> <65E2>
<4EE1> <65E3>
<4EE3> <65E5>
<4EE8> <65E9>
<4F06> <6600>
<4F13> <6606>
<4F1D> <660C>
<4F20> <660E>
<4F2A> <6613>
<4F2B> <6614>
<4F3A> <661F>
<4F46> <6625>
<4F48> <6627>
<4F49> <6628>
<4F50> <662D>
<4F52> <662F>
<4F6C> <6642>
<4F75> <6649>
<4F8E> <665A>
<4F92> <665D>
<4F9E> <6666>
<4FA3> <6668>
<4FAD> <666F>
<4FAE> <6670>
<4FB8> <6677>
<4FBC> <667A>
<4FD0> <6687>
<4FE1> <6691>
<500F> <66AE>
<505D> <66DC>
<5085> <66F0>
<5087> <66F2>
<5089> <66F4>
<5091> <66F8>
<5098> <66FD>
<50A1> <6700>
<50A8> <6703>
<50B1> <6708>
<50B3> <6709>
<50BC> <670F>
<50C3> <6714>
<50D3> <671B>
<50D7> <671D>
<50EE> <6728>
<50F0> <672A>
<50F1> <672B>
<50F3> <672C>
<50F9> <6731>
<5116> <6746>
<511B> <6749>
<5121> <674E>
<5123> <6750>
<5135> <675F>
<5144> <676A>
<514C> <6771>
<5150> <6773>
<5153> <6775>
<5163> <677F>
<5177> <678B>
<517F> <6790>
<518B> <6797>
<518F> <679A>
<5191> <679C>
<5192> <679D>
<51B4> <67B6>
endbfchar
100 beginbfchar
<51DC> <67D0>
<51FC> <67E5>
<520F> <67F1>
<5215> <67F5>
<5255> <6821>
<5263> <682A>
<527B> <6839>
<527E> <683C>
<527F> <683D>
<5286> <6840>
<5293> <6848>
<5317> <689D>
<5322> <68A2>
<533A> <68AF>
<535B> <68C4>
<5384> <68DA>
<538B> <68DF>
<53BD> <68F9>
<53CE> <6900>
<53F4> <6912>
<543A> <693F>
<5484> <696A>
<548C> <696D>
<549E> <6975>
<54B5> <6982>
<54D4> <6996>
<5514> <69B7>
<552A> <69C1>
<5552> <69D8>
<55A0> <6A01>
<55A3> <6A02>
<55C1> <6A13>
<55DE> <6A21>
<55ED> <6A2A>
<5622> <6A4B>
<5645> <6A5B>
<56C1> <6AA2>
<5717> <6AD3>
<5784> <6B0A>
<57AE> <6B20>
<57B1> <6B21>
<57CB> <6B32>
<57D8> <6B39>
<57DA> <6B3A>
<57DD> <6B3B>
<57E0> <6B3D>
<5808> <6B50>
<581E> <6B5B>
<5825> <6B5F>
<582C> <6B62>
<582D> <6B63>
<582F> <6B64>
<5831> <6B65>
<5832> <6B66>
<5837> <6B69>
<5848> <6B73>
<584A> <6B74>
<584F> <6B77>
<5850> <6B78>
<5862> <6B84>
<5865> <6B86>
<5869> <6B8A>
<587E> <6B98>
<589B> <6BAB>
<58AB> <6BB5>
<58BD> <6BBD>
<58CC> <6BC5>
<58E0> <6BCD>
<58E2> <6BCE>
<58E4> <6BCF>
<58F1> <6BD4>
<5916> <6BEB>
<5954> <6C0F>
<5959> <6C11>
<5976> <6C23>
<598F> <6C34>
<5993> <6C38>
<599E> <6C42>
<59CA> <6C5F>
<59CC> <6C60>
<59F3> <6C7A>
<5A07> <6C88>
<5A09> <6C89>
<5A24> <6C99>
<5A47> <6CB3>
<5A50> <6CB9>
<5A53> <6CBB>
<5A5B> <6CC1>
<5A77> <6CD5>
<5A81> <6CDB>
<5A97> <6CE8>
<5AA5> <6CF0>
<5AD9> <6D1B>
<5AED> <6D2A>
<5AFB> <6D32>
<5B0C> <6D3E>
<5B12> <6D41>
<5B2C> <6D59>
<5B2F> <6D5A>
<5B4D> <6D6E>
endbfchar
50 beginbfchar
<5B5A> <6D77>
<5B6F> <6D88>
<5B71> <6D89>
<5B80> <6D93>
<5BA6> <6DAC>
<5BB6> <6DB8>
<5C24> <6DF1>
<5C29> <6DF3>
<5C31> <6DF7>
<5C35> <6DFA>
<5C46> <6E05>
<5C61> <6E1B>
<5C6B> <6E20>
<5C80> <6E2C>
<5CBD> <6E4F>
<5CCC> <6E56>
<5D22> <6E90>
<5D2B> <6E96>
<5D3C> <6E9F>
<5D4F> <6EAA>
<5D6A> <6EBA>
<5D8E> <6ECB>
<5DEF> <6EFF>
<5DF4> <6F02>
<5DFA> <6F06>
<5E0C> <6F0F>
<5E17> <6F14>
<5E31> <6F22>
<5E42> <6F2B>
<5E4F> <6F32>
<5E57> <6F38>
<5EA7> <6F64>
<5EA9> <6F66>
<5EB2> <6F6D>
<5ED7> <6F84>
<5F0D> <6FA4>
<5F76> <6FDF>
<5F8F> <6FEC>
<5FA2> <6FF6>
<6089> <706B>
<6092> <7070>
<610D> <70AD>
<6125> <70BA>
<E5A7> <6B04>
<F1A6> <6753>
<F2F8> <6025>
<F330> <640F>
<F3A6> <6D78>
<F3A9> <6DFB>
<F3AD> <6E2F>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{5C4B}{3DBE}{1000}\GC{5C55}{3DD0}{1000}\GC{5C5E}{3DDD}{1000}\GC{5C62}{3DE5}{1000}\GC{5C64}{3DEA}{1000}%
\GC{5C65}{3DED}{1000}\GC{5C6C}{3DFB}{1000}\GC{5C6F}{3E00}{1000}\GC{5C71}{3E04}{1000}\GC{5C80}{3E23}{1000}%
\GC{5C90}{3E45}{1000}\GC{5CA1}{3E64}{1000}\GC{5CB8}{3E9D}{1000}\GC{5CEF}{3F07}{1000}\GC{5CF6}{3F18}{1000}%
\GC{5CFB}{3F22}{1000}\GC{5D07}{3F38}{1000}\GC{5D19}{3F5F}{1000}\GC{5D1B}{3F66}{1000}\GC{5D57}{3FEC}{1000}%
\GC{5DAE}{40A6}{1000}\GC{5DDD}{410D}{1000}\GC{5DDE}{410F}{1000}\GC{5DE5}{411B}{1000}\GC{5DE6}{411C}{1000}%
\GC{5DE7}{411E}{1000}\GC{5DEE}{4127}{1000}\GC{5DF1}{412C}{1000}\GC{5DF2}{412D}{1000}\GC{5DF3}{412E}{1000}%
\GC{5DF4}{412F}{1000}\GC{5DFB}{4138}{1000}\GC{5DFD}{413B}{1000}\GC{5E02}{4142}{1000}\GC{5E03}{4143}{1000}%
\GC{5E1B}{4165}{1000}\GC{5E2B}{417E}{1000}\GC{5E2F}{4185}{1000}\GC{5E36}{4190}{1000}\GC{5E38}{4193}{1000}%
\GC{5E45}{41A4}{1000}\GC{5E55}{41BB}{1000}\GC{5E72}{41ED}{1000}\GC{5E73}{41EE}{1000}\GC{5E74}{41EF}{1000}%
\GC{5E76}{41F3}{1000}\GC{5E78}{41F7}{1000}\GC{5E7D}{4200}{1000}\GC{5E7E}{4203}{1000}\GC{5E80}{4208}{1000}%
\GC{5E8F}{4222}{1000}\GC{5E95}{422B}{1000}\GC{5E9A}{4234}{1000}\GC{5E9C}{4238}{1000}\GC{5EA6}{4248}{1000}%
\GC{5EA7}{424A}{1000}\GC{5EAB}{4251}{1000}\GC{5EB6}{4268}{1000}\GC{5EB7}{426B}{1000}\GC{5EBE}{427A}{1000}%
\GC{5EC9}{428E}{1000}\GC{5ECA}{4290}{1000}\GC{5EE3}{42CD}{1000}\GC{5EE9}{42DB}{1000}\GC{5EF6}{42F6}{1000}%
\GC{5EF7}{42F9}{1000}\GC{5EFA}{42FF}{1000}\GC{5EFB}{4301}{1000}\GC{5F03}{430F}{1000}\GC{5F0A}{431D}{1000}%
\GC{5F0F}{4324}{1000}\GC{5F13}{432B}{1000}\GC{5F15}{432F}{1000}\GC{5F17}{4333}{1000}\GC{5F1F}{4344}{1000}%
\GC{5F26}{4353}{1000}\GC{5F27}{4356}{1000}\GC{5F31}{436C}{1000}\GC{5F35}{4373}{1000}\GC{5F37}{4377}{1000}%
\GC{5F3A}{437C}{1000}\GC{5F62}{43CD}{1000}\GC{5F71}{43E7}{1000}\GC{5F79}{43F6}{1000}\GC{5F7C}{43F9}{1000}%
\GC{5F80}{4402}{1000}\GC{5F81}{4403}{1000}\GC{5F83}{4405}{1000}\GC{5F85}{4409}{1000}\GC{5F8B}{4410}{1000}%
\GC{5F8C}{4413}{1000}\GC{5F90}{4419}{1000}\GC{5F91}{441A}{1000}\GC{5F92}{441B}{1000}\GC{5F97}{4422}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FA1}{4433}{1000}\GC{5FA7}{443B}{1000}\GC{5FA9}{443E}{1000}\GC{5FAE}{444D}{1000}%
\GC{5FB7}{445B}{1000}\GC{5FBD}{4467}{1000}\GC{5FC3}{446F}{1000}\GC{5FC5}{4471}{1000}\GC{5FD7}{4489}{1000}%
\GC{5FFD}{44CC}{1000}\GC{601D}{44F8}{1000}\GC{6025}{F2F8}{1000}\GC{6027}{4509}{1000}\GC{6050}{4543}{1000}%
\GC{6064}{4566}{1000}\GC{606D}{4573}{1000}\GC{606F}{4578}{1000}\GC{6070}{4579}{1000}\GC{6089}{459F}{1000}%
\GC{60A3}{45CB}{1000}\GC{60AE}{45DB}{1000}\GC{60C5}{4607}{1000}\GC{60D1}{461A}{1000}\GC{60DC}{462D}{1000}%
\GC{60DF}{4633}{1000}\GC{6106}{466B}{1000}\GC{6108}{4671}{1000}\GC{610F}{4680}{1000}\GC{611A}{4694}{1000}%
\GC{611F}{469F}{1000}\GC{613D}{46D1}{1000}\GC{616E}{4734}{1000}\GC{6176}{4746}{1000}\GC{6182}{4762}{1000}%
\GC{6191}{477E}{1000}\GC{61C7}{47E0}{1000}\GC{61C9}{47E4}{1000}\GC{61F8}{483E}{1000}\GC{61FC}{4846}{1000}%
\GC{620A}{4860}{1000}\GC{620D}{4865}{1000}\GC{6210}{4869}{1000}\GC{6211}{486A}{1000}\GC{6216}{4870}{1000}%
\GC{622A}{488E}{1000}\GC{6230}{4897}{1000}\GC{6237}{48A2}{1000}\GC{6238}{48A4}{1000}\GC{623F}{48B2}{1000}%
\GC{6240}{48B4}{1000}\GC{624B}{48D0}{1000}\GC{624D}{48D3}{1000}\GC{625B}{48E8}{1000}\GC{625E}{48EB}{1000}%
\GC{627F}{491D}{1000}\GC{6284}{4924}{1000}\GC{628A}{492E}{1000}\GC{6295}{493E}{1000}\GC{6298}{4942}{1000}%
\GC{629B}{4945}{1000}\GC{62B5}{4966}{1000}\GC{62BC}{496D}{1000}\GC{62BD}{496E}{1000}\GC{62C6}{497C}{1000}%
\GC{62D8}{4999}{1000}\GC{62D9}{499B}{1000}\GC{62DB}{499E}{1000}\GC{62EC}{49B3}{1000}\GC{62FD}{49CA}{1000}%
\GC{6301}{49CF}{1000}\GC{6302}{49D0}{1000}\GC{6307}{49D7}{1000}\GC{6309}{49DD}{1000}\GC{6350}{4A4A}{1000}%
\GC{637B}{4A89}{1000}\GC{638C}{4AA5}{1000}\GC{6392}{4AAE}{1000}\GC{6398}{4AB9}{1000}\GC{639B}{4ABE}{1000}%
\GC{63A2}{4ACA}{1000}\GC{63A5}{4AD0}{1000}\GC{63A8}{4AD6}{1000}\GC{63A9}{4AD8}{1000}\GC{63C6}{4B04}{1000}%
\GC{63D0}{4B13}{1000}\GC{63DB}{4B29}{1000}\GC{63E1}{4B34}{1000}\GC{63EE}{4B4B}{1000}\GC{63F2}{4B53}{1000}%
\GC{63F4}{4B57}{1000}\GC{640D}{4B7C}{1000}\GC{640F}{F330}{1000}\GC{642C}{4BBD}{1000}\GC{642D}{4BBF}{1000}%
\GC{6458}{4C06}{1000}\GC{6478}{4C43}{1000}\GC{6485}{4C58}{1000}\GC{64A5}{4C91}{1000}\GC{64AE}{4CA1}{1000}%
\GC{64B0}{4CA5}{1000}\GC{64BF}{4CC0}{1000}\GC{64C7}{4CD1}{1000}\GC{64CA}{4CD5}{1000}\GC{64D4}{4CE8}{1000}%
\GC{64DA}{4CF7}{1000}\GC{64EC}{4D1D}{1000}\GC{64F4}{4D2F}{1000}\GC{64FA}{4D3B}{1000}\GC{64FE}{4D47}{1000}%
\GC{652F}{4DB1}{1000}\GC{6536}{4DBB}{1000}\GC{6538}{4DBE}{1000}\GC{6539}{4DC0}{1000}\GC{653B}{4DC3}{1000}%
\GC{653E}{4DC8}{1000}\GC{653F}{4DC9}{1000}\GC{6545}{4DD0}{1000}\GC{6548}{4DD4}{1000}\GC{6559}{4DEC}{1000}%
\GC{6562}{4DF7}{1000}\GC{6563}{4DFA}{1000}\GC{656C}{4E07}{1000}\GC{6570}{4E0C}{1000}\GC{6574}{4E11}{1000}%
\GC{6575}{4E13}{1000}\GC{6577}{4E18}{1000}\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}\GC{6597}{4E51}{1000}%
\GC{6599}{4E54}{1000}\GC{659B}{4E56}{1000}\GC{659C}{4E58}{1000}\GC{65A4}{4E65}{1000}\GC{65AF}{4E72}{1000}%
\GC{65B0}{4E75}{1000}\GC{65B7}{4E84}{1000}\GC{65B9}{4E88}{1000}\GC{65BC}{4E8C}{1000}\GC{65BD}{4E90}{1000}%
\GC{65C1}{4E97}{1000}\GC{65C5}{4EA0}{1000}\GC{65E2}{4EDD}{1000}\GC{65E3}{4EE1}{1000}\GC{65E5}{4EE3}{1000}%
\GC{65E9}{4EE8}{1000}\GC{6600}{4F06}{1000}\GC{6606}{4F13}{1000}\GC{660C}{4F1D}{1000}\GC{660E}{4F20}{1000}%
\GC{6613}{4F2A}{1000}\GC{6614}{4F2B}{1000}\GC{661F}{4F3A}{1000}\GC{6625}{4F46}{1000}\GC{6627}{4F48}{1000}%
\GC{6628}{4F49}{1000}\GC{662D}{4F50}{1000}\GC{662F}{4F52}{1000}\GC{6642}{4F6C}{1000}\GC{6649}{4F75}{1000}%
\GC{665A}{4F8E}{1000}\GC{665D}{4F92}{1000}\GC{6666}{4F9E}{1000}\GC{6668}{4FA3}{1000}\GC{666F}{4FAD}{1000}%
\GC{6670}{4FAE}{1000}\GC{6677}{4FB8}{1000}\GC{667A}{4FBC}{1000}\GC{6687}{4FD0}{1000}\GC{6691}{4FE1}{1000}%
\GC{66AE}{500F}{1000}\GC{66DC}{505D}{1000}\GC{66F0}{5085}{1000}\GC{66F2}{5087}{1000}\GC{66F4}{5089}{1000}%
\GC{66F8}{5091}{1000}\GC{66FD}{5098}{1000}\GC{6700}{50A1}{1000}\GC{6703}{50A8}{1000}\GC{6708}{50B1}{1000}%
\GC{6709}{50B3}{1000}\GC{670F}{50BC}{1000}\GC{6714}{50C3}{1000}\GC{671B}{50D3}{1000}\GC{671D}{50D7}{1000}%
\GC{6728}{50EE}{1000}\GC{672A}{50F0}{1000}\GC{672B}{50F1}{1000}\GC{672C}{50F3}{1000}\GC{6731}{50F9}{1000}%
\GC{6746}{5116}{1000}\GC{6749}{511B}{1000}\GC{674E}{5121}{1000}\GC{6750}{5123}{1000}\GC{6753}{F1A6}{1000}%
\GC{675F}{5135}{1000}\GC{676A}{5144}{1000}\GC{6771}{514C}{1000}\GC{6773}{5150}{1000}\GC{6775}{5153}{1000}%
\GC{677F}{5163}{1000}\GC{678B}{5177}{1000}\GC{6790}{517F}{1000}\GC{6797}{518B}{1000}\GC{679A}{518F}{1000}%
\GC{679C}{5191}{1000}\GC{679D}{5192}{1000}\GC{67B6}{51B4}{1000}\GC{67D0}{51DC}{1000}\GC{67E5}{51FC}{1000}%
\GC{67F1}{520F}{1000}\GC{67F5}{5215}{1000}\GC{6821}{5255}{1000}\GC{682A}{5263}{1000}\GC{6839}{527B}{1000}%
\GC{683C}{527E}{1000}\GC{683D}{527F}{1000}\GC{6840}{5286}{1000}\GC{6848}{5293}{1000}\GC{689D}{5317}{1000}%
\GC{68A2}{5322}{1000}\GC{68AF}{533A}{1000}\GC{68C4}{535B}{1000}\GC{68DA}{5384}{1000}\GC{68DF}{538B}{1000}%
\GC{68F9}{53BD}{1000}\GC{6900}{53CE}{1000}\GC{6912}{53F4}{1000}\GC{693F}{543A}{1000}\GC{696A}{5484}{1000}%
\GC{696D}{548C}{1000}\GC{6975}{549E}{1000}\GC{6982}{54B5}{1000}\GC{6996}{54D4}{1000}\GC{69B7}{5514}{1000}%
\GC{69C1}{552A}{1000}\GC{69D8}{5552}{1000}\GC{6A01}{55A0}{1000}\GC{6A02}{55A3}{1000}\GC{6A13}{55C1}{1000}%
\GC{6A21}{55DE}{1000}\GC{6A2A}{55ED}{1000}\GC{6A4B}{5622}{1000}\GC{6A5B}{5645}{1000}\GC{6AA2}{56C1}{1000}%
\GC{6AD3}{5717}{1000}\GC{6B04}{E5A7}{1000}\GC{6B0A}{5784}{1000}\GC{6B20}{57AE}{1000}\GC{6B21}{57B1}{1000}%
\GC{6B32}{57CB}{1000}\GC{6B39}{57D8}{1000}\GC{6B3A}{57DA}{1000}\GC{6B3B}{57DD}{1000}\GC{6B3D}{57E0}{1000}%
\GC{6B50}{5808}{1000}\GC{6B5B}{581E}{1000}\GC{6B5F}{5825}{1000}\GC{6B62}{582C}{1000}\GC{6B63}{582D}{1000}%
\GC{6B64}{582F}{1000}\GC{6B65}{5831}{1000}\GC{6B66}{5832}{1000}\GC{6B69}{5837}{1000}\GC{6B73}{5848}{1000}%
\GC{6B74}{584A}{1000}\GC{6B77}{584F}{1000}\GC{6B78}{5850}{1000}\GC{6B84}{5862}{1000}\GC{6B86}{5865}{1000}%
\GC{6B8A}{5869}{1000}\GC{6B98}{587E}{1000}\GC{6BAB}{589B}{1000}\GC{6BB5}{58AB}{1000}\GC{6BBD}{58BD}{1000}%
\GC{6BC5}{58CC}{1000}\GC{6BCD}{58E0}{1000}\GC{6BCE}{58E2}{1000}\GC{6BCF}{58E4}{1000}\GC{6BD4}{58F1}{1000}%
\GC{6BEB}{5916}{1000}\GC{6C0F}{5954}{1000}\GC{6C11}{5959}{1000}\GC{6C23}{5976}{1000}\GC{6C34}{598F}{1000}%
\GC{6C38}{5993}{1000}\GC{6C42}{599E}{1000}\GC{6C5F}{59CA}{1000}\GC{6C60}{59CC}{1000}\GC{6C7A}{59F3}{1000}%
\GC{6C88}{5A07}{1000}\GC{6C89}{5A09}{1000}\GC{6C99}{5A24}{1000}\GC{6CB3}{5A47}{1000}\GC{6CB9}{5A50}{1000}%
\GC{6CBB}{5A53}{1000}\GC{6CC1}{5A5B}{1000}\GC{6CD5}{5A77}{1000}\GC{6CDB}{5A81}{1000}\GC{6CE8}{5A97}{1000}%
\GC{6CF0}{5AA5}{1000}\GC{6D1B}{5AD9}{1000}\GC{6D2A}{5AED}{1000}\GC{6D32}{5AFB}{1000}\GC{6D3E}{5B0C}{1000}%
\GC{6D41}{5B12}{1000}\GC{6D59}{5B2C}{1000}\GC{6D5A}{5B2F}{1000}\GC{6D6E}{5B4D}{1000}\GC{6D77}{5B5A}{1000}%
\GC{6D78}{F3A6}{1000}\GC{6D88}{5B6F}{1000}\GC{6D89}{5B71}{1000}\GC{6D93}{5B80}{1000}\GC{6DAC}{5BA6}{1000}%
\GC{6DB8}{5BB6}{1000}\GC{6DF1}{5C24}{1000}\GC{6DF3}{5C29}{1000}\GC{6DF7}{5C31}{1000}\GC{6DFA}{5C35}{1000}%
\GC{6DFB}{F3A9}{1000}\GC{6E05}{5C46}{1000}\GC{6E1B}{5C61}{1000}\GC{6E20}{5C6B}{1000}\GC{6E2C}{5C80}{1000}%
\GC{6E2F}{F3AD}{1000}\GC{6E4F}{5CBD}{1000}\GC{6E56}{5CCC}{1000}\GC{6E90}{5D22}{1000}\GC{6E96}{5D2B}{1000}%
\GC{6E9F}{5D3C}{1000}\GC{6EAA}{5D4F}{1000}\GC{6EBA}{5D6A}{1000}\GC{6ECB}{5D8E}{1000}\GC{6EFF}{5DEF}{1000}%
\GC{6F02}{5DF4}{1000}\GC{6F06}{5DFA}{1000}\GC{6F0F}{5E0C}{1000}\GC{6F14}{5E17}{1000}\GC{6F22}{5E31}{1000}%
\GC{6F2B}{5E42}{1000}\GC{6F32}{5E4F}{1000}\GC{6F38}{5E57}{1000}\GC{6F64}{5EA7}{1000}\GC{6F66}{5EA9}{1000}%
\GC{6F6D}{5EB2}{1000}\GC{6F84}{5ED7}{1000}\GC{6FA4}{5F0D}{1000}\GC{6FDF}{5F76}{1000}\GC{6FEC}{5F8F}{1000}%
\GC{6FF6}{5FA2}{1000}\GC{706B}{6089}{1000}\GC{7070}{6092}{1000}\GC{70AD}{610D}{1000}\GC{70BA}{6125}{1000}%
\GlyphSourceBegin{TC}{2}{JNSBIX+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<6149> <70CF>
<6167> <70DF>
<619B> <70FD>
<61B3> <7109>
<61E5> <7121>
<620F> <7136>
<6231> <7149>
<6276> <7167>
<627B> <7169>
<62BE> <718A>
<62EB> <719F>
<637B> <71DF>
<6423> <722C>
<642A> <7230>
<643B> <723B>
<643E> <723E>
<644E> <7246>
<6450> <7247>
<6453> <7248>
<6467> <7252>
<647D> <7259>
<6482> <725B>
<6493> <7267>
<6496> <7269>
<64AC> <7279>
<64B3> <727D>
<6517> <72C0>
<6568> <72F9>
<65CD> <7336>
<6628> <7368>
<6638> <7372>
<6647> <7378>
<6665> <7387>
<6692> <73A9>
<66A1> <73B2>
<6712> <7406>
<6776> <7441>
<677F> <7447>
<6797> <7455>
<67A5> <745C>
<6840> <74B0>
<6877> <74CF>
<68AA> <74E6>
<68F6> <7504>
<690D> <750E>
<692C> <751A>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694E> <7531>
<694F> <7532>
<6950> <7533>
<696C> <7546>
<6975> <754C>
<6987> <7559>
<698E> <755D>
<6998> <7562>
<699D> <7565>
<699E> <7566>
<699F> <7567>
<69A5> <756B>
<69AE> <7570>
<69B5> <7575>
<69B6> <7576>
<69B8> <7578>
<69CE> <7587>
<69D2> <758A>
<69D3> <758B>
<69D6> <758E>
<69DC> <7591>
<6A29> <75BE>
<6BAE> <7678>
<6BB1> <767B>
<6BB3> <767C>
<6BB5> <767E>
<6BC0> <7686>
<6BC1> <7687>
<6C20> <76C6>
<6C23> <76C8>
<6C27> <76CA>
<6C38> <76D6>
<6C3A> <76D7>
<6C4A> <76E1>
<6C58> <76E7>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6C83> <7701>
<6CAB> <771F>
<6CD5> <773C>
<6CD9> <773E>
<6CDC> <7740>
<6DEB> <77E2>
<6DEE> <77E3>
<6DF1> <77E5>
<6DFD> <77ED>
<6E0B> <77F3>
<6E2B> <780C>
<6E6A> <7834>
<6EE3> <788D>
endbfchar
100 beginbfchar
<6F2B> <78BA>
<6F6B> <78DA>
<6F88> <78EC>
<700F> <793A>
<7038> <7950>
<7042> <7955>
<7044> <7956>
<7054> <795E>
<7094> <7981>
<709F> <7986>
<70E2> <79A7>
<70E7> <79A9>
<70F2> <79AE>
<7107> <79B9>
<7118> <79C1>
<7127> <79CB>
<712F> <79D1>
<7131> <79D2>
<7145> <79DF>
<7152> <79E6>
<7171> <79FB>
<7176> <7A00>
<7182> <7A05>
<7191> <7A0D>
<7192> <7A0E>
<71CB> <7A2E>
<71D3> <7A31>
<71EB> <7A3D>
<71F1> <7A40>
<720A> <7A4D>
<7247> <7A6F>
<7256> <7A76>
<725D> <7A79>
<7260> <7A7A>
<726D> <7A7F>
<72C2> <7AA0>
<72DE> <7AAE>
<72ED> <7AB3>
<7300> <7ABA>
<7303> <7ABB>
<732F> <7ACA>
<7331> <7ACB>
<733E> <7AD2>
<7356> <7ADF>
<7358> <7AE0>
<7360> <7AE3>
<737A> <7AEF>
<738B> <7AF9>
<7396> <7AFF>
<73B1> <7B0D>
<73EF> <7B2C>
<7414> <7B40>
<741E> <7B46>
<7424> <7B49>
<743F> <7B54>
<746C> <7B6D>
<746E> <7B6E>
<749F> <7B87>
<74C6> <7B97>
<74DD> <7BA1>
<74EE> <7BAD>
<7515> <7BC0>
<7523> <7BC7>
<7527> <7BC9>
<75A0> <7BFE>
<75EC> <7C21>
<764A> <7C4D>
<7698> <7C6E>
<76A5> <7C73>
<76E6> <7C92>
<76F0> <7C97>
<76FB> <7C9F>
<7725> <7CB3>
<773E> <7CBE>
<77AE> <7CEF>
<77B9> <7CF4>
<77C0> <7CF6>
<77CC> <7CFB>
<77D3> <7D00>
<77DB> <7D04>
<77DD> <7D05>
<77E9> <7D0A>
<77F0> <7D0D>
<77F6> <7D10>
<780A> <7D19>
<780D> <7D1A>
<7810> <7D1B>
<7812> <7D1C>
<781B> <7D20>
<781F> <7D22>
<782F> <7D2C>
<7835> <7D2F>
<7837> <7D30>
<7846> <7D39>
<7859> <7D42>
<786F> <7D4D>
<7875> <7D50>
<787E> <7D55>
<78A1> <7D66>
<78AA> <7D6B>
endbfchar
100 beginbfchar
<78AF> <7D6E>
<78B5> <7D71>
<78B7> <7D72>
<78C0> <7D76>
<78C6> <7D79>
<78F9> <7D93>
<790D> <7D9C>
<7933> <7DAD>
<793C> <7DB1>
<7943> <7DB4>
<795B> <7DBF>
<7984> <7DD1>
<7995> <7DDA>
<79E7> <7E01>
<79E8> <7E02>
<7A2E> <7E23>
<7A48> <7E2E>
<7A4D> <7E31>
<7A6A> <7E3D>
<7A6C> <7E3E>
<7A72> <7E41>
<7ACA> <7E69>
<7ACC> <7E6A>
<7ACF> <7E6B>
<7B00> <7E82>
<7B15> <7E8C>
<7BE7> <7F3A>
<7C0E> <7F4C>
<7C21> <7F54>
<7C47> <7F6E>
<7C6E> <7F83>
<7C7A> <7F8A>
<7CA5> <7FA3>
<7CA6> <7FA4>
<7CAF> <7FA9>
<7CEE> <7FC5>
<7D0B> <7FD2>
<7D6C> <7FFB>
<7D7B> <8001>
<7D7E> <8003>
<7D81> <8005>
<7D8C> <800C>
<7DDC> <8033>
<7DE2> <8036>
<7DF7> <803F>
<7E20> <8056>
<7E29> <805A>
<7E32> <805E>
<7E61> <8074>
<7E76> <807D>
<7E87> <8086>
<7EBB> <80A1>
<7EC2> <80A5>
<7ECA> <80A9>
<7ED9> <80AF>
<7F18> <80CE>
<7F3F> <80E1>
<7F7B> <80FD>
<7FAC> <8117>
<7FB4> <811A>
<7FE5> <8131>
<8052> <8166>
<8069> <8170>
<807D> <8179>
<80B2> <818F>
<80C6> <819A>
<812B> <81C6>
<8156> <81D8>
<8172> <81E3>
<817C> <81E8>
<817F> <81EA>
<818F> <81F3>
<8192> <81F4>
<819E> <81FA>
<81AA> <8200>
<81B5> <8207>
<81B6> <8208>
<81B9> <8209>
<81BC> <820A>
<81D1> <8216>
<81DB> <821B>
<8206> <822C>
<821D> <8236>
<8255> <824E>
<82AD> <826E>
<82AF> <826F>
<82B3> <8272>
<8375> <82D2>
<8381> <82D7>
<8390> <82DF>
<83A1> <82E5>
<83A3> <82E6>
<83EA> <8305>
<8476> <8345>
<847D> <8349>
<848B> <834F>
<8542> <83AB>
<855A> <83BD>
<855C> <83BE>
<8589> <83D1>
endbfchar
100 beginbfchar
<85F2> <83FD>
<864E> <842C>
<867B> <843D>
<8695> <8449>
<86B5> <8457>
<86D0> <8462>
<879E> <84BA>
<87A4> <84BC>
<87C1> <84C6>
<87D1> <84CB>
<87D6> <84CD>
<884C> <8500>
<88A4> <8521>
<88E9> <853E>
<88F6> <8543>
<8903> <8549>
<8952> <8569>
<8993> <8584>
<8A71> <85DC>
<8A74> <85DD>
<8A8A> <85E5>
<8ADF> <8606>
<8B8C> <864E>
<8B9C> <8655>
<8B9F> <8657>
<8BA3> <865A>
<8BA5> <865B>
<8BB0> <865F>
<8BC4> <8667>
<8D6A> <8776>
<8EBB> <8827>
<8ED4> <8832>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<8F1D> <885D>
<8F23> <8861>
<8F27> <8863>
<8F2E> <8868>
<8F40> <8870>
<8F76> <888B>
<8FA6> <88A4>
<8FB2> <88AB>
<8FDC> <88C1>
<8FF7> <88CF>
<9019> <88DC>
<905B> <88F9>
<9065> <88FD>
<9076> <8907>
<908D> <8910>
<917A> <8972>
<919B> <897F>
<919F> <8981>
<91A8> <8986>
<91B2> <898B>
<91B6> <898F>
<91C2> <8996>
<91E5> <89AA>
<91FD> <89BA>
<9209> <89C0>
<921B> <89D2>
<921F> <89D4>
<9242> <89E3>
<924A> <89E7>
<9280> <8A00>
<928F> <8A08>
<92AC> <8A16>
<92B1> <8A18>
<92B6> <8A1B>
<92D7> <8A2A>
<92DE> <8A2D>
<92E5> <8A31>
<92EB> <8A34>
<92FA> <8A3B>
<9356> <8A66>
<9370> <8A72>
<9372> <8A73>
<93A7> <8A8D>
<93CA> <8A9E>
<93CE> <8AA0>
<93D7> <8AA4>
<93EB> <8AAC>
<93F7> <8AB2>
<9412> <8ABF>
<9423> <8AC7>
<942E> <8ACB>
<9438> <8ACF>
<9448> <8AD6>
<9456> <8ADC>
<947A> <8AED>
<9496> <8AF8>
<94AA> <8B00>
<94B1> <8B02>
<94F2> <8B1B>
<9501> <8B22>
<951C> <8B2C>
<953A> <8B39>
<9564> <8B4C>
<9585> <8B58>
<95BC> <8B70>
endbfchar
50 beginbfchar
<95FA> <8B8A>
<96E7> <8C48>
<96FC> <8C55>
<9713> <8C61>
<977A> <8CA0>
<977B> <8CA1>
<9785> <8CA7>
<9787> <8CA8>
<978D> <8CAB>
<9798> <8CB4>
<979C> <8CB7>
<97A1> <8CBB>
<97A8> <8CBF>
<97B6> <8CC7>
<97B7> <8CC8>
<97C4> <8CD1>
<97E0> <8CE2>
<97E2> <8CE4>
<97E5> <8CE6>
<97EC> <8CEA>
<97FA> <8CF4>
<9816> <8D05>
<982C> <8D0F>
<9833> <8D13>
<98A5> <8D70>
<98AC> <8D74>
<98BE> <8D81>
<98C0> <8D82>
<98C3> <8D85>
<98CA> <8D8A>
<98DC> <8D95>
<991D> <8DB3>
<995E> <8DE1>
<9972> <8DEF>
<9996> <8E08>
<99A0> <8E0F>
<99B9> <8E1F>
<99BE> <8E22>
<9A28> <8E5B>
<9A38> <8E64>
<9A4F> <8E70>
<9A54> <8E72>
<F400> <77A2>
<F402> <77E9>
<F414> <7A0B>
<F46D> <8017>
<F4D0> <8846>
<F50B> <8CCA>
<F512> <8D77>
<F515> <8DDD>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{70CF}{6149}{1000}\GC{70DF}{6167}{1000}\GC{70FD}{619B}{1000}\GC{7109}{61B3}{1000}\GC{7121}{61E5}{1000}%
\GC{7136}{620F}{1000}\GC{7149}{6231}{1000}\GC{7167}{6276}{1000}\GC{7169}{627B}{1000}\GC{718A}{62BE}{1000}%
\GC{719F}{62EB}{1000}\GC{71DF}{637B}{1000}\GC{722C}{6423}{1000}\GC{7230}{642A}{1000}\GC{723B}{643B}{1000}%
\GC{723E}{643E}{1000}\GC{7246}{644E}{1000}\GC{7247}{6450}{1000}\GC{7248}{6453}{1000}\GC{7252}{6467}{1000}%
\GC{7259}{647D}{1000}\GC{725B}{6482}{1000}\GC{7267}{6493}{1000}\GC{7269}{6496}{1000}\GC{7279}{64AC}{1000}%
\GC{727D}{64B3}{1000}\GC{72C0}{6517}{1000}\GC{72F9}{6568}{1000}\GC{7336}{65CD}{1000}\GC{7368}{6628}{1000}%
\GC{7372}{6638}{1000}\GC{7378}{6647}{1000}\GC{7387}{6665}{1000}\GC{73A9}{6692}{1000}\GC{73B2}{66A1}{1000}%
\GC{7406}{6712}{1000}\GC{7441}{6776}{1000}\GC{7447}{677F}{1000}\GC{7455}{6797}{1000}\GC{745C}{67A5}{1000}%
\GC{74B0}{6840}{1000}\GC{74CF}{6877}{1000}\GC{74E6}{68AA}{1000}\GC{7504}{68F6}{1000}\GC{750E}{690D}{1000}%
\GC{751A}{692C}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7530}{694D}{1000}\GC{7531}{694E}{1000}%
\GC{7532}{694F}{1000}\GC{7533}{6950}{1000}\GC{7546}{696C}{1000}\GC{754C}{6975}{1000}\GC{7559}{6987}{1000}%
\GC{755D}{698E}{1000}\GC{7562}{6998}{1000}\GC{7565}{699D}{1000}\GC{7566}{699E}{1000}\GC{7567}{699F}{1000}%
\GC{756B}{69A5}{1000}\GC{7570}{69AE}{1000}\GC{7575}{69B5}{1000}\GC{7576}{69B6}{1000}\GC{7578}{69B8}{1000}%
\GC{7587}{69CE}{1000}\GC{758A}{69D2}{1000}\GC{758B}{69D3}{1000}\GC{758E}{69D6}{1000}\GC{7591}{69DC}{1000}%
\GC{75BE}{6A29}{1000}\GC{7678}{6BAE}{1000}\GC{767B}{6BB1}{1000}\GC{767C}{6BB3}{1000}\GC{767E}{6BB5}{1000}%
\GC{7686}{6BC0}{1000}\GC{7687}{6BC1}{1000}\GC{76C6}{6C20}{1000}\GC{76C8}{6C23}{1000}\GC{76CA}{6C27}{1000}%
\GC{76D6}{6C38}{1000}\GC{76D7}{6C3A}{1000}\GC{76E1}{6C4A}{1000}\GC{76E7}{6C58}{1000}\GC{76EE}{6C62}{1000}%
\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{7701}{6C83}{1000}\GC{771F}{6CAB}{1000}\GC{773C}{6CD5}{1000}%
\GC{773E}{6CD9}{1000}\GC{7740}{6CDC}{1000}\GC{77A2}{F400}{1000}\GC{77E2}{6DEB}{1000}\GC{77E3}{6DEE}{1000}%
\GC{77E5}{6DF1}{1000}\GC{77E9}{F402}{1000}\GC{77ED}{6DFD}{1000}\GC{77F3}{6E0B}{1000}\GC{780C}{6E2B}{1000}%
\GC{7834}{6E6A}{1000}\GC{788D}{6EE3}{1000}\GC{78BA}{6F2B}{1000}\GC{78DA}{6F6B}{1000}\GC{78EC}{6F88}{1000}%
\GC{793A}{700F}{1000}\GC{7950}{7038}{1000}\GC{7955}{7042}{1000}\GC{7956}{7044}{1000}\GC{795E}{7054}{1000}%
\GC{7981}{7094}{1000}\GC{7986}{709F}{1000}\GC{79A7}{70E2}{1000}\GC{79A9}{70E7}{1000}\GC{79AE}{70F2}{1000}%
\GC{79B9}{7107}{1000}\GC{79C1}{7118}{1000}\GC{79CB}{7127}{1000}\GC{79D1}{712F}{1000}\GC{79D2}{7131}{1000}%
\GC{79DF}{7145}{1000}\GC{79E6}{7152}{1000}\GC{79FB}{7171}{1000}\GC{7A00}{7176}{1000}\GC{7A05}{7182}{1000}%
\GC{7A0B}{F414}{1000}\GC{7A0D}{7191}{1000}\GC{7A0E}{7192}{1000}\GC{7A2E}{71CB}{1000}\GC{7A31}{71D3}{1000}%
\GC{7A3D}{71EB}{1000}\GC{7A40}{71F1}{1000}\GC{7A4D}{720A}{1000}\GC{7A6F}{7247}{1000}\GC{7A76}{7256}{1000}%
\GC{7A79}{725D}{1000}\GC{7A7A}{7260}{1000}\GC{7A7F}{726D}{1000}\GC{7AA0}{72C2}{1000}\GC{7AAE}{72DE}{1000}%
\GC{7AB3}{72ED}{1000}\GC{7ABA}{7300}{1000}\GC{7ABB}{7303}{1000}\GC{7ACA}{732F}{1000}\GC{7ACB}{7331}{1000}%
\GC{7AD2}{733E}{1000}\GC{7ADF}{7356}{1000}\GC{7AE0}{7358}{1000}\GC{7AE3}{7360}{1000}\GC{7AEF}{737A}{1000}%
\GC{7AF9}{738B}{1000}\GC{7AFF}{7396}{1000}\GC{7B0D}{73B1}{1000}\GC{7B2C}{73EF}{1000}\GC{7B40}{7414}{1000}%
\GC{7B46}{741E}{1000}\GC{7B49}{7424}{1000}\GC{7B54}{743F}{1000}\GC{7B6D}{746C}{1000}\GC{7B6E}{746E}{1000}%
\GC{7B87}{749F}{1000}\GC{7B97}{74C6}{1000}\GC{7BA1}{74DD}{1000}\GC{7BAD}{74EE}{1000}\GC{7BC0}{7515}{1000}%
\GC{7BC7}{7523}{1000}\GC{7BC9}{7527}{1000}\GC{7BFE}{75A0}{1000}\GC{7C21}{75EC}{1000}\GC{7C4D}{764A}{1000}%
\GC{7C6E}{7698}{1000}\GC{7C73}{76A5}{1000}\GC{7C92}{76E6}{1000}\GC{7C97}{76F0}{1000}\GC{7C9F}{76FB}{1000}%
\GC{7CB3}{7725}{1000}\GC{7CBE}{773E}{1000}\GC{7CEF}{77AE}{1000}\GC{7CF4}{77B9}{1000}\GC{7CF6}{77C0}{1000}%
\GC{7CFB}{77CC}{1000}\GC{7D00}{77D3}{1000}\GC{7D04}{77DB}{1000}\GC{7D05}{77DD}{1000}\GC{7D0A}{77E9}{1000}%
\GC{7D0D}{77F0}{1000}\GC{7D10}{77F6}{1000}\GC{7D19}{780A}{1000}\GC{7D1A}{780D}{1000}\GC{7D1B}{7810}{1000}%
\GC{7D1C}{7812}{1000}\GC{7D20}{781B}{1000}\GC{7D22}{781F}{1000}\GC{7D2C}{782F}{1000}\GC{7D2F}{7835}{1000}%
\GC{7D30}{7837}{1000}\GC{7D39}{7846}{1000}\GC{7D42}{7859}{1000}\GC{7D4D}{786F}{1000}\GC{7D50}{7875}{1000}%
\GC{7D55}{787E}{1000}\GC{7D66}{78A1}{1000}\GC{7D6B}{78AA}{1000}\GC{7D6E}{78AF}{1000}\GC{7D71}{78B5}{1000}%
\GC{7D72}{78B7}{1000}\GC{7D76}{78C0}{1000}\GC{7D79}{78C6}{1000}\GC{7D93}{78F9}{1000}\GC{7D9C}{790D}{1000}%
\GC{7DAD}{7933}{1000}\GC{7DB1}{793C}{1000}\GC{7DB4}{7943}{1000}\GC{7DBF}{795B}{1000}\GC{7DD1}{7984}{1000}%
\GC{7DDA}{7995}{1000}\GC{7E01}{79E7}{1000}\GC{7E02}{79E8}{1000}\GC{7E23}{7A2E}{1000}\GC{7E2E}{7A48}{1000}%
\GC{7E31}{7A4D}{1000}\GC{7E3D}{7A6A}{1000}\GC{7E3E}{7A6C}{1000}\GC{7E41}{7A72}{1000}\GC{7E69}{7ACA}{1000}%
\GC{7E6A}{7ACC}{1000}\GC{7E6B}{7ACF}{1000}\GC{7E82}{7B00}{1000}\GC{7E8C}{7B15}{1000}\GC{7F3A}{7BE7}{1000}%
\GC{7F4C}{7C0E}{1000}\GC{7F54}{7C21}{1000}\GC{7F6E}{7C47}{1000}\GC{7F83}{7C6E}{1000}\GC{7F8A}{7C7A}{1000}%
\GC{7FA3}{7CA5}{1000}\GC{7FA4}{7CA6}{1000}\GC{7FA9}{7CAF}{1000}\GC{7FC5}{7CEE}{1000}\GC{7FD2}{7D0B}{1000}%
\GC{7FFB}{7D6C}{1000}\GC{8001}{7D7B}{1000}\GC{8003}{7D7E}{1000}\GC{8005}{7D81}{1000}\GC{800C}{7D8C}{1000}%
\GC{8017}{F46D}{1000}\GC{8033}{7DDC}{1000}\GC{8036}{7DE2}{1000}\GC{803F}{7DF7}{1000}\GC{8056}{7E20}{1000}%
\GC{805A}{7E29}{1000}\GC{805E}{7E32}{1000}\GC{8074}{7E61}{1000}\GC{807D}{7E76}{1000}\GC{8086}{7E87}{1000}%
\GC{80A1}{7EBB}{1000}\GC{80A5}{7EC2}{1000}\GC{80A9}{7ECA}{1000}\GC{80AF}{7ED9}{1000}\GC{80CE}{7F18}{1000}%
\GC{80E1}{7F3F}{1000}\GC{80FD}{7F7B}{1000}\GC{8117}{7FAC}{1000}\GC{811A}{7FB4}{1000}\GC{8131}{7FE5}{1000}%
\GC{8166}{8052}{1000}\GC{8170}{8069}{1000}\GC{8179}{807D}{1000}\GC{818F}{80B2}{1000}\GC{819A}{80C6}{1000}%
\GC{81C6}{812B}{1000}\GC{81D8}{8156}{1000}\GC{81E3}{8172}{1000}\GC{81E8}{817C}{1000}\GC{81EA}{817F}{1000}%
\GC{81F3}{818F}{1000}\GC{81F4}{8192}{1000}\GC{81FA}{819E}{1000}\GC{8200}{81AA}{1000}\GC{8207}{81B5}{1000}%
\GC{8208}{81B6}{1000}\GC{8209}{81B9}{1000}\GC{820A}{81BC}{1000}\GC{8216}{81D1}{1000}\GC{821B}{81DB}{1000}%
\GC{822C}{8206}{1000}\GC{8236}{821D}{1000}\GC{824E}{8255}{1000}\GC{826E}{82AD}{1000}\GC{826F}{82AF}{1000}%
\GC{8272}{82B3}{1000}\GC{82D2}{8375}{1000}\GC{82D7}{8381}{1000}\GC{82DF}{8390}{1000}\GC{82E5}{83A1}{1000}%
\GC{82E6}{83A3}{1000}\GC{8305}{83EA}{1000}\GC{8345}{8476}{1000}\GC{8349}{847D}{1000}\GC{834F}{848B}{1000}%
\GC{83AB}{8542}{1000}\GC{83BD}{855A}{1000}\GC{83BE}{855C}{1000}\GC{83D1}{8589}{1000}\GC{83FD}{85F2}{1000}%
\GC{842C}{864E}{1000}\GC{843D}{867B}{1000}\GC{8449}{8695}{1000}\GC{8457}{86B5}{1000}\GC{8462}{86D0}{1000}%
\GC{84BA}{879E}{1000}\GC{84BC}{87A4}{1000}\GC{84C6}{87C1}{1000}\GC{84CB}{87D1}{1000}\GC{84CD}{87D6}{1000}%
\GC{8500}{884C}{1000}\GC{8521}{88A4}{1000}\GC{853E}{88E9}{1000}\GC{8543}{88F6}{1000}\GC{8549}{8903}{1000}%
\GC{8569}{8952}{1000}\GC{8584}{8993}{1000}\GC{85DC}{8A71}{1000}\GC{85DD}{8A74}{1000}\GC{85E5}{8A8A}{1000}%
\GC{8606}{8ADF}{1000}\GC{864E}{8B8C}{1000}\GC{8655}{8B9C}{1000}\GC{8657}{8B9F}{1000}\GC{865A}{8BA3}{1000}%
\GC{865B}{8BA5}{1000}\GC{865F}{8BB0}{1000}\GC{8667}{8BC4}{1000}\GC{8776}{8D6A}{1000}\GC{8827}{8EBB}{1000}%
\GC{8832}{8ED4}{1000}\GC{8846}{F4D0}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}\GC{8853}{8F0F}{1000}%
\GC{885D}{8F1D}{1000}\GC{8861}{8F23}{1000}\GC{8863}{8F27}{1000}\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}%
\GC{888B}{8F76}{1000}\GC{88A4}{8FA6}{1000}\GC{88AB}{8FB2}{1000}\GC{88C1}{8FDC}{1000}\GC{88CF}{8FF7}{1000}%
\GC{88DC}{9019}{1000}\GC{88F9}{905B}{1000}\GC{88FD}{9065}{1000}\GC{8907}{9076}{1000}\GC{8910}{908D}{1000}%
\GC{8972}{917A}{1000}\GC{897F}{919B}{1000}\GC{8981}{919F}{1000}\GC{8986}{91A8}{1000}\GC{898B}{91B2}{1000}%
\GC{898F}{91B6}{1000}\GC{8996}{91C2}{1000}\GC{89AA}{91E5}{1000}\GC{89BA}{91FD}{1000}\GC{89C0}{9209}{1000}%
\GC{89D2}{921B}{1000}\GC{89D4}{921F}{1000}\GC{89E3}{9242}{1000}\GC{89E7}{924A}{1000}\GC{8A00}{9280}{1000}%
\GC{8A08}{928F}{1000}\GC{8A16}{92AC}{1000}\GC{8A18}{92B1}{1000}\GC{8A1B}{92B6}{1000}\GC{8A2A}{92D7}{1000}%
\GC{8A2D}{92DE}{1000}\GC{8A31}{92E5}{1000}\GC{8A34}{92EB}{1000}\GC{8A3B}{92FA}{1000}\GC{8A66}{9356}{1000}%
\GC{8A72}{9370}{1000}\GC{8A73}{9372}{1000}\GC{8A8D}{93A7}{1000}\GC{8A9E}{93CA}{1000}\GC{8AA0}{93CE}{1000}%
\GC{8AA4}{93D7}{1000}\GC{8AAC}{93EB}{1000}\GC{8AB2}{93F7}{1000}\GC{8ABF}{9412}{1000}\GC{8AC7}{9423}{1000}%
\GC{8ACB}{942E}{1000}\GC{8ACF}{9438}{1000}\GC{8AD6}{9448}{1000}\GC{8ADC}{9456}{1000}\GC{8AED}{947A}{1000}%
\GC{8AF8}{9496}{1000}\GC{8B00}{94AA}{1000}\GC{8B02}{94B1}{1000}\GC{8B1B}{94F2}{1000}\GC{8B22}{9501}{1000}%
\GC{8B2C}{951C}{1000}\GC{8B39}{953A}{1000}\GC{8B4C}{9564}{1000}\GC{8B58}{9585}{1000}\GC{8B70}{95BC}{1000}%
\GC{8B8A}{95FA}{1000}\GC{8C48}{96E7}{1000}\GC{8C55}{96FC}{1000}\GC{8C61}{9713}{1000}\GC{8CA0}{977A}{1000}%
\GC{8CA1}{977B}{1000}\GC{8CA7}{9785}{1000}\GC{8CA8}{9787}{1000}\GC{8CAB}{978D}{1000}\GC{8CB4}{9798}{1000}%
\GC{8CB7}{979C}{1000}\GC{8CBB}{97A1}{1000}\GC{8CBF}{97A8}{1000}\GC{8CC7}{97B6}{1000}\GC{8CC8}{97B7}{1000}%
\GC{8CCA}{F50B}{1000}\GC{8CD1}{97C4}{1000}\GC{8CE2}{97E0}{1000}\GC{8CE4}{97E2}{1000}\GC{8CE6}{97E5}{1000}%
\GC{8CEA}{97EC}{1000}\GC{8CF4}{97FA}{1000}\GC{8D05}{9816}{1000}\GC{8D0F}{982C}{1000}\GC{8D13}{9833}{1000}%
\GC{8D70}{98A5}{1000}\GC{8D74}{98AC}{1000}\GC{8D77}{F512}{1000}\GC{8D81}{98BE}{1000}\GC{8D82}{98C0}{1000}%
\GC{8D85}{98C3}{1000}\GC{8D8A}{98CA}{1000}\GC{8D95}{98DC}{1000}\GC{8DB3}{991D}{1000}\GC{8DDD}{F515}{1000}%
\GC{8DE1}{995E}{1000}\GC{8DEF}{9972}{1000}\GC{8E08}{9996}{1000}\GC{8E0F}{99A0}{1000}\GC{8E1F}{99B9}{1000}%
\GC{8E22}{99BE}{1000}\GC{8E5B}{9A28}{1000}\GC{8E64}{9A38}{1000}\GC{8E70}{9A4F}{1000}\GC{8E72}{9A54}{1000}%
\GlyphSourceBegin{TC}{3}{HBYVCT+NotoSerifCJKsc-Regular}{-997 -1049 2929 1809}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{AC48363E271A9FD7189FB71BE74D50BF6B56E9FCFF0214CADF28}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<9AC3> <8EAB>
<9B04> <8ECA>
<9B07> <8ECD>
<9B37> <8EF0>
<9B4F> <8F03>
<9B57> <8F09>
<9B68> <8F15>
<9B91> <8F29>
<9B94> <8F2A>
<9BB0> <8F38>
<9BB5> <8F3B>
<9BD1> <8F49>
<9C40> <8F9B>
<9C56> <8FA6>
<9C5B> <8FA8>
<9C68> <8FB0>
<9C6E> <8FB2>
<9CB5> <8FCE>
<9CBD> <8FD1>
<9CC7> <8FD4>
<9CEC> <8FE5>
<9D09> <8FF0>
<9D11> <8FF4>
<9D2E> <8FFD>
<9D37> <9000>
<9D3A> <9001>
<9D61> <9010>
<9D68> <9013>
<9D7D> <901A>
<9D90> <9020>
<9D9C> <9023>
<9DBC> <9031>
<9DC0> <9032>
<9DD2> <9038>
<9DD5> <903A>
<9DEA> <9042>
<9DF7> <9047>
<9DFE> <904A>
<9E01> <904B>
<9E07> <904D>
<9E0B> <904E>
<9E0E> <904F>
<9E1B> <9053>
<9E3B> <905E>
<9E3F> <9060>
<9E49> <9063>
<9E4D> <9065>
<9E59> <9069>
<9E70> <9072>
<9E7D> <9076>
<9E80> <9077>
<9E8A> <907A>
<9EA9> <9084>
<9EB6> <9089>
<9EB9> <908A>
<9EC7> <908F>
<9ECC> <9091>
<9EE9> <90A6>
<9EF8> <90B1>
<9F3F> <90E1>
<9F49> <90E8>
<9F53> <90ED>
<9F64> <90F7>
<9F6B> <90FD>
<9F76> <9102>
<9F80> <9109>
<9F9D> <9119>
<9FC4> <912D>
<A003> <9149>
<A016> <9152>
<A0A8> <9196>
<A0BD> <919E>
<A12E> <91CB>
<A12F> <91CC>
<A130> <91CD>
<A132> <91CF>
<A134> <91D0>
<A135> <91D1>
<A13C> <91D8>
<A186> <920E>
<A192> <9214>
<A22E> <9280>
<A250> <9296>
<A2D5> <92E6>
<A2DB> <92EA>
<A2DF> <92ED>
<A319> <9310>
<A32B> <9319>
<A33C> <9322>
<A34A> <932B>
<A350> <932F>
<A353> <9332>
<A3B6> <936C>
<A3D5> <937C>
<A437> <93AE>
<A485> <93D7>
<A488> <93D8>
<A498> <93E1>
<A5BE> <947F>
<A5C3> <9481>
endbfchar
100 beginbfchar
<A6BC> <9577>
<A6C8> <9580>
<A6D2> <9589>
<A6D4> <958B>
<A6DB> <958F>
<A6DE> <9591>
<A6E1> <9593>
<A6E3> <9594>
<A6FD> <95A4>
<A713> <95B2>
<A73F> <95CA>
<A750> <95D3>
<A756> <95D7>
<A7DB> <9644>
<A7E3> <964B>
<A7E4> <964C>
<A7E7> <964D>
<A7EC> <9650>
<A7F8> <9658>
<A803> <965F>
<A805> <9661>
<A807> <9662>
<A808> <9663>
<A809> <9664>
<A81D> <9670>
<A823> <9673>
<A827> <9675>
<A82F> <9678>
<A836> <967D>
<A83F> <9682>
<A843> <9684>
<A845> <9685>
<A847> <9686>
<A84F> <968A>
<A854> <968D>
<A85A> <968F>
<A85B> <9690>
<A860> <9694>
<A865> <9697>
<A86D> <969B>
<A874> <96A0>
<A884> <96A8>
<A88A> <96AA>
<A897> <96B1>
<A8AD> <96BB>
<A8B8> <96C1>
<A8C3> <96C6>
<A8C9> <96C9>
<A8E3> <96D6>
<A8F3> <96DC>
<A901> <96E2>
<A903> <96E3>
<A909> <96E8>
<A90F> <96EA>
<A929> <96F6>
<A92C> <96F7>
<A941> <9700>
<A955> <9707>
<A9C0> <9732>
<AA0D> <9752>
<AA26> <975E>
<AA31> <9761>
<AA33> <9762>
<AA34> <9763>
<AA3C> <9769>
<AB33> <97F3>
<AB3A> <97F6>
<AB4C> <97FF>
<AB50> <9801>
<AB51> <9802>
<AB53> <9803>
<AB56> <9805>
<AB57> <9806>
<AB59> <9808>
<AB65> <9811>
<AB69> <9813>
<AB6E> <9817>
<AB71> <9818>
<AB86> <9824>
<AB93> <982D>
<ABBC> <9846>
<ABC5> <984C>
<ABC7> <984D>
<ABD6> <9858>
<ABDB> <985B>
<ABE2> <985E>
<AC01> <986F>
<AC44> <98A8>
<ACAD> <98DF>
<AD18> <9909>
<AD1B> <990A>
<AD3F> <9918>
<ADDE> <9951>
<AE42> <9996>
<AE46> <9999>
<AE74> <99AC>
<AE90> <99C1>
<AEAC> <99D5>
<AF09> <9A0E>
<AF0D> <9A10>
endbfchar
38 beginbfchar
<AF95> <9A57>
<AFA6> <9A5F>
<AFFD> <9AA8>
<B044> <9AC0>
<B07C> <9AD4>
<B089> <9AD8>
<B08B> <9AD9>
<B161> <9B3B>
<B164> <9B3C>
<B16F> <9B41>
<B172> <9B42>
<B1B0> <9B5A>
<B1D0> <9B6F>
<B22A> <9BAE>
<B401> <9CE5>
<B406> <9CE9>
<B42F> <9D08>
<B4AF> <9D5D>
<B4CF> <9D72>
<B60C> <9E1B>
<B678> <9E7D>
<B6C7> <9E97>
<B6EE> <9EA5>
<B717> <9EB4>
<B72B> <9EBB>
<B760> <9ED1>
<B761> <9ED2>
<B76F> <9ED9>
<B797> <9EEE>
<B79A> <9EEF>
<B868> <9F4A>
<B876> <9F4E>
<E65F> <FF01>
<E678> <FF1A>
<E679> <FF1B>
<E67D> <FF1F>
<ECF6> <D855DE83>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{8EAB}{9AC3}{1000}\GC{8ECA}{9B04}{1000}\GC{8ECD}{9B07}{1000}\GC{8EF0}{9B37}{1000}\GC{8F03}{9B4F}{1000}%
\GC{8F09}{9B57}{1000}\GC{8F15}{9B68}{1000}\GC{8F29}{9B91}{1000}\GC{8F2A}{9B94}{1000}\GC{8F38}{9BB0}{1000}%
\GC{8F3B}{9BB5}{1000}\GC{8F49}{9BD1}{1000}\GC{8F9B}{9C40}{1000}\GC{8FA6}{9C56}{1000}\GC{8FA8}{9C5B}{1000}%
\GC{8FB0}{9C68}{1000}\GC{8FB2}{9C6E}{1000}\GC{8FCE}{9CB5}{1000}\GC{8FD1}{9CBD}{1000}\GC{8FD4}{9CC7}{1000}%
\GC{8FE5}{9CEC}{1000}\GC{8FF0}{9D09}{1000}\GC{8FF4}{9D11}{1000}\GC{8FFD}{9D2E}{1000}\GC{9000}{9D37}{1000}%
\GC{9001}{9D3A}{1000}\GC{9010}{9D61}{1000}\GC{9013}{9D68}{1000}\GC{901A}{9D7D}{1000}\GC{9020}{9D90}{1000}%
\GC{9023}{9D9C}{1000}\GC{9031}{9DBC}{1000}\GC{9032}{9DC0}{1000}\GC{9038}{9DD2}{1000}\GC{903A}{9DD5}{1000}%
\GC{9042}{9DEA}{1000}\GC{9047}{9DF7}{1000}\GC{904A}{9DFE}{1000}\GC{904B}{9E01}{1000}\GC{904D}{9E07}{1000}%
\GC{904E}{9E0B}{1000}\GC{904F}{9E0E}{1000}\GC{9053}{9E1B}{1000}\GC{905E}{9E3B}{1000}\GC{9060}{9E3F}{1000}%
\GC{9063}{9E49}{1000}\GC{9065}{9E4D}{1000}\GC{9069}{9E59}{1000}\GC{9072}{9E70}{1000}\GC{9076}{9E7D}{1000}%
\GC{9077}{9E80}{1000}\GC{907A}{9E8A}{1000}\GC{9084}{9EA9}{1000}\GC{9089}{9EB6}{1000}\GC{908A}{9EB9}{1000}%
\GC{908F}{9EC7}{1000}\GC{9091}{9ECC}{1000}\GC{90A6}{9EE9}{1000}\GC{90B1}{9EF8}{1000}\GC{90E1}{9F3F}{1000}%
\GC{90E8}{9F49}{1000}\GC{90ED}{9F53}{1000}\GC{90F7}{9F64}{1000}\GC{90FD}{9F6B}{1000}\GC{9102}{9F76}{1000}%
\GC{9109}{9F80}{1000}\GC{9119}{9F9D}{1000}\GC{912D}{9FC4}{1000}\GC{9149}{A003}{1000}\GC{9152}{A016}{1000}%
\GC{9196}{A0A8}{1000}\GC{919E}{A0BD}{1000}\GC{91CB}{A12E}{1000}\GC{91CC}{A12F}{1000}\GC{91CD}{A130}{1000}%
\GC{91CF}{A132}{1000}\GC{91D0}{A134}{1000}\GC{91D1}{A135}{1000}\GC{91D8}{A13C}{1000}\GC{920E}{A186}{1000}%
\GC{9214}{A192}{1000}\GC{9280}{A22E}{1000}\GC{9296}{A250}{1000}\GC{92E6}{A2D5}{1000}\GC{92EA}{A2DB}{1000}%
\GC{92ED}{A2DF}{1000}\GC{9310}{A319}{1000}\GC{9319}{A32B}{1000}\GC{9322}{A33C}{1000}\GC{932B}{A34A}{1000}%
\GC{932F}{A350}{1000}\GC{9332}{A353}{1000}\GC{936C}{A3B6}{1000}\GC{937C}{A3D5}{1000}\GC{93AE}{A437}{1000}%
\GC{93D7}{A485}{1000}\GC{93D8}{A488}{1000}\GC{93E1}{A498}{1000}\GC{947F}{A5BE}{1000}\GC{9481}{A5C3}{1000}%
\GC{9577}{A6BC}{1000}\GC{9580}{A6C8}{1000}\GC{9589}{A6D2}{1000}\GC{958B}{A6D4}{1000}\GC{958F}{A6DB}{1000}%
\GC{9591}{A6DE}{1000}\GC{9593}{A6E1}{1000}\GC{9594}{A6E3}{1000}\GC{95A4}{A6FD}{1000}\GC{95B2}{A713}{1000}%
\GC{95CA}{A73F}{1000}\GC{95D3}{A750}{1000}\GC{95D7}{A756}{1000}\GC{9644}{A7DB}{1000}\GC{964B}{A7E3}{1000}%
\GC{964C}{A7E4}{1000}\GC{964D}{A7E7}{1000}\GC{9650}{A7EC}{1000}\GC{9658}{A7F8}{1000}\GC{965F}{A803}{1000}%
\GC{9661}{A805}{1000}\GC{9662}{A807}{1000}\GC{9663}{A808}{1000}\GC{9664}{A809}{1000}\GC{9670}{A81D}{1000}%
\GC{9673}{A823}{1000}\GC{9675}{A827}{1000}\GC{9678}{A82F}{1000}\GC{967D}{A836}{1000}\GC{9682}{A83F}{1000}%
\GC{9684}{A843}{1000}\GC{9685}{A845}{1000}\GC{9686}{A847}{1000}\GC{968A}{A84F}{1000}\GC{968D}{A854}{1000}%
\GC{968F}{A85A}{1000}\GC{9690}{A85B}{1000}\GC{9694}{A860}{1000}\GC{9697}{A865}{1000}\GC{969B}{A86D}{1000}%
\GC{96A0}{A874}{1000}\GC{96A8}{A884}{1000}\GC{96AA}{A88A}{1000}\GC{96B1}{A897}{1000}\GC{96BB}{A8AD}{1000}%
\GC{96C1}{A8B8}{1000}\GC{96C6}{A8C3}{1000}\GC{96C9}{A8C9}{1000}\GC{96D6}{A8E3}{1000}\GC{96DC}{A8F3}{1000}%
\GC{96E2}{A901}{1000}\GC{96E3}{A903}{1000}\GC{96E8}{A909}{1000}\GC{96EA}{A90F}{1000}\GC{96F6}{A929}{1000}%
\GC{96F7}{A92C}{1000}\GC{9700}{A941}{1000}\GC{9707}{A955}{1000}\GC{9732}{A9C0}{1000}\GC{9752}{AA0D}{1000}%
\GC{975E}{AA26}{1000}\GC{9761}{AA31}{1000}\GC{9762}{AA33}{1000}\GC{9763}{AA34}{1000}\GC{9769}{AA3C}{1000}%
\GC{97F3}{AB33}{1000}\GC{97F6}{AB3A}{1000}\GC{97FF}{AB4C}{1000}\GC{9801}{AB50}{1000}\GC{9802}{AB51}{1000}%
\GC{9803}{AB53}{1000}\GC{9805}{AB56}{1000}\GC{9806}{AB57}{1000}\GC{9808}{AB59}{1000}\GC{9811}{AB65}{1000}%
\GC{9813}{AB69}{1000}\GC{9817}{AB6E}{1000}\GC{9818}{AB71}{1000}\GC{9824}{AB86}{1000}\GC{982D}{AB93}{1000}%
\GC{9846}{ABBC}{1000}\GC{984C}{ABC5}{1000}\GC{984D}{ABC7}{1000}\GC{9858}{ABD6}{1000}\GC{985B}{ABDB}{1000}%
\GC{985E}{ABE2}{1000}\GC{986F}{AC01}{1000}\GC{98A8}{AC44}{1000}\GC{98DF}{ACAD}{1000}\GC{9909}{AD18}{1000}%
\GC{990A}{AD1B}{1000}\GC{9918}{AD3F}{1000}\GC{9951}{ADDE}{1000}\GC{9996}{AE42}{1000}\GC{9999}{AE46}{1000}%
\GC{99AC}{AE74}{1000}\GC{99C1}{AE90}{1000}\GC{99D5}{AEAC}{1000}\GC{9A0E}{AF09}{1000}\GC{9A10}{AF0D}{1000}%
\GC{9A57}{AF95}{1000}\GC{9A5F}{AFA6}{1000}\GC{9AA8}{AFFD}{1000}\GC{9AC0}{B044}{1000}\GC{9AD4}{B07C}{1000}%
\GC{9AD8}{B089}{1000}\GC{9AD9}{B08B}{1000}\GC{9B3B}{B161}{1000}\GC{9B3C}{B164}{1000}\GC{9B41}{B16F}{1000}%
\GC{9B42}{B172}{1000}\GC{9B5A}{B1B0}{1000}\GC{9B6F}{B1D0}{1000}\GC{9BAE}{B22A}{1000}\GC{9CE5}{B401}{1000}%
\GC{9CE9}{B406}{1000}\GC{9D08}{B42F}{1000}\GC{9D5D}{B4AF}{1000}\GC{9D72}{B4CF}{1000}\GC{9E1B}{B60C}{1000}%
\GC{9E7D}{B678}{1000}\GC{9E97}{B6C7}{1000}\GC{9EA5}{B6EE}{1000}\GC{9EB4}{B717}{1000}\GC{9EBB}{B72B}{1000}%
\GC{9ED1}{B760}{1000}\GC{9ED2}{B761}{1000}\GC{9ED9}{B76F}{1000}\GC{9EEE}{B797}{1000}\GC{9EEF}{B79A}{1000}%
\GC{9F4A}{B868}{1000}\GC{9F4E}{B876}{1000}\GC{FF01}{E65F}{1000}\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}%
\GC{FF1B}{E679}{1000}\GC{FF1F}{E67D}{1000}\GC{25683}{ECF6}{1000}%
\GlyphSourceBegin{TC}{4}{QKYWHK+Jigmo2}{0 -120 1000 880}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
15 beginbfchar
<0001> <D840DE40>
<0002> <D841DD42>
<0003> <D845DE81>
<0004> <D848DCC4>
<0005> <D84ADC56>
<0006> <D84FDE70>
<0007> <D84FDE8C>
<0008> <D852DCE5>
<0009> <D859DD48>
<000A> <D863DCE9>
<000B> <D86CDF87>
<000C> <D870DEE9>
<000D> <D876DCC4>
<000E> <D876DCE3>
<000F> <D878DD55>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{20240}{0001}{1000}%
\GC{20542}{0002}{1000}%
\GC{21681}{0003}{1000}%
\GC{220C4}{0004}{1000}%
\GC{22856}{0005}{1000}%
\GC{23E70}{0006}{1000}%
\GC{23E8C}{0007}{1000}%
\GC{248E5}{0008}{1000}%
\GC{26548}{0009}{1000}%
\GC{28CE9}{000A}{1000}%
\GC{2B387}{000B}{1000}%
\GC{2C2E9}{000C}{1000}%
\GC{2D8C4}{000D}{1000}%
\GC{2D8E3}{000E}{1000}%
\GC{2E155}{000F}{1000}%

\GlyphSourceBegin{TCB}{0}{LNGFQY+NotoSerifCJKsc-Bold}{-1011 -1046 2926 1806}{880}{-120}{}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
100 beginbfchar
<0585> <300A>
<0586> <300B>
<0A0D> <3479>
<0EEE> <38F2>
<2527> <4E00>
<252C> <4E03>
<2532> <4E09>
<2533> <4E0A>
<2534> <4E0B>
<2536> <4E0D>
<2565> <4E2D>
<258E> <4E4B>
<259E> <4E57>
<25A0> <4E58>
<25A6> <4E5D>
<25E5> <4E8C>
<25EE> <4E92>
<25F0> <4E94>
<260B> <4EA4>
<262E> <4EB7>
<2633> <4EBA>
<2647> <4ECA>
<26AA> <4F11>
<270E> <4F5C>
<27EF> <4FEE>
<281A> <5009>
<28DD> <5076>
<29AF> <50E6>
<29D7> <50F9>
<2A5D> <5143>
<2A65> <5148>
<2A92> <5165>
<2AA0> <516B>
<2AA5> <516D>
<2AB3> <5178>
<2AC5> <5185>
<2AFA> <51AA>
<2AFC> <51AC>
<2B8D> <5206>
<2BA2> <5217>
<2C28> <526F>
<2C2F> <5272>
<2C78> <529B>
<2C7C> <529F>
<2CD8> <52DE>
<2D05> <52F8>
<2D0C> <52FE>
<2D8F> <5343>
<2DBA> <5366>
<2DD5> <5377>
<2E04> <539A>
<2E0C> <539F>
<2E26> <53AF>
<2E3D> <53BB>
<2E58> <53CD>
<2E7B> <53E4>
<2EA7> <5408>
<2EAB> <540C>
<2F39> <5468>
<2F6A> <548C>
<3080> <5546>
<308C> <554F>
<3271> <5668>
<333D> <56D8>
<3342> <56DB>
<3396> <570D>
<339F> <5713>
<33A3> <5716>
<33B2> <571F>
<33C6> <5730>
<33E5> <5747>
<348E> <57C2>
<34A0> <57CE>
<34BB> <57DF>
<34F8> <5802>
<34FF> <5806>
<35F3> <5897>
<35FD> <589E>
<3684> <58E9>
<36E6> <5927>
<36EA> <5929>
<378D> <5982>
<3BEC> <5B50>
<3C2B> <5B78>
<3C54> <5B8B>
<3C73> <5B9A>
<3C90> <5BAB>
<3CB2> <5BB9>
<3CB5> <5BBB>
<3CC5> <5BC4>
<3CF4> <5BDB>
<3D0E> <5BE6>
<3D57> <5C0B>
<3D5D> <5C0F>
<3D62> <5C11>
<3D68> <5C16>
<3E00> <5C6F>
<3E04> <5C71>
<3E9D> <5CB8>
<3F22> <5CFB>
endbfchar
100 beginbfchar
<411B> <5DE5>
<4127> <5DEE>
<4138> <5DFB>
<4142> <5E02>
<4143> <5E03>
<41ED> <5E72>
<41EE> <5E73>
<41EF> <5E74>
<4222> <5E8F>
<4248> <5EA6>
<4251> <5EAB>
<42CD> <5EE3>
<42FF> <5EFA>
<4333> <5F17>
<4373> <5F35>
<43F6> <5F79>
<441A> <5F91>
<442D> <5F9E>
<443E> <5FA9>
<444D> <5FAE>
<4578> <606F>
<48A2> <6237>
<48B4> <6240>
<493E> <6295>
<4942> <6298>
<49DD> <6309>
<4AD6> <63A8>
<4B04> <63C6>
<4B29> <63DB>
<4CA5> <64B0>
<4DBB> <6536>
<4E0C> <6570>
<4E13> <6575>
<4E18> <6577>
<4E1B> <6578>
<4E35> <6587>
<4E51> <6597>
<4E54> <6599>
<4E58> <659C>
<4E75> <65B0>
<4E88> <65B9>
<4EA0> <65C5>
<4EE3> <65E5>
<4F2A> <6613>
<4F3A> <661F>
<4F6C> <6642>
<5085> <66F0>
<5091> <66F8>
<50A8> <6703>
<50C3> <6714>
<50D3> <671B>
<50EE> <6728>
<50F3> <672C>
<5135> <675F>
<5192> <679D>
<533A> <68AF>
<54D4> <6996>
<55C1> <6A13>
<5717> <6AD3>
<57B1> <6B21>
<57E0> <6B3D>
<582D> <6B63>
<582F> <6B64>
<5850> <6B78>
<58E0> <6BCD>
<5959> <6C11>
<5976> <6C23>
<598F> <6C34>
<599E> <6C42>
<59CC> <6C60>
<5A47> <6CB3>
<5A53> <6CBB>
<5A77> <6CD5>
<5A81> <6CDB>
<5B2F> <6D5A>
<5B4D> <6D6E>
<5B6F> <6D88>
<5C24> <6DF1>
<5C46> <6E05>
<5C61> <6E1B>
<5C6B> <6E20>
<5C80> <6E2C>
<5DEF> <6EFF>
<5DF4> <6F02>
<5E17> <6F14>
<61E5> <7121>
<637B> <71DF>
<6467> <7252>
<6496> <7269>
<6665> <7387>
<66A1> <73B2>
<6840> <74B0>
<6877> <74CF>
<690D> <750E>
<6933> <751F>
<693F> <7528>
<694D> <7530>
<694F> <7532>
<698E> <755D>
<6BB3> <767C>
endbfchar
100 beginbfchar
<6C27> <76CA>
<6C4A> <76E1>
<6C62> <76EE>
<6C6C> <76F4>
<6C72> <76F8>
<6DF1> <77E5>
<6E0B> <77F3>
<6E2B> <780C>
<712F> <79D1>
<7145> <79DF>
<7152> <79E6>
<7171> <79FB>
<7192> <7A0E>
<71F1> <7A40>
<720A> <7A4D>
<7256> <7A76>
<7331> <7ACB>
<733E> <7AD2>
<7358> <7AE0>
<738B> <7AF9>
<7424> <7B49>
<7527> <7BC9>
<76A5> <7C73>
<76E6> <7C92>
<76FB> <7C9F>
<77B9> <7CF4>
<77C0> <7CF6>
<77D3> <7D00>
<77DB> <7D04>
<7835> <7D2F>
<7859> <7D42>
<7933> <7DAD>
<7943> <7DB4>
<795B> <7DBF>
<7A2E> <7E23>
<7A48> <7E2E>
<7A6A> <7E3D>
<7B15> <7E8C>
<7C0E> <7F4C>
<7C47> <7F6E>
<7D6C> <7FFB>
<7D8C> <800C>
<7EBB> <80A1>
<7F18> <80CE>
<817C> <81E8>
<817F> <81EA>
<818F> <81F3>
<819E> <81FA>
<81BC> <820A>
<847D> <8349>
<8695> <8449>
<879E> <84BA>
<87D6> <84CD>
<884C> <8500>
<8903> <8549>
<8952> <8569>
<8A71> <85DC>
<8ADF> <8606>
<8F04> <884C>
<8F05> <884D>
<8F0F> <8853>
<8F27> <8863>
<8F2E> <8868>
<8F40> <8870>
<8FA6> <88A4>
<9242> <89E3>
<928F> <8A08>
<93F7> <8AB2>
<95FA> <8B8A>
<9713> <8C61>
<977A> <8CA0>
<9787> <8CA8>
<978D> <8CAB>
<979C> <8CB7>
<97A1> <8CBB>
<97E5> <8CE6>
<98C3> <8D85>
<991D> <8DB3>
<9B07> <8ECD>
<9B68> <8F15>
<9BB0> <8F38>
<9CBD> <8FD1>
<9D37> <9000>
<9D7D> <901A>
<9D90> <9020>
<9D9C> <9023>
<9DC0> <9032>
<9DD5> <903A>
<9E01> <904B>
<9E4D> <9065>
<9ECC> <9091>
<9F3F> <90E1>
<9F49> <90E8>
<9F64> <90F7>
<A130> <91CD>
<A2DF> <92ED>
<A319> <9310>
<A33C> <9322>
<A6BC> <9577>
<A6D4> <958B>
endbfchar
27 beginbfchar
<A6DB> <958F>
<A73F> <95CA>
<A7E4> <964C>
<A803> <965F>
<A808> <9663>
<A836> <967D>
<A83F> <9682>
<A845> <9685>
<A854> <968D>
<A909> <96E8>
<A90F> <96EA>
<AB3A> <97F6>
<ABC5> <984C>
<ABC7> <984D>
<AD3F> <9918>
<AF95> <9A57>
<AFFD> <9AA8>
<B089> <9AD8>
<B717> <9EB4>
<B876> <9F4E>
<E678> <FF1A>
<F243> <5168>
<F273> <53CA>
<F414> <7A0B>
<F4D0> <8846>
<F64D> <3002>
<F64F> <FF0C>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{3002}{F64D}{1000}\GC{300A}{0585}{1000}\GC{300B}{0586}{1000}\GC{3479}{0A0D}{1000}\GC{38F2}{0EEE}{1000}%
\GC{4E00}{2527}{1000}\GC{4E03}{252C}{1000}\GC{4E09}{2532}{1000}\GC{4E0A}{2533}{1000}\GC{4E0B}{2534}{1000}%
\GC{4E0D}{2536}{1000}\GC{4E2D}{2565}{1000}\GC{4E4B}{258E}{1000}\GC{4E57}{259E}{1000}\GC{4E58}{25A0}{1000}%
\GC{4E5D}{25A6}{1000}\GC{4E8C}{25E5}{1000}\GC{4E92}{25EE}{1000}\GC{4E94}{25F0}{1000}\GC{4EA4}{260B}{1000}%
\GC{4EB7}{262E}{1000}\GC{4EBA}{2633}{1000}\GC{4ECA}{2647}{1000}\GC{4F11}{26AA}{1000}\GC{4F5C}{270E}{1000}%
\GC{4FEE}{27EF}{1000}\GC{5009}{281A}{1000}\GC{5076}{28DD}{1000}\GC{50E6}{29AF}{1000}\GC{50F9}{29D7}{1000}%
\GC{5143}{2A5D}{1000}\GC{5148}{2A65}{1000}\GC{5165}{2A92}{1000}\GC{5168}{F243}{1000}\GC{516B}{2AA0}{1000}%
\GC{516D}{2AA5}{1000}\GC{5178}{2AB3}{1000}\GC{5185}{2AC5}{1000}\GC{51AA}{2AFA}{1000}\GC{51AC}{2AFC}{1000}%
\GC{5206}{2B8D}{1000}\GC{5217}{2BA2}{1000}\GC{526F}{2C28}{1000}\GC{5272}{2C2F}{1000}\GC{529B}{2C78}{1000}%
\GC{529F}{2C7C}{1000}\GC{52DE}{2CD8}{1000}\GC{52F8}{2D05}{1000}\GC{52FE}{2D0C}{1000}\GC{5343}{2D8F}{1000}%
\GC{5366}{2DBA}{1000}\GC{5377}{2DD5}{1000}\GC{539A}{2E04}{1000}\GC{539F}{2E0C}{1000}\GC{53AF}{2E26}{1000}%
\GC{53BB}{2E3D}{1000}\GC{53CA}{F273}{1000}\GC{53CD}{2E58}{1000}\GC{53E4}{2E7B}{1000}\GC{5408}{2EA7}{1000}%
\GC{540C}{2EAB}{1000}\GC{5468}{2F39}{1000}\GC{548C}{2F6A}{1000}\GC{5546}{3080}{1000}\GC{554F}{308C}{1000}%
\GC{5668}{3271}{1000}\GC{56D8}{333D}{1000}\GC{56DB}{3342}{1000}\GC{570D}{3396}{1000}\GC{5713}{339F}{1000}%
\GC{5716}{33A3}{1000}\GC{571F}{33B2}{1000}\GC{5730}{33C6}{1000}\GC{5747}{33E5}{1000}\GC{57C2}{348E}{1000}%
\GC{57CE}{34A0}{1000}\GC{57DF}{34BB}{1000}\GC{5802}{34F8}{1000}\GC{5806}{34FF}{1000}\GC{5897}{35F3}{1000}%
\GC{589E}{35FD}{1000}\GC{58E9}{3684}{1000}\GC{5927}{36E6}{1000}\GC{5929}{36EA}{1000}\GC{5982}{378D}{1000}%
\GC{5B50}{3BEC}{1000}\GC{5B78}{3C2B}{1000}\GC{5B8B}{3C54}{1000}\GC{5B9A}{3C73}{1000}\GC{5BAB}{3C90}{1000}%
\GC{5BB9}{3CB2}{1000}\GC{5BBB}{3CB5}{1000}\GC{5BC4}{3CC5}{1000}\GC{5BDB}{3CF4}{1000}\GC{5BE6}{3D0E}{1000}%
\GC{5C0B}{3D57}{1000}\GC{5C0F}{3D5D}{1000}\GC{5C11}{3D62}{1000}\GC{5C16}{3D68}{1000}\GC{5C6F}{3E00}{1000}%
\GC{5C71}{3E04}{1000}\GC{5CB8}{3E9D}{1000}\GC{5CFB}{3F22}{1000}\GC{5DE5}{411B}{1000}\GC{5DEE}{4127}{1000}%
\GC{5DFB}{4138}{1000}\GC{5E02}{4142}{1000}\GC{5E03}{4143}{1000}\GC{5E72}{41ED}{1000}\GC{5E73}{41EE}{1000}%
\GC{5E74}{41EF}{1000}\GC{5E8F}{4222}{1000}\GC{5EA6}{4248}{1000}\GC{5EAB}{4251}{1000}\GC{5EE3}{42CD}{1000}%
\GC{5EFA}{42FF}{1000}\GC{5F17}{4333}{1000}\GC{5F35}{4373}{1000}\GC{5F79}{43F6}{1000}\GC{5F91}{441A}{1000}%
\GC{5F9E}{442D}{1000}\GC{5FA9}{443E}{1000}\GC{5FAE}{444D}{1000}\GC{606F}{4578}{1000}\GC{6237}{48A2}{1000}%
\GC{6240}{48B4}{1000}\GC{6295}{493E}{1000}\GC{6298}{4942}{1000}\GC{6309}{49DD}{1000}\GC{63A8}{4AD6}{1000}%
\GC{63C6}{4B04}{1000}\GC{63DB}{4B29}{1000}\GC{64B0}{4CA5}{1000}\GC{6536}{4DBB}{1000}\GC{6570}{4E0C}{1000}%
\GC{6575}{4E13}{1000}\GC{6577}{4E18}{1000}\GC{6578}{4E1B}{1000}\GC{6587}{4E35}{1000}\GC{6597}{4E51}{1000}%
\GC{6599}{4E54}{1000}\GC{659C}{4E58}{1000}\GC{65B0}{4E75}{1000}\GC{65B9}{4E88}{1000}\GC{65C5}{4EA0}{1000}%
\GC{65E5}{4EE3}{1000}\GC{6613}{4F2A}{1000}\GC{661F}{4F3A}{1000}\GC{6642}{4F6C}{1000}\GC{66F0}{5085}{1000}%
\GC{66F8}{5091}{1000}\GC{6703}{50A8}{1000}\GC{6714}{50C3}{1000}\GC{671B}{50D3}{1000}\GC{6728}{50EE}{1000}%
\GC{672C}{50F3}{1000}\GC{675F}{5135}{1000}\GC{679D}{5192}{1000}\GC{68AF}{533A}{1000}\GC{6996}{54D4}{1000}%
\GC{6A13}{55C1}{1000}\GC{6AD3}{5717}{1000}\GC{6B21}{57B1}{1000}\GC{6B3D}{57E0}{1000}\GC{6B63}{582D}{1000}%
\GC{6B64}{582F}{1000}\GC{6B78}{5850}{1000}\GC{6BCD}{58E0}{1000}\GC{6C11}{5959}{1000}\GC{6C23}{5976}{1000}%
\GC{6C34}{598F}{1000}\GC{6C42}{599E}{1000}\GC{6C60}{59CC}{1000}\GC{6CB3}{5A47}{1000}\GC{6CBB}{5A53}{1000}%
\GC{6CD5}{5A77}{1000}\GC{6CDB}{5A81}{1000}\GC{6D5A}{5B2F}{1000}\GC{6D6E}{5B4D}{1000}\GC{6D88}{5B6F}{1000}%
\GC{6DF1}{5C24}{1000}\GC{6E05}{5C46}{1000}\GC{6E1B}{5C61}{1000}\GC{6E20}{5C6B}{1000}\GC{6E2C}{5C80}{1000}%
\GC{6EFF}{5DEF}{1000}\GC{6F02}{5DF4}{1000}\GC{6F14}{5E17}{1000}\GC{7121}{61E5}{1000}\GC{71DF}{637B}{1000}%
\GC{7252}{6467}{1000}\GC{7269}{6496}{1000}\GC{7387}{6665}{1000}\GC{73B2}{66A1}{1000}\GC{74B0}{6840}{1000}%
\GC{74CF}{6877}{1000}\GC{750E}{690D}{1000}\GC{751F}{6933}{1000}\GC{7528}{693F}{1000}\GC{7530}{694D}{1000}%
\GC{7532}{694F}{1000}\GC{755D}{698E}{1000}\GC{767C}{6BB3}{1000}\GC{76CA}{6C27}{1000}\GC{76E1}{6C4A}{1000}%
\GC{76EE}{6C62}{1000}\GC{76F4}{6C6C}{1000}\GC{76F8}{6C72}{1000}\GC{77E5}{6DF1}{1000}\GC{77F3}{6E0B}{1000}%
\GC{780C}{6E2B}{1000}\GC{79D1}{712F}{1000}\GC{79DF}{7145}{1000}\GC{79E6}{7152}{1000}\GC{79FB}{7171}{1000}%
\GC{7A0B}{F414}{1000}\GC{7A0E}{7192}{1000}\GC{7A40}{71F1}{1000}\GC{7A4D}{720A}{1000}\GC{7A76}{7256}{1000}%
\GC{7ACB}{7331}{1000}\GC{7AD2}{733E}{1000}\GC{7AE0}{7358}{1000}\GC{7AF9}{738B}{1000}\GC{7B49}{7424}{1000}%
\GC{7BC9}{7527}{1000}\GC{7C73}{76A5}{1000}\GC{7C92}{76E6}{1000}\GC{7C9F}{76FB}{1000}\GC{7CF4}{77B9}{1000}%
\GC{7CF6}{77C0}{1000}\GC{7D00}{77D3}{1000}\GC{7D04}{77DB}{1000}\GC{7D2F}{7835}{1000}\GC{7D42}{7859}{1000}%
\GC{7DAD}{7933}{1000}\GC{7DB4}{7943}{1000}\GC{7DBF}{795B}{1000}\GC{7E23}{7A2E}{1000}\GC{7E2E}{7A48}{1000}%
\GC{7E3D}{7A6A}{1000}\GC{7E8C}{7B15}{1000}\GC{7F4C}{7C0E}{1000}\GC{7F6E}{7C47}{1000}\GC{7FFB}{7D6C}{1000}%
\GC{800C}{7D8C}{1000}\GC{80A1}{7EBB}{1000}\GC{80CE}{7F18}{1000}\GC{81E8}{817C}{1000}\GC{81EA}{817F}{1000}%
\GC{81F3}{818F}{1000}\GC{81FA}{819E}{1000}\GC{820A}{81BC}{1000}\GC{8349}{847D}{1000}\GC{8449}{8695}{1000}%
\GC{84BA}{879E}{1000}\GC{84CD}{87D6}{1000}\GC{8500}{884C}{1000}\GC{8549}{8903}{1000}\GC{8569}{8952}{1000}%
\GC{85DC}{8A71}{1000}\GC{8606}{8ADF}{1000}\GC{8846}{F4D0}{1000}\GC{884C}{8F04}{1000}\GC{884D}{8F05}{1000}%
\GC{8853}{8F0F}{1000}\GC{8863}{8F27}{1000}\GC{8868}{8F2E}{1000}\GC{8870}{8F40}{1000}\GC{88A4}{8FA6}{1000}%
\GC{89E3}{9242}{1000}\GC{8A08}{928F}{1000}\GC{8AB2}{93F7}{1000}\GC{8B8A}{95FA}{1000}\GC{8C61}{9713}{1000}%
\GC{8CA0}{977A}{1000}\GC{8CA8}{9787}{1000}\GC{8CAB}{978D}{1000}\GC{8CB7}{979C}{1000}\GC{8CBB}{97A1}{1000}%
\GC{8CE6}{97E5}{1000}\GC{8D85}{98C3}{1000}\GC{8DB3}{991D}{1000}\GC{8ECD}{9B07}{1000}\GC{8F15}{9B68}{1000}%
\GC{8F38}{9BB0}{1000}\GC{8FD1}{9CBD}{1000}\GC{9000}{9D37}{1000}\GC{901A}{9D7D}{1000}\GC{9020}{9D90}{1000}%
\GC{9023}{9D9C}{1000}\GC{9032}{9DC0}{1000}\GC{903A}{9DD5}{1000}\GC{904B}{9E01}{1000}\GC{9065}{9E4D}{1000}%
\GC{9091}{9ECC}{1000}\GC{90E1}{9F3F}{1000}\GC{90E8}{9F49}{1000}\GC{90F7}{9F64}{1000}\GC{91CD}{A130}{1000}%
\GC{92ED}{A2DF}{1000}\GC{9310}{A319}{1000}\GC{9322}{A33C}{1000}\GC{9577}{A6BC}{1000}\GC{958B}{A6D4}{1000}%
\GC{958F}{A6DB}{1000}\GC{95CA}{A73F}{1000}\GC{964C}{A7E4}{1000}\GC{965F}{A803}{1000}\GC{9663}{A808}{1000}%
\GC{967D}{A836}{1000}\GC{9682}{A83F}{1000}\GC{9685}{A845}{1000}\GC{968D}{A854}{1000}\GC{96E8}{A909}{1000}%
\GC{96EA}{A90F}{1000}\GC{97F6}{AB3A}{1000}\GC{984C}{ABC5}{1000}\GC{984D}{ABC7}{1000}\GC{9918}{AD3F}{1000}%
\GC{9A57}{AF95}{1000}\GC{9AA8}{AFFD}{1000}\GC{9AD8}{B089}{1000}\GC{9EB4}{B717}{1000}\GC{9F4E}{B876}{1000}%
\GC{FF0C}{F64F}{1000}\GC{FF1A}{E678}{1000}%
\GlyphSourceBegin{TCB}{1}{DGWLBH+Jigmo2}{0 -120 1000 880}{880}{-120}{}
\GlyphSourceData{78DA6364606162606464E473710FF771F2D0F6CA4CCFCD37028908FF9061EAB6FA15F4F335EB65FEEE1FED42D70419981819D9454A8D5C0D4D4D51D5333030B63330014D62E0645CF0ABA65BACA7879DEF57CDCF953EA251D3E367B126CD4D9B9FB5307F69F1F2CA95C9DD65F9C929B159A1F901A59E55CE0D36ED5D53AECFBA30EFC482834B77AED8B466D94AD63FEC0B7E88B2CD5A3C6FDBE435ACBF7DAAD97C73BA7F849DCCF9E1D9BD6AE9D198C2B2EEDF2F7CB259B7FE0E60AF0A2B8EF9FEA5FBC0815361AC657FECD9E7D52C2B5F59BDA67A5DEDA686AD8D3B9BF7B4EE6B3FD2E6EB1D3299F5CF911F36A26A3F3C3FB0FFF1FCCE26AAF7C3F30588C52EAAFBC3F325FB1F99CBA22DD35AA6354EAB9F5A3FBD7646F5B4FA49C5DD3515E54525A5452505E5B9E53955ACAD93972C59B464C1E2058BE72C99B578E6E2E94BA72E9EB0A0A7AFA7AF6FD291FC69B5156DED4D35F92DF5DF83802E3A0974D1EF29EC735BE6B4CE6E9ED534B3614613D0ECBADEE29A8AE2CE8AD91D53587FE84D116D85DA5937BD0E6C6741777D4D59494959517941456E754E0D6BDBE4A58B162E5CB868FEC2B90B672D9AB170FA92298B262EE8E985D839BDB60C64674173DDF748989DB38076CE85DA39BD693AAA9D7C00C878ECBA}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin
12 dict begin
begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def
/CMapName /Adobe-Identity-UCS def
/CMapType 2 def
1 begincodespacerange
<0000> <FFFF>
endcodespacerange
1 beginbfchar
<0001> <D878DD55>
endbfchar
endcmap
CMapName currentdict /CMap defineresource pop
end
end}
\GlyphSourceEnd
\GC{2E155}{0001}{1000}%

%% file: style.tex
\usepackage{bookmark}
\definecolor{Ink}{HTML}{182D3E}\definecolor{Sea}{HTML}{185966}\definecolor{Ochre}{HTML}{88471F}\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Mathematical Treatise in Nine Sections (Shushu jiuzhang). Chinese text and English AI translation},pdfsubject={數書九章. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Qin Jiushao (about 1202–1261)},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newcommand{\BookName}{shushu-zh-en-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}PART\hfill PAGE}\par\vskip 6pt\Rule}
\newcommand{\TFill}{\vfil}
\newcommand{\TRow}[3]{\par\TFill\noindent\hbox to\linewidth{\parbox[t]{.2\linewidth}{\raggedright\Go{ch-#1}{\large\strut #2}}\parbox[t]{.68\linewidth}{\raggedright\Go{ch-#1}{\large\strut #3\strut}}\hfill{\sffamily\bfseries\Go{ch-#1}{\PageFor{ch-#1}}}}\par\TFill\Rule}
\newcommand{\ARow}[2]{\par\TFill\noindent\hbox to\linewidth{\hskip .2\linewidth\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\TFill\Rule}
\newcommand{\PRow}[3]{\par\vskip 2.2pt\noindent\hbox to\linewidth{\hskip.2\linewidth\parbox[t]{.17\linewidth}{\raggedright\Go{pr-#1}{\strut#2}}\parbox[t]{.55\linewidth}{\raggedright\Go{pr-#1}{\strut#3\strut}}\hfill{\sffamily\small\Go{pr-#1}{\PageFor{pr-#1}}}}\par}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\thepage}\par}
\newmarks\PlaceMarks \newmarks\ChapterMarks
\newcommand{\ReadHeader}{\begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Nine Sections}\quad\firstmarks\ChapterMarks\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}\quad\Go{faults}{Faults}}\kern4pt\Rule}\endgroup}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead\def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Nine Sections}\quad\textcolor{Ink}{Editorial appendix}\hfil\Go{list}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{measures}{Measures}\quad\Go{edition}{Edition}\quad\Go{faults}{Faults}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\ZhSize}{\fontsize{12}{19.5}\selectfont\lineskiplimit=1pt \lineskip=4pt\relax}
\newcommand{\zhsmall}{\fontsize{10.3}{19.5}\selectfont\color{black!75}\NoteGroup}
\newcommand{\EnSize}{\fontsize{10.4}{13.6}\selectfont}
\newcommand{\UnitNo}[2]{\leavevmode\AtKey{u-#1}\llap{\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 8pt}}
\newcommand{\Chapter}[5]{\clearpage\marks\ChapterMarks{\unexpanded{#5}}{\noindent\Drop{ch-#1}{1}{#4}{\fontsize{21}{27}\selectfont\color{Ink}\textbf{#2}\par}\nobreak\vskip 3pt\noindent{\LARGE\color{Ink}\raggedright #3\par}}\nobreak\vskip 7pt\Rule\nobreak\vskip 9pt\relax}
\newcommand{\UnitMark}[2]{}
\newcommand{\Unit}[4]{\par\addvspace{15pt plus 4pt minus 2pt}\Needspace{5\baselineskip}\noindent\UnitNo{#1}{#2}{\ZhSize\ignorespaces #3\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #4\par}}
\newcommand{\UnitHead}[4]{\par\addvspace{20pt plus 4pt minus 2pt}\Needspace{8\baselineskip}\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}
\newcommand{\UnitEnd}[4]{\par\nobreak\vskip 16pt plus 4pt minus 4pt\noindent\UnitNo{#1}{#2}\ProblemMark\gdef\ProblemMark{}{\color{Ink}\fontsize{13}{19}\selectfont\hyphenpenalty=10000 \textbf{#3}\quad{\large\itshape #4}\par}\nobreak}
\newcommand{\UnitCont}[2]{\par\addvspace{9pt plus 3pt}\Needspace{4\baselineskip}\noindent{\ZhSize\ignorespaces #1\par}\nobreak\vskip 4pt\noindent{\EnSize\ignorespaces #2\par}}
\newcommand{\UnitTag}[2]{\par\addvspace{13pt plus 4pt minus 2pt}\Needspace{4\baselineskip}\gdef\BoardTag{\UnitNo{#1}{#2}}}
\newcommand{\BoardTag}{}
\newcommand{\Problem}[2]{\gdef\ProblemMark{\Drop{pr-#1}{2}{#2}}}\newcommand{\ProblemMark}{}
\newcommand{\Diagram}[2]{\par\nobreak\vskip 9pt plus 2pt\noindent\hbox to\linewidth{\hfil #1\hfil}\par\nobreak\vskip 5pt{\centering\small\interlinepenalty10000\leavevmode\color{Ink}#2\par}\vskip 4pt plus 2pt}
\newcommand{\Pinyin}[2]{\mbox{\pdfliteral direct{/Span<</ActualText<#1>>>BDC}#2\pdfliteral direct{EMC}}}
\newcommand{\GlossHead}[1]{\par\addvspace{15pt}\Needspace{8\baselineskip}\noindent{\large\color{Ink}#1}\par\nobreak\vskip 5pt\Rule\nobreak\vskip 5pt}
\newcommand{\GlossSep}{\hskip .5em plus .1em}
\newcommand{\TermRow}[7]{\par\Needspace{3\baselineskip}\noindent\hbox to\linewidth{%
 \parbox[t]{.27\linewidth}{\raggedright\strut{\fontsize{12.6}{17.5}\selectfont\color{Ink}\textbf{#2}}\par\vskip 1pt{\small\itshape #3}\strut}\hfil
 \parbox[t]{.42\linewidth}{\raggedright\strut #4\ifx\relax#5\relax\else\par\vskip 1pt{\small\color{black!75}#5}\fi\strut}\hfil
 \parbox[t]{.27\linewidth}{\raggedright\strut{\small #6}\par\vskip 1pt{\footnotesize\color{black!75}#7}\strut}}\par\nobreak\vskip 3pt\Rule\vskip 4pt}
\newcommand{\SlipLine}[4]{\par\vskip1.2pt\noindent\hbox to\linewidth{\parbox[t]{.075\linewidth}{\raggedright\strut #1}\hfil\parbox[t]{.255\linewidth}{\raggedright\strut #2\strut}\hfil\parbox[t]{.235\linewidth}{\raggedright\strut #3\strut}\hfil\parbox[t]{.405\linewidth}{\raggedright\strut #4\strut}}}

\newcount\RodPlace \newdimen\RodU \RodU=.21em
\newcommand{\RodStroke}[4]{\hbox to 0pt{\kern#1\vrule width #3 height\dimexpr#2+#4\relax depth-#2\hss}}
\newcommand{\RodUp}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodA1\or\RodA2\or\RodA3\or\RodA4\or\RodA5\or\RodB1\or\RodB2\or\RodB3\or\RodB4\fi\hss}}
\newcommand{\RodA}[1]{\hbox to\dimexpr#1\RodU-.6\RodU\relax{\RodLoop{#1}{0}{0pt}{5.4\RodU}}}
\newcommand{\RodB}[1]{\hbox to 3.6\RodU{\RodStroke{0pt}{4.95\RodU}{3.6\RodU}{.45\RodU}\kern\dimexpr1.8\RodU-.5\dimexpr#1\RodU-.6\RodU\relax\relax\RodLoop{#1}{0}{0pt}{4.95\RodU}}}
\newcommand{\RodLoop}[4]{\ifnum#2<#1\relax\RodStroke{\dimexpr#2\RodU\relax}{#3}{.42\RodU}{#4}\expandafter\RodLoop\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}{#3}{#4}\fi}
\newcommand{\RodFlat}[1]{\hbox to 6\RodU{\hss\ifcase#1\relax\hskip 4\RodU\or\RodC1\or\RodC2\or\RodC3\or\RodC4\or\RodC5\or\RodD1\or\RodD2\or\RodD3\or\RodD4\fi\hss}}
\newcommand{\RodC}[1]{\hbox to 5\RodU{\RodPile{#1}{0}}}
\newcommand{\RodD}[1]{\hbox to 5\RodU{\RodStroke{2.29\RodU}{\dimexpr#1\RodU-.58\RodU\relax}{.42\RodU}{\dimexpr5.98\RodU-#1\RodU\relax}\RodPile{#1}{0}}}
\newcommand{\RodPile}[2]{\ifnum#2<#1\relax\RodStroke{0pt}{\dimexpr#2\RodU\relax}{5\RodU}{.42\RodU}\expandafter\RodPile\expandafter{\number#1\expandafter}\expandafter{\number\numexpr#2+1\relax}\fi}
\makeatletter
\newcommand{\Rods}[1]{\mbox{\RodPlace=0\relax\@tfor\Rod@d:=#1\do{\advance\RodPlace1\relax}\@tfor\Rod@d:=#1\do{\advance\RodPlace-1\relax\ifodd\RodPlace\RodFlat{\Rod@d}\else\RodUp{\Rod@d}\fi}}}
\makeatother
\newdimen\TU \TU=1.4pt
\makeatletter
\newcommand{\RodBar}[4]{\rlap{\kern#1\TU\raise#2\TU\hbox{\vrule\@width#3\TU\@height#4\TU}}}
\newcommand{\RodForm}[3]{\setbox0\hbox to#2\TU{\vrule\@width\z@\@height5.4\TU\relax#3\hss}\immediate\pdfxform0 \expandafter\xdef\csname rod@#1\endcsname{\noexpand\pdfrefxform\the\pdflastxform\space}\expandafter\gdef\csname rodw@#1\endcsname{#2}}
\newcommand{\RodDigit}[3]{\RodForm{#1}{#2}{#3}}
\edef\RodScale{\strip@pt\dimexpr.99626\TU\relax}
\RodForm{0}{3.4}{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .42 w 3.19 2.7 m 3.19 3.523 2.523 4.19 1.7 4.19 c .877 4.19 .21 3.523 .21 2.7 c .21 1.877 .877 1.21 1.7 1.21 c 2.523 1.21 3.19 1.877 3.19 2.7 c S Q}}
\RodDigit{u1}{0.44}{\RodBar{0}{0}{0.44}{5.4}}
\RodDigit{f1}{4.3}{\RodBar{0}{2.48}{4.3}{0.44}}
\RodDigit{u2}{1.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}}
\RodDigit{f2}{4.3}{\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}}
\RodDigit{u3}{2.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}}
\RodDigit{f3}{4.3}{\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}}
\RodDigit{u4}{3.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}}
\RodDigit{f4}{4.3}{\RodBar{0}{0.98}{4.3}{0.44}\RodBar{0}{1.98}{4.3}{0.44}\RodBar{0}{2.98}{4.3}{0.44}\RodBar{0}{3.98}{4.3}{0.44}}
\RodDigit{u5}{4.44}{\RodBar{0}{0}{0.44}{5.4}\RodBar{1}{0}{0.44}{5.4}\RodBar{2}{0}{0.44}{5.4}\RodBar{3}{0}{0.44}{5.4}\RodBar{4}{0}{0.44}{5.4}}
\RodDigit{f5}{4.3}{\RodBar{0}{0.48}{4.3}{0.44}\RodBar{0}{1.48}{4.3}{0.44}\RodBar{0}{2.48}{4.3}{0.44}\RodBar{0}{3.48}{4.3}{0.44}\RodBar{0}{4.48}{4.3}{0.44}}
\RodDigit{u6}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{1.48}{0}{0.44}{4.96}}
\RodDigit{f6}{4.3}{\RodBar{1.93}{0.44}{0.44}{4.96}\RodBar{0}{0}{4.3}{0.44}}
\RodDigit{u7}{3.4}{\RodBar{0}{4.96}{3.4}{0.44}\RodBar{0.98}{0}{0.44}{4.96}\RodBar{1.98}{0}{0.44}{4.96}}
\RodDigit{f7}{4.3}{\RodBar{1.93}{1.44}{0.44}{3.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}}
\RodDigit{u8}{3.64}{\RodBar{0}{4.96}{3.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}}
\RodDigit{f8}{4.3}{\RodBar{1.93}{2.44}{0.44}{2.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}}
\RodDigit{u9}{4.64}{\RodBar{0}{4.96}{4.64}{0.44}\RodBar{0.6}{0}{0.44}{4.96}\RodBar{1.6}{0}{0.44}{4.96}\RodBar{2.6}{0}{0.44}{4.96}\RodBar{3.6}{0}{0.44}{4.96}}
\RodDigit{f9}{4.3}{\RodBar{1.93}{3.44}{0.44}{1.96}\RodBar{0}{0}{4.3}{0.44}\RodBar{0}{1}{4.3}{0.44}\RodBar{0}{2}{4.3}{0.44}\RodBar{0}{3}{4.3}{0.44}}
\newif\ifTianNeg \newcount\TianN \newcount\TianI \newcount\TianL \newdimen\TianA \newdimen\TianB
\def\TianCutY#1元#2\TianStop{\def\TianNum{#1}\let\TianSide\@empty\ifx\TianStop#2\TianStop\TianCutT#1太\TianStop\else\def\TianSide{元}\def\TianHex{5143}\fi}
\def\TianCutT#1太#2\TianStop{\ifx\TianStop#2\TianStop\else\def\TianNum{#1}\def\TianSide{太}\def\TianHex{592A}\fi}
\def\TianPoint#1.#2.#3\TianStop{\def\TianWhole{#1}\def\TianPart{#2}}
\newcommand{\TianEach}[2]{\expandafter\@tfor\expandafter\TianD\expandafter:\expandafter=#1\do{#2}}
\newcommand{\TianStroke}[1]{\rlap{\pdfliteral{q \RodScale\space 0 0 \RodScale\space 0 0 cm .5 w 1 J \strip@pt\dimexpr#1pt*5/12-1.2pt\relax\space 4.4 m \strip@pt\dimexpr#1pt+2.2pt\relax\space -.9 l S Q}}}
\newcommand{\TianPut}[1]{\advance\TianI1 \ifnum\TianD=0 \def\TianKey{0}\else\edef\TianKey{#1\TianD}\fi
 \ifTianNeg\ifnum\TianI=\TianL\TianStroke{\csname rodw@\TianKey\endcsname}\fi\fi\csname rod@\TianKey\endcsname\kern1.5\TU}
\def\TianRow#1{\TianNegfalse\@ifnextchar-{\TianNegtrue\TianRowB}{\TianRowB-}#1\TianStop}
\def\TianRowB-#1\TianStop{\TianCutY#1元\TianStop\expandafter\TianPoint\TianNum..\TianStop
 \TianN=0 \TianI=0 \TianL=0 \TianEach\TianWhole{\advance\TianN1 \advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}\TianEach\TianPart{\advance\TianI1 \ifnum\TianD>0 \TianL=\TianI\fi}%
 \setbox0\hbox{\TianI=0 \TianEach\TianWhole{\advance\TianN-1 \ifodd\TianN\TianPut f\else\TianPut u\fi}%
  \ifx\TianPart\@empty\else\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU \TianN=\ifnum\TianWhole=0 1 \else0 \fi\TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\fi\unkern}}
\def\TianRows#1;{\ifx;#1;\else\TianDo{#1}\expandafter\TianRows\fi}
\newcommand{\TianMarkBox}{\ifx\TianSide\@empty\else\kern1.2\TU\raise1.7\TU\hbox{\fontsize{6.4}{7}\selectfont\TianSide}\fi}
\newcommand{\TianMeasure}[1]{\TianRow{#1}\dimen0=.5\wd0 \ifdim\dimen0>\TianA\TianA=\dimen0 \fi\setbox2\hbox{\TianMarkBox}\advance\dimen0\wd2 \ifdim\dimen0>\TianB\TianB=\dimen0 \fi
 \ifx\TianCopy\@empty\else\edef\TianCopy{\TianCopy003B0020}\fi\ifTianNeg\edef\TianCopy{\TianCopy2212}\fi
 \TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\ifx\TianPart\@empty\else\edef\TianCopy{\TianCopy002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}\fi\ifx\TianSide\@empty\else\edef\TianCopy{\TianCopy\TianHex}\fi}
\newcommand{\TianSet}[1]{\TianRow{#1}\hbox to\dimexpr\TianA+\TianB\relax{\kern\dimexpr\TianA-.5\wd0\relax\box0 \TianMarkBox\hss}}
\newcommand{\Tian}[1]{\leavevmode\begingroup\TianA=\z@\TianB=\z@\let\TianCopy\@empty\let\TianDo\TianMeasure\TianRows#1;;%
 \setbox4\vbox{\baselineskip\z@skip\lineskiplimit\maxdimen\lineskip2.4\TU\let\TianDo\TianSet\TianRows#1;;}%
 \hskip.22em plus .08em\relax\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\raise1.6pt\hbox{\(\vcenter{\box4}\)}\pdfliteral direct{EMC}\endgroup\hskip.22em plus .08em\relax}
\makeatother
\newdimen\BoardLab \BoardLab=86pt \newcount\BoardNo
\makeatletter
\newcommand{\RodInt}[1]{\TianRow{#1}\ifx\TianPart\@empty\else\TianRow{\TianSign\TianWhole}\fi\edef\TianCopy{}\TianEach\TianWhole{\edef\TianCopy{\TianCopy003\TianD}}\RodSpan}
\newcommand{\RodSpan}{\pdfliteral direct{/Span<</ActualText<FEFF\TianCopy>>>BDC}\rlap{\pdfliteral direct{3 Tr}.\pdfliteral direct{0 Tr}}\box0 \pdfliteral direct{EMC}}
\newcommand{\RodFrac}[1]{\def\TianPart{#1}\TianNegfalse\TianI=0 \TianL=0 \edef\TianCopy{002E}\TianEach\TianPart{\edef\TianCopy{\TianCopy003\TianD}}%
 \setbox0\hbox{\kern1.1\TU\raise.3\TU\hbox{\vrule\@width.7\TU\@height.7\TU}\kern1.1\TU\TianN=0 \TianEach\TianPart{\ifodd\TianN\TianPut u\else\TianPut f\fi\advance\TianN1 }\unkern}\RodSpan}
\newcommand{\BoardZh}[1]{{\fontsize{8.6}{11}\selectfont\color{black!70}#1}}
\newcommand{\BoardEn}[1]{{\fontsize{8.2}{9.8}\selectfont\setbox0\hbox{#1}\ifdim\wd0>\BoardLab\parbox[t]{\BoardLab}{\raggedright\hangindent=6pt #1\strut}\else\box0\fi}}
\newcommand{\BoardStrut}{\vrule\@width\z@\@height9.2pt\@depth3.6pt\relax}
\newcommand{\Frame}[4]{
 \hbox{\setbox4\hbox{\vtop{\offinterlineskip{\color{Hairline}\hrule}\vskip2pt\halign{#1\cr#2}\vskip2pt{\color{Hairline}\hrule}}}\BoardSidefalse
 \if\relax\detokenize{#4}\relax\box4 \else\ifdim\wd4>.44\linewidth\ifdim\wd4<.72\linewidth\BoardSidetrue\fi\fi
 \ifBoardSide\dimen8=\dimexpr\linewidth-\wd4-14pt\relax\box4\hskip14pt\vtop{\hrule\@height\z@\vskip3pt\hbox{\parbox[t]{\dimen8}{\BoardTextSize\strut #4\strut}}}%
 \else\vtop{\offinterlineskip\box4\vskip4pt\hbox{\parbox[t]{#3}{\BoardTextSize #4}}}\fi\fi}}
\newcommand{\FrameTwo}[6]{\hbox{\vtop{\offinterlineskip{\color{Hairline}\hrule}\vskip2pt\halign{#3\cr#4}\vskip2pt{\color{Hairline}\hrule}\vskip2pt\halign{#1\cr#2}\vskip2pt{\color{Hairline}\hrule}%
 \if\relax\detokenize{#6}\relax\else\vskip4pt\hbox{\parbox[t]{#5}{\BoardTextSize #6}}\fi}}}
\newif\ifBoardSide\newcommand{\BoardTextSize}{\BoardTextSkip\fontsize{8.6}{11.4}\selectfont\raggedright}
\newcommand{\BoardTextSkip}{\lineskip1pt\lineskiplimit\z@}
\newcommand{\Board}[3]{\par\nobreak\vskip7pt plus 2pt\begingroup\global\advance\BoardNo1 \small\raggedright\lineskip9pt\lineskiplimit9pt\baselineskip\z@skip\hyphenpenalty10000
 \if\relax\detokenize{#1}\relax\else\noindent\BoardTag\gdef\BoardTag{}{\color{Ink}\normalsize#1}\par\nobreak\fi\noindent\BoardTag\gdef\BoardTag{}#2\par\if\relax\detokenize{#3}\relax\else\nobreak\vskip4pt{\baselineskip11.4pt\lineskip1pt\noindent\fontsize{8.8}{11.4}\selectfont\color{black!75}#3\par}\fi\endgroup\vskip3pt plus 2pt}
\newcommand{\BoardFit}[1]{\setbox6\hbox{#1}\ifdim\wd6>\linewidth\typeout{BOARD \the\BoardNo\space wide \the\wd6\space of \the\linewidth}\resizebox{\linewidth}{!}{\box6}\else\box6 \fi\hskip18pt plus 4pt minus 4pt\relax}
\gdef\BoardAt#1#2#3{\expandafter\gdef\csname bp@#1\endcsname{\dimexpr#2sp\relax}\expandafter\gdef\csname bq@#1\endcsname{\dimexpr#3sp\relax}}
\newcommand{\BoardMark}[1]{\pdfsavepos\edef\BoardKey{\the\BoardNo-#1}\expandafter\BoardWrite\expandafter{\BoardKey}}
\newcommand{\BoardWrite}[1]{\write\@auxout{\string\BoardAt{#1}{\the\pdflastxpos}{\the\pdflastypos}}}
\newcommand{\BoardPt}[1]{\strip@pt\dimexpr.99626\dimexpr#1\relax\relax\space}
\newcommand{\BoardX}[1]{\csname bp@\the\BoardNo-#1\endcsname}\newcommand{\BoardY}[1]{\csname bq@\the\BoardNo-#1\endcsname}
\newcommand{\BoardKnown}[2]{\@ifundefined{bp@\the\BoardNo-#1}{\@gobble}{\@ifundefined{bp@\the\BoardNo-#2}{\@gobble}{\@firstofone}}}
\newcommand{\BoardLine}[3]{\BoardKnown{#1}{#2}{\rlap{\pdfliteral{q .45 w .53 .28 .12 RG \BoardPt{\BoardX{#1}-\BoardX{#3}}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}m \BoardPt{\BoardX{#2}-\BoardX{#3}}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l S Q}}}}
\newcommand{\BoardBend}[3]{\BoardKnown{#1}{#2}{\dimen0=\dimexpr\BoardX{#1}-\BoardX{#3}\relax\dimen2=\dimexpr\BoardX{#2}-\BoardX{#3}\relax\ifdim\dimen0<\dimen2\dimen4=\dimen0\else\dimen4=\dimen2\fi\advance\dimen4-5pt
 \rlap{\pdfliteral{q .45 w .53 .28 .12 RG \BoardPt{\dimen0-1pt}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}m \BoardPt{\dimen4}\BoardPt{\BoardY{#1}-\BoardY{#3}+3pt}l \BoardPt{\dimen4}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l \BoardPt{\dimen2-1pt}\BoardPt{\BoardY{#2}-\BoardY{#3}+3pt}l S Q}}}}
\def\TianRow#1{\TianNegfalse\let\TianSign\@empty\@ifnextchar-{\TianNegtrue\def\TianSign{-}\TianRowB}{\TianRowB-}#1\TianStop}
\makeatother

\newbox\SlipBox
\newcommand{\SlipItem}[2]{\par\noindent\hangindent=3.1em\hangafter1\hbox to3.1em{#1\hfil}#2\par}
\newenvironment{SlipList}{\setbox\SlipBox\vbox\bgroup\hsize=.482\linewidth\linewidth=\hsize\columnwidth=\hsize\fontsize{7.6}{9.6}\selectfont\parskip=0pt\parindent=0pt\raggedright\hyphenpenalty=300\rightskip=0pt plus 4em\tolerance=9999\emergencystretch=9em}{\egroup\SlipPages}
\newdimen\SlipHeight
\newcommand{\SlipPages}{\par\splittopskip=7pt\splitmaxdepth=3pt\vbadness=10000
\loop\ifdim\ht\SlipBox>1pt
  \SlipHeight=\pagegoal\advance\SlipHeight by-\pagetotal\ifdim\pagegoal=\maxdimen\SlipHeight=\textheight\fi\advance\SlipHeight by-6pt
  \dimen0=.5\ht\SlipBox\advance\dimen0 by12pt\ifdim\dimen0<\SlipHeight\SlipHeight=\dimen0\fi
  \setbox2=\vsplit\SlipBox to\SlipHeight\setbox4=\vsplit\SlipBox to\SlipHeight
  \noindent\hbox to\linewidth{\vtop to\SlipHeight{\hrule height0pt\kern0pt\unvbox2\vfil}\hfil\vtop to\SlipHeight{\hrule height0pt\kern0pt\unvbox4\vfil}}\par
  \ifdim\ht\SlipBox>1pt\clearpage\fi
\repeat}

%% file: cover.tex
\Drop{cover}{0}{Mathematical Treatise in Nine Sections}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1247}\par
\vspace*{15mm}
\noindent{\Large\color{Ink}\raggedright Qin Jiushao (about 1202--1261)\par}
\vskip 7mm
\noindent{\fontsize{29}{35}\selectfont\color{Ink}\raggedright\hyphenpenalty=10000 Mathematical Treatise in Nine Sections\par}
\vskip 6mm
\noindent{\fontsize{27}{34}\selectfont\color{Ink}\textbf{數書九章}\quad{\Large\itshape Shushu jiuzhang}\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large\raggedright Simultaneous congruences by the Great Extension method, equations of higher degree solved numerically, areas, surveying, taxes, money, building, armies, and trade: 81 problems.\par}
\vskip 14mm
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule\vskip 13pt
\noindent\Go{ch-1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont Chinese text and English translation}\kern 5pt\hbox{\large\color{Ink}The whole work, passage by passage}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{ch-1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule
\vskip 14mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt\large\raggedright\Go{list}{All parts of the work}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt\large\raggedright
\Go{glossary}{Chinese--English Glossary}\par\smallskip
\Go{measures}{Measures and Numbers}\par\smallskip
\Go{voice}{Older English and Ours}\par\smallskip
\Go{edition}{Text, Sources, and Credits}\par\smallskip
\Go{faults}{Faults of the Print}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.93\linewidth}\raggedright\small The Chinese is set in traditional characters with modern punctuation; the old commentaries are in smaller print. The translation gives them in square brackets with their author. The numbers in the margin are those of the edition's data files.\par\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

%% file: contents.tex
\let\TFill\relax
\Drop{list}{0}{Contents}
\Banner{CONTENTS}{Mathematical Treatise in Nine Sections}
\THead
\TRow{1}{數書九章}{Abstract of the Siku Editors and Preface}
\TRow{2}{卷一上}{Volume 1, Part 1. The Great Extension (\emph{dayan})}
\PRow{1}{蓍卦發㣲}{Uncovering the Subtleties of Yarrow-Stalk Hexagrams}
\PRow{2}{古厯會積}{Accumulated Time for a Coincidence in the Old Calendar}
\PRow{3}{推庫額錢}{Reckoning the Treasuries' Cash Quota}
\PRow{4}{分糶推原}{Reckoning Back from Separate Grain Sales}
\TRow{3}{卷一下}{Volume 1, Part 2. The Great Extension (\emph{dayan})}
\PRow{5}{積足尋原}{Finding the Original Dimensions for an Exact Fit}
\PRow{6}{推計土功}{Reckoning Earthwork}
\PRow{7}{餘米推數}{Working Out the Amount from the Rice Left Over}
\PRow{8}{程行計地}{Travel at Set Rates: Reckoning Distance}
\PRow{9}{程行相及}{Travel at Set Rates: Catching Up}
\TRow{4}{卷二上}{Volume 2, Part 1. Heaven's Seasons (\emph{tianshi})}
\PRow{10}{推氣治厯}{Reckoning Qi to Set the Calendar}
\PRow{11}{治厯推閏}{Setting the Calendar: Reckoning Intercalation}
\PRow{12}{治厯演紀}{Setting the Calendar: Deriving the Cycle}
\PRow{13}{綴術推星}{Reckoning a Planet by the Threaded Method}
\TRow{5}{卷二下}{Volume 2, Part 2. Heaven's Seasons (\emph{tianshi})}
\PRow{14}{揆日究微}{Measuring the Sun and Probing the Fine Details}
\PRow{15}{天池測雨}{Measuring Rain with a Heavenly Pool}
\PRow{16}{竹器驗雪}{Measuring Snow with a Bamboo Vessel}
\PRow{17}{圓罌測雨}{Measuring Rain with a Round Jar}
\PRow{18}{峻積驗雪}{Measuring Snow from a Deposit on a Steep Slope}
\TRow{6}{卷三上}{Volume 3, Part 1. Farmland (\emph{tianyu})}
\PRow{19}{古池推元}{Finding the Original Dimensions of an Old Pool}
\PRow{20}{尖田求積}{Finding the Area of a Pointed Field}
\PRow{21}{三斜求積}{Finding the Area from Three Oblique Sides}
\PRow{22}{斜蕩求積}{Finding the Area of an Oblique Marsh}
\PRow{23}{計地容民}{Reckoning the Land and the People It Can Hold}
\PRow{24}{蕉田求積}{Finding the Area of a Banana-Leaf Field}
\PRow{25}{漂田堆積}{Adding Up the Area of a Washed-Away Field}
\TRow{7}{卷三下}{Volume 3, Part 2. Farmland (\emph{tianyu})}
\PRow{26}{環田三積}{The Ring Field: Three Areas}
\PRow{27}{均分梯田}{Dividing a Ladder-Shaped Field Equally}
\TRow{8}{卷四上}{Volume 4, Part 1. Surveying (\emph{cewang})}
\PRow{28}{望山高逺}{Finding the Height and Distance of a Mountain by Sighting}
\PRow{29}{臨臺測水}{Surveying Water from a Platform}
\PRow{30}{陟岸測水}{Climbing the Bank to Survey Water}
\PRow{31}{表望方城}{Surveying a Square City with Sighting Poles}
\PRow{32}{遥度城}{Measuring a City from Afar}
\TRow{9}{卷四下}{Volume 4, Part 2. Surveying (\emph{cewang})}
\PRow{33}{望敵圓營}{Sighting a Circular Enemy Camp}
\PRow{34}{望知敵衆}{Finding the Enemy's Numbers by Sighting}
\PRow{35}{望敵逺近}{Finding the Enemy's Distance by Sighting}
\PRow{36}{表望浮圖}{Surveying a Pagoda with a Sighting Pole}
\TRow{10}{卷五上}{Volume 5, Part 1. Taxes and Labor Service (\emph{fuyi})}
\PRow{37}{復邑修賦}{Restoring a County and Revising Its Taxes}
\PRow{38}{圍田租畝}{Rent and Area of Polder Fields}
\TRow{11}{卷五下}{Volume 5, Part 2. Taxes and Labor Service (\emph{fuyi})}
\PRow{39}{户税移割}{Transferring Household Taxes}
\PRow{40}{均科綿税}{Apportioning the Silk Floss Tax}
\PRow{41}{均定勸分}{Apportioning Contributions Sought for Relief}
\PRow{42}{均定合解}{Apportioning the Remittances Due [Siku editors: The original has no title for this question; we have now added one.]}
\PRow{43}{寛減屯租}{Reducing Garrison-Farm Rent}
\PRow{44}{户税均寛}{Equal Relief on Household Taxes}
\PRow{45}{米榖粒分}{Apportioning Rice and Unhusked Grain by Kernel Count}
\TRow{12}{卷六上}{Volume 6, Part 1. Money and Grain (\emph{qiangu})}
\PRow{46}{課糴}{Assessing Grain Purchases}
\PRow{47}{折解輕齎}{Commuting Remittances to Lighten the Load}
\TRow{13}{卷六下}{Volume 6, Part 2. Money and Grain (\emph{qiangu})}
\PRow{48}{僦直推原}{Working Back to the Original Rent}
\PRow{49}{推求本息}{Finding Principal and Interest}
\PRow{50}{易牒知原}{Exchanging Vouchers to Know the Original [Siku editors: In the old edition this problem had no title. We have now added it.]}
\PRow{51}{粟米交易}{Grain Exchanges [Siku editors: This question has no title in the old edition; we have now added one.]}
\PRow{52}{計米易麴}{Reckoning Rice to Exchange for Starter [Siku editors: This question has no title in the old edition; we have now added one.]}
\PRow{53}{𮅕囘運費}{Reckoning the Freight to Be Recovered}
\PRow{54}{三合均價}{A Common Price for Three Kinds Combined [Siku editors: This question has no title in the old edition; we have now added one.]}
\TRow{14}{卷七上}{Volume 7, Part 1. Construction (\emph{yingjian})}
\PRow{55}{計作清臺}{Reckoning the Construction of an Observatory}
\PRow{56}{堂隍程築}{Work Quota for Ramming a Hall Foundation}
\PRow{57}{砌甎計積}{Reckoning Area and Volume for Brick Paving}
\TRow{15}{卷七下}{Volume 7, Part 2. Construction (\emph{yingjian})}
\PRow{58}{計定城築}{Reckoning the Construction of a City Wall}
\PRow{59}{樓櫓功料}{Labor and Materials for Watchtowers}
\PRow{60}{計造石壩}{Reckoning for Building a Stone Dam}
\PRow{61}{築埂均功}{Apportioning the Work of Building an Embankment}
\PRow{62}{計浚河渠}{Reckoning for Dredging a Canal}
\PRow{63}{圍田先計}{Preliminary Reckoning for Enclosing Fields}
\TRow{16}{卷八上}{Volume 8, Part 1. Military Affairs (\emph{junlü})}
\PRow{64}{計立方營}{Calculating the Layout of a Square Camp}
\PRow{65}{方變鋭陣}{Changing a Square Formation into a Wedge}
\PRow{66}{圓營敷布}{Laying Out a Circular Camp}
\PRow{67}{計布圓陣}{Calculating the Layout of a Circular Formation}
\TRow{17}{卷八下}{Volume 8, Part 2. Military Affairs (\emph{junlü})}
\PRow{68}{軍器功程}{Work Quotas for Arms}
\PRow{69}{計造軍衣}{Reckoning the Materials for Army Clothing}
\PRow{70}{先計軍程}{Reckoning the Army's March in Advance}
\PRow{71}{移運均勞}{Equalizing the Labor of Transport (Apportion the levy equitably by commandery, county, and township)}
\PRow{72}{均敷徑役}{Apportioning Route Duty Evenly}
\TRow{18}{卷九上}{Volume 9, Part 1. Market Exchange (\emph{shiyi})}
\PRow{73}{積木計餘}{Counting the Logs Left in a Stack}
\PRow{74}{竹圍蘆束}{Bamboo Girths and Reed Bundles}
\PRow{75}{寄倉知總}{Finding the Total in Temporary Storage [Siku editors: This question had no title in the old edition. We have now added one.]}
\PRow{76}{方圓同積}{Equal Volumes, Square and Round [Siku editors: This question had no title in the old edition. We have now added one.]}
\TRow{19}{卷九下}{Volume 9, Part 2. Market Exchange (\emph{shiyi})}
\PRow{77}{推求典本}{Finding the Principal of a Pawn Loan}
\PRow{78}{推知糴數}{Finding How Much Rice Was Bought}
\PRow{79}{累收庫本}{Collecting the Treasury Principal in Installments}
\PRow{80}{均貨推本}{Apportioning the Goods and Working Back to the Principal}
\PRow{81}{推求物價}{Working Out the Prices of Goods}
\ARow{glossary}{Chinese--English Glossary}
\ARow{measures}{Measures and Numbers}
\ARow{voice}{Older English and Ours}
\ARow{edition}{Text, Sources, and Credits}
\ARow{faults}{Faults of the Print}
\ContentsFoot\clearpage

%% file: text.tex
\Chapter{1}{數書九章}{Abstract of the Siku Editors and Preface}{Abstract of the Siku Editors and Preface}{Abstract of the Siku Editors and Preface}
\UnitHead{shushu-001.1}{1.1}{欽定四庫全書 子部六}{Imperially Commissioned Complete Library of the Four Treasuries. Masters Division 6}
\Unit{shushu-001.2}{1.2}{數學九章 天文算法類二{\zhsmall 算書之屬}提要}{Mathematical Treatise in Nine Sections. Astronomy and Calculation, Category 2 [Siku editors: Books on Calculation]. Abstract}
\Unit{shushu-001.3}{1.3}{{\zhsmall 臣}等謹案：《數學九章》十八卷，宋秦九韶撰。九韶始末未詳，惟據原序自稱其籍曰魯郡；然序題淳祐七年，魯郡已久入於元，九韶葢述其祖貫，未詳實為何許人也。是書分為九類：一曰大衍，以奇零求總數，為九類之綱；二曰天時，以步氣朔、晷影及五星伏見；三曰田域，以推方圓羃積；四曰測望，以推髙深廣逺；五曰賦役，以均租稅力役；六曰錢榖，以權輕重出入；七曰營建，以度土功；八曰軍旅，以定行陣；九曰市易，以治交易。雖以「九章」為名，而與古《九章》門目迥别，葢古法設其術，九韶則别其用耳。}{Your servants respectfully note: \emph{Mathematical Treatise in Nine Sections}, in 18 juan, was written by Qin Jiushao of the Song dynasty. The details of Jiushao's life are unknown. We know only that in his original preface he gave his registered place of origin as Lu commandery. Yet the preface is dated the seventh year of Chunyou, by which time Lu commandery had long since come under Yuan rule, so Jiushao was probably stating his ancestral home, and we do not know where he actually came from. The book is divided into nine categories. First is the Great Extension, which finds total numbers from odd remainders and serves as the main framework for the nine categories. Second is Heavenly Seasons, which computes qi and new moons, gnomon shadows, and the hiding and appearance of the five planets. Third is Field Boundaries, which works out the areas of squares and circles. Fourth is Surveying from Afar, which works out heights, depths, breadths, and distances. Fifth is Taxes and Labor Service, which apportions taxes and labor service evenly. Sixth is Money and Grain, which weighs light against heavy, and what comes in against what goes out. Seventh is Construction, which measures earthworks. Eighth is Military Affairs, which settles battle formations. Ninth is Trade and Barter, which handles commercial exchange. Although it bears the name ``\emph{Nine Chapters},'' its headings are altogether different from those of the ancient \emph{Nine Chapters}. The ancient methods set things up by their techniques, whereas Jiushao simply sorts them by their uses.}
\Unit{shushu-001.4}{1.4}{宋代諸儒尚虚談而薄實用，數雖聖門六藝之一，亦鄙之不言；即有談數學者，亦不過推演河洛之奇偶，於人事無闗。故樂屢争而不決，厯亦每變而愈舛，豈非算術不明、惟憑臆斷之故歟？數百年中，惟沈括究心是事，而自《夢溪筆談》以外，未有成書。九韶當宋末造，獨崛起而明絶學。其中如大衍類「蓍卦發微」，欲以新術改《周易》揲蓍之法，殊乖古義；「古厯㑹積」，題數既誤，且謂設問以明大衍之理，初不計前後多少之厯過，尤非實據；天時類「綴術推星」，本非方程法，而術曰方程，復於草中多設一數以合方程行列，更為牽合；所載皆平氣平朔，凡晷影長短、五星遲疾，皆設數加減，不過得其大㮣，較今之定氣定朔用三角形推算者，亦為未密。}{[Siku editors: The Confucian scholars of the Song dynasty prized empty talk and looked down on practical use. Even though mathematics was one of the six arts of the sages' school, they despised it and refused to speak of it. Even when someone did talk about mathematics, they did no more than spin out the odd and even numbers of the River Chart and Luo Writing, having nothing to do with human affairs. That is why music was disputed time and again without ever being settled, and the calendar grew ever more flawed with each revision. Was this not because mathematical technique was poorly understood and people relied solely on guesswork? Over several hundred years, only Shen Kuo applied his mind to these matters, yet apart from Dream Pool Essays he left no complete treatise. In the closing years of the Song, Jiushao rose up alone and brought this lost learning back to light. In his book, items such as ``Unveiling the Subtleties of Milfoil and Hexagrams'' in the Great Extension category try to alter the milfoil-sorting method of the Book of Changes with a new method, which runs quite counter to the ancient meaning. In ``Accumulations for a Conjunction in the Ancient Calendar,'' the numbers in the problem are already wrong, and he even claims that he framed the problem to illustrate the principle of the Great Extension without ever reckoning how many elapsed years lay before or after, which is even further from solid fact. In the Heavenly Seasons category, ``Computing Planetary Motion by the Threaded Method'' is not in fact a method of measures side by side, yet the method calls it measures side by side, and he even sets up an extra number in the working to make it fit the columns and rows of measures side by side, which is all the more forced. Everything he records uses mean qi and mean new moons. For all lengths of gnomon shadows and the slowing and speeding of the five planets, he merely sets up numbers to add and subtract, and gets no more than a rough estimate, which also lacks precision compared with today's true qi and true new moons computed with triangles.]}
\Unit{shushu-001.5}{1.5}{然自秦漢以來，成法相傳，未有言其立法之意者；惟此書大衍術中所載立天元一法，能舉立法之意而言之。其用雖僅一端，而以零數推總數，足以盡奇偶和較之變，至為精妙。苟得其意而用之，凡諸法所不能得者，皆隨所用而無不通。後元郭守敬用之於弧矢，李冶用之於勾股方圓；歐邏巴新法易其名曰借根方，用之於九章、八線。其源實開自九韶，亦可云有功於算術者矣。至於田域、測望、賦役、錢榖、營建、軍旅、市易七類，皆擴充古法，取事命題，雖條目紛紜，曲折往復，不免瑕瑜互見，而其精確者居多。今即《永樂大典》所載，於其誤者正之，疎者辨之，顛倒者次序之，各加案語於下，庶得失不掩，俾算家有所稽考焉。乾隆四十九年十月恭校上。}{[Siku editors: Still, from the Qin and Han dynasties onward, established methods were handed down without anyone explaining the reasoning behind how they were constructed. Only the method of setting up one as the celestial element recorded in this book's Great Extension method manages to bring out and state the reasoning behind constructing the method. Although its use here is of only one kind, deriving total numbers from remainders is enough to exhaust all transformations of odd and even, sums and differences, and is exquisitely subtle. If you grasp its idea and put it to use, in every case whatever the other methods cannot find will open up to you without fail, however you apply it. Later, in the Yuan dynasty, Guo Shoujing applied it to arcs and sagitta, and Li Ye applied it to base, altitude, squares, and circles. The new European methods changed its name to borrowing the root and powers, and applied it to the \emph{Nine Chapters} and the eight trigonometric lines. Its fountainhead was truly opened by Jiushao, so he may well be said to have rendered a real service to the mathematical art. As for the seven categories of Field Boundaries, Surveying from Afar, Taxes and Labor Service, Money and Grain, Construction, Military Affairs, and Trade and Barter, all of them expand on the ancient methods and draw their problems from real affairs. Although the entries are tangled and wind back and forth, inevitably showing both flaws and merits, the accurate ones are in the majority. From the text preserved in the \emph{Yongle Encyclopedia}, we have now corrected its errors, clarified its oversights, put back in order what was jumbled, and added a note beneath each, so that neither its merits nor its faults are concealed and mathematicians have something reliable to consult. Respectfully collated and presented in the tenth month of the 49th year of Qianlong.]}
\Unit{shushu-001.6}{1.6}{總纂官：{\zhsmall 臣}紀昀、{\zhsmall 臣}陸錫熊、{\zhsmall 臣}孫士毅。總校官：{\zhsmall 臣}陸費墀。}{Chief Compilers: your servant Ji Yun, your servant Lu Xixiong, your servant Sun Shiyi. Chief Collator: your servant Lu Feichi.}
\UnitHead{shushu-001.7}{1.7}{《數學九章》序}{Preface to the \emph{Mathematical Treatise in Nine Sections}}
\Unit{shushu-001.8}{1.8}{周教六藝，數實成之，學士大夫所從事尚矣。其用本太虛生一，而周流無窮；大可以通神明、順性命，小足以經世務、類萬物，距容以淺近窺哉？若昔推䇿以迎日，定律而和氣，髀距濬川，土圭度咎，天地之大，囿焉而不能外，况其間總總者乎？爰自河圖、洛書闓發幽祕，八卦、九疇錯綜精㣲，極而至於大衍、皇極之用，而人事之變無不該，鬼神之情莫能隱矣。聖人神之，言而遺其粗；常人昧之，由而莫之覺。要其歸，則數與道非二本也。漢去古未逺，有張蒼、許商、馬延年、耿夀昌、鄭𤣥、張衡、劉洪之倫，或明天道而法傳於後，或計功䇿而效驗於時。後世學者自高，鄙不之講，此學殆絕。惟治厯疇人能為乘除，而弗通於開方衍變。若官府會事，則府史一二絫之；算家位置，素所不識；上之人亦委而聽焉。持算者惟若人，則鄙之也宜矣。嗚呼！樂有制氏，僅記鏗鏘，而謂與天地同和者止於是，可乎？}{In the Zhou they taught the six arts, and it was mathematics that completed them. Scholars and officials have long made it their study. Its uses have their root in the great void, which gives birth to one, and they flow everywhere without end. At its greatest it can get through to the bright and unseen powers at work in all things, and go along with our nature and what heaven has given us; at its least it is enough to order the affairs of the world and sort the ten thousand things into kinds. How could a shallow, shortsighted glance take it in? In former times they worked the counting stalks to meet the sun, fixed the pitches to bring the qi into harmony, used gnomon and offset to dredge the rivers, and measured the shadow {\zhsmall [this edition: \mbox{晷,} for the 咎 of the print]} with the earth tablet. Even heaven and earth in all their vastness are held within its bounds and cannot go beyond them, let alone all the teeming things between them. From the River Chart and the Luo Writing laying open hidden secrets, through the eight trigrams and the nine divisions weaving together the finest subtleties, all the way to the uses of the Great Extension and the August Ultimate, there is no change in human affairs it does not embrace, and what ghosts and spirits are really like cannot stay hidden. The sages knew that it works unseen; when they spoke of it, they left out what was coarse. Ordinary people are in the dark about it; they follow it without ever noticing. In the end, mathematics and the Way do not have two roots. The Han was still close to antiquity. There were people like Zhang Cang, Xu Shang, Ma Yannian, Geng Shouchang, Zheng Xuan, Zhang Heng, and Liu Hong. Some illuminated the Way of Heaven and their methods were handed down; others reckoned the work with counting stalks and their results proved out in their own day. Later scholars thought too highly of themselves, looked down on the subject, and would not discuss it. This learning all but died out. Only the hereditary calendar-makers who kept the calendars could multiply and divide, and they did not understand root extraction and its extensions and transformations. When government offices had accounts to settle, the clerks added things up in ones and twos. They had never learned how mathematicians set out their numbers, and those above them left it to them and took their word for it. If these are the only people who do the reckoning, small wonder it is looked down on. Alas! In music there was the Zhi family, who kept a record only of the clangs and chimes. Can we say that what brings music into harmony with heaven and earth goes no further than that?}
\Unit{shushu-001.9}{1.9}{今數術之書尚三十餘家：天象厯度謂之綴術，太乙、壬、甲謂之三式，皆曰内算，言其祕也；《九章》所載及《周官》九數擊於方圓者為專術，皆曰外算，對内而言也。其用相通，不可岐二。獨大衍法不載《九章》，未有能推之者；厯家演法頗用之，以為方程者，誤也。且天下之事多矣。古之人先事而計，計定而行；仰觀俯察，人謀鬼謀，無所不用其謹，是以不愆於成，載籍章章可覆也。後世興事造始，鮮能考度，𣹰𣹰乎天紀人事之殽缺矣，可不求其故哉？}{Books on the mathematical arts still survive from more than 30 writers. The study of heavenly appearances and the measures of the calendar is called the threaded method; Taiyi, Ren, and Jia are called the three boards. All of these are called inner mathematics, meaning that they are secret. The methods set out in the \emph{Nine Chapters} and those among the nine computations of the \emph{Offices of Zhou} that have to do with {\zhsmall [this edition: \mbox{繫,} for the \mbox{擊,} strike, of the print]} squares and circles are the specialized methods. They are all called outer mathematics, in contrast to the inner. Their uses overlap; they cannot be split in two. The Great Extension alone is not set out in the \emph{Nine Chapters}, and there has never been anyone who could work it out. Calendar-makers use it quite often in working out their methods; those who take it for Measures Side by Side are mistaken. And there are so many affairs under heaven. The people of old reckoned before they undertook anything, and acted once the reckoning was settled. They looked up and observed, looked down and examined, took counsel with people and took counsel with ghosts, sparing no precaution anywhere. That is why they brought things to completion without mishap. It is all plain in the records for anyone to check. When later generations start new undertakings, few can examine and measure what they are doing. The order of heaven and human affairs alike are in a welter of confusion and gaps. How can we not look for the cause?}
\Unit{shushu-001.10}{1.10}{九韶愚陋，不閑於藝。然早嵗侍親中都，因得訪習於太史；又嘗從隱君子受數學。時際兵難，歴嵗遥塞，不自意全於矢石之間；更險離憂，荏苒十禩，心槁氣落，信知失物莫不有數也。乃肆意其間，旁諏方能，探索杳𦕈，粗若有得焉。所謂通神明、順性命，固膚末於見；若其小者，竊嘗設為問荅，以擬於用。積多而惜其棄，因取八十一題，釐為九類，立術具草，間以圖發之。恐或可備博學多識君子之餘觀，曲藝可遂也，願進之於道。儻曰藝成而下，是惟疇人府史流也，烏足盡天下之用，亦無瞢焉。時淳祐七年九月，魯郡秦九韶叙。}{I, Jiushao, am dull and untutored, and not versed in the art. But early in life I attended my father in the capital, which gave me the chance to make inquiries and study at the Astronomical Bureau. I also once learned mathematics from a gentleman who had withdrawn from the world. When war came, I spent years on the distant frontier and did not expect to come through the arrows and stones alive. I went through danger and suffered grief. Ten years slipped by, my heart withered, and my spirit sank. I came to know for certain that there is nothing lost {\zhsmall [this edition: \mbox{夫物,} no thing at all, is meant]} that does not have its number. So I gave my mind over to the subject, sought advice wherever there were people skilled in their methods, and searched the dim and distant. It seemed I had found something, rough as it was. As for what is called getting through to the bright and unseen powers at work in all things, and going along with our nature and what heaven has given us, my insight is of course only skin-deep. But in the lesser uses I ventured to frame questions and answers to see how the art might be put to work. They piled up and I was sorry to throw them away, so I chose 81 problems, sorted them into nine classes, set out the methods, and gave the workings, here and there using a diagram to bring things to light. I thought they might perhaps serve as reading on the side for gentlemen of broad learning and much knowledge. A minor art can be pursued to the end; I hope to carry it forward to the Way. Should someone say, ``Accomplishment in an art ranks low. This is only for the likes of hereditary calendar-makers and clerks. How could it cover all the uses under heaven?'' I am not troubled by it. Written in month 9 of year 7 of Chunyou by Qin Jiushao of Lu Commandery.}
\Unit{shushu-001.11}{1.11}{且系之曰：昆崙旁薄，道本虚一。聖有大衍，㣲寓於《易》。竒餘取䇿，郡數皆捐。衍而䆒之，探隱之原。數術之傳，以實為體。其書《九章》，惟兹弗紀。厯家雖用，用而不知。小試經世，姑推所為。述大衍第一。}{To this I add the following. All round and whole, all broad and wide: the Way has its root in the one that is left empty. The sages had the Great Extension, lodged subtly in the \emph{Changes}. Take the counting stalks from the remainders; the numbers of the commanderies {\zhsmall [this edition: \mbox{羣,} the many, is meant]} are all cast aside. Extend it and work it through to probe the source of what is hidden. The tradition of the mathematical arts takes what is real for its substance. Its book is the \emph{Nine Chapters}, but this alone is not recorded in it. Calendar-makers may use it, but they use it without understanding. As a small trial in ordering the world, let us work out for now what it can do. This is my account of the Great Extension, Section 1.}
\Unit{shushu-001.12}{1.12}{七精迴穹，人事之紀。追綴而求，宵星畫晷。厯乆則踈，惟智能革。不尋天道，模襲何益？三農務穯，厥施自天。以滋以生，雨膏雪零。司牧閔馬，尺寸驗之。積以噐移，憂喜皆非。述天時第二。}{The seven luminaries wheel through the vault, setting the order for human affairs. We track and link them to find what we seek, watching the stars at night and tracing {\zhsmall [this edition: \mbox{晝,} by day, is meant]} the gnomon's shadow. As a calendar ages, it loses precision; only intelligence can reform it. If one does not seek the Way of Heaven, what good is copying the old pattern? The three kinds of farmers tend their crops, but what is bestowed on them comes from heaven. To nourish them and give them life, the rain enriches and the snow falls. The shepherds of the people take pity {\zhsmall [this edition: \mbox{閔焉,} are anxious about it, is meant]} on their horses and measure it in chi and cun. The amount collected varies with the vessel; neither worry nor rejoicing is justified. This is my account of Heaven's Seasons, Section 2.}
\Unit{shushu-001.13}{1.13}{魁隗粒民，甄度四海。蒼姫井之，仁政攸在。代逺庶蕃，懇菑日廣。步度庀賦，版圖是掌。方圓異狀，袤窳殊形。專術精㣲，熟䆒厥真。差之毫釐，謬乃千里。公私共𡚁，蓋謹其籍。述田域第三。}{Kuiwei gave the people grain to eat and surveyed and measured the land within the four seas. The Cang Ji divided it into well fields; there lay their humane rule. As the ages passed and the people multiplied, tilled and newly broken land spread day by day. The land is paced out and measured to prepare the levies; the registers and maps are what must be kept in hand. Square and circle differ in outline; the long and the hollow differ in shape. The specialized methods are fine and subtle; study them well to get at the truth. Be off by a hair's breadth, and the error comes to a thousand li. Public and private alike suffer, so take care over the registers. This is my account of Farmland, Section 3.}
\Unit{shushu-001.14}{1.14}{莫高匪山，莫濬匪川。神禹奠之，積矩攸傳。智創巧述，重差夕桀。求之既詳，揆之岡越。崇深廣逺，度則靡容。形格勢禁，㓂壘仇墉。欲知其數，先望以表。因差施術，坐悉㣲𣺌。述測望第四。}{Nothing is higher than the mountains, nothing deeper than the rivers. Divine Yu set them in order, and the stacking of carpenter's squares was handed down. The wise devised and the skillful set down: double differences and xijie. Once the inquiry is made in detail, one can gauge what lies beyond the ridges {\zhsmall [this edition: \mbox{罔越,} without overstepping, is meant]}. Great heights and depths, great breadths and distances: there is no room to measure them. The terrain blocks one and the circumstances forbid it: raiders' ramparts, enemies' walls. If one wishes to know their numbers, first take a sight with a sighting pole. Apply the method to the differences, and from where one sits one can know even what is faint and far. This is my account of Surveying, Section 4.}
\Unit{shushu-001.15}{1.15}{邦國之賦，以待百事。畦田經入，取之有度。未免力役，先商厥功。以衰以率，逸乃同。漢猶近古，租稅以算。調均錢榖，何菑之扞？惟仁隱民，猶已溺饑。賦役不均，寜得勿思？述賦役第五。}{The levies of states provide for a hundred affairs. The field strips supply the regular revenue, and there is a measure to what is taken. Where compulsory labor cannot be avoided, first reckon the workdays. Use gradations and rates, and then the respite {\zhsmall [this edition: \mbox{勞逸,} toil and ease, is meant]} will be the same for all. The Han was still close to antiquity, and set rents and taxes by calculation. When cash and grain are apportioned evenly, what calamity is there to ward off? Only the humane take the people's troubles to heart, as though they themselves {\zhsmall [this edition: \mbox{己,} oneself, is meant]} had drowned or starved them. If taxes and labor service are unequal, how can we not think about it? This is my account of Taxes and Labor Service, Section 5.}
\Unit{shushu-001.16}{1.16}{物等歛賦，式時府庾。粒粟寸絲，褐夫紅女。商征邊糴，後世多端。立縁為欺，上下俱殫。我聞理財，如智治水。澄原濬流，惟其深矣。彼昧弗察，𢡖急煩刑。去理益逺，吁嗟不仁！述錢榖第六。}{Goods are graded for the levies; the treasuries and granaries are supplied in due season. Every grain of millet and every cun of thread comes from men in rough cloth and women at their work. Taxes on merchants, grain bought on the frontier: later ages have found many devices. Clerks {\zhsmall [this edition: \mbox{吏,} clerks, is meant]} use them as a pretext to cheat, and those above and below are both drained dry. I have heard that managing wealth is like managing water wisely. Clear the source and dredge the stream, and it runs deep indeed. Those in the dark do not look into this; they press cruelly and heap up punishments. They stray ever farther from what is right. Alas, what inhumanity! This is my account of Money and Grain, Section 6.}
\Unit{shushu-001.17}{1.17}{斯城斯池，乃棟乃宇。宅坐寄命，以保以聚。鳩功雉制，竹箇本章。匪䆒匪度，財蠧力傷。圍蔡而裁，如子西素。匠計露臺，俾漢文懼。惟武圖功，惟儉昭德。有國有家，兹焉取則。述營建第七。}{Here are the walls, here are the moats; here are the beams and the roofs. We make our homes in them and entrust our lives to them, for shelter and to live together. Muster the labor and set the wall dimensions in zhi; count the bamboo by the stem and the timber by the trunk {\zhsmall [this edition: \mbox{木,} timber, is meant]}. Without studying or measuring, wealth is eaten away and labor suffers. At the siege of Cai they laid out the works {\zhsmall [this edition: \mbox{栽,} to set up the boards for a wall, is meant]} just as Zixi had planned beforehand. An artisan reckoned the cost of the open terrace and made Emperor Wen of Han take fright. Those who make war plan the work; those who are frugal make their virtue shine. Those who govern states and houses can take their standard from this. This is my account of Construction, Section 7.}
\Unit{shushu-001.18}{1.18}{天生五材，兵去未可。不教而戰，維上之過。堂堂之陣，鵝鸛為行。營應規矩，其將莫當。師中之吉，惟智仁勇。夜算軍書，先計攸重。我聞在昔，輕則寡謀。殄民以幸，亦孔之憂。述軍旅第八。}{Heaven brought forth the five materials; arms cannot yet be done away with. To send people into battle without training them is the fault of those above them. A formidable array has its ranks in goose and stork formations. When a camp answers to compass and square, no one can stand against its general. What brings good fortune in the midst of an army is wisdom, humanity, and courage. Reckon the army's books at night; reckoning beforehand is what counts. I have heard it said of old that those who take things lightly have few plans. To destroy the people in the hope of good luck is indeed a grave cause for concern. This is my account of Military Affairs, Section 8.}
\Unit{shushu-001.19}{1.19}{日中而市，萬民所資。賈貿墆鬻，利析銖錙。蹛財役貧，封君低首。豕末兼并，非國之厚。述市易第九。}{At midday the market is held; all the people depend on it. Merchants trade, stockpile, and sell, splitting their profit down to zhu and zi. Hoarded wealth puts the poor to work, and the lords of fiefs lower their heads. Pigs and the lesser trades {\zhsmall [this edition: \mbox{逐末,} the pursuit of trade, is meant]} swallow everything up; that is not what makes a state rich. This is my account of Market Exchange, Section 9.}
\Chapter{2}{卷一上}{Volume 1, Part 1. The Great Extension (\emph{dayan})}{Volume 1, Part 1. The Great Extension (dayan)}{Volume 1, Part 1. The Great Extension (\emph{dayan})}
\Unit{shushu-002.1}{2.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-002.2}{2.2}{數學九章卷一上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 1, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-002.3}{2.3}{大衍}{The Great Extension}
\Unit{shushu-002.4}{2.4}{按大衍術以各分數之竒零求各分數之總數，大而天行，小而物數，皆可御之。其法有求元、求定、求術、求竒、求乘、求用之目。大約以數之竒偶為根，而以諸數相度之盡不盡為用：有求彼此不能度盡之諸數者，元數、定數是也；有求諸數皆能度盡之一數者，衍母數是也；有求諸數皆能度盡而一數不能度盡之數者，各衍數是也，其不盡之數即竒數也；有求二數相度餘一之數者，乘數是也；有求二數相度餘一而諸數又能度盡之數者，用數是也。求元數、定數，初與約分法相似，終變二數，務使其等數為一。蓋以一為等數，始能度盡二數，是他數俱不能度盡二數，而二數相度益不能盡也。以定數竒數求乘數之法，名曰大衍求一，中有「立天元一於左上」之語，下載立天元一算式。}{[Siku editors: The Great Extension method finds the total number for the several dividing numbers from the odd remainders of each dividing number. From things as grand as the motions of the heavens to things as small as counts of objects, it can handle them all. Its procedure has the steps of finding the original, finding the definite, finding the method {\zhsmall [this edition: \mbox{求衍,} finding the extension numbers, is meant]}, finding the residue, finding the multiplier, and finding the use number. Broadly speaking, it takes the oddness and evenness of numbers as its root, and whether the several numbers measure one another evenly or not as its working principle. There is finding numbers that cannot measure one another evenly: these are the original numbers and definite numbers. There is finding a single number that all the several numbers can measure evenly: this is the extension modulus. There is finding numbers that the several numbers can all measure evenly while one number cannot measure them evenly: these are the respective extension numbers, and their unmeasured remainder is the residue. There is finding a number by which two numbers measured against one another leave a remainder of 1: this is the multiplier. And there is finding a number by which two numbers measured against one another leave a remainder of 1 while the several numbers can also measure it evenly: this is the use number. Finding the original numbers and definite numbers resembles reducing fractions at first, and ends by altering two numbers so as to make sure their common measure is 1. For when 1 is the common measure, only it can measure both numbers evenly. That means no other number can measure both numbers evenly, and still less can the two numbers measure each other evenly. The method of finding the multiplier from the definite number and the residue is called the Great Extension method of finding unity. In it occurs the phrase ``set up one as the celestial element at the top left,'' and below it is recorded the calculation layout for setting up one as the celestial element.]}
\Unit{shushu-002.5}{2.5}{按立天元一法，見於元郭守敬之《厯源》、李冶之《測圓海鏡》，及四海之借根方者，皆虛設所求之數為一，與所有實數反覆推求，歸於少廣諸乘方，得其積數與邊數或正負亷隅數而止，次用除法或開方法得所求數。此數命定數為一，與竒數反覆商較，至餘一實數而止，其竒數所積即為乘數。蓋其用不同，而法則無二也。然其極和較之用，窮竒偶之情，則有為元法、西法所未及者。但原本法解煩雜，圖式譌舛，今詳加改定，並釋其義，俾學者易見焉。}{[Siku editors: The methods of setting up one as the celestial element, seen in Guo Shoujing's Origins of the Calendar and Li Ye's \emph{Sea Mirror of Circle Measurements} of the Yuan dynasty, as well as in the borrowing the root and powers of the four seas, all provisionally set the sought number to 1 and work back and forth with the given actual numbers. They reduce the problem to the various powers of the small width, stop when they get the area-or-volume number and side number, or positive and negative edge and corner coefficients, and next use division or root extraction to get the sought number. This calculation designates the definite number as 1 and repeatedly divides and compares it with the residue until an actual remainder of 1 is left. What accumulates on the residue is then the multiplier. Their applications differ, yet the principle of the method is one and the same. Yet in pushing the use of sums and differences to the limit and exhausting the nature of odd and even, it reaches places that neither the Yuan methods nor the Western methods reached. However, the explanations of the methods in the original text are cumbersome and tangled, and the diagrams and layouts are full of errors. We have now carefully revised them and explained their meaning so that students can see them clearly.]}
\UnitHead{shushu-002.6}{2.6}{大衍數術}{Numerical Methods of the Great Extension}
\Unit{shushu-002.7}{2.7}{大衍總數術曰：置諸問數{\zhsmall 類名有四}：一曰元數{\zhsmall 謂尾位見單零者，本門揲蓍、酒息、斛糶、砌甎、失米之類是也}；二曰牧數{\zhsmall 謂尾位見分釐者，假令冬至三百六十五日二十五刻，欲與甲子六十日為一會，而求積日之類}；三曰通數{\zhsmall 謂諸數各有分子母者，本門問一會積年是也}；四曰復數{\zhsmall 謂尾位見十或百及千以上者，本門築隄并急足之類是也}。}{Method for the Great Extension total number: Set out the problem numbers (they fall under four named types). First are original numbers [Note: meaning those that show single units in their last place. The problems in this section on sorting milfoil, liquor interest, selling grain by the hu, laying bricks, lost rice, and the like are of this kind]. Second are mu numbers {\zhsmall [this edition: \mbox{收,} collected, as in 2.11]} [Note: meaning those that show fen and li in their last place. For example, when the winter solstice is 365 days 25 ke and you want it to form one conjunction with the 60 days of the jiazi cycle to find the accumulated days, and the like]. Third are converted numbers [Note: meaning when each of the numbers has a numerator and a denominator. The problem in this section asking for the accumulated years of one conjunction is of this kind]. Fourth are repeated numbers [Note: meaning those that show tens, hundreds, or thousands and above in their last place. The problems in this section on building a dike and the express couriers, and the like, are of this kind].}
\Unit{shushu-002.8}{2.8}{按此言問題有是四類。}{[Siku editors: This says that there are these four classes of problems.]}
\Unit{shushu-002.9}{2.9}{元數者，先以兩連環求等，約竒弗約偶{\zhsmall 或約得五而彼有十，乃約偶而弗約竒}。或元數俱偶，約畢可存一位見偶；或皆約而猶有類數存，姑置之，俟與其他約徧而後，乃與姑置者求等約之；或諸數皆不可盡類，則以諸元數命曰復{\zhsmall 按復應作定}數，以復{\zhsmall 按同上}數格入之。}{For original numbers, first find common measures in pairs in a chain, and reduce the odd and not the even [Note: or if reducing gives 5 while the other has 10, then reduce the even and not the odd]. If the original numbers are all even, once you finish reducing you may keep one place showing an even number. If after reducing them all there are still like numbers left, set them aside for the moment, wait until you have finished reducing all the others, and only then find common measures with those set aside and reduce them. If none of the numbers can be reduced as like numbers, then name all the original numbers repeated [Siku editors: ``repeated'' should read ``definite''] numbers, and enter them by the repeated [Siku editors: Same as above] number form.}
\Unit{shushu-002.10}{2.10}{按此以元數求定數法也。連環求等者，於諸數中逐次取二數相度，得一數可以度盡者為等數，為法只約一數。約竒弗約偶，專為等數為偶者言之；若等數為竒者，則約偶弗約竒；而等數為五與十者，又有或約竒或約偶者矣。皆約而猶有類，俟約徧求等約之者，逐條兩兩取約畢，猶有二數可約者，求得等數為續等{\zhsmall 見後}，續等約一數，必復乘一數。蓋等數為二數之較{\zhsmall 或二數展轉之較}，可約續等乃已約之較，不可𠕂約；不可約，而兩數又不可使有等，故約一數乘一數，猶之不約也。術内未詳。}{[Siku editors: This is the method for finding definite numbers from original numbers. Finding common measures in a chain means this: you take two numbers at a time, one pair after another, from among the several numbers and measure them against each other. The number you find that can measure both evenly is their common measure, and taking it as divisor, you reduce only one of them. Reducing the odd and not the even applies specifically when the common measure is even. When the common measure is odd, you reduce the even and not the odd. And when the common measure is 5 or 10, there are also cases where you reduce either the odd or the even. Saying that if after reducing them all there are still like numbers, wait until you have finished reducing all the others and then find a common measure and reduce them, means this: once you have gone through and reduced them pair by pair, there may still be two numbers that can be reduced. The common measure you find is a continued common measure (see below). When you reduce one number by the continued common measure, you must multiply the other back by it. The reason is that a common measure is the difference of the two numbers (or the difference found by subtracting them from each other repeatedly), so you can reduce by it. A continued common measure, however, is the difference of numbers that have already been reduced, and you cannot reduce by it again. You cannot reduce by it, and yet the two numbers cannot be left with a common measure. So reducing one number and multiplying the other back comes to the same as not reducing at all. The method itself does not spell this out.]}
\Unit{shushu-002.11}{2.11}{收數者，乃命尾位分釐作單零，以進所問之數，定位訖，用元數格入之；或如意立數為母，收進分厘以從所問，用通數格入之。}{For collected numbers, name the fen and li in the last place as single units, and so advance the numbers in the question. Once the places have been fixed, enter it by the form for original numbers. Or set up a number at will as the denominator, gather in and advance the fen and li to suit the question, and enter it by the form for converted numbers.}
\Unit{shushu-002.12}{2.12}{按收數者，單位下有竒零之數也。進位者，以竒零之末位為單位也。若立分母通之，反不如用原數為簡。}{[Siku editors: Collected numbers are numbers that have an odd remainder below the ones place. Advancing the places means taking the last place of the odd remainder as the ones place. If you set up a denominator to convert them, that is actually less simple than using the original numbers.]}
\Unit{shushu-002.13}{2.13}{通數者，置問數，通分内子，互乘之，皆曰通數。求總等，不約一位，約衆位，得各原法數，用元數格入之。或諸母數繁，就分從省通之者，皆不用元，各母仍求總等，存一位，約衆位，亦各得原法數，亦用元法數格入之。}{For converted numbers, set out the problem numbers, convert into parts and add in the numerators, and cross-multiply them. All of these are called converted numbers. Find the overall common measure, do not reduce one place, and reduce the remaining places to get each original divisor number, then enter them by the original-number form. Or if the denominators are cumbersome and you convert them in a shortened way by the fractions themselves, none of them use the original. Still find the overall common measure of the respective denominators, keep one place, and reduce the remaining places. You also get each original divisor number, and also enter them by the original-divisor-number form.}
\Unit{shushu-002.14}{2.14}{按通數與收數相似，但單數有分母，竒零為分子耳。通分納子，即進尾數為單位之義，因加互乘一次，故加總等一約，然後為元數也。}{[Siku editors: Converted numbers are much like collected numbers, except that the unit number has a denominator and the odd remainder is the numerator. Converting into parts and adding in the numerator means the same thing as advancing the last digits to the ones place. Because you add one cross-multiplication, you add one reduction by the overall common measure, and after that they become original numbers.]}
\Unit{shushu-002.15}{2.15}{又按求總等，不拘通數、復數，但題中有三數可以一等數度盡者，即可用總等法，存一數，約衆數，然後為元數。凡度之後等數仍可約者，此數必當存之。}{[Siku editors: Note also: Finding the overall common measure is not limited to converted numbers and repeated numbers. Whenever three numbers in a problem can be measured evenly by one common measure, you may use the overall common measure method, keeping one number and reducing the others, and after that they become original numbers. In every case, if a number can still be reduced by the common measure after being measured by it, that number must be kept.]}
\Unit{shushu-002.16}{2.16}{復數者，問數尾位見十以上者，以諸數求總等，存一位，約衆位，始得元數。兩兩連環求等，約竒弗約偶，復乘偶；或約偶或約竒，復乘竒{\zhsmall 按此四語有誤，應作「約竒弗約偶，復乘偶；或約偶弗約竒，弗乘竒」，然皆續等下用之，此處可省}。或彼此可約而猶有類數存者，又相减以求續等，以續等約彼，則必復乘此，乃得定數。所有元數、收數、通數三格，皆有復乘求定之理，悉可入之。}{For repeated numbers, when the problem numbers show tens or higher in their last place, find the overall common measure of the several numbers, keep one place, and reduce the remaining places. Only then do you get original numbers. Find common measures in pairs in a chain: reduce the odd and not the even, and multiply the even back, or reduce the even or reduce the odd, and multiply the odd back [Siku editors: These four phrases contain an error and should read ``reduce the odd and not the even, and multiply the even back, or reduce the even and not the odd, and do not multiply the odd back.'' Yet all of this is used under the continued common measure and may be left out here]. Or if they can reduce one another and like numbers still remain, subtract them from one another again to find a continued common measure. When you reduce the one by the continued common measure, you must multiply the other back by it, and then you get the definite numbers. All three forms, original numbers, collected numbers, and converted numbers, share this principle of multiplying back to find definite numbers, and all of them may be entered into it.}
\Unit{shushu-002.17}{2.17}{按復數者，諸問數皆至十或百或千而止也。右各叚皆云「以某格入之」，此又云「三格悉可入之」，大約古算必有其程式也。}{[Siku editors: Repeated numbers are those in which all the problem numbers end at tens, hundreds, or thousands. Each of the preceding sections says ``enter them by such-and-such a form,'' and here again it says ``all three forms may be entered into it.'' In all likelihood, ancient mathematics must have had standard templates for them.]}
\Unit{shushu-002.18}{2.18}{求定數勿使兩位見偶，勿使見一太多，見一多則借用繁，不欲借則任得一。}{In seeking the definite numbers, do not let 2 places show even numbers, and do not let 1 appear too often. If 1 appears often, borrowing for the use numbers becomes involved. If one does not wish to borrow, let it come out as 1.}
\Unit{shushu-002.19}{2.19}{按「勿使兩位見偶」者，蓋衆數連乘中有兩偶數，則所得總數以一偶數除之，必仍得偶數，不能求餘一之乘數也。「勿使見一太多，見一多則借數繁」者，蓋見一多因數本如此，且見一即不必推，乃云「勿使太多」，又云「借數」，皆塗人之耳目也。故曰「不欲借則任得一」。}{[Siku editors: As for ``do not let two places show even numbers,'' if there are two even numbers in the continued product of the several numbers, then when you divide the resulting total number by one even number, you will necessarily still get an even number, and cannot find a multiplier that leaves a remainder of 1. As for ``do not let 1 appear too often, for if 1 appears often, borrowing numbers becomes cumbersome,'' 1 appears often simply because the numbers themselves are like that, and whenever 1 appears there is no need to compute anything at all. Saying ``do not let it appear too often'' and talking of ``borrowing numbers'' is all just throwing dust in people's eyes. That is why he says ``if you do not wish to borrow, simply let 1 remain.'']}
\Unit{shushu-002.20}{2.20}{以定相乘為衍母，以各定約衍母，得各衍數{\zhsmall 或列各定數於右行，各立天元一為子於左行，以母互乘子，亦得衍數}。諸衍數各滿定母去之，不滿曰竒，以竒與定用大衍求一入之，以求乘率{\zhsmall 或竒得一，即為乘率}。}{Multiply the definite numbers together to make the extension modulus. Divide the extension modulus by each definite number to get each extension number [Note: or set out the definite numbers in the right column and set up one as the celestial element for each numerator in the left column; cross-multiply the numerators by the moduli and one also gets the extension numbers]. From each extension number remove its definite modulus as often as it fits. What is left is called the residue. Take each residue and definite number and enter them by the Great Extension method of finding unity to seek the multiplier (if one gets 1 as the residue, it is already the multiplier).}
\Unit{shushu-002.21}{2.21}{按諸定數連乘為衍母，即為諸定數皆能度盡之數，亦為總數最大之限。凡總數在限内者，各定數之差皆不等；若過限外，則各定數之差有與限内相等者，其兩總數之差必為衍母之倍數。各衍母者，即諸數度盡、一數度不盡之數也。竒數者，定數度衍數不盡之數也。定數原為彼此不能度盡之數，衍數為他定數連乘之數，以此一定數度之，必不能盡也。}{[Siku editors: Multiplying all the definite numbers together gives the extension modulus, which is the number that all the definite numbers can measure evenly, and also the greatest bound for the total number. In every case, for total numbers within this bound, the remainders for each definite number are all unequal. If you go past this bound, then there are cases where the remainders for each definite number match those within the bound, and the difference between those two total numbers must be a multiple of the extension modulus. The respective extension moduli {\zhsmall [this edition: \mbox{衍數,} extension numbers, are meant]} are numbers that the several numbers measure evenly while one number cannot measure them evenly. The residue is what is left unmeasured when the definite number measures the extension number. Since the definite numbers are originally numbers that cannot measure one another evenly, and an extension number is the continued product of the other definite numbers, measuring it by this one definite number can never come out even.]}
\Unit{shushu-002.22}{2.22}{大衍求一數云：置竒右上，定居右下，立天元一於左上。先以右上除右下，所得商數與左上一相生，入左下。然後乃以右行上下，以少除多，遞互除之，所得商數隨即遞互累乘，歸左行上下，須使右上末後竒一而止，乃驗左上所得，以為乘率。或竒數已見單一者，便為乘率{\zhsmall 按此二語重上}。}{The Great Extension method of finding unity says: Set out the residue at the top right and the definite number at the bottom right. Set up one as the celestial element at the top left. First divide the bottom right by the top right. Multiply the quotient by the 1 at the top left and enter it into the bottom left. Next take the top and bottom of the right column and divide the greater by the smaller, dividing back and forth. Multiply by each quotient as soon as it is found, accumulating the results in turn and returning them to the top and bottom of the left column. Stop only when the top right ends with a residue of 1. Then see what is at the top left and take it as the multiplier. If the residue is already a single 1, it is the multiplier straight away [Siku editors: These two phrases repeat what is above].}
\Unit{shushu-002.23}{2.23}{按此以定數竒數求乘數也。其法必使以定數度竒數僅餘一數，而竒數之倍數即乘數也。「置竒右上、定右下」者，初次以定為實、竒為法也。「立天元一於左上」者，以一為竒之倍數也。「得商數與左上相生入左下」者，以竒商定得商數，即竒之倍數，以乘天元一而書於下也。隨以竒數與商數相乘，以减定數，為餘實。次以竒為實，减餘為法，置前左下於左上，以法約實得商，乘左上，又併前之左上為左下，隨以法乘商，减實，又為餘實。次又以前餘為實，次餘為法，置前左下於左上，得商數乘左上，又倂前左上為左下，隨以法乘商减實。如此展轉相求，合兩次為一算，至餘實一，乃視左下天元數，即乘數也。若未至兩次餘實一者，仍以一為法，上餘數為實，實二則商一，實三則商二，如上求之，復得餘一，其天元數方為乘數。原文「遞互乘除」之語未詳。}{[Siku editors: This finds the multiplier from the definite number and the residue. The method must make the definite number leave just 1 as a remainder when it measures the residue, and the number of times the residue has been taken is the multiplier. ``Set out the residue at the top right and the definite number at the bottom right'' means that at the first step the definite number is the dividend and the residue is the divisor. ``Set up one as the celestial element at the top left'' means to take 1 as the number of times the residue is taken. ``Multiply the quotient by the top left and enter it into the bottom left'' means to divide the definite number by the residue to get the quotient, which is the number of times the residue is taken, multiply the celestial element one by it, and write the result at the bottom. Then multiply the residue by the quotient and subtract it from the definite number to get the remaining dividend. Next take the residue as the dividend and the remainder after subtraction as the divisor. Set out the previous bottom left at the top left. Divide the dividend by the divisor to get the quotient, multiply the top left by it, and add in the previous top left to make the bottom left. Then multiply the quotient by the divisor and subtract it from the dividend, again to get the remaining dividend. Next take the previous remainder as the dividend and the next remainder as the divisor, and set out the previous bottom left at the top left. Multiply the top left by the quotient found, and add in the previous top left to make the bottom left. Then multiply the quotient by the divisor and subtract it from the dividend. Continue working back and forth like this, taking 2 steps as one reckoning, until the remaining dividend is 1. Look then at the celestial-element number at the bottom left: that is the multiplier. If the remaining dividend is 1 before a pair of steps is complete, still take 1 as the divisor and the upper remainder as the dividend. If the dividend is 2, take a quotient of 1; if the dividend is 3, take a quotient of 2. Work it out as above and one gets a remainder of 1 again. Only then is the celestial-element number the multiplier. The wording ``multiply and divide back and forth'' in the original does not give enough detail.]}
\Unit{shushu-002.24}{2.24}{置各乘率，對乘衍數，得泛用。併泛，課衍母，多一者為正用；或泛多衍母倍數者，驗元數竒偶同者，損其半倍{\zhsmall 或三處同類，以三約衍母，於三處損之}。同衍母者為無用，當驗元數同類者，而正用至多處借之：以元數兩位求等，以等約衍母為借數，以借數損有以益其無，為正用。或數處無者，如意立數為母，約衍母，所得以如意子乘之，均借補之。或欲從省，勿借，任之為空，可也。}{Set out the multipliers and multiply each by the extension number opposite it to get the general use numbers. Add the general use numbers and compare the sum with the extension modulus. If it is greater by 1, they are the correct use numbers. If the general use numbers run over by a multiple of the extension modulus, check which original numbers agree in being odd or even, and subtract half the multiple from each [Note: or if three places are of the same kind, divide the extension modulus by 3 and subtract the result at each of the three places]. A number equal to the extension modulus is of no use. Check which original numbers are of the same kind, and borrow from the place where the correct use number is greatest. Seek the common measure of the original numbers at the two places and divide the extension modulus by it to get the borrowed number. Subtract the borrowed number where there is something and add it where there is nothing, to make the correct use numbers. If several places have nothing, set up a number at will as the denominator and divide the extension modulus by it. Multiply what one gets by a numerator of one's choice, and share out the borrowing equally to fill the places. Or if one wishes to keep it simple, do not borrow. It will do to leave them empty.}
\Unit{shushu-002.25}{2.25}{按此求各用數法也。其各乘率乘各衍數得用數者，即一數餘一、諸數度盡之數也。其云「併泛用過衍母倍數，驗元數同類損之」，此語似有誤，當云「驗問數同偶，而用數相併過衍母者損之」，蓋取用皆問數，非元數也。凡偶數减偶仍餘偶，减竒仍餘竒，其數有定；竒數减竒則餘偶，又或餘竒，减偶則餘竒，又或餘偶，其數無定。故惟偶數可驗也。定數一者即無用數，必虛為借數，未免徒滋煩擾。}{[Siku editors: This is the method for finding each use number. Multiplying each multiplier by each extension number gives a use number, which leaves a remainder of 1 for one number and is measured evenly by the several numbers. When he says ``if the sum of the general use numbers exceeds a multiple of the extension modulus, check the original numbers of the same kind and diminish them,'' this wording seems to be mistaken. It should say ``check the problem numbers that are alike in being even, and if their use numbers added together exceed the extension modulus, diminish them,'' because what we use are all problem numbers, not original numbers. In every case, when you repeatedly subtract an even number from an even, it still leaves an even, and from an odd, it still leaves an odd, so its result is fixed. When you repeatedly subtract an odd number from an odd, it leaves an even or else an odd, and from an even, it leaves an odd or else an even, so its result is not fixed. So only even numbers can be checked. When a definite number is 1, there is simply no use number. Insisting on making up a phantom borrowed number only causes pointless trouble.]}
\Unit{shushu-003.1}{3.1}{然後以其餘各乘正用為各總，併總，滿衍母去之，不滿為所求率數。}{Then multiply each correct use number by its remainder to get the totals. Add the totals together, remove the extension modulus as often as it fits, and what is left is the rate number sought.}
\Unit{shushu-003.2}{3.2}{按：此既得各用數，以題中所問之竒零求總數也。以各餘數乗各用數者，蓋用數為諸數度盡、一數餘一之數，以幾數乘之，必為諸數度盡、一數餘幾數之數也。併各條而以各數度之，必各數仍餘幾數也。餘數悉合，則總數必合矣。然衍母為諸數度盡之數，累加一衍母，衆餘數皆不變，故滿衍母去之，得在衍母内者，其數最小，為第一數。若大於此數者，遞加一衍母數，無不合者。}{[Siku editors: Once you have found each use number, this finds the total number from the odd remainders asked about in the problem. You multiply each use number by its remainder because a use number is measured evenly by the several numbers and leaves a remainder of 1 for one number. When you multiply it by some number, the product is still measured evenly by the several numbers and leaves that same number as remainder for that one number. When you add the entries together and measure the sum by each number, each number must still leave that same remainder. When all the remainders agree, the total number must agree. Yet since the extension modulus is measured evenly by the several numbers, adding one extension modulus again and again leaves all the remainders unchanged. So removing the extension modulus as often as it fits gives the one within the extension modulus, which is the smallest and is the first number. For anything larger than this number, adding one extension modulus at a time gives none that fails to agree.]}
\Unit{shushu-003.3}{3.3}{按：右大衍本法也。原書入於「蓍䇿發㣲」題問荅之後，殊失其序，今修冠於卷首。}{[Siku editors: The above is the fundamental method of the Great Extension. In the original book it was put after the problem, question, and answer of ``Unveiling the Subtleties of Milfoil Stalks,'' which quite upset the proper order. We have now revised this and placed it at the head of the juan.]}
\Problem{1}{Uncovering the Subtleties of Yarrow-Stalk Hexagrams}
\UnitHead{shushu-003.4}{3.4}{蓍卦發㣲}{Uncovering the Subtleties of Yarrow-Stalk Hexagrams}
\Unit{shushu-003.5}{3.5}{問：《易》曰：「大衍之數五十，其用四十有九。」又曰：「分而為二以象兩，卦一以象三，揲之以四以象四時，三變而成爻，十有八變而成卦。」欲知所衍之術及其數各幾何。}{Question: The Changes says, ``The number of the Great Extension is 50; what it uses is 49.'' It also says, ``Divide in 2 to represent the Two, make 1 a hexagram {\zhsmall [this edition: \mbox{掛,} hang, for the \mbox{卦,} hexagram, of the print]} to represent the Three, and count off 4 at a time to represent the four seasons. In 3 changes a line is formed, and in 18 changes a hexagram is formed.'' One wishes to know the method of the extension and how much each of its numbers is.}
\Unit{shushu-003.6}{3.6}{按：揲蓍之法，載於《易傳》、《啓𫎇》，言之甚明。算術以竒偶相生，取名大衍，可也；竟欲以此易古法，則過矣。}{[Siku editors: The method of sorting milfoil stalks is recorded in Commentaries on the Book of Changes and Introduction for Beginners, and is stated very clearly. In mathematics, having odd and even generate each other and taking the name Great Extension is fine. Actually trying to replace the ancient method with this goes too far.]}
\Unit{shushu-003.7}{3.7}{荅曰：衍母十二，衍法三。一元衍數二十四，二元衍數一十二，三元衍數八，四元衍數六，已上四位衍數計五十。一楪用數一十二，二楪用數二十四，三楪用數四，四揲用數九，已上四位用數四十九。}{Answer: The extension modulus is 12, and the extension divisor is 3. The extension number for original number 1 is 24; for original number 2, 12; for original number 3, 8; and for original number 4, 6. The extension numbers in the 4 places above come to 50. The use number for counting off by 1 is 12; for counting off by 2, 24; for counting off by 3, 4; and for counting off by 4, 9. The use numbers in the 4 places above come to 49.}
\Unit{shushu-003.8}{3.8}{按：此附會五十、四十九之數，與本衍已牽强不合，觀後可知。}{[Siku editors: He bends things to fit the numbers 50 and 49, and already they fail to agree with the Extension proper. What follows will show it.]}
\UnitHead{shushu-003.9}{3.9}{隂陽象數圖}{Diagram of the Images and Numbers of Yin and Yang}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip25.8pt\hfil#&#\hfil&#\hfil\hskip25.8pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip25.8pt\hfil#&#\hfil&#\hfil\hskip25.8pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip43.0pt\hfil#&#\hfil&#\hfil\hskip43.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip43.0pt\hfil#&#\hfil&#\hfil\hskip43.0pt}{\multispan3\BoardStrut\hfil\BoardZh{老陽}\hfil&\RodInt{1}&&&\multispan3\kern14pt\hfil\BoardZh{水}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{old yang}\hfil&1&&&\multispan3\kern14pt\hfil\BoardEn{water}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{少隂}\hfil&\RodInt{2}&&&\multispan3\kern14pt\hfil\BoardZh{火}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{young yin}\hfil&2&&&\multispan3\kern14pt\hfil\BoardEn{fire}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{少陽}\hfil&\RodInt{3}&&&\multispan3\kern14pt\hfil\BoardZh{木}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{young yang}\hfil&3&&&\multispan3\kern14pt\hfil\BoardEn{wood}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{老隂}\hfil&\RodInt{4}&&&\multispan3\kern14pt\hfil\BoardZh{金}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{old yin}\hfil&4&&&\multispan3\kern14pt\hfil\BoardEn{metal}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{終此四者為爻}\hfil&&&&\multispan3\kern14pt\hfil\BoardZh{始此四數以揲}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{one ends with these 4, which make the lines}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{one begins with these 4 numbers, to count off by them}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-003.10}{3.10}{按：此條與數無取義，可刪。}{[Siku editors: There is nothing in this entry that bears on the mathematics. It can be cut.]}
\Unit{shushu-003.11}{3.11}{本題術曰：置諸元數，兩兩連環求等，約竒弗約偶，徧約畢，乃變元數，皆曰定母，列右行；各立天元一為子，列左行。以諸定母互乘左行之子，各得，名曰衍數。次以各定母滿去衍數，各餘，名曰竒數。以竒數與定母用大衍術求一{\zhsmall 大衍求一術云：以竒於右上，定母於右下，立天元一於左上。先以右行上下兩位，以少除多，所得商數乃遞互乘，歸左行，使右上得一而止，左上為乘率。}，得各乘率，以乘衍數，各得用數。驗次所揲餘幾何，以其餘數乘諸用數，併之，名曰總數。滿衍母去之，不滿為所求數，以為實。《易》以三才為衍法，以法除實，所得為象數。如實有餘，或一或二，皆命作一，同為象數。其象數得一為老陽，得二為少隂，得三為少陽，得四為老隂。得老陽畫重爻，得少隂畫拆爻，得少陽畫單爻，得老隂畫交爻。凡六畫乃成卦。}{Method for this problem: Set out the original numbers. Seek the common measures in linked rings, 2 at a time, and reduce the odd, not the even. When all the reductions are done, the original numbers have been changed and are all called definite moduli. Set them out in the right column. For each, set up one as the celestial element for the numerator and set it out in the left column. Cross-multiply the numerators in the left column by the definite moduli; call each result an extension number. Next remove each definite modulus from its extension number as often as it fits, and call each remainder a residue. With each residue and definite modulus find unity by the Great Extension method [Note: The Great Extension method of finding unity says: Put the residue at the top right and the definite modulus at the bottom right, and set up one as the celestial element at the top left. First take the top and bottom places in the right column and divide the greater by the smaller. Use the quotients to multiply back and forth and return the results to the left column. Stop when the top right yields 1. The top left is the multiplier], to get each multiplier. Multiply the extension numbers by these to get each use number. See how many are left over from each successive count. Multiply the use numbers by those remainders and add the results, naming this the total number. Remove the extension modulus as often as it fits. What is left is the number sought; take it as the dividend. The Changes takes the Three Powers for the extension divisor. Divide the dividend by the divisor; what one gets is the image number. If the dividend leaves a remainder, whether 1 or 2, count either as 1 and include it in the image number. If the image number comes to 1, it is old yang; if 2, young yin; if 3, young yang; if 4, old yin. For old yang draw a double line, for young yin draw a broken line, for young yang draw a single line, and for old yin draw a crossed line. In every case 6 lines make a hexagram.}
\Unit{shushu-003.12}{3.12}{按：此即前大衍法，末以三歸取爻象，亦属附會。}{[Siku editors: This is simply the preceding Great Extension method. Dividing by 3 at the end to get the line emblems is also forced.]}
\Unit{shushu-003.13}{3.13}{草曰：一、二、三、四列右行，立天元一列左行。}{Working: Set out 1, 2, 3, and 4 in the right column. Set up one as the celestial element and set it out in the left column.}
\UnitTag{shushu-003.14}{3.14}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip15.8pt\hfil#&#\hfil&#\hfil\hskip15.8pt&\hskip14pt\hskip13.7pt\hfil#&#\hfil&#\hfil\hskip13.7pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt&\hskip14pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt}{\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
\RodInt{1}&&&\RodInt{2}&&&1&&&2&&\cr
\RodInt{1}&&&\RodInt{3}&&&1&&&3&&\cr
\RodInt{1}&&&\RodInt{4}&&&1&&&4&&\cr
\multispan3\BoardStrut\hfil\BoardZh{天元左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{元數右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{celestial element, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{original numbers, right column}\hfil\cr
}{190pt}{{\color{black!70}以右行互乘左行}\par Cross-multiply the left column by the right.}}%
}{}
\Unit{shushu-003.15}{3.15}{以右行一、二、三、四互乘左行異子一，弗乘對位本子，各得衍數。}{Use the 1, 2, 3, and 4 in the right column to cross-multiply the other numerators of 1 in the left column, without multiplying any by its own numerator opposite it. This gives each extension number.}
\UnitTag{shushu-003.16}{3.16}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip3.4pt\hfil#&#\hfil&#\hfil\hskip3.4pt&\hskip14pt\hskip7.4pt\hfil#&#\hfil&#\hfil\hskip7.4pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip23.3pt\hfil#&#\hfil&#\hfil\hskip23.3pt&\hskip14pt\hskip25.9pt\hfil#&#\hfil&#\hfil\hskip25.9pt}{\RodInt{24}&&\kern4pt\BoardZh{上}&\RodInt{1}&&\kern4pt\BoardZh{上}&24&&\kern4pt\BoardEn{top}&1&&\kern4pt\BoardEn{top}\cr
\RodInt{12}&&\kern4pt\BoardZh{副}&\RodInt{2}&&\kern4pt\BoardZh{副}&12&&\kern4pt\BoardEn{side}&2&&\kern4pt\BoardEn{side}\cr
\RodInt{8}&&\kern4pt\BoardZh{次}&\RodInt{3}&&\kern4pt\BoardZh{次}&8&&\kern4pt\BoardEn{next}&3&&\kern4pt\BoardEn{next}\cr
\RodInt{6}&&\kern4pt\BoardZh{下}&\RodInt{4}&&\kern4pt\BoardZh{下}&6&&\kern4pt\BoardEn{bottom}&4&&\kern4pt\BoardEn{bottom}\cr
\multispan3\BoardStrut\hfil\BoardZh{衍數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{元數右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{extension numbers, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{original numbers, right column}\hfil\cr
}{190pt}{{\color{black!70}併之得五十}\par Add them to get 50.}}%
}{}
\Unit{shushu-003.17}{3.17}{乃併左行衍數四位，共計五十，故《易》曰：「大衍之數五十。」算理不可以此五十為用，葢分之為二，則左右手之數竒偶不同，見隂陽之伏數，必須復求用數。先名此曰衍數，以為限率。}{Then add together the four places of extension numbers in the left column. The total comes to 50, which is why the Book of Changes says, ``The number of the Great Extension is 50.'' By mathematical principle this 50 cannot be taken as the use number, for when you divide it into two, the numbers in the left and right hands differ in odd and even, showing the hidden numbers of yin and yang, so you must go on to find the use numbers. First call these the extension numbers, taking them as the bounding rate.}
\Unit{shushu-003.18}{3.18}{遂乃復以一、二、三、四之元數求等數約定。按前術以兩兩相連環求等約之：先以一與二求等，一與三求等，一與四求等，皆得一，各約竒弗約偶，數不變；次以二與三求等，亦得一，約竒弗約偶，數亦不變；及以二與四求等，乃得二，此二只約副數二，變為一，而弗約四；次以三與四求等，亦得一，約竒亦不變。所得一、一、三、四，各為定數母，列右行；仍各立天元一為子，列左行。}{Then go back and seek the common measures of the original numbers 1, 2, 3, and 4, reducing them to definite numbers. Follow the method above: seek their common measures in linked rings, 2 at a time, and reduce. First seek the common measure of 1 and 2, of 1 and 3, and of 1 and 4. Each gives 1. In each case reduce the odd, not the even; the numbers do not change. Next seek the common measure of 2 and 3, which also gives 1. Reduce the odd, not the even, and again the numbers do not change. When one seeks the common measure of 2 and 4, one gets 2. This 2 reduces only the side number 2, making it 1, and does not reduce 4. Next seek the common measure of 3 and 4, which also gives 1. Reduce the odd, and again it does not change. The results, 1, 1, 3, and 4, are each a definite modulus. Set them out in the right column. Again set up one as the celestial element for each numerator and set them out in the left column.}
\UnitTag{shushu-003.19}{3.19}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip15.8pt\hfil#&#\hfil&#\hfil\hskip15.8pt&\hskip14pt\hskip13.7pt\hfil#&#\hfil&#\hfil\hskip13.7pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt&\hskip14pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt}{\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
\RodInt{1}&&&\RodInt{3}&&&1&&&3&&\cr
\RodInt{1}&&&\RodInt{4}&&&1&&&4&&\cr
\multispan3\BoardStrut\hfil\BoardZh{天行左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{celestial column, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite moduli, right column}\hfil\cr
}{190pt}{{\color{black!70}以右行互乘左行}\par Cross-multiply the left column by the right.}}%
}{{[this edition: 天行 is a slip for 天元]}}
\Unit{shushu-003.20}{3.20}{以右行定母一、一、三、四互乘左行各子一，惟不對乘本子，畢，左上得一十二，左副得一十二，左次得四，次下得三，皆曰衍數。}{Use the definite moduli 1, 1, 3, and 4 in the right column to cross-multiply each numerator of 1 in the left column, omitting only the modulus opposite each numerator. When done, there is 12 at the top left, 12 at the side on the left, 4 at the next place on the left, and 3 below that. All are called extension numbers.}
\UnitTag{shushu-003.21}{3.21}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip4.8pt\hfil#&#\hfil&#\hfil\hskip4.8pt&\hskip14pt\hskip7.4pt\hfil#&#\hfil&#\hfil\hskip7.4pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip23.3pt\hfil#&#\hfil&#\hfil\hskip23.3pt&\hskip14pt\hskip25.9pt\hfil#&#\hfil&#\hfil\hskip25.9pt}{\RodInt{12}&&\kern4pt\BoardZh{上}&\RodInt{1}&&\kern4pt\BoardZh{上}&12&&\kern4pt\BoardEn{top}&1&&\kern4pt\BoardEn{top}\cr
\RodInt{12}&&\kern4pt\BoardZh{副}&\RodInt{1}&&\kern4pt\BoardZh{副}&12&&\kern4pt\BoardEn{side}&1&&\kern4pt\BoardEn{side}\cr
\RodInt{4}&&\kern4pt\BoardZh{次}&\RodInt{3}&&\kern4pt\BoardZh{次}&4&&\kern4pt\BoardEn{next}&3&&\kern4pt\BoardEn{next}\cr
\RodInt{3}&&\kern4pt\BoardZh{下}&\RodInt{4}&&\kern4pt\BoardZh{下}&3&&\kern4pt\BoardEn{bottom}&4&&\kern4pt\BoardEn{bottom}\cr
\multispan3\BoardStrut\hfil\BoardZh{衍數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{extension numbers, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite moduli, right column}\hfil\cr
}{190pt}{{\color{black!70}以右定母滿去左衍，衍餘各為竒數}\par Remove the definite moduli on the right from the extension numbers on the left as often as they fit. What is left of each is its residue.}}%
}{}
\Unit{shushu-003.22}{3.22}{次以各母去衍數：其一母去衍一十二，竒一；其副母一亦去副子一十二，亦各竒一；其次母三去次衍四，亦竒一；其下母四欲去下子三，則不滿，便以三為左下竒數。}{Next remove each modulus from its extension number. The modulus 1 goes into the extension number 12 with residue 1. The side modulus 1 also goes into the side numerator 12, likewise with residue 1. The next modulus, 3, goes into the next extension number, 4, also with residue 1. The modulus 4 at the bottom is to be removed from the numerator 3 at the bottom, but it does not fit, so take 3 as the residue at the bottom left.}
\UnitTag{shushu-003.23}{3.23}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip14.4pt\hfil#&#\hfil&#\hfil\hskip14.4pt&\hskip14pt\hskip7.4pt\hfil#&#\hfil&#\hfil\hskip7.4pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip38.2pt\hfil#&#\hfil&#\hfil\hskip38.2pt&\hskip14pt\hskip25.9pt\hfil#&#\hfil&#\hfil\hskip25.9pt}{\RodInt{1}&&&\RodInt{1}&&\kern4pt\BoardZh{上}&1&&&1&&\kern4pt\BoardEn{top}\cr
\RodInt{1}&&&\RodInt{1}&&\kern4pt\BoardZh{副}&1&&&1&&\kern4pt\BoardEn{side}\cr
\RodInt{1}&&&\RodInt{3}&&\kern4pt\BoardZh{次}&1&&&3&&\kern4pt\BoardEn{next}\cr
\RodInt{3}&&&\RodInt{4}&&\kern4pt\BoardZh{下}&3&&&4&&\kern4pt\BoardEn{bottom}\cr
\multispan3\BoardStrut\hfil\BoardZh{竒數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residues, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite moduli, right column}\hfil\cr
}{190pt}{{\color{black!70}其左上、次、副更不大衍，只以左下與右下衍之}\par The entries at the top, next, and side on the left need no Great Extension. Only the bottom left is worked with the bottom right.}}%
}{}
\Unit{shushu-003.24}{3.24}{凡竒數得一者，便為乘率。今左下衍是三，乃與本母四用大衍求一術入之：列衍竒三於右上，定母於右下，立天元一於左上，空其左下。}{Whenever the residue is 1, it serves as the multiplier straight away. Here the extension number at the bottom left is 3, so enter it with its own modulus 4 by the Great Extension method of finding unity. Set out the extension residue 3 at the top right and the definite modulus at the bottom right, and set up one as the celestial element at the top left, leaving the bottom left empty.}
\UnitTag{shushu-003.25}{3.25}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{天元}&\RodInt{3}&&\kern4pt\BoardZh{衍竒}&1&&\kern4pt\BoardEn{celestial element}&3&&\kern4pt\BoardEn{residue of the extension number}\cr
\RodInt{0}&&&\RodInt{4}&&\kern4pt\BoardZh{定母}&0&&&4&&\kern4pt\BoardEn{definite modulus}\cr
&&&\RodInt{1}&&\kern4pt\BoardZh{商}&&&&1&&\kern4pt\BoardEn{quotient}\cr
}{190pt}{}}%
}{}
\Unit{shushu-003.26}{3.26}{先以右上少數三除右下多數四，得一為商；以商一乘左上天元一，只得一，歸左下；其右下餘一。}{First divide the greater number 4 at the bottom right by the smaller number 3 at the top right, giving 1 as the quotient. Multiply the celestial element one at the top left by the quotient 1, getting only 1, and return it to the bottom left. The remainder at the bottom right is 1.}
\UnitTag{shushu-003.27}{3.27}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{2}&&\kern4pt\BoardZh{商}&&&&2&&\kern4pt\BoardEn{quotient}\cr
\RodInt{1}&&\kern4pt\BoardZh{天元}&\RodInt{3}&&\kern4pt\BoardZh{衍竒}&1&&\kern4pt\BoardEn{celestial element}&3&&\kern4pt\BoardEn{residue of the extension number}\cr
\RodInt{1}&&\kern4pt\BoardZh{歸數}&\RodInt{1}&&\kern4pt\BoardZh{定母餘}&1&&\kern4pt\BoardEn{returned number}&1&&\kern4pt\BoardEn{remainder of the definite modulus}\cr
&&&\RodInt{0}&&&&&&0&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-003.28}{3.28}{次以右下少數一除右上多數三，須使右上必竒一算乃止，遂於右行最上商二，以除右衍，必竒一，乃以上商命右下定餘一除之，右衍餘一。}{Next divide the greater number 3 at the top right by the smaller number 1 at the bottom right. One must stop with exactly 1 as the residue at the top right, so set the quotient 2 at the very top of the right column to divide the extension number on the right, which must leave 1. Then take away the definite remainder of 1 at the bottom right as many times as the upper quotient says. The extension number on the right leaves a remainder of 1.}
\UnitTag{shushu-003.29}{3.29}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{2}&&\kern4pt\BoardZh{商}&&&&2&&\kern4pt\BoardEn{quotient}\cr
\RodInt{1}&&\kern4pt\BoardZh{天元}&\RodInt{1}&&\kern4pt\BoardZh{衍竒餘}&1&&\kern4pt\BoardEn{celestial element}&1&&\kern4pt\BoardEn{remainder of the residue}\cr
\RodInt{1}&&\kern4pt\BoardZh{歸數}&\RodInt{1}&&\kern4pt\BoardZh{定母餘}&1&&\kern4pt\BoardEn{returned number}&1&&\kern4pt\BoardEn{remainder of the definite modulus}\cr
}{190pt}{}}%
}{}
\Unit{shushu-003.30}{3.30}{次以商二與左下歸數相乘，得二，加入左上天元一内，共得三。}{Next multiply the returned number at the bottom left by the quotient 2, getting 2. Add it into the celestial element one at the top left, making 3 in all.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&\kern4pt\BoardZh{乘率}&\RodInt{1}&&\kern4pt\BoardZh{衍竒餘}&3&&\kern4pt\BoardEn{multiplier}&1&&\kern4pt\BoardEn{remainder of the residue}\cr
\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}驗至右上得一，只以左上得為乘率}\par When the top right is seen to be 1, simply take what the top left has as the multiplier.}}%
}{}
\Unit{shushu-003.31}{3.31}{今驗右上衍餘得一，當止。乃以左上三為乘率，與前三者乘率各一，與衍定圖衍數對列之，通計三行。}{Now check that the extension remainder at the top right is 1, and stop. Take the 3 at the top left as the multiplier. Set it out with the first 3 multipliers, each 1, opposite the extension numbers in the diagram of extension and definite numbers. There are 3 columns in all.}
\UnitTag{shushu-003.32}{3.32}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip5.8pt\hfil#&#\hfil&#\hfil\hskip5.8pt&\hskip14pt\hskip2.5pt\hfil#&#\hfil&#\hfil\hskip2.5pt&\hskip14pt\hskip5.1pt\hfil#&#\hfil&#\hfil\hskip5.1pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip15.8pt\hfil#&#\hfil&#\hfil\hskip15.8pt&\hskip14pt\hskip28.6pt\hfil#&#\hfil&#\hfil\hskip28.6pt&\hskip14pt\hskip29.1pt\hfil#&#\hfil&#\hfil\hskip29.1pt}{\RodInt{1}&&&\RodInt{12}&&&\RodInt{1}&&&1&&&12&&&1&&\cr
\RodInt{1}&&&\RodInt{12}&&&\RodInt{1}&&&1&&&12&&&1&&\cr
\RodInt{1}&&&\RodInt{4}&&&\RodInt{3}&&&1&&&4&&&3&&\cr
\RodInt{3}&&&\RodInt{3}&&&\RodInt{4}&&&3&&&3&&&4&&\cr
\multispan3\BoardStrut\hfil\BoardZh{乘率}\hfil&\multispan3\kern14pt\hfil\BoardZh{衍數}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{multiplier}\hfil&\multispan3\kern14pt\hfil\BoardEn{extension number}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite modulus}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-003.33}{3.33}{以乘率對乘左行，畢，左上得一十二，左副得一十二，左次得四，左下得九，皆曰泛用數。}{Multiply each entry in the left column by the multiplier opposite it. When done, there is 12 at the top left, 12 at the side on the left, 4 at the next place on the left, and 9 at the bottom left. They are all called general use numbers.}
\UnitTag{shushu-003.34}{3.34}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip18.5pt\hfil#&#\hfil&#\hfil\hskip18.5pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&\kern4pt\BoardZh{上}&\RodInt{1}&&&12&&\kern4pt\BoardEn{top}&1&&\cr
\RodInt{12}&&\kern4pt\BoardZh{副}&\RodInt{1}&&&12&&\kern4pt\BoardEn{side}&1&&\cr
\RodInt{9}&&\kern4pt\BoardZh{次}&\RodInt{3}&&&9&&\kern4pt\BoardEn{next}&3&&\cr
\RodInt{4}&&\kern4pt\BoardZh{下}&\RodInt{4}&&&4&&\kern4pt\BoardEn{bottom}&4&&\cr
\multispan3\BoardStrut\hfil\BoardZh{泛用}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{general use number}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite modulus}\hfil\cr
&&&\RodInt{12}&&\kern4pt\BoardZh{衍母}&&&&12&&\kern4pt\BoardEn{extension modulus}\cr
}{190pt}{}}%
}{{[this edition: row 3, left number: the calculation gives 4; row 4, left number: 9]}}
\Unit{shushu-003.35}{3.35}{次以右行一、二、三、四相乘，得一十二，名曰衍母。復推元用等數二約副母二為一，今乃復歸之為二，遂用衍母一十二益於左副一十二内，共為二十四。}{Next multiply together 1, 2, 3, and 4 {\zhsmall [this edition: 1, 1, 3, 4, the definite moduli]} in the right column. This gives 12, which is called the extension modulus. Recall that the common measure 2 was originally used to reduce the side modulus 2 to 1. Now restore it to 2. So add the extension modulus 12 to the 12 at the side on the left, making 24 in all.}
\UnitTag{shushu-003.36}{3.36}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip1.1pt\hfil#&#\hfil&#\hfil\hskip1.1pt&\hskip14pt\hskip5.1pt\hfil#&#\hfil&#\hfil\hskip5.1pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip33.2pt\hfil#&#\hfil&#\hfil\hskip33.2pt&\hskip14pt\hskip27.9pt\hfil#&#\hfil&#\hfil\hskip27.9pt}{\RodInt{12}&&&\RodInt{1}&&&12&&&1&&\cr
\RodInt{14}&&&\RodInt{2}&&&14&&&2&&\cr
\RodInt{4}&&&\RodInt{3}&&&4&&&3&&\cr
\RodInt{9}&&&\RodInt{4}&&&9&&&4&&\cr
\multispan3\BoardStrut\hfil\BoardZh{定用}\hfil&\multispan3\kern14pt\hfil\BoardZh{元數}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite use number}\hfil&\multispan3\kern14pt\hfil\BoardEn{original number}\hfil\cr
}{190pt}{}}%
}{{[this edition: row 2, left number: the calculation gives 24]}}
\Unit{shushu-003.37}{3.37}{今驗用數圖：右行之一、二、三、四，即是所揲之數；左行一十二併二十四及四與九，併之得四十九，名曰用數。用為蓍草數，故《易》曰「其用四十有九」是也。}{Now look at the diagram of the use numbers. The 1, 2, 3, and 4 in the right column are just the numbers by which the stalks are counted off. In the left column add 12 to 24, 4, and 9, to get 49 in all. This is called the use number, and is used for the number of yarrow stalks. That is why the \emph{Changes} says, ``What it uses is 49.''}
\Unit{shushu-003.38}{3.38}{假今用蓍四十九，信手分之為二，則左手竒，右手必偶；左手偶，右手必竒。欲使蓍數近大衍五十，非四十九或五十一不可。二數信手分之，必有一竒一偶。故所以用四十九，取七七之數，始有左副二十四内益十二。就其三十七泛為用數，但三十七無意義，兼蓍少太露，是以用四十有九。}{Suppose now that 49 yarrow stalks are used and divided in 2 at random. If the left hand is odd, the right must be even; if the left hand is even, the right must be odd. If one wishes to keep the number of stalks close to the Great Extension's 50, nothing but 49 or 51 will do. When either number is divided in 2 at random, one part must be odd and the other even. So the reason for using 49 is to take the number 7 times 7. That is how there comes to be an added 12 in the 24 at the side on the left. One could simply take the general use total of 37 for the use number, but 37 has no significance, and with so few stalks too much is exposed. This is why 49 is used.}
\Unit{shushu-003.39}{3.39}{凡揲蓍求一爻之數，欲得一、二、三、四岀於無餘，必令揲者不得知，故以四十九蓍分之為二，只用左手之數。假令左手分得三十三，自一一楪之，必竒一，故不繁楪，乃徑掛一，故《易》曰：「分而為二以象兩，掛一以象三。」}{Whenever one counts off yarrow stalks to find the number for one line, one wishes to get 1, 2, 3, or 4 with no remainder, and one must see that the person counting off cannot know the number. So divide the 49 stalks in 2 and use only the number in the left hand. Suppose the left hand gets 33. If they are counted off 1 at a time, there must be a residue of 1, so rather than bother counting them off, just hang up 1. That is why the \emph{Changes} says, ``Divide in 2 to represent the Two; hang up 1 to represent the Three.''}
\Unit{shushu-003.40}{3.40}{次後又令筮人以二二揲之，其三十三亦竒一，故歸奇於㧅；又令之以三三揲之，其三十三必奇三，故歸奇於㧅；又令之以四四揲之，又奇一，亦歸奇於㧅。與前掛一併三度揲，通有四㧅，乃得一、一、三、一。其掛一者，乘用數圖左上用數一十二；其二揲㧅一者，乘左副用數二十四；其三揲㧅三者，乘左次用數四，得一十二；其四揲一者，乘左下用數九。}{Next have the diviner count them off 2 at a time. The 33 likewise leave a residue of 1, so put the residue back between the fingers. Then have the diviner count them off 3 at a time. The 33 must leave a residue of 3, so put the residue back between the fingers too. Then have the diviner count them off 4 at a time. Again there is a residue of 1, which likewise goes back between the fingers. The 1 hung up before and the 3 counts make 4 pinches in all, giving 1, 1, 3, and 1. The 1 hung up multiplies the use number 12 at the top left of the diagram of the use numbers. The pinch of 1 from counting off by 2 multiplies the use number 24 at the side on the left. The pinch of 3 from counting off by 3 multiplies the use number 4 at the next place on the left, giving 12. The 1 from counting off by 4 multiplies the use number 9 at the bottom left.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip1.1pt\hfil#&#\hfil&#\hfil\hskip1.1pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip17.2pt\hfil#&#\hfil&#\hfil\hskip17.2pt}{\RodInt{1}&&\kern4pt\BoardZh{掛一}&\RodInt{12}&&&1&&\kern4pt\BoardEn{the one hung up}&12&&\cr
\RodInt{1}&&\kern4pt\BoardZh{㧅}&\RodInt{24}&&&1&&\kern4pt\BoardEn{between the fingers}&24&&\cr
\RodInt{3}&&\kern4pt\BoardZh{㧅}&\RodInt{4}&&&3&&\kern4pt\BoardEn{between the fingers}&4&&\cr
\RodInt{1}&&\kern4pt\BoardZh{㧅}&\RodInt{9}&&&1&&\kern4pt\BoardEn{between the fingers}&9&&\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{用數}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{use number}\hfil\cr
}{190pt}{{\color{black!70}左行三㧅謂之三變}\par The three times between the fingers in the left column are called the three changes.}}%
}{}
\Unit{shushu-003.41}{3.41}{掛一得一十二，㧅一得二十四，㧅三得一十二，又㧅一得九，並為總數。}{From hanging up 1 comes 12, from the pinch of 1 comes 24, from the pinch of 3 comes 12, and from the other pinch of 1 comes 9. Put them together for the total number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{12}&&&12&&\cr
\RodInt{9}&&&9&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-003.42}{3.42}{併此四總，得五十七，不問所握幾何，乃滿衍母一十二去之，得不滿者九{\zhsmall 或使知其所握五十七，亦滿衍母去之，亦只得九數}，以為實，用三才衍法約之，得三，乃畫少陽單爻{\zhsmall 或不滿得八、得七為實，皆命為三}。他皆倣此。}{Add these 4 totals to get 57. No matter how many stalks were held, remove the extension modulus 12 as often as it fits. What is left is 9 [Note: or suppose one knows that there were 57 in the hand; remove the extension modulus as often as it fits, and one still gets only 9]. Take that as the dividend and divide it by the Three Powers extension divisor. This gives 3, so draw the single line of young yang [Note: if what is left for the dividend is instead 8 or 7, call either of them 3 as well]. The rest follow this example.}
\Unit{shushu-003.43}{3.43}{術意謂揲二、楪三、楪四者，凡三度，復以三十三從頭數揲之，故曰「三變而成爻」；既卦有六爻，必有十八變，故曰「十有八變而成卦」。}{The point of the method is that counting off by 2, by 3, and by 4 makes 3 rounds, each time counting off the 33 again from the beginning. So it says, ``In 3 changes a line is formed.'' Since a hexagram has 6 lines, there must be 18 changes. That is why it says, ``In 18 changes a hexagram is formed.''}
\Unit{shushu-003.44}{3.44}{按：此條强援蓍卦牽附衍數，致本法反晦。今以本法列於前，則其弊自見矣。}{[Siku editors: This item forcibly drags in milfoil divination and hexagrams to tack them onto the extension numbers, making the fundamental method obscure instead. Now that we have placed the fundamental method before it, the flaw shows for itself.]}
\Problem{2}{Accumulated Time for a Coincidence in the Old Calendar}
\UnitHead{shushu-003.45}{3.45}{古厯會積}{Accumulated Time for a Coincidence in the Old Calendar}
\Unit{shushu-004.1}{4.1}{問：古厯冬至以三百六十五日四分日之一，朔䇿以二十九日九百四十分日之四百九十九，甲子以六十日，各為一周。假令至淳祐丙午十一月丙辰朔，初五日庚申冬至，初九日甲子，欲求古厯氣朔甲子一會積年、積月、積日及厯過、未至年數各幾何？}{Question: In the old calendar, the winter solstice has a cycle of \(365\tfrac{1}{4}\) days, the new-moon interval one of \(29\tfrac{499}{940}\) days, and jiazi one of 60 days. Suppose that on reaching the 11th month of the bingwu year of Chunyou, the new moon is on bingchen, the winter solstice is on the 5th day, gengshen, and jiazi is on the 9th day. One wishes to find how many accumulated years, months, and days there are in 1 cycle of coincidence of qi, new moon, and jiazi in the old calendar, and how many years of the calendar have elapsed and how many are still to come.}
\Unit{shushu-004.2}{4.2}{按此題嵗實、朔䇿皆古法用數，淳祐丙午嵗合朔、冬至干支乃宋開禧法所步，題數已不相𫎇，即推算無誤，亦未合，况不能無誤耶？}{[Siku editors: In this problem both the year length and the lunation are numbers used in the ancient method, whereas the stem-and-branch dates of the conjunction new moon and winter solstice in the bingwu year of Chunyou were computed by the Song Kaixi method. The numbers in the problem already fail to match one another, so even if the calculation had no mistakes it still would not agree. How much less when it cannot avoid mistakes?]}
\Unit{shushu-004.3}{4.3}{荅曰：一會積一萬八千二百四十年，二十二萬五千六百月，六百六十六萬二千一百六十日。厯過九千一百六十三年，未至九千七十七年。按荅數皆不合。}{Answer: In 1 cycle of coincidence there are 18,240 accumulated years, 225,600 months, and 6,662,160 days. In the calendar, 9,163 years have elapsed and 9,077 are still to come. [Siku editors: None of the numbers in the answer agrees.]}
\Unit{shushu-004.4}{4.4}{術曰：同前。置問數，{\zhsmall 有分者通之，互乘之，得通數。}求總等，不約一位，約衆位，各得元法。連環求等，約竒弗約偶，各得定母。{\zhsmall 本題欲求一會，不復乘偶。}以定相乘為衍母，定除母得衍數，滿定去衍得竒，以大衍入之得乘率，以乘衍數得泛用數。併諸泛以課衍母，如泛内多倍數者損之。乃驗元數竒偶同類處，各損半倍，{\zhsmall 或三位同類者，三約衍母損泛。}各得正用。然後推氣朔不及，或所遇甲子日數，乘正用，加减之為總，滿衍去之，餘為所求厯過率實，如紀元法而一為厯過。以氣元法除衍母，得一會積年；以氣周日刻乘一會年，得一會積日；以朔元法除衍母，得一會積月數。}{Method: As before. Set out the numbers in the question (Convert those with fractional parts and cross-multiply to get the converted numbers) and seek the general common measure. Leave 1 position unreduced and reduce the others to get the original divisor at each position. Seek the common measures in linked rings, reducing the odd, not the even, to get each definite modulus. (This problem asks for 1 cycle of coincidence, so do not multiply back the even.) Multiply the definite moduli together for the extension modulus. Divide the modulus by each definite modulus to get its extension number. Remove each definite modulus from its extension number as often as it fits to get the residue. Enter it by the Great Extension to get the multiplier, and multiply the extension number by it to get the general use number. Add the general use numbers and check the sum against the extension modulus. If they contain extra multiples of the modulus, take them away. Then check the original numbers, odd and even, for positions of the same kind, and subtract half a modulus from each (if 3 positions are of the same kind, divide the extension modulus by 3 and subtract that from the general use numbers) to get each correct use number. Then reckon the qi and new-moon shortfalls, or the number of days to the jiazi in question. Multiply the correct use numbers by these, and add or subtract to make the total. Remove the extension modulus as often as it fits. The remainder is the dividend for the rate sought for elapsed calendar years. Divide by the original cycle divisor to get the elapsed calendar years. Divide the extension modulus by the original qi divisor to get the accumulated years in 1 cycle of coincidence. Multiply the years in 1 cycle of coincidence by the days and ke in a qi cycle to get the accumulated days in 1 cycle of coincidence. Divide the extension modulus by the original new-moon divisor to get the accumulated months in 1 cycle of coincidence.}
\Unit{shushu-004.5}{4.5}{按「如紀元法而一」、「以氣元法除衍母」二語皆誤，故得數不合，皆當以氣分為法，葢氣分即嵗實分也。}{[Siku editors: Both phrases ``divide by the cycle original divisor'' and ``divide the extension modulus by the qi original divisor'' are wrong, so the numbers you get do not agree. Both should take the qi parts as the divisor, since the qi parts are simply the year-length parts.]}
\Unit{shushu-004.6}{4.6}{右本題問氣朔甲子相距日數，係開禧厯推倒，或甲子日在氣朔之間，及非十一月前後者，其總數必滿母，贅去之，所得厯過年數，尾位雖倫，首位必異。今設問以明大衍之理，初不計其前多後少之厯過。}{The number of days separating the qi, new moon, and jiazi asked about in the problem above was reckoned backward by the Kaixi calendar. If the jiazi day falls between the qi and the new moon, or is not around the eleventh month, the total number will necessarily reach the modulus and have the excess removed, so in the elapsed years you get, although the trailing places match, the leading places must differ. Here I have set up the problem to show the principle of the Great Extension, without reckoning at all whether the elapsed years are greater before or smaller after.}
\Unit{shushu-004.7}{4.7}{按此數語，葢因得數不合而自解之。然算家終以得數為凖，得數不合，則無以取信於人矣。}{[Siku editors: These remarks are clearly his way of explaining himself away because the numbers he got did not agree. Yet mathematicians ultimately take the numbers you get as the standard. If the numbers do not agree, there is no way to win people's trust.]}
\Unit{shushu-004.8}{4.8}{草曰：置問數，冬至三百六十五日四分日之一，朔䇿二十九日九百四十分日之四百九十九，甲子六十日，各通分内子，互乘之，列三等位，具圖如後。}{Working: Set out the numbers in the question: \(365\tfrac{1}{4}\) days for the winter solstice, \(29\tfrac{499}{940}\) days for the new-moon interval, and 60 days for jiazi. Convert each into parts and add in the numerator, cross-multiply, and set them out in 3 corresponding positions, as shown in the diagram below.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip1.1pt\hfil#&#\hfil&#\hfil\hskip1.1pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip2.9pt\hfil#&#\hfil&#\hfil\hskip2.9pt&\hskip14pt\hskip28.4pt\hfil#&#\hfil&#\hfil\hskip28.4pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{甲子}\hfil&\multispan3\kern14pt\hfil\BoardZh{朔䇿}\hfil&\multispan3\kern14pt\hfil\BoardZh{冬至}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{jiazi}\hfil&\multispan3\kern14pt\hfil\BoardEn{new-moon interval}\hfil&\multispan3\kern14pt\hfil\BoardEn{winter solstice}\hfil\cr
\RodInt{60}&&&\RodInt{29}&&&\RodInt{365}&&\kern4pt\BoardZh{日}&60&&&29&&&365&&\kern4pt\BoardEn{days}\cr
\RodInt{0}&&&\RodInt{499}&&&\RodInt{1}&&\kern4pt\BoardZh{子}&0&&&499&&&1&&\kern4pt\BoardEn{numerator}\cr
\RodInt{0}&&&\RodInt{940}&&&\RodInt{4}&&\kern4pt\BoardZh{母}&0&&&940&&&4&&\kern4pt\BoardEn{denominator}\cr
}{190pt}{}}%
}{}
\Unit{shushu-004.9}{4.9}{冬至得一千四百六十一，朔實得二萬七千七百五十九，甲子無母，只是六十。列三行互乘之，具圖如後。}{For the winter solstice this gives 1,461; for the new-moon dividend, 27,759. Jiazi has no denominator. It is just 60. Set them out in 3 columns and cross-multiply, as shown in the diagram below.}
\Board{法元圖\quad\emph{Diagram of the divisors and original numbers}}{\BoardFit{\BoardMark{o0}\BoardLine{r0.1.1}{l0.0.2}{o0}\BoardLine{r0.0.1}{l0.1.2}{o0}\BoardLine{r0.0.0}{l0.1.1}{o0}\BoardLine{r0.0.0}{l0.1.2}{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\BoardLine{r0.3.0}{l0.2.2}{o0}\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{60&&&27,759&&\kern4pt\BoardEn{new moon, converted}&1,461&&\kern4pt\BoardEn{qi, converted}\cr
&&&940&&\kern4pt\BoardEn{denominator}&4&&\kern4pt\BoardEn{denominator}\cr
111,036&&&&&&1,373,340&&\cr
12&&\kern4pt\BoardEn{general common measure}&&&&\multispan3\kern14pt\hfil\BoardEn{the general common measure does not reduce the cycle parts}\hfil\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{60}&&\BoardMark{r0.0.0}&\BoardMark{l0.0.1}\RodInt{27759}&&\kern4pt\BoardZh{朔通}\BoardMark{r0.0.1}&\BoardMark{l0.0.2}\RodInt{1461}&&\kern4pt\BoardZh{氣通}\BoardMark{r0.0.2}\cr
&&&\BoardMark{l0.1.1}\RodInt{940}&&\kern4pt\BoardZh{母}\BoardMark{r0.1.1}&\BoardMark{l0.1.2}\RodInt{4}&&\kern4pt\BoardZh{母}\BoardMark{r0.1.2}\cr
\BoardMark{l0.2.0}\RodInt{111036}&&\BoardMark{r0.2.0}&&&&\BoardMark{l0.2.2}\RodInt{1373340}&&\BoardMark{r0.2.2}\cr
\BoardMark{l0.3.0}\RodInt{12}&&\kern4pt\BoardZh{總等}\BoardMark{r0.3.0}&&&&\multispan3\kern14pt\hfil\BoardZh{總等不約紀分}\hfil\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o1}\BoardLine{r1.0.0}{l1.0.1}{o1}\BoardLine{r1.0.1}{l1.0.2}{o1}\BoardLine{r1.0.0}{l1.0.2}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{225600}&&\BoardMark{r1.0.0}&\BoardMark{l1.0.1}\RodInt{9253}&&\BoardMark{r1.0.1}&\BoardMark{l1.0.2}\RodInt{114445}&&\BoardMark{r1.0.2}&225,600&&&9,253&&&114,445&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-004.10}{4.10}{以三行互乘：右得一百三十七萬三千三百四十，為氣分；中得一十一萬一千三十六，為朔分；左得二十二萬五千六百，為紀分。先求總等，得一十二，{\zhsmall 按十二乃朔分、紀分所求等數，亦可為氣分等數，故為總等。}乃存紀分一位不約，只以等一十二約氣分，得一十一萬四千四百四十五，又約朔分，得九千二百五十三，皆為元法。}{Cross-multiply the 3 columns. On the right this gives 1,373,340 for the qi parts; in the middle, 111,036 for the new-moon parts; on the left, 225,600 for the cycle parts. First seek the general common measure. This gives 12, [Siku editors: 12 is the common measure found for the new-moon and cycle parts, and it measures the qi parts as well, so it is the general common measure.] so leave the one position with the cycle parts unreduced. Use the common measure of 12 to reduce only the qi parts, giving 114,445, and the new-moon parts, giving 9,253. These are all original divisors.}
\Unit{shushu-004.11}{4.11}{乃以連環求等：次以紀元二十二萬五千六百與朔元九千二百五十三求等，得一，不約；又以紀元與氣元一十一萬四千四百四十五求等，得二百三十五，只約氣元，得四百八十七；次以氣元四百八十七與朔元九千二百五十三求等，得四百八十七，只約朔元九千二百五十三，得一十九。約偏畢，得四百八十七為氣定，得一十九為氣定，得二十二萬五千六百為紀定。以三定相乘，得二十億八千七百四十七萬六千八百，為衍母，具圖如後。}{Now seek the common measures in linked rings. Next seek the common measure of the original cycle divisor, 225,600, and the original new-moon divisor, 9,253. It is 1, so do not reduce. Then seek the common measure of the original cycle divisor and the original qi divisor, 114,445. It is 235. Reduce only the original qi divisor to get 487. Next seek the common measure of the original qi divisor, 487, and the original new-moon divisor, 9,253. It is 487. Reduce only the original new-moon divisor, 9,253, to get 19. Once the one-sided reductions are done, 487 is the definite modulus for qi, 19 is the definite modulus for qi {\zhsmall [this edition: \mbox{朔定,} of the new moon]}, and 225,600 is the definite modulus for the cycle. Multiply the 3 definite moduli together to get 2,087,476,800 for the extension modulus, as shown in the diagram below.}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{4,286,400&&\kern4pt\BoardEn{extension number for qi}&487&&\kern4pt\BoardEn{definite number for qi}\cr
109,867,200&&\kern4pt\BoardEn{extension number for the new moon}&19&&\kern4pt\BoardEn{definite number for the new moon}\cr
9,253&&\kern4pt\BoardEn{extension number for the cycle}&2,256&&\kern4pt\BoardEn{definite number for the cycle}\cr
0&&\kern4pt\BoardEn{extension number}&2,087,476,800&&\kern4pt\BoardEn{extension modulus}\cr
\multispan3\BoardStrut\hfil\BoardEn{held in the left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{held in the right column}\hfil\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4286400}&&\kern4pt\BoardZh{氣衍}&\RodInt{487}&&\kern4pt\BoardZh{氣定}\cr
\RodInt{109867200}&&\kern4pt\BoardZh{朔衍}&\RodInt{19}&&\kern4pt\BoardZh{朔定}\cr
\RodInt{9253}&&\kern4pt\BoardZh{紀衍}&\RodInt{2256}&&\kern4pt\BoardZh{紀定}\cr
\RodInt{0}&&\kern4pt\BoardZh{衍數}&\RodInt{2087476800}&&\kern4pt\BoardZh{衍母}\cr
\multispan3\BoardStrut\hfil\BoardZh{寄左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{寄右行}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-004.12}{4.12}{各以定數約衍母，各得衍數：氣得四百二十八萬六千四百，朔得一億九百八十六萬七千二百，紀得九千二百五十三，寄左行。各滿定數去之，各得竒數。}{Divide the extension modulus by each definite number to get the extension numbers: 4,286,400 for qi, 109,867,200 for the new moon, and 9,253 for the cycle. Hold them in the left column. Remove each definite number as often as it fits to get each residue.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip8.6pt\hfil#&#\hfil&#\hfil\hskip8.6pt&\hskip14pt\hskip12.3pt\hfil#&#\hfil&#\hfil\hskip12.3pt}{\RodInt{313}&&&\RodInt{487}&&&313&&&487&&\cr
\RodInt{4}&&&\RodInt{19}&&&4&&&19&&\cr
\RodInt{9253}&&&\RodInt{225600}&&&9,253&&&225,600&&\cr
\multispan3\BoardStrut\hfil\BoardZh{竒數}\hfil&\multispan3\kern14pt\hfil\BoardZh{定數}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-004.13}{4.13}{氣竒得三百一十三，朔竒得四，紀竒得九千二百五十三，各與定數用大衍求一，各得乘數，列右行，對寄左行衍數，具圖如後。}{The qi residue is 313, the new-moon residue is 4, and the cycle residue is 9,253. Use the Great Extension method of finding unity on each with its definite number to get its multiplier. Set these out in the right column, opposite the extension numbers held in the left, as shown in the diagram below.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip10.3pt\hfil#&#\hfil&#\hfil\hskip10.3pt&\hskip14pt\hskip5.6pt\hfil#&#\hfil&#\hfil\hskip5.6pt}{\RodInt{42864}&&&\RodInt{473}&&&42,864&&&473&&\cr
\RodInt{1098672}&&&\RodInt{5}&&&1,098,672&&&5&&\cr
\RodInt{9253}&&&\RodInt{172717}&&&9,253&&&172,717&&\cr
\multispan3\BoardStrut\hfil\BoardZh{衍數}\hfil&\multispan3\kern14pt\hfil\BoardZh{乘率}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{extension number}\hfil&\multispan3\kern14pt\hfil\BoardEn{multiplier}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-004.14}{4.14}{各以大數入之：氣乘率得四百七十三，朔乘率得五，紀乘率得一十七萬二千七百一十七，對左行衍數。以右行乘率對乘左行衍數：氣泛得二十億二千七百四十六萬七千二百，朔泛得五億四千九百三十三萬六千，紀泛得一十五億九千八百一十五萬四百一十，具圖如後。}{Enter each by the larger number. The multipliers are 473 for qi, 5 for the new moon, and 172,717 for the cycle, opposite the extension numbers in the left column. Multiply each extension number in the left column by the multiplier opposite it in the right. This gives the general use numbers: 2,027,467,200 for qi, 549,336,000 for the new moon, and 1,598,150,410 {\zhsmall [this edition: 1,598,150,401, as on the board]} for the cycle, as shown in the diagrams below.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{202746720}&&&202,746,720&&\cr
\RodInt{549336000}&&&549,336,000&&\cr
\RodInt{1598150401}&&&1,598,150,401&&\cr
\RodInt{4174953601}&&&4,174,953,601&&\cr
\RodInt{2087476800}&&&2,087,476,800&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&\kern4pt\BoardZh{氣不及}&\RodInt{983728800}&&\kern4pt\BoardZh{氣正用}&4&&\kern4pt\BoardEn{qi shortfall}&983,728,800&&\kern4pt\BoardEn{correct use number for qi}\cr
\RodInt{8}&&\kern4pt\BoardZh{朔不及}&\RodInt{549336000}&&\kern4pt\BoardZh{朔正用}&8&&\kern4pt\BoardEn{new-moon shortfall}&549,336,000&&\kern4pt\BoardEn{correct use number for the new moon}\cr
\RodInt{0}&&\kern4pt\BoardZh{不及數}&\RodInt{554412001}&&\kern4pt\BoardZh{紀正用}&0&&\kern4pt\BoardEn{shortfalls}&554,412,001&&\kern4pt\BoardEn{correct use number for the cycle}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-004.15}{4.15}{右列用數併之，共得四十一億七千四百九十五萬三千六百一，為泛用數，與衍母二十億八千七百四十七萬六千八百驗之，在衍母以上，就以衍母除泛，得二，乃知泛内多一倍母數，當於各用内損去所多一倍。按術驗法元圖内諸元數，奇偶同類者，各損其半。今驗法元圖，氣元尾數是五，紀元尾數是六百，為俱五同類，乃以術母二十億八千七百四十七萬六千八百折半，得一十億四千三百七十三萬八千四百，以損泛用圖内氣泛、紀泛，畢，其朔泛不損，各得氣、朔、紀正用數：其氣正用得九億八千三百七十二萬八千八百，朔正用五億四千九百三十三萬六千，紀正用五億五千四百四十一萬二千一，列為正用圖在前。}{Add the use numbers set out above. Their sum, 4,174,953,601, is the general use number. Check it against the extension modulus, 2,087,476,800. It is no less than the extension modulus, so divide the general use number by the extension modulus. This gives 2. Thus the general use numbers contain 1 extra multiple of the modulus, and that extra multiple must be taken out of the use numbers. Following the method, check the original numbers in the diagram of the original divisors. Where odd and even are of the same kind, subtract half of it from each. Now check the diagram of the original divisors: the original qi divisor ends in 5 and the original cycle divisor in 600, so they are of the same kind, both divisible by 5. Halve the modulus for the method {\zhsmall [this edition: \mbox{衍母,} extension modulus, for the 術母 of the print]}, 2,087,476,800, to get 1,043,738,400, and take it from the general use numbers for qi and the cycle in the diagram of general use numbers. Do not reduce the general use number for the new moon. This gives the correct use numbers for qi, new moon, and cycle: 983,728,800 for qi, 549,336,000 for the new moon, and 554,412,001 for the cycle. These are set out in the diagram of correct use numbers above.}
\Unit{shushu-004.16}{4.16}{既得正用數，次驗問題：十一月朔日丙辰，冬至初五日庚申，初九日甲子。乃以初一减初九甲子，餘八日，為朔不及；次以初五亦减初九甲子，餘四日，為氣不及。以二不及各乘正用，得數，具圖如後。}{Now that the correct use numbers are found, check the question. The new moon of the 11th month is on bingchen; the winter solstice is on the 5th day, gengshen; the 9th day is jiazi. Subtract the 1st day from the 9th, jiazi. The remaining 8 days are the new-moon shortfall. Next subtract the 5th day from the 9th, jiazi, as well. The remaining 4 days are the qi shortfall. Use the 2 shortfalls to multiply the correct use number for each, to get the numbers shown in the diagram below.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3934915200}&&\kern4pt\BoardZh{氣總}&3,934,915,200&&\kern4pt\BoardEn{total for qi}\cr
\RodInt{4394688000}&&\kern4pt\BoardZh{朔總}&4,394,688,000&&\kern4pt\BoardEn{total for the new moon}\cr
}{150pt}{}}%
}{}
\Unit{shushu-004.17}{4.17}{先以氣不及甲子四日，以乘氣正用數九億八千三百七十二萬八千八百，得三十九億三千四百九十一萬五千二百，為氣總；次以朔不及甲子八日數，以乘其朔正用數五億五千九百三十三萬六千，得四十三億九千四百六十八萬八千，為朔總。併之，得八十三億二千九百六十萬三千二百，為總數，滿母二十億八千七百四十七萬六千八百去之，不滿二十億六千七百一十七萬二千八百，為所求率實，具圖如後。}{First multiply the correct use number for qi, 983,728,800, by the 4 days the qi falls short of jiazi, to get 3,934,915,200 for the qi total. Next multiply the correct use number for the new moon, 559,336,000 {\zhsmall [this edition: 549,336,000, as in 4.14]}, by the 8 days the new moon falls short of jiazi, to get 4,394,688,000 for the new-moon total. Add them to get 8,329,603,200 for the total number. Remove the modulus of 2,087,476,800 as often as it fits. What is left, 2,067,172,800, is the dividend for the rate sought, as shown in the diagram below.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8329603200}&&\kern4pt\BoardZh{總數}&8,329,603,200&&\kern4pt\BoardEn{total}\cr
\RodInt{2087476800}&&\kern4pt\BoardZh{衍母}&2,087,476,800&&\kern4pt\BoardEn{extension modulus}\cr
\BoardMark{l0.2.0}\RodInt{2067172800}&&\kern4pt\BoardZh{所求率實}\BoardMark{r0.2.0}&2,067,172,800&&\kern4pt\BoardEn{dividend of the rate sought}\cr
\BoardMark{l0.3.0}\RodInt{225600}&&\kern4pt\BoardZh{紀定法}\BoardMark{r0.3.0}&225,600&&\kern4pt\BoardEn{definite divisor of the cycle}\cr
}{150pt}{}}%
}{}
\Unit{shushu-004.18}{4.18}{按求積嵗，應以甲子距冬至前之日分乘紀用數為紀總，以合朔距冬至前之日分乘朔用數為朔總，併紀總、朔總，滿衍母去之，以嵗實分除之，即已過積年。草内以冬至距甲子前之日分乘氣用數，合朔距甲子前之日分乘朔用數，併之，乃求紀周法，非求嵗周法也，故不合。}{[Siku editors: To find the accumulated years, you should multiply the day-parts by which jiazi precedes the winter solstice by the cycle use number to get the cycle total, and multiply the day-parts by which the conjunction new moon precedes the winter solstice by the new-moon use number to get the new-moon total. Add the cycle total and the new-moon total, remove the extension modulus as often as it fits, and divide by the year-length parts, and that gives the elapsed accumulated years. In the working, multiplying the day-parts by which the winter solstice precedes jiazi by the qi use number, and the day-parts by which the conjunction new moon precedes the winter solstice by the new-moon use number, and adding them is a method for finding cycle periods, not a method for finding year periods, which is why it does not agree.]}
\Unit{shushu-004.19}{4.19}{置所得率實二十億六千七百一十七萬二千八百，如法元圖紀元法二十二萬五千六百而一，得九千一百六十三年，為厯過年數。次置衍母二十億八千七百四十七萬六千八百為實，如法元圖氣元一十一萬四千四百四十五為法而一，得一萬八千二百四十年，為氣朔甲子一會積年，内减厯過九千一百六十三年，餘九千七十七年，為未至年數。次以冬至周日三百六十五日二十五刻乘積一會年一萬八千二百四十，得六百六十六萬二千一百六十日，為一會積日。又以術母為實，如法元圖朔元法九千二百五十二而一，得二十二萬五千六百月，為一會積月。合問。}{Set out the dividend found for the rate, 2,067,172,800. Divide by the original cycle divisor in the diagram of original divisors, 225,600, to get 9,163 years for the number of elapsed calendar years. Next set out the extension modulus, 2,087,476,800, as dividend. Use the original qi divisor from the diagram of original divisors, 114,445, as divisor. This gives 18,240 years, the accumulated years in 1 cycle of coincidence of qi, new moon, and jiazi. Subtract the 9,163 elapsed calendar years from it. The remaining 9,077 years are the number of years still to come. Next multiply the 18,240 accumulated years in 1 cycle of coincidence by the 365 days and 25 ke in the winter-solstice cycle to get 6,662,160 days, the accumulated days in 1 cycle of coincidence. Also take the modulus for the method {\zhsmall [this edition: \mbox{衍母,} extension modulus, as in 4.15]} as dividend, and divide by the original new-moon divisor from the diagram of original divisors, 9,252 {\zhsmall [this edition: 9,253]}, to get 225,600 months, the accumulated months in 1 cycle of coincidence. This agrees with the question.}
\Unit{shushu-004.20}{4.20}{按此紀元即紀分，以紀分除率實，乃紀周數，非已過年數也。求一會積年，當以氣分為法，以氣元為法亦誤。此二數既誤，餘數無是者矣。然題已不合，既法合，數亦不能合也。今改設一題於後，以明其法焉。}{[Siku editors: Here the cycle original is simply the cycle parts. Dividing the rate dividend by the cycle parts gives the number of cycle periods, not the number of elapsed years. To find the accumulated years of one conjunction, you should take the qi parts as divisor. Taking the qi original as divisor is also wrong. Since these two numbers are wrong, none of the remaining numbers is right. Yet the problem itself already fails to fit, so even if the method agreed, the numbers still could not agree. We now set up a revised problem below to make the method clear.]}
\Unit{shushu-004.21}{4.21}{設古法嵗實三百六十五日四分日之一，朔䇿二十九日九百四十分日之四百九十九，甲子六十日。假令十一月平朔辛巳日四百七十分日之一百一十三，冬至癸夘日子正初刻。問距前後甲子日子正初刻合朔冬至之年數各幾何？荅曰：距前八百七十六年，距後六百四十四年。}{[Siku editors: Take the old method's length of the year, \(365\tfrac{1}{4}\) days, its new-moon interval, \(29\tfrac{499}{940}\) days, and its 60 days for jiazi. Suppose the mean new moon of the 11th month is \(\tfrac{113}{470}\) of a day into xinsi, and the winter solstice is on guimao at the opening ke of the second half of the zi hour. Question: How many years back and how many years ahead do the conjunction and the winter solstice fall together on a jiazi day at the opening ke of the second half of the zi hour? Answer: 876 years back and 644 years ahead.]}
\Unit{shushu-005.1}{5.1}{法：按前法求至正用，乃以冬至癸夘距甲子後三十九日為紀餘，以日法{\zhsmall 即氣分母、朔分母相乘之數}三千七百六十分通之，得十四萬六千六百四十為紀餘分，以乘紀正用，得紀總八十一兆二千九百八十九億七千五百八十二萬六千六百四十。次以平朔辛巳距甲子十七日又四百七十分之一百一十三，與冬至距甲子三十九日相减，得二十一日又四百七十分日之三百五十七，以日法三千七百六十通之，得八萬一千八百一十六為朔餘分，以乘朔正用，得朔總四十四兆九千四百四十四億七千四百一十七萬六千。併二總數，滿衍母去之，得率實十二億零三百零四萬五千八百四十為實，以嵗實一百三十七萬三千三百四十為法除之，得八百七十六年，為距前氣朔甲子會積之年數。又以衍母為實，以嵗實分為法除之，得一千五百二十年，為前會積距後會積之年數，减去距前會積之年數，餘六百四十四年，為距後會積之年數。}{[Siku editors: Method: Follow the preceding method as far as finding the correct use numbers. Take the 39 days from jiazi to the winter solstice on guimao as the cycle remainder. Convert it by the day divisor (that is, the product of the denominators of the qi and new-moon fractions) of 3,760 parts. This gives 146,640 for the cycle remainder in parts. Multiply the correct use number for the cycle by it to get 81,298,975,826,640 for the cycle total. Next take the mean new moon on xinsi, \(17\tfrac{113}{470}\) days after jiazi, and subtract that interval from the 39 days between jiazi and the winter solstice. This gives \(21\tfrac{357}{470}\) days. Convert this by the day divisor of 3,760 to get 81,816 for the new-moon remainder in parts. Multiply the correct use number for the new moon by it to get 44,944,474,176,000 for the new-moon total. Add the 2 totals and remove the extension modulus as often as it fits. Take the resulting 1,203,045,840, the dividend for the rate, as dividend, and divide by the length of the year, 1,373,340, as divisor. This gives 876 years, the number of years from the preceding coincidence of qi, new moon, and jiazi. Then take the extension modulus as dividend and divide by the length of the year in parts as divisor to get 1,520 years, the number of years from the preceding coincidence to the following one. Subtract the number of years from the preceding coincidence. The remaining 644 years are the number of years to the following coincidence.]}
\Unit{shushu-005.2}{5.2}{既得積年，若欲還原求題中干支時刻，則以前會之積年與嵗實相乘，得三十一萬九千九百五十九為積日，滿紀法六十去之，餘三十九日，自初日起甲子，得冬至為癸夘日子正初刻。又置積日，以朔䇿日分九百四十通之為實，以朔䇿通分納子為法除之，得一萬零八百三十四為積朔，餘二萬零四百五十四，又為實，以朔䇿日分九百四十為法除之，得二十一日又九百四十分之七百一十四，約之為四百七十分日之三百五十七，為距冬至前日數，與甲子距冬至前三十九日相减，得一十七日又四百七十分日之一百一十三，為距甲子後日數，自初日起甲子，得辛巳為平朔干支，悉與題合。}{[Siku editors: Once the accumulated years are known, if one wishes to work back to the stems, branches, and times in the question, multiply the years accumulated since the preceding coincidence by the length of the year. This gives 319,959 accumulated days. Remove the cycle divisor of 60 as often as it fits, leaving 39 days. Count from jiazi on the first day. This puts the winter solstice on guimao at the opening ke of the second half of the zi hour. Then set out the accumulated days and convert them by the new-moon interval's 940 parts to the day to make the dividend. For the divisor, convert the new-moon interval into parts and add in the numerator. Divide to get 10,834 accumulated new moons, with 20,454 left over. Take that as dividend in turn, and divide by the new-moon interval's 940 parts to the day as divisor, to get \(21\tfrac{714}{940}\) days. Reduce the fraction to \(\tfrac{357}{470}\) of a day. This gives the number of days back from the winter solstice. Subtract it from the 39 days by which jiazi precedes the winter solstice to get \(17\tfrac{113}{470}\) days, the number of days after jiazi. Count from jiazi on the first day. This gives xinsi as the stem and branch of the mean new moon. It all agrees with the question.]}
\Problem{3}{Reckoning the Treasuries’ Cash Quota}
\UnitHead{shushu-005.3}{5.3}{推庫額錢}{Reckoning the Treasuries' Cash Quota}
\Unit{shushu-005.4}{5.4}{問：有外邑七庫，日納息足錢適等，遞年成貫整納。近縁見錢稀少，聽各庫照當處市陌凖解舊會。其甲庫有零錢一十文，丁、庚二庫各零四文，戊庫零六文，餘庫無零錢。甲庫所在市陌一十二文，遞减一文，至庚庫而止。欲求諸庫日息原納足錢、展省及今納舊會并大小月分各幾何？}{Question: There are 7 treasuries in outlying towns. The daily interest they pay in full cash is exactly the same. Year after year they make it up into whole guan and remit it in round sums. Lately, because ready cash is scarce, each treasury has been allowed to remit the equivalent in old notes at its local market hundred rate. Treasury A has 10 wen left over; treasuries D and G each have 4 wen left over; treasury E has 6 wen left over. None of the other treasuries has any cash left over. The market hundred rate where treasury A stands is 12 wen. It falls by 1 wen at each step, stopping at treasury G. One wishes to find how much full cash each treasury originally paid in daily interest, how much that makes when expanded at the official hundred rate, and how much it now pays in old notes, including the amounts for long and short months.}
\Unit{shushu-005.5}{5.5}{按：題意係七邑日納共錢同數，以各邑市陌數計之，或適足，或有餘，多寡不同：甲陌十二則餘十，乙陌十一、丙陌十則無餘，丁陌九則餘四，戊陌八則餘六，己陌七則無餘，庚陌六則餘四，以求共錢同數，此本術也。又問展省、舊會。按草中，展省乃官省陌以七十七為一百所展日息共錢之數；舊會乃以各陌數為一百所升日息共錢之數。二者在本術中已贅，且不明言展省、舊會用數求法，皆故為溟涬也。}{[Siku editors: The point of the problem is that the seven districts turn in the same total amount of cash each day. Reckoned by each district's market hundred rate, it is either exactly sufficient or leaves remainders of different sizes. At A's hundred rate of 12, the remainder is 10. At B's hundred rate of 11 and C's hundred rate of 10, there is no remainder. At D's hundred rate of 9, the remainder is 4. At E's hundred rate of 8, the remainder is 6. At F's hundred rate of 7, there is no remainder. At G's hundred rate of 6, the remainder is 4. From this we seek that same total amount of cash. That is the core method. It also asks for the expanded short-hundred cash and old notes. According to the working, the expanded short-hundred cash is the total daily interest cash expanded at the official short hundred of 77 as 100, and the old notes are the total daily interest cash scaled up at each hundred rate as 100. Both of these are already superfluous to the core method, and on top of that he does not clearly state how to find the use numbers for the expanded short-hundred cash and old notes. All of it is deliberately making things murky.]}
\Unit{shushu-005.6}{5.6}{荅曰：諸庫納日息足錢二十貫九百五十文。展省三十五貫文。甲庫日息舊會二百二十四貫五百一十文{\zhsmall 按應作五百文又六分文之五}，大月舊會六千七百三十七貫五百文{\zhsmall 按少二十五文}，小月舊會六千五百一十二貫九百二文{\zhsmall 按應作六千五百一十貫五百又六分文之一}。乙庫日息舊會二百四十五貫文，大月舊會七千三百五十貫文，小月舊會七千五百貫文{\zhsmall 按應作七千一百五貫}。丙庫日息舊會二百六十九貫五百文，大月舊會八千八十五貫文，小月舊會七千八百一十五貫五百文。}{Answer: Each treasury pays 20 guan 950 wen {\zhsmall [this edition: 26 guan 950 wen]} in full cash in daily interest. Expanded at the official hundred rate, it comes to 35 guan. Treasury A's daily interest in old notes is 224 guan 510 wen [Siku editors: This should read \(500\tfrac{5}{6}\) wen] {\zhsmall [this edition: 26,950 is 2,245 times 12 and 10 more, so 224 guan 500 wen in notes and 10 wen in cash; the numbers of the text are right, here and in the rest of the answer, where the editors correct them, but for the small months of B, F and G]}, its old notes for a long month are 6,737 guan 500 wen [Siku editors: This is 25 wen short], and its old notes for a short month are 6,512 guan 902 wen [Siku editors: This should read 6,510 guan \(500\tfrac{1}{6}\) wen]. Treasury B's daily interest in old notes is 245 guan, its old notes for a long month are 7,350 guan, and its old notes for a short month are 7,500 guan [Siku editors: This should read 7,105 guan]. Treasury C's daily interest in old notes is 269 guan 500 wen, its old notes for a long month are 8,085 guan, and its old notes for a short month are 7,815 guan 500 wen.}
\Unit{shushu-005.7}{5.7}{丁庫日息舊會二百九十九貫四百四文{\zhsmall 按應作四百四十四文又九分文之四}，大月舊會八千九百八十三貫三百三文{\zhsmall 按少三十文又三分文之一}，小月舊會八千六百八十三貫八百八文{\zhsmall 按少八十文又九分文之八}。戊庫日息舊會三百三十六貫八百六文{\zhsmall 按應作七十五文}，大月舊會一萬一百六貫二百四文{\zhsmall 按應作二百五十文}，小月舊會九千七百六十九貫三百六文{\zhsmall 按應作七十五文}。己庫日息舊會三百八十五貫文，大月舊會一萬一千五百五十貫文，小月舊會一萬一千一百六十貫文{\zhsmall 按少五貫}。庚庫日息舊會四百四十九貫一百四文{\zhsmall 按應作一百六十六文又分三文之二}，大月舊會一萬三千四百七十五貫文，小月舊會一萬三千二十四貫八百二文{\zhsmall 按應作二萬三千二十五貫八百三十三文又三分文之一}。}{Treasury D's daily interest in old notes is 299 guan 404 wen [Siku editors: This should read \(444\tfrac{4}{9}\) wen], its old notes for a long month are 8,983 guan 303 wen [Siku editors: This is \(30\tfrac{1}{3}\) wen short], and its old notes for a short month are 8,683 guan 808 wen [Siku editors: This is \(80\tfrac{8}{9}\) wen short]. Treasury E's daily interest in old notes is 336 guan 806 wen [Siku editors: The ending should read 75 wen], its old notes for a long month are 10,106 guan 204 wen [Siku editors: This should read 250 wen], and its old notes for a short month are 9,769 guan 306 wen [Siku editors: The ending should read 75 wen]. Treasury F's daily interest in old notes is 385 guan, its old notes for a long month are 11,550 guan, and its old notes for a short month are 11,160 guan [Siku editors: This is 5 guan short]. Treasury G's daily interest in old notes is 449 guan 104 wen [Siku editors: This should read \(166\tfrac{2}{3}\) wen], its old notes for a long month are 13,475 guan, and its old notes for a short month are 13,024 guan 802 wen [Siku editors: This should read 23,025 guan \(833\tfrac{1}{3}\) wen] {\zhsmall [this edition: 13,025 guan 802 wen]}.}
\Unit{shushu-005.8}{5.8}{術曰：以大衍求之。置甲庫市陌，以庫减庫减之，各得諸庫原陌。連環求等，約竒弗約偶{\zhsmall 按此特為等數為偶者言之，若等數為竒者，則約偶弗約竒}，得定母。諸定相乘為衍母。以定約衍母，得衍數。衍數同衍母者，去之為無{\zhsmall 無者借之同類}。其各滿定母去，餘為竒數。以竒、定用大衍求乘率，乘衍數為用數。無者，則以原數同類者求等，約衍母，得數為借數。次置有零文庫零錢數，乘本用數，併為總數，滿衍母去之，不滿為諸庫日息足錢。各大小月日數乘之，各為實，各以原陌約為舊會。}{Method: Seek it by the Great Extension. Set out treasury A's market hundred rate. Subtract treasury by treasury to get the original hundred rate for each treasury. Seek the common measures in linked rings, reducing the odd, not the even [Siku editors: This is said only when the common measure is even. If the common measure is odd, reduce the even, not the odd], to get the definite moduli. Multiply the definite moduli together for the extension modulus. Divide the extension modulus by each definite modulus to get the extension numbers. Discard any extension number equal to the extension modulus, leaving none in its place (where there is none, borrow from the same kind). From each of the others remove its definite modulus as often as it fits. The remainders are the residues. Use the residue and the definite modulus in the Great Extension to find the multiplier, and multiply the extension number by it to get the use number. Where there is none, seek the common measure of the original numbers of the same kind and divide the extension modulus by it to get the borrowed number. Next set out the amounts of leftover cash for the treasuries that have leftover wen. Multiply each by its own use number and add the products for the total number. Remove the extension modulus as often as it fits. What is left is the daily interest in full cash for each treasury. Multiply it by the number of days in a long month and by the number of days in a short month, and take each product as dividend. Divide each by the treasury's original hundred rate to get the old notes.}
\Unit{shushu-005.9}{5.9}{草曰：置甲庫市陌一十二，遞减一，得一十一為乙庫陌，十一為丙庫陌，九為丁庫陌，八為戊庫陌，七為己庫陌，六為庚庫陌，得諸庫原陌。}{Working: Set out the market hundred rate of 12 for treasury A. Subtract 1 at each step to get 11 for treasury B's hundred rate, 11 for treasury C's {\zhsmall [this edition: 10]}, 9 for treasury D's, 8 for treasury E's, 7 for treasury F's, and 6 for treasury G's. These are the original hundred rates of the treasuries.}
\UnitTag{shushu-005.10}{5.10}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip31.2pt\hfil#&#\hfil&#\hfil\hskip31.2pt}{\RodInt{12}&&\kern4pt\BoardZh{甲}&12&&\kern4pt\BoardEn{A}\cr
\RodInt{11}&&\kern4pt\BoardZh{乙}&11&&\kern4pt\BoardEn{B}\cr
\RodInt{10}&&\kern4pt\BoardZh{丙}&10&&\kern4pt\BoardEn{C}\cr
\RodInt{9}&&\kern4pt\BoardZh{丁}&9&&\kern4pt\BoardEn{D}\cr
\RodInt{8}&&\kern4pt\BoardZh{戊}&8&&\kern4pt\BoardEn{E}\cr
\RodInt{7}&&\kern4pt\BoardZh{己}&7&&\kern4pt\BoardEn{F}\cr
\RodInt{6}&&\kern4pt\BoardZh{庚}&6&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{原陌}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{original hundred rate}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-005.11}{5.11}{以連環求等約訖，甲得一，乙得十一，丙得五，丁得九，戊得八，己得七，庚得一，各為定母。立各一為子。按：此法之要在於求定，而術中獨畧之，今詳其式於後。}{Once the common measures have been sought in linked rings and the reductions are complete, the definite moduli are 1 for A, 11 for B, 5 for C, 9 for D, 8 for E, 7 for F, and 1 for G. Set up 1 as the numerator of each. [Siku editors: This method turns on finding the definite moduli, yet the directions pass over that very step. We give the procedure in detail below.]}
\Unit{shushu-005.12}{5.12}{法：列七庫陌數於前。}{[Siku editors: Method: Set out the hundred rates of the 7 treasuries above.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&\kern4pt\BoardZh{甲}&12&&\kern4pt\BoardEn{A}\cr
\RodInt{11}&&\kern4pt\BoardZh{乙}&11&&\kern4pt\BoardEn{B}\cr
\RodInt{10}&&\kern4pt\BoardZh{丙}&10&&\kern4pt\BoardEn{C}\cr
\RodInt{9}&&\kern4pt\BoardZh{丁}&9&&\kern4pt\BoardEn{D}\cr
\RodInt{8}&&\kern4pt\BoardZh{戊}&8&&\kern4pt\BoardEn{E}\cr
\RodInt{7}&&\kern4pt\BoardZh{己}&7&&\kern4pt\BoardEn{F}\cr
\RodInt{6}&&\kern4pt\BoardZh{庚}&6&&\kern4pt\BoardEn{G}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{甲}&1&&\kern4pt\BoardEn{A}\cr
\RodInt{11}&&\kern4pt\BoardZh{乙}&11&&\kern4pt\BoardEn{B}\cr
\RodInt{5}&&\kern4pt\BoardZh{丙}&5&&\kern4pt\BoardEn{C}\cr
\RodInt{9}&&\kern4pt\BoardZh{丁}&9&&\kern4pt\BoardEn{D}\cr
\RodInt{8}&&\kern4pt\BoardZh{戊}&8&&\kern4pt\BoardEn{E}\cr
\RodInt{7}&&\kern4pt\BoardZh{己}&7&&\kern4pt\BoardEn{F}\cr
\RodInt{6}&&\kern4pt\BoardZh{庚}&6&&\kern4pt\BoardEn{G}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{甲}&1&&\kern4pt\BoardEn{A}\cr
\RodInt{11}&&\kern4pt\BoardZh{乙}&11&&\kern4pt\BoardEn{B}\cr
\RodInt{5}&&\kern4pt\BoardZh{丙}&5&&\kern4pt\BoardEn{C}\cr
\RodInt{9}&&\kern4pt\BoardZh{丁}&9&&\kern4pt\BoardEn{D}\cr
\RodInt{8}&&\kern4pt\BoardZh{戊}&8&&\kern4pt\BoardEn{E}\cr
\RodInt{7}&&\kern4pt\BoardZh{己}&7&&\kern4pt\BoardEn{F}\cr
\RodInt{2}&&\kern4pt\BoardZh{庚}&2&&\kern4pt\BoardEn{G}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{甲}&1&&\kern4pt\BoardEn{A}\cr
\RodInt{1}&&\kern4pt\BoardZh{乙}&1&&\kern4pt\BoardEn{B}\cr
\RodInt{5}&&\kern4pt\BoardZh{丙}&5&&\kern4pt\BoardEn{C}\cr
\RodInt{9}&&\kern4pt\BoardZh{丁}&9&&\kern4pt\BoardEn{D}\cr
\RodInt{8}&&\kern4pt\BoardZh{戊}&8&&\kern4pt\BoardEn{E}\cr
\RodInt{7}&&\kern4pt\BoardZh{己}&7&&\kern4pt\BoardEn{F}\cr
\RodInt{1}&&\kern4pt\BoardZh{庚}&1&&\kern4pt\BoardEn{G}\cr
}{150pt}{}}%
}{{[this edition: frame 4, row 2: the calculation gives 11]}}
\UnitCont{先以甲與乙相約，無等數；與丙數相約，得等數二{\zhsmall 偶}，約丙十得五{\zhsmall 竒}；與丁數相約，得等數三{\zhsmall 奇}，約甲十二得四{\zhsmall 偶}；與戊數相約，得等數四{\zhsmall 偶}，約甲四得一{\zhsmall 奇}。甲數既為一，不能𠕂約，即為與諸數徧約畢。次以乙與下五數相約，俱無等。次以丙與下四數相約，亦俱無等。次以丁與戊、己二數相約，俱無等；與庚數相約，得等數三{\zhsmall 奇}，約庚六得二{\zhsmall 偶}。次以戊與己相約，無等；與庚相約，得等數二{\zhsmall 偶}，約庚二得一{\zhsmall 奇}。庚既為一，己亦不能與之相約，乃為連環求等畢。得定數為甲一、乙十一、丙五、丁九、戊八、己七、庚一也。後凡求定數倣此。}{First try reducing A and B against each other. There is no common measure. Try A against C. The common measure is 2 (even), and reducing C's 10 gives 5 (odd). Try A against D. The common measure is 3 (odd), and reducing A's 12 gives 4 (even). Try A against E. The common measure is 4 (even), and reducing A's 4 gives 1 (odd). A is now 1 and cannot be reduced again, so the reductions of A against all the other numbers are complete. Next try reducing B against the 5 numbers below it. None gives a common measure. Next try C against the 4 numbers below it. Again none gives a common measure. Next try D against the 2 numbers E and F. Neither gives a common measure. Try D against G. The common measure is 3 (odd), and reducing G's 6 gives 2 (even). Next try E against F. There is no common measure. Try E against G. The common measure is 2 (even), and reducing G's 2 gives 1 (odd). Now that G is 1, F cannot be reduced against it either. This completes the search for common measures in linked rings. The definite numbers are 1 for A, 11 for B, 5 for C, 9 for D, 8 for E, 7 for F, and 1 for G. Follow this in every case hereafter when seeking definite numbers.]}
\UnitTag{shushu-005.13}{5.13}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip7.2pt\hfil#&#\hfil&#\hfil\hskip7.2pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip29.3pt\hfil#&#\hfil&#\hfil\hskip29.3pt&\hskip14pt\hskip29.1pt\hfil#&#\hfil&#\hfil\hskip29.1pt}{\multispan3\BoardStrut\hfil\BoardZh{天元}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{celestial element}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite modulus}\hfil\cr
\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
\RodInt{1}&&&\RodInt{4}&&&1&&&4&&\cr
\RodInt{1}&&&\RodInt{9}&&&1&&&9&&\cr
\RodInt{1}&&&\RodInt{8}&&&1&&&8&&\cr
\RodInt{1}&&&\RodInt{7}&&&1&&&7&&\cr
\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
}{190pt}{{\color{black!70}互乘}\par Cross-multiply.}}%
}{{[this edition: row 3, right number: the calculation gives 11; row 4, right number: 5]}}
\Unit{shushu-005.14}{5.14}{先以諸定相乘，得二萬七千七百二十為衍母。次以諸定互乘諸子，甲得二萬七千七百二十，乙得二千五百二十，丙得五千五百四十四，丁得三千八百，戊得三千四百六十五，己得三千九百六十，庚得二萬七千七百二十，各為衍數。}{First multiply the definite moduli together to get 27,720 for the extension modulus. Next cross-multiply the definite moduli and the numerators to get the extension numbers: 27,720 for A, 2,520 for B, 5,544 for C, 3,800 {\zhsmall [this edition: 3,080, as on the board]} for D, 3,465 for E, 3,960 for F, and 27,720 for G.}
\UnitTag{shushu-005.15}{5.15}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.2pt\hfil#&#\hfil&#\hfil\hskip0.2pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip27.4pt\hfil#&#\hfil&#\hfil\hskip27.4pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{27720}&&&\RodInt{1}&&\kern4pt\BoardZh{甲}&27,720&&&1&&\kern4pt\BoardEn{A}\cr
\RodInt{2520}&&&\RodInt{11}&&\kern4pt\BoardZh{乙}&2,520&&&11&&\kern4pt\BoardEn{B}\cr
\RodInt{5544}&&&\RodInt{5}&&\kern4pt\BoardZh{丙}&5,544&&&5&&\kern4pt\BoardEn{C}\cr
\RodInt{3080}&&&\RodInt{9}&&\kern4pt\BoardZh{丁}&3,080&&&9&&\kern4pt\BoardEn{D}\cr
\RodInt{3465}&&&\RodInt{8}&&\kern4pt\BoardZh{戊}&3,465&&&8&&\kern4pt\BoardEn{E}\cr
\RodInt{3960}&&&\RodInt{7}&&\kern4pt\BoardZh{己}&3,960&&&7&&\kern4pt\BoardEn{F}\cr
\RodInt{27720}&&&\RodInt{1}&&\kern4pt\BoardZh{庚}&27,720&&&1&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{衍數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{extension numbers, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite moduli, right column}\hfil\cr
&&&\RodInt{27720}&&\kern4pt\BoardZh{衍母}&&&&27,720&&\kern4pt\BoardEn{extension modulus}\cr
}{190pt}{}}%
}{}
\Unit{shushu-005.16}{5.16}{次驗諸衍數，有同衍母者，皆去之，為無衍數。次各滿定母去各本衍，各得奇數：甲無，乙得一，丙得四，丁得二，戊得一，己得五，庚無，各為竒數。}{Next check the extension numbers. Remove all those equal to the extension modulus, leaving no extension number in those places. Then remove each definite modulus from its own extension number as often as it fits to get the residues: none for A, 1 for B, 4 for C, 2 for D, 1 for E, 5 for F, and none for G. These are the residues.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip4.4pt\hfil#&#\hfil&#\hfil\hskip4.4pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip12.0pt\hfil#&#\hfil&#\hfil\hskip12.0pt&\hskip14pt\hskip22.3pt\hfil#&#\hfil&#\hfil\hskip22.3pt}{\RodInt{0}&&&\RodInt{1}&&\kern4pt\BoardZh{甲}&0&&&1&&\kern4pt\BoardEn{A}\cr
\RodInt{1}&&&\RodInt{11}&&\kern4pt\BoardZh{乙}&1&&&11&&\kern4pt\BoardEn{B}\cr
\RodInt{4}&&&\RodInt{5}&&\kern4pt\BoardZh{丙}&4&&&5&&\kern4pt\BoardEn{C}\cr
\RodInt{2}&&&\RodInt{9}&&\kern4pt\BoardZh{丁}&2&&&9&&\kern4pt\BoardEn{D}\cr
\RodInt{1}&&&\RodInt{8}&&\kern4pt\BoardZh{戊}&1&&&8&&\kern4pt\BoardEn{E}\cr
\RodInt{5}&&&\RodInt{7}&&\kern4pt\BoardZh{己}&5&&&7&&\kern4pt\BoardEn{F}\cr
\RodInt{0}&&&\RodInt{1}&&\kern4pt\BoardZh{庚}&0&&&1&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{竒數}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite modulus}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-005.17}{5.17}{次驗有奇數者，得一，便以一為乘率；或得二數以上者，各以奇數於右上，定母於右下，立天元一於左上，用大衍求一之數入之，驗乘除至右上餘一而止，皆以左上所得為乘率。甲無，乙得一，丙得四，丁得五，戊得一，己得四，庚無，各為乘率。列右行，以對寄左衍數。}{Next check the places that have a residue. If it is 1, take 1 straightaway as the multiplier. If it is 2 or more, put each residue at the top right and its definite modulus at the bottom right, and set up one as the celestial element at the top left. Enter the calculation by the numbers of the Great Extension method of finding unity. Work through the multiplications and divisions until the remainder at the top right is 1, and stop. In every case take the number at the top left as the multiplier. A has none, B has 1, C has 4, D has 5, E has 1, F has 4 {\zhsmall [this edition: 3, as on the board]}, and G has none. These are the multipliers. Set them out in the right column opposite the extension numbers held in the left.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip1.4pt\hfil#&#\hfil&#\hfil\hskip1.4pt&\hskip14pt\hskip6.7pt\hfil#&#\hfil&#\hfil\hskip6.7pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip30.0pt\hfil#&#\hfil&#\hfil\hskip30.0pt&\hskip14pt\hskip36.2pt\hfil#&#\hfil&#\hfil\hskip36.2pt}{&&&\multispan3\kern14pt\hfil\BoardZh{甲}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{A}\hfil\cr
\RodInt{2520}&&&\RodInt{1}&&\kern4pt\BoardZh{乙}&2,520&&&1&&\kern4pt\BoardEn{B}\cr
\RodInt{5544}&&&\RodInt{4}&&\kern4pt\BoardZh{丙}&5,544&&&4&&\kern4pt\BoardEn{C}\cr
\RodInt{3080}&&&\RodInt{5}&&\kern4pt\BoardZh{丁}&3,080&&&5&&\kern4pt\BoardEn{D}\cr
\RodInt{3465}&&&\RodInt{1}&&\kern4pt\BoardZh{戊}&3,465&&&1&&\kern4pt\BoardEn{E}\cr
\RodInt{3960}&&&\RodInt{3}&&\kern4pt\BoardZh{己}&3,960&&&3&&\kern4pt\BoardEn{F}\cr
&&&\RodInt{0}&&\kern4pt\BoardZh{庚}&&&&0&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{衍數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{乘率右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{extension numbers, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{multipliers, right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-005.18}{5.18}{以兩行對乘之為用數：甲無，乙得二千五百二十，丙得二萬二千一百七十六，丁得一萬五千四百，戊得三千四百六十五，己得一萬一千八百八十，庚無。}{Multiply the entries opposite each other in the 2 columns for the use numbers: none for A, 2,520 for B, 22,176 for C, 15,400 for D, 3,465 for E, 11,880 for F, and none for G.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{甲}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{A}\hfil\cr
\RodInt{2520}&&\kern4pt\BoardZh{乙}&2,520&&\kern4pt\BoardEn{B}\cr
\RodInt{22176}&&\kern4pt\BoardZh{丙}&22,176&&\kern4pt\BoardEn{C}\cr
\RodInt{15400}&&\kern4pt\BoardZh{丁}&15,400&&\kern4pt\BoardEn{D}\cr
\RodInt{3465}&&\kern4pt\BoardZh{戊}&3,465&&\kern4pt\BoardEn{E}\cr
\RodInt{11880}&&\kern4pt\BoardZh{己}&11,880&&\kern4pt\BoardEn{F}\cr
\RodInt{0}&&\kern4pt\BoardZh{庚}&0&&\kern4pt\BoardEn{G}\cr
}{150pt}{}}%
}{}
\Unit{shushu-005.19}{5.19}{次推無用數者，惟甲、庚，合於同類處借之。其同類，謂原陌列而視之。}{Next, work out those that have no use number, which are only A and G. They should borrow from places of the same kind. As for those of the same kind, they mean the original hundred rates, so set them out and inspect them.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip31.2pt\hfil#&#\hfil&#\hfil\hskip31.2pt}{\RodInt{12}&&\kern4pt\BoardZh{甲}&12&&\kern4pt\BoardEn{A}\cr
\RodInt{11}&&\kern4pt\BoardZh{乙}&11&&\kern4pt\BoardEn{B}\cr
\RodInt{10}&&\kern4pt\BoardZh{丙}&10&&\kern4pt\BoardEn{C}\cr
\RodInt{9}&&\kern4pt\BoardZh{丁}&9&&\kern4pt\BoardEn{D}\cr
\RodInt{8}&&\kern4pt\BoardZh{戊}&8&&\kern4pt\BoardEn{E}\cr
\RodInt{7}&&\kern4pt\BoardZh{己}&7&&\kern4pt\BoardEn{F}\cr
\RodInt{6}&&\kern4pt\BoardZh{庚}&6&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{原陌}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{original hundred rate}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-005.20}{5.20}{今視甲一十二、庚六，皆與丙一十、戊八俱偶，為同類。其戊用數三千四百六十五，其數少，不可借；惟丙一十之用數係二萬二千一百七十六，為最多，當以借之。乃以甲一十二、丙一十、庚六求等，得二。以等數二約衍母二萬七千七百二十，得一萬三千八百六十為借數。乃减丙用二萬二千一百七十六，餘八千三百一十六為丙用數。乃以所借岀之數一萬三千八百六十為實，以原等二為法除之，得六千九百三十為甲用數。以甲用數减借岀數，餘亦得六千九百三十為庚用數。今不欲甲、庚之借數同，乃驗得岀數一萬三千八百六十可用幾約如意，乃立三，取三分之一，得四千六百二十為甲用；取三分之二，得九千二百四十為庚用。列右行。}{Now look at A's 12 and G's 6. Like C's 10 and E's 8, both are even, so they are of the same kind. E's use number, 3,465, is too small to borrow from. The use number for C's 10, 22,176, is the largest. That is the one to borrow from. Seek the common measure of A's 12, C's 10, and G's 6. It is 2. Divide the extension modulus of 27,720 by the common measure of 2 to get 13,860 for the borrowed number. Subtract it from C's use number, 22,176, leaving 8,316 as C's use number. Then take the borrowed number, 13,860, as dividend and the original common measure, 2, as divisor. Divide to get 6,930 for A's use number. Subtract A's use number from the borrowed number. This also leaves 6,930 for G's use number. Now I do not want A and G to borrow the same number, so I see what divisor of the 13,860 lent out will suit me. I set up 3. Taking \(\tfrac{1}{3}\) gives 4,620 for A's use number; taking \(\tfrac{2}{3}\) gives 9,240 for G's use number. Set them out in the right column.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip9.7pt\hfil#&#\hfil&#\hfil\hskip9.7pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip35.6pt\hfil#&#\hfil&#\hfil\hskip35.6pt&\hskip14pt\hskip23.2pt\hfil#&#\hfil&#\hfil\hskip23.2pt}{\RodInt{10}&&&\RodInt{4620}&&\kern4pt\BoardZh{甲}&10&&&4,620&&\kern4pt\BoardEn{A}\cr
\RodInt{0}&&&\RodInt{2520}&&\kern4pt\BoardZh{乙}&0&&&2,520&&\kern4pt\BoardEn{B}\cr
\RodInt{0}&&&\RodInt{8316}&&\kern4pt\BoardZh{丙}&0&&&8,316&&\kern4pt\BoardEn{C}\cr
\RodInt{4}&&&\RodInt{15400}&&\kern4pt\BoardZh{丁}&4&&&15,400&&\kern4pt\BoardEn{D}\cr
\RodInt{6}&&&\RodInt{3465}&&\kern4pt\BoardZh{戊}&6&&&3,465&&\kern4pt\BoardEn{E}\cr
\RodInt{0}&&&\RodInt{11880}&&\kern4pt\BoardZh{己}&0&&&11,880&&\kern4pt\BoardEn{F}\cr
\RodInt{4}&&&\RodInt{9240}&&\kern4pt\BoardZh{庚}&4&&&9,240&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{零數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{用數右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{odd cash, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{use numbers, right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-006.2}{6.2}{乃視諸庫有無零錢數，驗得乙丙己三庫無，先去其用數。乃以甲子戊庚四庫零錢列左行，對乘本用：甲得四萬六千二百，丁得六萬一千六百，戊得二萬七百九十，庚得三萬六千九百六十，合為總。}{Then see which treasuries have leftover cash and which do not. The 3 treasuries B, C, and F have none, so first remove their use numbers. Set out the leftover cash of the 4 treasuries A, Zi {\zhsmall [this edition: \mbox{丁,} D]}, E, and G in the left column, and multiply each amount by the use number opposite it. A gives 46,200, D gives 61,600, E gives 20,790, and G gives 36,960. Put these together for the total.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{46200}&&\kern4pt\BoardZh{甲}&46,200&&\kern4pt\BoardEn{A}\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{61600}&&\kern4pt\BoardZh{丁}&61,600&&\kern4pt\BoardEn{D}\cr
\RodInt{20790}&&\kern4pt\BoardZh{戊}&20,790&&\kern4pt\BoardEn{E}\cr
\RodInt{0}&&&0&&\cr
\RodInt{36960}&&\kern4pt\BoardZh{庚}&36,960&&\kern4pt\BoardEn{G}\cr
\multispan3\BoardStrut\hfil\BoardZh{各總}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{the totals}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-006.3}{6.3}{併此四總，得一十六萬五千五百五十，滿衍母二萬七千七百二十去之，不滿二萬六千九百五十，為所求率。以貫約為二十六貫九千五十文，為諸庫日息等數。以官省七十七陌展，得三十五貫文{\zhsmall 按官省陌以七十七為一百，故二十六貫餘展為三十五貫}，各以其庫陌紐計{\zhsmall 按庫陌紐計，即以各陌數為一百}，各得舊會零錢。各以三十日乘，為大月息；以日息减大月息，餘為小月息。合問。}{Add these 4 totals to get 165,550. Remove the extension modulus of 27,720 as often as it fits. What is left, 26,950, is the rate sought. Divide into guan to get 26 guan 9,050 wen {\zhsmall [this edition: 26 guan 950 wen]} for the treasuries' common amount of daily interest. Expand it at the official hundred rate of 77 to get 35 guan [Siku editors: At the official hundred rate, 77 counts as 100, so 26 guan and a remainder expand to 35 guan], and reckon at each treasury's hundred rate [Siku editors: To reckon at the treasury's hundred rate is to take each hundred rate as 100] to get the old notes and leftover cash for each. Multiply each amount by 30 days for the long month's interest. Subtract the daily interest from the long month's interest. What is left is the short month's interest. This agrees with the question.}
\Problem{4}{Reckoning Back from Separate Grain Sales}
\UnitHead{shushu-006.4}{6.4}{分糶推原}{Reckoning Back from Separate Grain Sales}
\Unit{shushu-006.5}{6.5}{問：有上農三人，力田所收之米，係用足斗均分，各徃他處岀糶。甲糶本郡官塲，餘三斗二升；乙糶與吉安鄉民，餘七斗；丙糶與平江𭣄戸，餘三斗。欲知共米及三人所分、各糶石幾何？荅曰：共米七百三十八石；三人各分米二百四十六石；甲糶官斛二百九十六石，乙糶安吉斛二百二十三石，丙糶平江斛一百八十二石。}{Question: There are 3 skilled farmers. They work hard in the fields and divide the rice they harvest equally, using full dou. Each goes elsewhere to sell. A sells at the official market of the home commandery and has 3 dou 2 sheng left. B sells to villagers in Ji'an {\zhsmall [this edition: \mbox{安吉,} Anji, as in the answer]} and has 7 dou left. C sells to broker households in Pingjiang and has 3 dou left. One wishes to know how much rice there is in all, how much each of the 3 gets as a share, and how many dan each sells. Answer: The total is 738 dan. Each of the 3 has a share of 246 dan of rice. A sells 296 dan by the official hu, B sells 223 dan by the Anji hu, and C sells 182 dan by the Pingjiang hu.}
\Unit{shushu-006.6}{6.6}{術曰：以大衍求之。置官塲斛率、安吉鄉斛率、平江市斛率{\zhsmall 官私共知者：官斛八斗三升，安吉鄉斛一斗一升，平江市斛一石三斗五升}為原數，求總等，不約一位，約衆位；連環求等，約竒不約偶；或猶有類數存者，有求等約彼，為復乘此。各等定母相乘為衍母，互乘為衍數，滿定去之，得竒；大衍求一，得乘率，乘衍數為用數。以各餘米乘用，併之為總，滿衍母去之，不滿為所分；以原人數乘之，為共米。}{Method: Seek it by the Great Extension. Set out the hu rates for the official market, the Anji townships, and the Pingjiang market [Note: Officials and the public alike know these rates: the official hu is 8 dou 3 sheng, the Anji township hu is 1 dou 1 sheng {\zhsmall [this edition: 1 dan 1 dou, as in 6.15]}, and the Pingjiang market hu is 1 dan 3 dou 5 sheng] as the original numbers. Seek the general common measure, leave 1 position unreduced, and reduce the others. Seek the common measures in linked rings, reducing the odd, not the even. If numbers of the same kind still remain, seek a common measure where there is one, reduce that one by it, and use it to multiply this one back. Multiply the definite moduli from the common measures together for the extension modulus. Cross-multiply for the extension numbers. Remove the definite moduli as often as they fit to get the residues. Use the Great Extension method of finding unity to get the multipliers, and multiply the extension numbers by them to get the use numbers. Multiply each use number by the rice left over and add them for the total. Remove the extension modulus as often as it fits. What is left is each share. Multiply it by the original number of people to get the total rice.}
\Unit{shushu-006.7}{6.7}{草曰：置文思院官斛八十三升，吉安州鄉一百一十升，平江府市斛一百三十升，各為其斛原率。}{Working: Set out 83 sheng for the official hu of the Wensi Institute, 110 sheng for the township measure of Ji'an Prefecture {\zhsmall [this edition: Anji]}, and 130 sheng {\zhsmall [this edition: 135, as on the board]} for the market hu of Pingjiang Prefecture. These are the original rates of the respective hu.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{83}&&\kern4pt\BoardZh{官斛}&83&&\kern4pt\BoardEn{official hu}\cr
\RodInt{110}&&\kern4pt\BoardZh{安吉斛}&110&&\kern4pt\BoardEn{Anji hu}\cr
\RodInt{135}&&\kern4pt\BoardZh{平江斛}&135&&\kern4pt\BoardEn{Pingjiang hu}\cr
\multispan3\BoardStrut\hfil\BoardZh{原數}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{original number}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-006.8}{6.8}{先以三率求總等，得一，不約{\zhsmall 按此題只一數見十，不必用復數求總等}。次以連環求等：其安吉率一百一十與平江率一百三十五求等，得五，以約平江率，得二十七{\zhsmall 按五為中數，或約偶或約奇皆可，但不約可以𠕂約者}；餘皆求等，得一，不約，各得原數。}{First find the overall common measure of the three rates. You get 1, so do not reduce [Siku editors: In this problem only one number ends in tens, so there is no need to use the repeated-number method to find an overall common measure]. Next, find common measures in a chain. Finding the common measure of the Anji rate 110 and the Pingjiang rate 135 gives 5. Reduce the Pingjiang rate by it to get 27 [Siku editors: 5 is a middle number, so reducing either the even or the odd is fine, provided you do not reduce one that can be reduced again]. For all the rest, finding common measures gives 1, so do not reduce, and each keeps its original number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{83}&&&83&&\cr
\RodInt{110}&&&110&&\cr
\RodInt{27}&&&27&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-006.9}{6.9}{以定相乘，得二十四萬六千五百一十，為衍母。各以原率約之，得二千九百七十，為官斛衍數；得二千二百四十一，為安吉州衍數；得九千一百三十，為平江斛衍數。}{Multiply the definite moduli together to get 246,510 for the extension modulus. Divide it by each original rate. This gives 2,970 for the official hu extension number, 2,241 for the Anji Prefecture extension number, and 9,130 for the Pingjiang hu extension number.}
\UnitTag{shushu-006.10}{6.10}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2970}&&\kern4pt\BoardZh{官斛}&2,970&&\kern4pt\BoardEn{official hu}\cr
\RodInt{2241}&&\kern4pt\BoardZh{安吉}&2,241&&\kern4pt\BoardEn{Anji}\cr
\RodInt{9130}&&\kern4pt\BoardZh{平江}&9,130&&\kern4pt\BoardEn{Pingjiang}\cr
\multispan3\BoardStrut\hfil\BoardZh{衍數 寄左}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{extension numbers, held on the left}\hfil\cr
\RodInt{246510}&&\kern4pt\BoardZh{衍母}&246,510&&\kern4pt\BoardEn{extension modulus}\cr
}{150pt}{}}%
}{}
\Unit{shushu-006.11}{6.11}{次以定母滿法去衍數，得不滿六十五，為官斛奇；不滿四十一，為安吉奇；不滿四，為平江奇數。}{Next remove each definite modulus from its extension number as often as it fits. What is left is 65 for the official hu residue, 41 for the Anji residue, and 4 for the Pingjiang residue.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip9.0pt\hfil#&#\hfil&#\hfil\hskip9.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip35.6pt\hfil#&#\hfil&#\hfil\hskip35.6pt&\hskip14pt\hskip12.8pt\hfil#&#\hfil&#\hfil\hskip12.8pt}{\RodInt{65}&&&\RodInt{83}&&\kern4pt\BoardZh{官斛}&65&&&83&&\kern4pt\BoardEn{official hu}\cr
\RodInt{41}&&&\RodInt{110}&&\kern4pt\BoardZh{安吉}&41&&&110&&\kern4pt\BoardEn{Anji}\cr
\RodInt{4}&&&\RodInt{27}&&\kern4pt\BoardZh{平江}&4&&&27&&\kern4pt\BoardEn{Pingjiang}\cr
\multispan3\BoardStrut\hfil\BoardZh{竒數左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residues, left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite moduli, right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-006.12}{6.12}{定母奇數各以大衍入之，求得乘數：得二十三，為官斛乘率；得五十一，為安吉乘率；得七，為平江乘率。}{Enter each definite modulus and residue by the Great Extension to find the multipliers: 23 for the official hu multiplier, 51 for the Anji multiplier, and 7 for the Pingjiang multiplier.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip1.8pt\hfil#&#\hfil&#\hfil\hskip1.8pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip13.2pt\hfil#&#\hfil&#\hfil\hskip13.2pt&\hskip14pt\hskip23.9pt\hfil#&#\hfil&#\hfil\hskip23.9pt}{\RodInt{23}&&&\RodInt{83}&&&23&&&83&&\cr
\RodInt{51}&&&\RodInt{110}&&&51&&&110&&\cr
\RodInt{7}&&&\RodInt{27}&&&7&&&27&&\cr
\multispan3\BoardStrut\hfil\BoardZh{乘數}\hfil&\multispan3\kern14pt\hfil\BoardZh{定母}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{multiplier}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite modulus}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-006.13}{6.13}{以乘率各乘寄左行衍數，得六萬八千三百一十，為官斛用數；得一十一萬四千二百九十一，為安吉用數；得六萬三千九百一十，為平江用數。}{Multiply each extension number held in the left column by its multiplier. This gives 68,310 for the official hu use number, 114,291 for the Anji use number, and 63,910 for the Pingjiang use number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip16.6pt\hfil#&#\hfil&#\hfil\hskip16.6pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{32}&&\kern4pt\BoardZh{升\ 甲}&\RodInt{68310}&&\kern4pt\BoardZh{官斛}&32&&\kern4pt\BoardEn{sheng, A}&68,310&&\kern4pt\BoardEn{official hu}\cr
\RodInt{70}&&\kern4pt\BoardZh{乙}&\RodInt{114291}&&\kern4pt\BoardZh{安吉}&70&&\kern4pt\BoardEn{B}&114,291&&\kern4pt\BoardEn{Anji}\cr
\RodInt{30}&&\kern4pt\BoardZh{丙}&\RodInt{63910}&&\kern4pt\BoardZh{平江}&30&&\kern4pt\BoardEn{C}&63,910&&\kern4pt\BoardEn{Pingjiang}\cr
\multispan3\BoardStrut\hfil\BoardZh{餘米}\hfil&\multispan3\kern14pt\hfil\BoardZh{周數}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{rice left over}\hfil&\multispan3\kern14pt\hfil\BoardEn{use number}\hfil\cr
}{190pt}{}}%
}{{[this edition: 周數 is a slip for 用數]}}
\Unit{shushu-006.14}{6.14}{次以甲餘三十二升乘官斛用數六萬八千三百一十，得二百一十八萬五千九百二十升，於上；次以乙餘七十升乘安吉用數一十一萬四千二百九十一，得八百萬三百七十升，於中；次以丙餘三十升乘平江用數六萬三千九百一十，得一百一十九萬七千三百，於下。各為總，併之，得一千二百一十萬三千五百九十升，為總數。}{Next multiply the official hu use number, 68,310, by A's remaining 32 sheng to get 2,185,920 sheng at the top. Next multiply the Anji use number, 114,291, by B's remaining 70 sheng to get 8,000,370 sheng in the middle. Next multiply the Pingjiang use number, 63,910, by C's remaining 30 sheng to get 1,197,300 {\zhsmall [this edition: 1,917,300]} at the bottom. Each is a total. Add them to get 12,103,590 sheng for the total number.}
\Unit{shushu-006.15}{6.15}{滿衍母二十四萬六千五百一十升去之，不滿二萬四千六百升，為所求率，展為二百四十六石，為三人各分米。以兄弟三人因之，得七百三十八石，為共米。置分米二百四十六石，各以官斛八斗三升、安吉斛一石一斗、平江斛一石三斗五升約之：甲得二百九十六石，餘三斗二升；乙得二百二十三石，餘七斗；丙得一百八十二石，餘三斗。各為糶過及餘米。合問。}{Remove the extension modulus of 246,510 sheng as often as it fits. What is left, 24,600 sheng, is the rate sought. Convert it to 246 dan, the share of rice for each of the 3. Multiply by 3, the number of brothers, to get 738 dan for the rice in all. Set out the share of 246 dan of rice. Divide it by the official hu of 8 dou 3 sheng, the Anji hu of 1 dan 1 dou, and the Pingjiang hu of 1 dan 3 dou 5 sheng. A gets 296 dan, with 3 dou 2 sheng left; B gets 223 dan, with 7 dou left; C gets 182 dan, with 3 dou left. These are the amounts each sold and the rice each had left. This agrees with the question.}
\UnitEnd{shushu-006.16}{6.16}{數學九章卷一上}{Mathematical Treatise in Nine Sections, Volume 1, Part 1}
\Chapter{3}{卷一下}{Volume 1, Part 2. The Great Extension (\emph{dayan})}{Volume 1, Part 2. The Great Extension (dayan)}{Volume 1, Part 2. The Great Extension (\emph{dayan})}
\Unit{shushu-007.1}{7.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-007.2}{7.2}{數學九章卷一下 宋 秦九韶 撰 大衍}{Mathematical Treatise in Nine Sections, Volume 1, Part 2. Written by Qin Jiushao of the Song. The Great Extension}
\Problem{5}{Finding the Original Dimensions for an Exact Fit}
\UnitHead{shushu-007.3}{7.3}{積足尋原}{Finding the Original Dimensions for an Exact Fit}
\Unit{shushu-007.4}{7.4}{問：欲砌基一叚，見管大小方甎、六門、城甎四色。令匠取便，或平或側，只用一色甎砌，湏要適足。匠以甎量地，計料稱：用大方料，廣多六寸，深少六寸{\zhsmall 按：即多七寸。}；用小方，廣多二寸，深少三寸{\zhsmall 按：即多八寸。}；用城甎長，廣多三寸，深少一寸{\zhsmall 按：即多一尺一寸。}；以闊，深少一寸{\zhsmall 按：即多五寸。}，廣多三寸；以厚，廣多五分，深多一寸；用六門甎長，廣三寸，深多一寸；以闊，廣多三寸，深多一寸；用厚，廣多一寸，深多一寸。皆不匼匝，未免修破甎料禆補。其四色甎：大方方一尺三寸，小方方一尺一寸，城甎長一尺二寸，闊六寸，厚二寸五分；六門長一尺，闊五寸，厚二寸。欲知基深、廣㡬何？}{Question: One wishes to pave a section of foundation. On hand are large square bricks, small square bricks, six-gate bricks, and city-wall bricks, 4 kinds in all. Let the bricklayer choose what is convenient, laying them flat or on edge, but using just 1 kind. They must fit exactly. The bricklayer measures the site with the bricks and reports in reckoning the materials: with the large square stock, the breadth is 6 cun over and the depth 6 cun short [Siku editors: That is, 7 cun over]; with the small square bricks, the breadth is 2 cun over and the depth 3 cun short [Siku editors: That is, 8 cun over]; using the length of the city-wall bricks, the breadth is 3 cun over and the depth 1 cun short [Siku editors: That is, 1 chi 1 cun over]; using their width, the depth is 1 cun short [Siku editors: That is, 5 cun over.] and the breadth is 3 cun over; using their thickness, the breadth is 5 fen over and the depth 1 cun over; using the length of the six-gate bricks, the breadth is 3 cun {\zhsmall [this edition: over by 3 cun]} and the depth 1 cun over; using their width, the breadth is 3 cun over and the depth 1 cun over; using their thickness, the breadth is 1 cun over and the depth 1 cun over. None fit all the way around, so some of the brick stock will have to be cut to fill the gaps. Of the 4 kinds of brick, the large square is 1 chi 3 cun on a side and the small square 1 chi 1 cun on a side. The city-wall brick is 1 chi 2 cun long, 6 cun wide, and 2 cun 5 fen thick; the six-gate brick is 1 chi long, 5 cun wide, and 2 cun thick. One wishes to know how much the foundation measures in depth and breadth.}
\Unit{shushu-007.5}{7.5}{按：題意謂以一尺三寸量基之廣，未餘六寸；以一尺一寸量之，餘二寸；以一尺二寸量之，餘三寸；以六寸量之，亦餘三寸；以二寸五分量之，餘五分；以一尺量之，餘三寸；以五寸量之，亦餘三寸；以二寸量之，餘一寸：以求廣也。其求深之意亦同。}{[Siku editors: The question means that measuring the breadth of the foundation by 1 chi 3 cun leaves 6 cun over at the end; measuring it by 1 chi 1 cun leaves 2 cun; by 1 chi 2 cun, 3 cun; by 6 cun, also 3 cun; by 2 cun 5 fen, 5 fen; by 1 chi 3 cun; by 5 cun, also 3 cun; and by 2 cun, 1 cun. This is how the breadth is sought. The meaning is the same for finding the depth.]}
\Unit{shushu-007.6}{7.6}{答曰：深三丈七尺一寸，廣一丈二尺三寸。}{Answer: The depth is 3 zhang 7 chi 1 cun, and the breadth is 1 zhang 2 chi 3 cun.}
\Unit{shushu-007.7}{7.7}{術曰：以大衍求之。置甎方、長、闊、厚為元數，以小者為單，起一。先求總等，存一位，約衆位{\zhsmall 列為多者，隨意立號。}，乃為元數。連環求等，約為定母。以定相乗為衍母。各定約衍母，得衍數。滿定去之，得竒。竒、定大衍，得乗率。以乗衍數，得用數。次置廣深多少數，多者乘用；少者減元數，餘以乘用。併為總，滿衍母去之，不滿得廣深。}{Method: Seek it by the Great Extension. Set out the sides of the squares and the lengths, widths, and thicknesses of the bricks as the original numbers, taking the smallest unit as 1. First seek the general common measure. Leave one place as it stands and reduce the others (as there are many entries, give them whatever labels you like); these are then the original numbers. Seek the common measures in linked rings and reduce to get the definite moduli. Multiply the definite moduli together to get the extension modulus. Divide the extension modulus by each definite modulus to get its extension number. Remove the definite modulus as often as it fits to get the residue. Use the Great Extension with the residue and definite modulus to get the multiplier. Multiply the extension number by it to get the use number. Next set out the excesses and shortfalls in breadth and depth. Multiply each excess by its use number; for a shortfall, subtract it from the original number and multiply the remainder by the use number. Add to get the total. Remove the extension modulus as often as it fits; what is left gives the breadth or depth.}
\Unit{shushu-007.8}{7.8}{草曰：置四甎方、長、闊、厚，係八數。城甎厚有分，為小者，皆通之為單。大方得一百三十分，小方得一百一十分，城甎長得一百二十分，闊得六十分，厚得二十五分；六門甎長得一百分，闊得五十分，厚得二十分。}{Working: Set out the sides of the squares and the lengths, widths, and thicknesses of the 4 kinds of brick, 8 numbers in all. The thickness of the city-wall brick has fen, the smallest unit, so convert them all to that unit. The large square gives 130 fen, the small square 110 fen; the city-wall brick gives 120 fen for length, 60 fen for width, and 25 fen for thickness; the six-gate brick gives 100 fen for length, 50 fen for width, and 20 fen for thickness.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{130}&&&130&&\cr
\RodInt{120}&&&120&&\cr
\RodInt{110}&&&110&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{50}&&&50&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{20}&&&20&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.9}{7.9}{錐行置之右。列位稍多，甎名相互，今假八音為號位。先以最少者自木二十與革二十五求等，得五，乃反約木二十為四。木四與土五十求等，得二，以約五十為二十五。木四與匏六十求等，得四，約六十為一十五。木四與竹一百求等，得四，約一百為二十五。木四與絲一百一十求等，得二，約一百一十為五十五。木四與石一百二十求等，得四，反約木四為一。以木一與金求等，得一，不約。為木與諸數求等約訖，為一變。得數具圖如後。}{Set them out on the right in awl formation. There are rather a lot of entries and the brick names recur, so I will borrow the eight sounds to label the places. Start with the smallest, Wood 20, and seek its common measure with Hide 25. This gives 5; turn back and use it to reduce Wood 20 to 4. Seek the common measure of Wood 4 and Earth 50, giving 2; divide 50 by it to get 25. Seek the common measure of Wood 4 and Gourd 60, giving 4; reduce 60 to 15. Seek the common measure of Wood 4 and Bamboo 100, giving 4; reduce 100 to 25. Seek the common measure of Wood 4 and Silk 110, giving 2; reduce 110 to 55. Seek the common measure of Wood 4 and Stone 120, giving 4; turn back and reduce Wood 4 to 1. Seek the common measure of Wood 1 and Metal, giving 1; do not reduce. This completes seeking common measures and reducing for Wood against all the other numbers, and makes the first change. All the numbers found are shown in the diagram below.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{130}&&&130&&\cr
\RodInt{120}&&&120&&\cr
\RodInt{55}&&&55&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{15}&&&15&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{15}&&&15&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{{[this edition: row 7: the calculation gives 25]}}
\Unit{shushu-007.10}{7.10}{次以革二十五與土五十{\zhsmall 按：前巳約土為二十五，次變不應復用原數，然於得數却無碍。}求等，得二十五，約五十為二。以革二十五與匏一十五求等，得五，約匏一十五為三。以革二十五與竹二十五求等，得二十五，約竹二十五為一。又以革二十五與絲五十五求等，得五，約絲五十五得一十一。以革二十五與石一百二十求等，得五，約一百二十為二十四。以革二十五與金一百三十求等，得五，約金一百三十得二十六。革與諸數徧約訖，為二變。具圖如後。}{Next seek the common measure of Hide 25 and Earth 50 [Siku editors: Earth was already reduced to 25 above, so the original number should not be used again in the next change. Still, it does not affect the result], giving 25; reduce 50 to 2. Seek the common measure of Hide 25 and Gourd 15, giving 5; reduce Gourd 15 to 3. Seek the common measure of Hide 25 and Bamboo 25, giving 25; reduce Bamboo 25 to 1. Again seek the common measure of Hide 25 and Silk 55, giving 5; reduce Silk 55 to 11. Seek the common measure of Hide 25 and Stone 120, giving 5; reduce 120 to 24. Seek the common measure of Hide 25 and Metal 130, giving 5; reduce Metal 130 to 26. This completes the reductions for Hide against all the other numbers and makes the second change. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{26}&&&26&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.11}{7.11}{乃以土二與匏三、竹一、絲一十一求等，皆得一，不約。以土二與石二十四求等，得二，及約土二得一。又不土一與金二十六求等，得一，不約。土與諸數約訖，為三變。具圖如後。}{Then seek the common measures of Earth 2 with Gourd 3, Bamboo 1, and Silk 11. They all come to 1, so do not reduce. Seek the common measure of Earth 2 and Stone 24, giving 2, and reduce Earth 2 to 1. Again, do not {\zhsmall [this edition: \mbox{以,} for the 不 of the print]} seek the common measure of Earth 1 and Metal 26; it comes to 1, so do not reduce. This completes the reductions for Earth against all the other numbers and makes the third change. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{26}&&&26&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.12}{7.12}{乃以匏三與竹一、絲十十一求等，皆得一。又以匏三與石二十四求等，得三，約石二十四為八。又匏三與金二十六求等，得一，不約。匏與諸數約訖，以為四變。}{Then seek the common measures of Gourd 3 with Bamboo 1 and Silk 10 11 {\zhsmall [this edition: \mbox{一十一,} 11]}. Both come to 1. Again seek the common measure of Gourd 3 and Stone 24, giving 3; reduce Stone 24 to 8. Again seek the common measure of Gourd 3 and Metal 26, giving 1; do not reduce. This completes the reductions for Gourd against all the other numbers and makes the fourth change.}
\Unit{shushu-007.13}{7.13}{次以竹一與絲一十一、與石二十四{\zhsmall 按：巳約為八，云二十四，誤。}、與金二十六求等，皆得一。竹與諸數約訖，為五變。次以絲一十一與石二十四{\zhsmall 按：誤同上。}、與金二十六求等，皆得一，不約，為六變。復以石二十四{\zhsmall 按：誤同上。}與金二十六求等，得二，約金二十六為一十三。至此七變，連環求等約俱畢，得數為定母。列圖如後。}{Next seek the common measures of Bamboo 1 with Silk 11, Stone 24 [Siku editors: It has already been reduced to 8; 24 is wrong], and Metal 26. They all come to 1. This completes the reductions for Bamboo against all the other numbers and makes the fifth change. Next seek the common measures of Silk 11 with Stone 24 [Siku editors: The same mistake as above.] and Metal 26. Both come to 1, so do not reduce. This makes the sixth change. Now seek the common measure of Stone 24 [Siku editors: The same mistake as above.] and Metal 26, giving 2; reduce Metal 26 to 13. With this seventh change, seeking the common measures and reducing in linked rings is all done. The numbers found are the definite moduli. They are set out in the diagram below.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13}&&&13&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.14}{7.14}{右定母，列右行，以相乗，得八萬五千八百為衍母。以各定母約衍母，各得衍數。其竹、木、土定得一者為無。}{Set out the definite moduli above in the right column and multiply them together to get 85,800 as the extension modulus. Divide the extension modulus by each definite modulus to get its extension number. For Bamboo, Wood, and Earth, whose definite moduli come to 1, there is none.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6600}&&&\RodInt{13}&&&6,600&&&13&&\cr
\RodInt{10725}&&&\RodInt{8}&&&10,725&&&8&&\cr
\RodInt{7800}&&&\RodInt{11}&&&7,800&&&11&&\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
\RodInt{28600}&&&\RodInt{3}&&&28,600&&&3&&\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
\RodInt{3532}&&&\RodInt{25}&&&3,532&&&25&&\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
&&&\RodInt{85800}&&&&&&85,800&&\cr
}{190pt}{}}%
}{{[this edition: row 7, left number: the calculation gives 3,432]}}
\Unit{shushu-007.15}{7.15}{金定一十三，得衍數六千六百；石定八，得衍數一萬七百二十五；絲定一十一，得衍數七千八百；竹定一，無衍；匏定三，得衍數二萬八千六百；土定一，無衍數；革定五五，得衍數三千四百三十二；木定一，無衍數。各滿定母去之，得竒數。}{Metal has definite modulus 13, giving extension number 6,600; Stone has definite modulus 8, giving extension number 10,725; Silk has definite modulus 11, giving extension number 7,800; Bamboo has definite modulus 1 and no extension number; Gourd has definite modulus 3, giving extension number 28,600; Earth has definite modulus 1 and no extension number; Hide has definite modulus 55 {\zhsmall [this edition: \mbox{二十五,} 25]}, giving extension number 3,432; Wood has definite modulus 1 and no extension number. For each, remove the definite modulus as often as it fits to get the residue.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&\RodInt{13}&&&9&&&13&&\cr
\RodInt{5}&&&\RodInt{8}&&&5&&&8&&\cr
\RodInt{1}&&&\RodInt{11}&&&1&&&11&&\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
\RodInt{1}&&&\RodInt{3}&&&1&&&3&&\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
\RodInt{7}&&&\RodInt{25}&&&7&&&25&&\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-007.16}{7.16}{金得竒九，石得竒四，絲得竒一，匏得竒一，草得竒七。其絲、匏得竒數一者，便以一為乗率。其金、石、革三處竒數，皆與本定母用大衍求一入之，各得乘率，列右行。}{Metal gives residue 9, Stone residue 4 {\zhsmall [this edition: 5, as on the board]}, Silk residue 1, Gourd residue 1, and Grass {\zhsmall [this edition: \mbox{革,} hide]} residue 7. For Silk and Gourd, which give residue 1, simply take 1 as the multiplier. For the residues in the 3 places, Metal, Stone, and Hide, use the Great Extension method of finding unity, entering each residue with its own definite modulus. Find the multiplier for each and set them out in the right column.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6600}&&&\RodInt{3}&&&6,600&&&3&&\cr
\RodInt{10725}&&&\RodInt{5}&&&10,725&&&5&&\cr
\RodInt{7800}&&&\RodInt{1}&&&7,800&&&1&&\cr
\RodInt{0}&&&\RodInt{0}&&&0&&&0&&\cr
\RodInt{28600}&&&\RodInt{1}&&&28,600&&&1&&\cr
\RodInt{0}&&&\RodInt{0}&&&0&&&0&&\cr
\RodInt{3432}&&&\RodInt{18}&&&3,432&&&18&&\cr
\RodInt{0}&&&\RodInt{0}&&&0&&&0&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-007.17}{7.17}{金得三，石得五，絲得一，革得一，革得一十八，各為乘率，寄左行衍數，各得為用數。}{Metal gives 3, Stone 5, Silk 1, Hide {\zhsmall [this edition: \mbox{匏,} gourd]} 1, and Hide 18, each a multiplier. Apply them to the extension numbers held in the left column; what each gives is its use number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19800}&&&19,800&&\cr
\RodInt{53625}&&&53,625&&\cr
\RodInt{7800}&&&7,800&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{28600}&&&28,600&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{61776}&&&61,776&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{85800}&&&85,800&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.18}{7.18}{凡諸用數同類者，類必多，可互借以補無者。先驗革元數二十五與木元數二十為同類，求等得五，以等五約衍母八萬五千八百，得一萬七千一百六十，乃於革用數内減出，以補木位，為木用，餘四萬四千六百一十六為革用。次驗竹元數一百與土五十為同類，以求等得五十，以等五十約衍母八萬五千八百，得一千七百一十六，亦於革用内各借與竹、土為用數，革止餘四萬一千一百八十四為用，得諸定用數。}{In every case where use numbers are of the same kind, there must be several of that kind, and they can borrow from one another to fill the places that have none. First see that Hide's original number, 25, and Wood's original number, 20, are of the same kind. Seek their common measure, giving 5. Divide the extension modulus 85,800 by the common measure 5, giving 17,160. Take that out of Hide's use number to fill Wood's place, as Wood's use number. The remaining 44,616 is Hide's use number. Next see that Bamboo's original number, 100, and Earth's 50 are of the same kind. Seek their common measure, giving 50. Divide the extension modulus 85,800 by the common measure 50, giving 1,716. Again borrow from Hide's use number, giving that amount to each of Bamboo and Earth for their use numbers. Hide is left with just 41,184 for its use number. This gives all the definite use numbers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19800}&&&19,800&&\cr
\RodInt{53625}&&&53,625&&\cr
\RodInt{7800}&&&7,800&&\cr
\RodInt{1716}&&&1,716&&\cr
\RodInt{28600}&&&28,600&&\cr
\RodInt{1716}&&&1,716&&\cr
\RodInt{41184}&&&41,184&&\cr
\RodInt{17160}&&&17,160&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.19}{7.19}{按：無用數則此條可省，借數轉生煩擾，非法也。其所以可用借補者，蓋以同類之元數，其較餘之竒偶必同，故一數可分用也。然惟元數同偶者為然，同竒則有不可用者。此題可用，因題中餘數未過小元數也。}{[Siku editors: When there is no use number, this entry can simply be left out. Borrowing numbers only creates needless trouble and is not proper method. Borrowing to fill in can work because for original numbers of the same kind, the oddness or evenness of their differences and remainders must be the same, so one number can be split up for use. Yet this holds only when the original numbers are alike in being even. When they are alike in being odd, there are cases where it cannot be used. It works in this problem because the remainders in the problem do not exceed the smaller original numbers.]}
\Unit{shushu-007.20}{7.20}{右行定用，始列錐行，假號求得，今照甎色遷次列之。}{The definite use numbers in the right column were first set out in awl formation and found under provisional labels. Now they are rearranged and set out in sequence according to the kinds of bricks.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{60}&&&\RodInt{19800}&&&60&&&19,800&&\cr
\RodInt{20}&&&\RodInt{7800}&&&20&&&7,800&&\cr
\RodInt{30}&&&\RodInt{53625}&&&30&&&53,625&&\cr
\RodInt{30}&&&\RodInt{28600}&&&30&&&28,600&&\cr
\RodInt{5}&&&\RodInt{41184}&&&5&&&41,184&&\cr
\RodInt{30}&&&\RodInt{1716}&&&30&&&1,716&&\cr
\RodInt{30}&&&\RodInt{1716}&&&30&&&1,716&&\cr
\RodInt{10}&&&\RodInt{17160}&&&10&&&17,160&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-007.21}{7.21}{旣照甎次序列用數於右行，乃驗問題所謂大方甎砌廣多六寸，小方多二寸，城甎長多三寸，城甎闊多三寸，厚多五分，六門長多三寸，闊多三寸，厚多一寸，對本用列左行，各對乘之。具圖如後。}{Once the use numbers are set out in the right column in the order of the bricks, check what the question says. In paving, the large square brick goes 6 cun over in breadth, the small square 2 cun over, the length of the city-wall brick 3 cun over, its width 3 cun over, its thickness 5 fen over, the length of the six-gate brick 3 cun over, its width 3 cun over, and its thickness 1 cun over. Set these out in the left column opposite their own use numbers and multiply each pair. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1188000}&&&1,188,000&&\cr
\RodInt{156000}&&&156,000&&\cr
\RodInt{1608750}&&&1,608,750&&\cr
\RodInt{858000}&&&858,000&&\cr
\RodInt{205920}&&&205,920&&\cr
\RodInt{51480}&&&51,480&&\cr
\RodInt{51480}&&&51,480&&\cr
\RodInt{171600}&&&171,600&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-007.22}{7.22}{兩行乗畢，金得一百一十八萬八千，絲得一十五萬六千，石得一百六十萬八千七百五十，匏得八十五萬八千，革得二十萬五千九百二十，竹得五萬一十四百八十，土亦得五萬一千四百八十，木得一十七萬一千六百。乃併前八位數，共得四百二十九萬一千二百三十分，為總。滿衍母八萬五千八百去之，不滿一千二百三十分，約之為一丈二尺三寸，為基元廣數。}{Once the 2 columns have been multiplied, Metal gives 1,188,000, Silk 156,000, Stone 1,608,750, Gourd 858,000, Hide 205,920, Bamboo 51,480 {\zhsmall [this edition: the print has 一十 for \mbox{一千]}}, Earth likewise 51,480, and Wood 171,600. Add the 8 entries above, giving 4,291,230 fen in all, the total. Remove the extension modulus 85,800 as often as it fits; what is left is 1,230 fen. Reduce it to 1 zhang 2 chi 3 cun for the original breadth of the foundation.}
\Unit{shushu-007.23}{7.23}{乃求其深。驗問題：大方砌少六寸，小方砌少三寸，城甎長砌少一寸，闊砌少一寸，厚砌多一寸，六門長砌多一寸，六門闊砌多一寸，六門厚砌多一寸，列為中行。次置諸甎元數，列為左行，課減之。具圖如後。}{Then seek its depth. Check the question: paving with the large square falls 6 cun short, the small square 3 cun short, the city-wall brick length 1 cun short, and its width 1 cun short; its thickness is 1 cun over, the six-gate brick length is 1 cun over, its width 1 cun over, and its thickness 1 cun over. Set these out in the middle column. Next set out the original numbers of the bricks in the left column and work through the subtractions. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{130}&&&\RodInt{60}&&&130&&&60&&\cr
\RodInt{110}&&&\RodInt{30}&&&110&&&30&&\cr
\RodInt{120}&&&\RodInt{10}&&&120&&&10&&\cr
\RodInt{60}&&&\RodInt{10}&&&60&&&10&&\cr
\RodInt{25}&&&\RodInt{10}&&&25&&&10&&\cr
\RodInt{100}&&&\RodInt{10}&&&100&&&10&&\cr
\RodInt{50}&&&\RodInt{10}&&&50&&&10&&\cr
\RodInt{20}&&&\RodInt{10}&&&20&&&10&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-007.24}{7.24}{今以中行多者存之，少者用減左行。存者，左行元數去之；所減者，左行餘數存之。金得七十，絲得八十，石得一百一十，匏得五十，革得一十，竹一十，土一十，本一十。具圖如後。}{Now keep the excesses in the middle column and use the shortfalls to subtract from the left column. Where a middle entry is kept, remove the original number in the left column; where a subtraction is made, keep the remainder in the left column. Metal gives 70, Silk 80, Stone 110, Gourd 50, Hide 10, Bamboo 10, Earth 10, and Root {\zhsmall [this edition: \mbox{木,} wood]} 10. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&\RodInt{0}&&&70&&&0&&\cr
\RodInt{80}&&&\RodInt{0}&&&80&&&0&&\cr
\RodInt{110}&&&\RodInt{0}&&&110&&&0&&\cr
\RodInt{50}&&&\RodInt{0}&&&50&&&0&&\cr
&&&\RodInt{10}&&&&&&10&&\cr
&&&\RodInt{10}&&&&&&10&&\cr
&&&\RodInt{10}&&&&&&10&&\cr
&&&\RodInt{10}&&&&&&10&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-007.25}{7.25}{列為左行，以對右行定用數。具圖如後。}{Set these out in the left column opposite the definite use numbers in the right column. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&\RodInt{19800}&&&70&&&19,800&&\cr
\RodInt{80}&&&\RodInt{7800}&&&80&&&7,800&&\cr
\RodInt{110}&&&\RodInt{53625}&&&110&&&53,625&&\cr
\RodInt{50}&&&\RodInt{28600}&&&50&&&28,600&&\cr
\RodInt{10}&&&\RodInt{41184}&&&10&&&41,184&&\cr
\RodInt{10}&&&\RodInt{1716}&&&10&&&1,716&&\cr
\RodInt{10}&&&\RodInt{1716}&&&10&&&1,716&&\cr
\RodInt{10}&&&\RodInt{17160}&&&10&&&17,160&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-007.26}{7.26}{以左行多餘數對乘右行用數：金得一百三十八萬六千，絲得六十二萬四千，石得五百八十九萬八千七百五十，匏得一百四十三萬，革得四十一萬一千八百四十，竹得一萬七千一百六十，土得一萬七千一百六十，木得一十七萬一千六百。具圖如後。}{Multiply the excesses and remainders in the left column by the corresponding use numbers in the right column. Metal gives 1,386,000, Silk 624,000, Stone 5,898,750, Gourd 1,430,000, Hide 411,840, Bamboo 17,160, Earth 17,160, and Wood 171,600. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1386000}&&&1,386,000&&\cr
\RodInt{624000}&&&624,000&&\cr
\RodInt{5898750}&&&5,898,750&&\cr
\RodInt{1430000}&&&1,430,000&&\cr
\RodInt{411840}&&&411,840&&\cr
\RodInt{17160}&&&17,160&&\cr
\RodInt{17160}&&&17,160&&\cr
\RodInt{171600}&&&171,600&&\cr
\RodInt{4956510}&&&4,956,510&&\cr
\RodInt{85800}&&&85,800&&\cr
}{150pt}{}}%
}{{[this edition: row 9: the calculation gives 9,956,510]}}
\Unit{shushu-007.27}{7.27}{併八位，得九百九十五萬六千五百一十分，為總。滿衍母八萬五千八百去之，不滿三千七百一十分，展為三丈七尺一寸，為基地深。}{Add the 8 entries to get 9,956,510 fen, the total. Remove the extension modulus 85,800 as often as it fits; what is left is 3,710 fen. Convert that to 3 zhang 7 chi 1 cun for the depth of the foundation.}
\Problem{6}{Reckoning Earthwork}
\UnitHead{shushu-007.28}{7.28}{推計土功}{Reckoning Earthwork}
\Unit{shushu-008.1}{8.1}{問：築堤，起四縣夫，分給里歩皆同。齊闊二丈，里法三百六十歩，歩法五尺八寸。人夫以物力差定：甲縣物力一十三萬八千六百貫，乙縣物力一十四萬六千三百貫，丙縣物力一十九萬二千五百貫，丁縣物力一十八萬四千八百貫。每力七百七十貫科一名，春程人功平方六十尺。先到縣先給。今甲、乙二縣俱畢，丙縣餘五十一丈，丁縣餘一十八丈，不及一日全功。欲知堤長及四縣夫所築各㡬何？}{Question: To build a dike, call up laborers from 4 counties and allot them equal lengths in li and bu. The uniform breadth is 2 zhang, the li conversion factor is 360 bu, and the bu conversion factor is 5 chi 8 cun. The laborers are apportioned by property assessment: county A's property assessment is 138,600 guan, county B's 146,300 guan, county C's 192,500 guan, and county D's 184,800 guan. Levy 1 laborer for every 770 guan of assessment weight. Under the spring quota, a laborer's workday is 60 square chi. Give the first county to arrive its allotment first. Now counties A and B have both finished. County C has 51 zhang left and county D 18 zhang, less than a full day's work. One wishes to know how long the dike is and how much the laborers of each of the 4 counties build.}
\Unit{shushu-008.2}{8.2}{按：題意以四縣修堤總長相同，毎日所修之長不同，以各每日所修之長計總長，或適足，或有餘，以求總長也。但不正言其數，而設堤闊數、各縣物力數、一夫力數、一夫平方數，以取每日所修堤長數，故令人不能驟觧。}{[Siku editors: The point of the problem is that the four counties build the same total length of dike, while the length each builds per day differs. Reckoning the total length by the length each builds per day is either exactly sufficient or leaves a remainder, and from this we seek the total length. However, instead of stating those numbers directly, he sets up the width of the dike, each county's property assessment, the assessment weight per laborer, and the square area per laborer to derive the length of dike built each day, so people cannot grasp it right away.]}
\Unit{shushu-008.3}{8.3}{答曰：堤長一十九里二百三十五歩五尺；甲縣夫築一千二十六丈{\zhsmall 乙、丙、丁同}；乙縣夫築一千七百六十八歩五尺六寸{\zhsmall 甲、丙、丁同}；丙縣夫築四里三百二十八歩五尺六寸{\zhsmall 甲、乙、丁同}；丁縣夫築{\zhsmall 同前三縣數}。}{Answer: The dike is 19 li 235 bu 5 chi long. The laborers of county A build 1,026 zhang (the same for B, C, and D); those of county B build 1,768 bu 5 chi 6 cun (the same for A, C, and D); those of county C build 4 li 328 bu 5 chi 6 cun (the same for A, B, and D); the laborers of county D build (the same as the amounts for the preceding 3 counties).}
\Unit{shushu-008.4}{8.4}{按：四縣所築堤長等，則丈數、歩數、里數皆同。今以三数分載三縣下，而復註以與某縣同，殊混人目。}{[Siku editors: Since the lengths of dike built by the four counties are equal, the numbers of zhang, bu, and li are all the same. Recording the three numbers separately under three counties and then adding notes saying each is the same as such-and-such a county is terribly confusing to the eye.]}
\Unit{shushu-008.5}{8.5}{術曰：置各縣力，以程功程為實；以力率乗堤齊闊為法；除之，得各縣日築復數{\zhsmall 有分者通之，互乗之，得通數}。求總等，不約一位，約衆位，曰元數。連環求等，約竒，得定母。陸續求衍數、竒數、乗率、用數。以丙、丁縣不及數乘本用，併為總數。以定母相乘為衍母，滿母去總數，得各縣分給里歩積尺數。以縣數因之，為堤長。各以里法、歩法約之，為里歩。}{Method: Set out the assessment weight of each county and use the prescribed work quota {\zhsmall [this edition: \mbox{乘,} for the second 程 of the print]} to make the dividend. Multiply the assessment rate by the uniform breadth of the dike to make the divisor. Divide to get the repeated numbers for the lengths each county builds in a day (where there are fractions, convert them and cross-multiply to get the converted numbers). Seek the general common measure. Leave one place unreduced and reduce the others. Call these the original numbers. Seek the common measures in linked rings and reduce the odd numbers to get the definite moduli. Then find in turn the extension numbers, residues, multipliers, and use numbers. Multiply the shortfalls of counties C and D by their own use numbers and add to get the total number. Multiply the definite moduli together to get the extension modulus. Remove that modulus from the total number as often as it fits, leaving the number of chi in the length allotted to each county in li and bu. Multiply by the number of counties to get the length of the dike. Divide each by the li and bu conversion factors to express it in li and bu.}
\Unit{shushu-008.6}{8.6}{草曰：置甲縣力一十三萬八千六百貫，乙縣力一十四萬六千三百貫，丙縣力一十九萬二千五百貫，丁縣力一十八萬四千八百貫，以程功六十尺徧乗之，皆以貫黙{\zhsmall 按：貫黙乃以一貫千文為法之名，與前官陌、市陌名相似}約之：甲得八百三十一萬六千尺，乙得八百七十七萬八千尺，丙得一千一百五十五萬尺，丁得一千一百八萬八千尺，各為實。次以力率七百七十貫乗堤齊闊二十尺，亦以貫黙約之，得一萬五千四百尺，為法。徧除諸各實：甲得五十四丈，乙得五十七丈，丙得七十五丈，丁得七十二丈，各為四縣衆夫每日築長率。按大衍術，命曰復數，列右行。}{Working: Set out the assessment weights: 138,600 guan for county A, 146,300 guan for county B, 192,500 guan for county C, and 184,800 guan for county D. Multiply them all by the work quota, 60 chi, and divide each by the guan hundred rate [Siku editors: The guan hundred rate is the name for taking 1 guan of 1,000 wen as the divisor. It is like the names official hundred rate and market hundred rate above]: A gives 8,316,000 chi, B 8,778,000 chi, C 11,550,000 chi, and D 11,088,000 chi, each a dividend. Next multiply the assessment rate of 770 guan by the dike's uniform breadth, 20 chi, and again divide by the guan hundred rate to get 15,400 chi as the divisor. Divide each of the dividends: A gives 54 zhang, B 57 zhang, C 75 zhang, and D 72 zhang. These are the rates for the lengths the crews of the 4 counties build in a day. Under the Great Extension method, call them the repeated numbers and set them out in the right column.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{54}&&&54&&\cr
\RodInt{57}&&&57&&\cr
\RodInt{75}&&&75&&\cr
\RodInt{72}&&&72&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-008.7}{8.7}{以復數{\zhsmall 按：前術以尾數在十以上者為復數，此數不合}求總等，得三大{\zhsmall 按：此條原本皆以丈為寸，於義無取，今皆改正}，以約三位多者，不約其少者：甲得五十四，乙得一十九，丙得二十五，丁得二十四，仍為元數。次以兩兩連環求等，各約之。}{Use the repeated numbers [Siku editors: The earlier method calls numbers whose last occupied place is 10 or more repeated numbers. These numbers do not fit.] to seek the general common measure, giving 3 large units {\zhsmall [this edition: 3 zhang]} [Siku editors: Throughout this item the original has cun for zhang. This makes no sense, so we have corrected them all]. Use it to reduce the 3 larger entries, leaving the smaller one unreduced. A gives 54, B 19, C 25, and D 24, which now serve as the original numbers. Then take them in pairs, seeking the common measures in linked rings and reducing each.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{54}&&&54&&\cr
\RodInt{19}&&&19&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{24}&&&24&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-008.8}{8.8}{按：四縣每日築長數，皆以丈為单位，非位數也。但一等數可以度盡四數，必先求總等約之，然後可以為元數。即此可見總等法不獨用於通數、復數也。}{[Siku editors: The daily lengths built by the four counties all take zhang as their unit and are not place numbers. However, because one common measure can measure all four numbers evenly, you must first find the overall common measure and reduce them before they can serve as original numbers. From this we can see that the overall common measure method is not used only for converted numbers and repeated numbers.]}
\Unit{shushu-008.9}{8.9}{先以丁、丙求等，又以丁、乙求等，皆得一，不約。次以丁、甲求等，得六，只約甲五十四，得九，不約丁。次以丙與乙求等，又以丙與甲九求等，皆得一，不約。後以乙與甲九求等，得一，不約。復驗甲九與丁二十四，猶可再約，又求等，得三，以約丁二十四，得八，復乘甲為二十七。}{First seek the common measure of D and C, then of D and B. Both come to 1, so do not reduce. Next seek the common measure of D and A, giving 6. Reduce only A, from 54 to 9; do not reduce D. Next seek the common measure of C with B, then of C with A 9. Both come to 1, so do not reduce. Last seek the common measure of B and A 9, giving 1; do not reduce. Check A 9 and D 24 again: they can still be reduced. Seek their common measure again, giving 3. Divide D 24 by it to get 8, and multiply A back to 27.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{27}&&&27&&\cr
\RodInt{19}&&&19&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{102600}&&&102,600&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-008.10}{8.10}{次以定母四位相乗，求得一十萬二千六百，為衍母。各以定母約衍母：甲得三千八百，乙得五千四百，丙得四千一百四，丁得一萬二千八百二十五，為衍數。}{Next multiply the 4 entries for the definite moduli together and find 102,600 as the extension modulus. Divide the extension modulus by each definite modulus: A gives 3,800, B 5,400, C 4,104, and D 12,825, as extension numbers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3800}&&&\RodInt{27}&&&3,800&&&27&&\cr
\RodInt{5400}&&&\RodInt{19}&&&5,400&&&19&&\cr
\RodInt{4104}&&&\RodInt{25}&&&4,104&&&25&&\cr
\RodInt{12825}&&&\RodInt{8}&&&12,825&&&8&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-008.11}{8.11}{滿定母，各去衍數：甲不滿二十，乙不滿四，丙不滿四，丁不滿一，各為竒數。}{For each extension number, remove its definite modulus as often as it fits. What is left for A is 20, for B 4, for C 4, and for D 1. These are the residues.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&\RodInt{27}&&&20&&&27&&\cr
\RodInt{4}&&&\RodInt{19}&&&4&&&19&&\cr
\RodInt{4}&&&\RodInt{25}&&&4&&&25&&\cr
\RodInt{1}&&&\RodInt{8}&&&1&&&8&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-008.12}{8.12}{以各定母與本竒數，用大衍求一術入之，各得乘率：甲得二十三，乙得五，丙得一十九，丁得一。}{Enter each definite modulus with its own residue by the Great Extension method of finding unity to get its multiplier: A gives 23, B 5, C 19, and D 1.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3800}&&&\RodInt{23}&&&3,800&&&23&&\cr
\RodInt{5400}&&&\RodInt{5}&&&5,400&&&5&&\cr
\RodInt{4104}&&&\RodInt{19}&&&4,104&&&19&&\cr
\RodInt{12825}&&&\RodInt{1}&&&12,825&&&1&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-008.13}{8.13}{以右行乗率對乘寄左行衍數：甲得八萬七千四百，乙得二萬七千，丙得七萬七千九百七十六，丁得一萬二千八百二十五，各為用數。}{Multiply each multiplier in the right column by the corresponding extension number held in the left column. A gives 87,400, B 27,000, C 77,976, and D 12,825. These are the use numbers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{87400}&&&87,400&&\cr
\RodInt{27000}&&&27,000&&\cr
\RodInt{77976}&&&77,976&&\cr
\RodInt{12825}&&&12,825&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-008.14}{8.14}{次驗四縣所築有無不及零丈尺寸：今甲、乙俱畢，為無；丙餘五十一丈，丁餘一十八丈，為有。以丙、丁二縣餘丈各乗丙、丁二用數：其丙五十一丈乗丙用七萬七千九百七十六，得三百九十七萬六千七百七十六丈，為丙總；以丁餘一十八乗丁用一萬二千八百二十五，得二十三萬八百五十丈，為丁總。併二總，得四百二十萬七千六百二十六丈，為總數。亦以丈通衍母，得一十萬二千六百丈，仍為衍母。滿去總數，不滿一千二十六丈，為所求長率。以四縣因之，得四十一百四丈，為實。以歩法五尺八寸除之，得七千七十五歩五尺，為堤長歩。以里法三百六十歩約之，得一十九里二百三十五歩五尺，為堤通長。置長率一千二十六丈，以歩法約之，得一千七百六十八歩五尺六寸；又以里法約之，得四里三百二十八歩五尺六寸，為各縣所給道里歩尺數。}{Next see whether any of the 4 counties falls short in leftover zhang, chi, or cun. Now A and B have both finished, so they have no shortfall; C has 51 zhang left and D 18 zhang, so they do. Multiply the zhang left for counties C and D by their 2 use numbers. C's 51 zhang times C's use number 77,976 gives 3,976,776 zhang as C's total. D's remaining 18 times D's use number 12,825 gives 230,850 zhang as D's total. Add the 2 totals to get 4,207,626 zhang, the total number. Convert the extension modulus to zhang as well, giving 102,600 zhang, still the extension modulus. Remove it from the total number as often as it fits; what is left, 1,026 zhang, is the length rate sought. Multiply it by the 4 counties, giving 4,104 zhang {\zhsmall [this edition: the print has 四十 for \mbox{四千]}} as the dividend. Divide by the bu conversion factor, 5 chi 8 cun, giving 7,075 bu 5 chi for the length of the dike in bu. Divide by the li conversion factor, 360 bu, giving 19 li 235 bu 5 chi for the whole length of the dike. Set out the length rate of 1,026 zhang and divide by the bu conversion factor, giving 1,768 bu 5 chi 6 cun. Divide again by the li conversion factor, giving 4 li 328 bu 5 chi 6 cun for the distance in li, bu, and chi allotted to each county.}
\Problem{7}{Working Out the Amount from the Rice Left Over}
\UnitHead{shushu-008.15}{8.15}{餘米推數}{Working Out the Amount from the Rice Left Over}
\Unit{shushu-009.1}{9.1}{問：有米鋪訴被盗去米一般三籮，皆適滿，不記細數。今左壁籮剰一合，中間籮剰一升四合，右壁籮剰一合。後獲賊，係甲、乙、丙三名。甲稱「當夜摸得馬杓，在左壁籮舀入布袋」；乙稱「踢着木履，在中籮舀入袋」；丙稱「摸得漆椀，在左邉籮舀入袋」。將歸食用，日乆不知數。索到三器：馬杓滿容一升九合，木履容一升七合，漆椀容一升二合。欲知所失米數，計贓結㫁，三盗各㡬何？答曰：共失米九石五斗六升三合。環甲米三石一斗九升二合，乙米三石一斗七升九合，丙米三石一斗九升二合。}{Question: A rice shop reports a theft of rice from 3 baskets of the same kind. All were filled exactly, but the precise amounts were not recorded. Now the basket against the left wall has 1 ge left, the middle basket has 1 sheng 4 ge left, and the basket against the right wall has 1 ge left. Later the thieves are caught: 3 men, A, B, and C. A says, ``That night I felt around and found a horse ladle, and scooped from the basket against the left wall into a cloth bag''; B says, ``I kicked against a wooden clog and scooped from the middle basket into a bag''; C says, ``I felt around and found a lacquer bowl and scooped from the basket on the left {\zhsmall [this edition: \mbox{右,} right]} into a bag.'' They took the rice home to eat, and after so long they do not know the amounts. The 3 utensils are fetched. The horse ladle holds 1 sheng 9 ge when full, the wooden clog holds 1 sheng 7 ge, and the lacquer bowl holds 1 sheng 2 ge. One wishes to know how much rice was lost, to assess what was stolen and pass judgment. How much did each of the 3 thieves take? Answer: In all, 9 dan 5 dou 6 sheng 3 ge of rice was lost. Circle {\zhsmall [this edition: \mbox{環,} ring, stands here in the print and does not belong here]} A's rice: 3 dan 1 dou 9 sheng 2 ge; B's rice: 3 dan 1 dou 7 sheng 9 ge; C's rice: 3 dan 1 dou 9 sheng 2 ge.}
\Unit{shushu-009.2}{9.2}{術曰：以大衍求之。列三器所容為元數，連環求等，約為定母，以相乘為衍母。以定各約衍母，得衍數。各滿定母去之，得竒。以竒、定用大衍求得乘率，以乘衍數，得用數。次以各剰米乗用，併之為總，滿衍母去之，不滿為毎籮米。各以剰米減之，餘為甲、乙、丙盗米。併之為共失米。}{Method: Seek it by the Great Extension. Set out what the 3 utensils hold as the original numbers. Seek the common measures in linked rings and reduce to the definite moduli. Multiply them together to get the extension modulus. Divide the extension modulus by each definite modulus to get the extension numbers. For each, remove the definite modulus as often as it fits to get the residue. Use the Great Extension with the residue and definite modulus to find the multiplier, and multiply the extension number by it to get the use number. Next multiply the rice remaining in each basket by its use number and add to get the total. Remove the extension modulus as often as it fits; what is left is the rice in each basket. Subtract the remaining rice from each; what is left is the rice A, B, and C stole. Add it up for the rice lost in all.}
\Unit{shushu-009.3}{9.3}{草曰：列三器所容一升九合、一升七合、一升二合為元數，連環求等，皆得一，不約。便以元數相乗，得三千八百七十六，為衍母。以各元數為定母，以定約衍母，得衍數：甲得二百四，乙得二百二十八，丙得三百二十三，各為衍數，列左行。以三定母甲十九、乙十七、丙十二列右行。具圖如後。}{Working: Set out the capacities of the 3 utensils, 1 sheng 9 ge, 1 sheng 7 ge, and 1 sheng 2 ge, as the original numbers. Seek the common measures in linked rings. They all come to 1, so do not reduce. Simply multiply the original numbers together to get 3,876 as the extension modulus. Take each original number as a definite modulus and divide the extension modulus by it to get the extension number. A gives 204, B 228, and C 323, each an extension number. Set them out in the left column. Set out the 3 definite moduli, A 19, B 17, and C 12, in the right column. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{204}&&&\RodInt{19}&&&204&&&19&&\cr
\RodInt{228}&&&\RodInt{17}&&&228&&&17&&\cr
\RodInt{323}&&&\RodInt{12}&&&323&&&12&&\cr
&&&\RodInt{3876}&&&&&&3,876&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.4}{9.4}{各滿定母去衍數，得竒數：甲得一十四，乙得七得七，丙得一十一。}{Remove each definite modulus from its extension number as often as it fits to get the residues: A gives 14, B gives 7, gives 7, and C gives 11.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{14}&&&\RodInt{19}&&&14&&&19&&\cr
\RodInt{7}&&&\RodInt{17}&&&7&&&17&&\cr
\RodInt{11}&&&\RodInt{12}&&&11&&&12&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.5}{9.5}{各以竒、定用大衍求一，各得乗率：甲得十五，乙得五，丙得一十一，各為乘率，列右行，對寄在行衍數。具圖如後。}{With each residue and definite modulus use the Great Extension method of finding unity to get the multiplier. A gives 15, B 5, and C 11. Set each of these multipliers out in the right column, opposite its extension number held in the other column {\zhsmall [this edition: \mbox{左,} for the 在 of the print]}. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{204}&&&\RodInt{15}&&&204&&&15&&\cr
\RodInt{228}&&&\RodInt{5}&&&228&&&5&&\cr
\RodInt{323}&&&\RodInt{11}&&&323&&&11&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.6}{9.6}{以丙行對乗之，得用數：甲得三千六十，乙得一千一百四十，丙得三千五百五十三，列右行。具圖如後。}{Use column C {\zhsmall [this edition: \mbox{兩行,} for the 丙行 of the print]} to multiply the corresponding entries to get the use numbers: A gives 3,060, B 1,140, and C 3,553. Set them out in the right column. The diagram below shows it in full.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&\RodInt{3060}&&&1&&&3,060&&\cr
\RodInt{14}&&&\RodInt{1140}&&&14&&&1,140&&\cr
\RodInt{1}&&&\RodInt{3553}&&&1&&&3,553&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.7}{9.7}{既得用數，始驗問題三籮剰米，列左行，對三人所用。以兩行對乗之：甲得三千六十，乙得一萬五千九百六十，丙得三千五百五十三。}{With the use numbers found, now check the rice left in the 3 baskets in the question. Set those amounts out in the left column, opposite the use numbers for the 3 people. Multiply the paired entries in the 2 columns: A gives 3,060, B 15,960, and C 3,553.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3060}&&&3,060&&\cr
\RodInt{15960}&&&15,960&&\cr
\RodInt{3553}&&&3,553&&\cr
\RodInt{22573}&&&22,573&&\cr
\RodInt{3876}&&&3,876&&\cr
\RodInt{3193}&&&3,193&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-009.8}{9.8}{併三數，得二萬二千五百七十三，為總數。滿衍母三千八百七十六去之，不滿三千一百九十三合，展為三石一斗九升三合，為三籮適滿細數。以左籮剰一合減之，餘三石一斗九升二合，為甲盗米，又為丙盗米。以中籮剰米一升四合減之，餘三石一斗七升九合，為乙盗米。併三人，共得九石五斗六升三合，為所失總米。合問。}{Add the 3 numbers to get 22,573 as the total number. Remove the extension modulus 3,876 as often as it fits; what is left is 3,193 ge. Convert this to 3 dan 1 dou 9 sheng 3 ge, the exact amount in each of the 3 baskets when full. Subtract the 1 ge left in the left basket. The remainder, 3 dan 1 dou 9 sheng 2 ge, is the rice A stole, and also the rice C stole. Subtract the 1 sheng 4 ge left in the middle basket. The remainder, 3 dan 1 dou 7 sheng 9 ge, is the rice B stole. Add the amounts for the 3 thieves to get 9 dan 5 dou 6 sheng 3 ge in all, the total rice lost. This agrees with the question.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3193}&&&3,193&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{3192}&&&3,192&&\cr
\RodInt{14}&&&14&&\cr
\RodInt{3179}&&&3,179&&\cr
\RodInt{9563}&&&9,563&&\cr
}{150pt}{}}%
}{}
\Problem{8}{Travel at Set Rates: Reckoning Distance}
\UnitHead{shushu-009.9}{9.9}{程行計地}{Travel at Set Rates: Reckoning Distance}
\Unit{shushu-009.10}{9.10}{問：軍師獲㨗，當早㸃差急足三名，徃都下節節走報。具：甲於前數日申末到，乙後數日未正到，丙於今日辰未到。據供：甲日行三百里，乙日行二百四十里，丙日行一百八十里。問自軍前至都里數及三人各行日數㡬何？答曰：軍前至都三千三百里。甲行一十一日，乙行一十三日四時半，丙行一十八日二時。}{Question: The army wins a victory and that morning calls up and sends 3 express couriers to run the news to the capital, stage by stage. Here are the details. A arrived some days before, at the end of shen; B arrived some days after that, at the midpoint of wei; C arrived today at chen-wei {\zhsmall [this edition: \mbox{辰末,} the end of the chen double-hour]}. By their accounts, A travels 300 li a day, B 240 li a day, and C 180 li a day. How many li is it from the front to the capital, and how many days has each of the 3 traveled? Answer: From the front to the capital it is 3,300 li. A travels 11 days, B 13 days and \(4\tfrac{1}{2}\) double hours, and C 18 days and 2 double hours.}
\Unit{shushu-009.11}{9.11}{術曰：以大衍求之。置各行里，先求總等，存一約衆，得原里。次以連環求等，約竒復乘偶，得定母。以定相乘為衍母。滿定除衍，衍得乘率，以乘衍數，得用數。次置辰刻正末，乗各行里為實，以晝六時約之，得餘里。各乗用數，併為總，滿衍母去，得所求至都里。以各日行約之，得日辰刻數。}{Method: Seek it by the Great Extension. Set out the li each travels. First seek the general common measure, leaving one number as it stands and reducing the others, to get the original distances in li. Next seek the common measures in linked rings, reducing the odd and multiplying back the even, to get the definite moduli. Multiply the definite moduli together to get the extension modulus. Remove the definite modulus from the extension number as often as it fits, then extend to get the multiplier. Multiply the extension number by it to get the use number. Next set out the times in double hours and ke, at the midpoint or end, and multiply by the li each travels for the dividend. Divide by the 6 double hours of daylight to get the remaining li. Multiply each by its use number and add to get the total. Remove the extension modulus as often as it fits; what is left is the distance in li sought to the capital. Divide by each courier's daily travel to get the numbers of days, double hours, and ke.}
\Unit{shushu-009.12}{9.12}{草曰：置甲三百里，乙二百四十里，丙一百八十里。先求總等，得六十。只存甲三百勿約，乃約乙二百四十，得四；次約丙一百八十，得三，各為元數。}{Working: Set out A's 300 li, B's 240 li, and C's 180 li. First seek the general common measure, giving 60. Keep only A's 300 unreduced. Reduce B's 240, giving 4, and then C's 180, giving 3. Each is an original number.}
\Unit{shushu-009.13}{9.13}{連環求等：}{Seek the common measures in linked rings:}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{300}&&&300&&\cr
\RodInt{4}&&&4&&\cr
\RodInt{3}&&&3&&\cr
}{150pt}{}}%
}{}
\UnitCont{先以丙、乙求等，得一，不約。次以丙、甲求等，三。於術約竒不約偶，盖以等三約三，因得一為竒，盧無衍數，乃便徑先約甲三百為一百，復以等三兼丙三為九。既丙九為竒，甲百為偶，此即是約竒弗約偶。次以一四與甲百求等，得四，以四約一百，得二十五，為甲；復以四乗乙四，得一十六，為乙，各為定母。}{First seek the common measure of C and B, giving 1, so do not reduce. Next seek the common measure of C and A, giving 3. The method is to reduce the odd, not the even. Now dividing 3 by the common measure 3 gives 1 for the odd number, and there is a risk {\zhsmall [this edition: \mbox{慮,} for the 盧 of the print]} of having no extension number. So take the shortcut of first reducing A's 300 to 100, then multiplying C's 3 back by the common measure 3 to make 9. Since C's 9 is odd and A's 100 is even, this is just what is meant by reducing the odd, not the even. Next seek the common measure of 14 {\zhsmall [this edition: \mbox{乙四,} B's 4]} and A's 100, giving 4. Divide 100 by 4, giving 25 for A, then multiply B's 4 back by 4, giving 16 for B. These are the definite moduli.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{16}&&&16&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{3600}&&&3,600&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-009.14}{9.14}{以定母相乗，得三千六百，為衍母。以各定約衍母，為衍數：甲得一百四十四，乙得二百二十五，丙得四百。}{Multiply the definite moduli together to get 3,600 as the extension modulus. Divide the extension modulus by each definite modulus to get the extension numbers: A gives 144, B 225, and C 400.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{144}&&&\RodInt{25}&&&144&&&25&&\cr
\RodInt{225}&&&\RodInt{16}&&&225&&&16&&\cr
\RodInt{400}&&&\RodInt{9}&&&400&&&9&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.15}{9.15}{術數各滿衍母去之，不滿為竒數：甲得一十九，乙得一，丙得四。}{For each of the method's numbers {\zhsmall [this edition: \mbox{衍數,} extension number]}, remove the extension modulus {\zhsmall [this edition: \mbox{定母,} definite modulus]} as often as it fits. What is left is the residue: A gives 19, B 1, and C 4.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&&&\RodInt{25}&&&19&&&25&&\cr
\RodInt{1}&&&\RodInt{16}&&&1&&&16&&\cr
\RodInt{4}&&&\RodInt{9}&&&4&&&9&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.16}{9.16}{以各竒數與定母用大衍入之，各得乘數：甲得四，乙得一，丙得七，各為乗率，列右行。}{Enter each residue and its definite modulus by the Great Extension to get the multiplier for each: A gives 4, B 1, and C 7. Set out these multipliers in the right column.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{144}&&&\RodInt{4}&&&144&&&4&&\cr
\RodInt{225}&&&\RodInt{1}&&&225&&&1&&\cr
\RodInt{400}&&&\RodInt{7}&&&400&&&7&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.17}{9.17}{以乗率對乘寄左行衍數：甲得五百七十六，乙得二百二十五，丙得二千八百，各為用數。}{Multiply the multipliers by the corresponding extension numbers held in the left column. A gives 576, B 225, and C 2,800, each a use number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{576}&&&576&&\cr
\RodInt{225}&&&225&&\cr
\RodInt{2800}&&&2,800&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-009.18}{9.18}{次置甲申末到者，其酉初為夜，此是甲以全日到，為無餘里。次置乙於未正到，乃於卯時數至未正，得四箇半時，以四半乗乙行二百四十里，得一千八十，為實，以畫六時約之，得一百八十里，為乙行不及全日之餘里。次置丙於辰未到，自卯初數至辰未，得二時，以因丙行一百八十里，得三百六十，為實，以六時除之，得六十里，為丙行不及全日之餘里。}{Next set out A, who arrived at the end of shen. Night begins at the start of you, so A arrived after a full day and has no remaining li. Next set out B, who arrived at the midpoint of wei. Count from the double hour of mao to the midpoint of wei, giving \(4\tfrac{1}{2}\) double hours. Multiply B's 240 li by \(4\tfrac{1}{2}\), giving 1,080 as the dividend. Divide by the 6 double hours marked off {\zhsmall [this edition: \mbox{晝,} for the 畫 of the print]}, giving 180 li, the remainder for B's travel short of a full day. Next set out C, who arrived at chen-wei. Count from the beginning of mao to chen-wei {\zhsmall [this edition: \mbox{辰末,} the end of chen]}, giving 2 double hours. Multiply C's 180 li by this to get 360 as the dividend. Divide by 6 double hours, giving 60 li, the remainder for C's travel short of a full day.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&\RodInt{576}&&&0&&&576&&\cr
\RodInt{180}&&&\RodInt{225}&&&180&&&225&&\cr
\RodInt{60}&&&\RodInt{2800}&&&60&&&2,800&&\cr
&&&\RodInt{0}&&&&&&0&&\cr
\RodInt{40500}&&&&&&40,500&&&&&\cr
\RodInt{168000}&&&&&&168,000&&&&&\cr
\RodInt{208500}&&&&&&208,500&&&&&\cr
\RodInt{3600}&&&&&&3,600&&&&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-009.19}{9.19}{以乙餘一百八十乗乙用二百二十五，得四萬五百於中。以丙餘六十乗丙用二千八百，得十六萬八千，加中，共得二十萬八千五百，為總。滿衍母三千六百去之，不滿三千三百里，為軍前至都里。以甲三百除之，得一十一日；以乙二百四十除之，得一十三日四時半；以丙一百八十除之，得一十八日二時。合問。}{Multiply B's remainder 180 by B's use number 225, giving 40,500 in the middle. Multiply C's remainder 60 by C's use number 2,800, giving 168,000, and add it into the middle. Together they give 208,500 as the total. Remove the extension modulus 3,600 as often as it fits; what is left is 3,300 li, the distance from the front to the capital. Divide by A's 300, giving 11 days; by B's 240, giving 13 days and \(4\tfrac{1}{2}\) double hours; and by C's 180, giving 18 days and 2 double hours. This agrees with the question.}
\Unit{shushu-009.20}{9.20}{按：凡總等數必小於連環等數，若甚大，即為連環等數，此題數是也。故再約，即用求續等法，不然不能合也。}{[Siku editors: In every case, the overall common measure must be smaller than the chained common measures. If it is too large, it becomes a chained common measure itself, as with the numbers in this problem. So when you reduce again, you immediately use the method of finding a continued common measure, or else it cannot agree.]}
\Problem{9}{Travel at Set Rates: Catching Up}
\UnitHead{shushu-009.21}{9.21}{程行相及}{Travel at Set Rates: Catching Up}
\Unit{shushu-010.1}{10.1}{問：有急足三名，甲日行三百里，乙日行二百五十里，丙日行二百里。先差丙徃他處下文字，旣兩日，又有文字，遣乙追付；已半日，復有文字，續令甲趕付乙。三人偶不相及，乃同時俱至彼所。先欲知乙果及丙、甲果及乙得日并里，次問彼處去此里數，各㡬何？}{Question: There are 3 express couriers. A travels 300 li a day, B 250 li a day, and C 200 li a day. First C is sent to another place to deliver a document. After 2 days there is another document, and B is sent after C to hand it over. After another \(\tfrac{1}{2}\) day there is yet another document, and A is sent after B to hand it to B. As it happens, the 3 do not catch up with one another, but instead all arrive at the place at the same time. One wishes to know first how many days and how many li it would actually take B to catch C and A to catch B, and then how many li that place is from here.}
\Unit{shushu-010.2}{10.2}{按：題意謂三行遲疾不同，乙後丙兩日，甲後乙半日，問㡬日㡬里可以追及。又旣及之後，三人不能同行，及各至彼處之時刻，皆與各起程之時刻相同，盖言自此至彼所行皆為整日數也。}{[Siku editors: The point of the problem is that the three travelers move at different speeds. B starts two days after C, and A starts \(\tfrac{1}{2}\) day after B, and the problem asks in how many days and li each can overtake the other. Further, after overtaking, the three cannot travel together, and the hour at which each reaches that destination is the same as the hour at which each set out. This means that the journey from here to there takes a whole number of days for each.]}
\Unit{shushu-010.3}{10.3}{答曰：乙果追及丙，八日，行二千里；甲果追及乙，二日半，行七百五十里；彼處去此三千里。}{Answer: For B actually to catch C takes 8 days and 2,000 li of travel; for A actually to catch B takes \(2\tfrac{1}{2}\) days and 750 li of travel. The place is 3,000 li from here.}
\Unit{shushu-010.4}{10.4}{術曰：以均輸求之，大衍入之。置乙己去日數，乗乙行里為實；以甲乙行里差為法，除之，得甲及乙日數辰刻；以乗甲行，得里。次置丙旣去日，乗丙行里為實；以丙乙行里差為法，除之，得乙及丙日數；以乗乙行，得里。然後置三人日行，求總等，約得原數；以連環求等，約得定母；以定相乗，得衍母；各定約衍，得衍數；滿定去衍，得竒；竒定大衍，得乗率；以乗寄衍，得用數。視甲及乙里為乙率，乙及丙里為丙率。以乙日行滿去乙率，不滿為乙餘；以丙日行滿去丙率，不滿為丙餘。以二餘各乗本用，併之為總，滿衍去之，不滿為彼去此里。}{Method: Seek it by Fair Transport, entering it by the Great Extension. Set out the days B has already traveled and multiply by the li B travels in a day to make the dividend. Take the difference between the li A and B travel in a day as the divisor and divide to get the days, double hours, and ke until A catches B. Multiply by A's daily travel to get the li. Next set out the days C has already traveled and multiply by C's daily li to make the dividend. Take the difference between C's and B's daily li as the divisor and divide to get the days until B catches C. Multiply by B's daily travel to get the li. Then set out the daily travel of the 3 couriers and seek the general common measure. Reduce to get the original numbers. Seek the common measures in linked rings and reduce to get the definite moduli. Multiply the definite moduli together to get the extension modulus. Divide it by each definite modulus to get its extension number. Remove the definite modulus from the extension number as often as it fits to get the residue. Use the Great Extension with the residue and definite modulus to get the multiplier. Multiply the extension number held aside by the multiplier to get the use number. Take the li until A catches B as B's rate and the li until B catches C as C's rate. Remove B's daily travel from B's rate as often as it fits; what is left is B's remainder. Remove C's daily travel from C's rate as often as it fits; what is left is C's remainder. Multiply the 2 remainders by their own use numbers and add to get the total. Remove the extension modulus as often as it fits; what is left is the distance in li from there to here.}
\Unit{shushu-010.5}{10.5}{草曰：置乙己去日，乘乙日行二百五十里，得一百二十五里，為實。次置甲日行三百里，減去乙行二百五十里，餘五十里，為差，法除實，得二日五十刻，甲果及乙數；以乗甲行三百里，得七百五十，為甲及乙里數。次置丙既行二百，乗丙日二百里，得四百里，為實。次置乙行二百五十里，減丙行二百里，餘五十里，為差，法除實，得八百，為乙及丙日數；以乗乙行二百五十里，得二千里，為乙得及丙之里數。已上為先欲知果及數。次列甲乙丙三名日行，求總等，得五十，先約甲丙，存得甲六、乙二百五十、丙四。}{Working: Set out the days B has already traveled. Multiply by B's 250 li a day to get 125 li for the dividend. Next set out A's 300 li a day and subtract B's travel, 250 li, leaving 50 li as the difference. Divide the dividend by this as the divisor, giving 2 days 50 ke as the time for A actually to catch B. Multiply by A's travel, 300 li, giving 750 as the number of li until A catches B. Next set out C's 200 {\zhsmall [this edition: 2 days]} for travel already done. Multiply by C's 200 li a day, giving 400 li for the dividend. Next set out B's travel, 250 li, and subtract C's travel, 200 li, leaving 50 li as the difference. Divide the dividend by this as the divisor, giving 800 {\zhsmall [this edition: 8 days]} as the number of days until B catches C. Multiply by B's travel, 250 li, giving 2,000 li as the distance B travels to catch C. These are the actual catch-up numbers one first wishes to know. Next set out the daily travel of the 3 couriers, A, B, and C, and seek the general common measure, giving 50. First reduce A and C, leaving A 6, B 250, and C 4.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&&6&&\cr
\RodInt{250}&&&250&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-010.6}{10.6}{以甲六、丙四求等，得二；以二約甲為三，復以二因丙為八。次將乙二百五十與丙八相約，得二；乃約乙為一百二十五，復以二因丙為十六。定得甲三、乙一百二十五、兩十六，為定母。}{Seek the common measure of A 6 and C 4, giving 2. Divide A by 2 to get 3, then multiply C back by 2 to get 8. Next reduce B 250 and C 8 against each other, giving 2. Then reduce B to 125 and multiply C back by 2 to get 16. This fixes A 3, B 125, and 2 entries {\zhsmall [this edition: \mbox{丙,} C]} of 16 as the definite moduli.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{125}&&&125&&\cr
\RodInt{16}&&&16&&\cr
\RodInt{6000}&&&6,000&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-010.7}{10.7}{以定相乗，得六千，為衍母；以各定約衍母，得衍數：甲得二千，乙得四十八，丙得三百七十五。求竒數。}{Multiply the definite moduli together to get 6,000 as the extension modulus. Divide the extension modulus by each definite modulus to get the extension numbers: A gives 2,000, B 48, and C 375. Seek the residues.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2000}&&&\RodInt{3}&&&2,000&&&3&&\cr
\RodInt{48}&&&\RodInt{125}&&&48&&&125&&\cr
\RodInt{375}&&&\RodInt{16}&&&375&&&16&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-010.8}{10.8}{左上二千，以甲三去之，竒二；左中四十八，即為乙竒；左下三百七十五，丙十六去之，竒也。}{From 2,000 at the top on the left, remove A's 3 as often as it fits, leaving residue 2. The 48 in the middle on the left is itself B's residue. From 375 at the bottom on the left, remove C's 16 as often as it fits, giving the residue {\zhsmall [this edition: 7, as on the board]}.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&&\RodInt{3}&&&2&&&3&&\cr
\RodInt{48}&&&\RodInt{125}&&&48&&&125&&\cr
\RodInt{7}&&&\RodInt{16}&&&7&&&16&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-010.9}{10.9}{各以大衍求，得甲二、乙一百一十二、丙七，各為乘率。}{Use the Great Extension for each, giving A 2, B 112, and C 7 as the multipliers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2000}&&&\RodInt{2}&&&2,000&&&2&&\cr
\RodInt{48}&&&\RodInt{112}&&&48&&&112&&\cr
\RodInt{375}&&&\RodInt{7}&&&375&&&7&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-010.10}{10.10}{以乗率對乗衍數，甲得四千，乙得五千三百七十六，丙得二千六百二十五，為泛用數。}{Multiply each extension number by the corresponding multiplier. A gives 4,000, B 5,376, and C 2,625, the general use numbers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4000}&&&4,000&&\cr
\RodInt{5376}&&&5,376&&\cr
\RodInt{2625}&&&2,625&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-010.11}{10.11}{併三泛，得二萬二千一，乃多衍母一倍，當半衍母六千，得三千，以消甲四千，餘一千；又消乙五千三百七十六，餘二千三百七十六；丙不消；各為定用數。}{Add the 3 general use numbers, giving 22,001 {\zhsmall [this edition: 12,001]}. This is 1 extension modulus too much. Now halve the extension modulus 6,000, giving 3,000. Cancel this from A's 4,000, leaving 1,000; then cancel it from B's 5,376, leaving 2,376. Do not cancel any from C. These are the definite use numbers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1000}&&&1,000&&\cr
\RodInt{2376}&&&2,376&&\cr
\RodInt{2625}&&&2,625&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-010.12}{10.12}{既得用數，次視前草中甲及乙七百五十里為乙率，乙及丙一千里為丙率，各滿乙丙日行里去之。}{With the use numbers found, now take from the working above the 750 li for A to catch B as B's rate and the 1,000 li {\zhsmall [this edition: 2,000 li]} for B to catch C as C's rate. Remove the daily li of B and C from their respective rates as often as they fit.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{250}&&&\RodInt{750}&&&250&&&750&&\cr
\RodInt{200}&&&\RodInt{2000}&&&200&&&2,000&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-010.13}{10.13}{今乙丙二人所行，各皆適滿去之，無餘；雖稱同時俱至，乃各係全日所行。便以乙丙二人約六千里，得三千里，為彼去此里數。合問。}{Now for B and C both, the distance each travels comes out exact when the daily travel is removed, with no remainder. Though they are said to arrive at the same time, each has in fact traveled a whole number of days. Simply divide 6,000 li by the 2 couriers B and C, giving 3,000 li for the distance from there to here. This agrees with the question.}
\Unit{shushu-010.14}{10.14}{按：復數求元數，用總等法，尚屬未密。盖總等約後，有當連環求等者，有當即求續等者，其法不能定也。今少為變通：凡復數皆見十者，先以十為總等，徧約之{\zhsmall 百千萬同}，為元數；俟連環求等畢，復以總等十乗一數{\zhsmall 百千萬同}，然後再求續等，以得定數。爰依題數，具式於後。}{[Siku editors: Using the overall common measure method to find original numbers from repeated numbers is still not rigorous. After reducing by the overall common measure, in some cases you should find common measures in a chain, and in others you should go straight to finding a continued common measure, so the method cannot be fixed. We now adjust it slightly: in every case where repeated numbers all end in tens, first take 10 as the overall common measure and reduce them all by it (the same for 100, 1,000, and 10,000) to get original numbers. Once you finish finding common measures in a chain, multiply one number back by the overall common measure 10 (the same for 100, 1,000, and 10,000), and then find continued common measures again to get the definite numbers. So, using the numbers of the problem, we set out the calculation layout below.]}
\Unit{shushu-010.15}{10.15}{法：列三數於上，以十為總等，徧約之，得甲三十、乙二十五、丙二十，即為元數。連環求等：以甲與乙約，得等數五{\zhsmall 竒}，約甲得六{\zhsmall 偶}；以甲與丙約，得等數二{\zhsmall 偶}，約甲得三{\zhsmall 竒}，為甲數徧約畢。次以乙與丙約，得等數五{\zhsmall 竒}，約丙得四{\zhsmall 偶}，為乙丙二數徧約畢。乃以總等十乗乙數，得二百五十。次求續等：以甲與乙與丙相約，俱無續等；以乙與丙約，得續等二{\zhsmall 偶}，約乙數得一百二十五{\zhsmall 竒}，復乗丙得八。則甲三、乙一百二十五、丙八，即為各定數也。以三定數連乗，得三千，為衍母，即所問彼處去此之里數。較舊術，算省而數亦確矣。}{[Siku editors: Method: Set out the 3 numbers at the top. Take 10 as the general common measure and divide them all by it, giving A 30, B 25, and C 20, which are now the original numbers. Seek the common measures in linked rings. Reduce A and B against each other, giving common measure 5 (odd); reduce A to 6 (even). Reduce A and C against each other, giving common measure 2 (even); reduce A to 3 (odd). This completes the reductions for A. Next reduce B and C against each other, giving common measure 5 (odd); reduce C to 4 (even). This completes the reductions for B and C. Then multiply B's number by the general common measure 10, giving 250. Next seek the continued common measure. Reduce A against B and against C; neither gives a continued common measure. Reduce B and C against each other, giving continued common measure 2 (even). Reduce B's number to 125 (odd), and multiply C back to 8. So A 3, B 125, and C 8 are the definite numbers. Multiply the 3 definite numbers together to get 3,000 as the extension modulus, which is just the distance in li from there to here that the question asks for. Compared with the old method, this saves calculations and gets the number right.]}
\UnitEnd{shushu-010.16}{10.16}{數學九章卷一下}{Mathematical Treatise in Nine Sections, Volume 1, Part 2}
\Chapter{4}{卷二上}{Volume 2, Part 1. Heaven's Seasons (\emph{tianshi})}{Volume 2, Part 1. Heaven’s Seasons (tianshi)}{Volume 2, Part 1. Heaven's Seasons (\emph{tianshi})}
\Unit{shushu-011.1}{11.1}{欽定四庫全書。《數學九章》卷二上。宋秦九韶撰。天時。}{Imperially Commissioned Complete Library of the Four Treasuries. Mathematical Treatise in Nine Sections, Volume 2, Part 1. Written by Qin Jiushao of the Song. Heaven's Seasons}
\Problem{10}{Reckoning Qi to Set the Calendar}
\UnitHead{shushu-011.2}{11.2}{推氣治厯}{Reckoning Qi to Set the Calendar}
\Unit{shushu-011.3}{11.3}{問：太史測驗天道，慶元四年戊午嵗冬至三十九日九十二刻四十五分；紹定三年庚寅嵗冬至三十二日九十四刻一十二分。欲求中間嘉泰甲子嵗氣骨、嵗餘、斗分，各得幾何？按：紹定三年庚寅之冬至，實紹定四年辛夘之始。辛夘距戊午三十四年，積年為三十三。答曰：氣骨十一日三十八刻二十分八十一杪八十小分；餘嵗五日二十四刻二十九分三十杪三十小分；斗分空日二十四刻二十九分三十杪三十小分。}{Question: The Astronomical Bureau checked the course of the heavens by observation. In Qingyuan 4, the wuwu year, the winter solstice fell at 39 days, 92 ke, and 45 fen; in Shaoding 3, the gengyin year, it fell at 32 days, 94 ke, and 12 fen. One wishes to find the qi-bone, the year remainder, and the dipper fraction for the intervening jiazi year of Jiatai. How much is each? [Siku editors: The winter solstice in Shaoding 3, the gengyin year, is actually the beginning of Shaoding 4, the xinmao year. Xinmao is 34 years from wuwu; the accumulated years are 33.] Answer: The qi-bone is 11 days, 38 ke, 20 fen, 81 miao, and 80 small fen; the year remainder is 5 days, 24 ke, 29 fen, 30 miao, and 30 small fen; the dipper fraction is 0 days, 24 ke, 29 fen, 30 miao, and 30 small fen.}
\Unit{shushu-011.4}{11.4}{術曰：先距前後年數為法。置前測日刻分，减後測日刻分，餘為率。{\zhsmall 不足减，則加紀䇿。}以紀䇿累加之，今及天道，合用五日以上數為實。以法除實，得嵗餘。去全日，餘為斗分。以所求中間年上距前測年數乘嵗餘，益入前測日刻分，滿紀䇿去之，餘為所求氣骨。}{Method: First take the number of years between the earlier and later observations as the divisor. Set out the days, ke, and fen of the earlier observation, subtract the days, ke, and fen of the later one, and take the remainder as the rate. (If there is not enough to subtract, add the cycle tally.) Keep adding the cycle tally until the reckoning accords with the course of the heavens. Take a number that gives 5 days or more as the dividend. Divide the dividend by the divisor to get the year remainder. Remove the whole days; what is left is the dipper fraction. Multiply the year remainder by the number of years back from the intervening year sought to the earlier observation, and add it to the days, ke, and fen of the earlier observation. Remove the cycle tally as often as it fits. What is left is the qi-bone sought.}
\Unit{shushu-011.5}{11.5}{草曰：置前測戊午嵗距前嵗庚寅嵗，得三十三，為法。置前測戊午嵗冬至三十九日{\zhsmall 日辰癸夘}九十二刻四十五分，減後測紹定三年庚寅嵗冬至三十二日{\zhsmall 日辰丙申}九十四刻一十二分。今後測者少，不及前測者以減，乃加紀法六十日於後測日内，得九十二日九十四日一十二分。然後用前測者減之，餘五十三日一刻六十七分，為率。按術，當以法三十三，餘率須使啇數必得五日以上，乃可。今率未得五日，乃兩度累加紀法一百二十入率内，共得一百七十三日一刻六十七分，為刻實。如法除之，得五日二十四刻二十九分三十杪三十小分{\zhsmall 不盡棄之}，為嵗餘。乃去全五日，得二十四刻二十九分三十杪三十小分，為斗分。}{Working: Set out the interval from the wuwu year of the earlier observation to the earlier year {\zhsmall [this edition: later]}, gengyin. This gives 33, the divisor. Set out the earlier observation, the winter solstice in wuwu at 39 days (guimao day), 92 ke, and 45 fen, and subtract the later observation, the winter solstice in the gengyin year, Shaoding 3, at 32 days (bingshen day), 94 ke, and 12 fen. But the later observation is smaller, not enough to subtract the earlier observation from it. So add the 60 days of the cycle divisor to the days of the later observation. This gives 92 days, 94 days {\zhsmall [this edition: 94 ke]}, and 12 fen. Then subtract the earlier observation from it. The remainder, 53 days, 1 ke, and 67 fen, is the rate. By the method, with 33 as divisor, the remaining rate must give a quotient of 5 days or more before it will do. The rate does not yet give 5 days, so add the cycle divisor twice, adding 120 to the rate to make 173 days, 1 ke, and 67 fen in all, the ke dividend. Divide by the divisor to get 5 days, 24 ke, 29 fen, 30 miao, and 30 small fen (discard the remainder), the year remainder. Now remove the 5 whole days to get 24 ke, 29 fen, 30 miao, and 30 small fen, the dipper fraction.}
\Unit{shushu-011.6}{11.6}{次推嘉泰甲子上距慶元戊午嵗，得六，以乘嵗餘五日二十刻刻二十九分三十杪三十小分，得三十一日四十五刻七十五分八十一杪八十小分。益入前測戊午嵗三十九日九十二刻四十五分，得七十一日三十八刻二十分八十一杪八十小分。滿紀法六十去之，餘一十一日三十八刻二十分八十一杪八十小分，為所求甲子氣骨之數。合問。}{Next reckon back from jiazi of Jiatai to the wuwu year of Qingyuan and get 6. Multiply the year remainder of 5 days, 20 ke {\zhsmall [this edition: 24 ke]}, 29 fen, 30 miao, and 30 small fen by this to get 31 days, 45 ke, 75 fen, 81 miao, and 80 small fen. Add this to the 39 days, 92 ke, and 45 fen of the earlier observation in wuwu to get 71 days, 38 ke, 20 fen, 81 miao, and 80 small fen. Remove the cycle divisor of 60 as often as it fits. The remainder is 11 days, 38 ke, 20 fen, 81 miao, and 80 small fen, the qi-bone sought for jiazi. This agrees with the question.}
\Unit{shushu-011.7}{11.7}{按：氣骨者，年冬至時距甲子日子正初刻後之日分也；嵗餘者，嵗實去六甲子之餘日分也；斗分者，嵗實去三百六十五日之餘分也。此未知嵗實之法，故先以前後兩氣骨相減，餘數為實，以積年為法除之。嵗餘約五日餘，紀日六十，故實數内累加六十日，至啇得五日上而止，則實數為積嵗餘之數，以積年除之，得嵗餘日分。既得嵗餘，以甲子積年六乘之，得甲子積嵗餘，與前測氣骨相加，滿紀法去之，餘即甲子氣骨也。}{[Siku editors: The qi-bone is the number of days and fractions by which the year's winter solstice falls after the first ke at midnight on a jiazi day. The year remainder is the days and fractions left when 6 jiazi cycles are removed from the year length; the dipper fraction is the fraction left when 365 days are removed from the year length. This is the method for when the year length is unknown. So first take the difference between the two qi-bones, earlier and later. Take the remainder as the dividend and divide it by the accumulated years as divisor. The year remainder is about 5 days and a fraction, and there are 60 days in the cycle. So keep adding 60 days to the dividend and stop when the quotient reaches 5 days or more. The dividend is then the accumulated year remainders. Divide it by the accumulated years to get the days and fractions of the year remainder. Once the year remainder is known, multiply it by the 6 accumulated years for jiazi to get the accumulated year remainder for jiazi. Add it to the qi-bone of the earlier observation and remove the cycle divisor as often as it fits. The remainder is just the qi-bone for jiazi.]}
\Problem{11}{Setting the Calendar: Reckoning Intercalation}
\UnitHead{shushu-011.8}{11.8}{治厯推閏}{Setting the Calendar: Reckoning Intercalation}
\Unit{shushu-011.9}{11.9}{問：開禧厯以嘉泰四年甲子嵗天正冬至為一十一日{\zhsmall 日辰乙亥}四十四刻六十一分五十四杪，十一月經朔一日{\zhsmall 日辰乙丑}七十五刻五十五分六十二杪。問閏骨、閏率各幾何？答曰：閏骨九日六十九刻五分九十一杪{\zhsmall 不盡一百六十九分杪之一百二十一}；閏骨率十六萬三千七百七十一。}{Question: The Kaixi Calendar takes the winter solstice at the start of the astronomical year in Jiatai 4, the jiazi year, to be at 11 days (yihai day), 44 ke, 61 fen, and 54 miao, and the mean new moon of the 11th month to be at 1 day (yichou day), 75 ke, 55 fen, and 62 miao. How much is the intercalary bone, and how much is the intercalation rate? Answer: The intercalary bone is 9 days, 69 ke, 5 fen, and 91 miao [Note: with a remainder of \(\tfrac{121}{169}\) miao]; the intercalary-bone rate is 163,771.}
\Unit{shushu-011.10}{11.10}{術曰：以日法各通氣、朔日刻分杪，各為氣骨、朔骨分。其氣骨分如約率而一，約盡者為可用。{\zhsmall 或收弃餘分在一刻以下者，亦可用。}然後與朔骨分相減，餘為閏骨率。以日法約之，為閏骨䇿。}{Method: Use the day divisor to convert the days, ke, fen, and miao of the qi and of the new moon, to get the qi-bone in fen and the new-moon bone in fen. Divide the qi-bone in fen by the reduction rate. If the division is exact, the qi-bone will do. [Note: Or, if the fraction rounded up or dropped is 1 ke or less, it will still do.] Then take the difference between the qi-bone in fen and the new-moon bone in fen. The remainder is the intercalary-bone rate. Divide it by the day divisor for the intercalary-bone tally.}
\Unit{shushu-011.11}{11.11}{草曰：置本厯日法一萬六千九百，先通冬至一十一日四十四刻六十一分五十四杪，得一十九萬三千四百四十分二十六小分，為實。其歴約率係三千一百二十，以約之，得六十二，可用。其餘小分二十六，乃弃之，只用一十九萬三千四百四十為氣骨分。次置朔一日七十五刻五十五分六十二杪，以本厯日法一萬六千九百乘之，得二萬九千六百六十八分九十九杪七十八小分，將近一分，故於氣骨内所弃二十六小分借二十二小分，以補朔内，收上得二萬九千六百六十九，為朔。然後以朔骨分減氣骨分，餘有一十六萬三千七百七十一，為閏骨率。復以日法除之，得閏骨䇿九日六十九刻五分九十一杪，不盡一百二十一筭，直命之為一百六十九分杪之一百二十一。合問。}{Working: Set out this calendar's day divisor, 16,900. First use it to convert the winter solstice, 11 days, 44 ke, 61 fen, and 54 miao. This gives 193,440 fen and 26 small fen as the dividend. The calendar's reduction rate is 3,120. Divide by it to get 62, which will do. Drop the remaining 26 small fen and use just 193,440 as the qi-bone in fen. Next set out the new moon, 1 day, 75 ke, 55 fen, and 62 miao. Multiply it by this calendar's day divisor of 16,900 to get 29,668 fen, 99 miao, and 78 small fen. The fraction is nearly 1 fen, so borrow 22 of the 26 small fen dropped from the qi-bone to make up the shortfall in the new moon. Round up to 29,669 for the new moon. Then subtract the new-moon bone in fen from the qi-bone in fen, leaving 163,771 as the intercalary-bone rate. Divide this in turn by the day divisor to get an intercalary-bone tally of 9 days, 69 ke, 5 fen, and 91 miao. There is a count of 121 left over. State it directly as \(\tfrac{121}{169}\) miao. This agrees with the question.}
\Unit{shushu-011.12}{11.12}{按：此題若置冬至日分，内減經朔日分，餘九日六十九刻五分九十二杪，得閏骨䇿，此原草僅多一百六十九分杪之四十八。盡草中氣骨内棄小分二十六，朔骨分内進二十二，併之為一百六十九分杪之四十八。其不徑相減，而必用通分、約分、累乘、累除者，為向後推筭用耳。}{[Siku editors: In this problem, set out the days and fractions of the winter solstice and subtract the days and fractions of the mean new moon. The remainder, 9 days, 69 ke, 5 fen, and 92 miao, is the intercalary-bone tally. This is only \(\tfrac{48}{169}\) miao more than the original working gives. It all comes from the working: 26 small fen dropped from the qi-bone and 22 advanced in the new-moon bone in fen. Together they make \(\tfrac{48}{169}\) miao. The only reason not to subtract directly, but to convert the parts, reduce them, and multiply and divide repeatedly, is to use the results in the reckoning that follows.]}
\Problem{12}{Setting the Calendar: Deriving the Cycle}
\UnitHead{shushu-011.13}{11.13}{治厯演紀}{Setting the Calendar: Deriving the Cycle}
\Unit{shushu-011.14}{11.14}{問：開禧歴積年七百八十四萬八千一百八十三，欲知推演之原，調日法，求朔餘、朔率、斗分、嵗率、嵗閏、入元嵗、入閏、朔定骨、閏泛骨、閏縮、紀率、氣元率、元閏、元數，及氣等率、因率、蔀率、朔等數、因數、蔀數、朔積年，二十三事各幾何？}{Question: The Kaixi Calendar has 7,848,183 accumulated years. One wishes to know the basis of the derivation. Adjust the day divisor and find the new-moon remainder, the new-moon rate, the dipper fraction, the year rate, the annual intercalation, the years into the epoch, the entering intercalation, the definite new-moon bone, the general intercalary bone, the intercalary contraction, the cycle rate, the qi-epoch rate, the epoch intercalation, the original number, and also the qi common-measure rate, the multiplier, the bu-cycle rate, the new-moon common measure, the multiplier, the bu-cycle number, and the new-moon accumulated years. How much is each of these 23 quantities?}
\Unit{shushu-011.15}{11.15}{答曰：日法一萬六千九百；朔餘八千九百六十七；朔率四十九萬九千六十七；斗分四千一百八；嵗率六百一十七萬二千六百八；嵗閏一十八萬三千八百四；入元嵗九千一百八十；入閏四十七萬四千二百六十；朔定骨二萬九千六百六十九；閏泛骨一十六萬三千七百七十一；閏縮一十八萬八千五百七十八；紀率一百一萬四千；氣元率一萬九千五百；元閏三十七萬七千八百七十三；元數四百二；氣等率五十二；因率一百四十四；蔀率三百二十五；朔等數一；因數四十五萬七千九百九十九；蔀數四十九萬九千六十七；朔積年七百八十三萬九千；積年七百八十四萬八千一百八。}{Answer: Day divisor, 16,900; new-moon remainder, 8,967; new-moon rate, 499,067; dipper fraction, 4,108; year rate, 6,172,608; annual intercalation, 183,804; years into the epoch, 9,180; entering intercalation, 474,260; definite new-moon bone, 29,669; general intercalary bone, 163,771; intercalary contraction, 188,578; cycle rate, 1,014,000; qi-epoch rate, 19,500; epoch intercalation, 377,873; original number, 402; qi common-measure rate, 52; multiplier, 144; bu-cycle rate, 325; new-moon common measure, 1; multiplier, 457,999; bu-cycle number, 499,067; new-moon accumulated years, 7,839,000; accumulated years, 7,848,108 {\zhsmall [this edition: 7,848,183, as in the question]}.}
\Unit{shushu-011.16}{11.16}{術曰：以厯法求之，大衍入之。調日法，如何承天術，用强弱母子互乘，得數併之，為朔餘。以二十九日通日法，增入朔餘，為朔率。又以日法乘前厯所測冬至氣刻分，收棄末位，為偶數，得斗分。與日法用大衍術入之，求等數、因率、蔀率。以紀乘等數，為約率。置所求氣定骨，如約率而一，得數以乘因率，滿蔀率去之，不滿以紀法乘之，為入元嵗。次置嵗日，以日法通之，併以斗定分，為嵗率。以十二月乘朔率，減嵗率，餘為嵗閏。以嵗閏乘入元嵗，滿朔率去之，不滿為入閏。與閏骨相減之，得差。{\zhsmall 或適足，便以入元嵗為積年，後術並不用；或差在刻分法半數以下者，亦以入元嵗為積年。}}{Method: Seek it by the calendar method, entering it by the Great Extension. To adjust the day divisor, follow He Chengtian's method. Cross-multiply the denominators and numerators of the strong and the weak, and add the products to get the new-moon remainder. Convert 29 days by the day divisor and add in the new-moon remainder for the new-moon rate. Then multiply by the day divisor the ke and fen of the winter-solstice qi measured under the previous calendar. Round up or drop the last place to make an even number, the dipper fraction. Enter it and the day divisor by the Great Extension method to find the common measure, the multiplier, and the bu-cycle rate. Multiply the common measure by the cycle for the reduction rate. Set out the definite qi-bone sought, divide it by the reduction rate, and multiply the result by the multiplier. Remove the bu-cycle rate as often as it fits. Multiply what is left by the cycle divisor for the years into the epoch. Next set out the days of the year and convert them by the day divisor. Add the definite dipper fraction to get the year rate. Multiply the new-moon rate by the 12 months and subtract the product from the year rate. The remainder is the annual intercalation. Multiply the years into the epoch by the annual intercalation and remove the new-moon rate as often as it fits. What is left is the entering intercalation. Take the difference between it and the intercalary bone. [Note: If they come out exactly equal, take the years into the epoch straight away as the accumulated years and use none of the rest of the method. If the difference is half the ke-fen divisor or less, likewise take the years into the epoch as the accumulated years.]}
\Unit{shushu-011.17}{11.17}{必在刻分法半數以上，却以閏泛骨併朔率，得數内减入閏，餘與朔率求閏縮。{\zhsmall 在朔率以下，便為閏縮；以上，用朔率減之，亦得。}以紀法乘日法，為紀率。以等數約之，為氣元率。以氣元乘嵗閏，滿朔率去之，不滿為元閏。虗置一億，減入元嵗，餘為實，元率除之，得乘限。乃以元閏與朔率用大衍入之，求得等數、因數、蔀數。以等約閏縮，得數以因數乘之，滿蔀數去之，不滿在乘限以下，以乘元率，為朔積年。併入元嵗，為演紀積年。又加成厯年。今人相乘演積年，其術如調日法，求朔餘、朔率，立斗分、嵗餘，求氣骨、朔骨、閏骨，及衍等數、約率、因率、蔀率，求入元嵗、嵗閏、入閏、元率、元閏，已上皆同此術。但其所以求朔積年之術，乃以閏骨減入閏，餘為之閏贏，却與閏縮、朔率列號甲、乙、丙、丁四位，除乘消減，謂之方程，乃求得元數，以乘元率，所得為之積年，加入元嵗，共為演紀嵗積年。所謂方程，正是大衍術{\zhsmall 今人少知}，非特置筭繁多，初無定法可傳，甚是惑悮後學，易失古人之術意。}{Whenever it is above half the ke-and-fen divisor, instead add the general intercalary bone and the new-moon rate, subtract the entering intercalation from the result, and from the remainder and the new-moon rate find the intercalary contraction. [Note: If it is below the new-moon rate, that itself is the intercalary contraction. If it is above, subtracting the new-moon rate from it also gives it.] Multiply the cycle divisor by the day divisor to get the cycle rate. Divide it by the common measure to get the qi epoch rate. Multiply the qi epoch by the annual intercalation, remove the new-moon rate as often as it fits, and what is left is the epoch intercalation. Set out a provisional 100,000,000, subtract the entering-epoch years, take the remainder as the dividend, and divide it by the epoch rate to get the multiplication limit. Then enter the epoch intercalation and the new-moon rate into the Great Extension to find the common measure, the multiplier, and the bu-cycle number. Divide the intercalary contraction by the common measure, multiply the result by the multiplier, and remove the bu-cycle number as often as it fits. If what is left is below the multiplication limit, multiply it by the epoch rate to get the new-moon accumulated years. Add the entering-epoch years to get the accumulated years of the extended cycle. Then add the years until the completion of the calendar. When people today multiply together to extend the accumulated years, their method covers adjusting the day divisor, finding the new-moon remainder and new-moon rate, setting up the dipper fraction and annual remainder, finding the qi-bone, new-moon bone, and intercalary bone, extending to find the common measure, reduction rate, multiplier, and bu-cycle rate, and finding the entering-epoch years, annual intercalation, entering intercalation, epoch rate, and epoch intercalation. Everything up to this point is identical to the present method. Yet in their method for finding the new-moon accumulated years, they subtract the intercalary bone from the entering intercalation, call the remainder the intercalary excess, and then set it out along with the intercalary contraction and the new-moon rate labeled as the four positions A, B, C, and D, dividing, multiplying, canceling, and subtracting. They call this measures side by side, and in that way find the epoch number, multiply it by the epoch rate to get what they call the accumulated years, and add the entering-epoch years to make altogether the yearly accumulated years of the extended cycle. What they call measures side by side is in fact the Great Extension method (few people today know this). Not only does it set out far too many counting rods, it has no fixed method at all that can be handed down, so it badly misleads later students and easily loses the intent of the ancients' methods.}
\Unit{shushu-012.2}{12.2}{故今術不言閏贏，而曰入閏差者，蓋本將來可用入元嵗便為積年之意。故今止將元閏、朔率二項，以大衍先求等數、因數、蔀者，仍倣前前求入元嵗之術理：假閏骨如氣骨，以等數為約數，及求乘數、蔀數；以等約閏縮得，因乘數，滿蔀去之，不滿在限下，以乘元率，便為朔積年，亦加入元嵗，共為演紀積年。此術非惟止用乘除省便，又且於自然中取見積年，不惑不差矣。新術敢不用閏贏而求者，實知閏贏已存於入閏之中，但求朔積年之竒分與閏縮等，則自與入閏相合，必滿朔率所去故也。數理精微，不易窺識，窮年致志，感於夢寐，幸而得知，謹不敢隐。}{So the reason the present method does not speak of intercalary excess, and calls it the entering-intercalation difference instead, goes back to the idea that in the future you may take the entering-epoch years straight away as the accumulated years. And we now take only the two items, epoch intercalation and new-moon rate, and use the Great Extension first to find the common measure, multiplier, and bu-cycle number because we are still following the principle of the earlier, preceding method for finding the entering-epoch years. You treat the intercalary bone like the qi-bone, take the common measure as the reducing number, and find the multiplier and bu-cycle number. Divide the intercalary contraction by the common measure, multiply the result by the multiplier, and remove the bu-cycle number as often as it fits. If what is left is below the limit, multiply it by the epoch rate to get the new-moon accumulated years straight away, and also add the entering-epoch years to make altogether the accumulated years of the extended cycle. This method is not only simpler and handier because it uses nothing but multiplication and division, it also brings the accumulated years into view right out of what is so of itself, with neither confusion nor error. The new method dares to solve the problem without using the intercalary excess because it truly knows the intercalary excess is already contained within the entering intercalation. You need only find the odd parts of the new-moon accumulated years equal to the intercalary contraction, and then it will of itself combine with the entering intercalation and necessarily fill out the new-moon rate to be removed. The principles of number are subtle and fine, not easy to glimpse and grasp. Spending whole years with all my will bent on this, moved even in dreams, I was fortunate enough to come to know it, and respectfully dare not keep it hidden.}
\Unit{shushu-012.3}{12.3}{草曰：本厯以何承天術調得一萬六千九百為日法，係三百三十九强、一十七弱。先以强數三百三十九乘强子二十六，得八千八百一十四於上；次以弱數一十七乘弱子九，得一百五十三，併上，共得八千九百六十七，為朔餘。次以日法通朔䇿二十九日，得四十九萬一百，增入朔餘，得四十九萬九千六十七，為朔率。又以日法乘統天厯所測毎嵗冬至周日下二十四刻三十一分，得四千一百八分三十九杪，為斗泛分。驗八分既偶，遂棄三十九杪，只以四千一百八分為斗定分，與日法以大衍術入之，得五十二為等數，一百四十四為因率，三百二十五為蔀率。以甲子六十為紀法，乘等數，得三千一百二十，為約率。}{Working: This calendar uses He Chengtian's method to adjust the day divisor to 16,900, with 339 strong and 17 weak. First multiply the strong number, 339, by the strong numerator, 26, and put 8,814 at the top. Next multiply the weak number, 17, by the weak numerator, 9, to get 153. Add it to the number at the top for a total of 8,967, the new-moon remainder. Next convert the 29 days of the new-moon interval by the day divisor to get 490,100. Add in the new-moon remainder to get 499,067, the new-moon rate. Then multiply by the day divisor the 24 ke and 31 fen after the whole days in the yearly return of the winter solstice, as measured under the Tongtian Calendar. This gives 4,108 fen and 39 miao for the general dipper fraction. The final 8 fen is already even, so drop the 39 miao and take just 4,108 fen as the definite dipper fraction. Enter it and the day divisor by the Great Extension method. This gives 52 as the common measure, 144 as the multiplier, and 325 as the bu-cycle rate. Take the 60 of the jiazi cycle as the cycle divisor and multiply the common measure by it to get 3,120, the reduction rate.}
\Unit{shushu-012.4}{12.4}{却置本厯上課所用嘉泰甲子嵗氣骨一十一日四十四刻六十一分五十一杪，以乘日法，得一十九萬三千四百四十分二十六杪，為氣泛骨。欲滿約率三千一百二十而一，故就近乃棄微杪，只以一十九萬三千四百四十為氣定骨。然後以約率三千一百二十除之，得六十二；以因率一百四十四乘之，得八千九百二十八；滿蔀率三百二十五去之，不滿一百五十三；以紀法六十乘之，得九千一百八十年，為入元嵗。次置嵗□三百六十五，以日法乘之，得六百一十六萬八千五百，併斗定分四千一百八，得六百一十七萬二千六百八，為嵗率。却以十二月乘朔率四十九萬九千六百七，得五百九十八萬八千八百四，率内減去此數，餘一十八萬三千八百四，為嵗閏。以嵗閏乘入元嵗九千一百八十，得一十億八千七百三十二萬七百二十，滿朔率去之，不滿四十七萬四千二百六十，為入閏。}{Now set out the qi-bone for the jiazi year of Jiatai used in the calculations submitted for this calendar: 11 days, 44 ke, 61 fen, and 51 miao {\zhsmall [this edition: 54 miao]}. Multiply the day divisor by it to get 193,440 fen and 26 miao, the general qi-bone. It must divide exactly by the reduction rate of 3,120, so make it fit by dropping the small remainder in miao and take just 193,440 as the definite qi-bone. Then divide it by the reduction rate, 3,120, to get 62, and multiply by the multiplier, 144, to get 8,928. Remove the bu-cycle rate of 325 as often as it fits, leaving 153. Multiply by the cycle divisor of 60 to get 9,180 years, the years into the epoch. Next set out the year □ {\zhsmall [this edition: \mbox{日;} its place is empty in the print]}, 365. Multiply it by the day divisor to get 6,168,500, and add the definite dipper fraction, 4,108, to get 6,172,608, the year rate. Then multiply the new-moon rate, 499,607 {\zhsmall [this edition: 499,067]}, by the 12 months to get 5,988,804. Subtract this number from the rate, leaving 183,804 for the annual intercalation. Multiply the 9,180 years into the epoch by the annual intercalation to get 1,087,320,720 {\zhsmall [this edition: 1,687,320,720, as on the board]}. Remove the new-moon rate as often as it fits. What is left, 474,260, is the entering intercalation.}
\Unit{shushu-012.5}{12.5}{次置本厯所用嘉泰甲子嵗天正十一月朔一日七十五刻五十五分六十二杪，以日法乘之，得二萬九千六百六十八分九千九百七十八杪，為朔泛骨。就近收杪為一分，共得二萬九千六百六十九，為朔定骨數。然後乃以朔定骨減氣骨一十九萬三千四百四十，餘一十六萬三千七百七十一，為閏泛骨。置日法，以二百歸除之，得八十四半，為半刻法。次以入閏數内減去閏泛骨，與入閏相課減之，餘三十一萬四百八十九{\zhsmall 此是閏贏}，為差。半刻法以上，乃以閏泛骨併朔率，共得六十六萬二千八百三十八，以入閏四十七萬四千二百六十減之，餘一十八萬八千五百七十八，在朔率下，便為閏縮。}{Next set out the new moon of the 11th month at the start of the astronomical year in the jiazi year of Jiatai as used in this calendar: 1 day, 75 ke, 55 fen, and 62 miao. Multiply it by the day divisor to get 29,668 fen and 9,978 miao, the general new-moon bone. The miao are close enough to round up to 1 fen, making 29,669 in all, the definite new-moon bone number. Then subtract the definite new-moon bone from the qi-bone of 193,440. The remainder, 163,771, is the general intercalary bone. Set out the day divisor and divide it by 200 to get \(84\tfrac{1}{2}\), the half-ke divisor. Next take the general intercalary bone away from the entering intercalation, subtracting the one from the other to compare them. The remainder is 310,489 (this is the intercalary surplus), the difference. This is the half-ke divisor or more, so add the general intercalary bone to the new-moon rate to get 662,838 in all, and subtract the entering intercalation, 474,260, from it. The remainder, 188,578, is below the new-moon rate, so it is just the intercalary contraction.}
\Unit{shushu-012.6}{12.6}{次以紀䇿六十乘日法，得一百一萬四千，為紀率。以等數五十二歸除紀率，得一萬九千五百{\zhsmall 按：即六十乘三百二十五之數，為一蔀年數}，為氣元率。以氣元率乘嵗閏一十八萬三千八百四，得三十五億八千四百一十七萬八千，滿朔率去之，不滿三十七萬七千八百七十三，為元閏。次置一億{\zhsmall 按：此數似虗設，不過取一億之數為限耳。此所求過限，又將改率數以遷就之矣}，以入元嵗元千一百八十減之，餘九千九百九十九萬八百二十，為實；以元率一萬九千五百為法，除之，得五千一二十七，為乘元限數。}{Next multiply the day divisor by the cycle tally of 60 to get 1,014,000, the cycle rate. Divide the cycle rate by the common measure, 52, to get 19,500 [Siku editors: This is just 60 times 325, the number of years in 1 bu cycle], the qi-epoch rate. Multiply the annual intercalation, 183,804, by the qi-epoch rate to get 3,584,178,000. Remove the new-moon rate as often as it fits. What is left is 377,873, the epoch intercalation. Next set out 100,000,000 [Siku editors: This number seems to be set out provisionally; it merely takes 100,000,000 as a limit. If what is sought here goes past the limit, they will change the rates and numbers again to make it fit]. Subtract from it the years into the epoch, epoch thousand {\zhsmall [this edition: \mbox{九,} 9]} 180, leaving 99,990,820 as the dividend. Take the epoch rate, 19,500, as divisor and divide to get 5,000 1 27 {\zhsmall [this edition: 5,127, as on the board]} as the limit on the epoch multiplier.}
\Unit{shushu-012.7}{12.7}{乃以元閏三十七萬七千八百七十三餘，與朔率四十九萬九千六十七，用大衍術求之，得等數一，因等四十五萬七千九百九十九，蔀數四十九萬九千六十七。然後以等數一約閏縮，只得一十八萬八千五百七十八，以因數四十五萬七千九百九十九乘之，得八百六十三億六千八百五十三萬五千四百二十二，滿蔀數四十九萬九千六百七十去之，不滿四百二，在乘元限數以下，為可用。以乘元率一萬九千五百，得七百八十三萬九千年，為數積年；併入元嵗九千一百八十，共得七百八十四萬八千一百八十，為嘉泰四年甲子嵗積算。本厯係於丁夘嵗進呈，又加丁夘三年，共為七百八十四萬八千一百八十三年，為本厯積年。合具繪圖如後。}{Then use the Great Extension method on the epoch intercalation, the remainder of 377,873, and the new-moon rate, 499,067. This gives a common measure of 1, a multiplier measure {\zhsmall [this edition: \mbox{因數,} multiplier]} of 457,999, and a bu-cycle number of 499,067. Then divide the intercalary contraction by the common measure of 1. This gives just 188,578. Multiply it by the multiplier, 457,999, to get 86,368,535,422. Remove the bu-cycle number of 499,670 {\zhsmall [this edition: 499,067]} as often as it fits. What is left, 402, is at most the limit on the epoch multiplier and can be used. Multiply the epoch rate of 19,500 by it to get 7,839,000 years, the accumulated years of the number {\zhsmall [this edition: \mbox{朔,} new-moon, accumulated years]}. Add the 9,180 years into the epoch to get 7,848,180 in all, the accumulated reckoning for Jiatai 4, the jiazi year. This calendar was submitted in the dingmao year. Add the 3 years up to dingmao to make 7,848,183 years in all, the accumulated years for this calendar. The full diagram is to be drawn below.}
\Unit{shushu-012.8}{12.8}{按：此術草内竒定相求，有等數，又有因數、蔀數之異。蓋等數即度盡定、竒兩數之數；因數為竒數之倍數，任倍定、竒二數相較，但得一等數，則竒之倍數即為因數；蔀數者，竒數最大之倍數也，任倍竒、定，至兩邊相等無較數，則竒數之倍數即謂之蔀數也。等數甚小者，因數不患其甚大，有蔀數以限之也。草中尚多訛舛，正之於後。}{[Siku editors: In this method and working, when you solve the residue and the definite number against each other, there is a common measure as well as the distinct multiplier and bu-cycle number. The common measure is simply the number that measures both the definite number and the residue evenly. The multiplier is a multiple of the residue: take any multiples of the definite number and the residue and find their difference, and as soon as you get one common measure, that multiple of the residue is the multiplier. The bu-cycle number is the largest multiple of the residue: take multiples of the residue and the definite number until the two sides are equal with no difference, and then that multiple of the residue is called the bu-cycle number. Even when the common measure is very small, there is no fear of the multiplier becoming too large, because the bu-cycle number bounds it. There are still many errors and discrepancies in the working, which we correct below.]}
\Board{何承天調日法强弱四率\quad\emph{He Chengtian's adjustment of the day divisor: the four strong and weak rates}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{16900}&&&\RodInt{339}&&&&&&16,900&&&339&&\cr
&&&\RodInt{100}&&&\RodInt{26}&&&&&&100&&&26&&\cr
\RodInt{1}&&&\RodInt{169}&&&\RodInt{17}&&&1&&&169&&&17&&\cr
\RodInt{3}&&&\RodInt{169}&&&\RodInt{9}&&&3&&&169&&&9&&\cr
\RodInt{1}&&&\RodInt{169}&&&&&&1&&&169&&&&&\cr
&&&\RodInt{507}&&&&&&&&&507&&&&&\cr
&&&\RodInt{49}&&&&&&&&&49&&&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{26}&&&\RodInt{339}&&&\RodInt{169}&&&26&&&339&&&169&&\cr
\RodInt{9}&&&\RodInt{17}&&&\RodInt{10}&&&9&&&17&&&10&&\cr
&&&&&&\RodInt{17}&&&&&&&&&17&&\cr
&&&&&&\RodInt{17}&&&&&&&&&17&&\cr
\RodInt{8814}&&&&&&\RodInt{169}&&&8,814&&&&&&169&&\cr
\RodInt{153}&&&&&&\RodInt{170}&&&153&&&&&&170&&\cr
\RodInt{8967}&&&&&&\RodInt{17}&&&8,967&&&&&&17&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-012.9}{12.9}{按：此題術草皆曰何承天調日法，而《宋書》所載何承天法並無其率，且各用數亦與此不同。今細按其草，日法已有定數，所調者朔䇿餘分也。然從來朔䇿餘分，皆以實測之朔䇿分、嵗實分兩母子互乘相通即得，並無所謂調法。今所載强弱母子四數，大約已有朔䇿餘分與日法分相約而得，非别有所本，乃故設曲折以為竒也。}{[Siku editors: Both the method and the working of this problem cite He Chengtian's method of adjusting the day divisor, yet He Chengtian's method recorded in the \emph{Book of Song} has no such rates at all, and each of the numbers it uses also differs from those here. Now, looking closely at the working, we see that the day divisor already has a fixed number, and what is being adjusted is the remainder fraction of the lunation. Yet in all past practice, the remainder fraction of the lunation has always been found directly by cross-multiplying the denominators and numerators of the empirically measured lunation fraction and year-length fraction to convert them into one another, with no so-called adjustment method at all. The four numbers recorded here, the strong and weak denominators and numerators, were in all likelihood found by reducing the already-known lunation remainder fraction against the day-divisor parts. They have no other source, and were merely contrived as a roundabout detour to look clever.]}
\Unit{shushu-012.10}{12.10}{試以朔餘分八千九百六十七分為第一條；置日法分，内減朔䇿餘分，餘七千九百三十三，為第二條。以此二數數取之：先置第一條，減第二條，餘一千零三十四，為第三條；七因第三條，以減第二條，餘六百九十五，為第四條；以第四條減第三條，餘三百三十九，為第五條；二因第五條，以減第四條，餘一十七，為第六條。是第五條即强母數，第六條即弱母數矣。}{[Siku editors: Try taking the 8,967 fen of the new-moon remainder as line 1. Set out the day divisor in fen and subtract the remainder of the new-moon interval in fen. The remainder, 7,933, is line 2. From these 2 numbers work out the others in turn. First set out line 1 and subtract line 2. The remainder, 1,034, is line 3. Multiply line 3 by 7 and subtract the product from line 2. The remainder, 695, is line 4. Subtract line 4 from line 3. The remainder, 339, is line 5. Multiply line 5 by 2 and subtract the product from line 4. The remainder, 17, is line 6. So line 5 is just the strong denominator number, and line 6 is the weak denominator number.]}
\Unit{shushu-012.11}{12.11}{次用第五條、第六條轉求第一條，以取兩子數：置第六條於上，二因第五條加之，得第五條者二、第六條者一，共六百九十五，為第四條；以第四條加第五條，得第五條者三、第六條者一，共一千零三十四，為第三條；七因第三條，以加第四條，得第五條者二十三、第六條者八，共七千九百三十三，為第二條；以第二條加第三條，得第五條者二十六、第六條者九，共八千九百六十七，為第一條。是第五條倍數即强子數，第六條倍數即弱子數矣。}{[Siku editors: Next work back from lines 5 and 6 to line 1 to get the 2 numerators. Set out line 6 at the top. Multiply line 5 by 2 and add it in, giving 2 of line 5 and 1 of line 6, or 695 in all, for line 4. Add line 4 to line 5, giving 3 of line 5 and 1 of line 6, or 1,034 in all, for line 3. Multiply line 3 by 7 and add it to line 4, giving 23 of line 5 and 8 of line 6, or 7,933 in all, for line 2. Add line 2 to line 3, giving 26 of line 5 and 9 of line 6, or 8,967 in all, for line 1. So the number of times line 5 is taken is just the strong numerator, and the number of times line 6 is taken is the weak numerator.]}
\Unit{shushu-012.12}{12.12}{至算式中以日法取强母數者，則又以第五條、第六條再約而得者。如以第五條為實，第六條為法，為法商之：初商得十，以法乘初商，得一百七十，為初商積，減實，餘一百六十九，恰與百分日法分之一等，故百除日法分為一數，又三乘之，得五百零七，為實；以四十九為法，初商得十，初商積為四百九十，減實，餘十七；乃以商十乘十七，得一百七十，與前初商積等，故加與前餘積等之百分日法分之一，得三百三十九，為五條之數，名之曰强數也。}{[Siku editors: As for how the computation uses the day divisor to get the strong denominator number, it takes a further reduction of lines 5 and 6 against each other. Take line 5 as the dividend and line 6 as the divisor, and find the quotient by that divisor. The first quotient is 10. Multiply the divisor by the first quotient to get 170, the first quotient product. Subtract it from the dividend, leaving 169, exactly \(\tfrac{1}{100}\) of the day divisor in fen. So divide the day divisor in fen by 100 to get a number, and multiply this by 3 to get 507 as the dividend. Take 49 as divisor. The first quotient is 10, and the first quotient product is 490. Subtract it from the dividend, leaving 17. Then multiply 17 by the quotient of 10 to get 170, the same as the earlier first quotient product. So add the \(\tfrac{1}{100}\) of the day divisor in fen that equals the earlier remainder, and get 339, the number on line 5. This is called the strong number.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8967}&&\kern4pt\BoardZh{第一條}&8,967&&\kern4pt\BoardEn{line 1}\cr
\RodInt{7933}&&\kern4pt\BoardZh{第二條}&7,933&&\kern4pt\BoardEn{line 2}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1034}&&\kern4pt\BoardZh{第三條}&1,034&&\kern4pt\BoardEn{line 3}\cr
\RodInt{7}&&&7&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{7238}&&&7,238&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{695}&&\kern4pt\BoardZh{第四條}&695&&\kern4pt\BoardEn{line 4}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{339}&&\kern4pt\BoardZh{第五條}&339&&\kern4pt\BoardEn{line 5}\cr
\RodInt{2}&&&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{678}&&&678&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{17}&&\kern4pt\BoardZh{第六條}&17&&\kern4pt\BoardEn{line 6}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip9.5pt\hfil#&#\hfil&#\hfil\hskip9.5pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip7.7pt\hfil#&#\hfil&#\hfil\hskip7.7pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{第五條}\hfil&\multispan3\kern14pt\hfil\BoardZh{第六條}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{line 5}\hfil&\multispan3\kern14pt\hfil\BoardEn{line 6}\hfil\cr
\RodInt{0}&&&\RodInt{1}&&&0&&&1&&\cr
\RodInt{1}&&&\RodInt{0}&&&1&&&0&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&&&&2&&&&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&\RodInt{1}&&\kern4pt\BoardZh{第四條}&2&&&1&&\kern4pt\BoardEn{line 4}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{3}&&&\RodInt{1}&&\kern4pt\BoardZh{第三條}&3&&&1&&\kern4pt\BoardEn{line 3}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1}&&&\RodInt{7}&&&1&&&7&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{3}&&&\RodInt{8}&&\kern4pt\BoardZh{第二條}&3&&&8&&\kern4pt\BoardEn{line 2}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{6}&&&\RodInt{9}&&\kern4pt\BoardZh{第一條}&6&&&9&&\kern4pt\BoardEn{line 1}\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17}&&&17&&\cr
\RodInt{339}&&&339&&\cr
\RodInt{2}&&&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{678}&&&678&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{695}&&&695&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1034}&&&1,034&&\cr
\RodInt{7}&&&7&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{7238}&&&7,238&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{7933}&&&7,933&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{8967}&&&8,967&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{17}\kern5.4\TU&&&17\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{339}&&&339&&\cr
\RodInt{17}\kern5.4\TU&&&17\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{169}&&&169&&\cr
\RodInt{169}&&&169&&\cr
\RodInt{3}&&&3&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{507}&&&507&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{49}\kern5.4\TU&&&49\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{502}&&&502&&\cr
\RodInt{49}\kern5.4\TU&&&49\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{17}&&&17&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{170}&&&170&&\cr
\RodInt{169}&&&169&&\cr
\RodInt{170}&&&170&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{339}&&&339&&\cr
}{150pt}{}}%
}{The written working of the Siku editors for 12.10 to 12.12: subtraction by turns from 8,967 and 7,933 down to 339 and 17; the way back, with the numbers of lines 5 and 6; the check; and 339 divided by 17, 507 by 49. {[this edition: frame 2, row 7, left number: the calculation gives 21; row 8, left number: 23; row 9, left number: 26; frame 5, row 3: 507]}}
\Unit{shushu-012.13}{12.13}{次以日法乘朔䇿日，得數併朔餘，為朔率。}{[Siku editors: Next multiply the days of the new-moon interval by the day divisor. Add the new-moon remainder to the product, and that is the new-moon rate.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16900}&&&\RodInt{6900}&&&16,900&&&6,900&&\cr
\RodInt{2431}&&&\RodInt{29}&&&2,431&&&29&&\cr
\RodInt{410839}&&&\RodInt{490100}&&&410,839&&&490,100&&\cr
&&&\RodInt{499067}&&&&&&499,067&&\cr
&&&\RodInt{8967}&&&&&&8,967&&\cr
&&&\RodInt{490100}&&&&&&490,100&&\cr
}{190pt}{}}%
}{{[this edition: row 1, right number: the calculation gives 16,900]}}
\Unit{shushu-012.14}{12.14}{斗分見偶則棄，見竒則收為偶。}{[Siku editors: For the dipper fraction, if the number in fen is even, drop the rest; if it is odd, round up to make it even.]}
\Unit{shushu-012.15}{12.15}{按：此係棄分以下數不用也。分為偶數，即用其數；分為竒數，則杪微進一分，併為偶數；如無杪微，即加一分。}{[Siku editors: What is dropped here is the numbers below the fen. If the number in fen is even, use it as it stands. If it is odd, advance the miao and wei to 1 fen and add it in to make an even number. If there are no miao or wei, just add 1 fen.]}
\Unit{shushu-013.1}{13.1}{又按：算中用數，以日法分一萬六千九百分為主，斗分定為四千一百零八，為偶數，氣骨分亦定為偶數。其各時刻分皆由日分比例而得，故變時刻分為日分求之，無不合。}{[Siku editors: The use numbers in the reckoning are also based on the 16,900 fen of the day divisor. The dipper fraction is fixed at 4,108, an even number, and the qi-bone in fen is fixed at an even number too. The parts for each double hour and ke are all found by proportion from the parts of a day. So when we convert the parts for double hours and ke into parts of a day to do the reckoning, none fails to agree.]}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.1}{l0.1.1}{o0}\BoardLine{r0.3.0}{l0.5.1}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&\BoardMark{l0.0.1}\RodInt{4108}&&\BoardMark{r0.0.1}&1&&&4,108&&\cr
\RodInt{0}&&&\BoardMark{l0.1.1}\RodInt{16900}&&\BoardMark{r0.1.1}&0&&&16,900&&\cr
&&&\RodInt{4}&&&&&&4&&\cr
\BoardMark{l0.3.0}\RodInt{1}&&\BoardMark{r0.3.0}&\RodInt{4108}&&&1&&&4,108&&\cr
\RodInt{0}&&&\RodInt{468}&&&0&&&468&&\cr
&&&\BoardMark{l0.5.1}\RodInt{4}&&\BoardMark{r0.5.1}&&&&4&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.1.1}{l1.2.1}{o1}\BoardLine{r1.5.0}{l1.3.1}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{8}&&&&&&8&&\cr
\RodInt{1}&&&\BoardMark{l1.1.1}\RodInt{4108}&&\BoardMark{r1.1.1}&1&&&4,108&&\cr
\RodInt{4}&&&\BoardMark{l1.2.1}\RodInt{468}&&\BoardMark{r1.2.1}&4&&&468&&\cr
&&&\BoardMark{l1.3.1}\RodInt{8}&&\BoardMark{r1.3.1}&&&&8&&\cr
\RodInt{1}&&&\RodInt{364}&&&1&&&364&&\cr
\BoardMark{l1.5.0}\RodInt{4}&&\BoardMark{r1.5.0}&\RodInt{468}&&&4&&&468&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o2}\BoardBend{l2.0.1}{l2.1.1}{o2}\BoardLine{r2.3.0}{l2.5.1}{o2}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{33}&&&\BoardMark{l2.0.1}\RodInt{364}&&\BoardMark{r2.0.1}&33&&&364&&\cr
\RodInt{4}&&&\BoardMark{l2.1.1}\RodInt{468}&&\BoardMark{r2.1.1}&4&&&468&&\cr
&&&\RodInt{1}&&&&&&1&&\cr
\BoardMark{l2.3.0}\RodInt{33}&&\BoardMark{r2.3.0}&\RodInt{364}&&&33&&&364&&\cr
\RodInt{4}&&&\RodInt{104}&&&4&&&104&&\cr
&&&\BoardMark{l2.5.1}\RodInt{1}&&\BoardMark{r2.5.1}&&&&1&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o3}\BoardBend{l3.1.1}{l3.2.1}{o3}\BoardLine{r3.5.0}{l3.3.1}{o3}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{3}&&&&&&3&&\cr
\RodInt{33}&&&\BoardMark{l3.1.1}\RodInt{364}&&\BoardMark{r3.1.1}&33&&&364&&\cr
\RodInt{37}&&&\BoardMark{l3.2.1}\RodInt{104}&&\BoardMark{r3.2.1}&37&&&104&&\cr
&&&\BoardMark{l3.3.1}\RodInt{3}&&\BoardMark{r3.3.1}&&&&3&&\cr
\RodInt{33}&&&\RodInt{52}&&&33&&&52&&\cr
\BoardMark{l3.5.0}\RodInt{37}&&\BoardMark{r3.5.0}&\RodInt{104}&&&37&&&104&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.0.1}{l4.1.1}{o4}\BoardLine{r4.3.0}{l4.5.1}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{144}&&&\BoardMark{l4.0.1}\RodInt{52}&&\BoardMark{r4.0.1}&144&&&52&&\cr
\RodInt{37}&&&\BoardMark{l4.1.1}\RodInt{104}&&\BoardMark{r4.1.1}&37&&&104&&\cr
&&&\RodInt{1}&&&&&&1&&\cr
\BoardMark{l4.3.0}\RodInt{144}&&\BoardMark{r4.3.0}&\RodInt{52}&&&144&&&52&&\cr
\RodInt{37}&&&\RodInt{52}&&&37&&&52&&\cr
&&&\BoardMark{l4.5.1}\RodInt{1}&&\BoardMark{r4.5.1}&&&&1&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o5}\BoardBend{l5.0.0}{l5.3.0}{o5}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l5.0.0}\RodInt{144}&&\BoardMark{r5.0.0}&\RodInt{52}&&&144&&&52&&\cr
\RodInt{181}&&&\RodInt{52}&&&181&&&52&&\cr
\RodInt{144}&&&\RodInt{52}&&&144&&&52&&\cr
\BoardMark{l5.3.0}\RodInt{325}&&\BoardMark{r5.3.0}&\RodInt{52}&&&325&&&52&&\cr
}{190pt}{}}%
}{The Great Extension. On the right are the two numbers, divided into each other in turn; on the left the number that belongs to each, starting from 1 and 0; the quotient stands alone. The upper half of a frame is before the division, the lower half after it. The common measure is 52, the multiplier 144, the bu-cycle rate 325.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.1}{l0.1.1}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{144}&&&\BoardMark{l0.0.1}\RodInt{52}&&\BoardMark{r0.0.1}&144&&&52&&\cr
\RodInt{325}&&&\BoardMark{l0.1.1}\RodInt{60}&&\BoardMark{r0.1.1}&325&&&60&&\cr
\RodInt{144}&&&&&&144&&&&&\cr
&&&\RodInt{3120}&&&&&&3,120&&\cr
\RodInt{325}&&&&&&325&&&&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.0.0}{l1.1.0}{o1}\BoardBend{l1.4.0}{l1.5.0}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{11}&\RodFrac{446154}&\BoardMark{r1.0.0}&11&.446154&\cr
\BoardMark{l1.1.0}\RodInt{16900}&&\BoardMark{r1.1.0}&16,900&&\cr
\RodInt{193440}&\RodFrac{0026}&&193,440&.0026&\cr
\RodInt{62}&&&62&&\cr
\BoardMark{l1.4.0}\RodInt{193440}&&\BoardMark{r1.4.0}&193,440&&\cr
\BoardMark{l1.5.0}\RodInt{3120}&&\BoardMark{r1.5.0}&3,120&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o2}\BoardBend{l2.0.0}{l2.1.0}{o2}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l2.0.0}\RodInt{62}&&\BoardMark{r2.0.0}&62&&\cr
\BoardMark{l2.1.0}\RodInt{144}&&\BoardMark{r2.1.0}&144&&\cr
\RodInt{8928}&&&8,928&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{8928}&&&8,928&&\cr
\RodInt{325}&&&325&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o3}\BoardBend{l3.1.0}{l3.2.0}{o3}\BoardBend{l3.3.0}{l3.4.0}{o3}\BoardBend{l3.5.0}{l3.6.0}{o3}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9180}&&&9,180&&\cr
\BoardMark{l3.1.0}\RodInt{153}&&\BoardMark{r3.1.0}&153&&\cr
\BoardMark{l3.2.0}\RodInt{60}&&\BoardMark{r3.2.0}&60&&\cr
\BoardMark{l3.3.0}\RodInt{365}&&\BoardMark{r3.3.0}&365&&\cr
\BoardMark{l3.4.0}\RodInt{16900}&&\BoardMark{r3.4.0}&16,900&&\cr
\BoardMark{l3.5.0}\RodInt{6168500}&&\BoardMark{r3.5.0}&6,168,500&&\cr
\BoardMark{l3.6.0}\RodInt{4108}&&\BoardMark{r3.6.0}&4,108&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.1.0}{l4.2.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6172608}&&&6,172,608&&\cr
\BoardMark{l4.1.0}\RodInt{499067}&&\BoardMark{r4.1.0}&499,067&&\cr
\BoardMark{l4.2.0}\RodInt{12}&&\BoardMark{r4.2.0}&12&&\cr
\RodInt{6172608}&&&6,172,608&&\cr
\RodInt{5988804}&&&5,988,804&&\cr
\RodInt{183804}&&&183,804&&\cr
\RodInt{9180}&&&9,180&&\cr
\RodInt{1687320720}&&&1,687,320,720&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-013.3}{13.3}{按：求入元嵗法，用斗分與日法分求等率、乘率。蓋以六十年之嵗實積分與紀法分相約，後以六十除紀法分，得日法分為定；以六十除嵗實積分，得斗分為竒。求得蔀數、乘數，皆與六十年之嵗實積分與紀法分所求者同，惟等數則為六十之一，故以六十乘之為乘分，以約氣骨分，然後以乘數乘之，滿蔀數去之，所得用數為六十年之周數，故以六十乘之始為年數。此立法之意也。然以六十年為周數，則六十年之間其氣骨數有合者則不可得，故所得年數較以嵗實分、紀分相求者為逺也。}{[Siku editors: The method for finding the entering-epoch years uses the dipper fraction and the day-divisor parts to find the common-measure rate and the multiplier. At bottom, it reduces the accumulated year-length parts of 60 years against the cycle-divisor parts, and then divides the cycle-divisor parts by 60 to get the day-divisor parts as the definite number, and divides the accumulated year-length parts by 60 to get the dipper fraction as the residue. The bu-cycle number and multiplier found in this way are both identical to those found from the accumulated year-length parts of 60 years and the cycle-divisor parts, except that the common measure is \(\tfrac{1}{60}\) as large. So you multiply it by 60 as the product parts to divide the qi-bone parts, then multiply by the multiplier and remove the bu-cycle number as often as it fits. The use number you get is a count of 60-year cycles, so only when you multiply it by 60 does it become a count of years. This is the idea behind constructing the method. However, taking 60 years as the cycle means that any match for the qi-bone number falling within those 60 years cannot be found, so the number of years you get is farther back than what you find by solving with the year-length parts and cycle parts.]}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.3.0}{l0.4.0}{o0}\BoardBend{l0.5.0}{l0.6.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1687320720}&&&1,687,320,720&&\cr
\RodInt{499067}&&&499,067&&\cr
\RodInt{374260}&&&374,260&&\cr
\BoardMark{l0.3.0}\RodInt{1755562}&&\BoardMark{r0.3.0}&1,755,562&&\cr
\BoardMark{l0.4.0}\RodInt{16900}&&\BoardMark{r0.4.0}&16,900&&\cr
\BoardMark{l0.5.0}\RodInt{296689973}&&\BoardMark{r0.5.0}&296,689,973&&\cr
\BoardMark{l0.6.0}\RodInt{22}&&\BoardMark{r0.6.0}&22&&\cr
\RodInt{29669}&&&29,669&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{193440}&&&193,440&&\cr
\RodInt{29669}&&&29,669&&\cr
\RodInt{163771}&&&163,771&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{16900}&&&16,900&&\cr
\RodInt{200}&&&200&&\cr
\RodInt{84}&\RodFrac{5}&&84&.5&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{474260}&&&474,260&&\cr
\RodInt{163771}&&&163,771&&\cr
\RodInt{310489}&&&310,489&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{499067}&&&499,067&&\cr
\RodInt{163771}&&&163,771&&\cr
\RodInt{662838}&&&662,838&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{188578}&&&188,578&&\cr
\RodInt{474260}&&&474,260&&\cr
\RodInt{662838}&&&662,838&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{60}&&&60&&\cr
\RodInt{16900}&&&16,900&&\cr
\RodInt{1014000}&&&1,014,000&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.3.0}{l4.4.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19500}&&&19,500&&\cr
\RodInt{1014000}&&&1,014,000&&\cr
\RodInt{52}&&&52&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\BoardMark{l4.3.0}\RodInt{19500}&&\BoardMark{r4.3.0}&19,500&&\cr
\BoardMark{l4.4.0}\RodInt{183804}&&\BoardMark{r4.4.0}&183,804&&\cr
\RodInt{3584178}&&&3,584,178&&\cr
\RodInt{499067}&&&499,067&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o5}\BoardBend{l5.1.0}{l5.2.0}{o5}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{377373}&&&377,373&&\cr
\BoardMark{l5.1.0}\RodInt{100000000}&&\BoardMark{r5.1.0}&100,000,000&&\cr
\BoardMark{l5.2.0}\RodInt{9180}&&\BoardMark{r5.2.0}&9,180&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5127}&&&5,127&&\cr
\RodInt{99990820}&&&99,990,820&&\cr
\RodInt{19500}&&&19,500&&\cr
}{150pt}{}}%
}{{[this edition: frame 1, row 3: the calculation gives 474,260; row 6: 296,689,978; frame 6, row 1: 377,873]}}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.1}{l0.1.1}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\BoardMark{l0.0.1}\RodInt{377873}&&\BoardMark{r0.0.1}&&&&377,873&&\cr
&&&\BoardMark{l0.1.1}\RodInt{49962}&&\BoardMark{r0.1.1}&&&&49,962&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\RodInt{1}&&&&&&1&&\cr
\RodInt{1}&&&\RodInt{377873}&&&1&&&377,873&&\cr
\RodInt{0}&&&\RodInt{121194}&&&0&&&121,194&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.1.1}{l1.2.1}{o1}\BoardLine{r1.5.0}{l1.3.1}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{3}&&&&&&3&&\cr
\RodInt{1}&&&\BoardMark{l1.1.1}\RodInt{377873}&&\BoardMark{r1.1.1}&1&&&377,873&&\cr
\RodInt{1}&&&\BoardMark{l1.2.1}\RodInt{121194}&&\BoardMark{r1.2.1}&1&&&121,194&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\BoardMark{l1.3.1}\RodInt{3}&&\BoardMark{r1.3.1}&&&&3&&\cr
\RodInt{1}&&&\RodInt{14291}&&&1&&&14,291&&\cr
\BoardMark{l1.5.0}\RodInt{1}&&\BoardMark{r1.5.0}&\RodInt{121194}&&&1&&&121,194&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o2}\BoardBend{l2.0.1}{l2.1.1}{o2}\BoardLine{r2.3.0}{l2.5.1}{o2}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&&\BoardMark{l2.0.1}\RodInt{14291}&&\BoardMark{r2.0.1}&4&&&14,291&&\cr
\RodInt{1}&&&\BoardMark{l2.1.1}\RodInt{121194}&&\BoardMark{r2.1.1}&1&&&121,194&&\cr
&&&\RodInt{8}&&&&&&8&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\BoardMark{l2.3.0}\RodInt{4}&&\BoardMark{r2.3.0}&\RodInt{14291}&&&4&&&14,291&&\cr
\RodInt{1}&&&\RodInt{6866}&&&1&&&6,866&&\cr
&&&\BoardMark{l2.5.1}\RodInt{8}&&\BoardMark{r2.5.1}&&&&8&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o3}\BoardBend{l3.1.1}{l3.2.1}{o3}\BoardLine{r3.5.0}{l3.3.1}{o3}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{2}&&&&&&2&&\cr
\RodInt{4}&&&\BoardMark{l3.1.1}\RodInt{14291}&&\BoardMark{r3.1.1}&4&&&14,291&&\cr
\RodInt{33}&&&\BoardMark{l3.2.1}\RodInt{6866}&&\BoardMark{r3.2.1}&33&&&6,866&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\BoardMark{l3.3.1}\RodInt{2}&&\BoardMark{r3.3.1}&&&&2&&\cr
\RodInt{4}&&&\RodInt{559}&&&4&&&559&&\cr
\BoardMark{l3.5.0}\RodInt{33}&&\BoardMark{r3.5.0}&\RodInt{6866}&&&33&&&6,866&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.0.1}{l4.1.1}{o4}\BoardLine{r4.3.0}{l4.5.1}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&\BoardMark{l4.0.1}\RodInt{559}&&\BoardMark{r4.0.1}&70&&&559&&\cr
\RodInt{33}&&&\BoardMark{l4.1.1}\RodInt{6866}&&\BoardMark{r4.1.1}&33&&&6,866&&\cr
&&&\RodInt{12}&&&&&&12&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\BoardMark{l4.3.0}\RodInt{70}&&\BoardMark{r4.3.0}&\RodInt{559}&&&70&&&559&&\cr
\RodInt{33}&&&\RodInt{158}&&&33&&&158&&\cr
&&&\BoardMark{l4.5.1}\RodInt{12}&&\BoardMark{r4.5.1}&&&&12&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o5}\BoardBend{l5.1.1}{l5.2.1}{o5}\BoardLine{r5.5.0}{l5.3.1}{o5}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{3}&&&&&&3&&\cr
\RodInt{70}&&&\BoardMark{l5.1.1}\RodInt{559}&&\BoardMark{r5.1.1}&70&&&559&&\cr
\RodInt{873}&&&\BoardMark{l5.2.1}\RodInt{158}&&\BoardMark{r5.2.1}&873&&&158&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\BoardMark{l5.3.1}\RodInt{3}&&\BoardMark{r5.3.1}&&&&3&&\cr
\RodInt{70}&&&\RodInt{85}&&&70&&&85&&\cr
\BoardMark{l5.5.0}\RodInt{873}&&\BoardMark{r5.5.0}&\RodInt{158}&&&873&&&158&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o6}\BoardBend{l6.0.1}{l6.1.1}{o6}\BoardLine{r6.3.0}{l6.5.1}{o6}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2689}&&&\BoardMark{l6.0.1}\RodInt{85}&&\BoardMark{r6.0.1}&2,689&&&85&&\cr
\RodInt{873}&&&\BoardMark{l6.1.1}\RodInt{158}&&\BoardMark{r6.1.1}&873&&&158&&\cr
&&&\RodInt{1}&&&&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\BoardMark{l6.3.0}\RodInt{2689}&&\BoardMark{r6.3.0}&\RodInt{85}&&&2,689&&&85&&\cr
\RodInt{873}&&&\RodInt{73}&&&873&&&73&&\cr
&&&\BoardMark{l6.5.1}\RodInt{1}&&\BoardMark{r6.5.1}&&&&1&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o7}\BoardBend{l7.1.1}{l7.2.1}{o7}\BoardLine{r7.5.0}{l7.3.1}{o7}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{1}&&&&&&1&&\cr
\RodInt{2189}&&&\BoardMark{l7.1.1}\RodInt{85}&&\BoardMark{r7.1.1}&2,189&&&85&&\cr
\RodInt{3562}&&&\BoardMark{l7.2.1}\RodInt{73}&&\BoardMark{r7.2.1}&3,562&&&73&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\BoardMark{l7.3.1}\RodInt{1}&&\BoardMark{r7.3.1}&&&&1&&\cr
\RodInt{2689}&&&\RodInt{12}&&&2,689&&&12&&\cr
\BoardMark{l7.5.0}\RodInt{3562}&&\BoardMark{r7.5.0}&\RodInt{73}&&&3,562&&&73&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o8}\BoardBend{l8.0.1}{l8.1.1}{o8}\BoardLine{r8.3.0}{l8.5.1}{o8}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6251}&&&\BoardMark{l8.0.1}\RodInt{12}&&\BoardMark{r8.0.1}&6,251&&&12&&\cr
\RodInt{3562}&&&\BoardMark{l8.1.1}\RodInt{73}&&\BoardMark{r8.1.1}&3,562&&&73&&\cr
&&&\RodInt{6}&&&&&&6&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\BoardMark{l8.3.0}\RodInt{6251}&&\BoardMark{r8.3.0}&\RodInt{12}&&&6,251&&&12&&\cr
\RodInt{3562}&&&\RodInt{1}&&&3,562&&&1&&\cr
&&&\BoardMark{l8.5.1}\RodInt{6}&&\BoardMark{r8.5.1}&&&&6&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o9}\BoardBend{l9.1.1}{l9.2.1}{o9}\BoardLine{r9.5.0}{l9.3.1}{o9}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{11}&&&&&&11&&\cr
\RodInt{6251}&&&\BoardMark{l9.1.1}\RodInt{12}&&\BoardMark{r9.1.1}&6,251&&&12&&\cr
\RodInt{41068}&&&\BoardMark{l9.2.1}\RodInt{1}&&\BoardMark{r9.2.1}&41,068&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\BoardMark{l9.3.1}\RodInt{11}&&\BoardMark{r9.3.1}&&&&11&&\cr
\RodInt{6251}&&&\RodInt{1}&&&6,251&&&1&&\cr
\BoardMark{l9.5.0}\RodInt{41068}&&\BoardMark{r9.5.0}&\RodInt{1}&&&41,068&&&1&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o10}\BoardBend{l10.0.1}{l10.1.1}{o10}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{457999}&&&\BoardMark{l10.0.1}\RodInt{1}&&\BoardMark{r10.0.1}&457,999&&&1&&\cr
\RodInt{41068}&&&\BoardMark{l10.1.1}\RodInt{1}&&\BoardMark{r10.1.1}&41,068&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{457999}&&&\RodInt{1}&&&457,999&&&1&&\cr
\RodInt{499067}&&&\RodInt{0}&&&499,067&&&0&&\cr
}{190pt}{}}%
}{The Great Extension. On the right are the two numbers, divided into each other in turn; on the left the number that belongs to each, starting from 1 and 0; the quotient stands alone. The upper half of a frame is before the division, the lower half after it. The common measure is 1, the multiplier 457,999, the bu-cycle number 499,067. {[this edition: frame 1, row 2: the calculation gives 499,067; frame 8, row 2, left number: 2,689]}}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{457999}&&\BoardMark{r0.0.0}&457,999&&\cr
\BoardMark{l0.1.0}\RodInt{188578}&&\BoardMark{r0.1.0}&188,578&&\cr
\BoardMark{l0.2.0}\RodInt{86368535422}&&\BoardMark{r0.2.0}&86,368,535,422&&\cr
\BoardMark{l0.3.0}\RodInt{499067}&&\BoardMark{r0.3.0}&499,067&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{402}&&&402&&\cr
\RodInt{5127}&&&5,127&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.0.0}{l1.1.0}{o1}\BoardBend{l1.2.0}{l1.3.0}{o1}\BoardBend{l1.4.0}{l1.5.0}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{402}&&\BoardMark{r1.0.0}&402&&\cr
\BoardMark{l1.1.0}\RodInt{19500}&&\BoardMark{r1.1.0}&19,500&&\cr
\BoardMark{l1.2.0}\RodInt{7839000}&&\BoardMark{r1.2.0}&7,839,000&&\cr
\BoardMark{l1.3.0}\RodInt{9180}&&\BoardMark{r1.3.0}&9,180&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\BoardMark{l1.4.0}\RodInt{7848180}&&\BoardMark{r1.4.0}&7,848,180&&\cr
\BoardMark{l1.5.0}\RodInt{3}&&\BoardMark{r1.5.0}&3&&\cr
\RodInt{7848183}&&&7,848,183&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-013.5}{13.5}{按：氣元一萬九千五百，乃前蔀數三百二十五以六十乘之之數。蓋求入元嵗用六十倍者，故此仍用六十倍也。}{[Siku editors: The qi epoch of 19,500 is the earlier bu-cycle number, 325, multiplied by 60. Finding the years into the epoch used a factor of 60, so we still use that factor here.]}
\Unit{shushu-013.6}{13.6}{又按：此皆用六十年嵗實分求得之數，與用一嵗實分求得之數同，蓋因積年數為六十度盡之數；若非六十度盡之數，則得數必逺也。今依其數另設一題，以明其法。}{[Siku editors: Note also: All of these are numbers found using the year-length parts of 60 years. They agree with the numbers found using the year-length parts of 1 year only because the accumulated years are a number measured evenly by 60. If it were not a number measured evenly by 60, the number you get would necessarily be farther off. We now set up another problem using its numbers to make the method clear.]}
\Unit{shushu-013.7}{13.7}{設宋開禧厯：日法一萬六千九百分，嵗實分六百一十七萬二千六百零八法，紀率分一百零一萬四千分，朔率分四十九萬九千零六十七分；嘉泰甲子嵗天正冬至距甲子日子正後十九萬三千四百四十分{\zhsmall 古名氣骨}，十一月朔距甲子日子正後二萬九千六百六十九分{\zhsmall 古名朔骨}。問距歴元甲子子正初刻冬至朔之積年幾何？答曰：七百八十四萬八千一百八十年。}{[Siku editors: Suppose that in the Song Kaixi Calendar the day divisor is 16,900 fen, the year length in fen is 6,172,608 divisors {\zhsmall [this edition: \mbox{分,} parts]}, the cycle rate in fen is 1,014,000 fen, and the new-moon rate in fen is 499,067 fen. In the jiazi year of Jiatai the winter solstice at the start of the astronomical year falls 193,440 fen after midnight on a jiazi day (formerly called the qi-bone), and the new moon of the 11th month falls 29,669 fen after midnight on a jiazi day (formerly called the new-moon bone). Question: How many accumulated years have passed since the winter solstice and new moon at the calendar epoch, at the first ke at midnight on jiazi? Answer: 7,848,180 years.]}
\Unit{shushu-013.8}{13.8}{法：以紀率為紀定，紀率除嵗率{\zhsmall 即嵗實分}，餘八萬八千六百零八分，為紀竒。依大衍術求至竒一百零三，餘分六百二十四，餘分可以度盡上數，則命六百二十四為等數，一百零三為乘數。又求得竒一千六百二十五，無餘分，則命一千六百二十五為蔀數。乃以等數約氣骨分，得三百一十，以乘數乘之，得三萬一千九百三十，滿蔀數去之，餘一千零五十五，即專以氣骨分求得距厯年之積年數也。}{[Siku editors: Method: Take the cycle rate as the cycle definite number. Divide the year rate (that is, the year length in fen) by the cycle rate. The remainder, 88,608 fen, is the cycle residue. Follow the Great Extension method until 103 times the residue leaves 624 fen. The remainder in fen measures the number above exactly, so call 624 the common measure and 103 the multiplier. Find also that 1,625 times the residue leaves no remainder in fen, and call 1,625 the bu-cycle number. Now divide the qi-bone in fen by the common measure to get 310 and multiply it by the multiplier to get 31,930. Remove the bu-cycle number as often as it fits, leaving 1,055. This is the number of accumulated years to the calendar year found from the qi-bone in fen alone.]}
\Unit{shushu-013.9}{13.9}{舊法以斗分{\zhsmall 嵗餘分四千一百零八}為竒，日法為定，求得等數，一紀法六十乘之，以約氣骨，得數以乘數乘之，蔀數除之，餘數又以六千乘之為積年，名入元嵗。其術未密{\zhsmall 詳前}，故所得積年為九千一百八十，其數亦較逺也。}{[Siku editors: The old method takes the dipper fraction (the fractional part of the year remainder, 4,108) as the residue and the day divisor as the definite number. Find the common measure, multiply it by 60, the divisor for one {\zhsmall [this edition: \mbox{以,} for the 一 of the print]} cycle, and divide the qi-bone by that. Multiply the result by the multiplier and divide it by the bu-cycle number. Then multiply the remainder by 6,000 {\zhsmall [this edition: 60]} to get the accumulated years, called the years into the epoch. The method is not precise enough (see the details above), so the accumulated years it gives are 9,180, and this number is also farther away.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip27.6pt\hfil#&#\hfil&#\hfil\hskip27.6pt&\hskip14pt\hskip17.4pt\hfil#&#\hfil&#\hfil\hskip17.4pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{紀竒}\hfil&\multispan3\kern14pt\hfil\BoardZh{紀定}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue for the cycle}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number for the cycle}\hfil&&&\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{88608}&&&1&&&0&&&88,608&&\cr
&&&&&&\RodInt{11}&&&&&&&&&11&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{11}&&&\RodInt{0}&&&\RodInt{974688}&&&11&&&0&&&974,688&&\cr
&&&\RodInt{1}&&&\RodInt{1014000}&&&&&&1&&&1,014,000&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{11}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{2}&&&11&&&1&&\kern4pt\BoardEn{negative}&2&&\cr
&&&&&&\RodInt{2}&&&&&&&&&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{22}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{78624}&&\kern4pt\BoardZh{少}&22&&&2&&\kern4pt\BoardEn{negative}&78,624&&\kern4pt\BoardEn{short}\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{88608}&&&1&&&0&&&88,608&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{23}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{9984}&&\kern4pt\BoardZh{多}&23&&&2&&\kern4pt\BoardEn{negative}&9,984&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{3}&&&&&&&&&3&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{69}&&&\RodInt{6}&&\kern4pt\BoardZh{負}&\RodInt{29952}&&\kern4pt\BoardZh{多}&69&&&6&&\kern4pt\BoardEn{negative}&29,952&&\kern4pt\BoardEn{over}\cr
\RodInt{11}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{39312}&&\kern4pt\BoardZh{少}&11&&&1&&\kern4pt\BoardEn{negative}&39,312&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{100}&&&\RodInt{7}&&\kern4pt\BoardZh{負}&\RodInt{9360}&&\kern4pt\BoardZh{少}&100&&&7&&\kern4pt\BoardEn{negative}&9,360&&\kern4pt\BoardEn{short}\cr
\RodInt{3}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{9984}&&\kern4pt\BoardZh{多}&3&&&2&&\kern4pt\BoardEn{negative}&9,984&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}&&&\RodInt{9}&&\kern4pt\BoardZh{負}&\RodInt{624}&&\kern4pt\BoardZh{多}&&&&9&&\kern4pt\BoardEn{negative}&624&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{15}&&&&&&&&&15&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1545}&&&\RodInt{135}&&\kern4pt\BoardZh{負}&\RodInt{9360}&&\kern4pt\BoardZh{多}&1,545&&&135&&\kern4pt\BoardEn{negative}&9,360&&\kern4pt\BoardEn{over}\cr
\RodInt{80}&&&\RodInt{7}&&\kern4pt\BoardZh{負}&\RodInt{9360}&&\kern4pt\BoardZh{少}&80&&&7&&\kern4pt\BoardEn{negative}&9,360&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1625}&&&\RodInt{442}&&\kern4pt\BoardZh{負}&\RodInt{0}&&&1,625&&&442&&\kern4pt\BoardEn{negative}&0&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{624}&&\kern4pt\BoardZh{第數}&624&&\kern4pt\BoardEn{common measure}\cr
\RodInt{103}&&\kern4pt\BoardZh{乘數}&103&&\kern4pt\BoardEn{multiplier}\cr
\RodInt{1625}&&\kern4pt\BoardZh{蔀數}&1,625&&\kern4pt\BoardEn{bu-cycle number}\cr
}{150pt}{}}%
}{The written working of the Siku editors. 88,608 and 1,014,000 are subtracted from each other in turn; a number alone on the right is the multiplier for the line above it; 紀竒 and 紀定 count how often each of the two numbers has been used. {[this edition: frame 1, row 6, right number: the calculation gives 39,312; row 14, left number: 80; row 15, left number: 23; row 20, middle number: 142; 第數 is a slip for 等數]}}
\Unit{shushu-013.10}{13.10}{次以蔀數{\zhsmall 即嵗實紀法滿一會年數}乘嵗率，得一百億三千四十八萬八千，滿朔率去之，餘二十三萬九千四百三十四，舊名氣元閏，為朔竒，朔率為朔定。依前法求得等數一，乗數六千二百五十一，蔀率四十九萬九千零六十七。次以前所得積年乗嵗率，滿朔率去之，餘二十七萬五千二百二十四，為前朔距至前分數，舊名入元閏。以嘉泰甲子氣骨、朔骨相減，得十六萬三千七百七十一，為後朔距至前分數，舊名閏骨。}{[Siku editors: Next multiply the year rate by the bu-cycle number (that is, the number of years in one cycle of coincidence, when the cycle divisor measures the accumulated year length exactly) to get 10,030,488,000. Remove the new-moon rate as often as it fits, leaving 239,434, formerly called the qi-epoch intercalation. Take this as the new-moon residue and take the new-moon rate as the new-moon definite number. By the preceding method, find 1 as the common measure, 6,251 as the multiplier, and 499,067 as the bu-cycle rate. Next multiply the year rate by the accumulated years found earlier. Remove the new-moon rate as often as it fits. The remainder of 275,224 is the number of fen by which the earlier new moon precedes the solstice, formerly called the intercalation on entering the epoch. Take the difference between the qi-bone and new-moon bone for jiazi of Jiatai. This gives 163,771, the number of fen by which the later new moon precedes the solstice, formerly called the intercalary bone.]}
\Unit{shushu-013.11}{13.11}{夫十一月朔常在冬至前退行，今前逺後近，是已退過一朔䇿，則於後閏骨内加一朔䇿，再減去入元閏，餘三十八萬七千六百一十四，為後朔前朔相差之分數，舊名閏縮。乃以等數約閏縮，仍得原數，以乘數乘之，滿蔀數去之，餘四千八百二十九，為會數。乃以一會年數{\zhsmall 即前蔀數}乗之，得七百八十四萬七千一百二十五，為朔積年，加入前積年，得七百八十四萬八千一百八十，為嘉泰甲子積年。}{[Siku editors: Now the new moon of the 11th month falls before the winter solstice and is always moving back. Here the earlier one is farther from the solstice and the later one is nearer, so it has already moved back past 1 new-moon interval. Add 1 new-moon interval to the later intercalary bone and then subtract the intercalation on entering the epoch. What is left, 387,614, is the difference in fen between the later and earlier new moons, formerly called the intercalary contraction. Divide the intercalary contraction by the common measure, which gives back the same number, and multiply it by the multiplier. Remove the bu-cycle number as often as it fits. The remainder, 4,829, is the number of cycles of coincidence. Then multiply it by the number of years in one cycle of coincidence (that is, the earlier bu-cycle number) to get 7,847,125, the new-moon accumulated years. Add this to the earlier accumulated years to get 7,848,180, the accumulated years for jiazi of Jiatai.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip24.8pt\hfil#&#\hfil&#\hfil\hskip24.8pt&\hskip14pt\hskip7.0pt\hfil#&#\hfil&#\hfil\hskip7.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{朔竒}\hfil&\multispan3\kern14pt\hfil\BoardZh{朔定}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue for the new moon}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number for the new moon}\hfil&&&\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{239434}&&&1&&&0&&&239,434&&\cr
&&&&&&\RodInt{2}&&&&&&&&&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&\RodInt{0}&&&\RodInt{478868}&&&2&&&0&&&478,868&&\cr
&&&\RodInt{1}&&&\RodInt{499067}&&&&&&1&&&499,067&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{99}&&&2&&&1&&\kern4pt\BoardEn{negative}&99&&\cr
&&&&&&\RodInt{11}&&&&&&&&&11&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{22}&&&\RodInt{11}&&\kern4pt\BoardZh{負}&\RodInt{222189}&&\kern4pt\BoardZh{少}&22&&&11&&\kern4pt\BoardEn{negative}&222,189&&\kern4pt\BoardEn{short}\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{239434}&&&1&&&0&&&239,434&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{23}&&&\RodInt{11}&&\kern4pt\BoardZh{負}&\RodInt{17245}&&\kern4pt\BoardZh{多}&23&&&11&&\kern4pt\BoardEn{negative}&17,245&&\kern4pt\BoardEn{over}\cr
\RodInt{2}&&&\RodInt{1}&&&\RodInt{20199}&&\kern4pt\BoardZh{少}&2&&&1&&&20,199&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{25}&&&\RodInt{12}&&\kern4pt\BoardZh{負}&\RodInt{2954}&&\kern4pt\BoardZh{少}&25&&&12&&\kern4pt\BoardEn{negative}&2,954&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{125}&&&\RodInt{60}&&\kern4pt\BoardZh{負}&\RodInt{14770}&&\kern4pt\BoardZh{少}&125&&&60&&\kern4pt\BoardEn{negative}&14,770&&\kern4pt\BoardEn{short}\cr
\RodInt{23}&&&\RodInt{1}&&&\RodInt{17245}&&\kern4pt\BoardZh{多}&23&&&1&&&17,245&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{148}&&&\RodInt{71}&&\kern4pt\BoardZh{負}&\RodInt{2475}&&\kern4pt\BoardZh{多}&148&&&71&&\kern4pt\BoardEn{negative}&2,475&&\kern4pt\BoardEn{over}\cr
\RodInt{25}&&&\RodInt{12}&&\kern4pt\BoardZh{負}&\RodInt{2954}&&\kern4pt\BoardZh{少}&25&&&12&&\kern4pt\BoardEn{negative}&2,954&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{173}&&&\RodInt{83}&&\kern4pt\BoardZh{負}&\RodInt{479}&&\kern4pt\BoardZh{少}&173&&&83&&\kern4pt\BoardEn{negative}&479&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{865}&&&\RodInt{415}&&\kern4pt\BoardZh{負}&\RodInt{2395}&&\kern4pt\BoardZh{少}&865&&&415&&\kern4pt\BoardEn{negative}&2,395&&\kern4pt\BoardEn{short}\cr
\RodInt{148}&&&\RodInt{71}&&\kern4pt\BoardZh{負}&\RodInt{2475}&&\kern4pt\BoardZh{多}&148&&&71&&\kern4pt\BoardEn{negative}&2,475&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1013}&&&\RodInt{486}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{多}&1,013&&&486&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5065}&&&\RodInt{2430}&&\kern4pt\BoardZh{負}&\RodInt{400}&&\kern4pt\BoardZh{多}&5,065&&&2,430&&\kern4pt\BoardEn{negative}&400&&\kern4pt\BoardEn{over}\cr
\RodInt{1013}&&&\RodInt{83}&&\kern4pt\BoardZh{負}&\RodInt{479}&&\kern4pt\BoardZh{少}&1,013&&&83&&\kern4pt\BoardEn{negative}&479&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5238}&&&\RodInt{2513}&&\kern4pt\BoardZh{負}&\RodInt{79}&&\kern4pt\BoardZh{少}&5,238&&&2,513&&\kern4pt\BoardEn{negative}&79&&\kern4pt\BoardEn{short}\cr
\RodInt{1013}&&&\RodInt{486}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{多}&1,013&&&486&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{6251}&&&\RodInt{2999}&&\kern4pt\BoardZh{負}&\RodInt{1}&&\kern4pt\BoardZh{多}&6,251&&&2,999&&\kern4pt\BoardEn{negative}&1&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{80}&&&&&&&&&80&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{500080}&&&\RodInt{233920}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{多}&500,080&&&233,920&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{over}\cr
\RodInt{1013}&&&\RodInt{486}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{多}&1,013&&&486&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{499067}&&&\RodInt{239434}&&\kern4pt\BoardZh{負}&\RodInt{0}&&&499,067&&&239,434&&\kern4pt\BoardEn{negative}&0&&\cr
}{190pt}{}}%
}{The same working for 239,434 and 499,067. It ends with the common measure 1, the multiplier 6,251 and the bu-cycle number 499,067. {[this edition: row 6, right number: the calculation gives 20,199; row 15, middle number: 11; row 25, left number: 173; row 30, middle number: 239,920]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip43.0pt\hfil#&#\hfil&#\hfil\hskip43.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip43.0pt\hfil#&#\hfil&#\hfil\hskip43.0pt}{\multispan3\BoardStrut\hfil\BoardZh{等數 一}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{common measure 1}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{乘數 六千二百五十一}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{multiplier 6,251}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{蔀數 四十九萬}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{bu-cycle number 490 thousand}\hfil\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{387614}&&&387,614&&\cr
\RodInt{6251}&&&6,251&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{387614}&&&387,614&&\cr
\RodInt{1938070}\kern5.4\TU&&&1,938,070\kern1\TU&&\cr
\RodInt{775228}\kern10.8\TU&&&775,228\kern10.8\TU&&\cr
\RodInt{2325684}\kern16.2\TU&&&2,325,684\kern16.2\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2422975114}&&&2,422,975,114&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4855}&&&4,855&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{499067}\kern16.2\TU&&&499,067\kern16.2\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2422975114}&&&2,422,975,114&&\cr
\RodInt{1996268}\kern16.2\TU&&&1,996,268\kern16.2\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{4267071}\kern5.4\TU&&&4,267,071\kern1\TU&&\cr
\RodInt{3992536}\kern10.8\TU&&&3,992,536\kern10.8\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2745351}\kern5.4\TU&&&2,745,351\kern1\TU&&\cr
\RodInt{2495335}\kern5.4\TU&&&2,495,335\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2500164}&&&2,500,164&&\cr
\RodInt{2495335}&&&2,495,335&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{4829}&&&4,829&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4829}&&&4,829&&\cr
\RodInt{1625}&&&1,625&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{24145}&&&24,145&&\cr
\RodInt{9658}\kern5.4\TU&&&9,658\kern1\TU&&\cr
\RodInt{28974}\kern10.8\TU&&&28,974\kern10.8\TU&&\cr
\RodInt{4829}\kern16.2\TU&&&4,829\kern16.2\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{7847125}&&&7,847,125&&\cr
\RodInt{1055}&&&1,055&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{7848180}&&&7,848,180&&\cr
}{150pt}{}}%
}{The multiplication 387,614 \(\times\) 6,251, the division by 499,067, which leaves 4,829, and 4,829 \(\times\) 1,625 + 1,055.}
\Unit{shushu-013.12}{13.12}{又法：仍按本法求之。先以嵗率、紀率、朔率求總等，朔率不盡，無總等，各率朔即為各元數。次連環求等，朔元不盡嵗元等數，等數為六百二十四，留嵗元不約，約紀元得一千六百二十五分，為紀泛定，嵗元、朔元即為嵗泛定、朔泛定。次求續等，紀泛定、嵗泛定等數為十三，約嵗泛定，乗紀泛定，得四十七萬四千八百一十六為嵗定，二萬一千一百二十五為紀定，朔泛定即朔定。}{[Siku editors: Another method: Seek it again by the standard method. First seek the general common measure of the year rate, the cycle rate, and the new-moon rate. The new-moon rate leaves a remainder, so there is no general common measure. The respective new-moon {\zhsmall [this edition: \mbox{朔,} new moon, does not belong here]} rates themselves serve as the respective original numbers. Next seek the common measures in linked rings. The original number for the new moon leaves a remainder when divided by the common measure for the original number for the year. This common measure is 624. Leave the original number for the year unreduced and reduce the original number for the cycle to 1,625 parts, the general definite number for the cycle. The original numbers for the year and the new moon are already their general definite numbers. Next seek the continued common measure. The common measure of the general definite numbers for the cycle and the year is 13. Divide the general definite number for the year by it and multiply the general definite number for the cycle by it. This gives 474,816 for the definite number for the year and 21,125 for the definite number for the cycle. The general definite number for the new moon is already its definite number.]}
\Unit{shushu-013.13}{13.13}{三定數連乗，得五○○五八八五五五四六九六○○○，為衍母。紀定、朔定相乗，得八一○九八三八七五，為嵗衍；嵗定、朔定相乗，得二三六九六四九九六六七二，為紀衍；嵗定、紀定相乗，得一○○三○四八八○○○，為朔衍。置各衍數，滿各定數去之，餘嵗竒四七二九六三，紀竒二○○四七，朔竒二三九四三四。}{[Siku editors: Multiply the 3 definite numbers together in succession to get 5,\allowbreak 005,\allowbreak 885,\allowbreak 554,\allowbreak 696,\allowbreak 000 for the extension modulus. Multiply the definite numbers for the cycle and the new moon together to get 810,983,875 {\zhsmall [this edition: 10,542,790,375]} for the extension number for the year; multiply those for the year and the new moon together to get 236,964,996,672 for the extension number for the cycle; multiply those for the year and the cycle together to get 10,030,488,000 for the extension number for the new moon. Set out each extension number and remove its definite number as often as it fits. The residues are 472,963 {\zhsmall [this edition: 450,727]} for the year, 20,047 for the cycle, and 239,434 for the new moon.]}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{810,983,875&&\kern4pt\BoardEn{extension number for the year}&474,816&&\kern4pt\BoardEn{definite number for the year}&6,172,608&&\kern4pt\BoardEn{original number for the year}\cr
236,964,996,672&&\kern4pt\BoardEn{extension number for the cycle}&21,125&&\kern4pt\BoardEn{definite number for the cycle}&1,625&&\kern4pt\BoardEn{original number for the cycle}\cr
100,306,488,000&&\kern4pt\BoardEn{extension number for the new moon}&499,067&&\kern4pt\BoardEn{definite number for the new moon}&499,067&&\kern4pt\BoardEn{original number for the new moon}\cr
&&&500,588,555,469,600&&\kern4pt\BoardEn{extension modulus}&&&\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{810983875}&&\kern4pt\BoardZh{嵗衍}&\RodInt{474816}&&\kern4pt\BoardZh{嵗定}&\RodInt{6172608}&&\kern4pt\BoardZh{嵗元}\cr
\RodInt{236964996672}&&\kern4pt\BoardZh{紀衍}&\RodInt{21125}&&\kern4pt\BoardZh{紀定}&\RodInt{1625}&&\kern4pt\BoardZh{紀元}\cr
\RodInt{100306488000}&&\kern4pt\BoardZh{朔衍}&\RodInt{499067}&&\kern4pt\BoardZh{朔定}&\RodInt{499067}&&\kern4pt\BoardZh{朔元}\cr
&&&\RodInt{500588555469600}&&\kern4pt\BoardZh{衍母}&&&\cr
}{190pt}{}}%
}{{[this edition: row 1, left number: the calculation gives 10,542,790,375; row 3, left number: 10,030,488,000]}}
\Unit{shushu-013.14}{13.14}{次以各定、各竒求各乗數，得嵗乗數{\zhsmall 此題不用嵗乗數，求之以備其數}二四九六七，紀乗數二○○○八，朔乗數六二五一。以各乘數乗各衍數，得各泛用數：嵗泛用二○一九八九三二○七九四六二五，紀泛用四七四一一九五六五四四一三三七六，朔泛用六二七○○五八□四八八○○○。併三泛用，與衍母數等，則泛用即為定用。}{[Siku editors: Next seek each multiplier from its definite number and residue. This gives for the year multiplier (this problem does not use the year multiplier; it is found to complete the set) 24,967 {\zhsmall [this edition: 249,067, as in the table]}, for the cycle multiplier 20,008, and for the new-moon multiplier 6,251. Multiply each extension number by its multiplier to get the general use numbers: 201,989,320,794,625 for the year, 4,\allowbreak 741,\allowbreak 195,\allowbreak 654,\allowbreak 413,\allowbreak 376 {\zhsmall [this edition: 4,\allowbreak 741,\allowbreak 195,\allowbreak 653,\allowbreak 413,\allowbreak 376, as in the table]} for the cycle, and 62,700,58□,488,000 {\zhsmall [this edition: the place of the last but six figure, a ○, is empty in the print]} for the new moon. Add the 3 general use numbers. Their sum equals the extension modulus {\zhsmall [this edition: one more than it]}, so the general use numbers are already the definite use numbers.]}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{201,989,320,794,625&&\kern4pt\BoardEn{general use number for the year}&249,067&&\kern4pt\BoardEn{multiplier for the year}&472,963&&\kern4pt\BoardEn{residue for the year}\cr
4,741,195,653,413,376&&\kern4pt\BoardEn{general use number for the cycle}&20,008&&\kern4pt\BoardEn{multiplier for the cycle}&20,047&&\kern4pt\BoardEn{residue for the cycle}\cr
6,270,058,048,000&&\kern4pt\BoardEn{general use number for the new moon}&6,251&&\kern4pt\BoardEn{multiplier for the new moon}&239,434&&\kern4pt\BoardEn{residue for the new moon}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{201989320794625}&&\kern4pt\BoardZh{嵗泛用}&\RodInt{249067}&&\kern4pt\BoardZh{嵗乘}&\RodInt{472963}&&\kern4pt\BoardZh{嵗竒}\cr
\RodInt{4741195653413376}&&\kern4pt\BoardZh{紀泛用}&\RodInt{20008}&&\kern4pt\BoardZh{紀乘}&\RodInt{20047}&&\kern4pt\BoardZh{紀竒}\cr
\RodInt{6270058048000}&&\kern4pt\BoardZh{朔泛用}&\RodInt{6251}&&\kern4pt\BoardZh{朔乘}&\RodInt{239434}&&\kern4pt\BoardZh{朔竒}\cr
}{190pt}{}}%
}{{[this edition: row 1, right number: the calculation gives 450,727; row 3, left number: 62,700,580,488,000]}}
\Unit{shushu-013.15}{13.15}{乃以氣骨乗紀定用，得九一七一三六八八七一九六二八三四五五三四四○。置氣骨，減去朔骨，餘十六萬三千七百七十一，以乘朔定用，得一○二六八五三六七六七一○○二四八○○○。併數得九二七四○五四二三九六三三八三七○一四四○，滿衍母去之，餘四八四四三七三八六五三四四○，為實，以嵗實分為法除之，得七百八十四萬八千一百八十，即嘉泰甲子積年之數也。此法較前法數繁，然其理可互相發明。後復設一法，兼二法用之。}{[Siku editors: Then multiply the definite use number for the cycle by the qi-bone, giving 9,\allowbreak 171,\allowbreak 368,\allowbreak 871,\allowbreak 962,\allowbreak 834,\allowbreak 553,\allowbreak 440 {\zhsmall [this edition: 917,\allowbreak 136,\allowbreak 887,\allowbreak 196,\allowbreak 283,\allowbreak 453,\allowbreak 440]}. Set out the qi-bone and subtract the new-moon bone. The remainder is 163,771. Multiply the definite use number for the new moon by it, giving 10,\allowbreak 268,\allowbreak 536,\allowbreak 767,\allowbreak 100,\allowbreak 248,\allowbreak 000. Add the numbers to get 927,\allowbreak 405,\allowbreak 423,\allowbreak 963,\allowbreak 383,\allowbreak 701,\allowbreak 440 and remove the extension modulus as often as it fits. The remainder, 48,443,738,653,440, is the dividend. Use the length of the year in parts as divisor. This gives 7,848,180, the accumulated years for the jiazi year of Jiatai. This method takes more arithmetic than the preceding one, but each can shed light on the reasoning of the other. One more method follows, combining the two.]}
\Unit{shushu-013.16}{13.16}{三法：先以嵗率、紀率求等數，得六百二十四，專約紀率，得一六二五分為紀元，嵗率即為嵗元。又求續等數，得十三，以約嵗元，得四七四八一六為嵗定；以乘紀元，得二一一二五為紀定。紀定、嵗定相乘，得一○○三○四八八○○○為衍母。以紀定二一一二五為嵗衍，以嵗定四七四八一六為紀衍。嵗衍小於嵗定，即為嵗竒；紀衍滿紀定去之，餘一○○六六為紀竒。}{[Siku editors: Third method: First seek the common measure of the year rate and the cycle rate. It is 624. Divide only the cycle rate by it, giving 1,625 parts for the original number for the cycle. The year rate itself is the original number for the year. Next seek the continued common measure. It is 13. Divide the original number for the year by it to get 474,816 for the definite number for the year, and multiply the original number for the cycle by it to get 21,125 for the definite number for the cycle. Multiply the definite numbers for the cycle and the year together to get 10,030,488,000 for the extension modulus. Use the definite number 21,125 for the cycle as the extension number for the year, and the definite number 474,816 for the year as the extension number for the cycle. The extension number for the year is less than the definite number for the year and is itself the residue for the year. Remove the definite number for the cycle from the extension number for the cycle as often as it fits. The remainder, 10,066, is the residue for the cycle.]}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{21,125&&\kern4pt\BoardEn{extension number for the year}&474,816&&\kern4pt\BoardEn{definite number for the year}&6,172,608&&\kern4pt\BoardEn{original number for the year}\cr
474,816&&\kern4pt\BoardEn{extension number for the cycle}&21,125&&\kern4pt\BoardEn{definite number for the cycle}&1,625&&\kern4pt\BoardEn{original number for the cycle}\cr
&&&10,030,488,000&&\kern4pt\BoardEn{extension modulus}&&&\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21125}&&\kern4pt\BoardZh{嵗衍}&\RodInt{474816}&&\kern4pt\BoardZh{嵗定}&\RodInt{6172608}&&\kern4pt\BoardZh{嵗元}\cr
\RodInt{474816}&&\kern4pt\BoardZh{紀衍}&\RodInt{21125}&&\kern4pt\BoardZh{紀定}&\RodInt{1625}&&\kern4pt\BoardZh{紀元}\cr
&&&\RodInt{10030488000}&&\kern4pt\BoardZh{衍定}&&&\cr
}{190pt}{}}%
}{{[this edition: 衍定 is a slip for 衍母]}}
\Unit{shushu-013.17}{13.17}{次以各定、各竒求各乘數，得嵗乗數二五四八六一，紀乗數九七八六。以各乗數乗各衍數，得各用數：嵗用數五三八三九三八六二五，紀用數四六四六五四九三七六。乃以氣骨乗紀用數，得八九八八二八五一一二九三四四○，滿衍母去之，餘六五一二一○一四四○為通積分，為實，以嵗實分為法除之，得一千零五十五，即專以氣骨求得第一積年。}{[Siku editors: Next seek each multiplier from its definite number and residue. The multiplier for the year is 254,861, and that for the cycle is 9,786. Multiply each extension number by its multiplier to get its use number: 5,383,938,625 for the year and 4,646,549,376 for the cycle. Then multiply the use number for the cycle by the qi-bone, giving 898,828,511,293,440. Remove the extension modulus as often as it fits. The remainder, 6,512,101,440, is the accumulated time in parts. Use it as the dividend and divide by the length of the year in parts. This gives 1,055, the first set of accumulated years, found from the qi-bone alone.]}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{538,938,625&&\kern4pt\BoardEn{use number for the year}&254,861&&\kern4pt\BoardEn{multiplier for the year}&21,125&&\kern4pt\BoardEn{residue for the year}\cr
4,656,549,376&&\kern4pt\BoardEn{use number for the cycle}&9,786&&\kern4pt\BoardEn{multiplier for the cycle}&10,066&&\kern4pt\BoardEn{residue for the cycle}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{538938625}&&\kern4pt\BoardZh{嵗用}&\RodInt{254861}&&\kern4pt\BoardZh{嵗乘}&\RodInt{21125}&&\kern4pt\BoardZh{嵗竒}\cr
\RodInt{4656549376}&&\kern4pt\BoardZh{紀用}&\RodInt{9786}&&\kern4pt\BoardZh{紀乘}&\RodInt{10066}&&\kern4pt\BoardZh{紀竒}\cr
}{190pt}{}}%
}{{[this edition: row 1, left number: the calculation gives 5,383,938,625; row 2, left number: 4,646,549,376]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip21.2pt\hfil#&#\hfil&#\hfil\hskip21.2pt&\hskip14pt\hskip9.6pt\hfil#&#\hfil&#\hfil\hskip9.6pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{嵗竒}\hfil&\multispan3\kern14pt\hfil\BoardZh{嵗定}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue for the year}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number for the year}\hfil&&&\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{21125}&&&1&&&0&&&21,125&&\cr
&&&&&&\RodInt{22}&&&&&&&&&22&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{22}&&&\RodInt{0}&&&\RodInt{464750}&&&22&&&0&&&464,750&&\cr
&&&\RodInt{1}&&&\RodInt{474816}&&&&&&1&&&474,816&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{22}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{66}&&\kern4pt\BoardZh{少}&22&&&1&&\kern4pt\BoardEn{negative}&66&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{2}&&&&&&&&&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{44}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{132}&&\kern4pt\BoardZh{少}&44&&&2&&\kern4pt\BoardEn{negative}&132&&\kern4pt\BoardEn{short}\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{21125}&&&1&&&0&&&21,125&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{45}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{993}&&\kern4pt\BoardZh{多}&45&&&2&&\kern4pt\BoardEn{negative}&993&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{10}&&&&&&&&&10&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{450}&&&\RodInt{20}&&\kern4pt\BoardZh{負}&\RodInt{9950}&&\kern4pt\BoardZh{多}&450&&&20&&\kern4pt\BoardEn{negative}&9,950&&\kern4pt\BoardEn{over}\cr
\RodInt{22}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{10066}&&\kern4pt\BoardZh{少}&22&&&1&&\kern4pt\BoardEn{negative}&10,066&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{472}&&&\RodInt{21}&&\kern4pt\BoardZh{負}&\RodInt{136}&&\kern4pt\BoardZh{少}&472&&&21&&\kern4pt\BoardEn{negative}&136&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{7}&&&&&&&&&7&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{3304}&&&\RodInt{10047}&&&\RodInt{952}&&\kern4pt\BoardZh{少}&3,304&&&10,047&&&952&&\kern4pt\BoardEn{short}\cr
\RodInt{45}&&&\RodInt{472}&&&\RodInt{993}&&&45&&&472&&&993&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{3349}&&&\RodInt{149}&&\kern4pt\BoardZh{負}&\RodInt{41}&&\kern4pt\BoardZh{多}&3,349&&&149&&\kern4pt\BoardEn{negative}&41&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{3}&&&&&&&&&3&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{10047}&&&\RodInt{447}&&\kern4pt\BoardZh{負}&\RodInt{123}&&\kern4pt\BoardZh{多}&10,047&&&447&&\kern4pt\BoardEn{negative}&123&&\kern4pt\BoardEn{over}\cr
\RodInt{472}&&&\RodInt{21}&&\kern4pt\BoardZh{負}&\RodInt{136}&&\kern4pt\BoardZh{少}&472&&&21&&\kern4pt\BoardEn{negative}&136&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{10519}&&&\RodInt{468}&&\kern4pt\BoardZh{負}&\RodInt{13}&&\kern4pt\BoardZh{少}&10,519&&&468&&\kern4pt\BoardEn{negative}&13&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{3}&&&&&&&&&3&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{31557}&&&\RodInt{1404}&&\kern4pt\BoardZh{負}&\RodInt{39}&&\kern4pt\BoardZh{少}&31,557&&&1,404&&\kern4pt\BoardEn{negative}&39&&\kern4pt\BoardEn{short}\cr
\RodInt{3349}&&&\RodInt{149}&&&\RodInt{41}&&\kern4pt\BoardZh{多}&3,349&&&149&&&41&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{34906}&&&\RodInt{1553}&&\kern4pt\BoardZh{負}&\RodInt{2}&&\kern4pt\BoardZh{多}&34,906&&&1,553&&\kern4pt\BoardEn{negative}&2&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{6}&&&&&&&&&6&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{209436}&&&\RodInt{9318}&&\kern4pt\BoardZh{負}&\RodInt{12}&&\kern4pt\BoardZh{多}&209,436&&&9,318&&\kern4pt\BoardEn{negative}&12&&\kern4pt\BoardEn{over}\cr
\RodInt{10519}&&&\RodInt{468}&&\kern4pt\BoardZh{負}&\RodInt{13}&&\kern4pt\BoardZh{少}&10,519&&&468&&\kern4pt\BoardEn{negative}&13&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{219955}&&&\RodInt{986}&&\kern4pt\BoardZh{負}&\RodInt{1}&&\kern4pt\BoardZh{少}&219,955&&&986&&\kern4pt\BoardEn{negative}&1&&\kern4pt\BoardEn{short}\cr
\RodInt{34906}&&&\RodInt{153}&&\kern4pt\BoardZh{負}&\RodInt{2}&&&34,906&&&153&&\kern4pt\BoardEn{negative}&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{254861}&&&\RodInt{1139}&&&\RodInt{1}&&\kern4pt\BoardZh{多}&254,861&&&1,139&&&1&&\kern4pt\BoardEn{over}\cr
}{190pt}{}}%
}{The working for 21,125 and 474,816. It ends with 1 over and the multiplier 254,861. {[this edition: row 6, right number: the calculation gives 10,066; row 8, right number: 20,132; row 12, right number: 9,930; row 17, middle number: 2; row 30, middle number: 9,786; row 31, middle number: 1,553; row 32, middle number: 11,339]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip27.6pt\hfil#&#\hfil&#\hfil\hskip27.6pt&\hskip14pt\hskip12.2pt\hfil#&#\hfil&#\hfil\hskip12.2pt}{\multispan3\BoardStrut\hfil\BoardZh{紀竒}\hfil&\multispan3\kern14pt\hfil\BoardZh{紀定}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue for the cycle}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number for the cycle}\hfil\cr
\RodInt{1}&&&\RodInt{0}&&&1&&&0&&\cr
\RodInt{2}&&&\RodInt{0}&&&2&&&0&&\cr
&&&\RodInt{1}&&&&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&2&&&1&&\kern4pt\BoardEn{negative}\cr
\RodInt{20}&&&\RodInt{0}&&&20&&&0&&\cr
\RodInt{1}&&&\RodInt{10}&&\kern4pt\BoardZh{負}&1&&&10&&\kern4pt\BoardEn{negative}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{21}&&&\RodInt{10}&&\kern4pt\BoardZh{負}&21&&&10&&\kern4pt\BoardEn{negative}\cr
\RodInt{147}&&&\RodInt{70}&&\kern4pt\BoardZh{負}&147&&&70&&\kern4pt\BoardEn{negative}\cr
\RodInt{2}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&2&&&1&&\kern4pt\BoardEn{negative}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{149}&&&\RodInt{71}&&&149&&&71&&\cr
\RodInt{447}&&&\RodInt{213}&&\kern4pt\BoardZh{負}&447&&&213&&\kern4pt\BoardEn{negative}\cr
\RodInt{21}&&&\RodInt{10}&&\kern4pt\BoardZh{負}&21&&&10&&\kern4pt\BoardEn{negative}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{468}&&&\RodInt{223}&&\kern4pt\BoardZh{負}&468&&&223&&\kern4pt\BoardEn{negative}\cr
\RodInt{1404}&&&\RodInt{669}&&\kern4pt\BoardZh{負}&1,404&&&669&&\kern4pt\BoardEn{negative}\cr
\RodInt{149}&&&\RodInt{71}&&\kern4pt\BoardZh{負}&149&&&71&&\kern4pt\BoardEn{negative}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1553}&&&\RodInt{740}&&\kern4pt\BoardZh{負}&1,553&&&740&&\kern4pt\BoardEn{negative}\cr
\RodInt{9318}&&&\RodInt{4440}&&\kern4pt\BoardZh{負}&9,318&&&4,440&&\kern4pt\BoardEn{negative}\cr
\RodInt{468}&&&\RodInt{223}&&\kern4pt\BoardZh{負}&468&&&223&&\kern4pt\BoardEn{negative}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{9786}&&&\RodInt{4663}&&\kern4pt\BoardZh{負}&9,786&&&4,663&&\kern4pt\BoardEn{negative}\cr
}{190pt}{}}%
}{The working for 10,066 and 21,125, without the column of the remainders. It ends with the multiplier 9,786. {[this edition: row 6, right number: the calculation gives 10; row 7, right number: 0]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4646549376}&&&4,646,549,376&&\cr
\RodInt{193440}&&&193,440&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{185861975040}&&&185,861,975,040&&\cr
\RodInt{1858617504}\kern10.8\TU&&&1,858,617,504\kern10.8\TU&&\cr
\RodInt{13939648128}\kern16.2\TU&&&13,939,648,128\kern16.2\TU&&\cr
\RodInt{41818944384}\kern21.6\TU&&&41,818,944,384\kern21.6\TU&&\cr
\RodInt{4646549376}\kern27.0\TU&&&4,646,549,376\kern27.0\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{293440}&&&293,440&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{89609}&&&89,609&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{0}&&&0&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{93440}&&&93,440&&\cr
\RodInt{0}&&&0&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{93}&&&93&&\cr
\RodInt{00}&&&00&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{934}&&&934&&\cr
\RodInt{000}&&&000&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{93440}&&&93,440&&\cr
\RodInt{92000}&&&92,000&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{01440}&&&01440&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{155}&&&155&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{170608}&&&170,608&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{40}&&&40&&\cr
\RodInt{33949344}&&&33,949,344&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{30863040}&&&30,863,040&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{030863040}&&&030863040&&\cr
\RodInt{30863040}&&&30,863,040&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{00000000}&&&00000000&&\cr
}{150pt}{}}%
}{The multiplication 4,646,549,376 \(\times\) 193,440, the division by 10,030,488,000, of which the print has only the last figures of each line, and the division of what is left, 6,512,101,440, by 6,172,608, which gives 1,055. {[this edition: frame 1, row 4: the calculation gives 18,586,197,504; row 8: 898,828,511,293,440; frame 3, row 1: 1,055; row 2: 6,172,608; row 4: 339,493,440]}}
\Unit{shushu-013.19}{13.19}{次以前衍母分{\zhsmall 即嵗率紀率一會一千六百二十五年之積分}一○○三○四八八○○○與朔率分求等數，得一，即以前衍衍母分為嵗紀元，亦即為嵗紀定；以朔率分四九九○六七為朔元，亦即為朔定。二定數相乗，得五○○五八八五五五四六九六○○○為衍母。以朔定為嵗紀衍，以嵗紀定為朔衍。嵗紀衍小於嵗紀定，即以嵗紀衍為嵗紀竒；明衍滿朔定去之，餘二三九四三四為朔竒。各以定、竒求乗數，得嵗紀乗數九九○四八五二四○三，朔乗數六二五一。以各乗數乗各衍數，得嵗紀泛用數四九四三一八四九七四二○八○○一，朔泛用數六二七○○五八○四八八○○○。併二泛數，與衍母等，則泛用數即為定用數。}{[Siku editors: Next seek the common measure of the previous extension modulus in parts (that is, the parts accumulated in 1 cycle of coincidence of the year rate and the cycle rate, lasting 1,625 years), 10,030,488,000, and the new-moon rate in parts. It is 1, so use the previous extension modulus in parts as the original number for the year-cycle, which is also its definite number. Use the new-moon rate in parts, 499,067, as the original number for the new moon, which is also its definite number. Multiply the 2 definite numbers together to get 5,\allowbreak 005,\allowbreak 885,\allowbreak 554,\allowbreak 696,\allowbreak 000 for the extension modulus. Use the definite number for the new moon as the extension number for the year-cycle, and the definite number for the year-cycle as the extension number for the new moon. The extension number for the year-cycle is less than its definite number and so serves as its residue. Remove the definite number for the new moon from the bright {\zhsmall [this edition: \mbox{朔,} new-moon]} extension number as often as it fits. The remainder, 239,434, is the residue for the new moon. Seek each multiplier from its definite number and residue. This gives 9,904,852,403 for the year-cycle multiplier and 6,251 for the new-moon multiplier. Multiply each extension number by its multiplier to get the general use numbers: 4,\allowbreak 943,\allowbreak 184,\allowbreak 974,\allowbreak 208,\allowbreak 001 for the year-cycle and 62,700,580,488,000 for the new moon. Add the 2 general numbers. Their sum equals the extension modulus {\zhsmall [this edition: one more than it]}, so the general use numbers are already the definite use numbers.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10030488000}&&\kern4pt\BoardZh{嵗紀元}&10,030,488,000&&\kern4pt\BoardEn{original number for the year-cycle}\cr
\RodInt{499067}&&\kern4pt\BoardZh{朔元}&499,067&&\kern4pt\BoardEn{original number for the new moon}\cr
}{150pt}{}}%
\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{499,067&&\kern4pt\BoardEn{residue for the year-cycle}&499,067&&\kern4pt\BoardEn{extension number for the year-cycle}&10,030,488,000&&\kern4pt\BoardEn{definite number for the year-cycle}\cr
239,434&&\kern4pt\BoardEn{residue for the new moon}&10,030,488,000&&\kern4pt\BoardEn{extension number for the new moon}&499,067&&\kern4pt\BoardEn{definite number for the new moon}\cr
&&&&&&5,005,885,554,696,000&&\kern4pt\BoardEn{extension modulus}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{499067}&&\kern4pt\BoardZh{嵗紀竒}&\RodInt{499067}&&\kern4pt\BoardZh{嵗紀衍}&\RodInt{10030488000}&&\kern4pt\BoardZh{嵗紀定}\cr
\RodInt{239434}&&\kern4pt\BoardZh{朔竒}&\RodInt{10030488000}&&\kern4pt\BoardZh{朔衍}&\RodInt{499067}&&\kern4pt\BoardZh{朔定}\cr
&&&&&&\RodInt{5005885554696000}&&\kern4pt\BoardZh{衍母}\cr
}{190pt}{}}%
\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{4,943,184,974,208,001&&\kern4pt\BoardEn{definite use number for the year-cycle}&9,904,852,403&&\kern4pt\BoardEn{multiplier for the year-cycle}\cr
62,700,580,488,000&&\kern4pt\BoardEn{definite use number for the new moon}&6,251&&\kern4pt\BoardEn{multiplier for the new moon}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4943184974208001}&&\kern4pt\BoardZh{嵗紀定用}&\RodInt{9904852403}&&\kern4pt\BoardZh{嵗紀乘}\cr
\RodInt{62700580488000}&&\kern4pt\BoardZh{朔定用}&\RodInt{6251}&&\kern4pt\BoardZh{朔乘}\cr
}{190pt}{}}%
}{}
\Unit{shushu-013.20}{13.20}{乃置前通積分六五一二一○一四四○，滿朔率去之，餘二七五二二四，為入元第一千零五十五年之閏分。又置嘉泰甲子氣骨，減去朔骨，餘一六三七七一，為嘉泰甲子}{[Siku editors: Then set out the previous accumulated time in parts, 6,512,101,440, and remove the new-moon rate as often as it fits. The remainder, 275,224, is the number of intercalary parts for the 1,055th year from the epoch. Next set out the qi-bone of the jiazi year of Jiatai and subtract the new-moon bone. This leaves 163,771, which gives for the jiazi year of Jiatai}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip9.2pt\hfil#&#\hfil&#\hfil\hskip9.2pt&\hskip14pt\hskip7.0pt\hfil#&#\hfil&#\hfil\hskip7.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{嵗紀竒}\hfil&\multispan3\kern14pt\hfil\BoardZh{嵗紀定}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue for the year-cycle}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number for the year-cycle}\hfil&&&\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{499067}&&&1&&&0&&&499,067&&\cr
&&&&&&\RodInt{20098}&&&&&&&&&20,098&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{20098}&&&\RodInt{0}&&&\RodInt{10030248566}&&&20,098&&&0&&&10,030,248,566&&\cr
&&&\RodInt{1}&&&\RodInt{10030488000}&&&&&&1&&&10,030,488,000&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{20098}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{239434}&&\kern4pt\BoardZh{少}&20,098&&&1&&\kern4pt\BoardEn{negative}&239,434&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{2}&&&&&&&&&2&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{40196}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{478868}&&\kern4pt\BoardZh{多}&40,196&&&2&&\kern4pt\BoardEn{negative}&478,868&&\kern4pt\BoardEn{over}\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{499067}&&&1&&&0&&&499,067&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{40197}&&&\RodInt{2}&&\kern4pt\BoardZh{負}&\RodInt{20199}&&\kern4pt\BoardZh{多}&40,197&&&2&&\kern4pt\BoardEn{negative}&20,199&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{11}&&&&&&&&&11&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{442167}&&&\RodInt{22}&&\kern4pt\BoardZh{負}&\RodInt{222189}&&\kern4pt\BoardZh{多}&442,167&&&22&&\kern4pt\BoardEn{negative}&222,189&&\kern4pt\BoardEn{over}\cr
\RodInt{20098}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{239434}&&\kern4pt\BoardZh{少}&20,098&&&1&&\kern4pt\BoardEn{negative}&239,434&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{462265}&&&\RodInt{23}&&\kern4pt\BoardZh{負}&\RodInt{17245}&&\kern4pt\BoardZh{少}&462,265&&&23&&\kern4pt\BoardEn{negative}&17,245&&\kern4pt\BoardEn{short}\cr
\RodInt{40197}&&&\RodInt{2}&&&\RodInt{20199}&&\kern4pt\BoardZh{多}&40,197&&&2&&&20,199&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{502462}&&&\RodInt{25}&&\kern4pt\BoardZh{負}&\RodInt{2954}&&\kern4pt\BoardZh{多}&502,462&&&25&&\kern4pt\BoardEn{negative}&2,954&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2512310}&&&\RodInt{125}&&\kern4pt\BoardZh{負}&\RodInt{14770}&&\kern4pt\BoardZh{多}&2,512,310&&&125&&\kern4pt\BoardEn{negative}&14,770&&\kern4pt\BoardEn{over}\cr
\RodInt{462265}&&&\RodInt{23}&&\kern4pt\BoardZh{負}&\RodInt{17245}&&\kern4pt\BoardZh{少}&462,265&&&23&&\kern4pt\BoardEn{negative}&17,245&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2974575}&&&\RodInt{148}&&\kern4pt\BoardZh{負}&\RodInt{2475}&&\kern4pt\BoardZh{少}&2,974,575&&&148&&\kern4pt\BoardEn{negative}&2,475&&\kern4pt\BoardEn{short}\cr
\RodInt{502462}&&&\RodInt{25}&&\kern4pt\BoardZh{負}&\RodInt{2954}&&\kern4pt\BoardZh{多}&502,462&&&25&&\kern4pt\BoardEn{negative}&2,954&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{3477037}&&&\RodInt{173}&&\kern4pt\BoardZh{負}&\RodInt{479}&&\kern4pt\BoardZh{多}&3,477,037&&&173&&\kern4pt\BoardEn{negative}&479&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{17385185}&&&\RodInt{865}&&\kern4pt\BoardZh{負}&\RodInt{2495}&&\kern4pt\BoardZh{多}&17,385,185&&&865&&\kern4pt\BoardEn{negative}&2,495&&\kern4pt\BoardEn{over}\cr
\RodInt{2974575}&&&\RodInt{148}&&\kern4pt\BoardZh{負}&\RodInt{2475}&&\kern4pt\BoardZh{少}&2,974,575&&&148&&\kern4pt\BoardEn{negative}&2,475&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{20359760}&&&\RodInt{1013}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{少}&20,359,760&&&1,013&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{101798800}&&&\RodInt{5065}&&\kern4pt\BoardZh{負}&\RodInt{400}&&\kern4pt\BoardZh{少}&101,798,800&&&5,065&&\kern4pt\BoardEn{negative}&400&&\kern4pt\BoardEn{short}\cr
\RodInt{3477037}&&&\RodInt{173}&&\kern4pt\BoardZh{負}&\RodInt{479}&&\kern4pt\BoardZh{多}&3,477,037&&&173&&\kern4pt\BoardEn{negative}&479&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{105275837}&&&\RodInt{5238}&&\kern4pt\BoardZh{負}&\RodInt{79}&&\kern4pt\BoardZh{多}&105,275,837&&&5,238&&\kern4pt\BoardEn{negative}&79&&\kern4pt\BoardEn{over}\cr
\RodInt{20359760}&&&\RodInt{1013}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{少}&20,359,760&&&1,013&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{125635597}&&&\RodInt{6251}&&\kern4pt\BoardZh{負}&\RodInt{1}&&\kern4pt\BoardZh{少}&125,635,597&&&6,251&&\kern4pt\BoardEn{negative}&1&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{78}&&&&&&&&&78&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{9799576566}&&&\RodInt{487578}&&\kern4pt\BoardZh{負}&\RodInt{78}&&\kern4pt\BoardZh{少}&9,799,576,566&&&487,578&&\kern4pt\BoardEn{negative}&78&&\kern4pt\BoardEn{short}\cr
\RodInt{105275837}&&&\RodInt{5238}&&\kern4pt\BoardZh{負}&\RodInt{79}&&\kern4pt\BoardZh{多}&105,275,837&&&5,238&&\kern4pt\BoardEn{negative}&79&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{990452403}&&&\RodInt{492816}&&\kern4pt\BoardZh{負}&\RodInt{2}&&\kern4pt\BoardZh{多}&990,452,403&&&492,816&&\kern4pt\BoardEn{negative}&2&&\kern4pt\BoardEn{over}\cr
}{190pt}{}}%
}{The working for 499,067 and 10,030,488,000. It ends with 1 over and the multiplier 9,904,852,403. {[this edition: row 24, right number: the calculation gives 2,395; row 36, left number: 9,904,852,403; row 36, right number: 1; in row 5, 多 is a slip for 少]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip30.0pt\hfil#&#\hfil&#\hfil\hskip30.0pt&\hskip14pt\hskip12.2pt\hfil#&#\hfil&#\hfil\hskip12.2pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{朔竒}\hfil&\multispan3\kern14pt\hfil\BoardZh{朔定}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{residue for the new moon}\hfil&\multispan3\kern14pt\hfil\BoardEn{definite number for the new moon}\hfil&&&\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{239434}&&&1&&&0&&&239,434&&\cr
&&&&&&\RodInt{3}&&&&&&&&&3&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&\RodInt{0}&&&\RodInt{478868}&&&2&&&0&&&478,868&&\cr
&&&\RodInt{1}&&&\RodInt{499067}&&&&&&1&&&499,067&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{2}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{20199}&&\kern4pt\BoardZh{少}&2&&&1&&\kern4pt\BoardEn{negative}&20,199&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{11}&&&&&&&&&11&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{22}&&&\RodInt{11}&&\kern4pt\BoardZh{負}&\RodInt{222189}&&\kern4pt\BoardZh{少}&22&&&11&&\kern4pt\BoardEn{negative}&222,189&&\kern4pt\BoardEn{short}\cr
\RodInt{1}&&&\RodInt{0}&&&\RodInt{239434}&&&1&&&0&&&239,434&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{23}&&&\RodInt{12}&&\kern4pt\BoardZh{負}&\RodInt{17245}&&\kern4pt\BoardZh{多}&23&&&12&&\kern4pt\BoardEn{negative}&17,245&&\kern4pt\BoardEn{over}\cr
\RodInt{2}&&&\RodInt{1}&&\kern4pt\BoardZh{負}&\RodInt{20199}&&\kern4pt\BoardZh{少}&2&&&1&&\kern4pt\BoardEn{negative}&20,199&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{25}&&&\RodInt{12}&&\kern4pt\BoardZh{負}&\RodInt{2954}&&\kern4pt\BoardZh{少}&25&&&12&&\kern4pt\BoardEn{negative}&2,954&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{125}&&&\RodInt{60}&&\kern4pt\BoardZh{負}&\RodInt{14770}&&\kern4pt\BoardZh{少}&125&&&60&&\kern4pt\BoardEn{negative}&14,770&&\kern4pt\BoardEn{short}\cr
\RodInt{23}&&&\RodInt{11}&&\kern4pt\BoardZh{負}&\RodInt{17245}&&\kern4pt\BoardZh{多}&23&&&11&&\kern4pt\BoardEn{negative}&17,245&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{148}&&&\RodInt{71}&&\kern4pt\BoardZh{負}&\RodInt{2475}&&\kern4pt\BoardZh{多}&148&&&71&&\kern4pt\BoardEn{negative}&2,475&&\kern4pt\BoardEn{over}\cr
\RodInt{25}&&&\RodInt{12}&&\kern4pt\BoardZh{負}&\RodInt{2954}&&\kern4pt\BoardZh{少}&25&&&12&&\kern4pt\BoardEn{negative}&2,954&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{173}&&&\RodInt{83}&&\kern4pt\BoardZh{負}&\RodInt{479}&&\kern4pt\BoardZh{少}&173&&&83&&\kern4pt\BoardEn{negative}&479&&\kern4pt\BoardEn{short}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{865}&&&\RodInt{415}&&\kern4pt\BoardZh{負}&\RodInt{2395}&&\kern4pt\BoardZh{少}&865&&&415&&\kern4pt\BoardEn{negative}&2,395&&\kern4pt\BoardEn{short}\cr
\RodInt{148}&&&\RodInt{71}&&\kern4pt\BoardZh{負}&\RodInt{2475}&&\kern4pt\BoardZh{多}&148&&&71&&\kern4pt\BoardEn{negative}&2,475&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1013}&&&\RodInt{486}&&\kern4pt\BoardZh{負}&\RodInt{80}&&\kern4pt\BoardZh{多}&1,013&&&486&&\kern4pt\BoardEn{negative}&80&&\kern4pt\BoardEn{over}\cr
&&&&&&\RodInt{5}&&&&&&&&&5&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5065}&&&\RodInt{2430}&&\kern4pt\BoardZh{負}&\RodInt{400}&&\kern4pt\BoardZh{多}&5,065&&&2,430&&\kern4pt\BoardEn{negative}&400&&\kern4pt\BoardEn{over}\cr
\RodInt{173}&&&\RodInt{83}&&\kern4pt\BoardZh{負}&\RodInt{479}&&\kern4pt\BoardZh{少}&173&&&83&&\kern4pt\BoardEn{negative}&479&&\kern4pt\BoardEn{short}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5238}&&&\RodInt{2513}&&\kern4pt\BoardZh{負}&\RodInt{79}&&\kern4pt\BoardZh{少}&5,238&&&2,513&&\kern4pt\BoardEn{negative}&79&&\kern4pt\BoardEn{short}\cr
\RodInt{1013}&&&\RodInt{486}&&&\RodInt{80}&&\kern4pt\BoardZh{多}&1,013&&&486&&&80&&\kern4pt\BoardEn{over}\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{6251}&&&\RodInt{2999}&&\kern4pt\BoardZh{負}&\RodInt{1}&&\kern4pt\BoardZh{多}&6,251&&&2,999&&\kern4pt\BoardEn{negative}&1&&\kern4pt\BoardEn{over}\cr
}{190pt}{}}%
}{The working for 239,434 and 499,067, as at 13.11. {[this edition: row 3: the calculation gives 2; row 10, middle number: 11]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{62700580488000}&&&62,700,580,488,000&&\cr
\RodInt{387614}&&&387,614&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{250802321952000}&&&250,802,321,952,000&&\cr
\RodInt{62700580488000}\kern5.4\TU&&&62,700,580,488,000\kern1\TU&&\cr
\RodInt{376203482928000}\kern10.8\TU&&&376,203,482,928,000\kern10.8\TU&&\cr
\RodInt{438904063416000}\kern16.2\TU&&&438,904,063,416,000\kern16.2\TU&&\cr
\RodInt{501604643904000}\kern21.6\TU&&&501,604,643,904,000\kern21.6\TU&&\cr
\RodInt{188101741464000}\kern27.0\TU&&&188,101,741,464,000\kern27.0\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{24303622805275632000}&&&24,303,622,805,275,632,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4855}&&&4,855&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5005885554696000}\kern16.2\TU&&&5,005,885,554,696,000\kern16.2\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{042800805864916332000}&&&042800805864916332000&&\cr
\RodInt{40047084437568000}\kern10.8\TU&&&40,047,084,437,568,000\kern10.8\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{027500805864916320}\kern5.4\TU&&&027500805864916320\kern1\TU&&\cr
\RodInt{25047084437568000}\kern5.4\TU&&&25,047,084,437,568,000\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{0275372142734832}\kern16.2\TU&&&0275372142734832\kern16.2\TU&&\cr
\RodInt{25029427773480000}\kern5.4\TU&&&25,029,427,773,480,000\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{025077865000032000}&&&025077865000032000&&\cr
\RodInt{25029427773480000}&&&25,029,427,773,480,000&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{00048437226552000}&&&00048437226552000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7847125}&&&7,847,125&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{6172608}\kern32.4\TU&&&6,172,608\kern32.4\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{48437226552000}&&&48,437,226,552,000&&\cr
\RodInt{43208256}\kern32.4\TU&&&43,208,256\kern32.4\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{052289705}\kern27.0\TU&&&052289705\kern27.0\TU&&\cr
\RodInt{49380864}\kern27.0\TU&&&49,380,864\kern27.0\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{029088415}\kern21.6\TU&&&029088415\kern21.6\TU&&\cr
\RodInt{24690432}\kern21.6\TU&&&24,690,432\kern21.6\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{043979832}\kern16.2\TU&&&043979832\kern16.2\TU&&\cr
\RodInt{43208256}\kern16.2\TU&&&43,208,256\kern16.2\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{007715760}\kern10.8\TU&&&007715760\kern10.8\TU&&\cr
\RodInt{6672608}\kern10.8\TU&&&6,672,608\kern10.8\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{15431520}\kern5.4\TU&&&15,431,520\kern1\TU&&\cr
\RodInt{12345216}\kern5.4\TU&&&12,345,216\kern1\TU&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{030863040}&&&030863040&&\cr
\RodInt{30863040}&&&30,863,040&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{00000000}&&&00000000&&\cr
}{150pt}{}}%
}{The multiplication 62,700,580,488,000 \(\times\) 387,614, the division by 5,005,885,554,696,000, which leaves 48,437,226,552,000, and the division of this by 6,172,608, which gives 7,847,125. {[this edition: frame 2, row 3: the calculation gives 4,280,080,586,491,632,000; rows 5 and 6 of frame 2 do not belong here; frame 3, row 11: 6,172,608]}}
\UnitCont{之閏分。閏分每嵗漸加，今後數小於前數，是知已加過一朔率，乃於後閏分内加一朔率分，減去前閏分，得三八七六一四，為前後閏分差。以乗朔定用數，得二四三○三六二二八○五二七五六三二○○○，滿衍母去之，餘四八四三七二二六五五二○○○，為實。以嵗率為法收之，得七百八十四萬七千一百二十五，為後積年數。並前積年數，共得七百八十四萬八千一百八十年，為嘉泰甲子積年，與前數合。}{the number of intercalary parts. The number of intercalary parts increases little by little each year. Here the later number is smaller than the earlier one, so we know the increase has already passed a full new-moon rate. Add 1 new-moon rate in parts to the later intercalary parts and subtract the earlier ones. This gives 387,614 for the difference between the earlier and later intercalary parts. Multiply the definite use number for the new moon by this, giving 24,\allowbreak 303,\allowbreak 622,\allowbreak 805,\allowbreak 275,\allowbreak 632,\allowbreak 000, and remove the extension modulus as often as it fits. The remainder, 48,437,226,552,000, is the dividend. Use the year rate as divisor, giving 7,847,125 for the later accumulated years. Add the earlier accumulated years for a total of 7,848,180 years. These are the accumulated years for the jiazi year of Jiatai, in agreement with the preceding number.]}
\Unit{shushu-014.2}{14.2}{按：右竒定相求，其上層竒一數，即大衍術中所謂立天元一也；其逐層數，即術中所謂遞互乗餘也；其下層竒得數，即術中所謂乗數也{\zhsmall 有等數者求蔀數}。古無筆算，舊式所載不詳，兼多重複舛偽之處。集中惟此問甚繁，故既設題以明其法，復備録加減乗除之數，以詳其算式，俾觀者易見焉。}{[Siku editors: In the preceding solution of the residue and definite number against each other, the 1 under residue in the top row is what the Great Extension method calls setting up one as the celestial element. The numbers in each successive row are what the method calls multiplying the remainders back and forth. And the number found under residue in the bottom row is what the method calls the multiplier (where there is a common measure, find the bu-cycle number). In antiquity there was no pen calculation, and the old layouts recorded were not detailed and were also full of repetitions, errors, and corruptions. In the entire collection, this problem alone is extraordinarily intricate. So we have both set up a problem to clarify its method and recorded in full all the numbers for addition, subtraction, multiplication, and division to lay out its calculation in detail, so that readers can see it clearly.]}
\Problem{13}{Reckoning a Planet by the Threaded Method}
\UnitHead{shushu-014.3}{14.3}{綴術推星}{Reckoning a Planet by the Threaded Method}
\Unit{shushu-014.4}{14.4}{問：嵗星合伏，經一十六日九十分，行三度九十分，去日一十三度，乃見。後順行一百一十三日，一十十七度八十三分，乃留。欲知合伏段、晨疾初段常度、初行率、末行率、平行率各幾何？}{Question: Jupiter is hidden in conjunction for 16 days 90 fen. It moves through 3 degrees 90 fen and does not become visible until it is 13 degrees from the Sun. It then moves direct for 113 days, through 10 17 degrees 83 fen {\zhsmall [this edition: 17 du 83 fen]}, and comes to a standstill. For the interval of invisibility in conjunction and for the first interval of fast morning motion, one wishes to know: how much is each of the standard arc, the initial rate of motion, the final rate of motion, and the mean rate of motion?}
\Unit{shushu-014.5}{14.5}{按：此以兩積日之遞差積度求各行率也。蓋合伏初日其行最疾，以次漸遲，遲極則留。總其積度，略如遞減差分，故古法皆以其術歩之。}{[Siku editors: This finds each rate of motion from the successively differing accumulated du over two spans of accumulated days. On the first day of conjunction-invisibility the planet moves fastest, gradually slows down step by step, and at its slowest extreme becomes stationary. Taken together, its accumulated du behave much like a decreasing arithmetic progression, so the ancient methods all compute it by that technique.]}
\Unit{shushu-014.6}{14.6}{答曰：合伏一十六日九十分，常度三度九十度，初行率二十三分九十七杪，平行率二十三分二杪，末行率二十二分七杪。晨疾初三十日，常度六度一十三分，初行率二十一分九十六杪，平行率二十分三十三杪，末行率一十八分七十杪。}{Answer: Invisibility in conjunction lasts 16 days 90 fen. The standard arc is 3 degrees 90 degrees {\zhsmall [this edition: 3 du 90 fen]}, the initial rate of motion 23 fen 97 miao, the mean rate of motion 23 fen 2 miao, and the final rate of motion 22 fen 7 miao. The first interval of fast morning motion lasts 30 days. The standard arc is 6 degrees 13 fen, the initial rate of motion 21 fen 96 miao, the mean rate of motion 20 fen 33 miao, and the final rate of motion 18 fen 70 miao.}
\Unit{shushu-014.7}{14.7}{術曰：以方程法求之。置見日，減一，餘半之，為見率。以伏日併見日，為初行法。以法半之，如見率，共為伏率。以伏日乘伏率，為伏差；以見日乘見率，為見差。以伏日乘見差於上，以見日乘伏差，減上，餘為法。以見日乘伏度，為泛；以伏日乘見度，減泛，餘為實。實滿法而一為度；不滿，退除為分杪，即得日差。}{Method: Seek it by the method of Measures Side by Side. Set out the days of visibility and subtract 1. Halve the remainder for the visibility rate. Add the days of invisibility and the days of visibility for the divisor for the initial motion. Halve this divisor and add {\zhsmall [this edition: \mbox{加,} for the 如 of the print]} it to the visibility rate. The sum is the invisibility rate. Multiply the invisibility rate by the days of invisibility for the invisibility difference; multiply the visibility rate by the days of visibility for the visibility difference. Multiply the visibility difference by the days of invisibility at the top. Multiply the invisibility difference by the days of visibility and subtract the product at the top from this. The remainder is the divisor. Multiply the arc of invisibility by the days of visibility for the general number. Multiply the arc of visibility by the days of invisibility and subtract this from the general number. The remainder is the dividend. Count 1 degree each time the divisor fits into the dividend. When less is left, move back in the division for fen and miao. This gives the daily difference.}
\Unit{shushu-014.8}{14.8}{按：此求逐日之遞差為日差也。術曰方程，非也。其所謂見數者，乃徒設一數，宛轉附會，使合於方程之行列也。如見日減一，折半，為見率；併伏見日，折半，為半總日。既以半總日加見率，先以伏日乘之，後以見日乗之；復置見率，先以見日乘之，後以復日乘之；相減，然後為法。豈非半總日不用加見率，但以伏日見日連乘之，即可為法乎？特多立名目，故為曲折顛倒，使人不易辦耳。今去其見率，另為歩算於後，以明其立法之本意焉。}{[Siku editors: This finds the day-by-day successive difference, which is the daily difference. The method calls this measures side by side, which is wrong. What he calls the appearance number is simply one number set up in vain, twisted and forced to fit the columns and rows of measures side by side. For instance, subtract 1 from the appearance days and halve it to get the appearance rate. Add the hidden and appearance days and halve it to get the half total days. After adding the appearance rate to the half total days, you first multiply it by the hidden days and next multiply it by the appearance days. Then you set out the appearance rate again, first multiply it by the appearance days and next multiply it by the return days {\zhsmall [this edition: \mbox{伏,} hidden]}, and subtract the two to get the divisor. Is it not obvious that without adding the appearance rate at all, simply multiplying the half total days by the hidden days and then by the appearance days already gives the divisor? He merely piles up extra names and deliberately twists and turns things upside down so that people cannot easily manage it. We now drop his appearance rate and compute it afresh below to make clear the original intent behind constructing the method.]}
\Unit{shushu-014.9}{14.9}{法：以合伏日除伏行度，得二十三分{\zhsmall 七六九二三}，為合伏日折中第八日四十五分一日之行度{\zhsmall 即第七日九十五分至第八日九十五分之行度}。以順行日除順行度，得十五分{\zhsmall 七七八七六一}，為順行日折中第五十六日五十分一日之行度。兩一日之行度相減，行七分{\zhsmall 一九八一六二}，為合伏第八日四十五分與順行第五十六日五十分兩一日之行度較，為實。併合伏順行兩日數而半之，得六十四日{\zhsmall 九五}，為合伏第八日四十五分至順行五十六日五十分之積日，為法。除之，得十一杪{\zhsmall 二三六五八五}，為一日遞差之數，即日差。若不先用除，則以兩日數與兩行度互乘，相減，為實；兩日數相乘，又併兩日數而半之，再乘，為法；得數亦同。}{[Siku editors: Procedure: Divide the arc traveled in invisibility by the days of invisibility in conjunction to get 23 fen (.76923) {\zhsmall [this edition: 23.076923]}, the arc traveled in 1 day at the midpoint of invisibility in conjunction, day 8 and 45 fen (that is, the arc traveled from day 7 and 95 fen to day 8 and 95 fen). Divide the arc of direct motion by the days of direct motion to get 15 fen (.778761), the arc traveled in 1 day at the midpoint of direct motion, day 56 and 50 fen. Take the difference between the 2 arcs traveled in 1 day. The 7 fen (.198162) {\zhsmall [this edition: 7.298162]} of motion is the difference between the arcs for 1 day at day 8 and 45 fen of invisibility in conjunction and day 56 and 50 fen of direct motion. It is the dividend. Add the 2 numbers of days, for invisibility in conjunction and direct motion, and halve the sum to get 64 days (.95), the span from day 8 and 45 fen of invisibility in conjunction to day 56 and 50 fen of direct motion. This is the divisor. Divide to get 11 miao (.236585), the successive difference for 1 day, or the daily difference. If one does not divide first, cross-multiply the 2 numbers of days and the 2 arcs and subtract for the dividend. Multiply the 2 numbers of days together, then add those 2 numbers and halve their sum, and multiply by that as well for the divisor. The result is the same.]}
\Unit{shushu-014.10}{14.10}{求初行率：置初法，減一，餘乘日差，為寄。以半初行法乘寄，得數，又加伏見度，共為初行實。以法退除之，得合伏日初行率。}{To find the initial rate of motion: Set out the initial divisor and subtract 1. Multiply the remainder by the daily difference and set it aside. Multiply the number set aside by half the divisor for the initial motion, then add the arcs of invisibility and visibility to the product. The sum is the dividend for the initial motion. Divide by the divisor, moving back, to get the initial rate of motion for invisibility in conjunction.}
\Unit{shushu-014.11}{14.11}{按：此求合伏第一日最疾之行也。其法即遞減差分，有總數，有次數，有毎次差數，求初次最大之數也。初行法減一乘日差為寄者，合伏初日與順行末日兩行率之差也。半法乗寄，與積差等，故加共度為實，以共日為法除之，為合伏初日行率二十三分九十七杪也。}{[Siku editors: This finds the fastest motion on the first day of conjunction-invisibility. Its method is simply a decreasing arithmetic progression: given the total sum, the number of terms, and the difference at each step, you find the first and largest number. Subtracting 1 from the initial-motion divisor and multiplying by the daily difference to get the set-aside number gives the difference between the two rates of motion on the first day of conjunction-invisibility and the last day of direct motion. Multiplying the set-aside number by half the divisor equals the accumulated difference, so adding the total du makes the dividend, and dividing it by the total days as divisor gives the rate of motion on the first day of conjunction-invisibility, 23 fen 97 miao.]}
\Unit{shushu-014.12}{14.12}{求未行率：以段日乘日差，減初行率，餘為末行率。}{To find the final {\zhsmall [this edition: \mbox{末,} here and in 14.14]} rate of motion: multiply the stage days by the daily difference and subtract it from the initial rate of motion. The remainder is the final rate of motion.}
\Unit{shushu-014.13}{14.13}{按：此求合伏末日之行率也。以段日乘日差，求合伏初末日兩行率之較也。既得初末日兩行率之較，以減初行率，即末行率也。}{[Siku editors: This finds the rate of motion on the final day of conjunction invisibility. Multiplying the stage days by the daily difference finds the difference between the two rates of motion on the first and final days of conjunction invisibility. Once you have the difference between the two rates of motion on the first and final days, subtracting it from the initial rate of motion gives the final rate of motion.]}
\Unit{shushu-014.14}{14.14}{求平行率：以初行率併未行率而半之，為平行率。}{To find the mean rate of motion: Add the initial rate of motion and the rate of motion not yet reached and halve the sum. That is the mean rate of motion.}
\Unit{shushu-014.15}{14.15}{按：此即均分合伏度為毎日之平行率也，與遞加遞減有首尾數求中數者同。應與伏日除伏度數同；不同者，本非遞差之數也。}{[Siku editors: This simply divides the degrees of conjunction invisibility evenly to get the daily mean rate of motion, the same as finding the middle number when you have the first and last numbers of a successively increasing or decreasing series. It ought to be the same as dividing the number of degrees of invisibility by the days of invisibility. The reason they differ is that these are not in fact numbers changing by a uniform difference.]}
\Unit{shushu-014.16}{14.16}{求交段差：以各段常日下分數，減全日一百分，餘乗末日行率，為交段差。}{To find the interval-junction difference: Subtract the number of fen under the standard days of each interval from the 100 fen of a whole day. Multiply the remainder by the rate of motion on the last day. This is the interval-junction difference.}
\Unit{shushu-014.17}{14.17}{按：此即各段日下分數不及一日所差之行分也。求之，以備後數加減。}{[Siku editors: This is simply the motion in fen corresponding to how much the fractional fen under the days of each stage fall short of 1 day. You find it so that it is ready to add or subtract in the numbers that follow.]}
\Unit{shushu-014.18}{14.18}{累減前段積度，以益後段積度，各為常度。}{Successively subtract from the accumulated arcs of the earlier intervals and add to the accumulated arcs of the later intervals. This gives each standard arc.}
\Unit{shushu-014.19}{14.19}{按：常度即各段積度也。求晨疾初段常度，見常中，專解於後。}{[Siku editors: The standard degrees are simply the accumulated degrees of each stage. For finding the standard degrees of the first stage of morning fast motion, see the working {\zhsmall [this edition: \mbox{草中,} for the 常中 of the print]}. It is explained specifically below.]}
\Unit{shushu-014.20}{14.20}{草曰：以伏日隨伏度為右行，以見日隨見度為左行，以度對度，日對日，其度於上，日於中，空其下，列之。}{Working: Put the days of invisibility under the arc of invisibility for the right column, and the days of visibility under the arc of visibility for the left column. Set them out with arc facing arc and days facing days, the arcs at the top, the days in the middle, and the bottom empty.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17}&\RodFrac{83}&&\RodInt{3}&\RodFrac{9}&&17&.83&&3&.9&\cr
\RodInt{113}&&&\RodInt{16}&\RodFrac{9}&&113&&&16&.9&\cr
\RodInt{0}&&&\RodInt{0}&&&0&&&0&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{17}&\RodFrac{83}&&\RodInt{3}&\RodFrac{9}&&17&.83&&3&.9&\cr
\RodInt{113}&&&\RodInt{16}&\RodFrac{9}&&113&&&16&.9&\cr
\RodInt{112}&&&\RodInt{0}&&&112&&&0&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{17}&\RodFrac{83}&&\RodInt{3}&\RodFrac{9}&&17&.83&&3&.9&\cr
\RodInt{113}&&&\RodInt{16}&\RodFrac{9}&&113&&&16&.9&\cr
\RodInt{56}&&&\RodInt{0}&&&56&&&0&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-014.21}{14.21}{置見日一百一十三，減一，餘一百一十二，以半之，得五十六，為見率。以伏日一十六日九十分，併見日一百一十三，得一百二十九日九十分，為初行法。}{Set out the 113 days of visibility and subtract 1. Halve the remainder, 112, to get 56 for the visibility rate. Add the 16 days 90 fen of invisibility to the 113 days of visibility, giving 129 days 90 fen for the divisor for the initial motion.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardLine{r0.5.0}{l0.5.1}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17}&\RodFrac{83}&&&&&\RodInt{3}&\RodFrac{9}&&17&.83&&&&&3&.9&\cr
\RodInt{113}&&&\RodInt{129}&\RodFrac{9}&&\RodInt{16}&\RodFrac{9}&&113&&&129&.9&&16&.9&\cr
\RodInt{56}&&&&&&\RodInt{0}&&&56&&&&&&0&&\cr
\RodInt{17}&\RodFrac{83}&&&&&\RodInt{3}&\RodFrac{9}&&17&.83&&&&&3&.9&\cr
\RodInt{113}&&&\RodInt{129}&\RodFrac{9}&&\RodInt{16}&\RodFrac{9}&&113&&&129&.9&&16&.9&\cr
\BoardMark{l0.5.0}\RodInt{56}&&\BoardMark{r0.5.0}&\BoardMark{l0.5.1}\RodInt{69}&\RodFrac{99}&\BoardMark{r0.5.1}&\RodInt{0}&&&56&&&69&.99&&0&&\cr
\RodInt{17}&&&&&&\RodInt{3}&\RodFrac{9}&&17&&&&&&3&.9&\cr
\RodInt{113}&&&\RodInt{129}&\RodFrac{9}&&\RodInt{16}&\RodFrac{9}&&113&&&129&.9&&16&.9&\cr
\RodInt{56}&&&\RodInt{120}&\RodFrac{95}&&&&&56&&&120&.95&&&&\cr
}{190pt}{}}%
}{{[this edition: row 6, middle number: the calculation gives 64.95; row 7, left number: 17.83]}}
\Unit{shushu-014.22}{14.22}{以初行法半之，得六十四日九十五分，併見率五十六日，得一百二十日九十五分，為伏率。以初行法寄之，以伏率歸右下，以對見率，仍分左右兩行，為首圖。}{Halve the divisor for the initial motion to get 64 days 95 fen. Add the visibility rate of 56 days, giving 120 days 95 fen for the invisibility rate. Set aside the divisor for the initial motion. Move the invisibility rate to the bottom right, opposite the visibility rate, keeping the 2 columns, right and left. This is the first diagram.}
\Unit{shushu-014.23}{14.23}{以首圖伏日一十六日九十分，乗伏率一百二十日九十五分，得二千四十四日五分五十杪，為伏差，於右下；以首圖見日一百一十三，乘見率五十六，得六十三百二十八日，為見差，於左下；乃成次圖。}{Multiply the invisibility rate, 120 days 95 fen, by the days of invisibility in the first diagram, 16 days 90 fen. This gives 2,044 days 5 fen 50 miao for the invisibility difference at the bottom right. Multiply the visibility rate, 56, by the days of visibility in the first diagram, 113. This gives 6,328 days for the visibility difference at the bottom left. This makes the next diagram.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.1.0}{l0.2.0}{o0}\BoardBend{l0.1.1}{l0.2.1}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17}&\RodFrac{83}&&\RodInt{3}&\RodFrac{9}&&17&.83&&3&.9&\cr
\BoardMark{l0.1.0}\RodInt{113}&&\BoardMark{r0.1.0}&\BoardMark{l0.1.1}\RodInt{16}&\RodFrac{9}&\BoardMark{r0.1.1}&113&&&16&.9&\cr
\BoardMark{l0.2.0}\RodInt{56}&&\BoardMark{r0.2.0}&\BoardMark{l0.2.1}\RodInt{120}&\RodFrac{95}&\BoardMark{r0.2.1}&56&&&120&.95&\cr
\RodInt{17}&\RodFrac{83}&&\RodInt{3}&\RodFrac{9}&&17&.83&&3&.9&\cr
\RodInt{113}&&&\RodInt{16}&\RodFrac{9}&&113&&&16&.9&\cr
\RodInt{6328}&&&\RodInt{2044}&\RodFrac{055}&&6,328&&&2,044&.055&\cr
}{190pt}{}}%
}{The upper half is the first diagram of the text, the lower half the second.}
\Unit{shushu-014.24}{14.24}{凡方程之術，先欲得者存之，以未欲得者互偏乘兩行諸數。今驗此圖，先欲得日差，故存其左右之上下，以左右之中伏見日數，互偏乘兩行。乃以次圖右中伏日一十六日九十分，先偏乘左行，畢，左上得三百一度三十二分七十杪，左中得一千九百九日七十分，左下得一十萬六千九百四十三日二十分；又以次圖左中見日一百一十三，偏乗右行，畢，右上得四百四十日七十分，右中亦得一千九百九日七十分，右下得二十三萬九百七十八日二十一分五十杪。}{In every case in the method of Measures Side by Side, keep what is to be found first, and cross-multiply all the numbers in the 2 columns by the entries for what is not to be found yet. Now look at this diagram. The daily difference is wanted first, so keep the top and bottom entries on the left and right and cross-multiply each column by the other's middle entry, the days of invisibility and visibility. First multiply the left column through by the days of invisibility at the middle right of the next diagram, 16 days 90 fen. When this is done, the top left gives 301 degrees 32 fen 70 miao; the middle left, 1,909 days 70 fen; the bottom left, 106,943 days 20 fen. Then multiply the right column through by the days of visibility at the middle left of the next diagram, 113. When this is done, the top right gives 440 days {\zhsmall [this edition: du]} 70 fen; the middle right also gives 1,909 days 70 fen; the bottom right gives 230,978 days 21 fen 50 miao.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{301}&\RodFrac{327}&&\RodInt{440}&\RodFrac{7}&&301&.327&&440&.7&\cr
\RodInt{1909}&\RodFrac{7}&&\RodInt{1909}&\RodFrac{7}&&1,909&.7&&1,909&.7&\cr
\RodInt{106943}&\RodFrac{2}&&\RodInt{230978}&\RodFrac{215}&&106,943&.2&&230,978&.215&\cr
\RodInt{0}&&&\RodInt{139}&\RodFrac{373}&&0&&&139&.373&\cr
\RodInt{0}&&&\RodInt{0}&&&0&&&0&&\cr
\RodInt{0}&&&\RodInt{124035}&\RodFrac{015}&&0&&&124,035&.015&\cr
}{190pt}{}}%
}{Above are the two columns, cross-multiplied; below, the left column subtracted from the right: 139.373 is the dividend, 124,035.015 the divisor.}
\Unit{shushu-014.25}{14.25}{以兩行得變名泛積法，而成才圖。乃驗才圖，左上下皆少，用減右行，畢，行上餘一百三十九度三十七分三十杪，為日差實；右中空；右下得一十二萬四千三十五日一分五十杪，為日差法。今維圖法多實少，除得空度空分十一杪二十三小分六十五小杪，不盡十杪五十五小分三十九小杪五十二微分五十微杪，收為一小杪，為日定差一十一杪二十三小分六十六小秒。}{Call the changed entries in the 2 columns the general accumulated divisors. This makes the third diagram. Now look at the third diagram. The entries at the top and bottom left are both smaller. Use them to subtract from the right column. When this is done, the top of the column has a remainder of 139 degrees 37 fen 30 miao, the dividend for the daily difference. The middle right is empty, and the bottom right gives 124,035 days 1 fen 50 miao, the divisor for the daily difference. Now in the fourth diagram the divisor is large and the dividend small. Division gives 0 degrees 0 fen 11 miao 23 small fen 65 small miao, with a remainder of 10 miao 55 small fen 39 small miao 52 fine fen 50 fine miao. Round up by 1 small miao, giving a definite daily difference of 11 miao 23 small fen 66 small miao.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{00112365}&&0&.00112365&\cr
\RodInt{0}&\RodFrac{00105539525}&&0&.00105539525&\cr
\RodInt{0}&&&0&&\cr
\RodInt{129}&\RodFrac{9}&&129&.9&\cr
\RodInt{1}&&&1&&\cr
\RodInt{128}&\RodFrac{9}&&128&.9&\cr
\RodInt{0}&\RodFrac{00112366}&&0&.00112366&\cr
\RodInt{0}&\RodFrac{144839774}&&0&.144839774&\cr
}{150pt}{}}%
}{}
\Unit{shushu-014.26}{14.26}{既得日差，乃行初行率。置法圖内初行法一百二十九日九十分，内減去一日，餘一百二十八日九十分，乗日差一十一杪二十三小分六十六小杪，得空度一十四分四十八杪三十九小分七十七小杪四十微分，為寄。次置{\zhsmall 按：此下脱三十一字，應作「次置寄，以半法乗之，得九度四十分七十三杪四十三小分三十二小杪一十三微杪」}。}{With the daily difference found, go on to the initial rate of motion. Set out the divisor for the initial motion in the divisor diagram, 129 days 90 fen, and subtract 1 day from it. Multiply the remaining 128 days 90 fen by the daily difference, 11 miao 23 small fen 66 small miao, giving 0 degrees 14 fen 48 miao 39 small fen 77 small miao 40 fine fen, which is set aside. Next set out [Siku editors: 31 characters have been lost after this. It should read, ``Next set out the number set aside and multiply it by half the divisor, giving 9 degrees 40 fen 73 miao 43 small fen 32 small miao 13 fine miao'' {\zhsmall [this edition: 13 wei fen]}].}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{129}&\RodFrac{9}&\BoardMark{r0.0.0}&129&.9&\cr
\BoardMark{l0.1.0}\RodInt{2}&&\BoardMark{r0.1.0}&2&&\cr
\RodInt{64}&\RodFrac{95}&&64&.95&\cr
\RodInt{0}&\RodFrac{144839774}&&0&.144839774&\cr
\RodInt{9}&\RodFrac{4073433213}&&9&.4073433213&\cr
\RodInt{3}&\RodFrac{9}&&3&.9&\cr
\RodInt{17}&\RodFrac{83}&&17&.83&\cr
}{150pt}{}}%
}{}
\Unit{shushu-014.27}{14.27}{以得數加伏度三度九十分、見度一十七度八十三分，共得三十一度一十三分七十三杪四十三小分三十二小杪一十三微分，為初行實。如初行法一百二十九日九十分而一，乃行空度二十三分九十七杪，為伏合初日行率。餘三杪一十三分分三十二小杪一十三微分，棄之。}{Add to the result the arc of invisibility, 3 degrees 90 fen, and the arc of visibility, 17 degrees 83 fen. Together they give 31 degrees 13 fen 73 miao 43 small fen 32 small miao 13 fine fen, the dividend for the initial motion. Divide by the divisor for the initial motion, 129 days 90 fen. This gives a motion of 0 degrees 23 fen 97 miao for the first day's rate of motion in invisibility in conjunction. Discard the remainder, 3 miao 13 fen {\zhsmall [this edition: small fen]} 32 small miao 13 fine fen.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31}&\RodFrac{1373433213}&&31&.1373433213&\cr
\RodInt{129}&\RodFrac{9}&&129&.9&\cr
\RodInt{0}&\RodFrac{2397}&&0&.2397&\cr
\RodInt{0}&\RodFrac{0003133213}&&0&.0003133213&\cr
\RodInt{129}&\RodFrac{9}&&129&.9&\cr
}{150pt}{}}%
}{}
\Unit{shushu-014.28}{14.28}{求末行率：置合伏段日數一十六日九十分，乗日差一十一杪二十三小分六十六小杪，得一分八十九杪八十九小分八十五小杪四十微分，為得數。乃以得數減初行率二十三分九十七杪，餘二十二分七杪一十小分一十四小杪六十微分，為合伏末日行率。但注厯，收棄小分以下，餘數為定。}{To find the final rate of motion: Set out the days in the interval of invisibility in conjunction, 16 days 90 fen. Multiply them by the daily difference, 11 miao 23 small fen 66 small miao. The product is 1 fen 89 miao 89 small fen 85 small miao 40 fine fen. Subtract this product from the initial rate of motion, 23 fen 97 miao. The remainder, 22 fen 7 miao 10 small fen 14 small miao 60 fine fen, is the rate of motion on the last day of invisibility in conjunction. But when entering it in the calendar, round up or discard the figures from the small fen down. What remains is the definite number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16}&\RodFrac{9}&&16&.9&\cr
\RodInt{0}&\RodFrac{00112366}&&0&.00112366&\cr
\RodInt{0}&\RodFrac{018989854}&&0&.018989854&\cr
\RodInt{0}&\RodFrac{2397}&&0&.2397&\cr
\RodInt{0}&\RodFrac{220710146}&&0&.220710146&\cr
}{150pt}{}}%
}{}
\Unit{shushu-014.29}{14.29}{求平行率：置初行率二十三分九十七杪，併末行率二十三分七杪，得四十六分四杪，以半之，得二十三分二杪，為平行率。}{To find the mean rate of motion: Set out the initial rate of motion, 23 fen 97 miao, and add the final rate of motion, 23 fen 7 miao {\zhsmall [this edition: 22 fen 7 miao, as on the board]}. This gives 46 fen 4 miao. Halve it to get 23 fen 2 miao for the mean rate of motion.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{2397}&&0&.2397&\cr
\RodInt{0}&\RodFrac{2207}&&0&.2207&\cr
\RodInt{0}&\RodFrac{4604}&&0&.4604&\cr
\RodInt{2}&&&2&&\cr
\RodInt{0}&\RodFrac{2302}&&0&.2302&\cr
}{150pt}{}}%
}{}
\Unit{shushu-014.30}{14.30}{求交段差：置合伏日下，減全日一百分，餘一十分，乘末行率二十二分七杪，得二分二十杪七十小分，為交段差。}{To find the interval-junction difference: Set out the fen beneath the days of invisibility in conjunction and subtract them from the 100 fen of a whole day. Multiply the remaining 10 fen by the final rate of motion, 22 fen 7 miao, giving 2 fen 20 miao 70 small fen for the interval-junction difference.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{9}&&0&.9&\cr
\RodInt{0}&\RodFrac{1}&&0&.1&\cr
\RodInt{0}&\RodFrac{2207}&&0&.2207&\cr
\RodInt{0}&\RodFrac{02207}&&0&.02207&\cr
}{150pt}{}}%
}{}
\Unit{shushu-015.1}{15.1}{求晨疾初段常度：置合伏日一十六日九十分，乃收九十分作一日，通為一十七日；併舊厯所注晨疾初段常日三十，得四十七，為共日；乗合伏初行率二十三分九十七杪，得一十一度二十六分五十九杪，為寄上。}{To find the standard arc of the first interval of fast morning motion: Set out the 16 days 90 fen of invisibility in conjunction. Round the 90 fen up to 1 day, making 17 days in all. Add the 30 standard days entered in the old calendar for the first interval of fast morning motion, giving 47 for the total days. Multiply by the initial rate of motion in invisibility in conjunction, 23 fen 97 miao. This gives 11 degrees 26 fen 59 miao to set aside at the top.}
\Unit{shushu-015.2}{15.2}{按：此有第一日行度，有逐日遞減之差，有前後各段日數，有前段積度，求後段積也。先以共日乗初行率者，以最疾為率之共積也；下求遞差以減之，故為寄。}{[Siku editors: Here you are given the degrees of motion on the first day, the day-by-day decreasing difference, the numbers of days in the preceding and following stages, and the accumulated degrees of the preceding stage, and you want to find the accumulation of the following stage. When you first multiply the combined days by the initial rate of motion, you get the combined accumulation taking the fastest speed as the rate. Below, you find the successive differences to subtract from it, so this is held aside.]}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{16}&\RodFrac{9}&\BoardMark{r0.0.0}&16&.9&\cr
\BoardMark{l0.1.0}\RodInt{0}&\RodFrac{1}&\BoardMark{r0.1.0}&0&.1&\cr
\BoardMark{l0.2.0}\RodInt{17}&&\BoardMark{r0.2.0}&17&&\cr
\BoardMark{l0.3.0}\RodInt{30}&&\BoardMark{r0.3.0}&30&&\cr
\RodInt{47}&&&47&&\cr
\RodInt{23}&\RodFrac{97}&&23&.97&\cr
\RodInt{11}&\RodFrac{2659}&&11&.2659&\cr
}{150pt}{}}%
}{}
\Unit{shushu-015.3}{15.3}{乃副置共日四十七，減一，餘四十六，以半之，得二十三，乗副四十七，得一千八十一；以乗日差一十一杪二十三小分六十六小杪，得一度二十一分四十六杪七十六小分四十六小杪；以減上寄一十一度一十六分五十九杪，餘一十度五分一十二杪二十三小分五十四小杪，為合伏、晨疾初兩段共積度。}{Then set out the total days, 47, on the side. Subtract 1 and halve the remaining 46, giving 23. Multiply the 47 on the side by this to get 1,081. Multiply the daily difference, 11 miao 23 small fen 66 small miao, by this to get 1 degree 21 fen 46 miao 76 small fen 46 small miao. Subtract it from the number set aside at the top, 11 degrees 16 fen 59 miao {\zhsmall [this edition: 11 du 26 fen 59 miao]}. The remainder, 10 degrees 5 fen 12 miao 23 small fen 54 small miao, is the total accumulated arc for the 2 intervals, invisibility in conjunction and the first interval of fast morning motion.}
\Unit{shushu-015.4}{15.4}{按：此乃求積差，以減上數，得共日之積慶也。法應於共日内減一日，以乘日差，得數為共日數初末日行率之較；再以共日數乘之，得數折半，為積差。此先折半，次連乘，得積差，其理亦同。}{[Siku editors: This finds the accumulated difference and subtracts it from the number above to get the accumulated blessing for the combined days. By the method, you should subtract 1 day from the combined days and multiply by the daily difference. That gives the difference between the rates of motion on the first and final days of the combined days. Then multiply by the number of combined days and halve the result to get the accumulated difference. Here he halves first and then multiplies successively to get the accumulated difference. The principle is the same.]}
\Unit{shushu-015.5}{15.5}{置共積，内減合伏三度九十分，餘六度一十五分一十二杪二十三小分五十四小杪，為泛；次以交段差二分二十杪七十小分減泛，餘六度一十二分九十一杪五十三小分五十四小杪，為晨疾初段常度；注厯，乃收八杪五{\zhsmall 按應作四}十六小分四十六小杪，為全分常定度。}{Set out the total accumulated arc and subtract the 3 degrees 90 fen of invisibility in conjunction. The remainder, 6 degrees 15 fen 12 miao 23 small fen 54 small miao, is the general number. Next subtract the interval-junction difference, 2 fen 20 miao 70 small fen, from the general number. The remainder, 6 degrees 12 fen 91 miao 53 small fen 54 small miao, is the standard arc for the first interval of fast morning motion. To enter it in the calendar, round it up by 8 miao 5 [Siku editors: This should be 4.] 6 small fen 46 small miao, giving the definite standard arc in whole fen.}
\Unit{shushu-015.6}{15.6}{按：此於共積内減去合伏段積，尚有合伏九十分不及一日所差之行分，即交段差，未減，故為泛數；再減交段差，為晨疾初段常泛度；再收為六度十三分，始為定常度也。}{[Siku editors: Here, when you subtract the accumulation of the conjunction-invisibility stage from the combined accumulation, you still have not subtracted the motion in fen for how much the 90 fen of conjunction invisibility fall short of 1 day, that is, the stage-transition difference. So it is a general number. Subtract the stage-transition difference as well, and you get the general standard degrees of the first stage of morning fast motion. Round it up further to 6 degrees 13 fen, and only then does it become the definite standard degrees.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{47}&&&\RodInt{47}&&&47&&&47&&\cr
\RodInt{23}&&&\RodInt{47}&&&23&&&47&&\cr
\RodInt{1081}&&&\RodInt{1}&&&1,081&&&1&&\cr
&&&\RodInt{47}&&&&&&47&&\cr
&&&\RodInt{46}&&&&&&46&&\cr
&&&\RodInt{2}&&&&&&2&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{00112366}&&0&.00112366&\cr
\RodInt{1081}&&&1,081&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{1}&\RodFrac{21467646}&&1&.21467646&\cr
\RodInt{11}&\RodFrac{2659}&&11&.2659&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{10}&\RodFrac{05122354}&&10&.05122354&\cr
\RodInt{3}&\RodFrac{9}&&3&.9&\cr
\RodInt{6}&\RodFrac{15122354}&&6&.15122354&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{15122354}&&6&.15122354&\cr
\RodInt{0}&\RodFrac{02207}&&0&.02207&\cr
\RodInt{6}&\RodFrac{12915354}&&6&.12915354&\cr
\RodInt{0}&\RodFrac{00084646}&&0&.00084646&\cr
\RodInt{6}&\RodFrac{13}&&6&.13&\cr
}{150pt}{}}%
}{}
\Unit{shushu-015.7}{15.7}{求晨疾初段初行率：以日差一十一杪二十三小分六十六小杪減合伏末行率二十二分七杪，餘二十一分九十六杪，為晨疾初段初行率，行泛收之為定者也。}{To find the initial rate of motion for the first interval of fast morning motion: Subtract the daily difference, 11 miao 23 small fen 66 small miao, from the final rate of motion in invisibility in conjunction, 22 fen 7 miao. The remainder, 21 fen 96 miao, is the initial rate of motion for the first interval of fast morning motion. It is the general rate of motion rounded to make it definite.}
\Unit{shushu-015.8}{15.8}{按：此以合伏末日之次日為晨疾初段之初日也，故置合伏之末行率，減一日之差，即為晨疾初段之初行率。五杪餘收為六杪。凡寄零未收名泛數，已收名定數。下倣此。}{[Siku editors: This takes the day after the final day of conjunction invisibility as the first day of the first stage of morning fast motion. So you set out the final rate of motion of conjunction invisibility and subtract 1 day's difference, and that directly gives the initial rate of motion of the first stage of morning fast motion. The 5 miao and a fraction is rounded up to 6 miao. In every case, when fractional remainders have not yet been rounded, the number is called a general number. Once rounded, it is called a definite number. What follows is patterned on this.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{00112366}&&0&.00112366&\cr
\RodInt{0}&\RodFrac{2207}&&0&.2207&\cr
\RodInt{0}&\RodFrac{21957634}&&0&.21957634&\cr
\RodInt{0}&\RodFrac{0002366}&&0&.0002366&\cr
\RodInt{0}&\RodFrac{2196}&&0&.2196&\cr
}{150pt}{}}%
}{}
\Unit{shushu-015.9}{15.9}{求晨疾初末行率：置晨疾初常日三十，減一，餘二十九日，乗日差一十一杪二十三小分六十六十小杪，得三分二十五杪八十六小分一十四小杪；以減晨疾初段初行率泛二十一分九十五杪七十六小分三十四小杪，餘一十八分六十九杪九十小分二十小杪，為晨疾初末行率。}{To find the final rate of motion for the first interval of fast morning motion: Set out its 30 standard days and subtract 1. Multiply the daily difference, 11 miao 23 small fen 66 10 small miao, by the remaining 29 days to get 3 fen 25 miao 86 small fen 14 small miao. Subtract this from the general initial rate of motion for the first interval of fast morning motion, 21 fen 95 miao 76 small fen 34 small miao. The remainder, 18 fen 69 miao 90 small fen 20 small miao, is the final rate of motion for the first interval of fast morning motion.}
\Unit{shushu-015.10}{15.10}{按：此求晨疾初段末日之行率也。常日減一日，乗日差，得數為晨疾初段初末二日行率之較也，故減初行率，得末行率。}{[Siku editors: This finds the rate of motion on the final day of the first stage of morning fast motion. Subtract 1 day from the standard days and multiply by the daily difference, and you get the difference between the rates of motion on those two days, the first and final, of the first stage of morning fast motion. Subtract that from the initial rate of motion, and you get the final rate of motion.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{29}&&&29&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.2.0}{l1.3.0}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\BoardMark{l1.2.0}\RodInt{29}&&\BoardMark{r1.2.0}&29&&\cr
\BoardMark{l1.3.0}\RodInt{0}&\RodFrac{00112366}&\BoardMark{r1.3.0}&0&.00112366&\cr
\RodInt{0}&\RodFrac{03258614}&&0&.03258614&\cr
\RodInt{0}&\RodFrac{21957634}&&0&.21957634&\cr
\RodInt{0}&\RodFrac{1869902}&&0&.1869902&\cr
}{150pt}{}}%
}{}
\Unit{shushu-015.11}{15.11}{求平行率：以晨疾初初行泛二十一分九十五杪七十六小分三十四小杪，併晨疾初末泛一十八分六十九杪九十小分二十小分，得四十分六十五杪六十六小分五十四小杪；以半之，得二十分三十二杪八十三小分二十七小杪，為晨疾初平行泛。乃以三泛收棄為之定。}{To find the mean rate of motion: Add the general initial rate for the first interval of fast morning motion, 21 fen 95 miao 76 small fen 34 small miao, to the general final rate for the first interval of fast morning motion, 18 fen 69 miao 90 small fen 20 small fen {\zhsmall [this edition: 20 small miao]}. This gives 40 fen 65 miao 66 small fen 54 small miao. Halve the sum to get 20 fen 32 miao 83 small fen 27 small miao, the general mean rate of motion for the first interval of fast morning motion. Then make the 3 general numbers definite by rounding up or discarding the extra places.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{21957634}&&0&.21957634&\cr
\RodInt{0}&\RodFrac{1869902}&&0&.1869902&\cr
\RodInt{0}&\RodFrac{40656654}&&0&.40656654&\cr
\RodInt{2}&&&2&&\cr
\RodInt{0}&\RodFrac{20328327}&&0&.20328327&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{21957634}&&0&.21957634&\cr
\RodInt{0}&\RodFrac{00002366}&&0&.00002366&\cr
\RodInt{0}&\RodFrac{1869902}&&0&.1869902&\cr
\RodInt{0}&\RodFrac{0000048}&&0&.0000048&\cr
\RodInt{0}&\RodFrac{20328327}&&0&.20328327&\cr
\RodInt{0}&\RodFrac{00001673}&&0&.00001673&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{2196}&&0&.2196&\cr
\RodInt{0}&\RodFrac{187}&&0&.187&\cr
\RodInt{0}&\RodFrac{2033}&&0&.2033&\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 4: the calculation gives 0.0000098]}}
\Unit{shushu-015.12}{15.12}{按：此與求合伏平行率同。其言泛棄為定者，蓋截去杪下竒零，過半則收為一杪也，然語意欠明。}{[Siku editors: This is the same as finding the mean rate of motion for conjunction invisibility. When he speaks of discarding from the general to make them definite, he means cutting off the fractional remainders below the miao and rounding up to 1 miao when they exceed half. Still, the phrasing lacks clarity.]}
\Unit{shushu-015.13}{15.13}{又按：五星行度遲疾差廻，非遞加遞減之數。術中僅以合伏與順見二段各取中數，至推遂日行度，仍用遞加遞減之法，故古法之疎，五星尤甚。原文語多隠晦，令悉為解之，可以見古今疎宻之所在焉。}{[Siku editors: In the degrees of motion of the five planets, the slow and fast motions differ widely. They are not numbers that increase or decrease by a uniform step. In the method, he merely takes the middle number for each of the two stages, conjunction invisibility and direct appearance, and when it comes to deriving the degrees of motion for the ensuing days, he still uses the method of uniform increase and decrease. So where the ancient methods are rough, the five planets are the worst. The wording of the original text is obscure in many places. Having had them all explained, you can see where the roughness and precision of the ancient and modern methods lie.]}
\UnitEnd{shushu-015.14}{15.14}{《數學九章》卷二上}{Mathematical Treatise in Nine Sections, Volume 2, Part 1}
\Chapter{5}{卷二下}{Volume 2, Part 2. Heaven's Seasons (\emph{tianshi})}{Volume 2, Part 2. Heaven’s Seasons (tianshi)}{Volume 2, Part 2. Heaven's Seasons (\emph{tianshi})}
\Unit{shushu-016.1}{16.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-016.2}{16.2}{《數學九章》卷二下 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 2, Part 2. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-016.3}{16.3}{天時}{Heaven's Seasons}
\Problem{14}{Measuring the Sun and Probing the Fine Details}
\UnitHead{shushu-016.4}{16.4}{揆日究微}{Measuring the Sun and Probing the Fine Details}
\Unit{shushu-016.5}{16.5}{問：厯代測景，惟唐《大衍厯》最宻。本朝《崇天厯》陽城冬至景一丈二尺七寸一分五十杪，夏至景一尺四寸七分七十杪九，係與《大衍厯》同。今《開禧厯》臨安府冬至景一丈八寸二分二十五杪，夏至景九寸一分。欲求臨安府夏至後差㡬日而景與陽城夏至日等，較以《大衍厯》晷景所差尺寸各㡬何？答曰：大暑後五日午中景長一尺四寸八分八十五杪。}{Question: Of the shadow measurements made under the successive dynasties, those in the Tang Great Extension Calendar alone are the most precise. In the Chongtian Calendar of our dynasty the winter solstice shadow at Yangcheng is 1 zhang 2 chi 7 cun 1 fen 50 miao, and the summer solstice shadow is 1 chi 4 cun 7 fen 70 miao 9 {\zhsmall [this edition: 79 miao, as in 16.13]}. These agree with the Great Extension Calendar. Now in the Kaixi Calendar the winter solstice shadow at Lin'an prefecture is 1 zhang 8 cun 2 fen 25 miao, and the summer solstice shadow is 9 cun 1 fen. One wishes to find how many days after the summer solstice at Lin'an prefecture the shadow equals the one at Yangcheng on the day of the summer solstice, and how many chi and how many cun make up the difference from the gnomon shadow in the Great Extension Calendar. Answer: At noon on the 5th day after Great Heat, the shadow is 1 chi 4 cun 8 fen 85 miao long.}
\Unit{shushu-016.6}{16.6}{按：舊本答數後有二圖，舛錯潦草，傳冩者失其真也。細考圖内所載之數，皆與今法頗合，知此悉當時實測所定，非同臆説也。因取其數，改正於後。}{[Siku editors: In the old edition, two diagrams stood after the answer numbers, garbled and sloppy, because copyists had lost their true form. When we examine the numbers recorded in the diagrams closely, they all agree fairly well with modern methods, so we know that these were all established by actual measurements at that time, and are not groundless conjectures. So we have taken those numbers and set them right below.]}
\Diagram{\begin{tikzpicture}[x=2.6mm,y=2.6mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.3pt] (0,0) circle [radius=8];
\draw[line width=.3pt] (-0.12,-8) -- (-0.12,0);
\draw[line width=.3pt] (0.12,-8) -- (0.12,0);
\draw[line width=.5pt] (0,-8) -- (12.715,-8);
\draw[line width=.3pt] (-1.4533,7.8669) -- (1.4779,-8);
\draw[line width=.3pt] (-1.6254,7.8331) -- (1.66,-8);
\draw[line width=.3pt] (-1.9015,7.7707) -- (1.9576,-8);
\draw[line width=.3pt] (-2.4149,7.6268) -- (2.5331,-8);
\draw[line width=.3pt] (-3.0348,7.402) -- (3.28,-8);
\draw[line width=.3pt] (-3.7463,7.0686) -- (4.24,-8);
\draw[line width=.3pt] (-4.5041,6.6116) -- (5.45,-8);
\draw[line width=.3pt] (-5.068,6.1899) -- (6.55,-8);
\draw[line width=.3pt] (-5.6212,5.6923) -- (7.9,-8);
\draw[line width=.3pt] (-6.1193,5.1531) -- (9.5,-8);
\draw[line width=.3pt] (-6.4658,4.711) -- (10.98,-8);
\draw[line width=.3pt] (-6.6128,4.5023) -- (11.75,-8);
\draw[line width=.3pt] (-6.7712,4.2603) -- (12.715,-8);
\end{tikzpicture}}{The noon shadows of a gnomon of 8 chi at Yangcheng, from the summer solstice to the winter solstice: the sun on the circle, the top of the gnomon in its center, the ends of the shadows on the ground. The lengths are those given in the text; the others are measured in the print.}
\Diagram{\begin{tikzpicture}[x=2.6mm,y=2.6mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.3pt] (0,0) circle [radius=8];
\draw[line width=.3pt] (-0.12,-8) -- (-0.12,0);
\draw[line width=.3pt] (0.12,-8) -- (0.12,0);
\draw[line width=.5pt] (0,-8) -- (10.8225,-8);
\draw[line width=.3pt] (-0.9042,7.9487) -- (0.91,-8);
\draw[line width=.3pt] (-1.0216,7.9345) -- (1.03,-8);
\draw[line width=.3pt] (-1.3395,7.8871) -- (1.3587,-8);
\draw[line width=.3pt] (-1.8284,7.7883) -- (1.8781,-8);
\draw[line width=.3pt] (-2.4641,7.6111) -- (2.59,-8);
\draw[line width=.3pt] (-3.1912,7.336) -- (3.48,-8);
\draw[line width=.3pt] (-3.9221,6.9726) -- (4.5,-8);
\draw[line width=.3pt] (-4.6368,6.5192) -- (5.69,-8);
\draw[line width=.3pt] (-5.2163,6.0655) -- (6.88,-8);
\draw[line width=.3pt] (-5.6884,5.6251) -- (8.09,-8);
\draw[line width=.3pt] (-6.034,5.2527) -- (9.19,-8);
\draw[line width=.3pt] (-6.2711,4.9672) -- (10.1,-8);
\draw[line width=.3pt] (-6.4332,4.7554) -- (10.8225,-8);
\end{tikzpicture}}{The noon shadows of a gnomon of 8 chi at Lin'an, from the summer solstice to the winter solstice: the sun on the circle, the top of the gnomon in its center, the ends of the shadows on the ground. The lengths are those given in the text; the others are measured in the print.}
\Unit{shushu-016.8}{16.8}{置臨安府所測冬至景一丈八寸二分二十五杪，以夏至景九寸一分減之，餘九尺九寸一分二十五杪，為景差，以為實。}{Set out the winter solstice shadow measured at Lin'an prefecture, 1 zhang 8 cun 2 fen 25 miao, and subtract the summer solstice shadow, 9 cun 1 fen. The remainder, 9 chi 9 cun 1 fen 25 miao, is the difference in shadows. Use it as the dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{108}&\RodFrac{225}&&108&.225&\cr
\RodInt{9}&\RodFrac{1}&&9&.1&\cr
\RodInt{99}&\RodFrac{125}&&99&.125&\cr
}{150pt}{}}%
}{}
\UnitCont{置象限度九十一度三十一分四十四杪，加一十一度二十五分二十七杪五十小分，命度為寸，得一百二寸五十六百七十一分五十杪，為法。以除前差實，得空寸九十六百六十四分四十杪，不盡棄之。自乗，得節泛數九千三百四十分，不盡棄之。}{Set out the degrees in a quadrant, 91 degrees 31 fen 44 miao. Add 11 degrees 25 fen 27 miao 50 small fen. Call the degrees cun, giving 102 cun 5,671 {\zhsmall [this edition: \mbox{五千,} for the 五十 of the print]} parts 50 miao for the divisor. Divide the earlier difference, the dividend, by this, giving 0 cun 9,664 {\zhsmall [this edition: \mbox{九千,} for the 九十 of the print]} parts 40 miao. Discard the remainder. Square this to get the general solar-term number, 9,340 parts. Discard the remainder.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{91}&\RodFrac{3144}&\BoardMark{r0.0.0}&91&.3144&\cr
\BoardMark{l0.1.0}\RodInt{11}&\RodFrac{25275}&\BoardMark{r0.1.0}&11&.25275&\cr
\BoardMark{l0.2.0}\RodInt{102}&\RodFrac{56715}&\BoardMark{r0.2.0}&102&.56715&\cr
\BoardMark{l0.3.0}\RodInt{99}&\RodFrac{125}&\BoardMark{r0.3.0}&99&.125&\cr
\RodInt{0}&\RodFrac{96644}&&0&.96644&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.0.0}{l1.1.0}{o1}\BoardBend{l1.2.0}{l1.3.0}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{0}&\RodFrac{96644}&\BoardMark{r1.0.0}&0&.96644&\cr
\BoardMark{l1.1.0}\RodInt{0}&\RodFrac{96644}&\BoardMark{r1.1.0}&0&.96644&\cr
\BoardMark{l1.2.0}\RodInt{0}&\RodFrac{9340062736}&\BoardMark{r1.2.0}&0&.9340062736&\cr
\BoardMark{l1.3.0}\RodInt{0}&\RodFrac{0000062736}&\BoardMark{r1.3.0}&0&.0000062736&\cr
\RodInt{0}&\RodFrac{934}&&0&.934&\cr
}{150pt}{}}%
}{}
\Unit{shushu-016.9}{16.9}{先以小暑節乗率二十五乗節率九千三百四十分，得二十三寸三千五百分於上。}{First multiply the solar-term rate, 9,340 parts, by the multiplier for the Lesser Heat term, 25, giving 23 cun 3,500 parts at the top.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{0}&\RodFrac{934}&&0&.934&\cr
\RodInt{23}&\RodFrac{35}&&23&.35&\cr
}{150pt}{}}%
}{}
\UnitCont{次以臨安夏至九寸一分自乗，得八十二寸八千一百分，為夏至冪。}{Next square the 9 cun 1 fen of the summer solstice at Lin'an, giving 82 cun 8,100 parts for the summer solstice square.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{23}&\RodFrac{35}&&\RodInt{9}&\RodFrac{1}&&23&.35&&9&.1&\cr
\RodInt{82}&\RodFrac{81}&&\RodInt{9}&\RodFrac{1}&&82&.81&&9&.1&\cr
\RodInt{106}&\RodFrac{16}&&\RodInt{82}&\RodFrac{81}&&106&.16&&82&.81&\cr
\RodInt{0}&&&&&&0&&&&&\cr
\RodInt{1}&&&&&&1&&&&&\cr
}{190pt}{}}%
}{}
\UnitCont{乃以夏至冪加上，得一百六寸一千六百分，為小暑冪，以為實。以一寸為隅，開平方，得一尺三分，為臨安小暑節景。不盡七百分，即寸下七毫，棄之。}{Then add the summer solstice square to the number at the top. This gives 106 cun 1,600 parts, the Lesser Heat square. Use it as the dividend. With 1 cun as the corner coefficient, extract the square root to get 1 chi 3 fen for the shadow at Lin'an at the Lesser Heat term. The remainder of 700 parts is 7 hao below the cun. Discard it.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&\RodFrac{3}&&10&.3&\cr
\RodInt{0}&\RodFrac{07}&&0&.07&\cr
\RodInt{20}&\RodFrac{3}&&20&.3&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{The root 10.3, the remainder 0.07, the linear coefficient 20.3 and the corner coefficient 1.}
\Unit{shushu-016.10}{16.10}{按：各節氣影長，皆當時實測所定，本不待求。今所設求法，乃故為溟涬，使人不可觧也。細查其數，首以象限加十一度餘為法，以除影差，得數自乗為節率；四每節下又有乗率，以乗率、節率相乗，與夏至影冪相加，即為本節影冪。是知節率乃强取之數，蓋以此數先除各節影冪與夏至影冪之較，名為乗率，故以此與節率相乗，加夏至影冪，即各節影冪也。數家設術誤人，往往如此。}{[Siku editors: The shadow lengths of the various solar terms were all established by actual measurement at that time and did not originally need to be calculated. The method of calculation set up here is deliberately murky, so that people cannot understand it. When we check his numbers closely, he first takes a quadrant plus 11 degrees and a fraction as the divisor, divides the shadow difference by it, and squares the result to make the solar-term rate. Four {\zhsmall [this edition: 四 does not belong here]} Under each solar term there is also a multiplier. Multiply the multiplier and the solar-term rate together and add the square area of the summer-solstice shadow, and you directly get the square area of that solar term's shadow. From this you can tell that the solar-term rate is an arbitrarily forced number. For he first divided the difference between the square area of each solar term's shadow and the square area of the summer-solstice shadow by this number and named it the multiplier, so multiplying it by the solar-term rate and adding the square area of the summer-solstice shadow directly gives the square area of each solar term's shadow. Mathematicians who devise methods to mislead people are often like this.]}
\Unit{shushu-016.11}{16.11}{又以大暑乗率一百九乗節率九千三百四十分，得一百一寸八千六十分於頭位。}{Now multiply the solar-term rate, 9,340 parts, by the Great Heat multiplier, 109, giving 101 cun 8,060 parts in the top place.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{109}&&&109&&\cr
\RodInt{0}&\RodFrac{934}&&0&.934&\cr
\RodInt{101}&\RodFrac{806}&&101&.806&\cr
}{150pt}{}}%
}{}
\UnitCont{仍以夏至冪八十二寸八千一百分加頭位一百一寸八千六十分，得一百八十四寸六千一百六十分，為大暑冪，以為實。以一寸為隅，開平方，得一尺三寸五分八十七杪，為大暑。不盡，棄之。}{As before, add the summer solstice square, 82 cun 8,100 parts, to the 101 cun 8,060 parts in the top place. This gives 184 cun 6,160 parts for the Great Heat square. Use it as the dividend. With 1 cun as the corner coefficient, extract the square root, giving 1 chi 3 cun 5 fen 87 miao for Great Heat. Discard the remainder.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{82}&\RodFrac{81}&&82&.81&\cr
\RodInt{101}&\RodFrac{806}&&101&.806&\cr
\RodInt{184}&\RodFrac{616}&&184&.616&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13}&\RodFrac{587}&&13&.587&\cr
\RodInt{0}&\RodFrac{009431}&&0&.009431&\cr
\RodInt{27}&\RodFrac{167}&&27&.167&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{On the right the square to be opened, 184.616, with the empty linear place and the corner coefficient 1; on the left the root 13.587, the remainder, the linear coefficient 27.167 and the corner coefficient.}
\Unit{shushu-016.12}{16.12}{又置立秋乗率二百八十九，乗節率九千三百四十分，得二百六十九寸九千二百六十分於上。}{Next set out the Beginning of Autumn multiplier, 289, and multiply the solar-term rate, 9,340 parts, by it, giving 269 cun 9,260 parts at the top.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{289}&&&289&&\cr
\RodInt{0}&\RodFrac{934}&&0&.934&\cr
\RodInt{269}&\RodFrac{926}&&269&.926&\cr
}{150pt}{}}%
}{}
\UnitCont{仍置夏至冪八十一寸八千一百分，加於上二百六十九寸九千二百六十分，得三百五十二寸七千三百六十八，為立秋冪。}{As before, set out the summer solstice square, 81 cun 8,100 parts {\zhsmall [this edition: 82 cun, as in 16.9]}, and add it to the 269 cun 9,260 parts at the top. This gives 352 cun 7,368 {\zhsmall [this edition: 7,360 fen, as on the board]} for the Beginning of Autumn square.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{269}&\RodFrac{926}&&269&.926&\cr
\RodInt{82}&\RodFrac{81}&&82&.81&\cr
\RodInt{352}&\RodFrac{736}&&352&.736&\cr
}{150pt}{}}%
}{}
\UnitCont{置立秋冪為實，以一寸為隅，開平方，得一尺八寸七分八十一杪，為立秋景。不盡，棄之。}{Set out the Beginning of Autumn square as the dividend. With 1 cun as the corner coefficient, extract the square root to get 1 chi 8 cun 7 fen 81 miao for the Beginning of Autumn shadow. Discard the remainder.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{352}&\RodFrac{736}&&352&.736&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{18}&\RodFrac{781}&&18&.781&\cr
\RodInt{0}&\RodFrac{010039}&&0&.010039&\cr
\RodInt{37}&\RodFrac{561}&&37&.561&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-016.13}{16.13}{乃驗陽城夏至景一尺四寸七分七十九杪，在大暑後、立秋前。乃置大暑一尺三寸五分八十七杪，併立秋景一尺八寸七分八十一杪，得三尺二寸三分六十八杪，以半之，得一尺六寸一分八十四杪，為大暑後九日景。又以九日景併大暑景，得二尺九寸七分七千一杪，以半之，得一尺四寸八分八十五杪半，為大暑後五日景。}{Now check the Yangcheng summer solstice shadow of 1 chi 4 cun 7 fen 79 miao. It falls after Great Heat and before the Beginning of Autumn. So set out 1 chi 3 cun 5 fen 87 miao for Great Heat and add the Beginning of Autumn shadow of 1 chi 8 cun 7 fen 81 miao. This gives 3 chi 2 cun 3 fen 68 miao. Halve it to get 1 chi 6 cun 1 fen 84 miao for the shadow on the 9th day after Great Heat. Next add the Great Heat shadow to the 9th-day shadow, giving 2 chi 9 cun 7 fen 7,001 miao {\zhsmall [this edition: 71 miao]}, and halve it to get 1 chi 4 cun 8 fen \(85\tfrac{1}{2}\) miao for the shadow on the 5th day after Great Heat.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13}&\RodFrac{587}&&13&.587&\cr
\RodInt{18}&\RodFrac{781}&&18&.781&\cr
\RodInt{32}&\RodFrac{368}&&32&.368&\cr
\RodInt{16}&\RodFrac{184}&&16&.184&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13}&\RodFrac{587}&&13&.587&\cr
\RodInt{16}&\RodFrac{184}&&16&.184&\cr
\RodInt{29}&\RodFrac{771}&&29&.771&\cr
\RodInt{14}&\RodFrac{8855}&&14&.8855&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以大暑景得五日景，得二尺八寸四分七十二杪半，以半之，得一尺四寸二分三十六杪少，為大暑後三日景。}{Then use the Great Heat shadow to get {\zhsmall [this edition: \mbox{併,} combine, here and in the next sentence]} the 5th-day shadow, giving 2 chi 8 cun 4 fen \(72\tfrac{1}{2}\) miao. Halve this to get 1 chi 4 cun 2 fen \(36\tfrac{1}{4}\) miao for the shadow on the 3rd day after Great Heat.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13}&\RodFrac{587}&&13&.587&\cr
\RodInt{14}&\RodFrac{8855}&&14&.8855&\cr
\RodInt{28}&\RodFrac{4725}&&28&.4725&\cr
\RodInt{14}&\RodFrac{23625}&&14&.23625&\cr
}{150pt}{}}%
}{}
\UnitCont{又以五日景得三日景，得二尺九寸一分二十一杪大，以半之，得一尺四寸五分六十杪八十七小分五十小杪，為大暑後四日景。}{Again use the 5th-day shadow to get the 3rd-day shadow, giving 2 chi 9 cun 1 fen \(21\tfrac{3}{4}\) miao. Halve this to get 1 chi 4 cun 5 fen 60 miao 87 small fen 50 small miao for the shadow on the 4th day after Great Heat.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{14}&\RodFrac{23625}&&14&.23625&\cr
\RodInt{14}&\RodFrac{8855}&&14&.8855&\cr
\RodInt{29}&\RodFrac{12175}&&29&.12175&\cr
\RodInt{14}&\RodFrac{560875}&&14&.560875&\cr
}{150pt}{}}%
}{}
\Unit{shushu-016.14}{16.14}{今驗陽城夏至景一尺四寸七分七十九杪，為入臨安府大暑後四日景一尺四寸五分六十杪太強。乃以四日減五日景，餘三分二十四杪太弱，為景差，以十二時除之，得二十七杪五小分二十小杪，為法。}{Now check the Yangcheng summer solstice shadow, 1 chi 4 cun 7 fen 79 miao. It falls in the 4th day after Great Heat at Lin'an prefecture, whose shadow is a little more than 1 chi 4 cun 5 fen \(60\tfrac{3}{4}\) miao. Subtract the 4th-day shadow from the 5th-day shadow. The remainder, a little less than 3 fen \(24\tfrac{3}{4}\) miao, is the difference in shadows. Divide by 12 double hours to get 27 miao 5 small fen 20 small miao for the divisor.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{14}&\RodFrac{560875}&&14&.560875&\cr
\RodInt{14}&\RodFrac{8855}&&14&.8855&\cr
\BoardMark{l0.2.0}\RodInt{0}&\RodFrac{324625}&\BoardMark{r0.2.0}&0&.324625&\cr
\BoardMark{l0.3.0}\RodInt{12}&&\BoardMark{r0.3.0}&12&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{027052}&&0&.027052&\cr
\RodInt{1}&&&1&&\cr
\RodInt{12}&&&12&&\cr
}{150pt}{}}%
}{}
\UnitCont{乃置陽城夏至景一尺四寸七分七十九抄，減臨安大暑後四日景一尺四寸五分六十杪八十七小分五十小杪，餘二分一十八杪一十二小分五十小杪，為實。後以法二十七杪五小分二十小杪除之，實如法而一，得商數八有餘。命大暑四日午後，數八辰，得大暑五日寅時，景與陽城夏至之日午景等。}{Then set out the Yangcheng summer solstice shadow, 1 chi 4 cun 7 fen 79 miao, and subtract the shadow on the 4th day after Great Heat at Lin'an, 1 chi 4 cun 5 fen 60 miao 87 small fen 50 small miao. The remainder, 2 fen 18 miao 12 small fen 50 small miao, is the dividend. Next divide it by the divisor, 27 miao 5 small fen 20 small miao, counting 1 each time the divisor fits into the dividend. This gives a quotient of 8 with something left over. Start after noon on the 4th day of Great Heat and count 8 double hours. This gives the yin double hour of the 5th day of Great Heat, when the shadow equals the noon shadow at Yangcheng on the day of the summer solstice.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{14}&\RodFrac{779}&&14&.779&\cr
\RodInt{14}&\RodFrac{560875}&&14&.560875&\cr
\RodInt{0}&\RodFrac{218125}&&0&.218125&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&\RodFrac{218125}&&0&.218125&\cr
\RodInt{0}&\RodFrac{027052}&&0&.027052&\cr
\RodInt{8}&&&8&&\cr
\RodInt{0}&\RodFrac{001709}&&0&.001709&\cr
\RodInt{0}&\RodFrac{027052}&&0&.027052&\cr
}{150pt}{}}%
}{}
\Unit{shushu-016.15}{16.15}{求較以《大衍厯》晷景所差：乃置陽城大暑景長一尺九寸五分七十六杪，併陽城立秋景二尺五寸三分三十一杪，得四尺四寸九分七杪，以半之，得二尺二寸四分五十三杪半，為次暑後九日午中景。}{To find the difference from the gnomon shadow in the Great Extension Calendar: Set out the length of the Great Heat shadow at Yangcheng, 1 chi 9 cun 5 fen 76 miao, and add the Beginning of Autumn shadow at Yangcheng, 2 chi 5 cun 3 fen 31 miao. This gives 4 chi 4 cun 9 fen 7 miao. Halve it to get 2 chi 2 cun 4 fen \(53\tfrac{1}{2}\) miao for the noon shadow on the 9th day after Next Heat {\zhsmall [this edition: \mbox{大暑,} Major Heat]}.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&\RodFrac{576}&&19&.576&\cr
\RodInt{25}&\RodFrac{331}&&25&.331&\cr
\RodInt{44}&\RodFrac{907}&&44&.907&\cr
\RodInt{22}&\RodFrac{4535}&&22&.4535&\cr
}{150pt}{}}%
}{}
\UnitCont{置九日景，復併大暑景一尺九寸五分七十六抄，得四尺二寸二十九杪半，以半之，得二尺一寸一十四杪太，為大暑後五日景。}{Set out the 9th-day shadow and again add the Great Heat shadow, 1 chi 9 cun 5 fen 76 miao. This gives 4 chi 2 cun \(29\tfrac{1}{2}\) miao. Halve it to get 2 chi 1 cun \(14\tfrac{3}{4}\) miao for the shadow on the 5th day after Great Heat.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&\RodFrac{576}&&19&.576&\cr
\RodInt{22}&\RodFrac{4535}&&22&.4535&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.0.0}{l1.1.0}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{42}&\RodFrac{0295}&\BoardMark{r1.0.0}&42&.0295&\cr
\BoardMark{l1.1.0}\RodInt{2}&&\BoardMark{r1.1.0}&2&&\cr
\RodInt{21}&\RodFrac{01475}&&21&.01475&\cr
}{150pt}{}}%
}{}
\UnitCont{今驗《開禧厯》所推臨安府大暑後五日午中景一尺四寸八分八十五杪半，與陽城大暑後五日午中景尺一寸一十四杪太課之。}{Now compare the noon shadow on the 5th day after Great Heat at Lin'an prefecture as reckoned by the Kaixi Calendar, 1 chi 4 cun 8 fen \(85\tfrac{1}{2}\) miao, with the noon shadow on the 5th day after Great Heat at Yangcheng, chi 1 cun {\zhsmall [this edition: 2 chi 1 cun]} \(14\tfrac{3}{4}\) miao.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21}&\RodFrac{01475}&&21&.01475&\cr
\RodInt{14}&\RodFrac{8855}&&14&.8855&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以臨安府五日景減陽城五日景，差六寸一分二十九杪少。}{Subtract the Lin'an prefecture 5th-day shadow from the Yangcheng 5th-day shadow. The difference is 6 cun 1 fen \(29\tfrac{1}{4}\) miao.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{12925}&&6&.12925&\cr
}{150pt}{}}%
}{}
\Unit{shushu-016.16}{16.16}{按：此法不過以臨安前後兩節氣影長比例一影長之日數時刻，復以所得節氣日數時刻比例一陽城影長，與之相較耳。題内引大行、崇天、開禧諸法名目，又稱其較同異差數，皆故為張皇之語。且影差逐日不同，皆以平派求之，法亦未宻也。}{[Siku editors: This method does nothing more than take the shadow lengths of the preceding and following solar terms at Lin'an to find by proportion the days and time of day for a shadow length, and then take the resulting solar-term days and time of day to find by proportion a shadow length at Yangcheng and compare the two. In the problem, citing the names of the Daxing {\zhsmall [this edition: \mbox{大衍,} Dayan]}, Chongtian, and Kaixi methods, and speaking as well of comparing their agreements, differences, and discrepancies, is all deliberately inflated talk. Besides, the shadow difference is not the same from day to day, so finding it throughout by equal distribution is not a precise method either.]}
\Unit{shushu-016.17}{16.17}{草曰：置臨安府所測冬至景一丈八寸二分二十五抄，以夏至景九寸一分減之，餘九尺九寸一分二十五抄，為景差，以為實。置象度九十一度三十一分四十四杪，加一十一度二十五分二十七杪半，命度為寸，得一百二寸五千六百七十一分半，為法。除實，得空寸九千六百六十四分四十杪，以自乗之，得空寸九千三百四十分，為節率。先以小暑乗率二十五乗之，得二十三寸三千五百分於上。次以臨安夏至景九寸一分自乗，得八十二寸八千一百分，為夏至景冪。以加上，得一百六寸一千六百分，為小暑景冪。開平方，以一寸為隅開之，得一尺三分，為小暑景。}{Working: Set out the winter solstice shadow measured at Lin'an prefecture, 1 zhang 8 cun 2 fen 25 miao, and subtract the summer solstice shadow, 9 cun 1 fen. The remainder, 9 chi 9 cun 1 fen 25 miao, is the difference in shadows. Use it as the dividend. Set out the degrees in the quadrant, 91 degrees 31 fen 44 miao. Add 11 degrees 25 fen \(27\tfrac{1}{2}\) miao. Call the degrees cun, giving 102 cun \(5{,}671\tfrac{1}{2}\) parts for the divisor. Divide the dividend to get 0 cun 9,664 parts 40 miao. Square this to get 0 cun 9,340 parts for the solar-term rate. First multiply this by the Lesser Heat multiplier, 25, giving 23 cun 3,500 parts at the top. Next square the summer solstice shadow at Lin'an, 9 cun 1 fen, giving 82 cun 8,100 parts for the square of the summer solstice shadow. Add this to the number at the top, giving 106 cun 1,600 parts for the square of the Lesser Heat shadow. Extract the square root. Do this with 1 cun as the corner coefficient, giving 1 chi 3 fen for the Lesser Heat shadow.}
\Unit{shushu-016.18}{16.18}{又以大暑乗率一百九乗節率九千三百四十分，得一百一寸八千六十分於上，仍加夏至冪八十二寸八千一百分，得一百八十四寸六千一百六十分，為大暑冪，以為實。一寸寸為隅，開平方，得一尺三寸五分八十七杪，為大暑景。又置立秋乗率二百八十九，乗節率九千三百四十分，得二百六十九寸九千二百六十分於上，仍加夏至冪八十二寸八千一百分，共得三百五十二寸七千三百六十，為立秋冪，以為實。以一寸為隅，開平方，得一尺八寸七分八十一抄，為立秋景。}{Now multiply the solar-term rate, 9,340 parts, by the Great Heat multiplier, 109, giving 101 cun 8,060 parts at the top. As before, add the summer solstice square, 82 cun 8,100 parts, giving 184 cun 6,160 parts for the Great Heat square. Use it as the dividend. With 1 cun as the corner coefficient, extract the square root, giving 1 chi 3 cun 5 fen 87 miao for the Great Heat shadow. Next set out the Beginning of Autumn multiplier, 289, and multiply the solar-term rate, 9,340 parts, by it, giving 269 cun 9,260 parts at the top. As before, add the summer solstice square, 82 cun 8,100 parts. The total is 352 cun 7,360 for the Beginning of Autumn square. Use it as the dividend. With 1 cun as the corner coefficient, extract the square root to get 1 chi 8 cun 7 fen 81 miao for the Beginning of Autumn shadow.}
\Unit{shushu-016.19}{16.19}{乃驗陽城夏至景一尺四寸七分七十九杪，在大暑後、立秋前。乃併大暑、立秋二景，半之，得一尺六寸一分八十四杪，為大暑後九日景。又併大暑景，半之，得一尺四寸八分八十五杪半，為大暑後五日午中景。又併大暑景，得數半之，得一尺四寸二分三十六杪少，為大暑後三日景。又併五日景一尺四寸八分八十五杪半，得數半之，得一尺四寸五分六十杪强，為大暑後四日景。驗得陽城夏至景入臨安大暑後四日，乃以四日景減五日景，餘三分二十四杪太弱，為差，以十二時除之，得二十七杪五小分二十小杪，為法。復除陽城景與本日景差二分一十八杪一十二小分五十小杪，得八，命外為在初五日寅時景等。}{Now check the Yangcheng summer solstice shadow, 1 chi 4 cun 7 fen 79 miao. It falls after Great Heat and before the Beginning of Autumn. So add the 2 shadows for Great Heat and the Beginning of Autumn, and halve the sum to get 1 chi 6 cun 1 fen 84 miao for the shadow on the 9th day after Great Heat. Add the Great Heat shadow again and halve the sum to get 1 chi 4 cun 8 fen \(85\tfrac{1}{2}\) miao for the noon shadow on the 5th day after Great Heat. Again add the Great Heat shadow and halve the result to get 1 chi 4 cun 2 fen \(36\tfrac{1}{4}\) miao for the shadow on the 3rd day after Great Heat. Next add the 5th-day shadow, 1 chi 4 cun 8 fen \(85\tfrac{1}{2}\) miao, and halve the result to get a little more than 1 chi 4 cun 5 fen 60 miao for the shadow on the 4th day after Great Heat. From this we see that the Yangcheng summer solstice shadow falls in the 4th day after Great Heat at Lin'an. So subtract the 4th-day shadow from the 5th-day shadow. The remainder, a little less than 3 fen \(24\tfrac{3}{4}\) miao, is the difference. Divide it by 12 double hours to get 27 miao 5 small fen 20 small miao for the divisor. Then divide the difference between the Yangcheng shadow and the shadow on that day, 2 fen 18 miao 12 small fen 50 small miao. This gives 8. Counting on from there gives the yin double hour on day 5 as the time when the shadows are equal.}
\Unit{shushu-016.20}{16.20}{求較以《大衍厯》晷景所差：乃置陽城大暑景長一尺九寸五分七十六杪，併陽城立秋景二尺五寸三分三十一杪，得四尺四寸九分七杪，以半之，得二尺二寸四分五十三杪半，為大暑後九日午中景。復併暑景一尺九寸五分七十六杪，得四尺二寸二十九杪半，以半之，得二尺一寸一十四杪太，為大暑後五日暑。以較今《開禧厯》當日景一尺四寸八分八十五杪半，差少六寸一分二十九杪少。合問。}{To find the difference from the gnomon shadow in the Great Extension Calendar: Set out the length of the Great Heat shadow at Yangcheng, 1 chi 9 cun 5 fen 76 miao, and add the Beginning of Autumn shadow at Yangcheng, 2 chi 5 cun 3 fen 31 miao. This gives 4 chi 4 cun 9 fen 7 miao. Halve it to get 2 chi 2 cun 4 fen \(53\tfrac{1}{2}\) miao for the noon shadow on the 9th day after Great Heat. Again add the Heat shadow, 1 chi 9 cun 5 fen 76 miao, giving 4 chi 2 cun \(29\tfrac{1}{2}\) miao, and halve it to get 2 chi 1 cun \(14\tfrac{3}{4}\) miao for the heat {\zhsmall [this edition: \mbox{景,} shadow]} on the 5th day after Great Heat. Compare this with the shadow for that day in the present Kaixi Calendar, 1 chi 4 cun 8 fen \(85\tfrac{1}{2}\) miao. The latter is shorter by 6 cun 1 fen \(29\tfrac{1}{4}\) miao. This agrees with the question.}
\Unit{shushu-016.21}{16.21}{接：集中皆術在前，草次之，圖在後，此條之例不同。}{[Siku editors: Continuation: Throughout the collection, the method comes first, the working next, and the diagram last. The arrangement of this entry is different.]}
\Problem{15}{Measuring Rain with a Heavenly Pool}
\UnitHead{shushu-016.22}{16.22}{天池測雨}{Measuring Rain with a Heavenly Pool}
\Unit{shushu-017.1}{17.1}{問：今州郡多有天池盆，以測雨水。但知以盆中之水為得雨之數，不知器形不同，則受雨多少亦異，未可以所測便為平地得雨之數。假今盆口徑二尺八寸，底徑一尺二寸，深一尺八寸，接雨水深九寸，欲求平地雨䧏㡬何？答曰：平地雨䧏三寸。}{Question: Nowadays prefectures and commanderies commonly have Heavenly Pool basins to measure rainwater. People only know to take the water in the basin as the amount of rainfall received, not realizing that when the shape of the vessel differs, the amount of rain it catches also differs, so you cannot simply take what is measured as the amount of rain received on level ground. Suppose now a basin has a mouth diameter of 2 chi 8 cun, a base diameter of 1 chi 2 cun, and a depth of 1 chi 8 cun, and catches rainwater to a depth of 9 cun. We wish to find: how much rain fell on level ground? Answer: The rainfall on level ground is 3 cun.}
\Unit{shushu-017.2}{17.2}{術曰：盆深乗底徑，為底率；二徑差乗水深，併底率，為靣率。以盆深為法，除靣率，得面徑。以二率相乗，又各自乗，三位併之，乗水深，為實。盆深乗口徑，以自之，又三因，為法。除之，得平地水深。}{Method: Multiply the basin depth by the base diameter for the base rate. Multiply the difference between the 2 diameters by the water depth and add the base rate for the surface rate. Take the basin depth as the divisor and divide the surface rate by it to get the surface diameter. Multiply the 2 rates together and also square each. Add the 3 entries and multiply by the water depth for the dividend. Multiply the basin depth by the mouth diameter, square the result, and multiply by 3 for the divisor. Divide to get the depth of water on level ground.}
\Unit{shushu-017.3}{17.3}{草曰：以盆深及徑皆通為寸，盆深得一十八寸，底徑得一十二寸，相乗，得二百一十六寸，為底率。置口徑二十八寸，減底徑一十二寸，餘一十六寸，為差，以乗水深九寸，得一百四十四寸，併底率二百一十六寸，得三百六十寸，為靣率。以盆深一十八寸為法，除靣率，得二十寸，展為二尺，為水靣徑。以底率二百一十六寸乗靣率三百六十寸，得七萬七千七百六十寸於上；以底率二百一十六寸自乗，得四萬六千六百五十六寸，加上；又以靣率三百六十寸自乗，得一十二萬九千六百，併上，共得二十五萬四千一十六，以乗水深九寸，得二百二十八萬六千一百四十四寸，為實。以盆深一十八寸乗口徑二十八寸，得五百四寸，自乗，得二十五萬四千一十六寸，又三因，得七十六萬二千四十八寸，為法。除實，得三寸，為平地雨深。合問。}{Working: Convert the basin depth and both diameters to cun. The basin depth comes to 18 cun and the base diameter to 12 cun. Multiply them to get 216 cun for the base rate. Set out the mouth diameter, 28 cun, and subtract the base diameter, 12 cun. The difference is 16 cun. Multiply it by the water depth, 9 cun, to get 144 cun, and add the base rate, 216 cun, to get 360 cun for the surface rate. Take the basin depth, 18 cun, as the divisor and divide the surface rate to get 20 cun. Express this as 2 chi for the diameter of the water surface. Multiply the base rate, 216 cun, by the surface rate, 360 cun, to get 77,760 cun at the top. Square the base rate, 216 cun, to get 46,656 cun and add it at the top. Then square the surface rate, 360 cun, to get 129,600 and add it at the top, making 254,016 in all. Multiply this by the water depth, 9 cun, to get 2,286,144 cun for the dividend. Multiply the basin depth, 18 cun, by the mouth diameter, 28 cun, to get 504 cun. Square this to get 254,016 cun, then multiply by 3 to get 762,048 cun for the divisor. Divide the dividend to get 3 cun for the depth of rain on level ground. This agrees with the question.}
\Problem{16}{Measuring Snow with a Bamboo Vessel}
\UnitHead{shushu-017.4}{17.4}{竹器驗雪}{Measuring Snow with a Bamboo Vessel}
\Unit{shushu-017.5}{17.5}{問：以圓竹籮驗雪，籮口徑一尺六寸，深一尺七寸，底徑一尺二寸，雪䧏其中，髙一尺。籮體通風，受雪多，則平地少。欲知平地雪髙㡬何？}{Question: Measure snow with a round bamboo basket. Its mouth diameter is 1 chi 6 cun, its depth 1 chi 7 cun, and its base diameter 1 chi 2 cun. Snow falls into it to a height of 1 chi. The basket lets the wind through and catches more snow, so there is less on level ground. One wishes to know how high the snow lies on level ground.}
\Unit{shushu-017.6}{17.6}{按：「籮體通風」一語，與算術不相涉。或籮口所降之雪歸於籮底，與前「天池測雨」題相同，然依上步算，平地雪深只七寸餘。今其數又不合，殆故為是語以誤人也。}{[Siku editors: The phrase ``the body of the basket lets the wind through'' has nothing to do with mathematics. Perhaps the snow falling into the mouth of the basket settles to the bottom of the basket, the same as in the preceding problem ``Measuring Rain with a Heavenly Pool.'' Yet if you work it out step by step as above, the snow depth on level ground is only a little over 7 cun {\zhsmall [this edition: 6.8 cun]}. Here his number does not agree with that either. He probably put in this phrase deliberately to mislead people.]}
\Unit{shushu-017.7}{17.7}{答曰：平地雪厚九寸三千四百二十九分之七百六十四。}{Answer: The snow on level ground is \(9\tfrac{764}{3{,}429}\) {\zhsmall [this edition: \(\tfrac{764}{3{,}439}\), as in the working]} cun thick.}
\Unit{shushu-017.8}{17.8}{術曰：口徑減底徑，餘乗雪深，半之，自乗，為隅。以籮深冪乗雪深冪，併隅，又乗雪深冪，為實。隅實可約，約之，開連枝三乗方，得平地雪厚。}{Method: Subtract the base diameter from the mouth diameter. Multiply what is left by the snow depth, halve it, and square it for the corner coefficient. Multiply the square of the basket depth by the square of the snow depth, add the corner coefficient, and multiply again by the square of the snow depth for the dividend. If the corner coefficient and the dividend can be reduced, reduce them. Use linked-branch root extraction of the third-multiplication power to get the thickness of snow on level ground.}
\Unit{shushu-017.9}{17.9}{草曰：列問數，各通為寸。置口徑一十六寸，減底徑一十二寸，餘四寸，乗雪深一十寸，得四十寸，以半之，得二十寸，自乗，得四百寸，為隅。以籮深一十七寸自乗，得二百八十九寸，為籮深冪。次置雪深一十寸自乗，得一百寸，為雪深冪，以乗籮深冪數，加隅，又乗深冪，得二百九十三萬寸，為實。隅實求等，得四百，俱約之，得七千三百二十五，為實；得一，為隅。開三乗方。歩法不可超，乃約實，置商九寸，與隅一相生，得九，為下亷；又與商相生，八十一寸，為上亷；又與商相生，得七百二十九，為從方。乃命上商除實，不盡七百六十四。已而復以商生隅，入二亷至方，陸續又生。畢，以方亷隅共併之，得三千四百三十九分寸之七百六十四，為平地雪厚九寸三千四百三十九分寸之七百六十四。合問。}{Working: Set out the numbers in the question, converting each to cun. Set out the mouth diameter, 16 cun, and subtract the base diameter, 12 cun. This leaves 4 cun. Multiply it by the snow depth, 10 cun, to get 40 cun. Halve it to get 20 cun and square that to get 400 cun for the corner coefficient. Square the basket depth, 17 cun, to get 289 cun for the square of the basket depth. Next set out the snow depth, 10 cun, and square it to get 100 cun for the square of the snow depth. Multiply the square of the basket depth by it, add the corner coefficient, and multiply again by the square of the depth to get 2,930,000 cun for the dividend. Seek the common measure of the corner coefficient and the dividend. It is 400. Reduce both by it to get 7,325 for the dividend and 1 for the corner coefficient. Use root extraction of the third-multiplication power. In stepping the divisor, there is no room to skip ahead, so estimate from the dividend and set out 9 cun as the quotient. Multiply it by the corner coefficient, 1, to get 9 for the lower edge coefficient. Multiply this in turn by the quotient to get 81 cun for the upper edge coefficient, then multiply that by the quotient to get 729 for the appended linear coefficient. Now use the quotient above to subtract from the dividend, leaving a remainder of 764. After that, multiply the corner coefficient by the quotient again, entering the results through the 2 edge coefficients up to the linear coefficient, then go on multiplying in succession. When finished, add the linear coefficient, the edge coefficients, and the corner coefficient together to get \(\tfrac{764}{3{,}439}\) of a cun, making the thickness of snow on level ground \(9\tfrac{764}{3{,}439}\) cun. This agrees with the question.}
\Unit{shushu-017.10}{17.10}{按：此法之意不可見，然以數考之，非通法也。設原題雪深為一寸，以口徑底徑較四寸乗雪深一寸，仍得四寸，半之，得二寸，自之，得四寸，為隅。以籮深一十七寸自之，得二百八十九寸，為籮深冪。雪深一寸自之，仍得一寸，為雪深冪。二深冪相乗，仍得二百八十九寸，併隅，得二百九十三寸，再以雪深冪乗之，仍得二百九十三寸，為實。隅實相約，得七十四寸二十五百分，為實；一為隅。開三乗方，得二寸又六千四百分寸之五千七百二十五。是平地雪反深於籮内矣。}{[Siku editors: One cannot see the idea behind this method, but a check with numbers shows it is no general method. Put the snow depth in the original problem at 1 cun. Multiply the difference between the mouth and base diameters, 4 cun, by the snow depth, 1 cun. The result is still 4 cun. Halve it to get 2 cun and square that to get 4 cun for the corner coefficient. Square the basket depth, 17 cun, to get 289 cun for the square of the basket depth. Square the snow depth, 1 cun, and it is still 1 cun, for the square of the snow depth. Multiply the squares of the 2 depths together. The result is still 289 cun. Add the corner coefficient to get 293 cun, then multiply again by the square of the snow depth. It is still 293 cun, for the dividend. Reduce the corner coefficient and the dividend by their common measure to get \(74\tfrac{25}{100}\) cun {\zhsmall [this edition: 73 cun and 25 hundredths]} for the dividend and 1 for the corner coefficient. Use root extraction of the third-multiplication power to get \(2\tfrac{5{,}725}{6{,}400}\) cun {\zhsmall [this edition: \(\tfrac{5{,}725}{6{,}500}\)]}. So the snow on level ground is actually deeper than the snow in the basket.]}
\Unit{shushu-017.11}{17.11}{列問數，各通為十：口徑得一十六寸，深一十七寸，底徑一十二寸，籮中雪髙一十寸。}{Set out the numbers in the question and convert each to 10 {\zhsmall [this edition: \mbox{寸,} cun]}: the mouth diameter comes to 16 cun, the depth to 17 cun, the base diameter to 12 cun, and the height of the snow in the basket to 10 cun.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16}&&&16&&\cr
\RodInt{12}&&&12&&\cr
\RodInt{17}&&&17&&\cr
\RodInt{10}&&&10&&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以底徑減口徑，餘四寸，乗雪深一十寸，得四十寸，以中得數二十寸，自乗，得四百寸，為隅。}{Now subtract the base diameter from the mouth diameter. This leaves 4 cun. Multiply it by the snow depth, 10 cun, to get 40 cun. Take half to get 20 cun and square that to get 400 cun for the corner coefficient.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\BoardBend{l0.0.1}{l0.1.1}{o0}\BoardBend{l0.0.2}{l0.2.2}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{20}&&\BoardMark{r0.0.0}&\BoardMark{l0.0.1}\RodInt{40}&&\BoardMark{r0.0.1}&\BoardMark{l0.0.2}\RodInt{4}&&\BoardMark{r0.0.2}&20&&&40&&&4&&\cr
\BoardMark{l0.1.0}\RodInt{20}&&\BoardMark{r0.1.0}&\BoardMark{l0.1.1}\RodInt{2}&&\BoardMark{r0.1.1}&&&&20&&&2&&&&&\cr
\RodInt{400}&&&\RodInt{20}&&&\BoardMark{l0.2.2}\RodInt{10}&&\BoardMark{r0.2.2}&400&&&20&&&10&&\cr
}{190pt}{}}%
}{}
\UnitCont{以籮深一十七寸自乗，得二百八十九寸，為籮深冪。}{Square the basket depth, 17 cun, to get 289 cun for the square of the basket depth.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17}&&&17&&\cr
\RodInt{17}&&&17&&\cr
\RodInt{289}&&&289&&\cr
}{150pt}{}}%
}{}
\UnitCont{次置雪深一十寸自乗，得一百寸，為雪深冪。}{Next set out the snow depth, 10 cun, and square it to get 100 cun for the square of the snow depth.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\RodInt{10}&&&10&&\cr
\RodInt{100}&&&100&&\cr
}{150pt}{}}%
}{}
\UnitCont{以雪深冪一百寸乗籮深冪二百八十九寸，得二萬八千九百寸，併隅四百寸，得二萬九千三百寸，為上。}{Multiply the square of the snow depth, 100 cun, by the square of the basket depth, 289 cun, to get 28,900 cun. Add the corner coefficient, 400 cun, to get 29,300 cun for the entry at the top.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{100}&&&100&&\cr
\RodInt{289}&&&289&&\cr
\RodInt{28900}&&&28,900&&\cr
\RodInt{400}&&&400&&\cr
\RodInt{29300}&&&29,300&&\cr
}{150pt}{}}%
}{}
\UnitCont{置頭位數二萬九千三百寸，又乗雪深冪一百寸，得二百九十三萬寸，為實，開三乗方。}{Set out the number in the first position, 29,300 cun, and multiply it again by the square of the snow depth, 100 cun, to get 2,930,000 cun for the dividend. Use root extraction of the third-multiplication power.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{29300}&&&29,300&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{2930000}&&&2,930,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{400}&&&400&&\cr
}{150pt}{}}%
}{}
\UnitCont{以隅實求等，得四百，俱為約之，得七千三百二十五，為實；一為隅，開之。}{Seek the common measure of the corner coefficient and the dividend. It is 400. Reduce both by it to get 7,325 for the dividend and 1 for the corner coefficient, and extract the root.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7325}&&&7,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-017.12}{17.12}{歩法不可超，乃約實，置商九寸，與隅相生，得九，為下亷。}{In stepping the divisor, there is no room to skip ahead, so estimate from the dividend and set out 9 cun as the quotient. Multiply it by the corner coefficient to get 9 for the lower edge coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{7325}&&&7,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\UnitCont{下亷九又與商九相生，得八十一，為上亷。}{Multiply the lower edge coefficient, 9, by the quotient, 9, to get 81 for the upper edge coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{7325}&&&7,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{81}&&&81&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\UnitCont{上亷又與商相生，得七百二十九，為從方。}{Multiply the upper edge coefficient in turn by the quotient to get 729 for the appended linear coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{7325}&&&7,325&&\cr
\RodInt{729}&&&729&&\cr
\RodInt{81}&&&81&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以從方七百二十九命上商九，除實七千三百二十五，訖，實餘七百六十四。既而後以商生隅，入下亷。}{Now multiply the appended linear coefficient, 729, by the quotient above, 9, and subtract from the dividend, 7,325. That leaves 764 of the dividend. Then multiply the corner coefficient by the quotient and enter the result into the lower edge coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{764}&&&764&&\cr
\RodInt{729}&&&729&&\cr
\RodInt{81}&&&81&&\cr
\RodInt{18}&&&18&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\UnitCont{下亷得一十八，又與商九相生，入上亷。}{The lower edge coefficient comes to 18. Multiply it in turn by the quotient, 9, and enter the result into the upper edge coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{764}&&&764&&\cr
\RodInt{729}&&&729&&\cr
\RodInt{243}&&&243&&\cr
\RodInt{18}&&&18&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\UnitCont{上亷得二百四十三，又與商相生，入方，得二千九百一十六。}{The upper edge coefficient comes to 243. Multiply it in turn by the quotient and enter the result into the linear coefficient to get 2,916.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{764}&&&764&&\cr
\RodInt{2916}&&&2,916&&\cr
\RodInt{243}&&&243&&\cr
\RodInt{27}&&&27&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\UnitCont{又以商九生隅一，入下亷一十八内，得二十七。}{Multiply the corner coefficient, 1, by the quotient, 9, again and enter the result into the lower edge coefficient, 18, to get 27.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&\RodInt{9}&&&9&&&9&&\cr
\RodInt{764}&&&\RodInt{764}&&&764&&&764&&\cr
\RodInt{2916}&&&\RodInt{2916}&&&2,916&&&2,916&&\cr
\RodInt{486}&&&\RodInt{486}&&&486&&&486&&\cr
\RodInt{36}&&&\RodInt{27}&&&36&&&27&&\cr
\RodInt{1}&&&\RodInt{1}&&&1&&&1&&\cr
}{190pt}{}}%
}{}
\UnitCont{又以商九生下亷二十七，入上亷二百四十三内，得四百八十六。又以商生隅，入下亷二十七内，得三十六，為求圖。乃以末圓方亷隅四者併之，得三千四百三十九，為母；以實餘七百六十四，為子。}{Then multiply the lower edge coefficient, 27, by the quotient, 9, and enter the result into the upper edge coefficient, 243, to get 486. Multiply the corner coefficient by the quotient again and enter the result into the lower edge coefficient, 27, to get 36. This gives the diagram sought {\zhsmall [this edition: \mbox{末圖,} last diagram]}. Now add all 4 coefficients in the final circle {\zhsmall [this edition: \mbox{末圖,} last diagram]}, the linear coefficient, the edge coefficients, and the corner coefficient, to get 3,439 for the denominator. Take the remainder of the dividend, 764, for the numerator.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{764}&&&764&&\cr
\RodInt{3439}&&&3,439&&\cr
}{150pt}{}}%
}{}
\UnitCont{命為平地雪厚九寸三千四百三十九分寸之七百六十四。合問。}{State the thickness of snow on level ground as \(9\tfrac{764}{3{,}439}\) cun. This agrees with the question.}
\Problem{17}{Measuring Rain with a Round Jar}
\UnitHead{shushu-017.13}{17.13}{圓罌測雨}{Measuring Rain with a Round Jar}
\Unit{shushu-018.1}{18.1}{問：以圓罌接雨，口徑一尺五寸，腹徑二尺四寸，底徑八寸，深一尺六寸，並裏明。接得雨水深一尺二寸。圓法用宻率。問平地雨水深㡬何？}{Question: Catch rain in a round jar with a mouth diameter of 1 chi 5 cun {\zhsmall [this edition: 1 chi 5 fen, as in the working]}, a belly diameter of 2 chi 4 cun, a base diameter of 8 cun, and a depth of 1 chi 6 cun, all measured on the inside. It catches rainwater to a depth of 1 chi 2 cun. Use the precise rate for the circle rule. How deep is the rainwater on level ground?}
\Unit{shushu-018.2}{18.2}{按：此題問平地雨深，無闗圓法宻率，句贅。若求罌中雨積數，則當加此語。}{[Siku editors: This problem asks for the depth of rain on level ground, which has nothing to do with the circle method or the precise rate. That clause is superfluous. If you were seeking the volume of rain in the jar, then you should add that wording.]}
\Unit{shushu-018.3}{18.3}{答曰：平地雨深一尺八寸七萬四千八十八分寸之六萬四千四百八十三。}{Answer: The rain on level ground is 1 chi \(8\tfrac{64{,}483}{74{,}088}\) cun deep.}
\Unit{shushu-018.4}{18.4}{按：答數誤，改正見後。}{[Siku editors: The answer is wrong. The correction appears below.]}
\Unit{shushu-018.5}{18.5}{術曰：底徑與腹徑相乗，又各自乗，併之，乗半罌深，以一十一乗之，為下率；以四十二為下法，除得下積。以半罌深併雨深，減元罌深，餘為上深。以口徑減腹徑，餘乗上深，為次。以半罌深乗口徑，加次，為靣率。以半深除靣率，得水靣徑。以半深乗腹徑，為腹率。置靣率與腹率相乗，又各自乗，併之，以一十一乗之，為上率。以半深自乗為冪，以乗下法，為上法。上法除上率，得上積。半深冪乗下率，併上率，為總實。口徑冪乗上法，為總法。除實，得平地雨髙。}{Method: Multiply the base diameter by the belly diameter and also square each. Add the results, multiply by half the jar depth, then multiply by 11 for the lower rate. Take 42 for the lower divisor and divide to get the lower volume. Add half the jar depth to the rain depth, then subtract the original jar depth. What is left is the upper depth. Subtract the mouth diameter from the belly diameter and multiply what is left by the upper depth for the next entry. Multiply half the jar depth by the mouth diameter and add the next entry for the surface rate. Divide the surface rate by the half depth to get the diameter of the water surface. Multiply the half depth by the belly diameter for the belly rate. Set out the surface rate and multiply it by the belly rate. Also square each of the rates, add the results to the product, and multiply by 11 for the upper rate. Square the half depth and multiply the lower divisor by this square for the upper divisor. Divide the upper rate by the upper divisor to get the upper volume. Multiply the lower rate by the square of the half depth and add the upper rate for the total dividend. Multiply the upper divisor by the square of the mouth diameter for the total divisor. Divide the dividend to get the height of rain on level ground.}
\Unit{shushu-018.6}{18.6}{草曰：置底徑八寸，與腹徑二十四寸相乗，得一百九十二寸於上；又底徑八寸自乗，得六十四寸，加上；又腹徑二十四寸自乗，得五百七十六寸，併上，共得八百三十二寸。以乗半罌深八寸，得六千六百五十六寸。又以一十一乗之，得七萬三千二百一十六寸，為下率。{\zhsmall 按：此下法不合，皆為題中圓法句所誤。}置宻率法一十四，以所併三因之，得四十二，為下法。}{Working: Set out the base diameter, 8 cun, and multiply it by the belly diameter, 24 cun, to get 192 cun at the top. Square the base diameter, 8 cun, to get 64 cun and add it at the top. Then square the belly diameter, 24 cun, to get 576 cun and add it at the top, making 832 cun in all. Multiply this by half the jar depth, 8 cun, to get 6,656 cun. Then multiply by 11 to get 73,216 cun for the lower rate. [Siku editors: This lower divisor is wrong. The sentence about the circle rule in the problem is entirely to blame.] Set out 14, the divisor for the precise rate. Multiply it by 3, the number of entries added, to get 42 for the lower divisor.}
\Unit{shushu-018.7}{18.7}{以半深八寸併雨深一十二寸，得二十寸，以減元深一十六寸，餘四寸，為上深。以口徑一十寸五分減腹徑二十四寸，餘一十三寸五分，以乗上深四寸，得五十四寸，為次。以半罌深八寸乗口徑一十寸五分，得八十四寸，加次，共得一百三十八寸，為靣率。以半深八寸乗腹徑二十四寸，得一百九十二寸，為腹率。置靣率一百三十八寸，與腹率一百九十二寸相乗，得二萬六千四百九十六寸於上；又以靣率一百三十八寸自乗，得一萬九十四十四，加上；又以腹率一百九十二寸自乗，得三萬六千八百六十四，併上，共得八萬二千四百四寸。{\zhsmall 按：此條内落以上髙四寸乗之一層。}以一十一乗之，得九十萬六千四百四十四寸，為上率。}{Add the half depth, 8 cun, to the rain depth, 12 cun, to get 20 cun. Subtract the original depth, 16 cun, leaving 4 cun for the upper depth. Subtract the mouth diameter, 10 cun 5 fen, from the belly diameter, 24 cun, which leaves 13 cun 5 fen. Multiply this by the upper depth, 4 cun, to get 54 cun for the next entry. Multiply half the jar depth, 8 cun, by the mouth diameter, 10 cun 5 fen, to get 84 cun. Add the next entry, making 138 cun in all for the surface rate. Multiply the half depth, 8 cun, by the belly diameter, 24 cun, to get 192 cun for the belly rate. Set out the surface rate, 138 cun, and multiply it by the belly rate, 192 cun, to get 26,496 cun at the top. Then square the surface rate, 138 cun, to get 10,000 and 90 and 44 {\zhsmall [this edition: 19,044]}, and add that at the top. Square the belly rate, 192 cun, as well to get 36,864 and add it at the top for a total of 82,404 cun. [Siku editors: This passage leaves out one step, multiplying this by the upper height of 4 cun.] Multiply by 11 to get 906,444 cun for the upper rate.}
\Unit{shushu-018.8}{18.8}{以半深八寸自乗，得六十四寸，為半深冪；以乗下法四十二，得二千六百八十八，為上法。以半深冪六十四寸乗下率七萬三千二百一十六寸，得四百六十八萬五千八百二十四寸，併上率九十萬六千四百四十四，共得五百五十九萬二千二百六十八寸，為總實。以口徑一十寸五分自乗，得一百一十寸二分五厘，以乗上法二千六百八十八寸，得二十九萬六千三百五十二寸，為總法。除實，得一尺八寸，不盡二十五萬七千九百三十二，與法求等，得四，俱約之，為一尺八寸七萬四千八十八分寸之六萬四千四百八十三，為平地雨深。合問。}{Square the half depth, 8 cun, to get 64 cun for the square of the half depth. Multiply the lower divisor, 42, by this to get 2,688 for the upper divisor. Multiply the lower rate, 73,216 cun, by the square of the half depth, 64 cun, to get 4,685,824 cun. Add the upper rate, 906,444, for a sum of 5,592,268 cun, the total dividend. Square the mouth diameter, 10 cun 5 fen, to get 110 cun 2 fen 5 li. Multiply this by the upper divisor, 2,688 cun, to get 296,352 cun for the total divisor. Divide the dividend to get 1 chi 8 cun, with a remainder of 257,932. Seek the common measure of the remainder and the divisor. It is 4. Reduce both by it to give 1 chi \(8\tfrac{64{,}483}{74{,}088}\) cun for the depth of rain on level ground. This agrees with the question.}
\Unit{shushu-018.9}{18.9}{按：此法有二誤。法、實皆當用圓冪，或皆用方冪；今以圓冪率乗實，方冪率乗法，法實不同類，一誤也。罌内雨自腹徑截之，為雨圓䑓體，下髙八寸，上髙四寸；於下體併三冪，以髙乗之，於上體只併三冪，未以髙乗之，二誤也。有此二誤，故得平地雨深少三十五分之十七。今依本法改正於後。}{[Siku editors: This method has two errors. Both the divisor and the dividend ought to use circular areas, or both ought to use square areas. Here he multiplies the dividend by the rate of the circular area and the divisor by the rate of the square area, so the divisor and dividend are not of the same kind. That is the first error. Cut at the belly diameter, the rain inside the jar forms circular frustums of rain, the lower 8 cun high and the upper 4 cun high. For the lower solid he sums the three areas and multiplies by the height, whereas for the upper solid he only sums the three areas without multiplying by the height. That is the second error. Because of these two errors, the depth of rain on level ground that he gets is less by \(\tfrac{17}{35}\). Now we have corrected it below according to the proper method.]}
\Unit{shushu-018.10}{18.10}{法：以腹徑、底徑相乗，又各自乗，併三積，以半罌深八寸乗之，得六千六百五十六寸，為三倍方罌内腹下雨積。又以口徑、腹徑相減，餘一十三寸五分；以雨深減罌深，餘四寸；相乗，以半罌深除之，得六寸七分五厘，與口徑相加，得一十七寸二分五厘，為雨靣徑。與腹徑相乗，又各自乗，併三積，以雨上深四寸乗之，得五千一百五十寸二五，為方罌内三倍腹上雨積。併二雨積，得一萬一千八百零六寸二五，為方罌内三倍共雨積，為實。口徑自乗，三因，得三百三十寸七五，為法。除實，得三尺五寸又一千三百二十三分寸之九百二十，為平地雨深。}{[Siku editors: Method: Multiply the belly diameter and the base diameter together, and also square each. Add the 3 products and multiply the sum by half the jar depth, 8 cun, to get 6,656 cun, 3 times the volume of rain below the belly in a square jar. Next take the difference between the mouth and belly diameters, leaving 13 cun 5 fen, and subtract the rain depth from the jar depth, leaving 4 cun. Multiply the differences and divide by half the jar depth to get 6 cun 7 fen 5 li. Add this to the mouth diameter to get 17 cun 2 fen 5 li for the rain surface diameter. Multiply this by the belly diameter, also square each, and add the 3 products. Multiply by the upper depth of rain, 4 cun, to get 5,150.25 cun, 3 times the volume of rain above the belly in the square jar. Add the 2 rain volumes to get 11,806.25 cun, 3 times the total volume of rain in the square jar, for the dividend. Square the mouth diameter and multiply by 3 to get 330.75 cun for the divisor. Divide the dividend to get 3 chi \(5\tfrac{920}{1{,}323}\) cun for the depth of rain on level ground.]}
\Unit{shushu-018.11}{18.11}{若不先用除，則以口徑、腹徑較與罌深、雨深較相乗之五十四寸，為雨靣徑口徑較加一半罌乗之數{\zhsmall 應以半罌除之，得雨徑較；今不除，即如雨徑較以半罌乗之。}，即為雨靣徑口徑較。此數既加一半罌乗，則諸數皆以半罌乗之，得口徑八十四寸，腹徑一百九十二寸。以口徑與雨靣徑口徑較相加，得雨靣徑一百三十八寸，與腹徑相乗，又各自乗，併三冪，以腹上雨深四寸乗之，得三十二萬九千六百一十六寸，為三倍上雨積。又以半罌深冪乗前三倍下雨積，得四十二萬五千九百八十四寸，為三倍下雨積。併二積，得七十五萬五千六百寸，為三倍共雨積，為實。以半罌深冪乗三因口徑冪，得二萬一千一百六十八寸，為法。除之，得數亦同。}{[Siku editors: If we do not divide first, take the 54 cun that comes from multiplying the difference between the mouth and belly diameters by the difference between the jar and rain depths. It is the difference between the rain surface diameter and the mouth diameter with one extra multiplication by half the jar depth (we should divide by half the jar depth to get the rain diameter difference. Since we do not divide here, it is as if we had multiplied the rain diameter difference by half the jar depth.), and we take it as the difference between the rain surface diameter and the mouth diameter. Since this number already has an extra multiplication by half the jar depth, multiply all the numbers by half the jar depth as well. This gives 84 cun for the mouth diameter and 192 cun for the belly diameter. Add the mouth diameter and the difference between the rain surface diameter and the mouth diameter to get 138 cun for the rain surface diameter. Multiply this by the belly diameter and also square each. Add the 3 areas and multiply by the rain depth above the belly, 4 cun, to get 329,616 cun, 3 times the upper rain volume. Take the earlier figure for 3 times the lower rain volume and multiply it by the square of half the jar depth to get 425,984 cun, 3 times the lower rain volume. Add the 2 volumes to get 755,600 cun, 3 times the total rain volume, for the dividend. Multiply 3 times the square of the mouth diameter by the square of half the jar depth to get 21,168 cun for the divisor. Divide, and the number comes out the same.]}
\Problem{18}{Measuring Snow from a Deposit on a Steep Slope}
\UnitHead{shushu-018.12}{18.12}{峻積驗雪}{Measuring Snow from a Deposit on a Steep Slope}
\Unit{shushu-019.1}{19.1}{問：驗雪占年，墻髙一丈二尺，倚木去址五尺，梢與墻齊，木身積雪厚四寸。峻積薄，平積厚，欲知平地雪厚㡬何？答曰：平地雪厚一尺四分。}{Question: Measure the snow to forecast the year's harvest. A wall stands 1 zhang 2 chi high. A timber leans against it, with its foot 5 chi from the foot of the wall and its tip level with the top. The snow along the timber is 4 cun thick. Snow collects in a thin layer on a steep slope and a thick layer on the level. One wishes to know how thick the snow is on level ground. Answer: The snow on level ground is 1 chi 4 fen thick.}
\Unit{shushu-019.2}{19.2}{術曰：以少廣求之，連枝入之。以去址自乗為隅；以墻髙自乗，併隅於上；以雪厚自之，乗上為實。{\zhsmall 可約者約而開之。}開連枝平方，得地雪厚。}{Method: Seek it by Small Width, entering it by the linked-branch method. Square the distance from the foot of the wall for the corner coefficient. Square the wall height and add the corner coefficient to it at the top. Square the thickness of the snow and multiply the entry at the top by that for the dividend. (If they can be reduced, reduce them and extract the root.) Extract the square root by the linked-branch method to get the thickness of snow on the ground.}
\Unit{shushu-019.3}{19.3}{草曰：以問數皆通為寸。置去址五十寸，自乗得二千五百，為隅；以墻髙一百二十寸自乗，得一萬四千四百寸，併隅，得一萬六千九百寸於上；以雪厚四寸自之，得一十六，乗上，得二十七萬四百寸，為實。開連枝平方：今隅、實可求等，得一百，俱約之，得二千七百四為實，得二十五為隅。開平方，得一十寸四分，展為一尺四分，為平地雪厚。合問。}{Working: Convert all the numbers in the question to cun. Set out the distance from the foot of the wall, 50 cun, and square it to get 2,500 for the corner coefficient. Square the wall height, 120 cun, to get 14,400 cun. Add the corner coefficient to get 16,900 cun at the top. Square the snow thickness, 4 cun, to get 16, and multiply the entry at the top by it to get 270,400 cun for the dividend. Extract the square root by the linked-branch method: here we can seek the common measure of the corner coefficient and the dividend. It is 100. Reduce both by it to get 2,704 for the dividend and 25 for the corner coefficient. Extract the square root to get 10 cun 4 fen. Express this as 1 chi 4 fen for the thickness of snow on level ground. This agrees with the question.}
\Unit{shushu-019.4}{19.4}{按：此術理法皆確，然實用勾股；不曰勾股而曰少廣、曰連枝者，猶有所閉匿而不肯盡發也。試以圗明之：甲乙為牆上雪厚，即平地雪厚；乙丙為木上雪厚。甲乙丙勾股形與木倚牆所成勾股形同式：牆髙為大股，木為大弦，木去址為大勾；甲乙為小弦，甲丙為小股，乙丙為小勾。以牆髙大股自乗、木去址大勾自乗，併之為大弦冪，為實；以木上雪厚乙丙小勾冪乗之，以木去址大勾冪除之，得甲乙小弦冪；開平方，即為平地雪厚也。}{[Siku editors: Both the principle and the method of this procedure are sound, yet in reality it uses base and altitude. By not calling it base and altitude, and calling it small width and linked-branch instead, he is still holding something back and refusing to reveal everything openly. Let us make it clear with a diagram. AB is the snow thickness on top of the wall, which is the snow thickness on level ground, and BC is the snow thickness on the timber. Right triangle ABC is similar to the right triangle formed by the timber leaning against the wall. The wall's height is the large altitude, the timber is the large hypotenuse, and the timber's distance from the base of the wall is the large base. AB is the small hypotenuse, AC is the small altitude, and BC is the small base. Square the wall's height, the large altitude, and square the timber's distance from the base, the large base, and sum them to get the square area of the large hypotenuse as the dividend. Multiply this by the square area of the small base BC, the snow thickness on the timber, and divide by the square area of the large base, the timber's distance from the base, to get the square area of the small hypotenuse AB. Extract the square root, and that is the snow thickness on level ground.]}
\Diagram{\begin{tikzpicture}[x=0.42mm,y=0.42mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.5}{6.5}\selectfont}]
\draw[line width=.5pt] (-75,0) -- (18,0) -- (18,130.4) -- (0,130.4) -- (0,0);
\draw[line width=.5pt] (0,120) -- (18,120);
\draw[line width=.5pt] (-50,0) -- (0,120);
\draw[line width=.5pt] (-75,0) -- (-75,10.4) -- (-50,10.4) -- (0,130.4);
\draw[line width=.5pt] (0,120) -- (-3.6923,121.5385);
\node at (0,136.4) {甲};
\node at (7,112) {乙};
\node at (-11.6923,125.5385) {丙};
\end{tikzpicture}}{The wall, 1 zhang 2 chi high, the timber leaning against it with its foot 5 chi from the wall, and the snow. 甲 A is the top of the snow above the edge of the wall, 乙 B the top of the wall, 丙 C the foot of the perpendicular from B on the surface of the snow along the timber: AB is the thickness of the snow on level ground, BC its thickness on the timber.}
\UnitEnd{shushu-019.5}{19.5}{數學九章卷二下}{Mathematical Treatise in Nine Sections, Volume 2, Part 2}
\Chapter{6}{卷三上}{Volume 3, Part 1. Farmland (\emph{tianyu})}{Volume 3, Part 1. Farmland (tianyu)}{Volume 3, Part 1. Farmland (\emph{tianyu})}
\Unit{shushu-020.1}{20.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-020.2}{20.2}{数學九章卷三上 宋 張九韶 撰}{Mathematical Treatise in Nine Sections, Volume 3, Part 1. Written by Zhang {\zhsmall [this edition: \mbox{秦,} Qin]} Jiushao of the Song.}
\UnitHead{shushu-020.3}{20.3}{田域}{Farmland}
\Unit{shushu-020.4}{20.4}{按：此卷以方圓斜直冪積相求，即方田、少廣、勾股諸法；而術中累乘累除，錯綜變換，與常法迴然，其本則出於立天元一法。今擇其難解者，以立天元一法明之，皆不攻自破矣。}{[Siku editors: This volume finds square, circular, oblique, and straight figures along with their square areas and areas from one another, which are simply the methods of rectangular fields, small width, and base and altitude. Yet in the methods the repeated multiplications and repeated divisions weave and transform into something utterly unlike the usual methods, because their foundation comes from the method of setting up the celestial element. Now we select the ones that are hard to understand and clarify them by the method of setting up the celestial element, and they all give way of themselves.]}
\Problem{19}{Finding the Original Dimensions of an Old Pool}
\UnitHead{shushu-020.5}{20.5}{古池推元}{Finding the Original Dimensions of an Old Pool}
\Unit{shushu-020.6}{20.6}{問：有方中古圓池，堙圮，北餘一角，從外方隔斜至内圓邊七尺六寸。欲就古跡修之，欲求圓、方、方斜各幾何？荅曰：池圓徑三丈六尺六寸四百二十九分寸之四百一十二；方面三丈六尺六寸四百二十九分寸之四百一十二；方斜五丈一尺八寸四百二十九分寸之四百一十二。}{Question: An old round pool lay within a square. It has silted up and fallen in, and only one corner remains, on the north side. The oblique gap from the outer square to the edge of the inner circle measures 7 chi 6 cun. One wishes to restore it following the old traces and to find how much the circle, the square, and the diagonal of the square each measure. Answer: The diameter of the pool is 3 zhang 6 chi \(6\tfrac{412}{429}\) cun; the side of the square is 3 zhang 6 chi \(6\tfrac{412}{429}\) cun; and the diagonal of the square is 5 zhang 1 chi \(8\tfrac{412}{429}\) cun.}
\Unit{shushu-020.7}{20.7}{術曰：以少廣求之，投胎術{\zhsmall 按即益積之名}入之。斜自乘，倍之，為實；倍斜，為益方；以半寸為從隅。開投胎平方，得徑，又為方面。以隅併之，共為方斜。}{Method: Seek it by small width, entering it by the entering-the-womb method. [Siku editors: This is simply a name for augmenting the area.] Square the oblique distance and double it as the dividend. Double the oblique distance as the augmenting linear coefficient. Take \(\tfrac{1}{2}\) cun as the appended corner coefficient. Extract the entering-the-womb square root to get the diameter, which is also the side of the square. Add the corner coefficient to it, and together they make the diagonal of the square.}
\Unit{shushu-020.8}{20.8}{草曰：以斜七十六寸自乘，得五千七百七十六；倍之，得一萬一千五百五十二寸，為實。倍斜七十六寸，得一百五十二，為益方{\zhsmall 按有長方積，先求長，其長濶較名益方}。以半寸為從隅，開平方。置實一萬一千五百五十二於上，益方一百五十二於中，從隅五分於下。於下起歩，約得百。}{Working: Square the oblique gap, 76 cun, to get 5,776. Double it to get 11,552 cun for the dividend. Double the oblique gap, 76 cun, to get 152 for the augmenting linear coefficient [Siku editors: When the area of a rectangle is given and the length is to be found first, the difference between its length and width is called the augmenting linear coefficient]. Take \(\tfrac{1}{2}\) cun for the appended corner coefficient and extract the square root. Set out the dividend, 11,552, at the top, the augmenting linear coefficient, 152, in the middle, and the appended corner coefficient, 5 fen, at the bottom. Start stepping at the bottom and estimate the place as 100.}
\UnitHead{shushu-020.9}{20.9}{古池圖}{Diagram of the Old Pool}
\Diagram{\begin{tikzpicture}[x=46mm,y=46mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.5}{6.5}\selectfont}]
\draw[line width=.5pt] (-1,0) -- (-1,-1) -- (0,-1);
\draw[line width=.5pt] (-1,0) arc [start angle=180,end angle=270,radius=1];
\draw[line width=.3pt] (-1,-1) -- (-0.7071,-0.7071);
\node[rotate=-45] at (-0.6979,-0.7573) {方};
\node[rotate=-45] at (-0.7455,-0.8049) {隅};
\node[rotate=-45] at (-0.7931,-0.8525) {斜};
\node[rotate=-45] at (-0.8407,-0.9001) {至};
\node[rotate=-45] at (-0.8883,-0.9477) {圓};
\node[rotate=-45] at (-0.7573,-0.6979) {邊};
\node[rotate=-45] at (-0.8049,-0.7455) {七};
\node[rotate=-45] at (-0.8525,-0.7931) {尺};
\node[rotate=-45] at (-0.9001,-0.8407) {六};
\node[rotate=-45] at (-0.9477,-0.8883) {寸};
\end{tikzpicture}}{The corner of the square between its sides and the round pool. Along the oblique line: ``from the corner of the square obliquely to the edge of the circle, 7 chi 6 cun''.}
\Unit{shushu-020.10}{20.10}{乃於實上商置三百寸。方再進，為一萬五千二百{\zhsmall 按再進者，以百乘之也}；隅五進為五千{\zhsmall 按隅五分以百再乗得五千}。以商隅相生，得一萬五千，為正方，以消益方一萬五千二百，其益方餘二百；以與商相生，得六百，投入實，得一萬二千一百五十二。又商隅相生，又得正方一萬五千，内消負方二百訖，餘一萬四千八百，為從方{\zhsmall 按倍正方減益方之數}。一退，為一千四百八十；以隅再退，為五十。}{Now set out 300 cun as the quotient above the dividend. Advance the linear coefficient by 2 places to 15,200 [Siku editors: Advancing by 2 places means multiplying by 100]; advance the 5 of the corner coefficient to 5,000 [Siku editors: Multiply the corner coefficient of 5 fen by 100 twice to get 5,000]. Multiply the quotient and the corner coefficient to get 15,000 for the positive linear coefficient. Cancel it against the augmenting linear coefficient, 15,200, leaving 200 of the augmenting linear coefficient. Multiply this by the quotient to get 600 and put it into the dividend to get 12,152. Multiply the quotient and the corner coefficient again to get 15,000 again for the positive linear coefficient. Cancel the negative linear coefficient of 200 within it, leaving 14,800 for the appended linear coefficient [Siku editors: This is twice the positive linear coefficient minus the augmenting linear coefficient]. Move it back 1 place to get 1,480. Move the corner coefficient back 2 places to get 50.}
\Unit{shushu-020.11}{20.11}{乃于上商之次續商置六十寸，與隅相生，増入正方，得一千七百八十。乃命續商除實，訖，實餘一千四百七十四。次以商生隅，増又正方，為二千八十。方一退，為二百八；隅再退，為五分。乃於續商之次又商置六寸，與隅相生，増入正方，為二百一十一。乃命商除實，訖，實不盡二百六寸，不開，為分子。}{Now set out 60 cun as the continued quotient next to the quotient above. Multiply it by the corner coefficient and add the result into the positive linear coefficient to get 1,780. Now use the continued quotient to subtract from the dividend. That leaves 1,474 {\zhsmall [this edition: 1,472]} of the dividend. Next multiply the corner coefficient by the quotient and add the result into the positive linear coefficient again to make 2,080. Move the linear coefficient back 1 place to get 208 and the corner coefficient back 2 places to get 5 fen. Next to the continued quotient set out another quotient of 6 cun. Multiply it by the corner coefficient and add the result into the positive linear coefficient to get 211. Now use the quotient to subtract from the dividend. When that is done, the dividend has a remainder of 206 cun. Do not extract further; take this for the numerator.}
\Unit{shushu-020.12}{20.12}{乃以商生隅，増入正方，又併隅，共得二百一十四寸五分，為分母。以分母分子求等，得五分，為等數。皆以五分約其分母分子之數，為四百二十九分寸之四百一千二。通命之，得池圓徑及方面皆三丈六尺六寸四百二十九分寸之四百一十二。又倍隅斜七尺六十，得一丈五尺二寸，併徑三丈六尺六寸，共得五丈一尺八寸四百二十九分寸之四百一十二，為方斜。}{Now multiply the corner coefficient by the quotient and add the result into the positive linear coefficient. Add the corner coefficient too, for a total of 214 cun 5 fen for the denominator. Seek the common measure of the denominator and numerator. Take the 5 fen this gives as the common measure. Reduce both the denominator and the numerator by 5 fen, giving 400 and 1,000 and 2 in 429ths {\zhsmall [this edition: \(\tfrac{412}{429}\)]} of a cun. State the whole and fractional parts together: the diameter of the pool and the side of the square both come to 3 zhang 6 chi \(6\tfrac{412}{429}\) cun. Then double the oblique corner gap, 7 chi 60 {\zhsmall [this edition: 7 chi 6 cun]}, to get 1 zhang 5 chi 2 cun. Add this to the diameter, 3 zhang 6 chi 6 cun, for a total of 5 zhang 1 chi \(8\tfrac{412}{429}\) cun for the diagonal of the square.}
\Unit{shushu-020.13}{20.13}{按：此術以立天元一法明之。法：立天元一為池徑，即方邊；自之，得一平方，為方冪；倍之，得二平方，為斜冪，寄左。次倍斜至歩，加天元一，得一百五十二寸多一元，為方斜；自之，得二萬三千一百零四寸多三百零四元多一平方，亦為斜冪。與左相消，兩邊各減一平方，得二萬三千一百零四寸多三百零四元與一平方等。寸數為實，元數為較。}{[Siku editors: This method becomes clear if we set up the celestial element. Method: Set up the celestial element as the diameter of the pool, which is the side of the square. Square it to get 1 square for the area of the square. Double it to get 2 squares for the square of the diagonal and set this aside on the left. Next double the distance along the oblique and add 1 celestial element. This gives 152 cun plus 1 yuan for the diagonal of the square. Square this to get 23,104 cun plus 304 yuan plus 1 square, also the square of the diagonal. Cancel this against the expression on the left, subtracting 1 square from each side. This makes 23,104 cun plus 304 yuan equal to 1 square. Take the number of cun for the dividend and the number of yuan for the difference.]}
\Unit{shushu-020.14}{20.14}{或兩邊各半之，得一萬一千五百五十二寸多一百五十二元多半平方與一平方等，寸數為實，元數、半方數共為較。術中所用，葢次數也，然不如前數之便。至開方法，即有長方積、有長濶較、帶縱先求長之法也。}{[Siku editors: Or halve each side instead, and 11,552 cun plus 152 yuan plus \(\tfrac{1}{2}\) square equals 1 square. The number of cun is the dividend, and the yuan and half-square terms together are the difference. The method seems to use this second set of numbers, but it is less convenient than the first. As for the root extraction, given the area of a rectangle and the difference between its length and width, it is just the method of carrying the extra length along and finding the length first.]}
\Problem{20}{Finding the Area of a Pointed Field}
\UnitHead{shushu-020.15}{20.15}{尖田求積}{Finding the Area of a Pointed Field}
\Unit{shushu-020.16}{20.16}{問：有兩尖田一叚，其尖長不等，兩大斜三十九歩，兩小斜二十五歩，中廣三十歩，欲知其積幾何？荅曰：田積八百四十歩。}{Question: There is a double-pointed field whose points are unequal in length. The 2 longer oblique sides are 39 bu each, the 2 shorter oblique sides are 25 bu each, and the breadth across the middle is 30 bu. One wishes to know how much area it has. Answer: The area of the field is 840 bu.}
\Unit{shushu-020.17}{20.17}{術曰：以少廣求之，翻法入之。置半廣自乘，為半冪；與小斜冪相減，相乘，為小率。以半冪與大斜冪相減，相乘，為大率。以二率相減，餘自乘，為實。併二率，倍之，為從上亷。以一為益隅，開翻法三乘方，得積{\zhsmall 一位開盡者，不用翻法}。尖田圖}{Method: Seek it by Small Width, entering it by the reversal method. Set out half the breadth and square it for the half-breadth square. Subtract this from the square of the shorter oblique side and multiply the difference by the half-breadth square for the smaller rate. Subtract the half-breadth square from the square of the longer oblique side and multiply the difference by the half-breadth square for the larger rate. Subtract one rate from the other and square the remainder for the dividend. Add the 2 rates and double the sum for the appended upper edge coefficient. Take 1 as the augmenting corner coefficient and extract the root of the third-multiplication power by the reversal method to get the area (if the extraction comes out exactly in 1 place, do not use the reversal method). Diagram of the pointed field.}
\Diagram{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,36) -- (15,0) -- (0,-20) -- (-15,0) -- cycle;
\draw[line width=.3pt] (-15,0) -- (15,0);
\node[rotate=22.6199] at (4.5692,32.8338) {大};
\node[rotate=22.6199] at (6.7592,27.5778) {斜};
\node[rotate=22.6199] at (8.9492,22.3218) {三};
\node[rotate=22.6199] at (11.1392,17.0658) {十};
\node[rotate=22.6199] at (13.3292,11.8098) {九};
\node[rotate=22.6199] at (15.5192,6.5538) {歩};
\node[rotate=-22.6199] at (-4.5692,32.8338) {大};
\node[rotate=-22.6199] at (-6.7592,27.5778) {斜};
\node[rotate=-22.6199] at (-8.9492,22.3218) {三};
\node[rotate=-22.6199] at (-11.1392,17.0658) {十};
\node[rotate=-22.6199] at (-13.3292,11.8098) {九};
\node[rotate=-22.6199] at (-15.5192,6.5538) {歩};
\node[rotate=-36.8699] at (15.6,-4.2) {小};
\node[rotate=-36.8699] at (13.32,-7.24) {斜};
\node[rotate=-36.8699] at (11.04,-10.28) {二};
\node[rotate=-36.8699] at (8.76,-13.32) {十};
\node[rotate=-36.8699] at (6.48,-16.36) {五};
\node[rotate=-36.8699] at (4.2,-19.4) {歩};
\node[rotate=36.8699] at (-15.6,-4.2) {小};
\node[rotate=36.8699] at (-13.32,-7.24) {斜};
\node[rotate=36.8699] at (-11.04,-10.28) {二};
\node[rotate=36.8699] at (-8.76,-13.32) {十};
\node[rotate=36.8699] at (-6.48,-16.36) {五};
\node[rotate=36.8699] at (-4.2,-19.4) {歩};
\node at (10,2.6) {中};
\node at (5,2.6) {元};
\node at (0,2.6) {三};
\node at (-5,2.6) {十};
\node at (-10,2.6) {歩};
\end{tikzpicture}}{The double-pointed field, two isosceles triangles on one base: ``longer oblique side 39 bu'' twice, ``shorter oblique side 25 bu'' twice, in the middle ``middle breadth 30 bu'' (the print has 中元 for \mbox{中廣).}}
\Unit{shushu-020.18}{20.18}{草曰：置廣三十歩，以半之，得一十五；自乘，得二百二十五，為半冪。以小斜二十五歩自乘，得六百二十五，為小斜冪；與半冪相減，餘四百；與半冪二百二十五相乘，得九萬歩，為小率。置大斜三十九歩自乘，得一千五百二十一，為大斜冪；與半冪二百二十五相减，餘一千二百九十六；與半冪二百二十五相乘，得二十九萬一千六百，為大率。以小率九萬減大率，餘二十萬一千六百；自乘，得四百六億四千二百五十六萬，為實。以小率九萬併大率二十九萬一千六百，得三十八萬一千六百；倍之，得七十六萬三千二百，為從上亷{\zhsmall 按從上亷平方和數也}。}{Working: Set out the breadth of 30 bu and halve it to get 15. Square this to get 225 for the half-breadth square. Square the shorter oblique side of 25 bu to get 625 for the square of the shorter oblique side. Subtract the half-breadth square, leaving 400. Multiply it by the half-breadth square of 225 to get 90,000 bu for the smaller rate. Set out the longer oblique side of 39 bu and square it to get 1,521 for the square of the longer oblique side. Subtract the half-breadth square of 225, leaving 1,296. Multiply it by the half-breadth square of 225 to get 291,600 for the larger rate. Subtract the smaller rate of 90,000 from the larger rate, leaving 201,600. Square it to get 40,642,560,000 for the dividend. Add the smaller rate of 90,000 to the larger rate of 291,600 to get 381,600. Double it to get 763,200 for the appended upper edge coefficient [Siku editors: The appended upper edge coefficient is the sum of the squares].}
\Unit{shushu-020.19}{20.19}{以一為益隅，開玲瓏翻法三乘方。歩法：乃以從亷超一位，益隅超三位，約商得十；今再超進，乃商置百。其從上亷為七十六億三千二百萬，其益隅為一億。約實，置商八百，為定商。以商生益隅，得八億，為益下亷；又以商生下亷，得六十四億，為益上亷；與從上亷七十六億三千二百萬相消，從上亷餘十二億三千二百萬；又與商相生，得九十八億五千六百萬，為從方；又與商相生，得七百八十八億四千八百萬，為正積；與元實四百六億四千二百五十六萬相消，正積餘三百八十二億五百四十四萬，為正實。}{Take 1 as the augmenting corner coefficient and use openwork root extraction of the third-multiplication power by the reversal method. Stepping rule: Skip 1 place with the appended edge coefficient and 3 places with the augmenting corner coefficient, giving an estimated quotient of 10. Now skip forward again and set out 100 as the quotient. The appended upper edge coefficient is then 7,632,000,000 and the augmenting corner coefficient is 100,000,000. Estimate from the dividend and set out 800 as the definite quotient. Multiply the augmenting corner coefficient by the quotient to get 800,000,000 for the augmenting lower edge coefficient. Multiply the lower edge coefficient by the quotient to get 6,400,000,000 for the augmenting upper edge coefficient. Cancel this against the appended upper edge coefficient of 7,632,000,000, leaving 1,232,000,000 of the appended upper edge coefficient. Multiply this in turn by the quotient to get 9,856,000,000 for the appended linear coefficient. Multiply by the quotient once more to get 78,848,000,000 for the positive product. Cancel this against the original dividend of 40,642,560,000. The positive product leaves 38,205,440,000 for the positive dividend.}
\Unit{shushu-020.20}{20.20}{又以益隅一億與商相生，得八億，増入益下亷，為一十六億；又以益下亷與商相生，得一百二十八億，為益上亷；乃以益上亷與從上亷一十二億三千二百萬相消，餘一百一十五億六千八百萬，為益上亷；又與商相生，得九百二十五億四千四百萬，為益方；與從方九十八億五千六百萬相消，益餘八百二十六億八千八百萬，為益方。又以商生益隅一億，得八億，増入益下亷，得二十四億；又以商相生，得一百九十二億，入益上亷，得三百七億六千八百萬，為益上亷。又以商生益隅一億，得八億，入益下亷，得三十二億，畢。}{Again multiply the augmenting corner coefficient of 100,000,000 by the quotient to get 800,000,000. Add this into the augmenting lower edge coefficient to make 1,600,000,000. Multiply the augmenting lower edge coefficient by the quotient to get 12,800,000,000 for the augmenting upper edge coefficient. Now cancel this against the appended upper edge coefficient of 1,232,000,000, leaving 11,568,000,000 for the augmenting upper edge coefficient. Multiply that by the quotient to get 92,544,000,000 for the augmenting linear coefficient. Cancel this against the appended linear coefficient of 9,856,000,000. The augmenting remainder of 82,688,000,000 is the augmenting linear coefficient. Again multiply the augmenting corner coefficient of 100,000,000 by the quotient to get 800,000,000 and add it into the augmenting lower edge coefficient to get 2,400,000,000. Multiply this in turn by the quotient to get 19,200,000,000 and enter it into the augmenting upper edge coefficient to get 30,768,000,000 for the augmenting upper edge coefficient. Again multiply the augmenting corner coefficient of 100,000,000 by the quotient to get 800,000,000 and enter it into the augmenting lower edge coefficient to get 3,200,000,000. That completes it.}
\Unit{shushu-020.21}{20.21}{其益方一退，為八十二億六千八百八十萬；益上亷再退，得三億七百六十八萬；益十亷三退，得三百二十萬；益隅四退，為一萬，畢。乃約正實，續置置四十歩，與益隅一萬相生，得四萬，入益下亷，為三百二十四萬；又與商相生，得一千二百九十六萬，入益上亷内，為三億二千六十四萬；又與商相生，得一十二億八千二百五十六萬，入從方内，為九十五億五千一百三十六萬。乃命上續商四十除實，適盡。所得八百四十歩，為田積。今列求率開方圖於後。}{Move the augmenting linear coefficient back 1 place to make 8,268,800,000; move the augmenting upper edge coefficient back 2 places to get 307,680,000; move the augmenting tenth edge coefficient {\zhsmall [this edition: \mbox{下,} lower]} back 3 places to get 3,200,000; and move the augmenting corner coefficient back 4 places to make 10,000. That completes it. Then estimate from the positive dividend and set out 40 bu in continuation. Multiply it by the augmenting corner coefficient of 10,000 to get 40,000 and enter it into the augmenting lower edge coefficient to make 3,240,000. Multiply this by the quotient to get 12,960,000 and enter it into the augmenting upper edge coefficient to make 320,640,000. Multiply this by the quotient to get 1,282,560,000 and enter it into the appended linear coefficient {\zhsmall [this edition: \mbox{益,} augmenting]} to make 9,551,360,000. Now apply the continued quotient of 40 at the top to subtract from the dividend. It comes out exactly. The resulting 840 bu is the area of the field. I now set out below the diagrams for finding the rates and extracting the root.}
\Unit{shushu-020.22}{20.22}{按：此術以立天元一法明之。法：立天元一為尖積，即大小兩三角積和；自之，得一平方，為和自乘。以半廣冪減大斜冪，與餘積相乘，得二十九萬一千六百歩，為大三角積自乘；以坐廣冪減小斜冪，與餘數相乘，得九萬歩，為小三角積自乘。二自乘數併而倍之，内減去和自乘，得七十六萬三千二百歩少一平方，為較自乘；與和自乘再相乘，得七十六萬三千二百平方少一三乘方，寄左。次以大小兩三角積相減，餘二十萬零一千六百歩，為和較相乘數；自之，得四百零六億四千二百五十六萬歩，與左相等。則後歩數為實，前平方數為從上亷，三乘方數即益隅，與草中所取之數悉合。}{[Siku editors: The method of setting up the celestial element explains this procedure. Method: Set up the celestial element as the area of the pointed field, that is, the sum of the areas of the larger and smaller triangles. Square it to get 1 square, the sum multiplied by itself. Subtract the square of the half-breadth from the square of the longer oblique side and multiply the remaining area by the square of the half-breadth to get 291,600 bu, the area of the larger triangle multiplied by itself. Subtract the square of the base breadth {\zhsmall [this edition: \mbox{半,} half]} from the square of the shorter oblique side and multiply the remaining number by the square just subtracted to get 90,000 bu, the area of the smaller triangle multiplied by itself. Add the 2 squared numbers and double the sum. Subtract the square of the sum from this to get 763,200 bu less 1 square, the square of the difference. Multiply this in turn by the square of the sum to get 763,200 squares less 1 third-multiplication power, and set it aside on the left. Next subtract the area of the smaller triangle from that of the larger {\zhsmall [this edition: their squares]}. The remainder, 201,600 bu, is the sum multiplied by the difference. Square it to get 40,642,560,000 bu, equal to what is on the left. So the latter number in bu is the dividend, the earlier number of squares is the appended upper edge coefficient, and the number of third-multiplication powers is the augmenting corner coefficient. They all agree with the numbers taken in the working.]}
\Unit{shushu-020.23}{20.23}{又按：此苦以小率九萬歩開平方，得三百歩，即小三角積；以大率二十九萬一千六百歩開平方，得五百四十歩，即大三角積；併之，得八百四十歩，即尖積。其法甚易，然必如此費算者，殆欲用立天元一法，不求分積，即得所問之總積也。}{[Siku editors: Go to the trouble here of extracting the square root of the smaller rate of 90,000 bu, and you get 300 bu, which is the area of the smaller triangle. Extract the square root of the larger rate of 291,600 bu, and you get 540 bu, which is the area of the larger triangle. Add them to get 840 bu, which is the area of the pointed field. This method is very easy. But if he insists on doing so much reckoning, it is probably because he wants to use the method of setting up the celestial element and get the total area asked for without finding the separate areas.]}
\Board{求率圖\quad\emph{Diagram for finding the rates}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&\kern4pt\BoardZh{廣歩 半之}&30&&\kern4pt\BoardEn{breadth, bu; halve it}\cr
\RodInt{15}&&\kern4pt\BoardZh{半廣}&15&&\kern4pt\BoardEn{half the breadth}\cr
\RodInt{5}&&\kern4pt\BoardZh{自乘}&5&&\kern4pt\BoardEn{multiply by itself}\cr
\RodInt{225}&&\kern4pt\BoardZh{半冪}&225&&\kern4pt\BoardEn{square of half the breadth}\cr
\RodInt{25}&&\kern4pt\BoardZh{小斜}&25&&\kern4pt\BoardEn{shorter oblique side}\cr
\RodInt{25}&&\kern4pt\BoardZh{自乘}&25&&\kern4pt\BoardEn{multiply by itself}\cr
\RodInt{625}&&\kern4pt\BoardZh{小斜冪}&625&&\kern4pt\BoardEn{square of the shorter oblique side}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{225}&&\kern4pt\BoardZh{半冪}&225&&\kern4pt\BoardEn{square of half the breadth}\cr
\RodInt{625}&&\kern4pt\BoardZh{小斜冪 相減}&625&&\kern4pt\BoardEn{square of the shorter oblique side; subtract}\cr
\RodInt{225}&&&225&&\cr
\RodInt{400}&&\kern4pt\BoardZh{相乘}&400&&\kern4pt\BoardEn{multiply together}\cr
\RodInt{90000}&&\kern4pt\BoardZh{小率}&90,000&&\kern4pt\BoardEn{smaller rate}\cr
\RodInt{39}&&\kern4pt\BoardZh{大斜}&39&&\kern4pt\BoardEn{longer oblique side}\cr
\RodInt{39}&&\kern4pt\BoardZh{自乘}&39&&\kern4pt\BoardEn{multiply by itself}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1521}&&\kern4pt\BoardZh{大斜冪}&1,521&&\kern4pt\BoardEn{square of the longer oblique side}\cr
\RodInt{225}&&\kern4pt\BoardZh{半冪 相減}&225&&\kern4pt\BoardEn{square of half the breadth; subtract}\cr
\RodInt{1256}&&\kern4pt\BoardZh{餘}&1,256&&\kern4pt\BoardEn{remainder}\cr
\RodInt{125}&&\kern4pt\BoardZh{半冪 相乘}&125&&\kern4pt\BoardEn{square of half the breadth; multiply}\cr
\RodInt{291600}&&\kern4pt\BoardZh{大率}&291,600&&\kern4pt\BoardEn{larger rate}\cr
\RodInt{291600}&&\kern4pt\BoardZh{大率}&291,600&&\kern4pt\BoardEn{larger rate}\cr
\RodInt{90000}&&\kern4pt\BoardZh{小率 相減}&90,000&&\kern4pt\BoardEn{smaller rate; subtract}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{201600}&&\kern4pt\BoardZh{餘}&201,600&&\kern4pt\BoardEn{remainder}\cr
\RodInt{20160}&&\kern4pt\BoardZh{餘 自乘為實}&20,160&&\kern4pt\BoardEn{remainder; its square is the dividend}\cr
\RodInt{40642560000}&&\kern4pt\BoardZh{實}&40,642,560,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{291600}&&\kern4pt\BoardZh{大率 相併}&291,600&&\kern4pt\BoardEn{larger rate; add}\cr
\RodInt{90000}&&\kern4pt\BoardZh{小率}&90,000&&\kern4pt\BoardEn{smaller rate}\cr
\RodInt{382600}&&\kern4pt\BoardZh{得 倍之為從上亷}&382,600&&\kern4pt\BoardEn{found; doubled, it is the appended upper edge coefficient}\cr
\RodInt{2}&&\kern4pt\BoardZh{倍數}&2&&\kern4pt\BoardEn{doubling number}\cr
\RodInt{763200}&&\kern4pt\BoardZh{從上亷}&763,200&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{}}%
}{{[this edition: frame 1, row 3: the calculation gives 15; frame 3, row 3: 1,296; row 4: 225; frame 4, row 6: 381,600]}}
\UnitHead{shushu-020.24}{20.24}{正負開三乘方圖}{Diagram for Root Extraction of the Third-Multiplication Power with Positive and Negative Numbers}
\Unit{shushu-020.25}{20.25}{術曰：商常為正，實常為負，從常為正，益常為負。}{Method: The quotient is always positive, the dividend always negative, the appended terms always positive, and the augmenting terms always negative.}
\UnitTag{shushu-020.26}{20.26}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&\kern4pt\BoardZh{商}&0&&\kern4pt\BoardEn{quotient}\cr
\RodInt{40642560000}&&\kern4pt\BoardZh{實}&40,642,560,000&&\kern4pt\BoardEn{dividend}\cr
\multispan3\BoardStrut\hfil\BoardZh{虛方}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{empty linear coefficient}\hfil\cr
\RodInt{763200}&&\kern4pt\BoardZh{從上亷}&763,200&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{0}&&\kern4pt\BoardZh{虛下亷}&0&&\kern4pt\BoardEn{empty lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}上亷超一位，益隅超三位，商數進一位。}\par The upper edge coefficient skips 1 place, the augmenting corner coefficient skips 3 places, and the quotient advances 1 place.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&\kern4pt\BoardZh{商}&0&&\kern4pt\BoardEn{quotient}\cr
\RodInt{40642560000}&&\kern4pt\BoardZh{實}&40,642,560,000&&\kern4pt\BoardEn{dividend}\cr
&&&&&\cr
\RodInt{763200}&&\kern4pt\BoardZh{上亷}&763,200&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{0}&&\kern4pt\BoardZh{下亷}&0&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}上亷再超一位，益隅再超三位，商數再進一位。}\par The upper edge coefficient skips 1 place again, the augmenting corner coefficient 3 places again, and the quotient advances 1 place again.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&&800&&\cr
\RodInt{40642560000}&&\kern4pt\BoardZh{實}&40,642,560,000&&\kern4pt\BoardEn{dividend}\cr
&&&&&\cr
\RodInt{763200}&&\kern4pt\BoardZh{上亷}&763,200&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{0}&&\kern4pt\BoardZh{下亷}&0&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}上商八百為定。以商生隅，入益下亷。}\par The quotient is settled at 800. Multiply the corner coefficient by the quotient and add it into the augmenting lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&&800&&\cr
\RodInt{4642560000}&&\kern4pt\BoardZh{實}&4,642,560,000&&\kern4pt\BoardEn{dividend}\cr
\multispan3\BoardStrut\hfil\BoardZh{方}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{linear coefficient}\hfil\cr
\RodInt{763200}&&\kern4pt\BoardZh{從上亷}&763,200&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{640000}&&&640,000&&\cr
\RodInt{800}&&\kern4pt\BoardZh{益下亷}&800&&\kern4pt\BoardEn{augmenting lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生下亷，消從上亷。}\par Multiply the lower edge coefficient by the quotient and cancel it against the appended upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&&800&&\cr
\RodInt{30642560000}&&\kern4pt\BoardZh{實}&30,642,560,000&&\kern4pt\BoardEn{dividend}\cr
&&&&&\cr
\RodInt{123200}&&\kern4pt\BoardZh{上亷}&123,200&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{800}&&\kern4pt\BoardZh{下亷}&800&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生上亷，入方。}\par Multiply the upper edge coefficient by the quotient and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&&800&&\cr
\RodInt{40642560000}&&\kern4pt\BoardZh{實}&40,642,560,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{58560000}&&\kern4pt\BoardZh{方}&58,560,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{123200}&&\kern4pt\BoardZh{上亷}&123,200&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{800}&&\kern4pt\BoardZh{下亷}&800&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生方，得正積，乃與實相減。}\par Multiply the linear coefficient by the quotient to get the positive product. Subtract this and the dividend from one another.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{40642560000}&&&40,642,560,000&&\cr
\RodInt{78848000000}&&\kern4pt\BoardZh{正積}&78,848,000,000&&\kern4pt\BoardEn{positive product}\cr
\RodInt{98560000}&&\kern4pt\BoardZh{方}&98,560,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{123200}&&\kern4pt\BoardZh{上亷}&123,200&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{800}&&\kern4pt\BoardZh{下亷}&800&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以負實消正積，其積乃有餘，為正實，謂之換骨。}\par Cancel the negative dividend against the positive product. Some of the product is left over, and this is the positive dividend. It is called changing the bones.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{58560000}&&\kern4pt\BoardZh{方}&58,560,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{123200}&&&123,200&&\cr
\RodInt{800}&&\kern4pt\BoardZh{下亷}&800&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生隅，入下亷。一變。}\par Multiply the corner coefficient by the quotient and add it into the lower edge coefficient. First change.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{35205440000}&&\kern4pt\BoardZh{實}&35,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{98560000}&&\kern4pt\BoardZh{方}&98,560,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{123200}&&&123,200&&\cr
\RodInt{1600}&&\kern4pt\BoardZh{下亷}&1,600&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生下亷，入上亷内相消。}\par Multiply the lower edge coefficient by the quotient and cancel it within the upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{9856}&&\kern4pt\BoardZh{方}&9,856&&\kern4pt\BoardEn{linear coefficient}\cr
\multispan3\BoardStrut\hfil\BoardZh{正上亷}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{positive upper edge coefficient}\hfil\cr
\RodInt{1280000}&&\kern4pt\BoardZh{上亷 負}&1,280,000&&\kern4pt\BoardEn{upper edge coefficient, negative}\cr
\RodInt{1600}&&\kern4pt\BoardZh{下亷}&1,600&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以正負上亷相消。}\par Cancel the positive and negative upper edge coefficients against each other.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{98510000}&&&98,510,000&&\cr
\RodInt{1156800}&&\kern4pt\BoardZh{上亷}&1,156,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{1600}&&\kern4pt\BoardZh{下亷}&1,600&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生上亷，入方内相消。}\par Multiply the upper edge coefficient by the quotient and cancel it within the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{98560000}&&\kern4pt\BoardZh{正方}&98,560,000&&\kern4pt\BoardEn{positive linear coefficient}\cr
\RodInt{925440000}&&\kern4pt\BoardZh{圓方}&925,440,000&&\kern4pt\BoardEn{negative linear coefficient}\cr
\RodInt{1156800}&&\kern4pt\BoardZh{上亷}&1,156,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{1600}&&\kern4pt\BoardZh{下亷}&1,600&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以正負方相消。}\par Cancel the positive and negative linear coefficients against each other.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{826880000}&&\kern4pt\BoardZh{方}&826,880,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{156800}&&\kern4pt\BoardZh{上亷}&156,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{1600}&&\kern4pt\BoardZh{下亷}&1,600&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生隅，入下亷。二變。}\par Multiply the corner coefficient by the quotient and add it into the lower edge coefficient. Second change.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{826880000}&&\kern4pt\BoardZh{方}&826,880,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1156800}&&\kern4pt\BoardZh{上亷}&1,156,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2400}&&\kern4pt\BoardZh{下亷}&2,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以商生下亷，入上亷。}\par Multiply the lower edge coefficient by the quotient and add it into the upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{826880000}&&\kern4pt\BoardZh{方}&826,880,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{3076800}&&\kern4pt\BoardZh{上亷}&3,076,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2400}&&\kern4pt\BoardZh{下亷}&2,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以商生隅，入下亷。三變。}\par Multiply the corner coefficient by the quotient and add it into the lower edge coefficient. Third change.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&\kern4pt\BoardZh{商}&840&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{826880000}&&\kern4pt\BoardZh{方}&826,880,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{3066800}&&\kern4pt\BoardZh{上亷}&3,066,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{3200}&&\kern4pt\BoardZh{下亷}&3,200&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}方一退，上亷二退，下亷三退，隅四退。商續置。四變止。}\par The linear coefficient moves back 1 place, the upper edge 2, the lower edge 3, and the corner 4. Continue the quotient. The fourth change ends here.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&\kern4pt\BoardZh{續商}&840&&\kern4pt\BoardEn{continued quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{826880000}&&\kern4pt\BoardZh{方}&826,880,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{3076800}&&\kern4pt\BoardZh{上亷}&3,076,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{32000}&&\kern4pt\BoardZh{下亷}&32,000&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}以方約實，績商置四十。生隅，入下亷内。}\par Estimate from the linear coefficient and the dividend, and set out 40 as the continued quotient. Multiply the corner coefficient by it and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&\kern4pt\BoardZh{商}&840&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&&38,205,440,000&&\cr
\RodInt{826880000}&&\kern4pt\BoardZh{實}&826,880,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{3076800}&&\kern4pt\BoardZh{上亷}&3,076,800&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{32400}&&\kern4pt\BoardZh{下亷}&32,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以商生下亷，入上亷内。}\par Multiply the lower edge coefficient by the quotient and add it into the upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&\kern4pt\BoardZh{商}&840&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440000}&&\kern4pt\BoardZh{實}&38,205,440,000&&\kern4pt\BoardEn{dividend}\cr
\RodInt{826880000}&&\kern4pt\BoardZh{方}&826,880,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{3206400}&&\kern4pt\BoardZh{上亷}&3,206,400&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{32400}&&\kern4pt\BoardZh{下亷}&32,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以商生上亷，入方内。}\par Multiply the upper edge coefficient by the quotient and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&\kern4pt\BoardZh{商}&840&&\kern4pt\BoardEn{quotient}\cr
\RodInt{38205440}&&\kern4pt\BoardZh{實}&38,205,440&&\kern4pt\BoardEn{dividend}\cr
\RodInt{955136000}&&\kern4pt\BoardZh{方}&955,136,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{3206400}&&\kern4pt\BoardZh{上亷}&3,206,400&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{32400}&&\kern4pt\BoardZh{下亷}&32,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以續商四十命方法除實，適盡。}\par Apply the continued quotient, 40, to the linear coefficient and subtract from the dividend. It comes out exactly.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&\kern4pt\BoardZh{商}&840&&\kern4pt\BoardEn{quotient}\cr
\RodInt{0}&&\kern4pt\BoardZh{實空}&0&&\kern4pt\BoardEn{dividend empty}\cr
\RodInt{955136000}&&\kern4pt\BoardZh{方}&955,136,000&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{3206400}&&\kern4pt\BoardZh{上亷}&3,206,400&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{32400}&&\kern4pt\BoardZh{下亷}&32,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}所得商數八百四十歩，是為田積。}\par The quotient found, 840 bu, is the area of the field.}}%
}{The root of \(-x^{4} + 763{,}200 x^{2} - 40{,}642{,}560{,}000 = 0\). After the first digit, 800, the dividend changes its sign. {[this edition: frame 5, row 2: the calculation gives 40,642,560,000; frames 6, 8 and 11, row 3: 98,560,000; frame 9, row 2: 38,205,440,000; frame 13, row 4: 1,156,800; frame 16, row 4: 3,076,800; 圓方 in frame 12 is a slip for 負方, 績商 in frame 17 for 續商, 實 in row 3 of frame 18 for 方]}}
\Unit{shushu-020.27}{20.27}{已上係開三乘方翻法圖，後篇效此。}{The diagram above is for extracting the root of the third-multiplication power by the reversal method. Follow it in the sections that come after.}
\Problem{21}{Finding the Area from Three Oblique Sides}
\UnitHead{shushu-020.28}{20.28}{三斜求積}{Finding the Area from Three Oblique Sides}
\Unit{shushu-021.1}{21.1}{問沙田一叚有三斜，其小斜一十三里，中斜一十四里，大斜一十五里，里法三百歩，欲知為田幾何？荅曰：田積三百一十五頃。}{Question: A plot of sandy farmland has 3 oblique sides. The shortest oblique side is 13 li, the middle oblique side is 14 li, and the longest oblique side is 15 li. The li conversion factor is 300 bu. One wishes to know how much land this makes. Answer: The area of the field is 315 qing.}
\Unit{shushu-021.2}{21.2}{術曰：以少廣求之。以小斜冪併大斜冪，減中斜冪，餘半之，自乘于上；以小斜冪乘大斜冪，減上，餘四約之為實，一為從隅，開平方得積。}{Method: Seek it by Small Width. Add the square of the shortest oblique side to the square of the longest oblique side and subtract the square of the middle oblique side. Halve the remainder and square it at the top. Multiply the square of the shortest oblique side by the square of the longest oblique side and subtract what is at the top. Divide the remainder by 4 for the dividend, take 1 as the appended corner coefficient, and extract the square root to get the area.}
\Diagram{\begin{tikzpicture}[x=3.3mm,y=3.3mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,-15) -- (11.2,-6.6) -- cycle;
\node at (1,-1.8) {大};
\node at (1,-4.02) {斜};
\node at (1,-6.24) {一};
\node at (1,-8.46) {十};
\node at (1,-10.68) {五};
\node at (1,-12.9) {里};
\node[rotate=59.4898] at (2.0757,-0.0625) {小};
\node[rotate=59.4898] at (3.6885,-1.0129) {斜};
\node[rotate=59.4898] at (5.3013,-1.9633) {一};
\node[rotate=59.4898] at (6.9141,-2.9137) {十};
\node[rotate=59.4898] at (8.5269,-3.8641) {三};
\node[rotate=59.4898] at (10.1397,-4.8145) {里};
\node[rotate=-53.1301] at (10.232,-8.576) {中};
\node[rotate=-53.1301] at (8.6192,-9.7856) {斜};
\node[rotate=-53.1301] at (7.0064,-10.9952) {一};
\node[rotate=-53.1301] at (5.3936,-12.2048) {十};
\node[rotate=-53.1301] at (3.7808,-13.4144) {四};
\node[rotate=-53.1301] at (2.168,-14.624) {里};
\end{tikzpicture}}{The field with 3 oblique sides: ``longest oblique side 15 li'', ``shortest oblique side 13 li'', ``middle oblique side 14 li''.}
\Unit{shushu-021.3}{21.3}{草曰：以斜一十三里自乘，得一百六十九里，為小斜冪；以大斜一十五里自乘，得二百二十五里，為大斜冪；併小斜冪，得三百九十四里於上。以中斜一十四里自乘，得一百九十六里，為中斜冪；減上，餘一百九十八里；以半之，得九十九里；自乘，得九千八百一里於上。以小斜冪一百六十九乘大斜冪二百二十五，得三萬八千二十五；減上，餘二萬八千二百二十四；以四約之，得七千五十六里，為實。以為一隅，開平方。以隅超歩為一百，乃於實上商置八十，以商生隅，得八百，為從方；乃命上商除實，餘六百五十六。又以商生隅入方，得數退一位，為一百六十；隅退二位，為一。乃於實上續商四里，生隅入從方内，得一百六十四；乃命續商除實，適盡。所得八十四里為田積，其形長八十四，廣一里。以里法三百歩自乘，得九萬歩，乘八十四里，得七百五十六萬歩；以畝法二百四十除之，得三萬一千五百畆；又以頃法一百畆約之，得三百一十五頃。}{Working: Square the oblique side of 13 li to get 169 li for the square of the shortest oblique side. Square the longest oblique side of 15 li to get 225 li for the square of the longest oblique side. Add the square of the shortest oblique side to get 394 li at the top. Square the middle oblique side of 14 li to get 196 li for the square of the middle oblique side. Subtract it from what is at the top, leaving 198 li. Halve it to get 99 li and square it to get 9,801 li at the top. Multiply 169, the square of the shortest oblique side, by 225, the square of the longest oblique side, to get 38,025. Subtract what is at the top, leaving 28,224. Divide by 4 to get 7,056 li for the dividend. Take a corner coefficient of 1 and extract the square root. Skip places with the corner coefficient to make it 100, then set out 80 as the quotient above the dividend. Multiply the corner coefficient by the quotient to get 800 for the appended linear coefficient. Apply the quotient at the top to subtract from the dividend, leaving 656. Again multiply the corner coefficient by the quotient and add it into the linear coefficient. Move the result back 1 place to make 160, and move the corner coefficient back 2 places to make 1. Now set out 4 li above the dividend as the continued quotient. Multiply the corner coefficient by it and add the result into the appended linear coefficient to get 164. Apply the continued quotient to subtract from the dividend. It comes out exactly. The resulting 84 li is the area of the field. It has the shape of a field 84 long and 1 li broad. Square the li conversion factor of 300 bu to get 90,000 bu, and multiply by 84 li to get 7,560,000 bu. Divide by the mu conversion factor of 240 to get 31,500 mu, and then divide by the qing conversion factor of 100 mu to get 315 qing.}
\Unit{shushu-021.4}{21.4}{按：此術以立天元一法明之。法：立天元一為三角積，倍之，得二元；自之，得四平方，為中長冪乘底冪，以大斜為底，寄之。又以小斜冪與大斜冪相加，内減中斜冪，得一百九十八里；半之，得九十九里，為小分底與底相乘長冪；自之，得九千八百零一里，為小分底冪乘底冪之數。又以小斜冪、大斜冪相乘，得三萬八千零二十五里，為小分底冪乘底冪、中長冪乘底冪各一；内減小分底冪乘底冪之數，餘二萬八千二百二十四里，為中長冪乘底冪之數，與寄數等。兩邊各以四約之，得七千零五十六里，與一平方等。里數為實，方數即從隅也。從二題同此。}{[Siku editors: The method of setting up the celestial element explains this procedure. Method: Set up the celestial element as the area of the triangle. Double it to get 2 yuan and square that to get 4 squares. This is the square of the middle length times the square of the base, with the longest oblique side as the base. Set it aside. Again, add the square of the shortest oblique side to the square of the longest oblique side and subtract the square of the middle oblique side to get 198 li. Halve it to get 99 li, the rectangular area given by multiplying the shorter segment of the base by the base. Square it to get 9,801 li for the square of the shorter segment of the base times the square of the base. Now multiply the square of the shortest oblique side by the square of the longest oblique side to get 38,025 li. This contains 1 of each product: the square of the shorter segment of the base times the square of the base, and the square of the middle length times the square of the base. Subtract the product of the square of the shorter segment of the base and the square of the base, leaving 28,224 li for the product of the square of the middle length and the square of the base. This equals the number set aside. Divide each side by 4 to get 7,056 li equal to 1 square. The number in li is the dividend, and the number of squares is the appended corner coefficient. The same holds for the next 2 problems.]}
\Problem{22}{Finding the Area of an Oblique Marsh}
\UnitHead{shushu-021.5}{21.5}{斜蕩求積}{Finding the Area of an Oblique Marsh}
\Unit{shushu-021.6}{21.6}{問有蕩一所，正北濶一十七里，自南尖穿徑中長二十四里，東南斜二十里，東北斜一十五里，西斜二十六里，欲知畆積幾何？荅曰：蕩積一千九百一十一頃六十畆。}{Question: There is a marsh whose width due north is 17 li. From the southern point straight through, the middle length is 24 li. The southeastern oblique side is 20 li, the northeastern oblique side is 15 li, and the western oblique side is 26 li. One wishes to know how many mu of area it has. Answer: The area of the marsh is 1,911 qing and 60 mu.}
\Unit{shushu-021.7}{21.7}{術曰：以少廣求之。置中長乘北濶，半之，為寄。以中長冪減西斜冪，餘為實，以一為隅，開平方，得數減北濶，餘自乘，併中長冪，共為内率。以小斜冪併率，减中斜冪，餘半之，自乘於上；以小斜冪乘率，減上，餘四約之為實，以一為隅，開平方，得數加寄，共為蕩積。斜蕩圖}{Method: Seek it by Small Width. Set out the middle length, multiply it by the northern width, and set aside half the product. Subtract the square of the middle length from the square of the western oblique side. Take the remainder as the dividend and 1 as the corner coefficient, and extract the square root. Subtract the result from the northern width, square the remainder, and add it to the square of the middle length for the inner rate. Add the square of the shortest oblique side to the rate and subtract the square of the middle oblique side. Halve the remainder and square it at the top. Multiply the square of the shortest oblique side by the rate and subtract what is at the top. Divide the remainder by 4 for the dividend, take 1 as the corner coefficient, and extract the square root. Add the result to what was set aside for the whole area of the marsh. Diagram of the oblique marsh.}
\Diagram{\begin{tikzpicture}[x=2.1mm,y=2.1mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.6}{6.6}\selectfont}]
\draw[line width=.5pt] (0,24) -- (10,0) -- (-7,0) -- (-16,12) -- cycle;
\draw[line width=.3pt] (0,24) -- (0,0);
\node at (0,26) {南};
\node[rotate=22.6199] at (2.4769,22.2154) {西};
\node[rotate=22.6199] at (3.8436,18.9354) {大};
\node[rotate=22.6199] at (5.2103,15.6554) {斜};
\node[rotate=22.6199] at (6.5769,12.3754) {二};
\node[rotate=22.6199] at (7.9436,9.0954) {十};
\node[rotate=22.6199] at (9.3103,5.8154) {六};
\node[rotate=22.6199] at (10.6769,2.5354) {里};
\node at (-1.4,20.64) {中};
\node at (-1.4,17.472) {長};
\node at (-1.4,14.304) {二};
\node at (-1.4,11.136) {十};
\node at (-1.4,7.968) {四};
\node at (-1.4,4.8) {里};
\node at (9.3,-1.9) {北};
\node at (6.1,-1.9) {濶};
\node at (2.9,-1.9) {一};
\node at (-0.3,-1.9) {十};
\node at (-3.5,-1.9) {七};
\node at (-6.7,-1.9) {里};
\node[rotate=-53.1301] at (-2.56,24.08) {東};
\node[rotate=-53.1301] at (-4.7467,22.44) {南};
\node[rotate=-53.1301] at (-6.9333,20.8) {中};
\node[rotate=-53.1301] at (-9.12,19.16) {斜};
\node[rotate=-53.1301] at (-11.3067,17.52) {二};
\node[rotate=-53.1301] at (-13.4933,15.88) {十};
\node[rotate=-53.1301] at (-15.68,14.24) {里};
\node[rotate=36.8699] at (-16.74,10.32) {東};
\node[rotate=36.8699] at (-15.5957,8.7943) {北};
\node[rotate=36.8699] at (-14.4514,7.2686) {小};
\node[rotate=36.8699] at (-13.3071,5.7429) {斜};
\node[rotate=36.8699] at (-12.1629,4.2171) {一};
\node[rotate=36.8699] at (-11.0186,2.6914) {十};
\node[rotate=36.8699] at (-9.8743,1.1657) {五};
\node[rotate=36.8699] at (-8.73,-0.36) {里};
\end{tikzpicture}}{The oblique marsh, south at the top: ``west, longest oblique side 26 li'', ``middle length 24 li'', ``north width 17 li'', ``northeast, shortest oblique side 15 li'', ``southeast, middle oblique side 20 li''.}
\Unit{shushu-021.8}{21.8}{草曰：以中長二十四里乘北濶一十七里，得四百八，乃半之，得二百四里，為寄。以中長自乘，得五百七十六，為長冪；以西斜二十六里自乘，得六百七十六，為大斜冪；以減長冪，餘一百里，為實，開平方，得一十里；以減北濶數一十七里，餘七里，自乘，得四十九里，併長冪五百七十六，得六百二十五，為内率。次置東小斜一十五里自乘，得二百二十五，為小斜冪；又置東南中斜二十里自乘，得四百，為中冪；却以小斜冪併率，得八百五十，以減中冪四百，餘四百五十，乃半之，得二百二十五，自乘，得五萬六百二十五里于上。又以小斜冪二百二十五乘率六百二十五，得一十四萬六百二十五，減上，餘九萬里，以四約，得二萬二千五百，為實，開平方，得一百五十，併寄二百四里，得三百五十四里，為泛。以里法三百六十自乘，得一十二萬九千六百歩，乘泛，得四千五百八十七萬八千四百歩，以畆法二百四十歩約之，得一千九百一十一頃六十畆，為蕩積。}{Working: Multiply the middle length of 24 li by the northern width of 17 li to get 408, then halve it to get 204 li to set aside. Square the middle length to get 576 for the square of the length. Square the western oblique side of 26 li to get 676 for the square of the longest oblique side. Subtract the square of the length from it. The remainder, 100 li, is the dividend. Extract the square root to get 10 li. Subtract it from the northern width of 17 li, leaving 7 li, and square this to get 49 li. Add the square of the length, 576, to get 625 for the inner rate. Next set out the eastern shortest oblique side of 15 li and square it to get 225 for the square of the shortest oblique side. Then set out the southeastern middle oblique side of 20 li and square it to get 400 for the middle square. Now add the square of the shortest oblique side to the rate to get 850, and subtract the middle square of 400, leaving 450. Halve it to get 225 and square it to get 50,625 li at the top. Next multiply the square of the shortest oblique side, 225, by the rate of 625 to get 140,625. Subtract what is at the top, leaving 90,000 li. Divide by 4 to get 22,500 for the dividend and extract the square root to get 150. Add the 204 li set aside to get 354 li for the general number. Square the li conversion factor of 360 to get 129,600 bu. Multiply by the general number to get 45,878,400 bu. Divide by the mu conversion factor of 240 bu to get 1,911 qing and 60 mu for the area of the marsh.}
\Problem{23}{Reckoning the Land and the People It Can Hold}
\UnitHead{shushu-021.9}{21.9}{計地容民}{Reckoning the Land and the People It Can Hold}
\Unit{shushu-021.10}{21.10}{問沙洲一叚，形如棹刀，廣一千九百二十歩，從三十六百歩，大斜二千五百歩，小斜一千八百二十歩，以安集民，每户給一十五畆，欲知地積、容民幾何？荅曰：池積一百四十九頃九十五畆；容民九百九十九戸；餘地一十畆。}{Question: There is a sandbar shaped like a paddle knife. It is 1,920 bu broad and 3,600 {\zhsmall [this edition: \mbox{三千,} for the 三十 of the print]} bu long. Its longest oblique side is 2,500 bu and its shortest oblique side is 1,820 bu. It is to be used to settle people, with 15 mu allotted to each household. One wishes to know how much land there is and how many people it can hold. Answer: The area of the pond {\zhsmall [this edition: \mbox{地,} land]} is 149 qing and 95 mu; it can hold 999 households; 10 mu of land is left over {\zhsmall [this edition: 203 qing 50 mu, 1,356 households, 10 mu left; see the root in 21.13]}.}
\Unit{shushu-021.11}{21.11}{術曰：以少廣求之。置廣乘長，半之，為寄。以廣冪併從冪為中冪{\zhsmall 按：實大斜冪。}；以小斜冪併中冪減大斜冪{\zhsmall 按：實中斜冪。}，餘半之，自乘于上；以小斜冪棄中冪，減上，餘以四約之為實，以一為隅，開平方，得數加寄，共為積。以每户給數除積，得容民戸數。沙洲圖}{Method: Seek it by Small Width. Set out the breadth, multiply it by the length, and set aside half the product. Add the square of the breadth to the square of the length for the middle square [Siku editors: This is really the square of the longest oblique side]; add the square of the shortest oblique side to the middle square and subtract the square of the longest oblique side [Siku editors: This is really the square of the middle oblique side]. Halve the remainder and square it at the top. Use the square of the shortest oblique side to discard {\zhsmall [this edition: \mbox{乘,} multiply]} the middle square, and subtract what is at the top. Divide the remainder by 4 for the dividend, take 1 as the corner coefficient, and extract the square root. Add the result to what was set aside for the whole area. Divide the area by the allotment for each household to get the number of households the land can hold. Diagram of the sandbar.}
\Diagram{\begin{tikzpicture}[x=0.0158mm,y=0.0158mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.8}{6.8}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,3600) -- (-1747.0588,1811.7647) -- (-1920,0) -- cycle;
\node at (190,3456) {從};
\node at (190,2822.4) {三};
\node at (190,2188.8) {十};
\node at (190,1555.2) {六};
\node at (190,921.6) {百};
\node at (190,288) {歩};
\node[rotate=-44.3327] at (-240.7294,3625.4824) {大};
\node[rotate=-44.3327] at (-499.8765,3360.2275) {斜};
\node[rotate=-44.3327] at (-759.0235,3094.9725) {二};
\node[rotate=-44.3327] at (-1018.1706,2829.7176) {千};
\node[rotate=-44.3327] at (-1277.3176,2564.4627) {五};
\node[rotate=-44.3327] at (-1536.4647,2299.2078) {百};
\node[rotate=-44.3327] at (-1795.6118,2033.9529) {歩};
\node[rotate=-5.4526] at (-1946.5756,1721.1131) {小};
\node[rotate=-5.4526] at (-1965.8153,1519.5543) {斜};
\node[rotate=-5.4526] at (-1985.055,1317.9955) {一};
\node[rotate=-5.4526] at (-2004.2947,1116.4367) {千};
\node[rotate=-5.4526] at (-2023.5344,914.8778) {八};
\node[rotate=-5.4526] at (-2042.7741,713.319) {百};
\node[rotate=-5.4526] at (-2062.0138,511.7602) {二};
\node[rotate=-5.4526] at (-2081.2535,310.2014) {十};
\node[rotate=-5.4526] at (-2100.4932,108.6425) {歩};
\node at (-60,-200) {廣};
\node at (-295,-200) {四};
\node at (-530,-200) {千};
\node at (-765,-200) {九};
\node at (-1000,-200) {百};
\node at (-1235,-200) {二};
\node at (-1470,-200) {十};
\node at (-1705,-200) {歩};
\end{tikzpicture}}{The sandbar: ``length 3,600 bu'', ``longest oblique side 2,500 bu'', ``shortest oblique side 1,820 bu'', ``breadth 1,920 bu''. The print has 三十六百 for \mbox{三千六百,} and in the breadth 四千 for \mbox{一千.}}
\Unit{shushu-021.12}{21.12}{草曰：置廣一千九百二十歩，乘從三千六百歩，得六百九十一萬二千歩，乃半之，得三百四十五萬六千歩，為寄。以廣自乘，得三百六十八萬六千四百歩，為廣冪；又以從自乘，得一千二百九十六萬步，為從冪；併廣冪，得一千六百六十四萬六千四百步，為中冪。次以小斜一千八百二十歩自乘，得三百三十一萬二千四百歩，為小斜冪；又以大斜二千五百歩自乘，得六百二十五萬歩，為大斜冪。}{Working: Set out the breadth of 1,920 bu and multiply it by the length of 3,600 bu to get 6,912,000 bu. Halve it to get 3,456,000 bu to set aside. Square the breadth to get 3,686,400 bu for the square of the breadth and square the length to get 12,960,000 bu for the square of the length. Add the square of the breadth to get 16,646,400 bu for the middle square. Next square the shortest oblique side of 1,820 bu to get 3,312,400 bu for the square of the shortest oblique side. Square the longest oblique side of 2,500 bu to get 6,250,000 bu for the square of the longest oblique side.}
\Unit{shushu-021.13}{21.13}{却以小斜冪併中冪，得一千九百九十五萬八千八百歩；以大斜冪減之，餘一千三百七十萬八千八百歩；乃半之，得六百八十五萬四千四百歩；自乘，得四十六萬九千八百二十七億九千九百三十六萬歩於上。次以小斜冪乘中冪，得五十五萬一千三百九十五億三千五百三十六萬歩；減上，餘八萬一千五百六十七億三千六百萬，為實；以四約之，得二萬三百九十一億八千四百萬，為實；以一為隅，開平方，得一十四萬二千八百歩；併寄三百四十五萬六千歩，共得三百五十九萬八千八百歩。以畆法二百四十歩除之，得一萬四千九百九十五畆；次以頃法一百畆約之，為一百四十九頃九十五畆，為地積。又為實，以每户所給一十五畆為法，除實，得九百九十九户，不盡一十畆，不及一戸所給數，以為餘地一十畆。}{Now add the square of the shortest oblique side to the middle square to get 19,958,800 bu. Subtract the square of the longest oblique side, leaving 13,708,800 bu. Halve this to get 6,854,400 bu, and square it to get 46,982,799,360,000 bu at the top. Next multiply the square of the shortest oblique side by the middle square to get 55,139,535,360,000 bu. Subtract what is at the top, leaving 8,156,736,000,000 for the dividend. Divide by 4 to get 2,039,184,000,000 for the dividend. Take 1 as the corner coefficient and extract the square root to get 142,800 bu {\zhsmall [this edition: 1,428,000]}. Add the 3,456,000 bu set aside to get 3,598,800 bu in all. Divide by the mu conversion factor of 240 bu to get 14,995 mu. Then divide by the qing conversion factor of 100 mu to make 149 qing and 95 mu for the area of the land. Take this in turn as the dividend, and the 15 mu allotted to each household as the divisor. Divide to get 999 households, with a remainder of 10 mu. This is less than the allotment for 1 household, so 10 mu of land is left over.}
\Problem{24}{Finding the Area of a Banana-Leaf Field}
\UnitHead{shushu-021.14}{21.14}{蕉田求積}{Finding the Area of a Banana-Leaf Field}
\Unit{shushu-022.1}{22.1}{問：蕉葉田一叚，中長五百七十六歩，中廣三十四歩，不知其周，求積畆合幾何？荅曰：田積四十五畆一角{\zhsmall 按：六十歩為一角，葢四分畆之一也。}十一歩六萬三千七十分歩之五千二百一十三。}{Question: A banana-leaf field has a middle length of 576 bu and a middle breadth of 34 bu. Its perimeter is unknown. How many mu does its area come to? Answer: The area of the field is 45 mu 1 jiao [Siku editors: 60 bu make 1 jiao, that is, \(\tfrac{1}{4}\) of a mu], and \(11\tfrac{5{,}213}{63{,}070}\) bu {\zhsmall [this edition: \(\tfrac{5{,}213}{126{,}140}\), see 22.3]}.}
\Unit{shushu-022.2}{22.2}{術曰：以長併廣，再自乗，又十乘之，為實；半廣、半長各自乘，所得相減，餘為從方；一為從隅；開平方，半之，得積。蕉葉田}{Method: Add the length to the breadth, multiply the sum by itself twice, and then multiply by 10 for the dividend. Multiply half the breadth and half the length each by itself. Subtract one result from the other, taking the remainder as the appended linear coefficient. Take 1 as the appended corner coefficient. Extract the square root and halve it to get the area. Banana-leaf field.}
\Diagram{\begin{tikzpicture}[x=0.115mm,y=0.115mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,-288) arc [start angle=-6.7562,end angle=6.7562,radius=2448.0294];
\draw[line width=.5pt] (0,288) arc [start angle=173.2438,end angle=186.7562,radius=2448.0294];
\draw[line width=.3pt] (0,288) -- (0,-288);
\node at (42,170) {中};
\node at (42,122) {長};
\node at (42,74) {五};
\node at (42,26) {百};
\node at (42,-22) {七};
\node at (42,-70) {十};
\node at (42,-118) {六};
\node at (42,-166) {歩};
\node at (-42,96) {中};
\node at (-42,58) {廣};
\node at (-42,20) {三};
\node at (-42,-18) {十};
\node at (-42,-56) {四};
\node at (-42,-94) {歩};
\end{tikzpicture}}{The banana-leaf field: ``middle length 576 bu'' (along the axis), ``middle breadth 34 bu''. The print draws the leaf about four times as wide.}
\Unit{shushu-022.3}{22.3}{草曰：以長五百七十六歩併廣三十四歩，得六百一十，兩度自乘{\zhsmall 按：即自乘再乘。}，得二億二千六百九十八萬一千歩；進一位，即是以十乘之，得二十二億六千九百八十一萬歩，定得此數，以為實。置長五百七十六，以半之，得二百八十八，自乘，得八萬二千九百四十四於上；又置廣三十四歩，以半之，得一十七，自乘，得二百八十九，減上，餘八萬二千六百五十五，為從方；以一為從隅，開平方，得二萬一千七百四十二歩，不盡一萬四百二十六歩。以商生隅入方，又併隅算，共得一十二萬六千一百四十，為母，與不盡及開方田積數皆半之，田積定得一萬八百七十一步六萬三千七十分歩之五千二百一十三。以畆法二百四十約之，得四十五畆一角一十一歩六萬三千七十分歩之五千二百一十三。}{Working: Add the length of 576 bu to the breadth of 34 bu to get 610. Multiply it by itself twice [Siku editors: That is, multiply it by itself and then multiply by it again.] to get 226,981,000 bu. Advance it 1 place, which is the same as multiplying it by 10, to get 2,269,810,000 bu. Take this as the dividend. Set out the length of 576 and halve it to get 288. Square it to get 82,944 at the top. Then set out the breadth of 34 bu and halve it to get 17. Square it to get 289 and subtract that from what is at the top, leaving 82,655 for the appended linear coefficient. Take 1 as the appended corner coefficient and extract the square root to get 21,742 bu, with a remainder of 10,426 bu. Multiply the corner coefficient by the quotient and add it into the linear coefficient, then also add the number in the corner coefficient place. The total, 126,140, is the denominator. Halve this, the remainder, and the area of the field from the root extraction. The area of the field comes to \(10{,}871\tfrac{5{,}213}{63{,}070}\) bu {\zhsmall [this edition: \(\tfrac{5{,}213}{126{,}140}\); to halve the whole, the numerator alone is halved]}. Divide by the mu conversion factor of 240 to get 45 mu 1 jiao, and \(11\tfrac{5{,}213}{63{,}070}\) bu.}
\Unit{shushu-022.4}{22.4}{按：此術以長與廣相加，自乘再乘，又以十乘之，為長方積；以半長自乘、半廣自乘相減，為長濶較；求得闊，折半為田積，非法也。此題中廣甚小，故得數較古法多七百餘，較密法少二千七百餘。若設長為七百零七，廣為二百九十三，亦以此法求之：長廣相加，自之，再之，又十乘之，得一百億，為實；半長、半廣各自之，相減，得十萬零三千五百，為長闊較；求得闊，折半，得三萬零四百二十六歩餘，為田積。依宻法求之，實十四萬四千九百餘歩，所差甚逺，其術之不合顯然矣。葢數必三乘而後可以平方求之，今再乘之後僅以十進之，宜其不可用也。}{[Siku editors: This method adds the length and breadth, multiplies the sum by itself and then by itself again, and multiplies by 10 for the area of a rectangle. It squares half the length and half the breadth and subtracts one square from the other for the difference between length and width. It finds the width and halves it for the area of the field. This is not a valid method. The middle breadth in this problem is very small, so the result is over 700 more than the old method gives and over 2,700 less than the precise method gives. If we set the length at 707 and the breadth at 293 and seek it by the same method, we add the length and breadth, multiply the sum by itself, multiply by it again, and then multiply by 10 to get 10,000,000,000 for the dividend. Square half the length and half the breadth each by itself and subtract one square from the other to get 103,500 for the difference between length and width. Find the width and halve it to get a little over 30,426 bu {\zhsmall [this edition: 30,423]} for the area of the field. By the precise method it is actually a little over 144,900 bu. The discrepancy is very large, and the method plainly does not fit. The number has to be multiplied by itself 3 times before the result can be found by extracting a square root. Here, after 2 multiplications, it is merely advanced by a factor of 10. No wonder the method cannot be used.]}
\Problem{25}{Adding Up the Area of a Washed-Away Field}
\UnitHead{shushu-022.5}{22.5}{漂田堆積}{Adding Up the Area of a Washed-Away Field}
\Unit{shushu-022.6}{22.6}{問：三斜田被水衝去一隅，而成四不等直田之狀。元中斜一十六步，如多長；水直五歩，如少濶；殘小斜一十三歩，如弦；殘大斜二十歩，如元中斜之弦；横量徑一十二歩，如殘田之廣，又如元中斜之勾，亦是水直之股。欲求元積、殘積、水積、元大斜、元中斜、二水斜各幾何？荅曰：元積一百三十八歩一十一分歩之八；水積一十二歩一十一分歩一八{\zhsmall 按：應一十三歩一十一分歩之七}；殘積一百二十六歩；元大斜二十九歩一十一分歩之一；元小斜一十八歩一十一分歩之一{\zhsmall 按：應一十一分歩之十}；水大斜九歩一十一分歩之一；水小斜五歩一十一分歩之一{\zhsmall 按：應一十一分歩之一}。}{Question: Water has swept away a corner of a field with 3 oblique sides, leaving it in the shape of a field with 4 unequal straight sides. The original middle oblique side is 16 bu, serving as the greater length. The straight waterline is 5 bu, serving as the lesser width. The shortest remaining oblique side is 13 bu, serving as the hypotenuse. The longest remaining oblique side is 20 bu, serving as the hypotenuse for the original middle oblique side. The crosswise span is 12 bu. It serves as the breadth of the remaining field and as the base for the original middle oblique side, and is also the altitude for the straight waterline. One wishes to find how much each of these is: the original area, the remaining area, the area taken by the water, the original longest oblique side, the original middle {\zhsmall [this edition: \mbox{小,} shorter]} oblique side, and the 2 oblique sides taken by the water. Answer: The original area is \(138\tfrac{8}{11}\) bu; the area taken by the water is \(12\tfrac{18}{11}\) bu {\zhsmall [this edition: \(\tfrac{8}{11}\)]} [Siku editors: It should be \(13\tfrac{7}{11}\) bu]; the remaining area is 126 bu; the original longest oblique side is \(29\tfrac{1}{11}\) bu; the original shortest oblique side is \(18\tfrac{1}{11}\) bu [Siku editors: It should be \(\tfrac{10}{11}\) bu]; the longest oblique side taken by the water is \(9\tfrac{1}{11}\) bu; the shortest oblique side taken by the water is \(5\tfrac{1}{11}\) bu [Siku editors: It should be \(\tfrac{1}{11}\) bu {\zhsmall [this edition: \(\tfrac{10}{11}\) bu]}].}
\Unit{shushu-022.7}{22.7}{術曰：以少廣求之，連枝入之，又勾股入之。置水直減中斜，餘為法。以中斜乘大殘，為大斜實；以法除實，得元大殘；以殘大斜減之，餘為水大斜。以法乘徑，又自之，為小斜隅。以水直冪併徑冪，為弦冪，又乘徑冪，又乘中斜冪，為小斜實；與隅可約，約之；閉連枝平方，得元小斜；以殘小斜減之，餘為水小斜；以水直乘之，為水實；倍水小母為法，除之，得水積{\zhsmall 按：此處法踈。}。以水直併中斜乘徑，為實；以二為法，除之，得殘積。以殘積併水積，共為元積。分者通之，重有者重通之。漂田圖}{Method: Seek it by Small Width, entering it by the linked-branch method and also by Base and Altitude. Set out the straight waterline and subtract it from the middle oblique side. The remainder is the divisor. Multiply the middle oblique side by the longer remainder for the dividend for the longest oblique side. Divide the dividend by the divisor to get the original longer remainder {\zhsmall [this edition: \mbox{元大斜,} original longer side]}. Subtract the longest remaining oblique side, leaving the longest oblique side taken by the water. Multiply the crosswise span by the divisor, then square the result for the corner coefficient for the shortest oblique side. Add the square of the straight waterline to the square of the crosswise span for the square of the hypotenuse. Multiply this by the square of the crosswise span, then by the square of the middle oblique side, for the dividend for the shortest oblique side. If it can be reduced with the corner coefficient, reduce them. Extract the linked-branch square root to get the original shortest oblique side. Subtract the shortest remaining oblique side, leaving the shortest oblique side taken by the water. Multiply this by the straight waterline for the dividend for the water. Double the denominator of the shortest oblique side taken by the water for the divisor and divide to get the area taken by the water [Siku editors: The method is loose here]. Add the straight waterline to the middle oblique side and multiply by the crosswise span for the dividend. Take 2 as the divisor and divide to get the remaining area. Add the area taken by the water to the remaining area for the whole original area. Where there are fractions, convert them; where there are fractions twice over, convert twice over. Diagram of the washed-away field.}
\Diagram{\begin{tikzpicture}[x=2.9mm,y=2.9mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.2}{6.2}\selectfont}]
\draw[line width=.5pt] (0,16) -- (0,0) -- (17.4545,-7.2727) -- cycle;
\draw[line width=.3pt] (0,0) -- (12,0);
\draw[line width=.3pt] (12,0) -- (12,-5);
\node at (-1.2,15.04) {元};
\node at (-1.2,12.6933) {中};
\node at (-1.2,10.3467) {斜};
\node at (-1.2,8) {一};
\node at (-1.2,5.6533) {十};
\node at (-1.2,3.3067) {六};
\node at (-1.2,0.96) {歩};
\node[rotate=36.8699] at (1.68,15.76) {殘};
\node[rotate=36.8699] at (3.696,13.072) {大};
\node[rotate=36.8699] at (5.712,10.384) {斜};
\node[rotate=36.8699] at (7.728,7.696) {二};
\node[rotate=36.8699] at (9.744,5.008) {十};
\node[rotate=36.8699] at (11.76,2.32) {歩};
\node at (10.4,1.1) {徑};
\node at (8.3,1.1) {一};
\node at (6.2,1.1) {十};
\node at (4.1,1.1) {二};
\node at (2,1.1) {歩};
\node at (11,-0.6) {水};
\node at (11,-1.5) {直};
\node at (11,-2.4) {五};
\node at (11,-3.3) {歩};
\node[rotate=67.3801] at (0.0185,-1.3077) {殘};
\node[rotate=67.3801] at (1.6185,-1.9744) {小};
\node[rotate=67.3801] at (3.2185,-2.641) {斜};
\node[rotate=67.3801] at (4.8185,-3.3077) {一};
\node[rotate=67.3801] at (6.4185,-3.9744) {十};
\node[rotate=67.3801] at (8.0185,-4.641) {三};
\node[rotate=67.3801] at (9.6185,-5.3077) {歩};
\node[rotate=36.8699] at (13.2036,0.5618) {水};
\node[rotate=36.8699] at (13.8855,-0.3473) {大};
\node[rotate=36.8699] at (14.5673,-1.2564) {斜};
\node[rotate=36.8699] at (15.2491,-2.1655) {九};
\node[rotate=36.8699] at (15.9309,-3.0745) {歩};
\node[rotate=36.8699] at (16.6127,-3.9836) {十};
\node[rotate=36.8699] at (17.2945,-4.8927) {一};
\node[rotate=36.8699] at (17.9764,-5.8018) {分};
\node[rotate=36.8699] at (18.6582,-6.7109) {歩};
\node[rotate=36.8699] at (19.34,-7.62) {之};
\node[rotate=36.8699] at (20.0218,-8.5291) {一};
\node[rotate=67.3801] at (11.7182,-6.2909) {水};
\node[rotate=67.3801] at (12.7545,-6.7227) {小};
\node[rotate=67.3801] at (13.7909,-7.1545) {斜};
\node[rotate=67.3801] at (14.8273,-7.5864) {五};
\node[rotate=67.3801] at (15.8636,-8.0182) {歩};
\node[rotate=67.3801] at (16.9,-8.45) {十};
\node[rotate=67.3801] at (17.9364,-8.8818) {一};
\node[rotate=67.3801] at (18.9727,-9.3136) {分};
\node[rotate=67.3801] at (20.0091,-9.7455) {之};
\node[rotate=67.3801] at (21.0455,-10.1773) {十};
\end{tikzpicture}}{The field with a corner washed away by the water. What is left \mbox{(殘):} ``original middle oblique side 16 bu'', ``longest oblique side 20 bu'', ``shortest oblique side 13 bu'', ``span 12 bu''. The water \mbox{(水):} ``height 5 bu'', ``longest oblique side 9 1/11 bu'', ``shortest oblique side 5 10/11 bu''.}
\Unit{shushu-022.8}{22.8}{草曰：以水直五減中斜一十六，餘一十一，為法。以中斜一十六乘大殘二十，得三百二十，為大斜實；以法除之，得二十九歩一十一分歩之一，為元大斜；内減殘大斜二十歩，餘九歩一十一分歩之一，為水大斜。以法一十一乘徑一十二{\zhsmall 按：乘徑可省。}，得一百三十二，自之，得一萬七十四百二十四，為小斜隅。以水直五自乘，得二十五，為水直冪；以徑一十二自之，得一百四十四，為徑冪；併水直冪，得一百六十九，為弦冪；以乘徑冪{\zhsmall 按：此乘徑冪亦可省，葢以此乘，復以此除，徒為多筭耳。}一百四十四，得二萬四千三百三十六於上；又以中斜一十六自乘，得二百五十六，為中斜冪；以乘上，得六百二十三萬一十六，為小斜實。開平方，與隅求等，得一百四十四，俱約之：實得四萬三千二百六十四，隅得一百二十一。}{Working: Subtract the straight waterline of 5 from the middle oblique side of 16. The remaining 11 is the divisor. Multiply the middle oblique side of 16 by the longer remainder of 20 to get 320 for the dividend for the longest oblique side. Divide by the divisor to get \(29\tfrac{1}{11}\) bu for the original longest oblique side. Subtract the longest remaining oblique side of 20 bu, leaving \(9\tfrac{1}{11}\) bu for the longest oblique side taken by the water. Multiply the divisor of 11 by the crosswise span of 12 [Siku editors: Multiplying by the crosswise span can be omitted.] to get 132. Square it to get 17,424 for the corner coefficient for the shortest oblique side. Square the straight waterline of 5 to get 25 for the square of the straight waterline. Square the crosswise span of 12 to get 144 for the square of the crosswise span. Add the square of the straight waterline to get 169 for the square of the hypotenuse. Multiply this by the square of the crosswise span [Siku editors: This multiplication by the square of the crosswise span can also be omitted. Multiplying by it only to divide by it again is just extra reckoning.] of 144 to get 24,336 at the top. Then square the middle oblique side of 16 to get 256 for the square of the middle oblique side. Multiply what is at the top by it to get 6,230,016 for the dividend for the shortest oblique side. For the square root extraction, seek the common measure with the corner coefficient and get 144. Divide both by it: The dividend comes to 43,264 and the corner coefficient to 121.}
\Unit{shushu-022.9}{22.9}{開方不盡，以連枝術入之：用隅一百二十一乘實四萬三千二百六十四，得五百二十三萬四千九百四十四，為定實；以一為定隅，開平方，得二千二百八十八，為實；以約隅一百二十一除之，得一十八歩，不盡一百一十一{\zhsmall 按：一百一十整。}，與法一百二十一俱以一十一約之，得一十一分歩之十，為元小斜。減殘小斜一十三歩，餘五歩一十一分歩之一{\zhsmall 按：十訛一，故下數誤。}，為水小斜；通歩内子，得五十六，以水直五歩乘之，得二百八十，為水實；倍水小母一十一，得二十二，為法，除之，得一十二歩，不盡一十六，與法俱以二約之，為一十二歩一十一分歩之八{\zhsmall 按：應一十三歩一十一分步之七。}水積。置中斜一十六，併水直五，得二十一，乗徑一十二，得二百五十二，以半之，得一百二十六，為殘積。以水併積，共得一百三十八歩一十一分歩之八，為元積{\zhsmall 按：應一百三十九步一十一分步之七。}。}{The root extraction does not come out exactly. Enter it by the linked-branch method: Multiply the dividend of 43,264 by the corner coefficient of 121 to get 5,234,944 for the definite dividend. Take 1 as the definite corner coefficient and extract the square root to get 2,288 for the dividend. Divide by the reduced corner coefficient of 121 to get 18 bu with a remainder of 111 [Siku editors: Exactly 110]. Divide this and the divisor of 121 by 11 to get \(\tfrac{10}{11}\) bu for the original shortest oblique side. Subtract the shortest remaining oblique side of 13 bu, leaving \(5\tfrac{1}{11}\) bu [Siku editors: 10 was miswritten as 1, so the numbers below are wrong.] for the shortest oblique side taken by the water. Convert the bu into parts and add in the numerator to get 56. Multiply by the straight waterline of 5 bu to get 280 for the dividend for the water. Double 11, the denominator of the shortest oblique side taken by the water, to get 22 for the divisor. Divide to get 12 bu with a remainder of 16. Divide this and the divisor by 2 to get \(12\tfrac{8}{11}\) bu [Siku editors: It should be \(13\tfrac{7}{11}\) bu.] for the area taken by the water. Set out the middle oblique side of 16 and add the straight waterline of 5 to get 21. Multiply it by the crosswise span of 12 to get 252 and halve it to get 126 for the remaining area. Add the area taken by the water to this. The total, \(138\tfrac{8}{11}\) bu, is the original area [Siku editors: It should be \(139\tfrac{7}{11}\) bu].}
\UnitEnd{shushu-022.10}{22.10}{《數學九章》卷三上}{Mathematical Treatise in Nine Sections, Volume 3, Part 1}
\Chapter{7}{卷三下}{Volume 3, Part 2. Farmland (\emph{tianyu})}{Volume 3, Part 2. Farmland (tianyu)}{Volume 3, Part 2. Farmland (\emph{tianyu})}
\Unit{shushu-023.1}{23.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-023.2}{23.2}{數學九章卷三下 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 3, Part 2. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-023.3}{23.3}{田域}{Farmland}
\Problem{26}{The Ring Field: Three Areas}
\UnitHead{shushu-023.4}{23.4}{環田三積}{The Ring Field: Three Areas}
\Unit{shushu-023.5}{23.5}{問：環田、大小圓田共三段。環田外周三十步，虗徑八步；大圓田徑一十步；小圓田周三十步。欲知三田積，及環田周、通、實徑，大圓周，小圓徑，各㡬何？答曰：環田積二十步二百三十六萬二千二百五十六分步之一百二十九萬八千二十五，通徑九步一十九分步之九，實徑一步一十九分步之九，内周二十五步一十七分步之五。大圓田積七十九步五十三分步之三，周三十一步二十一分步之十三。小圓田積七十一步二百八十六分步之四十三，徑九步一十九分步之九。}{Question: There are 3 plots in all: a ring field, a large circular field, and a small circular field. The ring field has an outer circumference of 30 bu and an empty diameter of 8 bu. The large circular field has a diameter of 10 bu; the small circular field has a circumference of 30 bu. One wishes to know the area of each of the 3 fields, and how much each of the following is: the circumference, full diameter, and solid diameter of the ring field, the circumference of the large circle, and the diameter of the small circle. Answer: The ring field has an area of \(20\tfrac{1{,}298{,}025}{2{,}362{,}256}\) bu, a full diameter of \(9\tfrac{9}{19}\) bu, a solid diameter of \(1\tfrac{9}{19}\) bu, and an inner circumference of \(25\tfrac{5}{17}\) bu. The large circular field has an area of \(79\tfrac{3}{53}\) bu and a circumference of \(31\tfrac{13}{21}\) bu. The small circular field has an area of \(71\tfrac{43}{286}\) bu and a diameter of \(9\tfrac{9}{19}\) bu.}
\Unit{shushu-023.6}{23.6}{術曰：以方田及少廣率變求之。各置圓、環徑，自乗為冪，進位為實，以一為隅，開平方，得周。各置環、圓周，自乗為冪，退位為實，以一為隅，開平方，得徑。以周冪或徑冪乗各實，以一十六約之，為實，以一為隅，開平方，得圓積。置環周冪乘徑實，十六約之，為大率。置虚徑冪乗内周實，十六約之，為小率。以二率相減之餘，以自乗為實；併二率，倍之，為從上亷；一為益隅；開三乗方，得環積。置環周，自乗，退位為實，一為隅，開平方，得通徑。以虚徑減通徑，餘為實徑。其有開不盡者，約而命之。}{Method: Seek it by Rectangular Fields and Small Width, varying the rates. Set out each of the diameters of the circle and the ring and multiply it by itself for its square. Advance it a place for the dividend, take 1 as the corner coefficient, and extract the square root to get the circumference. Set out each of the circumferences of the ring and the circle and multiply it by itself for its square. Move it back a place for the dividend, take 1 as the corner coefficient, and extract the square root to get the diameter. Multiply each dividend by the square of the circumference or the square of the diameter. Divide by 16 for the dividend, take 1 as the corner coefficient, and extract the square root to get the area of the circle. Set out the square of the ring circumference, multiply it by the diameter dividend, and divide by 16 for the larger rate. Set out the square of the empty diameter, multiply it by the inner circumference dividend, and divide by 16 for the smaller rate. Subtract one rate from the other and square the remainder for the dividend. Add the 2 rates and double the sum for the appended upper edge coefficient. Take 1 as the augmenting corner coefficient and extract the root of the third-multiplication power to get the area of the ring. Set out the circumference of the ring, square it, and move it back a place for the dividend. Take 1 as the corner coefficient and extract the square root to get the full diameter. Subtract the empty diameter from the full diameter. The remainder is the solid diameter. If an extraction does not come out exactly, reduce and state the fraction.}
\Diagram{\begin{tikzpicture}[x=2mm,y=2mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.3pt] (0,0) circle [radius=4.7368];
\draw[line width=.3pt] (0,0) circle [radius=4];
\draw[line width=.3pt] (0,-11.2) circle [radius=5];
\draw[line width=.3pt] (0,-22.4) circle [radius=4.7368];
\end{tikzpicture}}{The ring field, the large and the small circular field. There are no words in the figure.}
\Unit{shushu-023.7}{23.7}{草曰：置大圓徑一十步，自乗得一百，為徑冪；進位得一千，為實；以一為隅，開平方，得三十一步，不盡三十九，為分子。乃以隅生方，又益隅，共得六十三，為分母。以分子與母求等，得三，俱以三約之，母子得二十一分步之一十三，為大圓周三十一步二十一分步之一十三。次以徑冪一百乗前實一千，得一十萬，以十六約之，得六千二百五十，為實；以一為隅，開平方，得七十九步，不盡九，為分子。乃以隅生方，又增隅，得一百五十九，為分母。以分子母求等，得三，俱以三約母子，得五十三分步之三，為大圓積七十九步五十三分步之三。}{Working: Set out the diameter of the large circle, 10 bu, and square it to get 100 for the square of the diameter. Advance it a place to get 1,000 for the dividend. Take 1 as the corner coefficient and extract the square root to get 31 bu, with a remainder of 39 for the numerator. Now multiply the linear coefficient by the corner coefficient and add the corner coefficient as well. The total, 63, is the denominator. Seek the common measure of the numerator and denominator and get 3. Divide both by 3. The denominator and numerator give \(\tfrac{13}{21}\) bu, making the circumference of the large circle \(31\tfrac{13}{21}\) bu. Next multiply the earlier dividend of 1,000 by the square of the diameter, 100, to get 100,000. Divide by 16 to get 6,250 for the dividend. Take 1 as the corner coefficient and extract the square root to get 79 bu, with a remainder of 9 for the numerator. Now multiply the linear coefficient by the corner coefficient and add the corner coefficient as well to get 159 for the denominator. Seek the common measure of the numerator and denominator and get 3. Divide both the denominator and the numerator by 3 to get \(\tfrac{3}{53}\) bu, making the area of the large circle \(79\tfrac{3}{53}\) bu.}
\Unit{shushu-023.8}{23.8}{次置小圓田周三十步，自乗得九百，為周冪；退位得九十，為徑實；以一為隅，開平方，得九步，不盡九。以隅生方，又益隅，得一十九步之九，為小圓徑九步一十九分步之九。次以周冪九百乗前實九十，得八萬一千，以十六約之，得五千六十二步五分，為實；以一為隅，開平方，得七十一步，有不盡數二十一步五分，為子。以隅生方，又益隅，得一百四十三，為分母。以分子母求等，得五分，俱約之，得二百八十六分步之四十三，為積。}{Next set out the circumference of the small circular field, 30 bu, and square it to get 900 for the square of the circumference. Move it back a place to get 90 for the diameter dividend. Take 1 as the corner coefficient and extract the square root to get 9 bu with a remainder of 9. Multiply the linear coefficient by the corner coefficient and add the corner coefficient as well. This gives \(\tfrac{9}{19}\) bu, making the diameter of the small circle \(9\tfrac{9}{19}\) bu. Next multiply the earlier dividend of 90 by the square of the circumference, 900, to get 81,000. Divide by 16 to get 5,062 bu and 5 fen for the dividend. Take 1 as the corner coefficient and extract the square root to get 71 bu, with a remainder of 21 bu and 5 fen for the numerator. Multiply the linear coefficient by the corner coefficient and add the corner coefficient as well to get 143 for the denominator. Seek the common measure of the numerator and denominator and get 5 fen. Divide both by it to get \(\tfrac{43}{286}\) bu for the area.}
\Unit{shushu-023.9}{23.9}{次置環田周三十步，自乗得九百，為周冪；退位得九十，為實；以一為隅，開平方，得九步，不盡九，為分子。以隅生方，併隅，得一十九，為分母，直命之，為環田通徑九步一十九分步之九。次以環周冪九百乗環實九十，得八萬一千，以十六約之，得五千六十二步五分，為大率。}{Next set out the circumference of the ring field, 30 bu, and square it to get 900 for the square of the circumference. Move it back a place to get 90 for the dividend. Take 1 as the corner coefficient and extract the square root to get 9 bu, with a remainder of 9 for the numerator. Multiply the linear coefficient by the corner coefficient and add the corner coefficient to get 19 for the denominator. State it directly: The full diameter of the ring field is \(9\tfrac{9}{19}\) bu. Next multiply the ring dividend of 90 by the square of the ring circumference, 900, to get 81,000. Divide by 16 to get 5,062 bu and 5 fen for the larger rate.}
\Unit{shushu-023.10}{23.10}{次置環田虗徑八步，自乗得六十四，為虗冪；進位得六百四十，為實；以一為隅，開平方，得二十五步，不盡一十五，為分子。以隅生方，又併隅，得五十一，為分母，與子求等，得三，俱約之，得一十七分步之五，為環田内周二十五步一十七分步之五。次以虗冪六十四乗周實六百四十，得四萬九百六十，以十六約之，得二千五百六十，為小率。}{Next set out the empty diameter of the ring field, 8 bu, and square it to get 64 for the empty square. Advance it a place to get 640 for the dividend. Take 1 as the corner coefficient and extract the square root to get 25 bu, with a remainder of 15 for the numerator. Multiply the linear coefficient by the corner coefficient and add the corner coefficient as well to get 51 for the denominator. Seek its common measure with the numerator and get 3. Divide both by it to get \(\tfrac{5}{17}\) bu, making the inner circumference of the ring field \(25\tfrac{5}{17}\) bu. Next multiply the circumference dividend of 640 by the empty square of 64 to get 40,960. Divide by 16 to get 2,560 for the smaller rate.}
\Unit{shushu-023.11}{23.11}{以小率減大率，餘二千五百二步五分，自乗得六百二十六萬二千五百六步二分五釐，為實。以大小二率併之，得七千六百二十二步五分，倍之，得一萬五千二百四十五，為從上亷；以一為益隅；開玲瓏三乗方，得二十步，不盡三十二萬四千五百六步二分五釐，為分子。續商無數，乃以益隅一、益下亷八十併之，得八十一，為減母。次以從上亷一萬二千八百四十五併從方五十七萬七千八百，得五十九萬六百四十五，以母八十一減之，餘五十九萬五百六十四，為分母。以分子求等，得二分五釐，俱約之，得二百三十六萬二千二百五十六分步之一百二十九萬八千二十五，為環田積二十步二百三十六萬二千二百五十六分步之一百二十九萬八千二十五。}{Subtract the smaller rate from the larger, leaving 2,502 bu and 5 fen. Square it to get 6,262,506 bu, 2 fen, and 5 li for the dividend. Add the larger and smaller rates to get 7,622 bu and 5 fen. Double the sum to get 15,245 for the appended upper edge coefficient. Take 1 as the augmenting corner coefficient and use openwork root extraction of the third-multiplication power to get 20 bu, with a remainder of 324,506 bu, 2 fen, and 5 li for the numerator. There is no continued quotient, so add the augmenting corner coefficient of 1 and the augmenting lower edge coefficient of 80 to get 81 for the denominator deduction. Next add the appended upper edge coefficient of 12,845 to the appended linear coefficient of 577,800 to get 590,645. Subtract the denominator of 81, leaving 590,564 for the denominator. Seek the common measure with the numerator and get 2 fen and 5 li. Divide both by it to get \(\tfrac{1{,}298{,}025}{2{,}362{,}256}\) bu, making the area of the ring field \(20\tfrac{1{,}298{,}025}{2{,}362{,}256}\) bu.}
\Unit{shushu-023.12}{23.12}{次置環田通徑九步一十九分步之九，以虚徑八步減之，餘一步一十九分步之九，為環田實徑。合問。}{Next set out the full diameter of the ring field, \(9\tfrac{9}{19}\) bu, and subtract the empty diameter of 8 bu. The remaining \(1\tfrac{9}{19}\) bu is the solid diameter of the ring field. This agrees with the question.}
\Unit{shushu-023.13}{23.13}{按：周徑相求，以進位、退位為實者，蓋以徑一周三有竒，徑一自之仍得一，周自之略與十等，故徑冪升一位為周冪，周冪降一位為徑冪，以省算，亦法之巧者。其徑求周，較宻率約大一百五十七分之一；周求徑，約小一百五十九分之一。然較古率則已宻矣。}{[Siku editors: When using the circumference and diameter to find one another, the reason for advancing or moving back a place for the dividend is that when the diameter is 1, the circumference is 3 and a little more. Multiply the diameter of 1 by itself and it is still 1, while the circumference multiplied by itself is roughly equal to 10. So advance the square of the diameter 1 place for the square of the circumference, or move the square of the circumference back 1 place for the square of the diameter. It saves reckoning, and is a clever method too. The circumference found from the diameter is about \(\tfrac{1}{157}\) greater than with the precise rate; the diameter found from the circumference is about \(\tfrac{1}{159}\) smaller. But compared with the old rate it is already close.]}
\Unit{shushu-023.14}{23.14}{其周冪、徑冪相乗，十六約之，開平方得圓積者，蓋周徑相乗，四歸得圓積；徑自乗為方積，故四歸亦展為自乗十六之數約之，得四分徑之冪乗周冪之數，故開方得圓積。至求環積，與前求尖田積同，但彼立天元一為兩積之和，此立天元一為兩積之較耳。其式如左。}{[Siku editors: As for multiplying the square area of the circumference and the square area of the diameter together, dividing by 16, and extracting the square root to get the circular area, that is because multiplying the circumference and diameter together and dividing by 4 gives the circular area. Squaring the diameter gives the square area, so dividing by 4 is also expanded to dividing by its square, 16. That gives the square area of \(\tfrac{1}{4}\) of the diameter multiplied by the square area of the circumference, so extracting the root gives the circular area. As for finding the ring area, it is the same as finding the pointed-field area earlier, except that there you set up the celestial element as the sum of the two areas, whereas here you set up the celestial element as the difference of the two areas. Its formulation is as follows.]}
\Unit{shushu-023.15}{23.15}{法：立天元一為環田積，即内外兩圓積之較；自之，得一平方，為較自乗。以大小率{\zhsmall 即二圓積各自乗}併而倍之，得一萬五千二百四十五步，内減較自乗，得一萬五千二百四十五步少一平方，為和自乗。與較自乗再相乗，得一萬五千二百四十五平方少一三乗方，寄之。次以大小率相減，餘二千五百零二步五分，為和較相乗；再自之，得六百二十六萬二千五百零六步二分五釐，與寄數等，即為實。寄數内平方數即從上亷，三乗方數即益隅。}{[Siku editors: Method: Set up the celestial element as the area of the ring field, that is, the difference between the areas of the inner and outer circles. Square it to get 1 square, the difference multiplied by itself. Add the larger and smaller rates (that is, the areas of the 2 circles, each multiplied by itself) and double the sum to get 15,245 bu. Subtract the square of the difference to get 15,245 bu less 1 square, the square of the sum. Multiply this in turn by the square of the difference to get 15,245 squares less 1 third-multiplication power, and set it aside. Next subtract one rate from the other, leaving 2,502 bu and 5 fen for the sum multiplied by the difference. Square it in turn to get 6,262,506 bu, 2 fen, and 5 li, equal to the number set aside. This is the dividend. In the number set aside, the number of squares is the appended upper edge coefficient, and the number of third-multiplication powers is the augmenting corner coefficient.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{10}&&&10&&\cr
\RodInt{30}&&&30&&\cr
}{150pt}{}}%
}{The numbers of the question: outer circumference of the ring 30, its empty diameter 8, diameter of the large circle 10, circumference of the small circle 30.}
\Unit{shushu-023.16}{23.16}{此圗照問列位，以後照草運算。}{This diagram sets out the places as in the question. From here on, carry out the reckoning as in the working.}
\Unit{shushu-023.17}{23.17}{乃先置次大徑，以上副自乗得中，以中進位為次實，以一為下隅。}{First set out the large diameter in the next place. Square the side entry at the top to get the middle entry. Advance the middle entry a place for the dividend in the next place, and take 1 as the bottom corner coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\RodInt{10}&&&10&&\cr
\RodInt{10}&&&10&&\cr
\RodInt{1000}&&&1,000&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{1000}&&&1,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{30}&&&30&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{30}&&&30&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31}&&&31&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{61}&&&61&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{31}&&&31&&\cr
\RodInt{39}&&&39&&\cr
\RodInt{61}&&&61&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.5.0}{l4.7.0}{o4}\BoardBend{l4.6.0}{l4.7.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31}&&&31&&\cr
\RodInt{340}&&&340&&\cr
\RodInt{62}&&&62&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{31}&&&31&&\cr
\BoardMark{l4.5.0}\RodInt{39}&&\BoardMark{r4.5.0}&39&&\cr
\BoardMark{l4.6.0}\RodInt{63}&&\BoardMark{r4.6.0}&63&&\cr
\BoardMark{l4.7.0}\RodInt{3}&&\BoardMark{r4.7.0}&3&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31}&&&31&&\cr
\RodInt{13}&&&13&&\cr
\RodInt{21}&&&21&&\cr
}{150pt}{}}%
}{The square root of 1,000, the large circumference, 31 \(\frac{13}{21}\). The numbers from above downwards: quotient, dividend, linear coefficient, corner coefficient. The upper half of a frame is before the step, the lower half after it. {[this edition: frame 5, row 2: the calculation gives 39]}}
\Unit{shushu-023.18}{23.18}{凡九變，至此得大圓徑。次求大圓積。}{After 9 changes in all, we have reached the diameter {\zhsmall [this edition: \mbox{周,} circumference]} of the large circle. Next find the area of the large circle.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{1000}&&&1,000&&\cr
\RodInt{100000}&&&100,000&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{6250}&&&6,250&&\cr
}{150pt}{}}%
}{{[this edition: row 1: the calculation gives 100; row 4: 16]}}
\Unit{shushu-023.19}{23.19}{上副自乗得中，以次約之，得下為實。}{Square the side entry at the top to get the middle entry. Divide it by the entry in the next place to get the bottom entry for the dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6250}&&&6,250&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{20}&&&20&&\cr
\RodInt{1350}&&&1,350&&\cr
\RodInt{70}&&&70&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&70&&\cr
\RodInt{1350}&&&1,350&&\cr
\RodInt{70}&&&70&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{70}&&&70&&\cr
\RodInt{1350}&&&1,350&&\cr
\RodInt{140}&&&140&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&70&&\cr
\RodInt{1350}&&&1,350&&\cr
\RodInt{140}&&&140&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{79}&&&79&&\cr
\RodInt{1350}&&&1,350&&\cr
\RodInt{149}&&&149&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o3}\BoardBend{l3.6.0}{l3.7.0}{o3}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{79}&&&79&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{144}&&&144&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{79}&&&79&&\cr
\RodInt{9}&&&9&&\cr
\BoardMark{l3.6.0}\RodInt{158}&&\BoardMark{r3.6.0}&158&&\cr
\BoardMark{l3.7.0}\RodInt{1}&&\BoardMark{r3.7.0}&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.5.0}{l4.7.0}{o4}\BoardBend{l4.6.0}{l4.7.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{79}&&&79&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{159}&&&159&&\cr
\RodInt{0}&&&0&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{79}&&&79&&\cr
\BoardMark{l4.5.0}\RodInt{9}&&\BoardMark{r4.5.0}&9&&\cr
\BoardMark{l4.6.0}\RodInt{159}&&\BoardMark{r4.6.0}&159&&\cr
\BoardMark{l4.7.0}\RodInt{3}&&\BoardMark{r4.7.0}&3&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{79}&&&79&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{53}&&&53&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
}{The square root of 6,250, the large area, 79 \(\frac{3}{53}\). The numbers from above downwards: quotient, dividend, linear coefficient, corner coefficient. The upper half of a frame is before the step, the lower half after it. {[this edition: frame 1, row 4: the calculation gives 70; frame 4, row 3: 149]}}
\Unit{shushu-023.20}{23.20}{凡十一變，至此得大圓積。次求小圓徑。}{After 11 changes in all, we have reached the area of the large circle. Next find the diameter of the small circle.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{900}&&&900&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{0}&&&0&&\cr
\RodInt{90}&&&90&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{9}&&&9&&\cr
\RodInt{90}&&&90&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o2}\BoardBend{l2.6.0}{l2.7.0}{o2}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{10}&&&10&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{9}&&&9&&\cr
\RodInt{9}&&&9&&\cr
\BoardMark{l2.6.0}\RodInt{18}&&\BoardMark{r2.6.0}&18&&\cr
\BoardMark{l2.7.0}\RodInt{10}&&\BoardMark{r2.7.0}&10&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{19}&&&19&&\cr
}{150pt}{}}%
}{The square root of 90, the small diameter, 9 \(\frac{9}{19}\). The numbers from above downwards: quotient, dividend, linear coefficient, corner coefficient. The upper half of a frame is before the step, the lower half after it. {[this edition: frame 2, row 2: the calculation gives 90; row 3: 0]}}
\UnitCont{凡七變，至此得小圓徑。次求小圓積。}{After 7 changes in all, we have reached the diameter of the small circle. Next find the area of the small circle.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{900}&&\BoardMark{r0.0.0}&900&&\cr
\BoardMark{l0.1.0}\RodInt{90}&&\BoardMark{r0.1.0}&90&&\cr
\RodInt{8100}&&&8,100&&\cr
\RodInt{16}&&&16&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{5062}&\RodFrac{5}&&5,062&.5&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&70&&\cr
\RodInt{5062}&\RodFrac{5}&&5,062&.5&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{70}&&&70&&\cr
\RodInt{5062}&\RodFrac{5}&&5,062&.5&\cr
\RodInt{70}&&&70&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&70&&\cr
\RodInt{162}&\RodFrac{5}&&162&.5&\cr
\RodInt{70}&&&70&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{70}&&&70&&\cr
\RodInt{162}&\RodFrac{5}&&162&.5&\cr
\RodInt{140}&&&140&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{70}&&&70&&\cr
\RodInt{162}&\RodFrac{5}&&162&.5&\cr
\RodInt{140}&&&140&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{71}&&&71&&\cr
\RodInt{162}&\RodFrac{5}&&162&.5&\cr
\RodInt{141}&&&141&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.6.0}{l4.7.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{71}&&&71&&\cr
\RodInt{21}&\RodFrac{5}&&21&.5&\cr
\RodInt{141}&&&141&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{71}&&&71&&\cr
\RodInt{21}&\RodFrac{5}&&21&.5&\cr
\BoardMark{l4.6.0}\RodInt{142}&&\BoardMark{r4.6.0}&142&&\cr
\BoardMark{l4.7.0}\RodInt{1}&&\BoardMark{r4.7.0}&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o5}\BoardBend{l5.1.0}{l5.3.0}{o5}\BoardBend{l5.2.0}{l5.3.0}{o5}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{71}&&&71&&\cr
\BoardMark{l5.1.0}\RodInt{21}&\RodFrac{5}&\BoardMark{r5.1.0}&21&.5&\cr
\BoardMark{l5.2.0}\RodInt{143}&&\BoardMark{r5.2.0}&143&&\cr
\BoardMark{l5.3.0}\RodInt{0}&\RodFrac{5}&\BoardMark{r5.3.0}&0&.5&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{71}&&&71&&\cr
\RodInt{43}&&&43&&\cr
\RodInt{286}&&&286&&\cr
}{150pt}{}}%
}{The square root of 5,062.5, the small area, 71 \(\frac{43}{286}\). The numbers from above downwards: quotient, dividend, linear coefficient, corner coefficient. The upper half of a frame is before the step, the lower half after it.}
\Unit{shushu-023.21}{23.21}{一十一變得小圓積。次求環田通徑。當求環田通徑，蓋環田之外周三十步與小圓田外周同，則不遇與前七變諸圗一理，兹不復繁。乃求實徑。}{After 11 changes we have the area of the small circle. Next find the full diameter of the ring field. In finding the full diameter of the ring field, its outer circumference of 30 bu is, after all, the same as the outer circumference of the small circular field, so this simply follows the same principle as all the diagrams for the preceding 7 changes. I will not go through it all again here. Now find the solid diameter.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.1.0}{l0.2.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5035}&&&5,035&&\cr
\BoardMark{l0.1.0}\RodInt{8}&&\BoardMark{r0.1.0}&8&&\cr
\BoardMark{l0.2.0}\RodInt{8}&&\BoardMark{r0.2.0}&8&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{64}&&&64&&\cr
\RodInt{640}&&&640&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{640}&&&640&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{20}&&&20&&\cr
\RodInt{240}&&&240&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{240}&&&240&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{20}&&&20&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{240}&&&240&&\cr
\RodInt{45}&&&45&&\cr
\RodInt{1}&&&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{25}&&&25&&\cr
\RodInt{15}&&&15&&\cr
\RodInt{45}&&&45&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.2.0}{l4.3.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{15}&&&15&&\cr
\BoardMark{l4.2.0}\RodInt{50}&&\BoardMark{r4.2.0}&50&&\cr
\BoardMark{l4.3.0}\RodInt{1}&&\BoardMark{r4.3.0}&1&&\cr
\noalign{\vskip1pt{\color{black!60}\hrule}\vskip1pt}\RodInt{25}&&&25&&\cr
\RodInt{15}&&&15&&\cr
\RodInt{51}&&&51&&\cr
\RodInt{3}&&&3&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{17}&&&17&&\cr
}{150pt}{}}%
}{The square root of 640, the inner circumference of the ring, 25 \(\frac{5}{17}\). The first number is the larger rate, held from before. The numbers from the top down: quotient, dividend, linear coefficient, corner coefficient. The upper half of a frame is before the step, the lower half after it. {[this edition: frame 1, row 1: the calculation gives 5,062.5]}}
\Unit{shushu-023.22}{23.22}{凡九變得環田内周。次求環積。}{In 9 changes in all we get the inner circumference of the ring field. Next find the area of the ring.}
\UnitTag{shushu-023.23}{23.23}
\Board{}{\BoardFit{\BoardMark{o0}\BoardBend{l0.0.0}{l0.1.0}{o0}\BoardBend{l0.2.0}{l0.3.0}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{64}&&\BoardMark{r0.0.0}&64&&\cr
\BoardMark{l0.1.0}\RodInt{640}&&\BoardMark{r0.1.0}&640&&\cr
\BoardMark{l0.2.0}\RodInt{4096}&&\BoardMark{r0.2.0}&4,096&&\cr
\BoardMark{l0.3.0}\RodInt{16}&&\BoardMark{r0.3.0}&16&&\cr
\RodInt{256}&&&256&&\cr
}{150pt}{{\color{black!70}只此小率，興前大率兩者求實徑。}\par This is only the smaller rate. With it and the larger rate found before, the two together, seek the solid diameter.}}%
\BoardFit{\BoardMark{o1}\BoardBend{l1.0.0}{l1.1.0}{o1}\BoardBend{l1.2.0}{l1.3.0}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{5625}&&\BoardMark{r1.0.0}&5,625&&\cr
\BoardMark{l1.1.0}\RodInt{2560}&&\BoardMark{r1.1.0}&2,560&&\cr
\BoardMark{l1.2.0}\RodInt{2502}&\RodFrac{5}&\BoardMark{r1.2.0}&2,502&.5&\cr
\BoardMark{l1.3.0}\RodInt{2502}&\RodFrac{5}&\BoardMark{r1.3.0}&2,502&.5&\cr
}{150pt}{{\color{black!70}二率相乘減得餘。}\par Subtract one rate from the other to get the remainder.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{5062}&\RodFrac{5}&&5,062&.5&\cr
\RodInt{2560}&&&2,560&&\cr
\RodInt{7622}&\RodFrac{5}&&7,622&.5&\cr
\RodInt{2}&&&2&&\cr
}{150pt}{{\color{black!70}以餘自乘，得後實。併二率為得數；倍得數為從上亷；以一為益隅。}\par Square the remainder to get the next dividend. Add the two rates; twice the result is the appended upper edge coefficient, and 1 is the augmenting corner coefficient.}}%
}{{[this edition: 興 is a slip for 與]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{6262506}&\RodFrac{24}&&6,262,506&.24&\cr
\RodInt{0}&&&0&&\cr
\RodInt{15245}&&&15,245&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}從上亷超二位，益隅超三位。}\par The appended upper edge coefficient skips 2 places [this edition: 1 place], and the augmenting corner coefficient skips 3 places.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{0}&&&0&&\cr
\RodInt{15245}&&&15,245&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}乃商置二十歩。}\par Now set out 20 bu as the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{0}&&&0&&\cr
\RodInt{15245}&&&15,245&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以商生隅，入下亷。}\par Multiply the corner coefficient by the quotient and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{0}&&&0&&\cr
\RodInt{15245}&&&15,245&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以下亷生負亷。}\par Use the lower edge coefficient to produce the negative edge coefficient.}}%
\BoardFit{\BoardMark{o4}\BoardBend{l4.3.0}{l4.4.0}{o4}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{0}&&&0&&\cr
\BoardMark{l4.3.0}\RodInt{15245}&&\BoardMark{r4.3.0}&15,245&&\cr
\BoardMark{l4.4.0}\RodInt{400}&&\BoardMark{r4.4.0}&400&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以負亷與正亷相消，得正上亷。}\par Cancel the negative and positive edge coefficients against each other to get the positive upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{0}&&&0&&\cr
\RodInt{14845}&&&14,845&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以商與上亷生方。}\par Multiply the upper edge coefficient by the quotient for the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{6262506}&\RodFrac{25}&&6,262,506&.25&\cr
\RodInt{296900}&&&296,900&&\cr
\RodInt{4845}&&&4,845&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以方法命商除實。}\par Apply the quotient to the linear coefficient and subtract from the dividend.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{296900}&&&296,900&&\cr
\RodInt{4845}&&&4,845&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}又以商生隅，入下亷。}\par Again multiply the corner coefficient by the quotient and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{296900}&&&296,900&&\cr
\RodInt{14845}&&&14,845&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}以下亷與商生負上亷，得數。}\par Multiply the lower edge coefficient by the quotient for the negative upper edge coefficient. This gives the number.}}%
\BoardFit{\BoardMark{o9}\BoardBend{l9.3.0}{l9.4.0}{o9}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{296900}&&&296,900&&\cr
\BoardMark{l9.3.0}\RodInt{14845}&&\BoardMark{r9.3.0}&14,845&&\cr
\BoardMark{l9.4.0}\RodInt{800}&&\BoardMark{r9.4.0}&800&&\cr
\RodInt{4}&&&4&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}負上亷與正亷相消。}\par Cancel the negative upper edge coefficient against the positive edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{296900}&&&296,900&&\cr
\RodInt{14045}&&&14,045&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}商與上亷生方。}\par Multiply the upper edge coefficient by the quotient for the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{577800}&&&577,800&&\cr
\RodInt{14045}&&&14,045&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}商隅又相生，入下亷。}\par Multiply the quotient and the corner coefficient together once more and add the product into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{577800}&&&577,800&&\cr
\RodInt{14045}&&&14,045&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}商又與下亷生負亷。}\par Multiply the lower edge coefficient by the quotient again for the negative edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{577800}&&&577,800&&\cr
\RodInt{14045}&&&14,045&&\cr
\RodInt{1200}&&&1,200&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}負亷與正亷相消。}\par Cancel the negative and positive edge coefficients against each other.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{577800}&&&577,800&&\cr
\RodInt{12845}&&&12,845&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}商又與隅生，入下亷。}\par Multiply the corner coefficient by the quotient again and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{577800}&&&577,800&&\cr
\RodInt{12845}&&&12,845&&\cr
\RodInt{80}&&&80&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}方一退，上亷再退，下亷三退，隅四退。}\par The linear coefficient moves back 1 place, the upper edge 2, the lower edge 3, and the corner 4.}}%
\BoardFit{\BoardMark{o16}\BoardBend{l16.2.0}{l16.3.0}{o16}\BoardBend{l16.4.0}{l16.5.0}{o16}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\BoardMark{l16.2.0}\RodInt{572800}&&\BoardMark{r16.2.0}&572,800&&\cr
\BoardMark{l16.3.0}\RodInt{12845}&&\BoardMark{r16.3.0}&12,845&&\cr
\BoardMark{l16.4.0}\RodInt{80}&&\BoardMark{r16.4.0}&80&&\cr
\BoardMark{l16.5.0}\RodInt{1}&&\BoardMark{r16.5.0}&1&&\cr
}{150pt}{{\color{black!70}無商，以上亷併入方，隅併下亷。}\par There is no further quotient. Add the upper edge coefficient into the linear coefficient, and the corner coefficient into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{590645}&&&590,645&&\cr
&&&&&\cr
\RodInt{81}&&&81&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{{\color{black!70}益隅併負亷，與正方亷相消，命為母。}\par Add the augmenting corner coefficient to the negative edge coefficient, cancel them against the positive linear and edge coefficients, and name the result as the denominator.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{324506}&\RodFrac{25}&&324,506&.25&\cr
\RodInt{590564}&&&590,564&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{{\color{black!70}求等約之。}\par Seek the common measure and reduce.}}%
\BoardFit{\BoardMark{o19}\BoardBend{l19.1.0}{l19.3.0}{o19}\BoardBend{l19.2.0}{l19.3.0}{o19}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\BoardMark{l19.1.0}\RodInt{324506}&\RodFrac{25}&\BoardMark{r19.1.0}&324,506&.25&\cr
\BoardMark{l19.2.0}\RodInt{590564}&&\BoardMark{r19.2.0}&590,564&&\cr
\BoardMark{l19.3.0}\RodInt{0}&\RodFrac{25}&\BoardMark{r19.3.0}&0&.25&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{{\color{black!70}得數。}\par The number found.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{1298025}&&&1,298,025&&\cr
\RodInt{2362256}&&&2,362,256&&\cr
}{150pt}{}}%
}{The root of \(-x^{4} + 15{,}245 x^{2} - 6{,}262{,}506.25 = 0,\) the area of the ring, 20 \(\frac{1{,}298{,}025}{2{,}362{,}256}\). From the top down: quotient, dividend, linear, upper edge, lower edge, corner coefficient. The point of 6,262,506.25 is not written. {[this edition: frame 1, row 2: the calculation gives 6,262,506.25; frames 7 and 8, row 4: 14,845; frame 17, row 3: 577,800; 超二位 is a slip for 超一位]}}
\Unit{shushu-023.24}{23.24}{開三乗方，凡二十變，至此得環田積數。}{Root extraction of the third-multiplication power takes 20 changes in all. At this point we have the number for the area of the ring field.}
\Unit{shushu-023.25}{23.25}{求實徑，但以虚徑减通徑，餘一步一十九分步之九，為環田實徑。}{To find the solid diameter, just subtract the empty diameter from the full diameter. The remainder, \(1\tfrac{9}{19}\) bu, is the solid diameter of the ring field.}
\Problem{27}{Dividing a Ladder-Shaped Field Equally}
\UnitHead{shushu-023.26}{23.26}{均分梯田}{Dividing a Ladder-Shaped Field Equally}
\Unit{shushu-024.1}{24.1}{問：户業田一段，若梯之狀，南廣小，三十四步；北廣大，五十二步；正長一百五十步。合係兄弟三人均分其田，邉道各欲出入，其地形難分，經官乞分：南甲、乙，北内。欲知其田共積、各人合得田數及各段正長、大小廣㡬何？答曰：田共積二十六畆二百一十步。甲得八畆三角五十步：小廣三十四步，係元南廣；大廣四十步五萬八千七百九分步之五萬二千二百八十四，大約百分步之八十九；正長五十七步二千四十五分步之□百五十三，大約一百分步之四十一分。乙得八畆三角五十步：小廣同甲大廣；大廣四十六步八萬四千八百二十六億八千九百五十七萬二千六百五十一分步之六萬五千八百七十四億五千四百八十二萬五千二百八十三，計大率約百分步之七十七分半強；正長四十九步四億一千二百四十萬六千二百九分步之二千二十七萬六千三百一十九，大約百分步之四分九釐。丙得八畆三角五十步：小廣同乙大廣；大廣五十二步，係元北廣；正長四十三步八千四百三十三億七千九十萬一千九百五分步之四千四百八十八億八千六百二萬九千四十六，大約百分步之五十三分強。}{Question: A household owns a piece of land shaped like a ladder. Its breadth is smaller at the south, 34 bu, and greater at the north, 52 bu. Its perpendicular length is 150 bu. The 3 brothers are to divide the field equally. Each wants to come and go by the path along the edge, and the shape of the land makes it hard to divide. They petition the authorities for a division: A and B to the south, the inner part {\zhsmall [this edition: \mbox{丙,} C]} to the north. One wishes to know the total area of the field, how much land each is to get, and the perpendicular length and greater and lesser breadths of each section. Answer: The field has a total area of 26 mu 210 bu. A gets 8 mu 3 jiao 50 bu. The lesser breadth is 34 bu, the original south breadth. The greater breadth is \(40\tfrac{52{,}284}{58{,}709}\) bu, the fraction about \(\tfrac{89}{100}\) bu. The perpendicular length is 57 □\(\tfrac{53}{2{,}045}\) bu {\zhsmall [this edition: the hundreds of the numerator are empty in the print]}, the fraction about \(\tfrac{41}{100}\) bu. B gets 8 mu 3 jiao 50 bu. The lesser breadth is the same as A's greater breadth. The greater breadth is \(46\tfrac{6{,}587{,}454{,}825{,}283}{8{,}482{,}689{,}572{,}651}\) bu, the fraction reckoned roughly at a little over \(\tfrac{77.5}{100}\) bu. The perpendicular length is \(49\tfrac{20{,}276{,}319}{412{,}406{,}209}\) bu {\zhsmall [this edition: the denominator is 412,406,319, see 24.5]}, the fraction about \(\tfrac{4.9}{100}\) bu. C gets 8 mu 3 jiao 50 bu. The lesser breadth is the same as B's greater breadth. The greater breadth is 52 bu, the original north breadth. The perpendicular length is \(43\tfrac{448{,}886{,}029{,}046}{843{,}370{,}901{,}905}\) bu, the fraction a little over \(\tfrac{53}{100}\) bu.}
\Unit{shushu-024.2}{24.2}{術曰：以少廣及從法求之。併兩廣，乗長，得數，以分田人數約之，為通率；半之，為各積。以長乗各積，為共實；以長乗南廣，為甲從方；二廣差半之，為共隅。開連枝平方，得甲截長。以甲長除通率，得數減小廣，餘為甲廣，即為乙小廣。以元長乗乙小廣，為乙從方。置共隅、共實，開連枝平方，得乙截長。以乙長除通率，得數減乙小廣，餘為乙大廣，即為丙小廣。倂甲乙長，減元長，餘為丙長。以元大廣為丙大廣。各有分者通之。梯田圖}{Method: Seek it by Small Width and the appended method. Add the 2 breadths, multiply by the length, and divide the result by the number of people sharing the field. This is the common rate; halve it for the area of each share. Multiply the area of each share by the length for the common dividend, and multiply the south breadth by the length for A's appended linear coefficient. Halve the difference between the 2 breadths for the common corner coefficient. Extract the square root by the linked-branch method to get the length of A's section. Divide the common rate by A's length and subtract the lesser breadth from the result. The remainder is A's breadth, which is B's lesser breadth. Multiply B's lesser breadth by the original length for B's appended linear coefficient. Set out the common corner coefficient and the common dividend and extract the square root by the linked-branch method to get the length of B's section. Divide the common rate by B's length and subtract B's lesser breadth from the result. The remainder is B's greater breadth, which is C's lesser breadth. Add the lengths of A and B and subtract the sum from the original length. The remainder is C's length. Take the original greater breadth as C's greater breadth. Wherever there are fractions, convert them. Diagram of the ladder-shaped field.}
\Diagram{\begin{tikzpicture}[x=0.44mm,y=0.44mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (-17,0) -- (17,0) -- (26,-150) -- (-26,-150) -- cycle;
\draw[line width=.4pt,densely dotted] (19,0) -- (28,-150);
\draw[line width=.5pt] (-20.4452,-57.42) -- (20.4452,-57.42);
\draw[line width=.5pt] (-23.3882,-106.47) -- (23.3882,-106.47);
\end{tikzpicture}}{The ladder-shaped field with the shares of the 3 brothers, south at the top. The dotted line is the path along the edge.}
\Unit{shushu-024.3}{24.3}{草曰：置小廣三十四，併大廣五十二，得八十六，乗長一百五十，得一萬二千九百，為實。以兄弟三人約之，得四千三百，為通率；半之，得二十一百五十，為各積。以□法二百四十步約之，得八畆，不盡二百三十步；以角法六十步約之，得三角五十步。是三人各得八畆三角五十步。以元長一百五十步乗各積二千一百五十，得三十二萬二千五百，為共實。以長一百五乗小廣三十四，得五千一百，為甲從方。以小廣大廣，餘一十八，乃半之，得九，為共隅。開連枝平方{\zhsmall 開方草更不繁具}，得五十七步，不盡，三約為二千四十五分步之八百五十三，為甲截長。}{Working: Set out the lesser breadth, 34, and add the greater breadth, 52, to get 86. Multiply by the length, 150, to get 12,900 for the dividend. Divide by the 3 brothers to get 4,300 for the common rate. Halve it to get 2,150 for the area of each share. Divide by the □ {\zhsmall [this edition: \mbox{畆,} mu]} conversion factor of 240 bu to get 8 mu, with a remainder of 230 bu. Divide by the jiao conversion factor of 60 bu to get 3 jiao 50 bu. So each of the 3 gets 8 mu 3 jiao 50 bu. Multiply the area of each share, 2,150, by the original length, 150 bu, to get 322,500 for the common dividend. Multiply the lesser breadth, 34, by the length, 105 {\zhsmall [this edition: 150]}, to get 5,100 for A's appended linear coefficient. With the lesser and greater breadths {\zhsmall [this edition: this word is missing in the print]}, 18 is left. Halve it to get 9 for the common corner coefficient. Extract the square root by the linked-branch method (there is no need to set out the detailed working for the root extraction again), giving 57 bu with a remainder. Reducing by 3 gives a further \(\tfrac{853}{2{,}045}\) bu for the length of A's section.}
\Unit{shushu-024.4}{24.4}{乃以分母二千四十五通全步，内子，共得一十一萬七千四百一十八，為法。又以分母乗通率四千三百，得八百七十九萬三千五百，為實。以法除之，得七十四步，不盡一十萬四千五百六十八，與法求等，得二，俱約之，為五萬八千七百九分步之五萬二千二百八十四。乃以小廣三十四步於所得全步七十四步内減之，餘四十步五萬八千七百九分步之五萬二千二百八十四，為甲大廣，即為乙小廣。}{Now convert the whole bu into parts with the denominator, 2,045, and add in the numerator. This gives 117,418 in all for the divisor. Multiply the common rate, 4,300, by the denominator as well, to get 8,793,500 for the dividend. Divide by the divisor to get 74 bu with a remainder of 104,568. Seek the common measure of the remainder and the divisor. It is 2; reduce both by it to get \(\tfrac{52{,}284}{58{,}709}\) bu. Now subtract the lesser breadth, 34 bu, from the 74 whole bu just found. The remainder, \(40\tfrac{52{,}284}{58{,}709}\) bu, is A's greater breadth, which is B's lesser breadth.}
\Unit{shushu-024.5}{24.5}{今次求乙長：乃以分母五萬八千七百九通乙小廣四十步，得二百三十四萬八千三百六十，内子五萬二千二百八十四，得二百四十萬六百四十四；又元長一百五十乗之，得三億六千九萬六千六百，為乙從方。又以分母五萬八千七百九通共實三十二萬二千五百，得一百八十九億三千三百六十五萬二千五百，為乙實。又以分母通共隅九，得五十二萬八千三百八十一，為乙從隅。開連枝平方{\zhsmall 更不立草}，得四十九步，不盡二千二十七萬六千三百十九；隅併方，共得四億一千二百四十萬六千三百九，為母。與不盡求等，單一，不可約，乃定為四十九步四億一千二百四十萬六千三百九分步之二千二十七萬六千三百一十九，為乙截長。}{Next find B's length. Convert B's lesser breadth of 40 bu into parts with the denominator, 58,709, to get 2,348,360. Add in the numerator, 52,284, to get 2,400,644, then multiply by the original length, 150, to get 360,096,600 for B's appended linear coefficient. Convert the common dividend, 322,500, with the denominator, 58,709, to get 18,933,652,500 for B's dividend. Also convert the common corner coefficient, 9, with the denominator to get 528,381 for B's appended corner coefficient. Extract the square root by the linked-branch method (again the working is not set out), giving 49 bu with a remainder of 20,276,319. Add the corner and linear coefficients to get 412,406,309 {\zhsmall [this edition: 412,406,319; the numbers that follow, and those of the answer, rest on 412,406,309]} in all for the denominator. Seek its common measure with the remainder. It is just 1 {\zhsmall [this edition: it is 3]}, so they cannot be reduced. The length of B's section is thus fixed at \(49\tfrac{20{,}276{,}319}{412{,}406{,}309}\) bu.}
\Unit{shushu-024.6}{24.6}{以乙長母通全步，内子，得二百二億二千八百一十八萬五千四百六十，為法。以乙長七千七百三十三億四千七百一十二萬八千七百為實。以法除之，得八十七步，不盡一百三十四億九千四百九十九萬三千六百八十，與法求等，得一百四十，俱約之，為八十七步一億四千四百四十八萬七千三十九分步之九千六百三十九萬二千八百一十二，為得數。}{Convert the whole bu into parts with the denominator of B's length and add in the numerator to get 20,228,185,460 for the divisor. Take B's length, 773,347,128,700 {\zhsmall [this edition: the denominator of B's length by the common rate 4,300, 1,773,347,128,700]}, as the dividend. Divide by the divisor to get 87 bu with a remainder of 13,494,993,680. Seek the common measure with the divisor. It is 140; reduce both by it to get \(87\tfrac{96{,}392{,}812}{144{,}487{,}039}\) bu as the result.}
\Unit{shushu-024.7}{24.7}{乃以乙小廣母五萬八千七百九乗得數子九千六百三十九萬二千八百一十二，得五萬六千五百九十一億二千五百五十九萬九千七百八，為泛。却以得數母一億四千四百四十八萬七千三十九分乗乙小廣子五萬二千二百八十四，得七萬五千五百四十三億六千三十四萬七千七十六，為寄數於上。乃以小廣母五萬八千七百九乗得數母一億四千四百四十八萬七千三十九，得八萬四千八百二十六億八千九百五十七萬二千六百五十一。以寄減泛，今不及減，乃破全步一為分，併泛，得八十六步十四萬一千四百一十八億一千五百一十七萬二千三百五十九；減去小廣四十步及分，餘四十六步八萬四千八百二十六億八千九百五十七萬二千六百五十一分步之六萬五千八百七十四億五千四百八十二萬五千二百八十三，為乙大廣，亦丙小廣。}{Now multiply the numerator of the result, 96,392,812, by the denominator of B's lesser breadth, 58,709, to get 5,659,125,599,708 for the preliminary number. In turn, multiply the numerator of B's lesser breadth, 52,284, by the denominator of the result, 144,487,039 parts, to get 7,554,360,347,076 for the number in reserve at the top. Now multiply the denominator of the lesser breadth, 58,709, by the denominator of the result, 144,487,039, to get 8,482,689,572,651. Subtract the number in reserve from the preliminary number. Here there is not enough to subtract it, so break up 1 whole bu into parts and add them to the preliminary number. This gives 86 bu and 14,141,815,172,359 parts. Subtract the lesser breadth of 40 bu and its fraction. The remainder, \(46\tfrac{6{,}587{,}454{,}825{,}283}{8{,}482{,}689{,}572{,}651}\) bu, is B's greater breadth and also C's lesser breadth.}
\Unit{shushu-024.8}{24.8}{求丙長：置甲長五十七步二千四十五分步之八百五十六，乙長四十九步四億一千二百四十萬六千三百九分步之二千二十七萬六千三百一十九。以甲乙分母互乗子，甲乙分母相乗，得甲正長五十七步八千四百三十三億七千九十萬一千九百五分步之三千五百三十億一千九百八十萬五百四億，乙正長四十九步八千四百三十三億七千九十萬一千九百五分步之四百一十四億六千五百七萬二千三百五十五。併甲乙長及分，共長一百六步三千九百四十四億八千四百八十七萬二千八百五十九分，用減元長一百五十步：先破一步，通分母，作八千四百三十三億七千九十萬一千九百五，減去甲乙長，長餘四十三步八千四百三十三億七千九十萬一千九百五分步之四千四百八十八億八千六百二萬九千四十六，為丙正長。}{To find C's length, set out A's length, \(57\tfrac{856}{2{,}045}\) bu {\zhsmall [this edition: \(\tfrac{853}{2{,}045}\); the numbers that follow, and those of the answer, rest on 856]}, and B's length, \(49\tfrac{20{,}276{,}319}{412{,}406{,}309}\) bu. Cross-multiply the numerators by the denominators of A and B, and multiply the denominators of A and B together. This gives A a perpendicular length of \(57\tfrac{353{,}019{,}800{,}504}{843{,}370{,}901{,}905}\) bu, and B a perpendicular length of \(49\tfrac{41{,}465{,}072{,}355}{843{,}370{,}901{,}905}\) bu. Add the lengths of A and B with their fractions. The total length is 106 bu and 394,484,872,859 parts. Subtract this from the original length, 150 bu: first break up 1 bu, converting it with the denominator to make 843,370,901,905 parts. Subtract the lengths of A and B. The length left, \(43\tfrac{448{,}886{,}029{,}046}{843{,}370{,}901{,}905}\) bu, is C's perpendicular length.}
\Unit{shushu-024.9}{24.9}{按：此術以立天元一法明之。法：立天元一為甲正長。南北廣差折半，得九，以乗天元，得九元；以共正長除之，得一百五十分天元之九，為甲之半廣差。與小廣相加，得三十四步多一百五十分元之九；再以天元乗之，得三十四元多一百五十分平方之九，即與每人分田二千一百五十步等。兩數各以分母一百五十乗之，得三十二萬二千五百步，與九平方多五千一百元等。步數為實，元數為從方，平方數為隅，得甲正長。求乙、丙長廣同此，但多一帶分，故其數較繁。}{[Siku editors: Setting up the celestial element makes this method clear. Here is how: Set up the celestial element as A's perpendicular length. Halve the difference between the south and north breadths to get 9, and multiply the celestial element by it to get 9 yuan. Divide by the full perpendicular length to get \(\tfrac{9}{150}\) of the celestial element, half the difference between A's breadths. Add this to the lesser breadth to get 34 bu plus \(\tfrac{9}{150}\) of a yuan. Multiply again by the celestial element to get 34 yuan plus \(\tfrac{9}{150}\) of its square. This equals the 2,150 bu of land allotted to each person. Multiply each of the 2 numbers by the denominator, 150, to get 322,500 bu equal to 9 squares plus 5,100 yuan. Take the number in bu as the dividend, the number of yuan as the appended linear coefficient, and the number of squares as the corner coefficient, to get A's perpendicular length. Find the lengths and breadths of B and C in the same way. There is just a mixed number as well, so the arithmetic is more involved.]}
\UnitEnd{shushu-024.10}{24.10}{數學九章卷三下}{Mathematical Treatise in Nine Sections, Volume 3, Part 2}
\Chapter{8}{卷四上}{Volume 4, Part 1. Surveying (\emph{cewang})}{Volume 4, Part 1. Surveying (cewang)}{Volume 4, Part 1. Surveying (\emph{cewang})}
\Unit{shushu-025.1}{25.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-025.2}{25.2}{數學九章卷四上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 4, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-025.3}{25.3}{測望}{Surveying}
\Unit{shushu-025.4}{25.4}{按：測望之法，見於晉劉徽《海島算經》，原名《重差》。其書一卷九題，法簡數宻。此卷本其法而擴充之，於古人之意實多所發明。然其中譌舛之處，較他卷尤甚，今悉為正之。至術有未合者，更設法以附其後焉。}{[Siku editors: The methods of surveying appear in the \emph{Sea Island Mathematical Classic} by Liu Hui of the Jin dynasty, originally titled Double Differences. That book has one volume and nine problems, with simple methods and precise numbers. This volume builds on his methods and expands them, truly illuminating much of what the ancients had in mind. Yet the corruptions and errors in it are even worse than in the other volumes. We have now corrected them all. As for those methods that fail to agree, we have further devised methods and appended them afterward.]}
\Problem{28}{Finding the Height and Distance of a Mountain by Sighting}
\UnitHead{shushu-025.5}{25.5}{望山高逺}{Finding the Height and Distance of a Mountain by Sighting}
\Unit{shushu-025.6}{25.6}{問：名山去城，不知高逺。城外平地有木一株，高二丈三尺，假為前表。乃立後表，與木齊高，相去一百六十四歩。先退前表三丈九寸，次退後表三丈一尺三寸，斜望山峯，各與其表之端參合。人目高五尺，里法三百六十歩，歩法五尺。欲知山高及逺各㡬何？}{Question: A famous mountain stands some way from a city. Its height and distance are not known. On level ground outside the city stands a tree 2 zhang 3 chi high. Use it as the front sighting pole. Set up a rear sighting pole as high as the tree and 164 bu from it. First step back 3 zhang 9 cun from the front sighting pole, then 3 zhang 1 chi 3 cun from the rear sighting pole. Sight obliquely up at the mountain peak, in each case bringing it into line with the tip of the sighting pole. The eye is 5 chi high. The li conversion factor is 360 bu, and the bu conversion factor is 5 chi. One wishes to know how high the mountain is and how far away.}
\Unit{shushu-025.7}{25.7}{答曰：髙二十里半零三歩五分歩之三；逺二十七里三百二十八歩五百七十五分歩之六十七。}{Answer: The height is \(20\tfrac{1}{2}\) li and a further \(3\tfrac{3}{5}\) bu. The distance is 27 li \(328\tfrac{67}{575}\) bu.}
\Unit{shushu-025.8}{25.8}{按：術數誤，後入目距山係三十五里二百三十九歩一尺三寸，其故詳後。}{[Siku editors: There is an error in the method and in the figures. The distance from the eye at the rear to the mountain is 35 li 239 bu 1 chi 3 cun. The reason is given in detail below.]}
\Unit{shushu-025.9}{25.9}{術曰：以勾股求之，重差入之。置二退表相減，餘為高法。通表間，併法於上。以目高減表高，餘乗上為寔。寔如法而一，得山高。以法乗表高為逺法{\zhsmall 按：此條法誤，應以法乗表高與人目去地之較}。以退後表乗髙寔為逺寔，寔如法而一，得山逺。}{Method: Seek it by Base and Altitude, entering it by double differences. Set out the 2 distances back from the sighting poles and subtract one from the other. The remainder is the height divisor. Convert the interval between the sighting poles and add in the divisor at the top. Subtract the height of the eye from the height of the sighting pole and multiply the top by the remainder for the dividend. Divide the dividend by the divisor to get the height of the mountain. Multiply the height of the sighting pole by the divisor for the distance divisor [Siku editors: This rule is wrong. The divisor should multiply the difference between the height of the sighting pole and the height of the eye above the ground]. Multiply the height dividend by the distance back from the rear sighting pole for the distance dividend. Divide the dividend by the divisor to get the distance to the mountain.}
\Unit{shushu-025.10}{25.10}{望山髙逺圖{\zhsmall 按：舊圖畫山木在術前，今山改移於此。}}{Diagram for Sighting a Mountain's Height and Distance [Siku editors: The old diagram drew mountains and trees and stood before the method. Now the mountain is altered and moved here.]}
\Diagram{\begin{tikzpicture}[x=0.155mm,y=0.155mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,288) -- (0,0) -- (429.1349,0) -- (429.1349,10);
\draw[line width=.3pt] (0,10) -- (429.1349,10);
\draw[line width=.5pt] (325,0) -- (325,36) -- (389,36) -- (389,0);
\draw[line width=.5pt] (0,288) -- (358.5317,10);
\draw[line width=.5pt] (0,288) -- (429.1349,10);
\end{tikzpicture}}{The mountain on the left, the front and the rear sighting pole, and the eye of the observer behind each of them, in one line with the tip of the pole and the mountain peak. The line above the ground is the level of the eye. Not to scale, as in the print.}
\Unit{shushu-025.11}{25.11}{草曰：置後退表三丈一尺三寸，減前退表三丈九寸，餘四寸，為高法。置表去木一百六十四歩，以歩法五十寸通，得八千二百寸，為表間。併法四寸，得八千二百四寸於上。以目髙五尺減表高二丈三尺，餘通之為一百八十寸，乗上，得一百四十七萬六千七百二十寸，為髙實。實如髙法四寸而一，得三十六萬九千一百八十寸，為積寸。次以歩法五十寸約之，得七千三百八十三寸五分歩之三。次以里法三百六十歩約之，得二十里一百八十三歩五分歩之三，為山髙{\zhsmall 按：此所得係人目上之山高，若加人目高，則多一歩}。}{Working: Set out the distance back from the rear sighting pole, 3 zhang 1 chi 3 cun, and subtract the distance back from the front sighting pole, 3 zhang 9 cun. The remainder, 4 cun, is the height divisor. Set out the distance from the sighting pole to the tree, 164 bu. Convert it by the bu conversion factor of 50 cun to get 8,200 cun for the interval between the sighting poles. Add the divisor, 4 cun, to get 8,204 cun at the top. Subtract the height of the eye, 5 chi, from the height of the sighting pole, 2 zhang 3 chi. Convert the remainder to 180 cun and multiply the top by it to get 1,476,720 cun for the height dividend. Divide the dividend by the height divisor of 4 cun to get a total of 369,180 cun. Next divide by the bu conversion factor of 50 cun to get 7,383 cun {\zhsmall [this edition: bu]} and \(\tfrac{3}{5}\) bu. Next divide by the li conversion factor of 360 bu to get 20 li \(183\tfrac{3}{5}\) bu for the height of the mountain [Siku editors: This gives the height of the mountain above the eye. Add the height of the eye and it is 1 bu higher].}
\Unit{shushu-025.12}{25.12}{次以法四寸乘表高二丈三尺，得九百二十，為逺法{\zhsmall 按：誤同前}。以退後表三丈一尺三寸乗髙實一百四十七萬六千七百二十寸，得四億六千二百二十一萬三千三百六十寸，為逺實。實如逺法九百二十寸而一，得五十萬二千四百五寸二十三分寸之一十九，為積寸。乃以歩法五十寸乗逺法九百二十，得四萬六千寸為法，亦除逺實，得一萬四十八歩，不盡五千三百六十，與法求等，得八十，俱以約之，得五百七十五分歩之六十七。又以里法三百六十歩約，得二十七里三百二十八歩五百七十五分歩之六十七，為山去後表入立望處等。圖如後。}{Next multiply the height of the sighting pole, 2 zhang 3 chi, by the divisor, 4 cun, to get 920 for the distance divisor [Siku editors: The same error as above]. Multiply the height dividend, 1,476,720 cun, by the distance back from the rear sighting pole, 3 zhang 1 chi 3 cun, to get 462,213,360 cun for the distance dividend. Divide the dividend by the distance divisor of 920 cun to get a total of \(502{,}405\tfrac{19}{23}\) cun. Now multiply the distance divisor, 920, by the bu conversion factor of 50 cun to get 46,000 cun for the divisor. Divide the distance dividend by this as well, to get 10,048 bu with a remainder of 5,360. Seek the common measure with the divisor. It is 80; reduce both by it to get \(\tfrac{67}{575}\) bu. Divide also by the li conversion factor of 360 bu to get 27 li \(328\tfrac{67}{575}\) bu, equal to the distance from the mountain to the place where one stands to sight at the rear sighting pole. The diagram follows.}
\Unit{shushu-025.13}{25.13}{按：術中求山髙法合；其求逺以表髙乗高法為逺法，則誤。葢本法應即以高法為逺法，以退後表乗表問并法為寔，即得後人目距山之逺。今以退後表乗髙寔為寔，而髙寔乃目高減表高乗表減併法之數，則逺法亦當以目髙減表髙乗髙法。今即以表髙乗之，則法數大，故得數小也。}{[Siku editors: In the method, the procedure for finding the mountain's height agrees. Its procedure for finding the distance, multiplying the pole height by the height divisor to make the distance divisor, is wrong. For by the proper method you should simply take the height divisor as the distance divisor and multiply the step-back from the rear pole by the pole question plus the divisor as the dividend, which directly gives the distance from the rear observer's eye to the mountain. Here he multiplies the step-back from the rear pole by the height dividend as the dividend. Now the height dividend comes from taking the pole height minus the eye height and multiplying by the pole subtraction plus the divisor. So the distance divisor should also be the pole height minus the eye height, multiplied by the height divisor. Here he simply multiplies it by the pole height, so the divisor is too large, and the number he gets is too small.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{313}&&&313&&\cr
\RodInt{309}&&&309&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{164}&&&164&&\cr
\RodInt{50}&&&50&&\cr
\RodInt{3200}&&&3,200&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8204}&&&8,204&&\cr
\RodInt{50}&&&50&&\cr
\RodInt{230}&&&230&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8204}&&&8,204&&\cr
\RodInt{180}&&&180&&\cr
\RodInt{1476720}&&&1,476,720&&\cr
}{150pt}{}}%
}{All in cun. Frame 1: the observer's distances back from the rear and the front pole, 313 and 309, and their difference, the height divisor 4. Frame 2: 164 bu times 50 cun, 8,200, the distance between the poles. Frame 3: 8,204, that distance with the divisor added; the eye 50 cun high and the pole 230. Frame 4: 8,204 times 180, the height dividend. {[this edition: frame 2, row 3: the calculation gives 8,200]}}
\Unit{shushu-025.14}{25.14}{乃以頭位八千二百四寸乗中一百八十寸，得一百四十七萬六千七百二十寸，為髙寔。}{Now multiply the 8,204 cun in the top position by the 180 cun in the middle to get 1,476,720 cun for the height dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{1476720}&&&1,476,720&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{369180}&&&369,180&&\cr
\RodInt{50}&&&50&&\cr
\RodInt{7383}&&&7,383&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{5}&&&5&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{36918}&&&36,918&&\cr
\RodInt{7383}&&&7,383&&\cr
\RodInt{360}&&&360&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20}&&&20&&\cr
\RodInt{183}&&&183&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{5}&&&5&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&&4&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{230}&&&230&&\cr
\RodInt{920}&&&920&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{313}&&&313&&\cr
\RodInt{1476720}&&&1,476,720&&\cr
\RodInt{462213360}&&&462,213,360&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{462213360}&&&462,213,360&&\cr
\RodInt{920}&&&920&&\cr
\RodInt{502405}&&&502,405&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{50}&&&50&&\cr
\RodInt{920}&&&920&&\cr
\RodInt{46000}&&&46,000&&\cr
}{150pt}{}}%
}{Frames 1 to 4: the height, 1,476,720 cun divided by 4, 369,180 cun; divided by 50, 7,383 \(\frac{3}{5}\) bu; divided by 360, 20 li 183 \(\frac{3}{5}\) bu. Frame 5: the distance divisor, 4 times 230, 920. Frames 6 and 7: the distance dividend, 313 times 1,476,720; divided by 920, 502,405 cun. Frame 8: 50 times 920, the divisor in bu.}
\Unit{shushu-025.16}{25.16}{乃以歩法五十寸乗中位逺法九百二十寸，得下位四萬六千寸，為後圖中位歩寸法。}{Now multiply the distance divisor in the middle position, 920 cun, by the bu conversion factor of 50 cun. This gives 46,000 cun at the bottom for the bu--cun divisor in the middle position of the next diagram.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{362213360}&&&362,213,360&&\cr
\RodInt{46000}&&&46,000&&\cr
\RodInt{10048}&&&10,048&&\cr
\RodInt{5360}&&&5,360&&\cr
\RodInt{46000}&&&46,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10048}&&&10,048&&\cr
\RodInt{360}&&&360&&\cr
\RodInt{26}&&&26&&\cr
\RodInt{575}&&&575&&\cr
\RodInt{67}&&&67&&\cr
}{150pt}{}}%
}{The distance dividend divided by 46,000: 10,048 bu, with 5,360 left; divided by 360, 27 li (and 328 bu) \(\frac{67}{575}\) bu. {[this edition: frame 1, row 1: the calculation gives 462,213,360; frame 2, row 3: 27]}}
\Unit{shushu-025.17}{25.17}{乃以中除上，得下位里數及零歩；其不盡寸與法求，得八十，俱約之，為歩分母子之數。}{Now divide the top by the middle to get the number of li and the bu left over in the bottom position. Seek the common measure of the remainder in cun and the divisor. It is 80. Reduce both by it to get the denominator and numerator of the fraction of a bu.}
\Problem{29}{Surveying Water from a Platform}
\UnitHead{shushu-025.18}{25.18}{臨臺測水}{Surveying Water from a Platform}
\Unit{shushu-025.19}{25.19}{問：臨水城臺，立髙三丈，其上架樓，其下址側脚濶二尺。謢岸排沙下橋，去址一丈二尺，外椿露土髙五尺，與址下平。遇水漲時，浸至址。今水退，不知多少。人從樓上欄杆腰中駕一竿出外，斜望水際，得四尺一寸五分，乃與竿端參合。人目髙五尺。欲知水退立深、涸岸斜長，自臺址至水際，各幾何？}{Question: A city platform overlooking the water has a vertical height of 3 zhang. A tower is built on top, and the sloping foot at the bottom is 2 chi wide. To protect the bank and clear away sand, a bridge {\zhsmall [this edition: \mbox{椿,} piles, for \mbox{橋]}} is set down 1 zhang 2 chi from the foot. The outer pile stands 5 chi out of the ground, its top level with the bottom of the platform's foot. When the water rises, it reaches the foot. It has now fallen, but by how much is not known. A person puts a rod out from the middle of the tower railing and sights obliquely down at the water's edge. At 4 chi 1 cun 5 fen, the sight lines up with the tip of the rod. The eye is 5 chi high. One wishes to know the vertical depth of the fall in the water and the oblique length of the exposed bank from the foot of the platform to the water's edge. How much is each?}
\Unit{shushu-025.20}{25.20}{按：算題固不厭其難，然必簡而不漏，繁而不贅，始為合作。如此題本意，謂竿端與臺址上下懸直，則「側脚闊二尺」句已贅；又不明言人目距臺邊逺近，皆故為黯黮也。}{[Siku editors: A mathematical problem certainly does not shy away from difficulty, yet it must be concise without leaving anything out and detailed without anything superfluous to be well-crafted. In this problem, for instance, the intended meaning is that the tip of the pole hangs vertically straight above the base of the terrace, so the clause ``the splayed foot is 2 chi wide'' is already superfluous. Nor does it state clearly how far the eye is from the edge of the terrace. All of this is deliberate obscurity.]}
\Unit{shushu-025.21}{25.21}{術曰：以勾股變法兼少廣求之。求涸岸斜長：置出竿乘臺髙為叚；以去基乘叚為闊泛；以岸髙乘叚為淺泛；以目髙乘去基為約泛。三泛可約者約之，為定率；不可約，徑為率。以闊率自乘為闊冪；以淺率自乘為淺冪；併闊淺二冪，共為竣冪。復乘闊冪於上，以臺髙冪乘上為竣實。次以闊率乘淺率為寄。以臺髙數乘闊率，又乘約率，得數内減寄，餘自乘為竣隅。騐峻實、峻隅兩者，可約，求等約之，為峻定實、峻定隅。開同休連枝平方，得峻岸斜長。{\zhsmall 同休格：先以隅開平方，得數名同隅；以同隅乘定實，開之，得數為寔；以同隅為法除之，得竣斜。 按：此條誤，草中乃即以定實開平方，得數以同隅除之，為竣斜也。}求水退深：基岸髙冪乘竣定實為深實；以去岸冪併岸為冪，乗竣定為深隅，{\zhsmall 其深實、深隅可約，約之，仍以同休格入之。}開連枝平方，得水退深。}{Method: Seek it by a variation on Base and Altitude together with Small Width. To find the oblique length of the exposed bank: Set out the rod's projection and multiply it by the platform height for the product. Multiply the product by the distance from the footing for the preliminary width number, and by the bank height for the preliminary shallowness number. Multiply the distance from the footing by the height of the eye for the preliminary reduction number. If the 3 preliminary numbers can be reduced, reduce them for the definite rates. If they cannot be reduced, take them straight as the rates. Square the width rate for the width square and the shallowness rate for the shallowness square. Add the 2 squares, the width and the shallowness, for the slope square. Multiply back by the width square at the top, then multiply the top by the platform height square for the slope dividend. Next multiply the width rate by the shallowness rate and set the result in reserve. Multiply the number for the platform height by the width rate and then by the reduction rate. Subtract the number in reserve from the result and square the remainder for the slope corner coefficient. Check the 2, the slope dividend and the slope corner coefficient. If they can be reduced, seek their common measure and reduce them by it for the definite slope dividend and definite slope corner coefficient. Extract the square root by the same-body {\zhsmall [this edition: \mbox{同體,} for \mbox{同休]}} linked-branch method to get the oblique length of the steep bank. [Note: Same-body procedure: First extract the square root of the corner coefficient. Call the result the same corner coefficient. Multiply the definite dividend by the same corner coefficient and extract the root to get the dividend. Divide by the same corner coefficient as divisor to get the oblique side of the slope.] [Siku editors: This rule is wrong. In the working one simply extracts the square root of the definite dividend and divides the result by the same corner coefficient for the oblique side of the slope.] To find the depth of the fall in the water: Multiply the definite slope dividend by the square of the bank height at the footing for the depth dividend. Add the square of the distance to the bank and the bank {\zhsmall [this edition: add the squared bank height]} to make a square, and multiply the definite slope {\zhsmall [this edition: by the definite slope corner coefficient]} by it for the depth corner coefficient, [Note: If the depth dividend and depth corner coefficient can be reduced, reduce them and enter it by the same-body procedure again.] then extract the square root by the linked-branch method to get the depth of the fall in the water.}
\Unit{shushu-025.22}{25.22}{臨䑓測水圖{\zhsmall 按：舊圖畫樓䑓，不畫正髙，在術前，今改正，移于此。}}{Diagram for Measuring Water from a Terrace [Siku editors: The old diagram drew a tower and terrace without drawing the vertical height, and stood before the method. Now it is corrected and moved here.]}
\Diagram{\begin{tikzpicture}[x=1.28mm,y=1.28mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,30) -- (4.15,30) -- (4.15,35);
\draw[line width=.5pt] (1.1,30) -- (1.1,0) -- (0,0);
\draw[line width=.5pt] (4.15,35) -- (-38.0637,-15.8599);
\draw[line width=.5pt] (0,0) -- (-38.0637,-15.8599);
\draw[line width=.5pt] (0,0) -- (-38.0637,0) -- (-38.0637,-15.8599);
\draw[line width=.3pt] (-12.35,0) -- (-12.35,-5.1458);
\draw[line width=.3pt] (-11.65,0) -- (-11.65,-4.8542);
\end{tikzpicture}}{The platform, the rod put out from the tower, the eye above its inner end, and the line of sight over the outer end of the rod to the water's edge; below, the level of the foot of the platform, the piles, and the exposed bank going down to the water. There are no words in the figure.}
\Unit{shushu-025.23}{25.23}{草曰：以出竿四十一寸五分乘䑓髙三十尺，得一百二十四尺五寸，為段。以去址一十二尺乘叚，得一千四百九十四，以為闊泛。以䕶岸髙五尺乘段一百二十四尺五寸，得六百二十二尺五寸，為淺泛。以目髙五尺乗去址一十二尺，得六十尺，為約泛。以闊泛、淺、約泛三者求等，等得一尺五寸。皆以約，其闊泛得九百九十六尺為闊率，其淺泛得四百一十五尺為淺率，其約泛得四十尺為約率。}{Working: Multiply the rod's projection, 41 cun 5 fen, by the platform height, 30 chi, to get 124 chi 5 cun for the product. Multiply the product by the distance from the foot, 12 chi, to get 1,494 for the preliminary width number. Multiply the product, 124 chi 5 cun, by the height of the bank protection, 5 chi, to get 622 chi 5 cun for the preliminary shallowness number. Multiply the distance from the foot, 12 chi, by the height of the eye, 5 chi, to get 60 chi for the preliminary reduction number. Seek the common measure of the 3 preliminary numbers, for width, shallowness, and reduction. It is 1 chi 5 cun. Reduce them all by it. The preliminary width number gives 996 chi for the width rate, the preliminary shallowness number gives 415 chi for the shallowness rate, and the preliminary reduction number gives 40 chi for the reduction rate.}
\Unit{shushu-026.2}{26.2}{以闊率九百九十六自乗，得九十九萬二千一十六尺，為闊冪。以淺率四百一十五自乗，得一十七萬二千二百二十五尺，為淺冪。倂闊、淺二冪，得一百一十六萬四千二百四十一，為竣冪。以闊冪九十九萬二千一十六尺乘竣冪，得一萬一千五百四十九億四千五百六十九萬九千八百五十六尺於上。又以臺髙三十尺自乘，得九百尺，為臺髙冪，乗上，得一千三十九萬四千五百一十一億二千九百八十七萬四百尺，為竣實。}{Multiply the width rate, 996, by itself to get 992,016 chi for the width square. Multiply the shallowness rate, 415, by itself to get 172,225 chi for the shallowness square. Add the 2 squares, the width and the shallowness, to get 1,164,241 for the slope square. Multiply the slope square by the width square, 992,016 chi, to get 1,154,945,699,856 chi at the top. Then multiply the platform height, 30 chi, by itself to get 900 chi for the platform height square. Multiply the top by it to get 1,\allowbreak 039,\allowbreak 451,\allowbreak 129,\allowbreak 870,\allowbreak 400 chi for the slope dividend.}
\Unit{shushu-026.3}{26.3}{次以闊率九百九十六乘淺率四百一十五，得四十一萬三千三百四十，為寄。以臺髙三十乘闊率九百九十六，得二萬九千八百八十，文乘約率四十，得一百一十九萬五千二百，内减寄，餘七十八萬一千八百六十尺，自乗，得六千一百一十三億五百五萬九千六百尺，為隅。以隅與竣實求等，得二千四百八十萬四百，俱以約之，得四千一百九十一萬二千六百七十六尺為竣定實，得二萬四千六百四十九為竣定隅。開同休連枝平方，得竣岸至水際斜長。}{Next multiply the shallowness rate, 415, by the width rate, 996, to get 413,340 for the number in reserve. Multiply the width rate, 996, by the platform height, 30, to get 29,880. Multiply it in writing {\zhsmall [this edition: \mbox{又,} again]} by the reduction rate, 40, to get 1,195,200. Subtract the number in reserve, leaving 781,860 chi. Multiply it by itself to get 611,305,059,600 chi for the corner coefficient. Seek the common measure of the corner coefficient and the slope dividend. It is 24,800,400. Reduce both by it to get 41,912,676 chi for the definite slope dividend and 24,649 for the definite slope corner coefficient. Extract the square root by the same-body linked-branch method to get the oblique length of the steep bank down to the water's edge.}
\Unit{shushu-026.4}{26.4}{驗同休格：乃以定隅二萬四千六百四十九萬為實，先以一為隅，開平方，得一百五十七，為同休法；次以竣定實四千一百九十一萬二千六百七十六尺為實，亦以一為隅，開平方，得六千四百七十四尺，為同休實。實如同休法一百五十七而一，求等得一，俱以一各約之，其法與餘只得此數，乃直命之，得四丈一尺一百五十七分尺之三十七，為涸岸斜長至水際。}{Check by the same-body procedure: Take the definite corner coefficient, 246,490,000 {\zhsmall [this edition: 24,649]}, as the dividend. First take 1 as the corner coefficient and extract the square root, giving 157 for the same-body divisor. Next take the definite slope dividend, 41,912,676 chi, as the dividend, again with 1 for the corner coefficient. Extract the square root to get 6,474 chi for the same-body dividend. Divide the dividend by the same-body divisor, 157. Seek the common measure, which is 1, and reduce each by 1. The divisor and remainder stay just as they are, so state the fraction as it stands. This gives 4 zhang \(1\tfrac{37}{157}\) chi for the oblique length of the exposed bank down to the water's edge.}
\Unit{shushu-026.5}{26.5}{求退水深：置岸髙五尺，自乗，得二十五，為岸髙冪，乗竣定實四千一百九十一萬二千六百七十六尺，得一十億四千七百八十一萬六千九百，為深泛。以去岸一十二尺自乗，得一百四十四尺，為去岸冪，併岸髙幕二十五尺，得一百六十九尺，以乗竣定隅二萬四千六百四十九，得四百一十六萬五千六百八十一，為隅泛。置二泛求等，得一百六十九，俱約二泛，得六百二十萬一百為定實，得二萬四千六百四十九為深定隅。開連枝平方，得水退立深。}{To find the depth of the fall in the water, set out the bank height, 5 chi, and square it to get 25 for the bank height square. Multiply the definite slope dividend, 41,912,676 chi, by it to get 1,047,816,900 for the preliminary depth number. Square the distance to the bank, 12 chi, to get 144 chi for the square of the distance to the bank. Add the bank height square, 25 chi, to get 169 chi. Multiply the definite slope corner coefficient, 24,649, by this to get 4,165,681 for the preliminary corner number. Set out the 2 preliminary numbers and seek their common measure. It is 169. Reduce both preliminary numbers by it to get 6,200,100 for the definite dividend and 24,649 for the definite depth corner coefficient. Extract the square root by the linked-branch method to get the vertical depth of the fall in the water.}
\Unit{shushu-026.6}{26.6}{驗同休格：乃以深定隅二萬四千六百四十九為實，先以一為隅，開平方，得一百五十七，為同休法；次以深實實六百二十萬一百為實，亦以一為隅，開平方，得二千四百九十，為同休實。實如法一百五十七而一，得一十五尺，不盡一百三十五，與法求等，得一，俱以一各約，法與只得此數，乃直命之，得一丈五尺一百五十七分尺之一百三十五，為水退立深數也。}{Check by the same-body procedure: Take the definite depth corner coefficient, 24,649, as the dividend. First take 1 as the corner coefficient and extract the square root, giving 157 for the same-body divisor. Next take the depth dividend, 6,200,100, as the dividend, again with 1 for the corner coefficient. Extract the square root to get 2,490 for the same-body dividend. Divide the dividend by the divisor, 157, to get 15 chi with a remainder of 135. Seek the common measure with the divisor. It is 1. Reduce both by 1. The divisor and what goes with it are still just these numbers, so state the fraction as it stands. This gives 1 zhang \(5\tfrac{135}{157}\) chi for the vertical depth of the fall in the water.}
\Unit{shushu-026.7}{26.7}{按：此條術雖甚繁，理數皆極精宻，非兼通於勾股、通分之法者不能立也。但累乗累除，錯綜變換，皆未嘗明言，其不能無金鍼不度之疑。今繪圖以之，並條拆其乘除各數于後。}{[Siku editors: Although the method of this entry is very elaborate, both its principle and its numbers are extremely precise. No one could establish it without mastering both base and altitude and the methods of converting fractions. However, the repeated multiplications and repeated divisions, woven and transformed, are never clearly stated, so he cannot escape the suspicion of withholding the golden needle. Now we draw a diagram to that end, and break down item by item each of the multiplied and divided numbers below.]}
\Unit{shushu-026.8}{26.8}{如圖：甲乙為䑓正髙，乙丙為樁去䑓址，丙丁為岸髙，乙戊為臺址至水際，即為峻斜，己庚為人目髙，甲庚為出竿，戊癸為水面正深。}{[Siku editors: In the diagram: AB is the vertical height of the platform, BC the distance from the pile to the foot of the platform, CD the height of the bank, and BE the distance from the foot of the platform to the water's edge, which is the oblique side of the slope. FG is the height of the eye, AG the rod's projection, and EK the vertical depth to the water's surface.]}
\Diagram{\begin{tikzpicture}[x=1.28mm,y=1.28mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7.5}{7.5}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,30) -- (4.15,30) -- (4.15,35);
\draw[line width=.5pt] (4.15,35) -- (-38.0637,-15.8599);
\draw[line width=.5pt] (0,0) -- (-38.0637,-15.8599);
\draw[line width=.5pt] (0,0) -- (-38.0637,0) -- (-38.0637,-15.8599);
\draw[line width=.4pt,densely dotted] (-12,-5) -- (-12,0);
\draw[line width=.4pt,densely dotted] (-12,-5) -- (0,-5);
\draw[line width=.5pt] (0,0) -- (0,-5);
\draw[line width=.3pt] (-12,-5) -- (0,9.4578);
\node at (-2.2,31.4) {甲};
\node at (2.2,0.4) {乙};
\node at (-12,2.2) {丙};
\node at (-13,-7.6) {丁};
\node at (-39.4637,-18.0599) {戊};
\node at (4.15,37.2) {己};
\node at (6.55,30) {庚};
\node at (1.6,-6.8) {辛};
\node at (2.2,9.8578) {壬};
\node at (-39.4637,1.8) {癸};
\end{tikzpicture}}{The figure of the Siku editors for their proof. 甲 A, 乙 B, 丙 C, 丁 D, 戊 E, 己 F, 庚 G, 辛 H, 壬 J, 癸 K are the letters of the text; in the print they are not in the figure.}
\Unit{shushu-026.9}{26.9}{題有甲乙䑓髙、乙丙樁去址、丙丁去樁、甲庚出竿、己入庚目髙，求乙辛竣斜。自丁㸃與丙丁平行相等作丁辛線，自乙㸃與丙丁並行作丁，作乙辛線，自丁㸃與戊甲平行作丁壬㸃，得壬丁辛勾股形。内有乙丁辛勾股形一，與乙丙丁辛等；有乙丁壬三角形一，與甲乙戊形同式。法當以己庚小股乗庚辛大勾，以甲庚小勾除之，得壬辛大股；次以乙丁三小角形下斜邉乗甲乙戊形直邉，以乙辛减壬辛，餘壬乙為乙丁壬形直邉，為法除之，得乙戊為甲乙戊形下斜邉，即所求䑓址至水際之峻斜。}{[Siku editors: The problem gives AB for the platform height, BC for the distance from the pile to the foot, CD for the distance from the pile {\zhsmall [this edition: the bank height]}, AG for the rod's projection, and F entering G {\zhsmall [this edition: FG]} for the height of the eye. Find BH {\zhsmall [this edition: BE]}, the oblique side of the slope. From point D, draw DH parallel and equal to CD {\zhsmall [this edition: BC]}. From point B, proceed parallel to CD to construct D, and draw BH {\zhsmall [this edition: draw line BH]}. From point D, construct point DJ {\zhsmall [this edition: draw line DJ]} parallel to EA, giving the right triangle JDH. Inside it is one right triangle, BDH, equal to BCDH {\zhsmall [this edition: BCD]}, and one triangle, BDJ, similar to ABE. The rule is to multiply the long base GH {\zhsmall [this edition: DH]} by the short altitude FG and divide by the short base AG to get the long altitude JH. Next multiply the vertical side of ABE by BD, the lower oblique side of the figure with 3 small angles {\zhsmall [this edition: of triangle BDJ]}. Subtract BH from JH, leaving JB, the vertical side of BDJ. Divide by this as the divisor to get BE, the lower oblique side of ABE. This is the oblique side of the slope sought, from the foot of the platform to the water's edge.]}
\Unit{shushu-026.10}{26.10}{其法只用丨除两次，甚屬易簡。即遇數不盡者，以通分御之，𠕂加一二次乗除可以。乃必增至十餘次多者，始欲窮數之變，就一題以為諸法之例，非徒為繁難也。試依術内逓次乗除之數，逐條細論之。}{[Siku editors: The method uses only 1 and division twice, and is very simple and easy. Even when you meet numbers that do not divide evenly, handling them by converting fractions and adding one or two more multiplications and divisions will do. That he still insists on increasing it to as many as more than ten times comes from at first wishing to exhaust the transformations of numbers, taking a single problem to serve as an example for all methods, rather than merely making it complicated and difficult. Let us examine closely, item by item, the successive multiplications and divisions in the method.]}
\Unit{shushu-026.11}{26.11}{出竿{\zhsmall 甲庚}乗髙䑓{\zhsmall 甲乙}為段，去址{\zhsmall 乙丙}乗段為闊率{\zhsmall 原名闊泛，約之為闊率，今即為闊率}，為去址乗䑓髙出竿長冪之數。闊率自乗為闊冪，即如去址冪乗䑓髙出竿長冪自乗之數，又即如去址冪乗䑓髙冪又乗出竿冪之數。}{[Siku editors: Multiply the rod's projection (AG) by the platform height (AB) for the product. Multiply the product by the distance from the foot (BC) for the width rate (originally called the preliminary width number. Reducing it gives the width rate; here we take it straight as the width rate.). It is the number made by multiplying the area formed by the platform height and the projected length of the rod by the distance from the foot. Multiply the width rate by itself for the width square. This is the same as multiplying the square of the distance from the foot by that area multiplied by itself, and thus the same as multiplying the square of the distance from the foot by the platform height square and then by the rod projection square.]}
\Unit{shushu-026.12}{26.12}{岸髙{\zhsmall 丙丁}乗段為淺率{\zhsmall 原名淺泛，約之為淺，令即淺淺率}，為岸髙乗䑓髙出竿長冪之數。淺率自乗為淺冪，即如岸髙冪乗臺髙出竿長冪自乗之數，又即如岸髙冪乗䑓髙冪又乗出竿冪之數。}{[Siku editors: Multiply the product by the bank height (CD) for the shallowness rate (originally called the preliminary shallowness number. Reducing it gives the shallowness; take it straight as the shallowness rate.). It is the number made by multiplying the area formed by the platform height and the projected length of the rod by the bank height. Multiply the shallowness rate by itself for the shallowness square. This is the same as multiplying the bank height square by that area multiplied by itself, and thus the same as multiplying the bank height square by the platform height square and then by the rod projection square.]}
\Unit{shushu-026.13}{26.13}{併闊冪、淺冪為淺冪，為竣冪，□{\zhsmall 乙丁}冪乗臺髙出竿長冪自乗之數，又即如小斜冪乗䑓冪又乗出竿竿冪之數。}{[Siku editors: Add the width square and the shallowness square to make the shallowness square {\zhsmall [this edition: to be left out]}, which is the slope square. It is □ {\zhsmall [this edition: \mbox{即如小斜,} that is, the small oblique side]} (BD) squared times the area formed by the platform height and the projected length of the rod multiplied by itself. It is also the same as the square of the shortest oblique side multiplied by the platform square and then by the rod projection square.]}
\Unit{shushu-026.14}{26.14}{闊冪、峻冪相乗為上數，即如小斜冪乗去址冪，又乗臺髙冪自乗，又乗出竿冪自乗之數。}{[Siku editors: Multiply the width square and the slope square together for the number at the top. This is the same as multiplying the square of the shortest oblique side by the square of the distance from the foot, then by the platform height square multiplied by itself, then by the rod projection square multiplied by itself.]}
\Unit{shushu-026.15}{26.15}{闊率、淺率相乗為寄數，即土去址、岸髙相乗，又乗䑓髙冪，又乗出竿冪之數。}{[Siku editors: Multiply the width and shallowness rates together for the number in reserve. This is just the ground distance from the foot multiplied by the bank height, then by the platform height square, then by the rod projection square.]}
\Unit{shushu-026.16}{26.16}{去址、目髙{\zhsmall 己庚}相乗為約率，即如出竿乗壬辛。}{[Siku editors: Multiply the distance from the foot and the height of the eye (FG) together for the reduction rate. This is the same as multiplying JH by the rod's projection.]}
\Unit{shushu-026.17}{26.17}{臺髙乗闊率，即如去址乗臺髙冪又乗出竿之數；又以約率乗之，即如去址、壬辛相乗冪又乗臺髙冪又乗出竿冪之數。内减寄數，餘去址、壬乙相乗冪又乗臺髙冪又乗出竿冪之，再自乗之隅數，即如壬乙冪乗去址冪，又乗臺髙冪自乗，又乗出竿冪自乗之數。}{[Siku editors: Multiply the width rate by the platform height. This is the same as multiplying the distance from the foot by the platform height square and then by the rod's projection. Multiply this again by the reduction rate. This is the same as multiplying the area formed by the distance from the foot and JH by the platform height square and then by the rod projection square. Subtract the number in reserve. This leaves the area formed by the distance from the foot and JB, multiplied by the platform height square and then by the rod projection square. Multiply it by itself for the corner coefficient. This is the same as multiplying the square of JB by the square of the distance from the foot, then by the platform height square multiplied by itself, then by the rod projection square multiplied by itself.]}
\Unit{shushu-026.18}{26.18}{上數、隅數内，去址冪、臺髙冪自乗、出竿冪自乗各數皆同，則用上數乗、隅數除，即如用小斜冪乗、壬乙冪除矣。以䑓髙冪乗上數，若以隅數除之，即得竣斜{\zhsmall 乙戊}冪。但數不能盡，故約之，帶隅數開平方，所謂連枝同休法也。至闊泛、淺用于乗數，約泛用于除數，故可两邉同約，又為省算也。求水立深同此。}{[Siku editors: In the upper number and the corner-coefficient number, the square area of the distance from the base, the square of the square area of the terrace height, and the square of the square area of the projecting pole are all the same. So multiplying by the upper number and dividing by the corner-coefficient number is just like multiplying by the square area of the short oblique side and dividing by the square area of IB. If you multiply the upper number by the square area of the terrace height and divide it by the corner-coefficient number, you directly get the square area of the steep slope (BE). However, the numbers do not divide out evenly, so you reduce them and extract the square root carrying the corner-coefficient number, which is called the linked-branch same-body method. As for the general width and shallowness, they are used in the multiplier while the general estimate is used in the divisor, so both sides can be reduced together, which again saves calculation. Finding the vertical depth of the water follows the same principle.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&\RodFrac{15}&&4&.15&\cr
\RodInt{30}&&&30&&\cr
\RodInt{124}&\RodFrac{5}&&124&.5&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1394}&&&1,394&&\cr
\RodInt{12}&&&12&&\cr
\RodInt{124}&\RodFrac{5}&&124&.5&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{622}&\RodFrac{5}&&622&.5&\cr
\RodInt{5}&&&5&&\cr
\RodInt{124}&\RodFrac{5}&&124&.5&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1444}&&&\RodInt{60}&&&1,444&&&60&&\cr
\RodInt{622}&\RodFrac{5}&&\RodInt{2}&&&622&.5&&2&&\cr
\RodInt{60}&&&\RodInt{5}&&&60&&&5&&\cr
\RodInt{1}&\RodFrac{5}&&&&&1&.5&&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{996}&&&996&&\cr
\RodInt{415}&&&415&&\cr
\RodInt{40}&&&40&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{896}&&&896&&\cr
\RodInt{996}&&&996&&\cr
\RodInt{992016}&&&992,016&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{415}&&&415&&\cr
\RodInt{415}&&&415&&\cr
\RodInt{172225}&&&172,225&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{992016}&&&992,016&&\cr
\RodInt{172225}&&&172,225&&\cr
\RodInt{164241}&&&164,241&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1154945699856}&&&1,154,945,699,856&&\cr
\RodInt{992016}&&&992,016&&\cr
\RodInt{114241}&&&114,241&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{310}&&&310&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{900}&&&900&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1039451129870400}&&&1,039,451,129,870,400&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{1154945699856}&&&1,154,945,699,856&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{996}&&&996&&\cr
&&&&&\cr
\RodInt{415}&&&415&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{413340}&&&413,340&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{996}&&&996&&\cr
\RodInt{29880}&&&29,880&&\cr
\RodInt{40}&&&40&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1195200}&&&1,195,200&&\cr
\RodInt{413340}&&&413,340&&\cr
\RodInt{781860}&&&781,860&&\cr
\RodInt{781860}&&&781,860&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{611305059600}&&&611,305,059,600&&\cr
\RodInt{1039451129870400}&&&1,039,451,129,870,400&&\cr
\RodInt{24800400}&&&24,800,400&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&&&\cr
\RodInt{41912676}&&&41,912,676&&\cr
\RodInt{24649}&&&24,649&&\cr
}{150pt}{}}%
}{From the pole to the definite dividend and corner coefficient of the slope. Frames 1 to 4: the segment 124.5, the general values of the breadth, 1,494, the depth, 622.5, and the reduction, 60, and their common measure 1.5. Frame 5: the three rates. Frames 6 to 9: the squares of the rates, their sum 1,164,241, and its product with 992,016. Frames 10 and 11: times the squared platform height, 900. Frames 12 to 15: 996 times 415 and 996 times 30 times 40, the difference 781,860, its square, and its common measure with the dividend, 24,800,400. Frame 16: the definite numbers. {[this edition: frame 2, row 1: the calculation gives 1,494; frame 4, row 1, left number: 1,494; row 2, right number: 12; frame 6, row 1: 996; frames 8 and 9, row 3: 1,164,241; frame 10, row 1: 30]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6474}&&&6,474&&\cr
\RodInt{41912676}&&&41,912,676&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{157}&&&157&&\cr
\RodInt{24649}&&&24,649&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{6474}&&&6,474&&\cr
\RodInt{157}&&&157&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{41}&&&41&&\cr
\RodInt{7}&&&7&&\cr
\RodInt{157}&&&157&&\cr
}{150pt}{}}%
}{The same-body root: the roots of the dividend 41,912,676 and of the corner coefficient 24,649 are 6,474 and 157; one divided by the other gives 41 \(\frac{37}{157}\) chi, the oblique side of the bank. {[this edition: frame 4, row 2: the calculation gives 37]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{41912676}&&&41,912,676&&\cr
\RodInt{10478169}&&&10,478,169&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{12}&&&12&&\cr
\RodInt{144}&&&144&&\cr
\RodInt{25}&&&25&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{169}&&&169&&\cr
\RodInt{24649}&&&24,649&&\cr
\RodInt{4165631}&&&4,165,631&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1047816900}&&&1,047,816,900&&\cr
\RodInt{4165681}&&&4,165,681&&\cr
\RodInt{169}&&&169&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6200100}&&&6,200,100&&\cr
\RodInt{24649}&&&24,649&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2490}&&&2,490&&\cr
\RodInt{6200100}&&&6,200,100&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{157}&&&157&&\cr
\RodInt{24649}&&&24,649&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2490}&&&2,490&&\cr
\RodInt{157}&&&157&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15}&&&15&&\cr
\RodInt{135}&&&135&&\cr
\RodInt{157}&&&157&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15}&&&&&&15&&&&&\cr
\RodInt{135}&&&\RodInt{1}&&&135&&&1&&\cr
\RodInt{157}&&&\RodInt{1}&&&157&&&1&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15}&&&15&&\cr
\RodInt{135}&&&135&&\cr
\RodInt{157}&&&157&&\cr
}{150pt}{}}%
}{The depth. The squared bank height, 25, times 41,912,676; the sum of the squared distances 144 and 25, 169, times 24,649; both divided by their common measure 169; the roots 2,490 and 157; 15 \(\frac{135}{157}\) chi, which the common measure 1 leaves as it is. {[this edition: frame 3, row 3: the calculation gives 4,165,681]}}
\Problem{30}{Climbing the Bank to Survey Water}
\UnitHead{shushu-026.20}{26.20}{陟岸測水}{Climbing the Bank to Survey Water}
\Unit{shushu-027.1}{27.1}{問：行師遇水，須計篾䌫搭造浮橋。今垂繩量陟岸，髙山丈。人立其上，欲測水面六闊。以六尺為矩，平持，去目下五；今矩本抵頤，遥望水彼岸，與矩端、岸相合；又望水此岸沙際，入矩端三尺四寸。人目髙五尺。其水面闊幾何？答曰：水闊二十三丈四尺六寸。{\zhsmall 按：應二十三丈八尺。}}{Question: An army on the march comes to water and has to reckon the cables of split bamboo needed to build a floating bridge. Now lower a cord to measure the bank to be climbed. It is mountain {\zhsmall [this edition: \mbox{三,} three]} zhang high. A person stands on top and wishes to measure the width of the water surface. Use 6 chi for the square and hold it level, 5 below the eye {\zhsmall [this edition: 5 cun]}. Now rest the near end of the square against the chin and sight toward the far bank, bringing the tip of the square into line with the bank. Then sight at the edge of the sand on this bank. The sight comes 3 chi 4 cun in from the tip of the square. The eye is 5 chi high. How wide is the water surface? Answer: The water is 23 zhang 4 chi 6 cun wide. [Siku editors: It should be 23 zhang 8 chi.]}
\Unit{shushu-027.2}{27.2}{術曰：以勾股重差求之。置短去目下寸為法；以人目併岸髙，減去法，{\zhsmall 按：減法誤。}餘乗人矩端為實；如法而一，得水闊。}{Method: Seek it by Base and Altitude and double differences. Set out in cun the distance of the square below the eye for the divisor. Add the eye's height to the height of the bank, and subtract the divisor, [Siku editors: Subtracting the divisor is wrong.] then multiply the remainder by the distance in from the tip of the square for the dividend. Divide by the divisor to get the width of the water.}
\Unit{shushu-027.3}{27.3}{陡岸測水圗{\zhsmall 按：舊圗畫岸、水、視緑，不能在術前，今改正，移於此。}}{Diagram for Measuring Water from a Steep Bank [Siku editors: The old diagram drew the bank, the water, and the sighting green, and could not stand before the method. Now it is corrected and moved here.]}
\Diagram{\begin{tikzpicture}[x=0.2mm,y=0.2mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,240) -- (324,0) -- cycle;
\draw[line width=.5pt] (0,240) -- (140.4,0);
\draw[line width=.5pt] (0,202) -- (51.3,202);
\end{tikzpicture}}{The bank on the left, the eye at the top, the carpenter's square held level below it, and the lines of sight to the near and the far edge of the water. Not to scale, as in the print.}
\Unit{shushu-027.4}{27.4}{草曰：置矩本去目下五寸為法。以入目髙五尺併岸髙三丈，得三丈五尺，通為寸，得三百五十寸，减去五寸，餘三百四十五寸，乗沙際入矩端三十四寸，得一萬一千七百三十寸，為實。實如法五寸而一，得二千三百四十六寸，展為二十三丈四尺六寸，為水闊。合問。}{Working: Set out the 5 cun from the eye down to the near end of the square for the divisor. Add the height of the eye, 5 chi, to the height of the bank, 3 zhang, giving 3 zhang 5 chi. Convert this to cun to get 350 cun. Subtract 5 cun, leaving 345 cun. Multiply by the 34 cun that the edge of the sand comes in from the tip of the square, giving 11,730 cun for the dividend. Divide the dividend by the divisor of 5 cun to get 2,346 cun. Express it as 23 zhang 4 chi 6 cun for the width of the water. This agrees with the question.}
\Unit{shushu-027.5}{27.5}{按：測望諸線皆合于人目之一㸃，其髙正當自人目計之。今减去人目距矩，自矩下計之，不得其理矣。}{[Siku editors: All the lines of surveying converge at the single point of the eye, so the height should be reckoned right from the eye. Here he subtracts the distance from the eye to the carpenter's square and reckons from below the square, which misses the principle.]}
\Problem{31}{Surveying a Square City with Sighting Poles}
\UnitHead{shushu-027.6}{27.6}{表望方城}{Surveying a Square City with Sighting Poles}
\Unit{shushu-027.7}{27.7}{問：敵城不知廣逺。傍城南山原林間房之，林際有木二株，南北相去一百六十步，遥與城東方面参相直。乃于二水之東相對立两表，表間與木四方平，人目以繩維之。人自東後表向西行一十步，望城東北隅，入東前表一十五步；又望城東南隅，入東前表四十八歩強半歩。里法三百六十。欲知其方廣及相去幾何？答曰：城東廣各一十二里三百二十步，城去木九里三百二十歩。}{Question: The breadth of an enemy city and its distance are unknown. Sight it {\zhsmall [this edition: \mbox{望,} looks at]} from the woods on the upland beside the city to the south. At the edge of the woods are two trees, 160 bu apart from north to south, in line with the east side of the city far away. Set up two sighting poles opposite each other east of the two waters {\zhsmall [this edition: \mbox{木,} trees]}, so that the poles and the trees form a level square. Use a rope to line them up with the eye. The observer walks 10 bu west from the eastern rear sighting pole. The sight line to the northeast corner of the city falls 15 bu inside the eastern front sighting pole; the sight line to the southeast corner falls 48 bu and a good half bu inside it. The li conversion factor is 360. One wishes to know: What is the breadth of the square city, and how far away is it? Answer: The breadth on the east side {\zhsmall [this edition: \mbox{方廣,} side]} of the city, as on each side, is 12 li 320 bu. The city is 9 li 320 bu from the trees.}
\Unit{shushu-027.8}{27.8}{按：答數皆誤。今推得城方廣各一十一里二百二十歩又三十一分步之二十，城東南隅至北木一里九十九歩又三十一分歩之一十二。}{[Siku editors: Both numbers in the answer are wrong. Our reckoning gives 11 li \(220\tfrac{20}{31}\) bu for the breadth of each side of the square city, and 1 li \(99\tfrac{12}{31}\) bu {\zhsmall [this edition: \(\tfrac{11}{31}\)]} from the southeast corner of the city to the northern tree.]}
\Unit{shushu-027.9}{27.9}{術曰：以勾股重差求之。置城東南隅景入表，减表間，餘乗表間，為城去木寔；以西方歩減城東北隅景入表，餘為法，{\zhsmall 按：此句法誤。}得城去木數。以城東北隅景入表減表間，餘乗表間，為廣實；實如前法而一，得城廣。{\zhsmall 按：此所得乃城東北隅至前木之逺，以為城廣數，誤也。}}{Method: Seek it by Base and Altitude with double differences. Set out the distance that the sight line to the southeast corner of the city falls inside the sighting pole. Subtract it from the interval between the poles, and multiply the remainder by that interval for the dividend for the city's distance from the trees. Subtract the bu walked west {\zhsmall [this edition: \mbox{西行步,} the bu walked westward]} from the distance that the sight line to the northeast corner falls inside the pole. Use the remainder as the divisor [Siku editors: The divisor in this sentence is wrong.] to find the city's distance from the trees. Subtract the distance that the sight line to the northeast corner falls inside the pole from the interval between the poles, and multiply the remainder by that interval for the dividend for the breadth. Divide the dividend by the previous divisor to get the breadth of the city. [Siku editors: What this gives is the distance from the northeast corner of the city to the front tree. It is a mistake to take it for the breadth of the city.]}
\Unit{shushu-027.10}{27.10}{表望方城圖{\zhsmall 按：舊圖畫城南二木與城東面不城一直線，在術前，今改正，移于此。}}{Diagram for Sighting a Square City with Sighting Poles [Siku editors: The old diagram drew the two wooden poles south of the city and the east face of the city so that they did not wall a single straight line, and stood before the method. Now it is corrected and moved here.]}
\Diagram{\begin{tikzpicture}[x=0.19mm,y=0.19mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,148) -- (0,330) -- (-190,330) -- (-190,148) -- cycle;
\draw[line width=.5pt] (0,148) -- (0,0);
\draw[line width=.5pt] (0,0) -- (46,0) -- (46,46) -- (0,46) -- cycle;
\draw[line width=.5pt] (40,0) -- (0,330);
\draw[line width=.5pt] (40,0) -- (0,148);
\end{tikzpicture}}{The square city, north at the top; below it the two trees, in one line with its east face, and the two sighting poles, which make a square with the trees. The observer has gone a little to the west from the rear pole and sights the two corners of the city. Not to scale, as in the print.}
\Unit{shushu-027.11}{27.11}{草曰：以西行一十步減東北隅入表一十五步，餘五歩為法。以城東南隅景入表四十八步七分半減表間一百六十步，餘一百一十一歩二分半，乗表間一表六十歩，得一萬七千八百，為城去木寔；以法五歩除之，{\zhsmall 按：誤同上。}得三千五百六十歩；以里法三百六十約之，得九里三百二十步，為城去木里及步數。}{Working: Subtract the 10 bu walked west from the 15 bu inside the sighting pole for the northeast corner, leaving 5 bu for the divisor. Subtract the 48 bu \(7\tfrac{1}{2}\) fen that the sight line to the southeast corner falls inside the pole from the 160 bu between the poles. Multiply the remainder, 111 bu \(2\tfrac{1}{2}\) fen, by the pole interval of 1 pole and 60 bu {\zhsmall [this edition: \mbox{一百六十,} 160 bu]} to get 17,800 for the dividend for the city's distance from the trees. Divide by the divisor of 5 bu [Siku editors: The same error as above.] to get 3,560 bu. Divide by the li conversion factor of 360 to get 9 li 320 bu, the distance in li and bu from the city to the trees.}
\Unit{shushu-027.12}{27.12}{次置城東北隅京十表一十五步，减表間一百六十，餘一百四十五歩，乗表間一百六十，得二萬三千二百，為减實；以以前法五步除之，得四千六百四十歩；以里法三百六十約之，為一十二里三百二十歩，即城方廣里及歩數。{\zhsmall 按：誤亦同上。}合問。}{Next set out the 15 bu that the sight line to the northeast corner of the city falls inside the sighting pole. Subtract it from the pole interval of 160, leaving 145 bu. Multiply by the pole interval of 160 to get 23,200 as the dividend for subtraction {\zhsmall [this edition: \mbox{實,} the dividend]}. Divide it by the previous divisor of 5 bu to get 4,640 bu. Divide by the li conversion factor of 360 to get 12 li 320 bu, the breadth of the square city in li and bu. [Siku editors: Again, the same error as above.] This agrees with the question.}
\Unit{shushu-027.13}{27.13}{按：此題之要，在二本與城東面成一直面，方城與表木方形各邉俱平。西行減城東南隅入表之較與表間成小勾股形，城東南隅入表間表間之表與城東南隅至前木成大勾股形，此二形同式，可以相比。故術草中第二求以城東北隅入表減表間之餘乗表間為實，以西行步減城東北隅入表之餘為法除實，是也。但所得為城東北隅至前木之逺，以為城廣，則誤矣。}{[Siku editors: The crux of this problem is that the two roots form a single straight face with the east face of the city, and all the sides of the square city and of the rectangular figure of the sighting poles are parallel. The difference between the westward walk and the sighting-pole entry of the city's southeast corner, together with the pole interval, forms a small right triangle. The sighting pole of the interval between the city's southeast corner's sighting-pole entry and the pole interval, together with the distance from the city's southeast corner to the front wooden pole, forms a large right triangle. These two figures are similar and can be put in proportion. So in the second calculation of the method and working, it is right to subtract the sighting-pole entry of the city's northeast corner from the pole interval and multiply the remainder by the pole interval as the dividend, and to subtract the sighting-pole entry of the city's northeast corner from the westward-walk bu and use the remainder as the divisor to divide the dividend. However, what you get is the distance from the city's northeast corner to the front wooden pole. Taking it as the city's breadth is an error.]}
\Unit{shushu-027.14}{27.14}{又西行步減城東南隅入表之較與表間成小勾股形，城東南隅入表減表間之較與城東南隅至前木成大勾股形，此二形亦同式，可以相比。以城東南隅入表減表間之餘乗表間為實，應以西行步減城東南隅入表之為法除之，即得城東南隅之前木之逺。術草中以西行步減城東北隅入表之餘為法，故得數大七倍餘。既得城東面南北二隅距前木之逺，則相減為城廣可知矣。}{[Siku editors: Again, the difference left after subtracting the bu walked west from the distance inside the pole for the southeast corner of the city, together with the pole interval, forms a small right triangle. The difference between the distance inside the pole for the southeast corner and the pole interval, together with the distance from the southeast corner to the front tree, forms a large right triangle. These two figures too have the same form and can be compared in proportion. Subtract the distance inside the pole for the southeast corner from the pole interval, and multiply the remainder by that interval for the dividend. To find the divisor, one should subtract the bu walked west from the distance inside the pole for the southeast corner. Divide by that, and it gives the distance from the southeast corner to the front tree. In the method and working, the divisor is the remainder after subtracting the bu walked west from the distance inside the pole for the northeast corner. So the result is more than 7 times as large. Once the distances from the south and north corners of the city's east side to the front tree are known, one can see that subtracting one from the other gives the breadth of the city.]}
\Problem{32}{Measuring a City from Afar}
\UnitHead{shushu-027.15}{27.15}{遥度城}{Measuring a City from Afar}
\Unit{shushu-027.16}{27.16}{問：有圓城，不知周徑，四門中開。北外三里有喬木，出南門便折東門九里，乃見木。欲知城周徑各幾何？{\zhsmall 圓用故法。}答曰：徑九里，周二十七里。}{Question: There is a circular city whose circumference and diameter are unknown. Each of its four gates opens at the middle of its quarter. There is a tall tree 3 li outside the north gate. Go out the south gate and turn at once toward the east gate for 9 li. Only then does the tree come into view. One wishes to know: What are the city's circumference and diameter? (Use the old method for the circle.) Answer: The diameter is 9 li and the circumference is 27 li.}
\Unit{shushu-027.17}{27.17}{術曰：以勾股夕桀求之。一為從隅；五因北外里，為從七亷；置北里冪，八因，為從五亷；以北里冪為正率，以東行冪為負率，二率差四乗北里，為益從從三亷；倍負率成五亷，為益上亷；以北里乗上亷，為實。開玲瓏九乗方，得數自乗為徑，以三因徑得周。}{Method: Seek it by dissection with Base and Altitude. Use 1 as the appended corner coefficient. Multiply the li north outside the city by 5 for the appended seventh edge coefficient. Set out the square of the li north and multiply it by 8 for the appended fifth edge coefficient. Take the square of the li north as the positive rate and the square of the distance walked east as the negative rate. Multiply the difference between the two rates by 4 and then by the li north for the augmenting appended third edge coefficient. Double the negative rate and multiply it by the fifth edge coefficient for the augmenting upper edge coefficient. Multiply the upper edge coefficient by the li north for the dividend. Perform openwork root extraction of the ninth-multiplication power. Square the result for the diameter, and multiply the diameter by 3 to get the circumference.}
\Unit{shushu-027.18}{27.18}{遥度圓城圖{\zhsmall 舊圖畫城柵，在術前，今刪改，移于此。}}{Diagram for Measuring a Circular City from Afar [Note: The old diagram drew city walls and palisades and stood before the method. Now it is pruned and revised, and moved here.]}
\Diagram{\begin{tikzpicture}[x=3.4mm,y=3.4mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,0) circle [radius=4.5];
\draw[line width=.5pt] (0,7.5) -- (0,-4.5) -- (9.8,-4.5);
\draw[line width=.5pt] (0,7.5) -- (9,-4.5);
\draw[line width=.5pt] (0,0) -- (3.6,2.7);
\end{tikzpicture}}{The circular city, the tree 3 li north of it, the walk of 9 li to the east from the south gate, and the line of sight, which touches the wall.}
\Unit{shushu-027.19}{27.19}{草曰：以一為從隅。以五因北三里，得一十五里，為從七亷。以北三里自乗，得九里，為正率；以八因率，得七十二，為從五亷。以西行見里自乗，得八十一，為負率。以正率九減負率，餘七十二，位負差；以四因之，得二百八十八；以乗北三里，得八百六十四，係負差所乗者，為益三亷。倍負率八十一，得一百六十二，乗五㢘七十二，得一萬一千六百六十四，為益上亷。以北三里乗上亷，得三萬四千九百九十二，為實。}{Working: Take 1 as the appended corner coefficient. Multiply the 3 li north by 5 to get 15 li for the appended seventh edge coefficient. Square the 3 li north to get 9 li for the positive rate. Multiply the rate by 8 to get 72 for the appended fifth edge coefficient. Square the li walked west {\zhsmall [this edition: \mbox{東行九里,} the 9 li walked east,]} to where the tree comes into view to get 81 for the negative rate. Subtract the positive rate of 9 from the negative rate, leaving 72; set it out as the negative difference. Multiply it by 4 to get 288, then multiply the 3 li north by this to get 864. Since this comes from multiplying the negative difference, take it as the augmenting third edge coefficient. Double the negative rate of 81 to get 162. Multiply by the fifth edge coefficient of 72 to get 11,664 for the augmenting upper edge coefficient. Multiply the upper edge coefficient by the 3 li north to get 34,992 for the dividend.}
\Unit{shushu-027.20}{27.20}{置實、亷、隅，玲瓏空隅位方亷，以約實。衆法不可超進，乃于實上定商三里。其隅與商相生，得三，為從下亷；又與商相生，入從七亷，共得二十四，為星亷；又與商相生，得七十二，為從六亷；又與商相生，入五□内，共得二百八十八；又與商相生，得八百六十四，為從四亷；又與商相生，得二千五百九十二，為正三亷，内消益三亷八百六十四訖，餘一千七百二十八，為從三亷；又與商相生，得五千一百八十四，為從二亷；又與商相生，得一萬五千五百八十二，為從上亷，内消益上亷一萬一千六百六十四訖，餘三千八百八十八，為正上亷；又與商相生，得一萬一千六百六十四，為從方。乃命上商三里，除實，適盡，得三里。以自乗之，得九里，為城圓徑之里數。又以故法圓率三因之，得二十七，為城周。}{Set out the dividend, edge coefficients, and corner coefficient. In the openwork layout, leave the corner, linear, and edge places empty for use in dividing the dividend. The divisors cannot be advanced by skipping places, so set the quotient at 3 li above the dividend. Multiply the corner coefficient by the quotient to get 3 for the appended lower edge coefficient. Multiply again by the quotient and add into the appended seventh edge coefficient to get 24 in all, the star edge coefficient {\zhsmall [this edition: \mbox{從七亷,} the appended seventh edge coefficient]}. Multiply again by the quotient to get 72 for the appended sixth edge coefficient. Multiply again by the quotient and add into the fifth □ {\zhsmall [this edition: \mbox{亷,} edge coefficient]} to get 288 in all. Multiply again by the quotient to get 864 for the appended fourth edge coefficient. Multiply again by the quotient to get 2,592 for the positive third edge coefficient. Cancel the augmenting third edge coefficient of 864 from it, leaving 1,728 for the appended third edge coefficient. Multiply again by the quotient to get 5,184 for the appended second edge coefficient. Multiply again by the quotient to get 15,582 {\zhsmall [this edition: 15,552]} for the appended upper edge coefficient. Cancel the augmenting upper edge coefficient of 11,664 from it, leaving 3,888 for the positive upper edge coefficient. Multiply again by the quotient to get 11,664 for the appended linear coefficient. Now apply the top quotient of 3 li and subtract from the dividend. It is just exhausted, giving 3 li. Square this to get 9 li, the diameter of the circular city in li. Then multiply it by 3, the circle rate of the old method, to get 27 for the city's circumference.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&1&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{15}&&&15&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{8}&&&8&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{72}&&&72&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{81}&&&81&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{81}&&&81&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{288}&&&288&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{81}&&&81&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{62}&&&62&&\cr
\RodInt{72}&&&72&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{11664}&&&11,664&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{25992}&&&25,992&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
}{The coefficients. Frame 1: 1, the corner coefficient; 5 times 3, 15, the seventh edge. Frames 2 and 3: 3 times 3, 9, and 8 times that, 72, the fifth edge; 9 times 9, 81. Frames 4 and 5: 81 less 9, 72, times 4, 288, and times 3, 864, the third edge. Frames 6 and 7: twice 81, 162, times 72, 11,664, the upper edge; times 3, 34,992, the dividend. {[this edition: frame 6, row 3: the calculation gives 162; frame 7, row 2: 3; row 3: 34,992]}}
\Unit{shushu-027.21}{27.21}{以上求率圖，以後開方圖。實與益皆負，畫黑；商與從皆正，畫朱。}{Above are the diagrams for finding the rates, and below are the diagrams for root extraction. The dividend and the augmenting coefficients are all negative and drawn in black. The quotient and the appended coefficients are all positive and drawn in vermilion.}
\Unit{shushu-027.22}{27.22}{按：商、實、負字旁書已明，今皆用黒。}{[Siku editors: The labels ``quotient,'' ``dividend,'' and ``negative'' are already clear at the side, so black is now used throughout.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{34882}&&&34,882&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{11664}&&&11,664&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{15}&&&15&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34992}&&&34,992&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1664}&&&1,664&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{15}&&&15&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34992}&&&34,992&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{11664}&&&11,664&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34992}&&&34,992&&\cr
&&&&&\cr
\RodInt{11664}&&&11,664&&\cr
&&&&&\cr
\RodInt{864}&&&864&&\cr
&&&&&\cr
&&&&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34942}&&&34,942&&\cr
&&&&&\cr
\RodInt{11664}&&&11,664&&\cr
&&&&&\cr
\RodInt{864}&&&864&&\cr
&&&&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{349}&&&349&&\cr
&&&&&\cr
\RodInt{11663}&&&11,663&&\cr
&&&&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{33872}&&&33,872&&\cr
&&&&&\cr
\RodInt{11664}&&&11,664&&\cr
&&&&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{2592}&&&2,592&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34992}&&&34,992&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{11664}&&&11,664&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1728}&&&1,728&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34983}&&&34,983&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{11664}&&&11,664&&\cr
\RodInt{4184}&&&4,184&&\cr
\RodInt{1728}&&&1,728&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34993}&&&34,993&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{11664}&&&11,664&&\cr
\RodInt{15552}&&&15,552&&\cr
\RodInt{5134}&&&5,134&&\cr
\RodInt{1729}&&&1,729&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34992}&&&34,992&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{3838}&&&3,838&&\cr
\RodInt{4184}&&&4,184&&\cr
\RodInt{1728}&&&1,728&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{34942}&&&34,942&&\cr
\RodInt{11664}&&&11,664&&\cr
\RodInt{3888}&&&3,888&&\cr
\RodInt{4184}&&&4,184&&\cr
&&&&&\cr
\RodInt{864}&&&864&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{72}&&&72&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{The root of \(x^{10} + 15 x^{8} + 72 x^{6} - 864 x^{4} - 11{,}664 x^{2} - 34{,}992 = 0\). From the top down: quotient, dividend, linear coefficient, upper, second, third, fourth, fifth, sixth, seventh and lower edge coefficient, corner coefficient. From frame to frame the quotient 3 is multiplied from the corner upward; in frame 7 the new 2,592 stands under the augmenting third edge 864, in frame 10 the new 15,552 under the augmenting upper edge 11,664, before they are canceled. In the last frame 3 times 11,664 removes the dividend. {[this edition: frames 1, 5, 6, 7, 9, 10 and 12, row 2: the calculation gives 34,992; frames 2 and 6, row 4: 11,664; frames 9, 11 and 12, row 5: 5,184; frame 10, row 6: 5,184; row 7: 1,728; frame 11, row 4: 3,888]}}
\Unit{shushu-027.24}{27.24}{按：凡勾股難題，用立天元一法取之，多至三乗方而至。元李冶《測圓海鏡》一百七十問，僅一題取至五乗方，猶自以為煩。此題非甚難者，乃取至九乗方，蓋未得其要也。細校術草中亷隅積實之數，與立天元一法自然相生者廻殊。且凡立天元一法，開方後未有不得所求之數者；今得數自乗始為所之數，尤于古人立法之意不合。爰另立取法，並歩算之式於後。}{[Siku editors: In every case, when difficult base-and-altitude problems are derived by the method of setting up the celestial element, they reach at most the third-multiplication power and arrive there. Among the 170 problems in the \emph{Sea Mirror of Circle Measurements} by Li Ye of the Yuan dynasty, only one problem goes as far as the fifth-multiplication power, and he himself still regarded it as cumbersome. This problem is not very difficult, yet he carries it to the ninth-multiplication power, no doubt because he did not grasp its core. When we compare closely the numbers of the edge coefficients, corner coefficient, and accumulated dividend in the method and working, they differ utterly from those that arise of themselves by the method of setting up the celestial element. Besides, in every case with the method of setting up the celestial element, there is never an instance where root extraction fails to give the number sought. Here, the number you get has to be squared before it becomes the number aimed at {\zhsmall [this edition: \mbox{所求之數,} the number sought,]}, which is especially out of keeping with what the ancients intended when they established the method. So we have set up another method of derivation, together with the layout of the step-by-step calculation, below.]}
\Unit{shushu-027.25}{27.25}{法：立天元一為圓城徑，加三里，得三里多一元，為大股；自之，得九里多六元多一平方，為大股冪。九里為大勾，自得之八十一里，為大勾冪。相併，得九十里多六元多一年方，為大弦冪。又以大股為小勾弦和，三里為小勾弦較，和較相乗，得九里多三元，為小股冪。二分天元之一為小勾，加小勾三里，得三里多二分元之一，為小弦；自得之九里多三元多四分平方之一，為小弦冪。}{[Siku editors: Method: Set up the celestial element as the diameter of the circular city. Add 3 li to get 3 li plus 1 yuan for the large altitude. Square it to get 9 li plus 6 yuan plus 1 square for the square of the large altitude. Take 9 li as the large base and square it to get 81 li for the square of the large base. Add the two to get 90 li plus 6 yuan plus 1 year power {\zhsmall [this edition: \mbox{平方,} square power]} for the square of the large hypotenuse. Then take the large altitude as the sum of the small base and hypotenuse, and 3 li as the difference between them. Multiply the sum and the difference to get 9 li plus 3 yuan for the square of the small altitude. Take \(\tfrac{1}{2}\) of the celestial element as the small base. Add 3 li to the small base to get 3 li plus \(\tfrac{1}{2}\) yuan for the small hypotenuse. Square it to get 9 li plus 3 yuan plus \(\tfrac{1}{4}\) square for the square of the small hypotenuse.]}
\Unit{shushu-027.26}{27.26}{乃以小冪與大股冪相乗，得八十一里多八十一元多二十九平方又四分平方之一多四立方又二分之一多四分三乗方之一，寄之。又以大弦冪與小股冪相乗，得八百一十里多三百二十四元二十七平方三立方，與寄數等。両邉各减八十一里三百二十四元二十七平方三立方，得四分三乗方之一多一立方二平方又四分平方之一少二百四十三元，與七百二十九里等。各以四乗之，得一三乗方多六立方九平方九百七十二元，與二千九百一十六里等。乃以里數為實，以元數為益方，平方數為從上亷，立方数為從下亷，三乗方数為隅，開帯縱三乘方，得九里，為城徑。開方式附後。}{[Siku editors: Now multiply the small square by the square of the large altitude to get 81 li plus 81 yuan plus \(29\tfrac{1}{4}\) squares plus \(4\tfrac{1}{2}\) cubes plus \(\tfrac{1}{4}\) of a third-multiplication power. Set this aside. Then multiply the square of the large hypotenuse by the square of the small altitude to get 810 li plus 324 yuan plus 27 squares plus 3 cubes, equal to the number set aside. Subtract 81 li, 324 yuan, 27 squares, and 3 cubes from each side. This gives \(\tfrac{1}{4}\) of a third-multiplication power plus 1 cube {\zhsmall [this edition: \(1\tfrac{1}{2}\) cubes]} plus \(2\tfrac{1}{4}\) squares less 243 yuan, equal to 729 li. Multiply each side by 4 to get 1 third-multiplication power plus 6 cubes, 9 squares, and 972 yuan {\zhsmall [this edition: less 972 yuan]}, equal to 2,916 li. Now take the number of li as the dividend, the number of yuan as the augmenting linear coefficient, the number of squares as the appended upper edge coefficient, the number of cubes as the appended lower edge coefficient, and the number of third-multiplication powers as the corner coefficient. Perform root extraction of the third-multiplication power with appended terms to get 9 li, the diameter of the city. The layout for the root extraction follows.]}
\Unit{shushu-027.27}{27.27}{法：列寔及方、亷、隅数，約商九里。乃以隅生商，得九，入下亷，得一十五；又以下亷生商，得一百三十五，入上亷，得一百四十四；又以商生上亷，得一千二百九十六，以消益方，得二百二十四，為從方。以商生從方，得二千九百一十六，減實恰盡。為開得三乘方為九里，即城徑也。}{[Siku editors: Method: Set out the dividend and the linear, edge, and corner coefficients. Estimate the quotient at 9 li. Multiply the quotient by the corner coefficient to get 9 and add into the lower edge coefficient to get 15. Then multiply the quotient by the lower edge coefficient to get 135 and add into the upper edge coefficient to get 144. Then multiply the upper edge coefficient by the quotient to get 1,296. Use this to cancel the augmenting linear coefficient, leaving 224 {\zhsmall [this edition: 324]} for the appended linear coefficient. Multiply the appended linear coefficient by the quotient to get 2,916. Subtract it from the dividend, which is just exhausted. The result of the root extraction of the third-multiplication power is 9 li, the diameter of the city.]}
\UnitEnd{shushu-028.2}{28.2}{《數學九章》卷四上}{Mathematical Treatise in Nine Sections, Volume 4, Part 1}
\Chapter{9}{卷四下}{Volume 4, Part 2. Surveying (\emph{cewang})}{Volume 4, Part 2. Surveying (cewang)}{Volume 4, Part 2. Surveying (\emph{cewang})}
\Unit{shushu-029.1}{29.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-029.2}{29.2}{《數學九章》卷四下 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 4, Part 2. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-029.3}{29.3}{測望}{Surveying}
\Problem{33}{Sighting a Circular Enemy Camp}
\UnitHead{shushu-029.4}{29.4}{望敵圓營}{Sighting a Circular Enemy Camp}
\Unit{shushu-029.5}{29.5}{問：敵臨河為圎營，不知大小。自河南岸至其地七里，於其地立兩表，相去二步。其西表與敵營南北相直，人退西表一十二步，遥望東表，適與敵營圓邉參合。圓法用密率，里法三百六十。欲知其營周及徑各㡬何？答曰：營周六里一百二步七分步之六，徑二里。按：答數有誤，營周係六里七十六步又一萬一千九百二十一分步之四千九百四十八，徑係一里三百五十一步又一千七百零三分步之九百九十九。}{Question: The enemy has made a circular camp by the river, and its size is unknown. It is 7 li from the south bank of the river to the site. Set up two sighting poles at the site, 2 bu apart. The western sighting pole and the enemy camp lie in a north--south line. The observer goes back 12 bu from the western sighting pole and sights toward the eastern pole from a distance. It lines up exactly with the circular edge of the enemy camp. Use the precise rate for the circle and 360 for the li conversion factor. One wishes to know: What are the circumference and diameter of the camp? Answer: The circumference of the camp is 6 li \(102\tfrac{6}{7}\) bu and the diameter is 2 li. [Siku editors: The numbers in the answer are wrong. The camp's circumference is 6 li \(76\tfrac{4{,}948}{11{,}921}\) bu and its diameter is 1 li \(351\tfrac{999}{1{,}703}\) bu.]}
\Unit{shushu-029.6}{29.6}{術曰：以勾股夕桀求之。置表間自乗為勾冪，以退表自乗為股冪，併二冪為弦冪。置里通步，自之，乗勾冪為率，自乗為泛實{\zhsmall 按：此數當即為實，開𢃄從方。今不開平方，乃以此數自乗，並以此數升他數，開𢃄從三乗方，不合。}。半弦冪乗率為泛從上亷{\zhsmall 按：半弦冪即半弦自乗又倍之之數。}。以勾冪減股冪，餘四約之{\zhsmall 按：此即半勾半股各自乗相減之數。}，自乗為泛益隅{\zhsmall 三泛可約之為定。}。開連枝三乗玲瓏方，得營徑。以密率二千二乗七除為周。望敵圓營圖{\zhsmall 按：舊圖在草後，畫河水，今刪改，移於此。}}{Method: Seek it by dissection with Base and Altitude. Set out the interval between the sighting poles and square it for the square of the base. Square the distance back from the sighting pole for the square of the altitude. Add the two squares for the square of the hypotenuse. Set out the li and convert them to bu. Square this, multiply by the square of the base for the rate, and square the rate for the general dividend [Siku editors: This number should itself be the dividend in root extraction with an appended term. Instead of extracting the square root, the method squares this number, uses it to raise the other numbers as well, and performs root extraction of the third-multiplication power with appended terms. That will not do]. Multiply half the square of the hypotenuse by the rate for the general appended upper edge coefficient [Siku editors: Half the square of the hypotenuse is what one gets by squaring half the hypotenuse and then doubling it]. Subtract the square of the base from the square of the altitude and divide the remainder by 4 [Siku editors: This is just the difference when half the base and half the altitude are each squared], then square it for the general augmenting corner coefficient (the 3 general numbers can be reduced to definite numbers). Perform linked-branch openwork root extraction of the third-multiplication power to find the diameter of the camp. For the circumference, use the precise rate: multiply by 2,002 {\zhsmall [this edition: 22, \mbox{二十二]}} and divide by 7. Diagram for Sighting a Circular Enemy Camp [Siku editors: The old diagram stood after the working and showed the river. It has now been trimmed, revised, and moved here.]}
\Diagram{\begin{tikzpicture}[x=9mm,y=9mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{7}{7}\selectfont}]
\draw[line width=.5pt] (0,0) circle [radius=1];
\draw[line width=.5pt] (-1,0) -- (6.12,0);
\draw[line width=.5pt] (0,0) -- (0.1634,0.9866);
\draw[line width=.5pt] (0.1634,0.9866) -- (6.12,0);
\node at (-1.3,0) {河};
\node at (0,-0.32) {圓};
\node at (0,-0.64) {營};
\node at (5.1,0.72) {東};
\node at (5.1,0.4) {表};
\node at (5.1,-0.28) {西};
\node at (5.1,-0.6) {表};
\node at (5.95,-0.28) {人};
\node at (5.95,-0.6) {目};
\end{tikzpicture}}{The circular camp \mbox{(圓營)} with the river \mbox{(河);} on the right the observer's eye \mbox{(人目),} the western sighting pole \mbox{(西表)} in the line to the middle of the camp and the eastern pole \mbox{(東表)} in the line that touches its edge.}
\Unit{shushu-029.7}{29.7}{草曰：置表間二步，自乗得四，為勾冪；以退表一十二步，自乗得一百四十四，為股冪；以勾股二冪併之，得一百四十八，為弦冪。置七里，以里法三百六十步通之，得二千五百二十步，自乗得六百三十五萬四百，乗勾冪四，得二千五百四十萬一千六百，為率。以率自乗，得六百四十五萬二千四百一十二億八千一百五十六萬，為之實。乃半弦冪得七十四，乗率二千五百四十萬一千六百，得一十八億七千九百七十一萬八千四百，為泛從上亷。以勾冪四減股冪一百四十四，餘一百四十，以四約之，得三十五，以自乗得一千二百二十五，為泛益隅。置三泛求等，得一千二百二十五{\zhsmall 按：即泛益隅。}，俱以約之，得五千二百六十七億二千七百五十七萬七千六百為定實，一百五十三萬四千四百六十四為從上亷，一為定益隅。}{Working: Set out the 2 bu between the sighting poles and square it to get 4 for the square of the base. Square the 12 bu back from the sighting pole to get 144 for the square of the altitude. Add the two squares of the base and altitude to get 148 for the square of the hypotenuse. Set out 7 li and convert by the li conversion factor of 360 bu to get 2,520 bu. Square it to get 6,350,400 and multiply by 4, the square of the base, to get 25,401,600 for the rate. Square the rate to get 645,241,281,560,000 {\zhsmall [this edition: 645,241,282,560,000, as on the board]} for the dividend. Halve the square of the hypotenuse to get 74, and multiply by the rate of 25,401,600 to get 1,879,718,400 for the general appended upper edge coefficient. Subtract the square of the base, 4, from the square of the altitude, 144, leaving 140. Divide by 4 to get 35 and square it to get 1,225 for the general augmenting corner coefficient. Set out the 3 general numbers and seek their common measure. It is 1,225 [Siku editors: This is just the general augmenting corner coefficient]. Divide all of them by it to get 526,727,577,600 for the definite dividend, 1,534,464 for the appended upper edge coefficient, and 1 for the definite augmenting corner coefficient.}
\Unit{shushu-029.8}{29.8}{開玲瓏三乗方。乃以亷隅超二度約啇，置七百，上亷為一百五十三億四千四百六十四，益隅為一億。乃以上啇生隅，得七億，為益下亷；又以上啇生益亷，減從亷，餘一百四億四千四百六十四萬，為從上亷；又以上啇生從亷，得七百三十一億一千二百四十八萬，為從方。乃命上啇除實，實餘一百四十九億四千二十一萬七千六百。又以上啇生益隅入下亷，得一十四億，為益下亷；又以上啇生益亷，得益上亷，減從亷，餘六億四千四百六十四萬，為上亷；又以上啇生上亷入方，得七百七十六億二千四百九十六萬，為方；又以上啇生益隅入下亷，得二十一億；又以上啇生下亷為益上亷，減從亷，餘一百四十億五千五百三十六萬，為益上亷；又以上啇生益隅入下亷，得二十八億。}{Perform openwork root extraction of the third-multiplication power. Skip 2 places with the edge and corner coefficients to estimate the quotient, and set out 700. The upper edge coefficient is 15,300,004,464 {\zhsmall [this edition: 15,344,640,000]}, and the augmenting corner coefficient is 100,000,000. Multiply the corner coefficient by the top quotient to get 700,000,000 for the augmenting lower edge coefficient. Multiply the augmenting edge coefficient by the top quotient and subtract from the appended edge coefficient, leaving 10,444,640,000 for the appended upper edge coefficient. Multiply the appended edge coefficient by the top quotient to get 73,112,480,000 for the appended linear coefficient. Now apply the top quotient and subtract from the dividend, leaving 14,940,217,600. Again multiply the augmenting corner coefficient by the top quotient and add into the lower edge coefficient to get 1,400,000,000 for the augmenting lower edge coefficient. Multiply the augmenting edge coefficient by the top quotient to get an augmenting upper edge coefficient and subtract it from the appended edge coefficient, leaving 644,640,000 for the upper edge coefficient. Multiply the upper edge coefficient by the top quotient and add into the linear coefficient to get 77,624,960,000 for the linear coefficient. Again multiply the augmenting corner coefficient by the top quotient and add into the lower edge coefficient to get 2,100,000,000. Multiply the lower edge coefficient by the top quotient to make an augmenting upper edge coefficient and subtract it from the appended edge coefficient. The remainder is 14,055,360,000, for the augmenting upper edge coefficient. Again multiply the augmenting corner coefficient by the top quotient and add into the lower edge coefficient to get 2,800,000,000.}
\Unit{shushu-029.9}{29.9}{諸法皆退：方一退，為七十七億六千二百四十九萬六千；益上亷再退，為一億四千五十五萬三千六百；益下亷三退，為二百八十萬；益隅四退，為一萬。乃於上啇之次續啇，置二十步。以續啇生隅入下亷，為二百八十二萬；又以續啇生下亷入上亷，為一億四千六百一十九萬三千六百；又以續啇生上亷減從方，餘七十四億七千一十萬八十八百。乃命續啇除實，適盡。所得七百二十步，以里法約之，得二萬，為營徑。次以密率二十二乗七百二十，得一萬五千八百四十，為實，以七除之，得二千二百六十二步七分步之六，以里法約之，得六里一百二步七分步之六，為營周。}{Move all the divisors back: move the linear coefficient back 1 place to make 7,762,496,000; the augmenting upper edge coefficient back 2 places to make 140,553,600; the augmenting lower edge coefficient back 3 places to make 2,800,000; and the augmenting corner coefficient back 4 places to make 10,000. Now set out 20 bu as the continued quotient in the place next to the top quotient. Multiply the corner coefficient by the continued quotient and add into the lower edge coefficient to make 2,820,000. Multiply the lower edge coefficient by the continued quotient and add into the upper edge coefficient to make 146,193,600. Multiply the upper edge coefficient by the continued quotient and subtract from the appended linear coefficient, leaving 7,470,108,800. Now apply the continued quotient and subtract from the dividend, which is just exhausted. Divide the resulting 720 bu by the li conversion factor to get 20,000 {\zhsmall [this edition: 2 li, \mbox{二里]}} for the diameter of the camp. Next, following the precise rate, multiply 720 by 22 to get 15,840 for the dividend. Divide by 7 to get \(2{,}262\tfrac{6}{7}\) bu. Divide by the li conversion factor to get 6 li \(102\tfrac{6}{7}\) bu for the circumference of the camp.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&\kern4pt\BoardZh{表間}&2&&\kern4pt\BoardEn{between the poles}\cr
\RodInt{2}&&\kern4pt\BoardZh{表間}&2&&\kern4pt\BoardEn{between the poles}\cr
\RodInt{4}&&\kern4pt\BoardZh{步\ 勾冪}&4&&\kern4pt\BoardEn{bu, squared base}\cr
\RodInt{12}&&\kern4pt\BoardZh{退表}&12&&\kern4pt\BoardEn{distance back from the pole}\cr
\RodInt{12}&&\kern4pt\BoardZh{退表}&12&&\kern4pt\BoardEn{distance back from the pole}\cr
\RodInt{144}&&\kern4pt\BoardZh{步\ 股冪}&144&&\kern4pt\BoardEn{bu, squared altitude}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4}&&\kern4pt\BoardZh{勾冪}&4&&\kern4pt\BoardEn{squared base}\cr
\RodInt{144}&&\kern4pt\BoardZh{股冪}&144&&\kern4pt\BoardEn{squared altitude}\cr
\RodInt{148}&&\kern4pt\BoardZh{弦冪}&148&&\kern4pt\BoardEn{squared hypotenuse}\cr
\RodInt{7}&&\kern4pt\BoardZh{里數}&7&&\kern4pt\BoardEn{number of li}\cr
\RodInt{360}&&\kern4pt\BoardZh{步\ 里法}&360&&\kern4pt\BoardEn{bu, bu in a li}\cr
\RodInt{2520}&&\kern4pt\BoardZh{步\ 得}&2,520&&\kern4pt\BoardEn{bu, found}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2520}&&\kern4pt\BoardZh{得}&2,520&&\kern4pt\BoardEn{found}\cr
\RodInt{2420}&&\kern4pt\BoardZh{得}&2,420&&\kern4pt\BoardEn{found}\cr
\RodInt{6350400}&&\kern4pt\BoardZh{得冪}&6,350,400&&\kern4pt\BoardEn{square found}\cr
\RodInt{4}&&&4&&\cr
\RodInt{25401600}&&\kern4pt\BoardZh{率}&25,401,600&&\kern4pt\BoardEn{rate}\cr
\RodInt{25401600}&&\kern4pt\BoardZh{率}&25,401,600&&\kern4pt\BoardEn{rate}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{645241282560000}&&\kern4pt\BoardZh{泛實}&645,241,282,560,000&&\kern4pt\BoardEn{general dividend}\cr
\RodInt{74}&&\kern4pt\BoardZh{半弦冪}&74&&\kern4pt\BoardEn{half the squared hypotenuse}\cr
\RodInt{25401600}&&\kern4pt\BoardZh{率}&25,401,600&&\kern4pt\BoardEn{rate}\cr
\RodInt{1879718400}&&\kern4pt\BoardZh{泛從亷}&1,879,718,400&&\kern4pt\BoardEn{general appended edge coefficient}\cr
\RodInt{4}&&\kern4pt\BoardZh{勾冪}&4&&\kern4pt\BoardEn{squared base}\cr
\RodInt{144}&&\kern4pt\BoardZh{股冪}&144&&\kern4pt\BoardEn{squared altitude}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{140}&&\kern4pt\BoardZh{餘}&140&&\kern4pt\BoardEn{remainder}\cr
\RodInt{4}&&\kern4pt\BoardZh{約法}&4&&\kern4pt\BoardEn{divisor for reducing}\cr
\RodInt{135}&&\kern4pt\BoardZh{得}&135&&\kern4pt\BoardEn{found}\cr
\RodInt{35}&&\kern4pt\BoardZh{得}&35&&\kern4pt\BoardEn{found}\cr
\RodInt{1225}&&\kern4pt\BoardZh{泛益隅}&1,225&&\kern4pt\BoardEn{general augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}置三泛，求等，得一千三百二十五，以約三泛數。}\par Set out the three general values and seek their common measure, getting 1,325 [this edition: 1,225]. Reduce the three general values by it.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{645241282560000}&&\kern4pt\BoardZh{步\ 泛實}&645,241,282,560,000&&\kern4pt\BoardEn{bu, general dividend}\cr
\RodInt{1879718400}&&\kern4pt\BoardZh{泛從上亷}&1,879,718,400&&\kern4pt\BoardEn{general appended upper edge coefficient}\cr
\RodInt{1225}&&\kern4pt\BoardZh{泛益隅}&1,225&&\kern4pt\BoardEn{general augmenting corner coefficient}\cr
\RodInt{1225}&&\kern4pt\BoardZh{等數}&1,225&&\kern4pt\BoardEn{common measure}\cr
}{150pt}{{\color{black!70}以等約三泛。}\par Reduce the three general values by the common measure.}}%
}{{[this edition: frame 3, row 2: the calculation gives 2,520; frame 5, row 3: 35]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&\kern4pt\BoardZh{商}&0&&\kern4pt\BoardEn{quotient}\cr
\RodInt{526727577600}&&\kern4pt\BoardZh{實}&526,727,577,600&&\kern4pt\BoardEn{dividend}\cr
\multispan3\BoardStrut\hfil\BoardZh{方}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{linear coefficient}\hfil\cr
\RodInt{1534464}&&\kern4pt\BoardZh{從亷}&1,534,464&&\kern4pt\BoardEn{appended edge coefficient}\cr
\RodInt{0}&&\kern4pt\BoardZh{下亷}&0&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}空方一進，從上亷二進，空下亷三進，益隅四進。}\par The empty linear coefficient advances once, the appended upper edge coefficient twice, the empty lower edge coefficient three times, and the augmenting corner coefficient four times.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{526727577600}&&\kern4pt\BoardZh{實}&526,727,577,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{0}&&\kern4pt\BoardZh{方}&0&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1534464}&&\kern4pt\BoardZh{上亷}&1,534,464&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{0}&&\kern4pt\BoardZh{下亷}&0&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&&1&&\cr
}{150pt}{{\color{black!70}同前各進。}\par Each advances again as before.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{步\ 商}&700&&\kern4pt\BoardEn{bu, quotient}\cr
\RodInt{526727577600}&&&526,727,577,600&&\cr
\RodInt{0}&&\kern4pt\BoardZh{方}&0&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1534464}&&\kern4pt\BoardZh{上亷}&1,534,464&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{0}&&\kern4pt\BoardZh{下亷}&0&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}約實，置商七百步，生隅，得下亷。}\par Estimate from the dividend and set out 700 bu as the quotient. Multiply the corner coefficient by it to get the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{526727577600}&&&526,727,577,600&&\cr
\RodInt{0}&&\kern4pt\BoardZh{方}&0&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1534464}&&\kern4pt\BoardZh{上亷}&1,534,464&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{700}&&\kern4pt\BoardZh{下亷}&700&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以商生下亷，得益上亷。}\par Multiply the lower edge coefficient by the quotient to get the augmenting upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{526727577600}&&&526,727,577,600&&\cr
\RodInt{0}&&\kern4pt\BoardZh{方}&0&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1044464}&&\kern4pt\BoardZh{從上亷}&1,044,464&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{490000}&&\kern4pt\BoardZh{益上亷}&490,000&&\kern4pt\BoardEn{augmenting upper edge coefficient}\cr
\RodInt{700}&&\kern4pt\BoardZh{益下亷}&700&&\kern4pt\BoardEn{augmenting lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以益上亷消從上亷，餘是從上亷。}\par Cancel the augmenting upper edge coefficient against the appended one. What is left is the appended upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{526777577600}&&&526,777,577,600&&\cr
\RodInt{0}&&\kern4pt\BoardZh{方}&0&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1044464}&&\kern4pt\BoardZh{從上亷}&1,044,464&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{700}&&\kern4pt\BoardZh{下亷}&700&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以商生上亷，得從方。}\par Multiply the upper edge coefficient by the quotient to get the appended linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{526727577600}&&&526,727,577,600&&\cr
\RodInt{731124800}&&\kern4pt\BoardZh{方}&731,124,800&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1044464}&&\kern4pt\BoardZh{從上亷}&1,044,464&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{700}&&\kern4pt\BoardZh{下亷}&700&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}乃以從方命上商徐實。}\par Now apply the top quotient to the appended linear coefficient and subtract from the dividend.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{4940217600}&&&4,940,217,600&&\cr
\RodInt{731124800}&&\kern4pt\BoardZh{方}&731,124,800&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1044464}&&\kern4pt\BoardZh{從上亷}&1,044,464&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{700}&&\kern4pt\BoardZh{下亷}&700&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{益隅}&1&&\kern4pt\BoardEn{augmenting corner coefficient}\cr
}{150pt}{{\color{black!70}復以商生隅，入下亷。}\par Again multiply the corner coefficient by the quotient and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{4940217600}&&\kern4pt\BoardZh{實}&4,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{726224800}&&\kern4pt\BoardZh{方}&726,224,800&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1044464}&&\kern4pt\BoardZh{從上亷}&1,044,464&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{980000}&&\kern4pt\BoardZh{益上亷}&980,000&&\kern4pt\BoardEn{augmenting upper edge coefficient}\cr
\RodInt{1400}&&\kern4pt\BoardZh{益下亷}&1,400&&\kern4pt\BoardEn{augmenting lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以商生下亷，得益上亷，相消從上亷，得上亷。}\par Multiply the lower edge coefficient by the quotient to get the augmenting upper edge coefficient. Cancel it against the appended one to get the upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&\kern4pt\BoardZh{實}&14,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{7311248}&&\kern4pt\BoardZh{方}&7,311,248&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{64464}&&\kern4pt\BoardZh{上亷}&64,464&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{1400}&&\kern4pt\BoardZh{下亷}&1,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以商生上亷，入方，得後方。}\par Multiply the upper edge coefficient by the quotient and add it into the linear coefficient to get the next linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&\kern4pt\BoardZh{實}&14,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{7762496}&&\kern4pt\BoardZh{方}&7,762,496&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{64464}&&\kern4pt\BoardZh{上亷}&64,464&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{1400}&&\kern4pt\BoardZh{下亷}&1,400&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}仍以商復生隅，入下亷。}\par Once more multiply the corner coefficient by the quotient and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&\kern4pt\BoardZh{實}&14,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{776249600}&&\kern4pt\BoardZh{方}&776,249,600&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{64464}&&\kern4pt\BoardZh{下亷}&64,464&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{2100}&&\kern4pt\BoardZh{下亷}&2,100&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}又以商生下亷，得益上亷。}\par Again multiply the lower edge coefficient by the quotient to get the augmenting upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14990217600}&&\kern4pt\BoardZh{實}&14,990,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{776749600}&&\kern4pt\BoardZh{方}&776,749,600&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{64464}&&\kern4pt\BoardZh{從上亷}&64,464&&\kern4pt\BoardEn{appended upper edge coefficient}\cr
\RodInt{1470000}&&\kern4pt\BoardZh{益上亷}&1,470,000&&\kern4pt\BoardEn{augmenting upper edge coefficient}\cr
\RodInt{2100}&&\kern4pt\BoardZh{下亷}&2,100&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}上亷益從相消。}\par Cancel the augmenting and appended upper edge coefficients against each other.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&\kern4pt\BoardZh{實}&14,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{776249600}&&\kern4pt\BoardZh{方}&776,249,600&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1405536}&&\kern4pt\BoardZh{益亷}&1,405,536&&\kern4pt\BoardEn{augmenting edge coefficient}\cr
\RodInt{2100}&&\kern4pt\BoardZh{下亷}&2,100&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}還以商生隅，入下亷。}\par Go back to the corner coefficient, multiply it by the quotient, and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{700}&&\kern4pt\BoardZh{商}&700&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&&14,940,217,600&&\cr
\RodInt{776245600}&&&776,245,600&&\cr
\RodInt{1405536}&&\kern4pt\BoardZh{上亷}&1,405,536&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2800}&&\kern4pt\BoardZh{下亷}&2,800&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}從方一退，上亷再退，下亷三退，益隅四退。}\par The appended linear coefficient moves back once, the upper edge twice, the lower edge three times, and the augmenting corner four times.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{720}&&\kern4pt\BoardZh{商}&720&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&\kern4pt\BoardZh{實}&14,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{776249600}&&\kern4pt\BoardZh{方}&776,249,600&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1405536}&&\kern4pt\BoardZh{上亷}&1,405,536&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2800}&&\kern4pt\BoardZh{下亷}&2,800&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}續以商生隅，入下亷。}\par Next multiply the corner coefficient by the continued quotient and add it into the lower edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{720}&&\kern4pt\BoardZh{商}&720&&\kern4pt\BoardEn{quotient}\cr
\RodInt{14940217600}&&\kern4pt\BoardZh{實}&14,940,217,600&&\kern4pt\BoardEn{dividend}\cr
\RodInt{276249600}&&\kern4pt\BoardZh{方}&276,249,600&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1405536}&&\kern4pt\BoardZh{上亷}&1,405,536&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2820}&&\kern4pt\BoardZh{下亷}&2,820&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}又以商生下亷，入上亷。}\par Again multiply the lower edge coefficient by the quotient and add it into the upper edge coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{720}&&\kern4pt\BoardZh{商}&720&&\kern4pt\BoardEn{quotient}\cr
\RodInt{1494021760}&&\kern4pt\BoardZh{實}&1,494,021,760&&\kern4pt\BoardEn{dividend}\cr
\RodInt{776249600}&&\kern4pt\BoardZh{方}&776,249,600&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1461936}&&\kern4pt\BoardZh{上亷}&1,461,936&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2820}&&\kern4pt\BoardZh{下亷}&2,820&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}再以商生上亷，消從方。}\par Once more multiply the upper edge coefficient by the quotient and cancel it against the appended linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{720}&&\kern4pt\BoardZh{商}&720&&\kern4pt\BoardEn{quotient}\cr
\RodInt{1494021760}&&\kern4pt\BoardZh{實}&1,494,021,760&&\kern4pt\BoardEn{dividend}\cr
\RodInt{747010880}&&\kern4pt\BoardZh{方}&747,010,880&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{1461936}&&\kern4pt\BoardZh{上亷}&1,461,936&&\kern4pt\BoardEn{upper edge coefficient}\cr
\RodInt{2720}&&\kern4pt\BoardZh{下亷}&2,720&&\kern4pt\BoardEn{lower edge coefficient}\cr
\RodInt{1}&&\kern4pt\BoardZh{隅}&1&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}乃以從方命續商，除實適盡。}\par Now apply the continued quotient to the appended linear coefficient and subtract from the dividend. It comes out exactly.}}%
}{The root of \(-x^{4} + 1{,}534{,}464 x^{2} - 526{,}727{,}577{,}600 = 0,\) 720 bu. {[this edition: frame 6, row 2: the calculation gives 526,727,577,600; frames 8, 9 and 13, row 2: 14,940,217,600; frame 9, row 3: 731,124,800; frames 13, 15 and 17, row 3: 776,249,600; frame 19, row 5: 2,820; 徐 in frame 7 is a slip for 除, 下亷 in row 4 of frame 12 for 上亷]}}
\Unit{shushu-029.11}{29.11}{按：此題用平方可矣。術中所謂率者，即平方實也。乃復加自乗，開三乗方，徒為繁冗耳。且乗從亷用半弦自乗之倍數，乗隅數應用半股自乗之數；今用勾股冪較四分之一，即用半股冪半勾冪之較，比半股自乗數小一半勾自乗數，故得數較大。若轉求表間及退步，必與原數不合。試以相去七里為大勾弦和，營徑三里為倍大勾，相減得五里為大勾弦較，和相乗得較三十五為大股冪，大勾弦里自之仍得一為大勾冪。置小勾冪四步，以大股冪乗之，得百百四十步，以大勾冪除之，仍得一百四十步為小股冪，比原小股冪少四步，其術之疎可知矣。設用平方法如左。}{[Siku editors: For this problem a square root is enough. What the method calls the rate is just the dividend for the square root. To square it again and perform root extraction of the third-multiplication power only makes extra work. Besides, the multiplier for the appended edge coefficient is twice the square of half the hypotenuse; the multiplier for the corner coefficient should be the square of half the altitude. Instead the method uses \(\tfrac{1}{4}\) of the difference between the squares of the base and altitude. That is the difference between the squares of half the altitude and half the base, which is smaller than the square of half the altitude by 1 square of half the base. So the result is too large. If one works back to find the interval between the sighting poles and the distance walked back, they are bound not to agree with the original numbers. Try taking the distance of 7 li as the sum of the large base and hypotenuse, and the camp's diameter of 3 li {\zhsmall [this edition: 2 li]} as twice the large base. Subtract one from the other to get 5 li for the difference between the large base and hypotenuse. Multiply the sum and difference to get 35 for the square of the large altitude. Square the large base and hypotenuse in li {\zhsmall [this edition: the large base, 1 li, squared]} to get 1 again for the square of the large base. Set out 4 bu, the square of the small base. Multiply by the square of the large altitude to get 10,040 bu {\zhsmall [this edition: \mbox{一百四十,} 140 bu]}; divide by the square of the large base to get 140 bu again for the square of the small altitude. This is 4 bu less than the original square of the small altitude. That shows how loose the method is. Let us use the square root method, as shown at the left.]}
\Unit{shushu-029.12}{29.12}{法：立天元一為營徑。相去七里，通為二千五百二十步，為大勾弦和。相減，得二千五百二十步少一元，為大勾弦較。和較相乗，得六百三十五萬零四百步二千五百二十元，為大少股冪。天元一半之，以減相去步，得二千五百二十步少二分天元之一，為大弦。自之，得六百三十五萬零四百步少二千五百二十元多四分平方之一，為大弦冪。退步十二為小股，自之，得一百四十四步，為小股冪。表間二步為小勾，自之，得四步，為小勾冪。相併，得一百四十八步，為小弦冪。}{[Siku editors: Method: Set up the celestial element as the diameter of the camp. Convert the distance of 7 li to 2,520 bu for the sum of the large base and hypotenuse. Subtract to get 2,520 bu less 1 yuan for the difference between the large base and hypotenuse. Multiply the sum and difference to get 6,350,400 bu, 2,520 yuan, for the square of the large altitude. Halve the celestial element and subtract it from the distance in bu to get 2,520 bu less \(\tfrac{1}{2}\) of the celestial element for the large hypotenuse. Square it to get 6,350,400 bu less 2,520 yuan plus \(\tfrac{1}{4}\) square for the square of the large hypotenuse. Take the 12 bu walked back as the small altitude and square it to get 144 bu for the square of the small altitude. Take the 2 bu between the sighting poles as the small base and square it to get 4 bu for the square of the small base. Add the two to get 148 bu for the square of the small hypotenuse.]}
\Unit{shushu-029.13}{29.13}{以小弦冪乗大股冪，得九億三千九百八十五萬九千二百步少三十七萬二千九百六十元，寄之。又以小股冪乗大弦冪，得九億一千四百四十五萬七千六百步少三十六萬二千八百八十元多三十六平方，與寄數為相等。兩邉各減九億一千四百四十五萬七千六百步，各加三十七萬二千九百六十元，得二千五百四十萬零一千六百步{\zhsmall 即術中率數}，與三十六平方多一萬零八十元等。三數求總等，得三十六。約步數，得七十萬零五千六百，為長方積，為實；約元數，得二百八十，為從方，為長闊較；約平方數，得一，為隅。用𢃄從平方法開，得闊七百一十一步又一千七百零三分步之九百九十九，為營徑步。}{[Siku editors: Multiply the square of the large altitude by the square of the small hypotenuse to get 939,859,200 bu less 372,960 yuan, and set it aside. Then multiply the square of the large hypotenuse by the square of the small altitude to get 914,457,600 bu less 362,880 yuan plus 36 squares, equal to the number set aside. Subtract 914,457,600 bu from each side and add 372,960 yuan to each side. This gives 25,401,600 bu (this is just the rate in the method), equal to 36 squares plus 10,080 yuan. Seek the general common measure of the 3 numbers. It is 36. Divide the number in bu by it to get 705,600 for the area of the rectangle, the dividend. Divide the number of yuan by it to get 280 for the appended linear coefficient, the difference between the length and width. Divide the number of squares by it to get 1 for the corner coefficient. Extract the square root with an appended term to get a width of \(711\tfrac{999}{1{,}703}\) bu, the diameter of the camp in bu.]}
\Unit{shushu-029.14}{29.14}{以密率用二十二乗之，徑七除之，得二千二百三十六步又一萬一千九百二十一分步之四千九百四十八，為營周步。各以里率収之，得營周六里七十六步又一萬一千九百二十一分步之四千九百四十八，營徑一里三百五十一步又一千七百零三分步之九百九十九。}{[Siku editors: For the precise rate, multiply it by 22 and divide by 7, the diameter term, to get \(2{,}236\tfrac{4{,}948}{11{,}921}\) bu for the circumference of the camp in bu. Convert each by the li rate to get a camp circumference of 6 li \(76\tfrac{4{,}948}{11{,}921}\) bu and a camp diameter of 1 li \(351\tfrac{999}{1{,}703}\) bu.]}
\Unit{shushu-029.15}{29.15}{還原之法：置營徑步數，通分納子，得一二一一八三二分，為倍大勾分數。又以分母通相去步，得四二九一五六□分，為大勾弦和分數。二數相減，餘三□七九七二八分，為大勾弦較分數。和較分數相乗，得一三二一六八三七四五九六八分，為大股冪分。倍大勾分折半，得六□五九一六，自之，得三六七一三四一九九□五六分，為大勾冪分。及以小勾冪四步乗大股冪分，得五二八六七三四九九八二七二□分，以大勾冪分除之，得一百四十四步為小股冪，與原數合。此猶用西表相去步也。若細較之，當用人目相去步，則營周當多十二步餘，營徑當多四步不足也。}{[Siku editors: Method for recovering the original numbers: Set out the camp's diameter in bu. Convert into parts and add in the numerator to get 1,211,832 parts for twice the large base. Then use the denominator to convert the distance in bu and get 4,291,56□ {\zhsmall [this edition: 4,291,560]} parts for the sum of the large base and hypotenuse. Subtract one number from the other, leaving 3,□79,728 {\zhsmall [this edition: 3,079,728]} parts for the difference between the large base and hypotenuse. Multiply the parts for the sum and difference to get 1,321,683,745,968 {\zhsmall [this edition: 13,216,837,495,680]} parts for the square of the large altitude. Halve the parts for twice the large base to get 6□5,916 {\zhsmall [this edition: 605,916]}, and square it to get 367,134,199,□56 {\zhsmall [this edition: 367,134,199,056]} parts for the square of the large base. Then multiply the parts for the square of the large altitude by the square of the small base, 4 bu, to get 52,867,349,982,72□ {\zhsmall [this edition: 52,867,349,982,720]} parts. Divide by the parts for the square of the large base to get 144 bu for the square of the small altitude, which agrees with the original number. This still uses the distance in bu from the western sighting pole. In a closer reckoning one should use the distance in bu from the eye. The camp's circumference would then be greater by more than 12 bu, and its diameter by less than 4 bu.]}
\Problem{34}{Finding the Enemy’s Numbers by Sighting}
\UnitHead{shushu-029.16}{29.16}{望知敵衆}{Finding the Enemy's Numbers by Sighting}
\Unit{shushu-030.1}{30.1}{問：敵為圓營，在水北平沙，不知人數。諜稱彼營布卒，占地方八尺。我軍在水南山原，於下立表，髙八丈，與原山腰等平。自表端引䋲，虚量平至人足三十步。人立其處，望彼營北陵，與表端參合；又望營南陵，入表端八尺。人目髙四尺八寸。以圓密率入重差，求敵衆合得㡬何？答曰：敵衆八百四十九人。}{Question: The enemy has made a circular camp on the level sand north of the water, and their numbers are unknown. A spy reports that the soldiers are stationed in the camp with a square 8 chi on a side for each. Our army is on the mountain plateau south of the water. Set up a sighting pole 8 zhang high below it, with its top level with the plateau partway up the mountainside. Stretch a rope from the top of the pole to measure level through the air as far as the observer's feet: 30 bu. The observer stands there and sights the northern rim of the enemy camp, which lines up with the top of the pole. Sighting the southern rim of the camp, the line falls 8 chi down from the top of the pole. The eye is 4 chi 8 cun high. Enter the precise rate for the circle into double differences: How many people should that give for the enemy force? Answer: The enemy force numbers 849 people.}
\Unit{shushu-030.2}{30.2}{按數不合，應二百七十三人，其故詳草後。}{[Siku editors: The number does not agree. It should be 273 people. The reason is given in detail after the working.]}
\Unit{shushu-030.3}{30.3}{術曰：以勾股乗之。置人退表步{\zhsmall 按此條誤，法應置表髙}，乗入表為實，以人目髙為法，除之，得徑。以密周率乗徑，得數為實；以密徑率因人立為法，約之，得外周人數，餘収為一。副置，加六，以乗副，得數為實，如一十二而一，餘亦収為全。}{Method: Use Base and Altitude to multiply it {\zhsmall [this edition: \mbox{求,} seek, as in the other methods]}. Set out the distance in bu that the observer goes back from the sighting pole [Siku editors: This step is wrong. The method should set out the height of the sighting pole], and multiply by the distance inside the pole for the dividend. Use the height of the eye as the divisor and divide to get the diameter. Multiply the diameter by the circumference term of the precise rate and use the result as the dividend. Multiply each person's standing room by the diameter term of the precise rate for the divisor. Divide by it to get the number of people around the outside, counting any remainder as 1. Set it out on the side. Add 6 and multiply by the number on the side for the dividend. Divide by 12, again counting any remainder as a whole.}
\Unit{shushu-030.4}{30.4}{望知敵衆圖{\zhsmall 按舊圖畵山水，在術前，今刪改移於此}}{Diagram for Determining Enemy Numbers by Sighting [Siku editors: The old diagram drew mountains and water and stood before the method. Now it is pruned, revised, and moved here.]}
\Diagram{\begin{tikzpicture}[x=0.195mm,y=0.195mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.8}{6.8}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,143) -- (-301.8889,0) -- cycle;
\draw[line width=.5pt] (0,143) -- (-200,0);
\draw[line width=.5pt] (-38,0) -- (-38,125) -- (0,125);
\draw[line width=.5pt] (-250.9444,0) circle [radius=50.9444];
\node at (-250.9444,-14) {營};
\node at (0,175) {人};
\node at (0,159) {目};
\node at (9,125) {入};
\node at (9,109) {表};
\node at (-19,101) {表};
\node at (-19,81) {髙};
\node at (-19,61) {八};
\node at (-19,41) {尺};
\end{tikzpicture}}{The camp \mbox{(營),} the sighting pole, ``height of the pole 8 zhang'' (the print has 尺 for \mbox{丈),} the eye \mbox{(人目),} and the part inside the pole \mbox{(入表)} between the two lines of sight. Not to scale, as in the print.}
\Unit{shushu-030.5}{30.5}{草曰：置人立退表三十步，以步法五尺展為五十寸通之，得一千五百寸，乗入表八尺，得一十二萬寸，為實。}{Working: Set out the 30 bu from the sighting pole back to where the observer stands. Express the bu conversion factor of 5 chi as 50 cun and convert by it to get 1,500 cun. Multiply by the 8 chi inside the pole to get 120,000 cun for the dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&\kern4pt\BoardZh{步\ 人退表}&30&&\kern4pt\BoardEn{bu, observer's distance back from the pole}\cr
\RodInt{5}&&\kern4pt\BoardZh{尺\ 步法}&5&&\kern4pt\BoardEn{chi, chi in a bu}\cr
\RodInt{50}&&\kern4pt\BoardZh{寸}&50&&\kern4pt\BoardEn{cun}\cr
\RodInt{1500}&&\kern4pt\BoardZh{寸}&1,500&&\kern4pt\BoardEn{cun}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{120000}&&\kern4pt\BoardZh{寸}&120,000&&\kern4pt\BoardEn{cun}\cr
\RodInt{80}&&\kern4pt\BoardZh{寸\ 入表}&80&&\kern4pt\BoardEn{cun, distance inside the pole}\cr
\RodInt{1500}&&\kern4pt\BoardZh{寸}&1,500&&\kern4pt\BoardEn{cun}\cr
}{150pt}{}}%
}{}
\UnitCont{以人目髙四十八寸為法，除之。}{Use the eye height of 48 cun as divisor and divide.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2500}&&\kern4pt\BoardZh{為徑}&2,500&&\kern4pt\BoardEn{the diameter}\cr
\RodInt{120000}&&\kern4pt\BoardZh{寸\ 實}&120,000&&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{48}&&\kern4pt\BoardZh{寸}&48&&\kern4pt\BoardEn{cun}\cr
}{150pt}{}}%
}{}
\UnitCont{以密率周法二十二乗徑二千五百，得五萬五千寸，為實。}{Multiply the diameter of 2,500 by 22, the circumference term of the precise rate, to get 55,000 cun for the dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2500}&&\kern4pt\BoardZh{寸\ 為徑}&2,500&&\kern4pt\BoardEn{cun, the diameter}\cr
\RodInt{22}\kern5.4\TU&&\kern4pt\BoardZh{密周}&22\kern1\TU&&\kern4pt\BoardEn{precise rate, circumference}\cr
\RodInt{55000}&&\kern4pt\BoardZh{寸\ 實}&55,000&&\kern4pt\BoardEn{cun, dividend}\cr
}{150pt}{}}%
}{}
\UnitCont{以密率徑法七因諜稱人立八尺，得五百六十，為法。}{Multiply the 8 chi that the spy reports for each person's standing room by 7, the diameter term of the precise rate, to get 560 for the divisor.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7}&&\kern4pt\BoardZh{密徑法}&7&&\kern4pt\BoardEn{precise rate, diameter, divisor}\cr
\RodInt{80}&&\kern4pt\BoardZh{人立}&80&&\kern4pt\BoardEn{place of one man}\cr
\RodInt{560}&&\kern4pt\BoardZh{寸\ 法}&560&&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&\kern4pt\BoardZh{商}&0&&\kern4pt\BoardEn{quotient}\cr
\RodInt{55000}&&\kern4pt\BoardZh{寸\ 實}&55,000&&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{560}&&\kern4pt\BoardZh{寸\ 法}&560&&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{}}%
}{}
\UnitCont{以法五百六十寸約實五萬五千寸，得九十八人，為外周人數，不盡一百二十寸，棄之。}{Divide the dividend of 55,000 cun by the divisor of 560 cun to get 98 people around the outside. There is a remainder of 120 cun; discard it.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{98}&&\kern4pt\BoardZh{外周}&98&&\kern4pt\BoardEn{outer circumference}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 弃余 不盡}&12&&\kern4pt\BoardEn{cun, remainder, discarded}\cr
\RodInt{56}&&\kern4pt\BoardZh{法}&56&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{}}%
}{}
\UnitCont{副置外周九十八人，加六，得一百四人，乗副為實。}{Set out on the side the 98 people around the outside. Add 6 to get 104 people and multiply by the number on the side for the dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{98}&&\kern4pt\BoardZh{副}&98&&\kern4pt\BoardEn{side}\cr
\RodInt{98}&&\kern4pt\BoardZh{正}&98&&\kern4pt\BoardEn{principal}\cr
\RodInt{6}&&\kern4pt\BoardZh{人\ 圓差}&6&&\kern4pt\BoardEn{men, circle difference}\cr
\RodInt{104}&&\kern4pt\BoardZh{得}&104&&\kern4pt\BoardEn{found}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&\kern4pt\BoardZh{商}&0&&\kern4pt\BoardEn{quotient}\cr
\RodInt{10192}&&\kern4pt\BoardZh{人\ 實}&10,192&&\kern4pt\BoardEn{men, dividend}\cr
\RodInt{12}&&\kern4pt\BoardZh{法}&12&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}以十二為法。}\par Take 12 as the divisor.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{00}&&\kern4pt\BoardZh{商}&00&&\kern4pt\BoardEn{quotient}\cr
\RodInt{10192}&&\kern4pt\BoardZh{實}&10,192&&\kern4pt\BoardEn{dividend}\cr
\RodInt{12}\kern5.4\TU&&\kern4pt\BoardZh{法}&12\kern1\TU&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}以法退一步。}\par The divisor moves back 1 place [this edition: advances 1 place].}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{800}&&\kern4pt\BoardZh{商}&800&&\kern4pt\BoardEn{quotient}\cr
\RodInt{10192}&&\kern4pt\BoardZh{實}&10,192&&\kern4pt\BoardEn{dividend}\cr
\RodInt{12}\kern10.8\TU&&\kern4pt\BoardZh{法}&12\kern10.8\TU&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}法進二，商八百。}\par The divisor advances 2 places. The quotient is 800.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{840}&&&840&&\cr
\RodInt{162}&&\kern4pt\BoardZh{實}&162&&\kern4pt\BoardEn{dividend}\cr
\RodInt{12}\kern5.4\TU&&\kern4pt\BoardZh{法}&12\kern1\TU&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}法退，商四十。}\par The divisor moves back. The quotient is 40.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{849}&&\kern4pt\BoardZh{人\ 敵衆}&849&&\kern4pt\BoardEn{men, the enemy's numbers}\cr
\RodInt{4}&&\kern4pt\BoardZh{棄數 不盡}&4&&\kern4pt\BoardEn{remainder, discarded}\cr
\RodInt{12}&&\kern4pt\BoardZh{法}&12&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}得八百四十九，為敵衆，不盡棄之。}\par This gives 849, the enemy's numbers. Discard the remainder.}}%
}{{[this edition: frame 5, row 2: the calculation gives 112]}}
\Unit{shushu-030.6}{30.6}{按此術應置表髙加人目髙以入表，棄之，誤置退步以入表乗之，故人數差多二倍，盖思省偶未至耳。至求人數，先用密率，次用束箭法，亦未盡合題問。今依其數各步於後。}{[Siku editors: This method ought to set out the pole height, add the eye height, and with the inward sighting interval discard it {\zhsmall [this edition: 棄 for \mbox{乘:} and multiply it by the inward sighting interval]}. He mistakenly set out the step-back bu and multiplied it by the inward sighting interval, so the number of men is off by two times too many, no doubt because his thinking happened to fall short. As for finding the number of men, first using the precise rate and then using the arrow-bundle method also does not fully agree with what the problem asks. Now we work each out step by step below according to his numbers.]}
\Unit{shushu-030.7}{30.7}{求營徑：置表髙八丈，加人目髙四尺八寸，得八丈四尺八寸，以入表八尺乗之，得六萬七千八百四十寸，以人目髙除之，得一十四丈一尺三寸又三分寸之一，為營徑。盖以表髙加人目髙為大股，營徑為大勾較，人目髙為小股，入表為小勾較。置大股，以小勾較乗之，以小股除之，即得大勾較也。}{[Siku editors: Finding the camp's diameter: Set out the sighting pole's height of 8 zhang. Add the eye height of 4 chi 8 cun to get 8 zhang 4 chi 8 cun. Multiply by the 8 chi inside the pole to get 67,840 cun. Divide by the height of the eye to get 14 zhang 1 chi \(3\tfrac{1}{3}\) cun for the diameter of the camp. The point is that the height of the sighting pole plus the height of the eye is the large altitude, the camp's diameter is the difference of the large bases, the height of the eye is the small altitude, and the distance inside the pole is the difference of the small bases. Set out the large altitude, multiply it by the difference of the small bases, and divide by the small altitude. That gives the difference of the large bases.]}
\Unit{shushu-030.8}{30.8}{求人數，用密率：置徑為實，倍每人占地八尺，得一十六尺，為法，除實，得八，為外層數；加最内一層，得九，為共層數；餘一十三尺三寸又三分寸之一，為最内徑。以最内徑與最外徑{\zhsmall 即營陘}相加，以九層乗之，折半，得六百九十六尺，為九層共徑數。以密周率二十二乗之，得一萬五千三百一十二尺，為實；以密率七乗每人占地八尺，得五十六尺，為法；除之，得二百七十三人，餘三尺又七分尺之三，棄之。此法應先求得内外圓周，再求九層共周數；今先求九層共徑數，然後變為圓周，其理一也。}{[Siku editors: Finding the number of people by the precise rate: Set out the diameter as the dividend. Double the 8 chi that each person occupies to get 16 chi for the divisor. Divide the dividend by it to get 8 outer rings. Add 1 for the innermost ring to get 9 rings in all. The remainder, 13 chi \(3\tfrac{1}{3}\) cun, is the innermost diameter. Add the innermost diameter to the outermost diameter (that is, the camp's diameter), multiply by the 9 rings, and halve it to get 696 chi for the total of the diameters of the 9 rings. Multiply by 22, the circumference term of the precise rate, to get 15,312 chi for the dividend. Multiply the 8 chi occupied by each person by 7 from the precise rate to get 56 chi for the divisor. Divide to get 273 people, and discard the remainder of \(3\tfrac{3}{7}\) chi. In this method one ought first to find the inner and outer circumferences and then the total circumference of the 9 rings. Here the total of the diameters of the 9 rings is found first and then converted to circumference. The principle is the same.]}
\Problem{35}{Finding the Enemy’s Distance by Sighting}
\UnitHead{shushu-030.9}{30.9}{望敵逺近}{Finding the Enemy's Distance by Sighting}
\Unit{shushu-030.10}{30.10}{問：敵軍處北山下原，不知相去逺近。乃於平地立一表，髙四尺。人退表九百步{\zhsmall 步法五尺}，遥望山原，適與表端參合。人目髙四尺八，欲之敵軍相去㡬何？答曰：一十二里半。}{Question: The enemy army is on the plain below the northern mountain, and the distance to it is unknown. Set up a sighting pole 4 chi high on level ground. The observer goes back 900 bu from the sighting pole (the bu conversion factor is 5 chi) and sights the mountain plain from afar. It lines up exactly with the top of the pole. The eye is 4 chi 8 cun {\zhsmall [this edition: 4 chi 8 cun]} high. One wishes to know: How far away is the enemy army? Answer: \(12\tfrac{1}{2}\) li.}
\Unit{shushu-030.11}{30.11}{術曰：以勾股求之，重差入之。置人目髙，以表髙減之，餘為法；置退表，乗表髙，為實。實如法而一。望敵逺近圖}{Method: Seek it by Base and Altitude, entering it by double differences. Set out the height of the eye and subtract the height of the sighting pole, leaving the divisor. Set out the distance back from the sighting pole and multiply by the height of the pole for the dividend. Divide the dividend by the divisor. Diagram for Finding the Enemy's Distance by Sighting}
\Diagram{\begin{tikzpicture}[x=0.215mm,y=0.215mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.6}{6.6}\selectfont}]
\draw[line width=.5pt] (0,0) -- (0,78) -- (-270,0) -- cycle;
\draw[line width=.5pt] (-45,0) -- (-45,65);
\draw[line width=.4pt,densely dotted] (-45,65) -- (0,65);
\node at (-279,8) {山};
\node at (-279,-7) {原};
\node at (-22.5,52) {表};
\node at (-22.5,38) {髙};
\node at (-22.5,24) {四};
\node at (-22.5,10) {尺};
\node at (10,86) {人};
\node at (10,72) {目};
\node at (10,58) {髙};
\node at (10,44) {四};
\node at (10,30) {尺};
\node at (10,16) {八};
\node at (10,2) {寸};
\end{tikzpicture}}{The plain at the mountain \mbox{(山原),} ``height of the pole 4 chi'', ``height of the eye 4 chi 8 cun''. Not to scale, as in the print.}
\Unit{shushu-030.12}{30.12}{草曰：置人目髙四尺八寸，減表髙四尺，餘八寸，為法。置退表九百步，以步五十寸通之，得四萬五千寸，乗表髙四十寸，得一百八十萬寸，為實。如法八寸而一，得二十二萬五千寸，以步法五十寸約之，得四千五百步，為相去步；以里法三百六十步約之，得一十二里半，為敵去表所。合問。}{Working: Set out the eye height of 4 chi 8 cun. Subtract the sighting pole's height of 4 chi, leaving 8 cun for the divisor. Set out the 900 bu back from the sighting pole and convert at 50 cun to the bu to get 45,000 cun. Multiply by the sighting pole's height of 40 cun to get 1,800,000 cun for the dividend. Divide by the divisor of 8 cun to get 225,000 cun. Divide by the bu conversion factor of 50 cun to get 4,500 bu for the distance in bu. Divide by the li conversion factor of 360 bu to get \(12\tfrac{1}{2}\) li for the enemy's distance from the place of the sighting pole. This agrees with the question.}
\Problem{36}{Surveying a Pagoda with a Sighting Pole}
\UnitHead{shushu-030.13}{30.13}{表望浮圖}{Surveying a Pagoda with a Sighting Pole}
\Unit{shushu-030.14}{30.14}{問：有浮圖欹側，欲換塔心木，不知其髙。去塔六丈有刹竿，亦不知其髙。竿本去地九尺二寸始釘鋦{\zhsmall 按鋦原本作鈎，今改正}，鋦一十四枚，枚長五寸，每鋦下股相去二尺五寸。就竿為表，人退竿三丈，遥望浮圖尖，適與竿端斜合；又望相輪之本，影鋦第七枚上股。人目入去地四尺八寸。心木放三尺為㔼{\zhsmall 按㔼原本作□，今改正}卯剪截。欲求塔髙、輪髙，合用塔心木長，各㡬何？答曰：塔髙一十一丈七尺；相輪髙三丈；塔身髙八丈七尺；竿髙四丈二尺二寸；塔心木九丈，内三尺為剪截穿鑿㔼卯。}{Question: A pagoda is leaning to one side. Its central timber is to be replaced, but its height is unknown. There is a temple mast 6 zhang from the pagoda, and its height is also unknown. At the foot of the mast, 9 chi 2 cun above the ground, they begin driving in staples [Siku editors: The original read ``hooks'' for ``staples''; this has now been corrected]. There are 14 staples, each 5 cun long, with the lower legs of successive staples 2 chi 5 cun apart. Use the mast as the sighting pole. The observer goes back 3 zhang from the mast and sights the pagoda's tip from afar. It lines up exactly on the slant with the tip of the mast. Then sight the base of the ring finial: the line falls on the upper leg of the seventh staple. The eye is 4 chi 8 cun above the ground. Allow 3 chi on the central timber for tenons [Siku editors: The original had □ {\zhsmall [this edition: a miswritten form of the same character]} for ``tenons''; this has now been corrected.] and mortises and for trimming. One wishes to find: How high are the pagoda and the ring finial, and how long a central timber is needed? Answer: The pagoda is 11 zhang 7 chi high; the ring finial is 3 zhang high; the pagoda body is 8 zhang 7 chi high; the mast is 4 zhang 2 chi 2 cun high; the central timber is 9 zhang long, including 3 chi for trimming and for boring and chiseling the tenons and mortises.}
\Unit{shushu-030.15}{30.15}{按塔髙、竿髙二數合，相輪髙、塔身髙、塔心木長三數俱誤。相輪髙四丈五尺，塔身髙七丈二尺，塔心木長七丈五尺，説詳草後。}{[Siku editors: The two numbers for the heights of the pagoda and the mast agree. The three numbers for the height of the ring finial, the height of the pagoda body, and the length of the central timber are all wrong. The ring finial is 4 zhang 5 chi high, the pagoda body is 7 zhang 2 chi high, and the central timber is 7 zhang 5 chi long. The explanation is given in detail after the working.]}
\Unit{shushu-030.16}{30.16}{術曰：以勾股求之，重差入之。置鋦數，減一，餘乗鋦相去數，併一枚長數，加竿本，共為表竿髙。以退表為法。以人目髙減表竿髙，餘乗竿去塔，為實。實如法而一，得數，加表竿髙，共為塔髙。置相輪入本鋦數，減一，餘乗鋦相去，又乗竿去塔，為實，實如法而一，得相輪髙{\zhsmall 按未加入鋦人數，法誤}。以減塔髙，餘為塔身髙。以益㔼卯尺數，為塔心木長。表望浮圖圖{\zhsmall 按：舊圖畫塔形，在術前，今刪改，移於此。}}{Method: Seek it by Base and Altitude, entering it by double differences. Set out the number of staples and subtract 1. Multiply the remainder by the distance between staples, add in the length of 1 staple, and add the height of the foot of the mast. The total is the height of the mast as a sighting pole. Use the distance back from the sighting pole as the divisor. Subtract the height of the eye from the height of the sighting mast. Multiply the remainder by the distance from the mast to the pagoda for the dividend. Divide the dividend by the divisor and add the result to the height of the sighting mast. The total is the height of the pagoda. Set out the number of the staple struck by the sight line to the base of the ring finial and subtract 1. Multiply the remainder by the distance between staples and then by the distance from the mast to the pagoda for the dividend. Divide the dividend by the divisor to get the height of the ring finial [Siku editors: The distance inside the staples has not been added. The method is wrong]. Subtract it from the height of the pagoda, leaving the height of the pagoda body. Add the number of chi for the tenons and mortises to get the length of the pagoda's central timber. Diagram for Surveying a Pagoda with a Sighting Pole [Siku editors: The old diagram showed the shape of the pagoda and stood before the method. It has now been trimmed, revised, and moved here.]}
\Diagram{\begin{tikzpicture}[x=0.62mm,y=0.62mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{6.8}{6.8}\selectfont}]
\draw[line width=.5pt] (-90,117) -- (-90,0) -- (0,0) -- (0,4.8);
\draw[line width=.5pt] (-90,117) -- (0,4.8);
\draw[line width=.5pt] (-90,72) -- (0,4.8);
\draw[line width=.5pt] (-30,0) -- (-30,42.2);
\draw[line width=.4pt,densely dotted] (-90,4.8) -- (0,4.8);
\node at (-95,121) {塔};
\node at (-95,115.8) {尖};
\node at (-95,76) {相};
\node at (-95,70.8) {輪};
\node at (-95,65.6) {本};
\node at (-25.5,50) {竿};
\node at (-25.5,44.8) {端};
\node at (-34.5,25) {入};
\node at (-34.5,19.8) {鋦};
\node at (4.5,8) {人};
\node at (4.5,2.8) {目};
\node at (-2,-5) {人};
\node at (-7.4,-5) {退};
\node at (-12.8,-5) {竿};
\node at (-18.2,-5) {三};
\node at (-23.6,-5) {丈};
\node at (-36,-5) {塔};
\node at (-41.4,-5) {心};
\node at (-46.8,-5) {至};
\node at (-52.2,-5) {竿};
\node at (-57.6,-5) {六};
\node at (-63,-5) {丈};
\end{tikzpicture}}{The tip of the pagoda \mbox{(塔尖)} and the base of the ring finial \mbox{(相輪本),} the tip of the mast \mbox{(竿端),} the place on the staples \mbox{(入鋦),} the eye \mbox{(人目).} Below: ``the observer goes back 3 zhang from the mast'', ``from the heart of the pagoda to the mast 6 zhang''.}
\Unit{shushu-030.17}{30.17}{草曰：置鋦一十四枚，減一，餘一十三，以乗鋦相去二尺五寸，得三百二十五寸；併最上鋦一枚長五寸，得三百三十寸；又加竿本九尺二寸，共得四百二十二尺，為表竿髙。以人退表三丈，通為三百寸，為法。次以人目髙四尺八寸減表竿髙四百二十二寸，餘三百七千四寸，以乗竿去塔六丈，得二十二萬四千四百寸，為實。實如法三百兩一，得七百四十八寸，加表竿髙四百二十二寸，得一千一百七十寸，以十約之，為一十一丈七尺，為塔髙。}{Working: Set out the 14 staples and subtract 1, leaving 13. Multiply by the staple spacing of 2 chi 5 cun to get 325 cun. Add the length of the one topmost staple, 5 cun, to get 330 cun. Add the 9 chi 2 cun of the foot of the mast to get 422 chi {\zhsmall [this edition: 422 cun]} in all for the height of the sighting mast. Convert the observer's distance back from the sighting pole, 3 zhang, to 300 cun for the divisor. Next subtract the eye height of 4 chi 8 cun from the sighting mast's height of 422 cun, leaving 307,004 cun {\zhsmall [this edition: 374 cun]}. Multiply by the 6 zhang from the mast to the pagoda to get 224,400 cun for the dividend. Divide the dividend by the divisor of 300 to get 748 cun. Add the sighting mast's height of 422 cun to get 1,170 cun. Divide by 10 to give 11 zhang 7 chi, the height of the pagoda.}
\Unit{shushu-030.18}{30.18}{置相輪本入第七鋦，減一，餘六，以乗鋦相去二尺五寸，得一百五十寸；又乗竿去塔六丈，得九萬寸，為實。實如前法三百寸而一，得三百寸，約為三丈，得相輪髙{\zhsmall 按不加入鋦即為相輪髙，誤}。以相輪髙三丈減塔髙一十一丈七尺，餘八丈七尺，為塔身髙{\zhsmall 按此數及塔心木數皆因上數而誤}。益三尺為剪截㔼卯，共得九丈，為塔心木長。合前問。}{Set out the number of the seventh staple, where the sight line to the base of the ring finial falls. Subtract 1, leaving 6. Multiply by the 2 chi 5 cun between staples to get 150 cun, then multiply by the 6 zhang from the mast to the pagoda to get 90,000 cun for the dividend. Divide the dividend by the previous divisor of 300 cun to get 300 cun, which reduces to 3 zhang, the height of the ring finial [Siku editors: It is a mistake to take this for the height of the ring finial without adding the distance inside the staples]. Subtract the ring finial's height of 3 zhang from the pagoda's height of 11 zhang 7 chi, leaving 8 zhang 7 chi for the height of the pagoda body [Siku editors: This number and the number for the central timber are both wrong because of the preceding number]. Add 3 chi for trimming and for the tenons and mortises to get 9 zhang in all for the length of the central timber. This agrees with the question above.}
\Unit{shushu-030.19}{30.19}{按此皆大小形同式相求法也。人目去塔為總勾；人目上塔尖髙、塔身皆為總股髙；相輪髙為總股較；人目去竿為分小勾；人目上竿髙及相輪本入竿髙俱為分小股；相輪本入竿為小股較；竿去塔為分大勾。術以竿去塔分大勾與小勾股乗除，得大股數，加小股為總股，故塔尖髙數合；以大勾與小勾、小股較乗除，得大股較數，即為總股較，故相輪髙數少一小股較一丈五尺也。塔身髙、塔心木長皆本此數加減而得，故誤數相等。}{[Siku editors: All of these are methods of finding quantities from one another by similar large and small figures. The distance from the eye to the pagoda is the total base. The heights of the pagoda spire and the pagoda body above the eye are both total altitude heights. The height of the finial is the total altitude difference. The distance from the eye to the pole is the partial small base. The height of the pole above the eye and the height at which the base of the finial enters the pole are both partial small altitudes. The distance by which the base of the finial enters the pole is the small altitude difference. The distance from the pole to the pagoda is the partial large base. The method multiplies and divides the partial large base, the distance from the pole to the pagoda, with the small base and altitude to get the large altitude, and adds the small altitude to make the total altitude, so the number for the height of the pagoda spire agrees. When it multiplies and divides the large base with the small base and small altitude difference to get the large altitude difference and takes that directly as the total altitude difference, the number for the height of the finial is short by one small altitude difference, 1 zhang 5 chi. The height of the pagoda body and the length of the pagoda's central timber are both found by adding to or subtracting from this number, so the amount of error is equal.]}
\UnitEnd{shushu-030.20}{30.20}{數學九章卷四下}{Mathematical Treatise in Nine Sections, Volume 4, Part 2}
\Chapter{10}{卷五上}{Volume 5, Part 1. Taxes and Labor Service (\emph{fuyi})}{Volume 5, Part 1. Taxes and Labor Service (fuyi)}{Volume 5, Part 1. Taxes and Labor Service (\emph{fuyi})}
\Unit{shushu-031.1}{31.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-031.2}{31.2}{《數學九章》卷五上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 5, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-031.3}{31.3}{賦役}{Taxes and Labor Service}
\Unit{shushu-031.4}{31.4}{按：賦役一章，即古《九章》中差分、粟米諸法。但從來算書設題之數，未有如此卷之多者。如首題答數至一百七十五條，毎條歩算之數至十餘位，而得數皆無不合，亦可謂能廣其用矣。且諸問皆足以明貴賤、廩税及交質、變易之同異，使公私各得其平，誠治民之要務也。但題語多晦，術、草中間有與所問不相應者，亦於各條下指出，俾觀者無惑焉。}{[Siku editors: The chapter on taxes and corvée simply uses the methods of sharing by grades and millet and rice from the ancient \emph{Nine Chapters}. However, in mathematical books up to now, the numbers set in problems have never been as vast as in this volume. For instance, the answer numbers in the first problem reach 175 items, and the numbers in the step-by-step calculation of each item reach more than ten places, yet not one of the results fails to agree. He may truly be said to have broadened their use. Besides, all the problems serve to clarify the agreements and differences in high and low prices, granary taxes, pledging, and exchange, letting both public and private interests each receive their fair share. This is truly an essential task in governing the people. However, the wording of the problems is obscure in many places, and here and there in the methods and workings there are things that do not correspond to what was asked. We have also pointed these out under each entry so that the reader will not be confused.]}
\Problem{37}{Restoring a County and Revising Its Taxes}
\UnitHead{shushu-031.5}{31.5}{復邑修賦}{Restoring a County and Revising Its Taxes}
\Unit{shushu-031.6}{31.6}{問：有海坍縣地，今有復漲，歳乆鄉井再成，申諸剏邑。稱土排到六鄉，以附郭為甲，最逺為已，各有田九等，開具下項：}{Question: Suppose there is a county whose land fell away into the sea and has now built up again. After many years the villages have formed again, and a petition is sent up to establish a county. The land is assessed and laid out in 6 townships, with the one adjoining the town walls as A and the farthest as F. Each has 9 grades of fields, listed below:}
\Unit{shushu-031.7}{31.7}{甲鄉共計田十四萬一百九十三畝三角一十二步。上等：上田五千六百七十八畝一角四十八歩，中田四千八百九十二畝三十歩，下田六千六百二十一畝五十四歩。中等：上田八千二百二十五畝二十四歩，中田一萬三十五畝六歩，下田一萬六千五百三十畝。下等：上田二萬一千九十畝二十四歩，中田三萬二千六十畝三歩，下田三萬五千六十一畝三角三歩。}{Township A has a total of 140,193 mu 3 jiao 12 bu of fields. Upper grade: upper fields, 5,678 mu 1 jiao 48 bu; middle fields, 4,892 mu 30 bu; lower fields, 6,621 mu 54 bu. Middle grade: upper fields, 8,225 mu 24 bu; middle fields, 10,035 mu 6 bu; lower fields, 16,530 mu. Lower grade: upper fields, 21,090 mu 24 bu; middle fields, 32,060 mu 3 bu; lower fields, 35,061 mu 3 jiao 3 bu.}
\Unit{shushu-031.8}{31.8}{乙鄉田共計八萬四千一十畝二角二歩。上等：上田六千七百八十九畝一角三十六歩，中田五千九百八十七畝二角，下田八千一十畝三角三歩。中等：上田七千五百四十一畝，中田九千一百二十一畝二角一十二歩，下田一萬九千六十歩。下等：上田一萬八千三十七畝一角六歩，中田九千四百五十六畝三角五十九歩，下田無。}{Township B has a total of 84,010 mu 2 jiao 2 bu of fields. Upper grade: upper fields, 6,789 mu 1 jiao 36 bu; middle fields, 5,987 mu 2 jiao; lower fields, 8,010 mu 3 jiao 3 bu. Middle grade: upper fields, 7,541 mu; middle fields, 9,121 mu 2 jiao 12 bu; lower fields, 19,060 bu {\zhsmall [this edition: the total and the working need 19{,}066 mu 6 bu]}. Lower grade: upper fields, 18,037 mu 1 jiao 6 bu; middle fields, 9,456 mu 3 jiao 59 bu; lower fields, none.}
\Unit{shushu-031.9}{31.9}{丙鄉田共計一十二萬九百三十五畝五十八歩五分。上等：上田四千八百六十八畝二角三歩，中田五千九百七十九畝三角六歩，下田六千八百八十八畝二角六歩。中等：上田七千九百八十四畝一角，中田一萬四千五十六畝一十二歩，下田二萬三千三百三十三畝一十二歩。下等：上田二萬七千七百五十五畝一十六歩五分，中田無，下田三萬七十畝三歩。}{Township C has a total of 120,935 mu 58 bu, 5 fen of fields. Upper grade: upper fields, 4,868 mu 2 jiao 3 bu; middle fields, 5,979 mu 3 jiao 6 bu; lower fields, 6,888 mu 2 jiao 6 bu. Middle grade: upper fields, 7,984 mu 1 jiao; middle fields, 14,056 mu 12 bu; lower fields, 23,333 mu 12 bu. Lower grade: upper fields, 27,755 mu 16 bu, 5 fen; middle fields, none; lower fields, 30,070 mu 3 bu.}
\Unit{shushu-031.10}{31.10}{丁郷田共計八萬九千六十六畝二歩三分。上等：上田一萬一千一百二畝一歩，中田九千八百七十六畝一角，下田八千七百六十五畝一角三十歩。中等：上田七千五百三十九畝三十四歩三分，中田無，下田一萬二千九百八十七畝四十二歩。下等：上田無，中田五千四百三十二畝一角六歩，下田三萬三千三百六十三畝三角九歩。}{Township D has a total of 89,066 mu 2 bu, 3 fen of fields. Upper grade: upper fields, 11,102 mu 1 bu; middle fields, 9,876 mu 1 jiao; lower fields, 8,765 mu 1 jiao 30 bu. Middle grade: upper fields, 7,539 mu 34 bu, 3 fen; middle fields, none; lower fields, 12,987 mu 42 bu. Lower grade: upper fields, none; middle fields, 5,432 mu 1 jiao 6 bu; lower fields, 33,363 mu 3 jiao 9 bu.}
\Unit{shushu-031.11}{31.11}{戊鄉田共計二十萬四千四百七十四畝一角二十四歩四分。上等：上田二萬四千六百三十二畝三十九歩，中田一萬三千五百二十一畝二十七歩，下田九千九百八十八畝三角三歩。中等：上田八千八百七十七畝五十六歩四分，中田一萬一千三百三十三畝三角，下田二萬七千六十七畝。下等：上田一萬九千八百七十六畝三角六歩，中等田七萬九千一百三十五畝三角四十三歩，下田一萬四十一畝二角三十歩。}{Township E has a total of 204,474 mu 1 jiao 24 bu, 4 fen of fields. Upper grade: upper fields, 24,632 mu 39 bu; middle fields, 13,521 mu 27 bu; lower fields, 9,988 mu 3 jiao 3 bu. Middle grade: upper fields, 8,877 mu 56 bu, 4 fen; middle fields, 11,333 mu 3 jiao; lower fields, 27,067 mu. Lower grade: upper fields, 19,876 mu 3 jiao 6 bu; middle-grade fields, 79,135 mu 3 jiao 43 bu; lower fields, 10,041 mu 2 jiao 30 bu.}
\Unit{shushu-031.12}{31.12}{已鄉田共計一十五萬八千四百六十畝三角一十八歩二分。上等：上田無，中田七千七百八十八畝三角五十一歩，下田無。中等：上田九千九百九十九畝二角三歩，中田一萬八百三十六畝五十六歩，下田無。下等：上田三萬二千八十九畝一角四十五歩六分，中田四萬三千六百七十八畝二角五十七歩，下田五萬四千六十七畝三角四十五歩六分。}{Township F has a total of 158,460 mu 3 jiao 18 bu, 2 fen of fields. Upper grade: upper fields, none; middle fields, 7,788 mu 3 jiao 51 bu; lower fields, none. Middle grade: upper fields, 9,999 mu 2 jiao 3 bu; middle fields, 10,836 mu 56 bu; lower fields, none. Lower grade: upper fields, 32,089 mu 1 jiao 45 bu, 6 fen; middle fields, 43,678 mu 2 jiao 57 bu; lower fields, 54,067 mu 3 jiao 45 bu, 6 fen.}
\Unit{shushu-031.13}{31.13}{照得昨來本縣原科苗米一十萬三千五百六十七石八斗四升四合三勺，和買一萬三千四百九十八匹一丈七尺三寸七分六釐，夏税九千八百七十六匹三丈二尺六寸五分八釐。其六鄉田係三色：甲為上，乙、丙為次，丁、戊、己又為次。先令官物為三差，使上比中、中比下，皆十分外差一；次令各鄉九等，皆於十分内差一，抛科用合租額。其乙鄉田最肥，次丁，次甲，次丙，次己，次戊。欲知三色九等毎畝等則及共科數，各鄉幾何？}{The records show the original assessments for this county: rice levy, 103,567 dan 8 dou 4 sheng 4 ge 3 shao; ``harmonious purchase,'' 13,498 pi 1 zhang 7 chi 3 cun 7 fen 6 li; summer tax, 9,876 pi 3 zhang 2 chi 6 cun 5 fen 8 li. The fields of the 6 townships fall into 3 categories: A is uppermost, then B and C, then D, E, and F. First put the government dues on 3 levels. Let the upper exceed the middle, and the middle the lower, in each case by 1 part added on to 10. Next, let the 9 grades in each township each differ by 1 part taken out of 10, and apportion the assessments to match the tax quota. Township B has the most fertile fields, followed by D, then A, then C, then F, then E. One wishes to know the assessment rates per mu for the 9 grades in the 3 categories, and the total assessments. How much is each for each township?}
\Unit{shushu-031.14}{31.14}{按：題内言「田有三色，甲為上」云云，又言「乙鄉田最肥」云云，語若相左。葢前言三色者，六鄉共科之等；後言田肥者，每畝所出之異也。若易「田係三色」為「科有三差」，則語意明矣。}{[Siku editors: In the problem it says ``the fields have three categories, A being top'' and so on, and then says ``township B's fields are the most fertile'' and so on. The wording seems contradictory. In fact, the three categories mentioned earlier are the grades for the combined levy of the six townships, whereas the fertility of the fields mentioned later is the difference in what each mu yields. If you change ``the fields are of three categories'' to ``the levy has three differences,'' then the sense of the wording becomes clear.]}
\Unit{shushu-031.15}{31.15}{答曰：甲鄉上等上田：苗三斗二升三合二勺，和一尺六寸九分，税一尺二寸三分；中田：苗二斗九升九勺，和一尺五寸二分，税一尺一寸一分；下田：苗二斗五升八合六勺，和一尺三寸五分，税九寸九分。中等上田：苗二斗二升六合二勺，和一尺一寸八分，税八寸六分；中田：苗一斗九升三合九勺，和一尺一分，税七寸四分；下田：苗一斗六升一合六勺，和八寸四分，税六寸二分。下等上田：苗一斗二升九合三勺，和六寸七分，税四寸九分；中田：苗九升六合九勺，和五寸一分，税三寸七分；下田：苗六升四合六勺，和三寸四分，税二寸五分。}{Answer: Township A, upper grade, upper fields: rice levy 3 dou 2 sheng 3 ge 2 shao; harmonious purchase 1 chi 6 cun 9 fen; tax 1 chi 2 cun 3 fen. Middle fields: rice levy 2 dou 9 sheng 9 shao; harmonious purchase 1 chi 5 cun 2 fen; tax 1 chi 1 cun 1 fen. Lower fields: rice levy 2 dou 5 sheng 8 ge 6 shao; harmonious purchase 1 chi 3 cun 5 fen; tax 9 cun 9 fen. Middle grade, upper fields: rice levy 2 dou 2 sheng 6 ge 2 shao; harmonious purchase 1 chi 1 cun 8 fen; tax 8 cun 6 fen. Middle fields: rice levy 1 dou 9 sheng 3 ge 9 shao; harmonious purchase 1 chi 1 fen; tax 7 cun 4 fen. Lower fields: rice levy 1 dou 6 sheng 1 ge 6 shao; harmonious purchase 8 cun 4 fen; tax 6 cun 2 fen. Lower grade, upper fields: rice levy 1 dou 2 sheng 9 ge 3 shao; harmonious purchase 6 cun 7 fen; tax 4 cun 9 fen. Middle fields: rice levy 9 sheng 6 ge 9 shao {\zhsmall [this edition: rounded like the others, 9 sheng 7 ge]}; harmonious purchase 5 cun 1 fen; tax 3 cun 7 fen. Lower fields: rice levy 6 sheng 4 ge 6 shao; harmonious purchase 3 cun 4 fen; tax 2 cun 5 fen.}
\Unit{shushu-031.16}{31.16}{乙鄉上等田：苗三斗六升三合三勺，和一尺八寸九分，税一尺三寸九分；中田：苗三斗二升六合九勺，和一尺七寸，税一尺二寸五分；下田：苗二斗九升六勺，和一尺五寸二分，税一尺一寸一分。中等上田：苗二斗五升四合三勺，和一尺三寸三分，税九寸七分；中田：苗二斗一升八合，和一尺一寸四分，税八寸三分；下田：苗一斗八升一合六勺，和九寸五分，税六寸九分。下等上田：苗一斗四升五合三勺，和七寸六分，税五寸五分；中田：苗一斗九合，和五寸七分，税四寸二分；下田：苗七升二合七勺，和三寸八分，税二寸八分。}{Township B, upper-grade fields: rice levy 3 dou 6 sheng 3 ge 3 shao; harmonious purchase 1 chi 8 cun 9 fen; tax 1 chi 3 cun 9 fen. Middle fields: rice levy 3 dou 2 sheng 6 ge 9 shao {\zhsmall [this edition: rounded like the others, 3 dou 2 sheng 7 ge]}; harmonious purchase 1 chi 7 cun; tax 1 chi 2 cun 5 fen. Lower fields: rice levy 2 dou 9 sheng 6 shao; harmonious purchase 1 chi 5 cun 2 fen; tax 1 chi 1 cun 1 fen. Middle grade, upper fields: rice levy 2 dou 5 sheng 4 ge 3 shao; harmonious purchase 1 chi 3 cun 3 fen; tax 9 cun 7 fen. Middle fields: rice levy 2 dou 1 sheng 8 ge; harmonious purchase 1 chi 1 cun 4 fen; tax 8 cun 3 fen. Lower fields: rice levy 1 dou 8 sheng 1 ge 6 shao; harmonious purchase 9 cun 5 fen; tax 6 cun 9 fen. Lower grade, upper fields: rice levy 1 dou 4 sheng 5 ge 3 shao; harmonious purchase 7 cun 6 fen; tax 5 cun 5 fen. Middle fields: rice levy 1 dou 9 ge; harmonious purchase 5 cun 7 fen; tax 4 cun 2 fen. Lower fields: rice levy 7 sheng 2 ge 7 shao; harmonious purchase 3 cun 8 fen; tax 2 cun 8 fen.}
\Unit{shushu-031.17}{31.17}{丙鄉上等上田：苗三斗三合五勺，和一尺五寸八分，税一尺一寸六分；中田：苗二斗七升三合一勺，和一尺四寸二分，税一尺四分；下田：苗二斗四升二合八勺，和一尺二寸七分，税九寸三分。中等上田：苗二斗一升二合四勺，和一尺一寸一分，税八寸一分；中田：苗一斗八升二合一勺，和九寸五分，税六寸九分；下田：苗一斗五升一合七勺，和七寸九分，税五寸八分。下等上田：苗一斗二升一合四勺，和六寸三分，税四寸六分；中田：苗九升一合，和四寸七分，税三寸五分；下田：苗六升七勺，和三寸二分，税二寸三分。}{Township C, upper grade, upper fields: rice levy 3 dou 3 ge 5 shao; harmonious purchase 1 chi 5 cun 8 fen; tax 1 chi 1 cun 6 fen. Middle fields: rice levy 2 dou 7 sheng 3 ge 1 shao; harmonious purchase 1 chi 4 cun 2 fen; tax 1 chi 4 fen. Lower fields: rice levy 2 dou 4 sheng 2 ge 8 shao; harmonious purchase 1 chi 2 cun 7 fen; tax 9 cun 3 fen. Middle grade, upper fields: rice levy 2 dou 1 sheng 2 ge 4 shao; harmonious purchase 1 chi 1 cun 1 fen; tax 8 cun 1 fen. Middle fields: rice levy 1 dou 8 sheng 2 ge 1 shao; harmonious purchase 9 cun 5 fen; tax 6 cun 9 fen. Lower fields: rice levy 1 dou 5 sheng 1 ge 7 shao; harmonious purchase 7 cun 9 fen; tax 5 cun 8 fen. Lower grade, upper fields: rice levy 1 dou 2 sheng 1 ge 4 shao; harmonious purchase 6 cun 3 fen; tax 4 cun 6 fen. Middle fields: rice levy 9 sheng 1 ge; harmonious purchase 4 cun 7 fen; tax 3 cun 5 fen. Lower fields: rice levy 6 sheng 7 shao; harmonious purchase 3 cun 2 fen; tax 2 cun 3 fen.}
\Unit{shushu-031.18}{31.18}{丁鄉上等上田：苗三斗四升三合二勺，和一尺七寸九分，税一尺三寸一分；中田：苗三斗八合九勺，和一尺六寸一分，税一尺一寸八分；下田：苗二斗七升四合六勺，和一尺四寸三分，税一尺五分。中等上田：苗二斗四升二勺，和一尺二寸五分，税九寸二分；中田：苗二斗五合九勺，和一尺七分，税七寸九分；下田：苗一斗七升一合六勺，和八寸九分，税六寸五分。下等上田：苗一斗三升七合三勺，和七寸二分，税五寸二分；中田：苗一斗三合，和五寸四分，税三寸九分；下田：苗六升八合六勺，和三寸六分，税二寸六分。}{Township D, upper grade, upper fields: rice levy 3 dou 4 sheng 3 ge 2 shao; harmonious purchase 1 chi 7 cun 9 fen; tax 1 chi 3 cun 1 fen. Middle fields: rice levy 3 dou 8 ge 9 shao; harmonious purchase 1 chi 6 cun 1 fen; tax 1 chi 1 cun 8 fen. Lower fields: rice levy 2 dou 7 sheng 4 ge 6 shao; harmonious purchase 1 chi 4 cun 3 fen; tax 1 chi 5 fen. Middle grade, upper fields: rice levy 2 dou 4 sheng 2 shao; harmonious purchase 1 chi 2 cun 5 fen; tax 9 cun 2 fen. Middle fields: rice levy 2 dou 5 ge 9 shao; harmonious purchase 1 chi 7 fen; tax 7 cun 9 fen. Lower fields: rice levy 1 dou 7 sheng 1 ge 6 shao; harmonious purchase 8 cun 9 fen; tax 6 cun 5 fen. Lower grade, upper fields: rice levy 1 dou 3 sheng 7 ge 3 shao; harmonious purchase 7 cun 2 fen; tax 5 cun 2 fen. Middle fields: rice levy 1 dou 3 ge; harmonious purchase 5 cun 4 fen; tax 3 cun 9 fen. Lower fields: rice levy 6 sheng 8 ge 6 shao; harmonious purchase 3 cun 6 fen; tax 2 cun 6 fen.}
\Unit{shushu-031.19}{31.19}{戊鄉上等上田：苗一斗五升三合八勺，和八寸，税五寸九分；中田：苗一斗三升八合四勺，和七寸二分，税五寸三分；下田：苗一斗二升三合一勺，和六寸四分，税四寸七分。中等上田：苗一斗七合七勺，和五寸六分，税四寸一分；中田：苗九升二合三勺，和四寸八分，税三寸五分；下田：苗七升六合九勺，和四寸，税二寸九分。下等上田：苗六升一合五勺，和三寸二分，税二寸三分；中田：苗四升六合一勺，和二寸四分，税一寸八分；下田：苗三升八勺，和一寸六分，税一寸二分。}{Township E, upper grade, upper fields: rice levy 1 dou 5 sheng 3 ge 8 shao; harmonious purchase 8 cun; tax 5 cun 9 fen. Middle fields: rice levy 1 dou 3 sheng 8 ge 4 shao; harmonious purchase 7 cun 2 fen; tax 5 cun 3 fen. Lower fields: rice levy 1 dou 2 sheng 3 ge 1 shao; harmonious purchase 6 cun 4 fen; tax 4 cun 7 fen. Middle grade, upper fields: rice levy 1 dou 7 ge 7 shao; harmonious purchase 5 cun 6 fen; tax 4 cun 1 fen. Middle fields: rice levy 9 sheng 2 ge 3 shao; harmonious purchase 4 cun 8 fen; tax 3 cun 5 fen. Lower fields: rice levy 7 sheng 6 ge 9 shao; harmonious purchase 4 cun; tax 2 cun 9 fen. Lower grade, upper fields: rice levy 6 sheng 1 ge 5 shao; harmonious purchase 3 cun 2 fen; tax 2 cun 3 fen. Middle fields: rice levy 4 sheng 6 ge 1 shao; harmonious purchase 2 cun 4 fen; tax 1 cun 8 fen. Lower fields: rice levy 3 sheng 8 shao; harmonious purchase 1 cun 6 fen; tax 1 cun 2 fen.}
\Unit{shushu-031.20}{31.20}{已鄉上等上田：苗二斗八升二合二勺，和一尺四寸七分，税一尺八分；中田：苗二斗五升三合九勺，和一尺三寸二分，税九寸七分；下田：苗二斗二升五合七勺，和一尺一寸八分，税八寸六分。中等上田：苗一斗九升七合五勺，和一尺三分，税七寸五分；中田：苗一斗六升九合三勺，和八寸八分，税六寸五分；下田：苗一斗四升一合一勺，和七寸四分，税五寸四分。}{Township F, upper grade, upper fields: rice levy 2 dou 8 sheng 2 ge 2 shao; harmonious purchase 1 chi 4 cun 7 fen; tax 1 chi 8 fen. Middle fields: rice levy 2 dou 5 sheng 3 ge 9 shao; harmonious purchase 1 chi 3 cun 2 fen; tax 9 cun 7 fen. Lower fields: rice levy 2 dou 2 sheng 5 ge 7 shao; harmonious purchase 1 chi 1 cun 8 fen; tax 8 cun 6 fen. Middle grade, upper fields: rice levy 1 dou 9 sheng 7 ge 5 shao; harmonious purchase 1 chi 3 fen; tax 7 cun 5 fen. Middle fields: rice levy 1 dou 6 sheng 9 ge 3 shao; harmonious purchase 8 cun 8 fen; tax 6 cun 5 fen. Lower fields: rice levy 1 dou 4 sheng 1 ge 1 shao; harmonious purchase 7 cun 4 fen; tax 5 cun 4 fen.}
\Unit{shushu-032.1}{32.1}{下等上田：苗一斗一升二合九勺，和五寸九分，税四寸三分；中田：苗八升四合六勺，和四寸四分，税三寸二分；下田：苗五升六合四勺，和二寸九分，税二寸二分。}{Lower grade, upper fields: rice levy 1 dou 1 sheng 2 ge 9 shao; harmonious purchase 5 cun 9 fen; tax 4 cun 3 fen. Middle fields: rice levy 8 sheng 4 ge 6 shao; harmonious purchase 4 cun 4 fen; tax 3 cun 2 fen. Lower fields: rice levy 5 sheng 6 ge 4 shao; harmonious purchase 2 cun 9 fen; tax 2 cun 2 fen.}
\Unit{shushu-032.2}{32.2}{甲鄉：苗米一萬九千五百五十石二斗四升八合三勺，和買一萬一百九十二丈二尺六寸五分六釐，夏税七千四百五十七丈六尺八寸九分八釐。乙鄉：苗米一萬七千七百七十二石九斗五升三合，和買九千二百六十五丈六尺九寸六分，夏税六千七百七十九丈七尺一寸八分。丙鄉：苗米一萬七千七百七十二石九斗五升三合，和買九千二百六十五丈六尺九寸六分，夏税六千七百七十九丈七尺一寸八分。丁鄉：苗米一萬六千一百五十七石二斗三升，和買八千四百二十三丈三尺六寸，夏税六千一百六十三丈三尺八寸。戊鄉：苗米一萬六千一百五十七石二斗三升，和買八千四百二十三丈三尺六寸，夏税六千一百六十三丈三尺八寸。己鄉：苗米一萬六千一百五十七石二斗三升，和買八千四百二十三丈三尺六寸，夏税六千一百六十三丈三尺八寸。}{Township A: rice levy 19,550 dan 2 dou 4 sheng 8 ge 3 shao; harmonious purchase 10,192 zhang 2 chi 6 cun 5 fen 6 li; summer tax 7,457 zhang 6 chi 8 cun 9 fen 8 li. Township B: rice levy 17,772 dan 9 dou 5 sheng 3 ge; harmonious purchase 9,265 zhang 6 chi 9 cun 6 fen; summer tax 6,779 zhang 7 chi 1 cun 8 fen. Township C: rice levy 17,772 dan 9 dou 5 sheng 3 ge; harmonious purchase 9,265 zhang 6 chi 9 cun 6 fen; summer tax 6,779 zhang 7 chi 1 cun 8 fen. Township D: rice levy 16,157 dan 2 dou 3 sheng; harmonious purchase 8,423 zhang 3 chi 6 cun; summer tax 6,163 zhang 3 chi 8 cun. Township E: rice levy 16,157 dan 2 dou 3 sheng; harmonious purchase 8,423 zhang 3 chi 6 cun; summer tax 6,163 zhang 3 chi 8 cun. Township F: rice levy 16,157 dan 2 dou 3 sheng; harmonious purchase 8,423 zhang 3 chi 6 cun; summer tax 6,163 zhang 3 chi 8 cun.}
\Unit{shushu-032.3}{32.3}{術：以衰分求之。先列本縣色位，自下錐行列之；又以鄉數對列而乗之，副併為法，以除官物數，得一分之率；以率數乗未併者，各得諸鄉之數。次列各鄉等位，自上等置十分，每以内分錐行九折之，至九等止；又各以畝歩乗之，副併為鄉法，以除諸各鄉所得官物數，所得為一分之率；以乗未併者，各得毎畝税色。}{Method: Seek it by Sharing by Grades. First set out the county's category positions in awl formation, starting from the bottom. Set out the numbers of townships opposite them and multiply. Set out copies of the products on the side and add them for the divisor. Divide the government dues by it to get the rate for 1 part. Multiply the rates that were not added together by this rate to get the amounts for the townships in each case. Next set out the grade positions for each township. Set out 10 parts for the upper grade and take \(\tfrac{9}{10}\) of the preceding amount each time, in awl formation, down to the 9th grade. Multiply each by its mu and bu. Set out copies of the products on the side and add them for the township divisor. Divide the amounts of government dues found for each township by its divisor, and the result is the rate for 1 part. Multiply the rates that were not added together by this rate to get each kind of tax per mu.}
\Unit{shushu-032.4}{32.4}{草曰：列本縣色位三，自下色例十分，中十一分，上比中身外加一；上得一百二十一，中得一百一十，下得一百，為上中下三率，列之右行。乃列甲一對上率，乙、丙共二對中率，丁、戊、己共三對下率，列左行。}{Working: Set out the 3 category positions for the county. Starting with the bottom category, take 10 parts as the standard. The middle has 11 parts. For the top, add 1 part in 10 over and above the middle amount itself. The top gives 121, the middle 110, and the bottom 100. Set them out in the right-hand column as the 3 rates for top, middle, and bottom. Then set out in the left-hand column A, 1, opposite the top rate; B and C, 2 in all, opposite the middle rate; D, E, and F, 3 in all, opposite the bottom rate.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&\RodInt{121}&&&1&&&121&&\cr
\RodInt{2}&&&\RodInt{110}&&&2&&&110&&\cr
\RodInt{3}&&&\RodInt{100}&&&3&&&100&&\cr
}{190pt}{}}%
}{}
\UnitCont{乃以左行列數各相對乗右行率數，其上得一百二十一，其十得二百二十，其下得三百。乃副置而併之，得六百四十一，為法。置元科苗米一萬三千五百六十七石八斗四升四合三勺，為寔；以法除之，得一百六十一石五斗七升二合三勺，為一分之率。以未併下率一百乗率，得一萬六千一百五十七石二斗三升，為丁、戊、己三鄉各科數；以於身下加一，得一萬七千七百七十二石九斗五升三合，為乙、丙二鄉各科數；又於身下加一，得一萬九千五百五十石二斗四升八合三勺，為甲合科數。}{Now multiply the numbers in the left-hand column by the corresponding rates in the right-hand column. The top gives 121, the 10 {\zhsmall [this edition: the middle]} gives 220, and the bottom gives 300. Set these out on the side in duplicate and add them to get 641 for the divisor. Set out the original rice levy, 13,567 dan 8 dou 4 sheng 4 ge 3 shao {\zhsmall [this edition: 103{,}567 dan, as in the question]}, for the dividend. Divide by the divisor to get 161 dan 5 dou 7 sheng 2 ge 3 shao for the rate for 1 part. Multiply the rate by the bottom rate, 100, which was not added, to get 16,157 dan 2 dou 3 sheng, the assessment for each of D, E, and F. Add 1 copy of the amount a place down to get 17,772 dan 9 dou 5 sheng 3 ge, the assessment for each of B and C. Again add 1 copy of the amount a place down to get 19,550 dan 2 dou 4 sheng 8 ge 3 shao, the assessment that A is to pay.}
\Unit{shushu-032.5}{32.5}{求和買，亦用六百四十一為法。置元科和買一萬三千四百九十八匹，以匹法四丈通之，得五萬三千九百九十二丈；内零一丈七尺三寸七分六釐，得五萬三千九百九十三丈七尺三寸七分六釐，為寔。以法除之，得八十四丈二尺三寸三分六釐，為一分之率。亦以未併下率一百乗之，得八千四百二十三丈三尺六寸，為丁、戊、己三鄉各科數；次於身下加一，得九千二百六十五丈六尺九寸六分，為乙、丙二鄉各科數；又於身下加一，得一萬一百九十二丈二尺六寸五分六釐，為甲鄉合科數。}{To find the harmonious purchase, use 641 for the divisor again. Set out the original assessment for harmonious purchase, 13,498 pi, and convert using the pi conversion factor of 4 zhang to get 53,992 zhang. Add in the extra 1 zhang 7 chi 3 cun 7 fen 6 li to get 53,993 zhang 7 chi 3 cun 7 fen 6 li for the dividend. Divide by the divisor to get 84 zhang 2 chi 3 cun 3 fen 6 li for the rate for 1 part. Again multiply it by the bottom rate, 100, which was not added, to get 8,423 zhang 3 chi 6 cun, the assessment for each of D, E, and F. Next add 1 copy of the amount a place down to get 9,265 zhang 6 chi 9 cun 6 fen, the assessment for each of B and C. Again add 1 copy of the amount a place down to get 10,192 zhang 2 chi 6 cun 5 fen 6 li, the assessment that township A is to pay.}
\Unit{shushu-032.6}{32.6}{求夏税，亦置六百四十一為法。置元科九千八百七十六匹，以匹法四丈通之，得三萬九千五百四丈；内零三丈二尺六寸五分八釐，得三萬九千五百七丈二尺六寸五分八釐，為寔。以法除之，得六十一丈六尺三寸三分八釐，為一分率。亦以未併下率一百乗之，得六千一百六十三丈三尺八寸，為丁、戊、己三鄉各科數；次於身下加一，得六千七百七十九丈七尺一寸八分，為乙、丙二鄉各科數；又於身下加一，得七千四百五十七丈六尺八寸九分八釐，為甲鄉數。}{To find the summer tax, again set out 641 for the divisor. Set out the original assessment, 9,876 pi, and convert using the pi conversion factor of 4 zhang to get 39,504 zhang. Add in the extra 3 zhang 2 chi 6 cun 5 fen 8 li to get 39,507 zhang 2 chi 6 cun 5 fen 8 li for the dividend. Divide by the divisor to get 61 zhang 6 chi 3 cun 3 fen 8 li for the rate for 1 part. Again multiply it by the bottom rate, 100, which was not added, to get 6,163 zhang 3 chi 8 cun, the assessment for each of D, E, and F. Next add 1 copy of the amount a place down to get 6,779 zhang 7 chi 1 cun 8 fen, the assessment for each of B and C. Again add 1 copy of the amount a place down to get 7,457 zhang 6 chi 8 cun 9 fen 8 li, the amount for township A.}
\Unit{shushu-032.7}{32.7}{次列九等：上以十，次九、八、七、六、五、四、三、二，各對乗六鄉九等田畝。其田畝下角歩，以畝法除之，得分、釐、毫、絲、忽，於畝上對乗之，各得率。}{Next set out the 9 grades. Use 10 at the top, followed by 9, 8, 7, 6, 5, 4, 3, and 2. Multiply each by the corresponding field area in mu for the 9 grades in the 6 townships. Divide the jiao and bu below the mu by the mu conversion factor to get fen, li, hao, si, and hu. Take these with the mu when multiplying by the corresponding numbers, and so get each rate.}
\Unit{shushu-032.8}{32.8}{按：題内云各鄉九等皆於十分内差一，則是逓次九折也；術内亦云「列各鄉等位，自上等置十分，每以内分錐行九折之，至九等止」，則其法當為逓次九折益明矣。乃草中則云「上以十，次九、八、七、六、五、四、三、二」，則是逓次減一，而非逓次九折矣。以此得答數，既與題問未合，而術與草亦不相應也。}{[Siku editors: The problem states that the nine grades of each township all differ by 1 within 10 parts, which means successively taking \(\tfrac{9}{10}\). The method also says ``set out the grade positions of each township, set out 10 parts from the top grade, and each time take \(\tfrac{9}{10}\) by inward parts in awl formation, stopping at the ninth grade.'' That makes it all the clearer that the method ought to be successively taking \(\tfrac{9}{10}\). Yet in the working it says ``10 for the top, then 9, 8, 7, 6, 5, 4, 3, 2,'' which is successively subtracting 1 rather than successively taking \(\tfrac{9}{10}\). The answer numbers obtained in this way both fail to agree with the problem and leave the method and the working out of accord with each other.]}
\Unit{shushu-032.9}{32.9}{甲：上等上田率五萬六千七百八十四分五釐，中田率四萬四千二十九分一釐二毫五絲，下田率五萬二千九百六十九分八釐；中等上田率五萬七千五百七十五分七釐，中田率六萬二百一十分一釐五毫，下田率八萬二千六百五十分；下等上田率八萬四千三百六十分四釐，中田率九萬六千一百八十分三毫七絲五忽，下田率七萬一百二十三分五釐二毫五絲。}{A: Upper grade, upper fields, rate 56,784 fen 5 li; middle fields, rate 44,029 fen 1 li 2 hao 5 si; lower fields, rate 52,969 fen 8 li. Middle grade, upper fields, rate 57,575 fen 7 li; middle fields, rate 60,210 fen 1 li 5 hao; lower fields, rate 82,650 fen. Lower grade, upper fields, rate 84,360 fen 4 li; middle fields, rate 96,180 fen 3 hao 7 si 5 hu; lower fields, rate 70,123 fen 5 li 2 hao 5 si.}
\Unit{shushu-032.10}{32.10}{乙：上等上田率六萬七千八百九十四分，中田率五萬三千八百八十七分五釐，下田率六萬四千八十六分一釐；中等上田率五萬二千七百八十七分，中田率五萬四千七百二十九分三釐，下田率九萬五千三百三十分一釐二毫五絲；下等上田率七萬二千一百四十九分一釐，中田率二萬八千三百七十分九釐八毫八絲，下田無。}{B: Upper grade, upper fields, rate 67,894 fen; middle fields, rate 53,887 fen 5 li; lower fields, rate 64,086 fen 1 li. Middle grade, upper fields, rate 52,787 fen; middle fields, rate 54,729 fen 3 li; lower fields, rate 95,330 fen 1 li 2 hao 5 si. Lower grade, upper fields, rate 72,149 fen 1 li; middle fields, rate 28,370 fen 9 li 8 hao 8 si; lower fields, none.}
\Unit{shushu-032.11}{32.11}{丙：上等上田率四萬八千六百八十五分一釐二毫五絲，中田率五萬三千八百一十七分九釐七毫五絲，下田率五萬五千一百八分二釐；中等上田率五萬五千八百八十九分七釐五毫，中田率八萬四千三百三十六分三釐，下田率一十一萬六千六百六十五分二釐五毫；下等上田率一十一萬一千二十分二釐七毫五絲，中田無，下田率六萬一百四十分二毫五絲。}{C: Upper grade, upper fields, rate 48,685 fen 1 li 2 hao 5 si; middle fields, rate 53,817 fen 9 li 7 hao 5 si; lower fields, rate 55,108 fen 2 li. Middle grade, upper fields, rate 55,889 fen 7 li 5 hao; middle fields, rate 84,336 fen 3 li; lower fields, rate 116,665 fen 2 li 5 hao. Lower grade, upper fields, rate 111,020 fen 2 li 7 hao 5 si; middle fields, none; lower fields, rate 60,140 fen 2 hao 5 si.}
\Unit{shushu-032.12}{32.12}{丁：上等上田率一十一萬一千二十分五毫{\zhsmall 按：五毫數誤，應四釐一毫又三分毫之二。}，中田率八萬八千八百八十六分二釐五毫，下田率七萬一百二十三分；中等上田率五萬二千七百七十四分{\zhsmall 按：尚有四忽餘。}，中田無，下田率六萬四千九百三十五分八釐七毫五絲；下等上田無，中田率一萬六千二百九十六分八釐二毫五絲，下田率六萬六千七百二十七分五釐七毫五絲。}{D: Upper grade, upper fields, rate 111,020 fen 5 hao [Siku editors: The 5 hao is wrong. It should be 4 li \(1\tfrac{2}{3}\) hao {\zhsmall [this edition: 4 hao 1 si and \(\tfrac{2}{3}\) si]}]; middle fields, rate 88,886 fen 2 li 5 hao; lower fields, rate 70,123 fen. Middle grade, upper fields, rate 52,774 fen [Siku editors: There is also a little over 4 hu]; middle fields, none; lower fields, rate 64,935 fen 8 li 7 hao 5 si. Lower grade, upper fields, none; middle fields, rate 16,296 fen 8 li 2 hao 5 si; lower fields, rate 66,727 fen 5 li 7 hao 5 si.}
\Unit{shushu-032.13}{32.13}{戊：上等上田率二十四萬六千三百二十一分六釐二毫五絲，中田率一十二萬一千六百九十分一毫二絲五忽，下田率七萬九千九百一十分一釐；中等上田率六萬二千一百四十分六釐四毫五絲，中田率六萬八千二分五釐，下田率一十三萬五千三百三十五分；下等上田率七萬九千五百七分一釐，中田率二十三萬七千四百七分七釐八毫七絲五忽，下田率二萬八十三分二釐五毫。}{E: Upper grade, upper fields, rate 246,321 fen 6 li 2 hao 5 si; middle fields, rate 121,690 fen 1 hao 2 si 5 hu; lower fields, rate 79,910 fen 1 li. Middle grade, upper fields, rate 62,140 fen 6 li 4 hao 5 si; middle fields, rate 68,002 fen 5 li; lower fields, rate 135,335 fen. Lower grade, upper fields, rate 79,507 fen 1 li; middle fields, rate 237,407 fen 7 li 8 hao 7 si 5 hu; lower fields, rate 20,083 fen 2 li 5 hao.}
\Unit{shushu-032.14}{32.14}{已：上等上田無，中田率七萬一百分六釐六毫二絲五忽，下田無；中等上田率六萬九千九百九十六分五釐八毫七絲五忽，中田率六萬五千一十七分四釐一毫{\zhsmall 按：四釐整。}，下田無；下等上田率一十二萬八千三百五十七分七釐六毫，中田率一十三萬一千三十六分二釐一毫二絲五忽，下田率一十萬八千一百三十五分八釐八毫。}{F: Upper grade, upper fields, none; middle fields, rate 70,100 fen 6 li 6 hao 2 si 5 hu; lower fields, none. Middle grade, upper fields, rate 69,996 fen 5 li 8 hao 7 si 5 hu; middle fields, rate 65,017 fen 4 li 1 hao [Siku editors: Exactly 4 li]; lower fields, none. Lower grade, upper fields, rate 128,357 fen 7 li 6 hao; middle fields, rate 131,036 fen 2 li 1 hao 2 si 5 hu; lower fields, rate 108,135 fen 8 li 8 hao.}
\Unit{shushu-032.15}{32.15}{併六鄉之九率，為九鄉之法：甲法六十萬四千八百八十三分二釐三毫七絲五忽；乙法四十八萬九千二百三十四分一釐一毫三絲；丙法五十八萬五千六百六十二分九釐；丁法四十七萬七百六十三分五釐七毫五絲{\zhsmall 按：丁法差三釐餘，一等尾數差故也。}；戊法一百五萬三百九十八分二毫；己法五十七萬二千六百四十四分五釐一毫二絲五忽{\zhsmall 按：多一毫，五等分多一毫故也。}。以六鄉法各除諸鄉官物，得一分之率{\zhsmall 米至圭，帛至忽止；半巳上𭣣，巳下棄。}。}{Add up the 9 rates for each of the 6 townships to make the divisors for the 9 townships {\zhsmall [this edition: six townships]}: A's divisor, 604,883 fen 2 li 3 hao 7 si 5 hu; B's divisor, 489,234 fen 1 li 1 hao 3 si; C's divisor, 585,662 fen 9 li; D's divisor, 470,763 fen 5 li 7 hao 5 si [Siku editors: D's divisor is off by a little over 3 li {\zhsmall [this edition: by 7 hao 9 si]}, because the last places of the first grade are off]; E's divisor, 1,050,398 fen 2 hao; F's divisor, 572,644 fen 5 li 1 hao 2 si 5 hu [Siku editors: 1 hao too much, because the part for the 5th grade is 1 hao too much]. Use the 6 township divisors to divide the government dues for each township and get the rate for 1 part [Note: For rice, stop at gui, and for silk cloth, at hu. Round up at a half or more; discard anything less].}
\Unit{shushu-032.16}{32.16}{甲鄉：苗米三升二合三勺二抄一撮，和買一寸六分八釐五毫四忽{\zhsmall 按：數多四忽。}，夏税一寸二分三釐二毫八絲{\zhsmall 按：係九絲。}。乙鄉：苗米三升六合三勺二抄八撮，和買一寸八分九釐三毫九絲二忽，夏税一寸三分八釐五毫八絲{\zhsmall 按：應七絲八忽。}。}{Township A: rice levy 3 sheng 2 ge 3 shao 2 chao 1 cuo; harmonious purchase 1 cun 6 fen 8 li 5 hao 4 hu [Siku editors: 4 hu too much]; summer tax 1 cun 2 fen 3 li 2 hao 8 si [Siku editors: It should be 9 si]. Township B: rice levy 3 sheng 6 ge 3 shao 2 chao 8 cuo; harmonious purchase 1 cun 8 fen 9 li 3 hao 9 si 2 hu; summer tax 1 cun 3 fen 8 li 5 hao 8 si [Siku editors: It should be 7 si 8 hu].}
\Unit{shushu-033.1}{33.1}{丙鄉：苗米三升三勺四抄八撮{\zhsmall 按：應六撮七圭餘}，和買一寸五分八釐二毫一絲，夏税一寸一分五釐七毫五絲{\zhsmall 按：應六絲}。}{Township C: rice levy 3 sheng 3 shao 4 chao 8 cuo [Siku editors: It should be 6 cuo 7 gui, and a little more]; harmonious purchase 1 cun 5 fen 8 li 2 hao 1 si; summer tax 1 cun 1 fen 5 li 7 hao 5 si [Siku editors: It should be 6 si].}
\Unit{shushu-033.2}{33.2}{丁鄉：苗米三升四合三勺二抄一撮四圭{\zhsmall 按：多四圭，分數少三釐餘故也}，和買一寸七分八釐九毫三絲，夏税一寸三分九毫二絲三忽。}{Township D: rice levy 3 sheng 4 ge 3 shao 2 chao 1 cuo 4 gui [Siku editors: 4 gui too much {\zhsmall [this edition: by one gui; the same in the notes on D's rice below]}, because the number of parts is short by a little over 3 li]; harmonious purchase 1 cun 7 fen 8 li 9 hao 3 si; summer tax 1 cun 3 fen 9 hao 2 si 3 hu.}
\Unit{shushu-033.3}{33.3}{戊鄉：苗米一升五合三勺八抄二撮，和買八分一毫九絲二忽，夏税五分八釐六毫七絲七忽。}{Township E: rice levy 1 sheng 5 ge 3 shao 8 chao 2 cuo; harmonious purchase 8 fen 1 hao 9 si 2 hu; summer tax 5 fen 8 li 6 hao 7 si 7 hu.}
\Unit{shushu-033.4}{33.4}{己鄉：苗米二升八合二勺一抄五撮一圭，和買一寸四分七釐九絲六忽，夏税一寸七釐六毫三絲。}{Township F: rice levy 2 sheng 8 ge 2 shao 1 chao 5 cuo 1 gui; harmonious purchase 1 cun 4 fen 7 li 9 si 6 hu; summer tax 1 cun 7 li 6 hao 3 si.}
\Unit{shushu-033.5}{33.5}{各用鄉錐行數九、八、七、六、五、四、三、二、一，各乗一分之率，為各鄉毎畝等則泛數。或自上等上田之則，以一分之率累減之，亦得。}{For each township use the awl-formation numbers 9, 8, 7, 6, 5, 4, 3, 2, and 1 {\zhsmall [this edition: the working uses 10 down to 2]}. Multiply each by the rate for 1 part to get the general figures for the rates per mu by grade in each township. Or start with the rate for the upper fields of the upper grade and keep subtracting the rate for 1 part. That gives them too.}
\Unit{shushu-033.6}{33.6}{甲鄉上等上田：苗米三斗二升三合二勺一抄，和買一尺六寸八分五釐四絲{\zhsmall 按：多四絲，因一分之率多四忽故也，下同此}，夏税一尺二寸三分二釐八毫{\zhsmall 按：少一毫，同上}；中田：苗米二斗九升八勺八抄九撮{\zhsmall 按：少一撮}，和買一尺五寸一分六釐五毫三絲六忽{\zhsmall 按：多三絲六忽}，夏税一尺一寸九釐五毫二絲{\zhsmall 按：少九絲}；下田：苗米二斗五升八合五勺六抄八撮，和買一尺三寸四分八釐三絲二忽{\zhsmall 按：多三絲二忽}，夏税九寸八分六釐二毫四絲{\zhsmall 按：少八絲}。}{Township A, upper grade, upper fields: rice levy 3 dou 2 sheng 3 ge 2 shao 1 chao; harmonious purchase 1 chi 6 cun 8 fen 5 li 4 si [Siku editors: 4 si too much, because the rate for 1 part is 4 hu too much. The same applies below]; summer tax 1 chi 2 cun 3 fen 2 li 8 hao [Siku editors: 1 hao too little, as above]. Middle fields: rice levy 2 dou 9 sheng 8 shao 8 chao 9 cuo [Siku editors: 1 cuo too little]; harmonious purchase 1 chi 5 cun 1 fen 6 li 5 hao 3 si 6 hu [Siku editors: 3 si 6 hu too much]; summer tax 1 chi 1 cun 9 li 5 hao 2 si [Siku editors: 9 si too little]. Lower fields: rice levy 2 dou 5 sheng 8 ge 5 shao 6 chao 8 cuo; harmonious purchase 1 chi 3 cun 4 fen 8 li 3 si 2 hu [Siku editors: 3 si 2 hu too much]; summer tax 9 cun 8 fen 6 li 2 hao 4 si [Siku editors: 8 si too little].}
\Unit{shushu-033.7}{33.7}{中等上田：苗米二斗二升六合二勺四抄七撮，和買一尺一寸七分九釐五毫二絲八忽{\zhsmall 按：多二絲八忽}，夏税八寸六分二釐九毫六絲{\zhsmall 按：少七絲}；中田：苗米一斗九升三合九勺二抄六撮，和買一尺一寸一釐二絲四忽{\zhsmall 按：多二絲四忽}，夏税七寸三分九釐六毫八絲{\zhsmall 按：少六絲}；下田：苗米一斗六升一合六勺五撮，和買八寸四分一釐五毫二絲{\zhsmall 按：多二絲}，夏税六寸一分六釐四毫{\zhsmall 按：多五絲}。}{Middle grade, upper fields: rice levy 2 dou 2 sheng 6 ge 2 shao 4 chao 7 cuo; harmonious purchase 1 chi 1 cun 7 fen 9 li 5 hao 2 si 8 hu [Siku editors: 2 si 8 hu too much]; summer tax 8 cun 6 fen 2 li 9 hao 6 si [Siku editors: 7 si too little]. Middle fields: rice levy 1 dou 9 sheng 3 ge 9 shao 2 chao 6 cuo; harmonious purchase 1 chi 1 cun 1 li 2 si 4 hu {\zhsmall [this edition: 1 chi 1 fen 1 li 2 si 4 hu]} [Siku editors: 2 si 4 hu too much]; summer tax 7 cun 3 fen 9 li 6 hao 8 si [Siku editors: 6 si too little]. Lower fields: rice levy 1 dou 6 sheng 1 ge 6 shao 5 cuo; harmonious purchase 8 cun 4 fen 1 li 5 hao 2 si [Siku editors: 2 si too much]; summer tax 6 cun 1 fen 6 li 4 hao [Siku editors: 5 si too much {\zhsmall [this edition: too little]}].}
\Unit{shushu-033.8}{33.8}{下等上田：苗米一斗二升九合二勺八抄四撮，和買六寸七分四釐一絲六忽{\zhsmall 按：多一絲六忽}，夏税四寸九分三釐一毫二絲{\zhsmall 按：少四絲}；中田：苗米九升六合九勺六抄三撮，和買五寸五釐五毫一絲二忽{\zhsmall 按：多一絲二忽}，夏税三寸六分九釐八毫四絲{\zhsmall 按：少三絲}；下田：苗米六升四合六勺四抄二撮，和買三寸三分七釐八忽{\zhsmall 按：多八忽}，夏税二寸四分六釐五毫六絲{\zhsmall 按：少二絲}。}{Lower grade, upper fields: rice levy 1 dou 2 sheng 9 ge 2 shao 8 chao 4 cuo; harmonious purchase 6 cun 7 fen 4 li 1 si 6 hu [Siku editors: 1 si 6 hu too much]; summer tax 4 cun 9 fen 3 li 1 hao 2 si [Siku editors: 4 si too little]. Middle fields: rice levy 9 sheng 6 ge 9 shao 6 chao 3 cuo; harmonious purchase 5 cun 5 li 5 hao 1 si 2 hu [Siku editors: 1 si 2 hu too much]; summer tax 3 cun 6 fen 9 li 8 hao 4 si [Siku editors: 3 si too little]. Lower fields: rice levy 6 sheng 4 ge 6 shao 4 chao 2 cuo; harmonious purchase 3 cun 3 fen 7 li 8 hu [Siku editors: 8 hu too much]; summer tax 2 cun 4 fen 6 li 5 hao 6 si [Siku editors: 2 si too little].}
\Unit{shushu-033.9}{33.9}{乙鄉上等上田：苗米三斗六升三合二勺八抄，和買一尺八寸九分三釐九毫二絲，夏税一尺三寸八分五釐八毫{\zhsmall 按：多二絲}；中田：苗米三斗二升六合九勺五抄二撮，和買一尺七寸四釐五毫二絲八忽，夏税一尺二寸四分七釐二毫二絲{\zhsmall 按：多一絲七忽}；下田：苗米二九升六勺二抄四撮，和買一尺五寸一分五釐一毫三絲六忽，夏税一尺一寸八釐六毫四絲{\zhsmall 按：多一絲四忽}。}{Township B, upper grade, upper fields: rice levy 3 dou 6 sheng 3 ge 2 shao 8 chao; harmonious purchase 1 chi 8 cun 9 fen 3 li 9 hao 2 si; summer tax 1 chi 3 cun 8 fen 5 li 8 hao [Siku editors: 2 si too much]. Middle fields: rice levy 3 dou 2 sheng 6 ge 9 shao 5 chao 2 cuo; harmonious purchase 1 chi 7 cun 4 li 5 hao 2 si 8 hu; summer tax 1 chi 2 cun 4 fen 7 li 2 hao 2 si [Siku editors: 1 si 7 hu too much]. Lower fields: rice levy 2 {\zhsmall [this edition: 2 dou 9 sheng]}, 9 sheng 6 shao 2 chao 4 cuo; harmonious purchase 1 chi 5 cun 1 fen 5 li 1 hao 3 si 6 hu; summer tax 1 chi 1 cun 8 li 6 hao 4 si [Siku editors: 1 si 4 hu too much].}
\Unit{shushu-033.10}{33.10}{中等上田：苗米二斗五升四合二勺九抄六撮，和買一尺三寸二分五釐七毫四絲四忽，夏税九寸七分六絲{\zhsmall 按：多一絲三忽}；中田：苗米二斗一升七合九勺六抄八撮，和買一尺一寸三分六釐三毫五絲二忽，夏税八寸三分一釐四毫八絲{\zhsmall 按：多一絲一忽}；下田：苗米一斗八升一合六勺四抄，和買九寸四分六釐九毫六絲，夏税六寸九分二釐九毫{\zhsmall 按：多一絲}。}{Middle grade, upper fields: rice levy 2 dou 5 sheng 4 ge 2 shao 9 chao 6 cuo; harmonious purchase 1 chi 3 cun 2 fen 5 li 7 hao 4 si 4 hu; summer tax 9 cun 7 fen 6 si [Siku editors: 1 si 3 hu too much]. Middle fields: rice levy 2 dou 1 sheng 7 ge 9 shao 6 chao 8 cuo; harmonious purchase 1 chi 1 cun 3 fen 6 li 3 hao 5 si 2 hu; summer tax 8 cun 3 fen 1 li 4 hao 8 si [Siku editors: 1 si 1 hu too much]. Lower fields: rice levy 1 dou 8 sheng 1 ge 6 shao 4 chao; harmonious purchase 9 cun 4 fen 6 li 9 hao 6 si; summer tax 6 cun 9 fen 2 li 9 hao [Siku editors: 1 si too much].}
\Unit{shushu-033.11}{33.11}{下等上田：苗米一斗四升五合三{\zhsmall 勺}一抄二撮，和買七寸五分七釐五毫六絲八忽，夏税五寸五分四釐三毫二絲{\zhsmall 按：多七忽}；中田：苗米一斗八合九勺八抄四撮，和買五寸六分八釐一毫七絲六忽，夏税四寸一分五釐七毫四絲{\zhsmall 按：多五忽}；下田：苗米七升二合六勺五抄六撮，和買三寸七分八釐七毫八絲四忽，夏税二寸七分七釐一毫六絲{\zhsmall 按：多四忽}。}{Lower grade, upper fields: rice levy 1 dou 4 sheng 5 ge, 3 shao, 1 chao 2 cuo; harmonious purchase 7 cun 5 fen 7 li 5 hao 6 si 8 hu; summer tax 5 cun 5 fen 4 li 3 hao 2 si [Siku editors: 7 hu too much]. Middle fields: rice levy 1 dou 8 ge 9 shao 8 chao 4 cuo; harmonious purchase 5 cun 6 fen 8 li 1 hao 7 si 6 hu; summer tax 4 cun 1 fen 5 li 7 hao 4 si [Siku editors: 5 hu too much]. Lower fields: rice levy 7 sheng 2 ge 6 shao 5 chao 6 cuo; harmonious purchase 3 cun 7 fen 8 li 7 hao 8 si 4 hu; summer tax 2 cun 7 fen 7 li 1 hao 6 si [Siku editors: 4 hu too much].}
\Unit{shushu-034.1}{34.1}{丙鄉上等上田：苗米三斗三合四勺八抄{\zhsmall 按：多一抄三撮}，和買一尺五寸八分二釐一毫，夏税一尺一寸五分七釐五毫{\zhsmall 按：少一毫六絲}。中田：苗米二斗七升三合一勺三抄二撮{\zhsmall 按：多一抄一撮}，和買一尺四寸二分三釐八毫九絲，夏税一尺四分一釐七毫五絲{\zhsmall 按：少一毫}。下田：苗米二斗四升二合七勺八抄四撮{\zhsmall 按：多一抄}，和買一尺二寸六分五釐六毫八絲，夏税九寸二分六釐{\zhsmall 按：少九絲}。}{Township C, upper grade, upper fields: rice levy 3 dou 3 ge 4 shao 8 chao [Siku editors: 1 chao 3 cuo too much]; harmonious purchase 1 chi 5 cun 8 fen 2 li 1 hao; summer tax 1 chi 1 cun 5 fen 7 li 5 hao [Siku editors: 1 hao 6 si too little {\zhsmall [this edition: 1 hao 1 si]}]. Middle fields: rice levy 2 dou 7 sheng 3 ge 1 shao 3 chao 2 cuo [Siku editors: 1 chao 1 cuo too much]; harmonious purchase 1 chi 4 cun 2 fen 3 li 8 hao 9 si; summer tax 1 chi 4 fen 1 li 7 hao 5 si [Siku editors: 1 hao too little]. Lower fields: rice levy 2 dou 4 sheng 2 ge 7 shao 8 chao 4 cuo [Siku editors: 1 chao too much]; harmonious purchase 1 chi 2 cun 6 fen 5 li 6 hao 8 si; summer tax 9 cun 2 fen 6 li [Siku editors: 9 si too little].}
\Unit{shushu-034.2}{34.2}{中等上田：苗米二斗一升二合四勺三抄四撮{\zhsmall 按：多七撮}，和買一尺一寸七釐四毫七絲，夏税八寸一分二毫五絲{\zhsmall 按：多八絲}。中田：苗米一斗八升二合八抄八撮{\zhsmall 按：多八撮}，和買九寸四分九釐二毫六絲，夏税六寸九分四釐五毫{\zhsmall 按：少七絲}。下田：苗米一斗五升一合七勺四抄{\zhsmall 按：多六撮}，和買七寸九分一釐五絲，夏税五寸七分八釐七毫五絲{\zhsmall 按：少六絲}。}{Middle grade, upper fields: rice levy 2 dou 1 sheng 2 ge 4 shao 3 chao 4 cuo [Siku editors: 7 cuo too much]; harmonious purchase 1 chi 1 cun 7 li 4 hao 7 si; summer tax 8 cun 1 fen 2 hao 5 si [Siku editors: 8 si too much {\zhsmall [this edition: too little]}]. Middle fields: rice levy 1 dou 8 sheng 2 ge 8 chao 8 cuo [Siku editors: 8 cuo too much]; harmonious purchase 9 cun 4 fen 9 li 2 hao 6 si; summer tax 6 cun 9 fen 4 li 5 hao [Siku editors: 7 si too little]. Lower fields: rice levy 1 dou 5 sheng 1 ge 7 shao 4 chao [Siku editors: 6 cuo too much]; harmonious purchase 7 cun 9 fen 1 li 5 si; summer tax 5 cun 7 fen 8 li 7 hao 5 si [Siku editors: 6 si too little].}
\Unit{shushu-034.3}{34.3}{下等上田：苗米一斗二升一合三勺九抄二撮{\zhsmall 按：多六撮}，和買六寸三分二釐八毫四絲，夏税四寸六分三釐{\zhsmall 按：少四絲}。中田：苗米九斗一合四抄四撮{\zhsmall 按：多四撮}，和買四寸七分四釐六毫三絲，夏税三寸四分七釐二毫{\zhsmall 按：多八絲}。下田：苗米六升六勺九抄六撮{\zhsmall 按：多三撮}，和買三寸一分六釐四毫二絲，夏税二寸三分一釐五毫{\zhsmall 按：少二絲}。}{Lower grade, upper fields: rice levy 1 dou 2 sheng 1 ge 3 shao 9 chao 2 cuo [Siku editors: 6 cuo too much], harmonious purchase 6 cun 3 fen 2 li 8 hao 4 si, summer tax 4 cun 6 fen 3 li [Siku editors: 4 si too little]; middle fields: rice levy 9 dou {\zhsmall [this edition: 9 sheng]} 1 ge 4 chao 4 cuo [Siku editors: 4 cuo too much], harmonious purchase 4 cun 7 fen 4 li 6 hao 3 si, summer tax 3 cun 4 fen 7 li 2 hao [Siku editors: 8 si too much {\zhsmall [this edition: too little]}]; lower fields: rice levy 6 sheng 6 shao 9 chao 6 cuo [Siku editors: 3 cuo too much], harmonious purchase 3 cun 1 fen 6 li 4 hao 2 si, summer tax 2 cun 3 fen 1 li 5 hao [Siku editors: 2 si too little].}
\Unit{shushu-034.4}{34.4}{丁鄉上等上田：苗米三斗四升三合二勺一抄四撮{\zhsmall 按：多四撮}，和買一尺七寸八分九釐三毫，夏税一尺三寸九釐二毫三絲。中田：苗米三斗八合八勺九抄二撮六圭{\zhsmall 按：多三撮餘}，和買一尺六寸一分三毫七絲，夏税一尺一寸七分八釐三毫七忽。下田：苗米二斗七升四合五勺七抄一撮二圭{\zhsmall 按：多三撮餘}，和買一尺四寸三分一釐四毫四絲，夏税一尺四分七釐三毫八絲四忽。}{Township D, upper grade, upper fields: rice levy 3 dou 4 sheng 3 ge 2 shao 1 chao 4 cuo [Siku editors: 4 cuo too much], harmonious purchase 1 chi 7 cun 8 fen 9 li 3 hao, summer tax 1 chi 3 cun 9 li 2 hao 3 si. Middle fields: rice levy 3 dou 8 ge 8 shao 9 chao 2 cuo 6 gui [Siku editors: An excess of 3 cuo and a fraction], harmonious purchase 1 chi 6 cun 1 fen 3 hao 7 si, summer tax 1 chi 1 cun 7 fen 8 li 3 hao 7 hu. Lower fields: rice levy 2 dou 7 sheng 4 ge 5 shao 7 chao 1 cuo 2 gui [Siku editors: An excess of 3 cuo and a fraction], harmonious purchase 1 chi 4 cun 3 fen 1 li 4 hao 4 si, summer tax 1 chi 4 fen 7 li 3 hao 8 si 4 hu.}
\Unit{shushu-034.5}{34.5}{中等上田：苗米二斗四升二勺四抄九撮八圭{\zhsmall 按：多二撮八圭}，和買一尺二寸五分二釐五毫一絲，夏税九寸一分六釐四毫六絲一忽。中田：苗米二斗五合九勺二抄八撮四圭{\zhsmall 按：多二撮四圭}，和買一尺七分三釐五毫八絲，夏税七寸八分五釐五毫三絲八忽。下田：苗米一斗七升一合六勺七撮{\zhsmall 按：多二撮}，和買八寸九分四釐六毫五絲，夏税六寸五分四釐六毫一絲五忽。}{Middle grade, upper fields: rice levy 2 dou 4 sheng 2 shao 4 chao 9 cuo 8 gui [Siku editors: 2 cuo 8 gui too much], harmonious purchase 1 chi 2 cun 5 fen 2 li 5 hao 1 si, summer tax 9 cun 1 fen 6 li 4 hao 6 si 1 hu. Middle fields: rice levy 2 dou 5 ge 9 shao 2 chao 8 cuo 4 gui [Siku editors: 2 cuo 4 gui too much], harmonious purchase 1 chi 7 fen 3 li 5 hao 8 si, summer tax 7 cun 8 fen 5 li 5 hao 3 si 8 hu. Lower fields: rice levy 1 dou 7 sheng 1 ge 6 shao 7 cuo [Siku editors: 2 cuo too much], harmonious purchase 8 cun 9 fen 4 li 6 hao 5 si, summer tax 6 cun 5 fen 4 li 6 hao 1 si 5 hu.}
\Unit{shushu-034.6}{34.6}{下等上田：苗米一斗三升七合二勺八抄五撮六圭{\zhsmall 按：多一撮六圭}，和買七寸一分五釐七毫二絲，夏税五寸二分三釐六毫九絲二忽。中田：苗米一斗二合九勺六抄四撮二圭{\zhsmall 按：多一撮二圭}，和買五寸三分六釐七毫九絲，夏税三寸九分二釐七毫六絲九忽。下田：苗米六升八合六勺四抄二撮八圭{\zhsmall 按：多八圭}，和買三寸五分七釐八毫六絲，夏税二寸六分一釐八毫四絲六忽。}{Lower grade, upper fields: rice levy 1 dou 3 sheng 7 ge 2 shao 8 chao 5 cuo 6 gui [Siku editors: 1 cuo 6 gui too much], harmonious purchase 7 cun 1 fen 5 li 7 hao 2 si, summer tax 5 cun 2 fen 3 li 6 hao 9 si 2 hu. Middle fields: rice levy 1 dou 2 ge 9 shao 6 chao 4 cuo 2 gui [Siku editors: 1 cuo 2 gui too much], harmonious purchase 5 cun 3 fen 6 li 7 hao 9 si, summer tax 3 cun 9 fen 2 li 7 hao 6 si 9 hu. Lower fields: rice levy 6 sheng 8 ge 6 shao 4 chao 2 cuo 8 gui [Siku editors: 8 gui too much], harmonious purchase 3 cun 5 fen 7 li 8 hao 6 si, summer tax 2 cun 6 fen 1 li 8 hao 4 si 6 hu.}
\Unit{shushu-034.7}{34.7}{戊鄉上等上田：苗米一斗五升三合八勺二抄，和買八寸一釐九毫二絲，夏税五寸八分六釐七毫七絲。中田：苗米一斗三升八合四勺三抄八撮，和買七寸二分一釐七毫二絲八忽，夏税五寸二分八釐九絲三忽。下田：苗米一斗二升三合五抄六撮，和買六寸四分一釐五毫三絲六忽，夏税四寸六分九釐四毫一絲六忽。}{Township E, upper grade, upper fields: rice levy 1 dou 5 sheng 3 ge 8 shao 2 chao, harmonious purchase 8 cun 1 li 9 hao 2 si, summer tax 5 cun 8 fen 6 li 7 hao 7 si. Middle fields: rice levy 1 dou 3 sheng 8 ge 4 shao 3 chao 8 cuo, harmonious purchase 7 cun 2 fen 1 li 7 hao 2 si 8 hu, summer tax 5 cun 2 fen 8 li 9 si 3 hu. Lower fields: rice levy 1 dou 2 sheng 3 ge 5 chao 6 cuo, harmonious purchase 6 cun 4 fen 1 li 5 hao 3 si 6 hu, summer tax 4 cun 6 fen 9 li 4 hao 1 si 6 hu.}
\Unit{shushu-034.8}{34.8}{中等上田：苗米一斗七合六勺七抄四撮，和買五寸六分一釐三毫四絲四忽，夏税四寸一分七毫三絲九忽。中田：苗米九升二合二勺九抄二撮，和買四寸八分一釐一毫五絲二忽，夏税三寸五分二釐六絲二忽。下田：苗米七升六合九勺一抄，和買四寸九毫六絲，夏税二寸九分三釐三毫八絲五忽。}{Middle grade, upper fields: rice levy 1 dou 7 ge 6 shao 7 chao 4 cuo, harmonious purchase 5 cun 6 fen 1 li 3 hao 4 si 4 hu, summer tax 4 cun 1 fen 7 hao 3 si 9 hu. Middle fields: rice levy 9 sheng 2 ge 2 shao 9 chao 2 cuo, harmonious purchase 4 cun 8 fen 1 li 1 hao 5 si 2 hu, summer tax 3 cun 5 fen 2 li 6 si 2 hu. Lower fields: rice levy 7 sheng 6 ge 9 shao 1 chao, harmonious purchase 4 cun 9 hao 6 si, summer tax 2 cun 9 fen 3 li 3 hao 8 si 5 hu.}
\Unit{shushu-034.9}{34.9}{下等上田：苗米六升一合五勺二抄八撮，和買三寸二分七毫六絲八忽，夏税二寸三分四釐七毫八忽。中田：苗米四升六合一勺四抄六撮，和買二寸四分五毫七絲六忽，夏税一寸七分六釐二絲一忽。下田：苗米三升七勺六抄四撮，和買一寸六分三毫八絲四忽，夏税一寸一分七釐一三毫五絲四忽。}{Lower grade, upper fields: rice levy 6 sheng 1 ge 5 shao 2 chao 8 cuo, harmonious purchase 3 cun 2 fen 7 hao 6 si 8 hu, summer tax 2 cun 3 fen 4 li 7 hao 8 hu. Middle fields: rice levy 4 sheng 6 ge 1 shao 4 chao 6 cuo, harmonious purchase 2 cun 4 fen 5 hao 7 si 6 hu, summer tax 1 cun 7 fen 6 li 2 si 1 hu {\zhsmall [this edition: 3 si 1 hu]}. Lower fields: rice levy 3 sheng 7 shao 6 chao 4 cuo, harmonious purchase 1 cun 6 fen 3 hao 8 si 4 hu, summer tax 1 cun 1 fen 7 li 13 hao {\zhsmall [this edition: 7 li 3 hao]} 5 si 4 hu.}
\Unit{shushu-034.10}{34.10}{己鄉上等上田：苗米二斗八升二合一勺五抄一撮，和買一尺四寸七分九毫六絲，夏税一尺七分六釐三毫。中田：苗米二斗五升三合九勺三抄五撮九圭，和買一尺三寸二分三釐八毫六絲四忽，夏税九寸六分八釐六毫七絲。下田：苗米二斗二升五合七勺二抄八圭，和買一尺一寸七分六釐七毫六絲八忽，夏税八寸六分一釐四絲。}{Township F, upper grade, upper fields: rice levy 2 dou 8 sheng 2 ge 1 shao 5 chao 1 cuo, harmonious purchase 1 chi 4 cun 7 fen 9 hao 6 si, summer tax 1 chi 7 fen 6 li 3 hao. Middle fields: rice levy 2 dou 5 sheng 3 ge 9 shao 3 chao 5 cuo 9 gui, harmonious purchase 1 chi 3 cun 2 fen 3 li 8 hao 6 si 4 hu, summer tax 9 cun 6 fen 8 li 6 hao 7 si. Lower fields: rice levy 2 dou 2 sheng 5 ge 7 shao 2 chao 8 gui, harmonious purchase 1 chi 1 cun 7 fen 6 li 7 hao 6 si 8 hu, summer tax 8 cun 6 fen 1 li 4 si.}
\Unit{shushu-034.11}{34.11}{中等上田：苗米一斗九升七合五勺五撮七圭，和買一尺二分九釐六毫七絲二忽，夏税七寸五分三釐四毫一絲。中田：苗米一斗六升九合二勺九抄六圭，和買八寸八分二釐五毫七絲六忽，夏税六寸四分五釐七毫八絲。下田：苗米一斗四升一合七抄五撮五圭，和買七寸三分五釐四毫八絲，夏税五寸三分八釐一毫五絲。}{Middle grade, upper fields: rice levy 1 dou 9 sheng 7 ge 5 shao 5 cuo 7 gui, harmonious purchase 1 chi 2 fen 9 li 6 hao 7 si 2 hu, summer tax 7 cun 5 fen 3 li 4 hao 1 si. Middle fields: rice levy 1 dou 6 sheng 9 ge 2 shao 9 chao 6 gui, harmonious purchase 8 cun 8 fen 2 li 5 hao 7 si 6 hu, summer tax 6 cun 4 fen 5 li 7 hao 8 si. Lower fields: rice levy 1 dou 4 sheng 1 ge 7 chao 5 cuo 5 gui, harmonious purchase 7 cun 3 fen 5 li 4 hao 8 si, summer tax 5 cun 3 fen 8 li 1 hao 5 si.}
\Unit{shushu-034.12}{34.12}{下等上田：苗米一斗一升二合八勺六抄四圭，和買五寸八分八釐三毫八絲四忽，夏税四寸三分五毫二絲。中田：苗米八升四合六勺四抄五撮三圭，和買四寸四分一釐二毫八絲八忽，夏税三寸二分二釐八毫九絲。下田：苗米五升六合四勺三抄二圭，和買二寸九分四釐一毫九絲二忽，夏税二寸一分五釐二毫六絲。}{Lower grade, upper fields: rice levy 1 dou 1 sheng 2 ge 8 shao 6 chao 4 gui, harmonious purchase 5 cun 8 fen 8 li 3 hao 8 si 4 hu, summer tax 4 cun 3 fen 5 hao 2 si. Middle fields: rice levy 8 sheng 4 ge 6 shao 4 chao 5 cuo 3 gui, harmonious purchase 4 cun 4 fen 1 li 2 hao 8 si 8 hu, summer tax 3 cun 2 fen 2 li 8 hao 9 si. Lower fields: rice levy 5 sheng 6 ge 4 shao 3 chao 2 gui, harmonious purchase 2 cun 9 fen 4 li 1 hao 9 si 2 hu, summer tax 2 cun 1 fen 5 li 2 hao 6 si.}
\Unit{shushu-034.13}{34.13}{已上田則，苗至勺、絹至分收歸，為等則定數，答在前。}{In collecting the field assessments above, take the rice levy down to the shao and the silk down to the fen. These are the definite numbers for the graded assessments. The answer is given above.}
\Unit{shushu-034.14}{34.14}{按：右各條下有不合之數者，皆在寄零尾數，至答數收之，勺及分以下俱不用，故數無不合也。}{[Siku editors: Wherever there are discrepancies under the preceding entries, they are all in the trailing fractional remainders. When they are rounded in the answer numbers, everything below the shao and the fen is unused, so none of the numbers fails to agree.]}
\Problem{38}{Rent and Area of Polder Fields}
\UnitHead{shushu-034.15}{34.15}{圍田租畝}{Rent and Area of Polder Fields}
\Unit{shushu-035.1}{35.1}{問：有興復圍田已成，共計三千二十一頃五十一畝一十五歩，分三等：其上等毎畆起租六斗，中等四斗五升，下等四斗。中田多上田弱半，不及下田太半。欲知三色田畝及各租㡬何？}{Question: Some polder fields have now been restored, totaling 3,021 qing 51 mu 15 bu. They are divided into 3 grades: the upper grade is charged 6 dou of rent per mu, the middle grade 4 dou 5 sheng, and the lower grade 4 dou. The middle fields exceed the upper fields by a lesser half and fall short of the lower fields by a greater half. One wishes to know: How many mu of fields are there in each of the 3 grades, and how much rent is due for each?}
\Unit{shushu-035.2}{35.2}{按：題言「中田多上田弱半，不及下田太半」，盖以弱半為三分之一，太半為三分之二也。「多上田弱半」者，即比上田多三分之一也；「不及下田太半」者，即比下田少三分之二也。是上田加三分之一為中田，即下田三分之一也。轉言之，則中田為下田三分之一，上田為中田四分之三也。}{[Siku editors: The problem says ``the middle fields exceed the upper fields by a weak half and fall short of the lower fields by a great half,'' taking a weak half as \(\tfrac{1}{3}\) and a great half as \(\tfrac{2}{3}\). ``Exceed the upper fields by a weak half'' simply means \(\tfrac{1}{3}\) more than the upper fields. ``Fall short of the lower fields by a great half'' simply means \(\tfrac{2}{3}\) less than the lower fields. So the upper fields plus \(\tfrac{1}{3}\) make the middle fields, which is \(\tfrac{1}{3}\) of the lower fields. Stated the other way around, the middle fields are \(\tfrac{1}{3}\) of the lower fields, and the upper fields are \(\tfrac{3}{4}\) of the middle fields.]}
\Unit{shushu-035.3}{35.3}{答曰：上田四百七十七頃八畝一十五歩，米二萬八千六百二十四石八斗三升七合五勺；中田六百三十六頃一十畝三角，米二萬八千六百二十四石八斗三升七合五勺；下田一千九百八頃三十二畝一角，米七萬六千三百三十二石九斗。}{Answer: Upper fields, 477 qing 8 mu 15 bu, and 28,624 dan 8 dou 3 sheng 7 ge 5 shao of rice; middle fields, 636 qing 10 mu 3 jiao, and 28,624 dan 8 dou 3 sheng 7 ge 5 shao of rice; lower fields, 1,908 qing 32 mu 1 jiao, and 76,332 dan 9 dou of rice.}
\Unit{shushu-035.4}{35.4}{術曰：以衰分求之。列母子求田率，副併為法；以共田為寔；寔如法而一，得一分之率；以徧乗未併者，得三等田；各以起租乗之，各得米。}{Method: Seek it by Sharing by Grades. Set out the denominators and numerators to find the rates for the fields. Copy the rates to the side and add them for the divisor. Use the total area of the fields as the dividend. Divide the dividend by the divisor to get the rate for 1 share. Multiply each of the rates not yet added by it to get the fields of the 3 grades. Multiply each by its rent rate to get the rice for each.}
\Unit{shushu-035.5}{35.5}{草曰：置弱半母四為中率，子三為上率；以太半子二减母三，餘一，以乗中率四，只得四，為中泛；又以餘一乗上率三，只得三，為上泛；次以太半母三乗中泛四，得一十二，為下泛；副併三泛，得一十九，為法。置田三千二十一頃五十一畆，以畝法二百四十通之，得七千二百五十一萬六千二百四十歩，内子一十五歩，得七千二百五十一萬六千二百五十五歩，為寔；以法一十九除之，得三百八十一萬六千六百四十五歩，為一分之數。}{Working: Set out 4, the denominator for the lesser half, as the middle rate, and 3, the numerator, as the upper rate. Subtract 2, the numerator of the greater half, from its denominator 3. Multiply the middle rate 4 by the remainder 1, giving just 4, the middle general rate. Also multiply the upper rate 3 by the remainder 1, giving just 3, the upper general rate. Next multiply the middle general rate 4 by 3, the denominator of the greater half, to get 12, the lower general rate. Copy the 3 general rates to the side and add them to get 19, the divisor. Set out the field area, 3,021 qing 51 mu, and convert it by the mu conversion factor 240 to get 72,516,240 bu. Add in the numerator, 15 bu, to get 72,516,255 bu, the dividend. Divide it by the divisor 19 to get 3,816,645 bu, the number for 1 share.}
\Unit{shushu-035.6}{35.6}{以上泛三因之，得一千一百四十四萬九千九百三十五歩，為上積；又以中泛四因之一分數，得一千五百二十六萬六千五百八十歩，為中積；又以下泛一十二乗一分數，得四千五百七十九萬九千七百四十歩，為下積。其三積各以畝法二百四十約之為畆：其上田得四百七十七頃八畝一十五歩，其中田得六百三十六頃一十畝三角，其下積得一千九百八頃三十二畝一角。}{Multiply it by the upper general rate 3 to get 11,449,935 bu, the upper area. Multiply the number for 1 share by the middle general rate 4 to get 15,266,580 bu, the middle area, and multiply the number for 1 share by the lower general rate 12 to get 45,799,740 bu, the lower area. Divide each of the 3 areas by the mu conversion factor 240 to express it in mu: for the upper fields, 477 qing 8 mu 15 bu; for the middle fields, 636 qing 10 mu 3 jiao; for the lower area, 1,908 qing 32 mu 1 jiao.}
\Unit{shushu-035.7}{35.7}{各以起租三積為三寔：其上積一千一百四十四萬九千九百三十五歩，乗上積六斗，得六百八十六萬九千九百六十一石，為寔；以畝法二百四十除之，得二萬八千六百二十四石八斗三升七合五勺，為上田租。其中積一千五百二十六萬六千五百八十歩，乗中田租四斗五升，得六百八十六萬九千九百六十一石，為寔；以畝法二百四十除之，得二萬八千六百二十四石八斗三升七合五勺。其下積四千五百七十九萬九千七石四十歩，乗下租四斗，得一千八百三十一萬九千八百九十六石，為寔；以畝法二百四十除之，得七萬六千三百三十二石九斗，為下田米。}{Use the rent rate on each of the 3 areas to make the 3 dividends. Multiply the upper area, 11,449,935 bu, by the upper area {\zhsmall [this edition: the upper rent]}, 6 dou, to get 6,869,961 dan, the dividend. Divide by the mu conversion factor 240 to get 28,624 dan 8 dou 3 sheng 7 ge 5 shao, the rent for the upper fields. Multiply the middle area, 15,266,580 bu, by the rent for the middle fields, 4 dou 5 sheng, to get 6,869,961 dan, the dividend. Divide by the mu conversion factor 240 to get 28,624 dan 8 dou 3 sheng 7 ge 5 shao. Multiply the lower area, 45,799,007 dan 40 bu {\zhsmall [this edition: 45{,}799{,}740 bu]}, by the lower rent, 4 dou, to get 18,319,896 dan, the dividend. Divide by the mu conversion factor 240 to get 76,332 dan 9 dou, the rice for the lower fields.}
\Unit{shushu-035.8}{35.8}{按：草内求各衰數，意謂以三分為上田衰數，加弱半三分之一，得四分，為中田衰數；三因中田衰數，得一十二分，為下田衰數；併之，得一十九分，為總衰數。其法本属顯明，但語中參入母子、副、泛等名目，其意反晦矣。}{[Siku editors: Where the working finds each grade number, the meaning is to take 3 parts as the grade number for the upper fields, add a weak half, \(\tfrac{1}{3}\), to get 4 parts as the grade number for the middle fields, multiply the middle fields' grade number by 3 to get 12 parts as the grade number for the lower fields, and sum them to get 19 parts as the total grade number. The method is in itself plain and clear, yet mixing terms like denominator, numerator, side, and general into the wording actually makes the meaning obscure.]}
\UnitEnd{shushu-035.9}{35.9}{《數學九章》卷五上}{Mathematical Treatise in Nine Sections, Volume 5, Part 1}
\Chapter{11}{卷五下}{Volume 5, Part 2. Taxes and Labor Service (\emph{fuyi})}{Volume 5, Part 2. Taxes and Labor Service (fuyi)}{Volume 5, Part 2. Taxes and Labor Service (\emph{fuyi})}
\Unit{shushu-036.1}{36.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-036.2}{36.2}{數學九章卷五下 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 5, Part 2. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-036.3}{36.3}{賦役}{Taxes and Labor Service}
\Problem{39}{Transferring Household Taxes}
\UnitHead{shushu-036.4}{36.4}{户税移割}{Transferring Household Taxes}
\Unit{shushu-036.5}{36.5}{問：某縣據甲稱：「本户田地原納苗三十五石七斗，和買本色一十一匹二丈二尺九寸四分八釐七毫五絲，折帛二十七匹二寸一分三釐七毫五絲，紬絹折帛八匹三丈九寸七寸三分九釐，紬絹本色二十匹二丈八尺九寸三分九釐。已将田四百七畆出與乙，五百十六畆出與丙訖，乞移割本户所出田上税賦，歸併乙、丙兩户送納。」㑹到乙原有田三百七十五畆，兩原有田四百六十三畆，並係本鄉本等。毎畆苗三升五合，税一尺一寸五分，物力一貫二百；本等田紬一尺三寸四分，物力九百。物力及三十二貫數，和買一匹，内三分本色，七分折帛；夏税七分本色，三分折帛；紬五分本色，五分折帛，併絹紬。欲知甲田地及甲、乙、丙分割合納苗米、和買、夏税折帛、本色、畸零各幾何？}{Question: A certain county has the following statement from A: ``My household originally paid 35 dan 7 dou in rice levy on its fields and dry land; for harmonious purchase, 11 pi 2 zhang 2 chi 9 cun 4 fen 8 li 7 hao 5 si in kind and 27 pi 2 cun 1 fen 3 li 7 hao 5 si in commuted silk; and for pongee and silk, 8 pi 3 zhang 9 cun 7 cun {\zhsmall [this edition: 3 zhang 9 chi 7 cun]} 3 fen 9 li in commuted silk and 20 pi 2 zhang 8 chi 9 cun 3 fen 9 li in kind. I have already transferred 407 mu of fields to B and 516 mu to C. I ask that the taxes and levies on the fields my household transferred be reassigned to the 2 households B and C and added to what they send in payment.'' On checking, B originally had 375 mu of fields, and the two {\zhsmall [this edition: C]} originally had 463 mu of fields, all in this township and of this grade. Per mu, the rice levy is 3 sheng 5 ge, the tax is 1 chi 1 cun 5 fen, and the property assessment is 1 guan 200 wen. For fields {\zhsmall [this edition: land]} of this grade the pongee is 1 chi 3 cun 4 fen and the property assessment is 900 wen. For every 32 guan of property assessment, harmonious purchase is 1 pi, of which \(\tfrac{3}{10}\) is in kind and \(\tfrac{7}{10}\) in commuted silk. Of the summer tax, \(\tfrac{7}{10}\) is in kind and \(\tfrac{3}{10}\) in commuted silk; of the pongee, \(\tfrac{5}{10}\) is in kind and \(\tfrac{5}{10}\) in commuted silk. Combine the silk and pongee. One wishes to know: What areas of fields and dry land did A have, and after the transfer how much must each of A, B, and C pay in rice levy, harmonious purchase, and summer tax, with the amounts in commuted silk, in kind, and in odd lengths?}
\Unit{shushu-036.6}{36.6}{按：此題科税分田地二項：田有科米、税絹、物力三色，地只有税紬、物力二色；絹與紬折色不同；物力、和買合田地總計之。又甲户有田者地，乙、丙二户有田無地。此等皆不可不明言者，題中殊未分晰。}{[Siku editors: In this problem the tax assessment is divided into two items, fields and land. Fields have three categories: levied rice, tax silk, and property assessment. Land has only two categories: tax pongee and property assessment. The commutation for silk and pongee differs. Property assessment and ``harmonious purchase'' are reckoned together for fields and land combined. Further, household A has fields zhe land {\zhsmall [this edition: has fields and has land]}, whereas the two households B and C have fields without land. None of these points may be left unstated clearly, yet the problem completely fails to distinguish them.]}
\Unit{shushu-036.7}{36.7}{答曰：甲原有田一千二十畆，地一十一畆二角四十八步。甲今有田九十七畆：苗米三石三斗九升五合；夏税折帛三丈三尺四寸六分五釐，本色一匹，畸零三丈八尺八分五釐；物力一百一十六貫四百文。地一十一畆二角四十八步：税紬折帛七尺八寸三分九釐，税紬畸零七尺八寸三分九釐；物力一十貫五百三十文。田地共物力一百二十六貫九百三十文；和買折帛二匹三丈一尺六分三釐七毫五絲，本色一疋，畸零七尺五寸九分八釐七毫五絲。乙今有田七百八十二畆：苗米二十七石三斗七升；夏税折帛六匹二丈九尺七寸九分，本色一十五匹，畸零二丈九尺五寸一分；物力九百三十八貫四百文；和買折帛二十匹二丈一尺一寸，本色八匹，畸零三丈一尺九寸。丙今有田九百七十九畆：苗米三十四石二斗六升五合；夏税折帛八匹一丈七尺七寸五分五釐，本色一十九匹，畸零二丈八尺九分五釐；物力一千一百七十四貫八百文；和買折帛二十五匹二丈七尺九寸五分，本色一十一匹，畸零五寸五分。}{Answer: A originally had 1,020 mu of fields and 11 mu 2 jiao 48 bu of dry land. A now has 97 mu of fields: rice levy, 3 dan 3 dou 9 sheng 5 ge; summer tax, 3 zhang 3 chi 4 cun 6 fen 5 li in commuted silk, 1 pi in kind, and 3 zhang 8 chi 8 fen 5 li in odd lengths; property assessment, 116 guan 400 wen. Dry land, 11 mu 2 jiao 48 bu: commuted silk for pongee tax, 7 chi 8 cun 3 fen 9 li, and odd lengths for pongee tax, 7 chi 8 cun 3 fen 9 li; property assessment, 10 guan 530 wen. For fields and dry land together, the property assessment is 126 guan 930 wen; harmonious purchase is 2 pi 3 zhang 1 chi 6 fen 3 li 7 hao 5 si in commuted silk, 1 pi in kind, and 7 chi 5 cun 9 fen 8 li 7 hao 5 si in odd lengths. B now has 782 mu of fields: rice levy, 27 dan 3 dou 7 sheng; summer tax, 6 pi 2 zhang 9 chi 7 cun 9 fen in commuted silk, 15 pi in kind, and 2 zhang 9 chi 5 cun 1 fen in odd lengths; property assessment, 938 guan 400 wen; harmonious purchase, 20 pi 2 zhang 1 chi 1 cun in commuted silk, 8 pi in kind, and 3 zhang 1 chi 9 cun in odd lengths. C now has 979 mu of fields: rice levy, 34 dan 2 dou 6 sheng 5 ge; summer tax, 8 pi 1 zhang 7 chi 7 cun 5 fen 5 li in commuted silk, 19 pi in kind, and 2 zhang 8 chi 9 fen 5 li in odd lengths; property assessment, 1,174 guan 800 wen; harmonious purchase, 25 pi 2 zhang 7 chi 9 cun 5 fen in commuted silk, 11 pi in kind, and 5 cun 5 fen in odd lengths.}
\Unit{shushu-036.8}{36.8}{術曰：以粟米及衰分求之。置甲原納米為實，以毎畆苗為法除之，得甲原有田；以乗毎畆税，得田絹。次以甲紬絹本色、折帛併之，内減田絹，餘為地紬；以毎紬約之，得甲原有地。次以甲出田併乙、丙原有田，各得三户今有田地。各以等則乗之，各得物力、苗、税。次以毎畆物力率約各户共物力，得和買。副之：三分因之，退位，為和本；七分因之，退位，為和折。夏税反其分而因之、退之。紬以半之，併入税，各得。}{Method: Seek it by Millet and Hulled Grain and Sharing by Grades. Set out the rice A originally paid as the dividend. Divide by the rice levy per mu as the divisor to get the fields A originally had. Multiply this by the tax per mu to get the silk for the fields. Next add A's in-kind and commuted amounts for pongee and silk, and subtract the silk for the fields from the sum. The remainder is the pongee for the dry land. Divide by the pongee per mu to get the dry land A originally had. Next add the fields A transferred to the fields B and C originally had to get the fields and dry land each of the 3 households now has. Multiply each by its graded assessment rates to get its property assessment, rice levy, and silk tax. Next divide each household's total property assessment by the property assessment rate per mu {\zhsmall [this edition: by the 32 guan that answer to one pi]} to get harmonious purchase. Copy this to the side. Multiply by 3 and move back a place for harmonious purchase in kind; multiply by 7 and move back a place for harmonious purchase in commuted silk. For the summer tax, reverse the shares, then multiply and move back. Halve the pongee and add it into the tax to get each amount.}
\Unit{shushu-036.9}{36.9}{草曰：置甲原納米三十五石七斗為實，以毎畆苗三升五合為法除之，得一千二十畆，為甲原有田。以乗毎畆税一尺一寸五分，得一百一十七丈三尺，為絹積尺。次以甲原納絹紬折帛八匹三丈九尺七寸三分九釐，併紬絹本色二十匹二丈八尺九寸三分九釐，得二十九匹二丈八尺六寸七分八釐。以匹法四丈通匹數，内零丈，得一百一十八丈八尺六寸七分八釐；内減田絹積丈尺一百一十七丈三尺，餘一丈五尺六寸七分八釐，為甲地紬。以毎畆紬一尺三寸四分納之，得一十一畆七分。其畆下七分倍之，得一百四十；身下加二，得一百六十八步；以六十步納之，得二角零四十八步。得一十一畆二角四十八步，為甲原有地。}{Working: Set out A's original rice payment of 35 dan 7 dou as the dividend. Divide by the rice levy per mu, 3 sheng 5 ge, as the divisor to get 1,020 mu, the fields A originally had. Multiply it by the tax per mu, 1 chi 1 cun 5 fen, to get 117 zhang 3 chi, the silk total in chi. Next add the 8 pi 3 zhang 9 chi 7 cun 3 fen 9 li that A originally paid in commuted silk for silk and pongee to the 20 pi 2 zhang 8 chi 9 cun 3 fen 9 li in kind for pongee and silk, to get 29 pi 2 zhang 8 chi 6 cun 7 fen 8 li. Convert the number of pi by the pi conversion factor of 4 zhang and add in the odd zhang to get 118 zhang 8 chi 6 cun 7 fen 8 li. Subtract from this the silk total in zhang and chi for the fields, 117 zhang 3 chi, leaving 1 zhang 5 chi 6 cun 7 fen 8 li as the pongee for A's dry land. Divide by the pongee per mu, 1 chi 3 cun 4 fen, to get 11 mu 7 fen. Double the 7 fen below the mu to get 140. Add \(\tfrac{2}{10}\) of this to itself to get 168 bu. Divide by 60 bu to get 2 jiao with 48 bu left. This gives 11 mu 2 jiao 48 bu, the dry land A originally had.}
\Unit{shushu-036.10}{36.10}{乃以甲所出四百七畆及五百一十六畆，併得九百二十三畆，減原有一千二十畆，餘九十七畆，為甲今有田併原地{\zhsmall 按：三字誤，葢地一十一畆餘不在田一千二十畆之内也。}。次以甲出田四百七畆併乙原有田三百七十五畆，共得七百八十二畆，為乙令有田。次以甲所出田五百一十六畆併丙原有田四百六十三畆，共得九百七十九畆，為丙今有田。各列三户今有田地數於右行，副之。先以毎畆苗三升五合徧乗右行：甲得三石三斗九升五合，乙得二十七石三斗七升，兩得三十四石二斗六升五合，為本户苗米。}{Now add the 407 mu and 516 mu that A transferred, getting 923 mu. Subtract this from the 1,020 mu A originally had, leaving 97 mu as the fields A now has together with the original dry land [Siku editors: Those three characters are wrong, since the dry land of just over 11 mu was not included in the 1,020 mu of fields]. Next add the 407 mu of fields A transferred to the 375 mu of fields B originally had, getting 782 mu in all, the fields B is ordered {\zhsmall [this edition: now (\emph{jin}) has]} to have. Next add the 516 mu of fields A transferred to the 463 mu of fields C originally had, getting 979 mu in all, the fields C now has. Set out the amounts of fields and dry land each of the 3 households now has in the right-hand column and copy them to the side. First multiply each entry in the right-hand column by the rice levy per mu, 3 sheng 5 ge: A gets 3 dan 3 dou 9 sheng 5 ge, B gets 27 dan 3 dou 7 sheng, and the two {\zhsmall [this edition: C]} get 34 dan 2 dou 6 sheng 5 ge. Each is the rice levy for that household.}
\Unit{shushu-036.11}{36.11}{次以毎畆税一尺一寸五分徧乗左副行：甲得一十一丈一尺五寸五分，乙得八十九丈九尺三寸，丙得一百一十二丈五尺八寸五分，各為丈積。各列二位，皆以三分因頭位，七分因下位，併退一位，即是自下三七折之。又各以四丈約丈積成匹：其甲得三丈三尺四寸六分五釐，為夏税折帛；又得一匹三丈分尺八分五釐，為夏税本色。其一得六匹二丈九尺七寸九分，為夏税折帛；又得一十五匹二丈九尺五寸一分，為夏税本色。其丙得八匹一丈七尺七寸五分五釐，為夏税折帛；得一十九匹二丈分尺九分五釐，為夏税本色。}{Next multiply every entry in the left-hand duplicate column by the tax per mu, 1 chi 1 cun 5 fen: A gets 11 zhang 1 chi 5 cun 5 fen, B gets 89 zhang 9 chi 3 cun, and C gets 112 zhang 5 chi 8 cun 5 fen, each as a total in zhang. Set each out in 2 places. In each case multiply the first place by 3 and the bottom place by 7, and move both back 1 place. This is just the split into \(\tfrac{3}{10}\) and \(\tfrac{7}{10}\) from below. Then divide each total in zhang by 4 zhang to make pi. For A, you get 3 zhang 3 chi 4 cun 6 fen 5 li as summer tax in commuted silk; you also get 1 pi 3 zhang fen chi {\zhsmall [this edition: 3 zhang 8 chi]} 8 fen 5 li as summer tax in kind. For 1 {\zhsmall [this edition: B]}, you get 6 pi 2 zhang 9 chi 7 cun 9 fen as summer tax in commuted silk; you also get 15 pi 2 zhang 9 chi 5 cun 1 fen as summer tax in kind. For C, you get 8 pi 1 zhang 7 chi 7 cun 5 fen 5 li as summer tax in commuted silk, and 19 pi 2 zhang fen chi {\zhsmall [this edition: 2 zhang 8 chi]} 9 fen 5 li as summer tax in kind.}
\Unit{shushu-036.12}{36.12}{次以田力一貫二百徧乗右副行，併以地物力乗甲原地及納：甲得一百一十六貫四百，乙得九百三十八貫四百，丙得一千一百七十四貫八百，各為田物力。其甲又置一十一畆七分，以乗地紬一尺三寸四分，得一丈五尺六寸七分八釐，為甲地紬；半之，得七尺八寸三分九釐，各為折紬、本色。又以甲地乗物力九百，得一十貫五百三十，為甲地乗力；併田物力一百一十六貫四百，共得一百二十六貫九百三十文，為甲物力。}{Next multiply each entry in the right-hand duplicate column by the assessment weight for fields, 1 guan 200 wen. Also multiply A's original dry land by the property assessment for dry land and enter it: A gets 116 guan 400 wen, B gets 938 guan 400 wen, and C gets 1,174 guan 800 wen, each as its property assessment for fields. For A, also set out 11 mu 7 fen and multiply by the pongee for dry land, 1 chi 3 cun 4 fen, to get 1 zhang 5 chi 6 cun 7 fen 8 li, the pongee for A's dry land. Halve it to get 7 chi 8 cun 3 fen 9 li each for commuted pongee and for payment in kind. Also multiply A's dry land by the property assessment of 900 wen to get 10 guan 530 wen, the multiplied assessment weight {\zhsmall [this edition: property assessment]} for A's dry land. Add the property assessment for fields, 116 guan 400 wen, to get a total of 126 guan 930 wen, A's property assessment.}
\Unit{shushu-036.13}{36.13}{列甲、乙、丙三户共物力，各為貫，皆以物力和買率三十二貫為法除之：甲得三匹九分六釐六毫五絲六忽二㣲五塵，乙得二十九匹三分二釐五毫，丙得三十六匹七分一釐二毫五絲，各為和買率。亦各列二位，各以七三折之：其頭位七折者為和買折帛，下位三折者為和買本色。折訖，其甲得二匹七分七釐六毫五絲九忽三㣲七塵五沙，為和買折帛率；又得一匹一分八釐九毫九絲六忽八㣲七塵五沙，為和買本色率。乙得二十匹五分二釐七毫五絲，為和買折帛率；又得八匹七分九釐七毫五絲，為和買本色率。丙得二十五匹六分九釐八毫七絲五忽，為和買折帛率；又得一十一匹一釐三毫七絲五忽，為和買本色率。}{Set out the total property assessments of the 3 households A, B, and C, each in guan. Divide each by the property assessment rate for harmonious purchase, 32 guan, as the divisor: A gets 3 pi 9 fen 6 li 6 hao 5 si 6 hu 2 wei 5 chen, B gets 29 pi 3 fen 2 li 5 hao, and C gets 36 pi 7 fen 1 li 2 hao 5 si. These are their harmonious purchase rates. Again set each out in 2 places and split it into \(\tfrac{7}{10}\) and \(\tfrac{3}{10}\). The \(\tfrac{7}{10}\) in the first place is for harmonious purchase in commuted silk, and the \(\tfrac{3}{10}\) in the bottom place is for harmonious purchase in kind. After the split, A gets 2 pi 7 fen 7 li 6 hao 5 si 9 hu 3 wei 7 chen 5 sha as the rate for harmonious purchase in commuted silk and also gets 1 pi 1 fen 8 li 9 hao 9 si 6 hu 8 wei 7 chen 5 sha as the rate for harmonious purchase in kind. B gets 20 pi 5 fen 2 li 7 hao 5 si as the rate for harmonious purchase in commuted silk and also gets 8 pi 7 fen 9 li 7 hao 5 si as the rate for harmonious purchase in kind. C gets 25 pi 6 fen 9 li 8 hao 7 si 5 hu as the rate for harmonious purchase in commuted silk and also gets 11 pi 1 li 3 hao 7 si 5 hu as the rate for harmonious purchase in kind.}
\Unit{shushu-036.14}{36.14}{各率除端匹外，乃以定下分毫皆以四因之，收為丈尺寸分：甲得和買折帛二匹三丈一尺六分三釐七毫五絲，本色一匹七尺五寸九分八釐七毫五絲；乙得和買折帛二十匹二丈一尺一寸，本色八匹三丈一尺九寸；丙得和買折帛二十五匹二丈七尺九寸五分，本色一十一匹五寸五分；為各户和買數及分本色下畸零數。合問。}{Set aside the whole pi of each rate, then multiply all the fractional places below the settled number by 4 and collect them in zhang, chi, cun, and fen. A gets 2 pi 3 zhang 1 chi 6 fen 3 li 7 hao 5 si for harmonious purchase in commuted silk and 1 pi 7 chi 5 cun 9 fen 8 li 7 hao 5 si in kind; B gets 20 pi 2 zhang 1 chi 1 cun for harmonious purchase in commuted silk and 8 pi 3 zhang 1 chi 9 cun in kind; C gets 25 pi 2 zhang 7 chi 9 cun 5 fen for harmonious purchase in commuted silk and 11 pi 5 cun 5 fen in kind. These are the harmonious purchase amounts for each household, with the odd lengths separated out under payment in kind. This agrees with the question.}
\Problem{40}{Apportioning the Silk Floss Tax}
\UnitHead{shushu-036.15}{36.15}{均科綿税}{Apportioning the Silk Floss Tax}
\Unit{shushu-037.1}{37.1}{問：縣科綿，有五等户，共一萬一千三十三户，共科綿八萬八千三百三十七兩六錢。上等一十二户，副等八十七户，中等四百六十四户，次等二千三十五户，下等八千四百三十五户。欲令上三等折半差，下二等此中等六四折差，科率求之。問各户納及各等幾何？}{Question: A county levies silk floss. It has 5 grades of household, 11,033 households in all, and the total levy is 88,337 liang 6 qian of silk floss. The upper grade has 12 households, the second 87, the middle 464, the next 2,035, and the lower 8,435. One wants the upper 3 grades to step down by halves and the lower 2, this {\zhsmall [this edition: against the]} middle grade, to step down by scaling 6 to 4. Seek it by the assessment rates. How much does each household pay, and how much does each grade pay?}
\Unit{shushu-037.2}{37.2}{按：題言「下二等比中等六四折差」，是次等為中等六分之四，下等又為次等六分之四也。乃術草中皆以十分之四收之，是四分折差，而非四六折差矣。集中題與術不相應者多類此，豈成書之後未能重加校正歟？}{[Siku editors: The problem says ``the lower two grades have a 6-to-4 discount difference relative to the middle grade,'' which means that the next grade is \(\tfrac{4}{6}\) of the middle grade and the lower grade is again \(\tfrac{4}{6}\) of the next grade. Yet in both the method and the working he takes them at \(\tfrac{4}{10}\), which is a 4-part discount difference rather than a 4-to-6 discount difference. Many places in the collection where the problem and the method do not correspond are like this. Could it be that after finishing the book he was unable to go over and correct it again?]}
\Unit{shushu-037.3}{37.3}{答曰：上等一户一百二十四兩，一十二户計一千四百八十八兩。副等一户六十二兩，八十七户計五千三百九十四兩。中等一户三十一兩，四百六十四户計一萬四千三百八十四兩。次等一户一十二兩四錢，二千三十五户計二萬五千二百三十四兩。下等一户四兩九錢六分，八千四百三十五户計四萬一千八百三十七兩六錢。}{Answer: Upper grade: 1 household pays 124 liang, and the 12 households total 1,488 liang. Second grade: 1 household pays 62 liang, and the 87 households total 5,394 liang. Middle grade: 1 household pays 31 liang, and the 464 households total 14,384 liang. Next grade: 1 household pays 12 liang 4 qian, and the 2,035 households total 25,234 liang. Lower grade: 1 household pays 4 liang 9 qian 6 fen, and the 8,435 households total 41,837 liang 6 qian.}
\Unit{shushu-037.4}{37.4}{術曰：列五等户數，先以四折下等數加次等户，又以四折之加中等户數，却以半折之加二等户，又以半折之加上等户數，不折，便為法。除科綿，得上等一户之綿。復半之為副等，又半之為中等，又四折之為次等，又四折之為下等，各一户綿。却各以户數乗之，各得五等共出綿。具圖折之。}{Method: Set out the household counts for the 5 grades. First take \(\tfrac{4}{10}\) of the lower count and add it to the households of the next grade. Take \(\tfrac{4}{10}\) of that in turn and add it to the middle count. Then halve it and add it to the households of the second grade. Halve that in turn and add it to the upper count. Do not scale it again: it is now the divisor. Divide the silk floss levy by it to get the silk floss for 1 household of the upper grade. Halve it for the second grade and halve it again for the middle grade. Take \(\tfrac{4}{10}\) of that for the next grade and \(\tfrac{4}{10}\) of that for the lower grade. These are the amounts of silk floss for 1 household in each grade. Then multiply each by its household count to get the total silk floss contributed by each of the 5 grades. Show the scaling in a diagram.}
\UnitTag{shushu-037.5}{37.5}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{上}\hfil&\RodInt{12}&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{top}\hfil&12&&&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{副}\hfil&\RodInt{87}&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{side}\hfil&87&&&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{中}\hfil&\RodInt{464}&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{middle}\hfil&464&&&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{次}\hfil&\RodInt{2035}&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{next}\hfil&2,035&&&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{下}\hfil&\RodInt{8435}&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{bottom}\hfil&8,435&&&&&\cr
&&&\RodInt{0}&\RodFrac{4}&&&&&&&&0&.4&&&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-037.6}{37.6}{草曰：先置下等户八千四百三十五，以四折之，得三千三百七十四。}{Working: First set out the 8,435 households of the lower grade. Take \(\tfrac{4}{10}\) of this, giving 3,374.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{87}&&&87&&\cr
\RodInt{464}&&&464&&\cr
\RodInt{2035}&&&2,035&&\cr
\RodInt{3374}&&&3,374&&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以得數折入次户二千三十五内，得五千四百九户，訖。}{Now add that scaled number into the 2,035 households of the next grade, giving 5,409 households. That step is done.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{87}&&&87&&\cr
\RodInt{464}&&&464&&\cr
\RodInt{5409}&&&5,409&&\cr
\RodInt{0}&\RodFrac{4}&&0&.4&\cr
}{150pt}{}}%
}{}
\UnitCont{又以四折次數五千四百九户，得二千一百六十三户六分。}{Take \(\tfrac{4}{10}\) of the next count, 5,409 households, to get \(2{,}163\tfrac{6}{10}\) households.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{87}&&&87&&\cr
\RodInt{464}&&&464&&\cr
\RodInt{2163}&\RodFrac{6}&&2,163&.6&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以得次數併入中户四百六十四内，共得二千六百二十七户六分。}{Then add the number found for the next grade into the 464 households of the middle grade to get \(2{,}627\tfrac{6}{10}\) households in all.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{87}&&&87&&\cr
\RodInt{2627}&\RodFrac{6}&&2,627&.6&\cr
\RodInt{0}&\RodFrac{5}&&0&.5&\cr
}{150pt}{}}%
}{}
\UnitCont{次以五分折中數二千六百二十七户六分，得數。}{Next take \(\tfrac{5}{10}\) of the middle count of \(2{,}627\tfrac{6}{10}\) households to get its scaled number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{87}&&&87&&\cr
\RodInt{1313}&\RodFrac{8}&&1,313&.8&\cr
}{150pt}{}}%
}{}
\UnitCont{次以得數一千三百一十三户八分併副户八十七，得一千四百户八分。}{Next add the resulting \(1{,}313\tfrac{8}{10}\) households to the 87 households of the second grade to get \(1{,}400\tfrac{8}{10}\) households.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{1400}&\RodFrac{8}&&1,400&.8&\cr
\RodInt{0}&\RodFrac{5}&&0&.5&\cr
}{150pt}{}}%
}{}
\UnitCont{又以五折副數一千四百户八分，得七百户四分。既得數，}{Now take \(\tfrac{5}{10}\) of the second count, \(1{,}400\tfrac{8}{10}\) households, to get \(700\tfrac{4}{10}\) households. With that number in hand,}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&12&&\cr
\RodInt{700}&\RodFrac{4}&&700&.4&\cr
}{150pt}{}}%
}{}
\UnitCont{乃以副數七百户四分併上户一十二户，得七百一十二户四分，不折，便以為法。}{add the second count of \(700\tfrac{4}{10}\) households to the 12 households of the upper grade to get \(712\tfrac{4}{10}\) households. Do not scale it again. Use it at once as the divisor.}
\Board{為法\quad\emph{The divisor}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{712}&\RodFrac{4}&&712&.4&\cr
}{150pt}{}}%
}{}
\Unit{shushu-037.7}{37.7}{累折至等，共得七百一十二户四分，以為總法。乃置科綿八萬八千三百三十七兩六錢為實，法法七百一十二户四分而一，得一百二十四兩，為上等一户所出綿。以五折之，得六十二兩，為副等一户所出綿。又五折之，得三十一兩，為副等一户所出綿。乃以四折之，得一十二兩四錢，為次等一户所出綿。又以四折之，得四兩九錢六分，為下等一户所出綿。乃以各等户數各乗一户所出，即各得每等共數之綿。}{Scaling successively through the grades gives \(712\tfrac{4}{10}\) households in all. Take this as the total divisor. Then set out the silk floss levy of 88,337 liang 6 qian as the dividend. Divide by the divisor, the divisor {\zhsmall [this edition: the word stands twice]} of \(712\tfrac{4}{10}\) households, to get 124 liang, the silk floss contributed by 1 household of the upper grade. Take \(\tfrac{5}{10}\) of it to get 62 liang, the silk floss contributed by 1 household of the second grade. Take \(\tfrac{5}{10}\) again to get 31 liang, the silk floss contributed by 1 household of the second grade {\zhsmall [this edition: the middle grade]}. Then take \(\tfrac{4}{10}\) of it to get 12 liang 4 qian, the silk floss contributed by 1 household of the next grade. Take \(\tfrac{4}{10}\) again to get 4 liang 9 qian 6 fen, the silk floss contributed by 1 household of the lower grade. Now multiply what 1 household contributes in each grade by its own household count, and you have the total silk floss for each grade.}
\Problem{41}{Apportioning Contributions Sought for Relief}
\UnitHead{shushu-037.8}{37.8}{均定勸分}{Apportioning Contributions Sought for Relief}
\Unit{shushu-037.9}{37.9}{問：欲勸糶賑濟，據甲民户物力畆步排定，共計一百六十二户，作九等：上等三户，第二等五户，第三等七户，第四等八户，第五等十三户，第六等二十一户，第七等二十六户，第八等三十四户，第九等四十五户。今先觀諭，第一等上户願糶五千石，第九等户願糶二百石。欲知各等抛差石數，併數認米數，各幾何？答曰：認該米二十三萬七千六百石。上等一户米五千石，三户計一萬五千石。二等一户米四千四百石，五户計二萬二千石。三等一户米三千八百石，七户計二萬六千六百石。四等一户米三千二百石，八户計二萬五千六百石。五等一户米二千六百石，一十三户計三萬三千八百石。六等一户米二千石，二十一户計四萬二千石。七等一户米一千四百石，三十六户計三萬六千四百石。八等一户米八百石，三十四户計二萬七千二百石。九等一户米二百石，四十五户計九千石。}{Question: The aim is to urge people to sell grain for relief. The ordinary households in A are ranked by their property assessments and by their mu and bu of land. There are 162 households in all, divided into 9 grades: 3 households in the upper grade, 5 in grade 2, 7 in grade 3, 8 in grade 4, 13 in grade 5, 21 in grade 6, 26 in grade 7, 34 in grade 8, and 45 in grade 9. Now a first look at the notice shows that the upper households of grade 1 are willing to sell 5,000 dan apiece, and the households of grade 9 are willing to sell 200 dan apiece. One wishes to know: How many dan are allotted to each grade as the amounts step down, and how much rice is pledged when the amounts are added? Answer: The rice pledged comes to 237,600 dan. Upper grade: 5,000 dan of rice for 1 household, and the 3 households total 15,000 dan. Grade 2: 4,400 dan of rice for 1 household, and the 5 households total 22,000 dan. Grade 3: 3,800 dan of rice for 1 household, and the 7 households total 26,600 dan. Grade 4: 3,200 dan of rice for 1 household, and the 8 households total 25,600 dan. Grade 5: 2,600 dan of rice for 1 household, and the 13 households total 33,800 dan. Grade 6: 2,000 dan of rice for 1 household, and the 21 households total 42,000 dan. Grade 7: 1,400 dan of rice for 1 household, and the 36 households {\zhsmall [this edition: 26]} total 36,400 dan. Grade 8: 800 dan of rice for 1 household, and the 34 households total 27,200 dan. Grade 9: 200 dan of rice for 1 household, and the 45 households total 9,000 dan.}
\Unit{shushu-037.10}{37.10}{術曰：以衰分求之。置上下户米，減，餘為實；列等數，減一，餘為法；除之，得抛差石數。以差累減上等米，各得諸等米。以各等户乗之，併之為總數。}{Method: Seek it by Sharing by Grades. Set out the rice for the upper and lower households and subtract the lower from the upper. The remainder is the dividend. Set out the number of grades and subtract 1. The remainder is the divisor. Divide to get the step in dan. Subtract the step successively from the rice for the upper grade to get the rice for each grade. Multiply by the household count for each grade and add the results for the total number.}
\Unit{shushu-037.11}{37.11}{草曰：置上等户米五千石，減下等户二百石，餘四千八百石為實。以九等減一，餘八為法。除實，得六百石，為每等抛差。用減上等，餘四千四百石，為二等米。又減六百，得三千八百石，為三等米。又減六百，得三千二百石，為四等米。又減六百，得二千六百石，為五等米。又減六百，得二千石，為六等米。又減六百，得一千四百石，為七等米。又減六百，得八百石，為八等米。又減六百，得二百石，為九等米。又各乗户數，併之，得總認米石數二十三萬七千六百石，合問。}{Working: Set out the 5,000 dan of rice for an upper-grade household and subtract the 200 dan for a lower-grade household, leaving 4,800 dan as the dividend. Subtract 1 from the 9 grades, leaving 8 as the divisor. Divide the dividend to get 600 dan, the step between grades. Subtract it from the upper grade, leaving 4,400 dan, the rice for grade 2. Subtract 600 again to get 3,800 dan, the rice for grade 3. Subtract 600 again to get 3,200 dan, the rice for grade 4. Subtract 600 again to get 2,600 dan, the rice for grade 5. Subtract 600 again to get 2,000 dan, the rice for grade 6. Subtract 600 again to get 1,400 dan, the rice for grade 7. Subtract 600 again to get 800 dan, the rice for grade 8. Subtract 600 again to get 200 dan, the rice for grade 9. Then multiply each by its household count and add the results to get the total rice pledged in dan, 237,600 dan. This agrees with the question.}
\Problem{42}{Apportioning the Remittances Due [Siku editors: The original has no title for this question; we have now added one.]}
\UnitHead{shushu-037.12}{37.12}{均定合解{\zhsmall 按：原本此問無題，今増。}}{Apportioning the Remittances Due [Siku editors: The original has no title for this question; we have now added one.]}
\Unit{shushu-037.13}{37.13}{問：州郡合解諸司窠名錢：户部九十六萬五千四百二十一貫文，總所六十四萬三千六百一十四貫文，運司一萬六千九十貫三百五十文。今諸窠名先催到九千二百五十三貫六百二十文，欲照原額分數均定樁收𠉀解，合各幾何？答曰：户部五千四百九十七貫二百文，總所三千六百六十四貫八百文，運司九十一貫六百二十文。}{Question: The prefectures and commanderies are to remit cash under the various revenue headings to the several offices: 965,421 guan to the Ministry of Revenue, 643,614 guan to the Military Supply Office, and 16,090 guan 350 wen to the Transport Commission. An initial 9,253 guan 620 wen has now been collected under these headings. They wish to apportion it according to the original quotas and set it aside for remittance. How much is due to each? Answer: 5,497 guan 200 wen to the Ministry of Revenue, 3,664 guan 800 wen to the Military Supply Office, and 91 guan 620 wen to the Transport Commission.}
\Unit{shushu-037.14}{37.14}{術曰：以衰分求之。置諸原率，可約約之，副併為法。以催到錢乗未併者，各為實。實如法而一，合問。}{Method: Seek it by Sharing by Grades. Set out the original rates and reduce them if they can be reduced. Add a copy of them to make the divisor. Multiply each of the rates before addition by the cash collected to make its dividend. Divide the dividends by the divisor. This agrees with the question.}
\Unit{shushu-037.15}{37.15}{草曰：列户部九十六萬五千四百二十一貫，總所六十四萬三千六百一十四貫，運司一萬六千九十貫三百五十文，各為原率。今原率可約，求等，得一萬六千九十貫三百五十為等數，俱約之：户部得六十，總所得四十，運司得一，各為率。副併得一百一，為法。以催到錢九千二百五十三貫六百二十文乗未併數六十、四十及一，畢，得五十五萬五千二百一十七貫二百文，為户部之實；三十七萬一百四十四貫八百文，為總所之實；九千二百五十三貫六百二十文，為運司之實。三實皆如法一百一而一：其户部得五千四百九十七貫二百文，總所得三千六百六十四貫八百文，運司得九十一貫六百二十，各為侯解錢。}{Working: Set out 965,421 guan for the Ministry of Revenue, 643,614 guan for the Military Supply Office, and 16,090 guan 350 wen for the Transport Commission, each as an original rate. The original rates can be reduced. Seek the common measure, which is 16,090 guan 350 wen, and divide them all by it. The Ministry of Revenue gets 60, the Military Supply Office 40, and the Transport Commission 1, each as its rate. Add a copy of them to get 101 for the divisor. Multiply the cash collected, 9,253 guan 620 wen, by the numbers before addition, 60, 40, and 1. This gives 555,217 guan 200 wen for the Ministry of Revenue's dividend, 370,144 guan 800 wen for the Military Supply Office's dividend, and 9,253 guan 620 wen for the Transport Commission's dividend. Divide all 3 dividends by the divisor, 101. The Ministry of Revenue gets 5,497 guan 200 wen, the Military Supply Office 3,664 guan 800 wen, and the Transport Commission 91 guan 620 wen, each as the cash to be held for remittance.}
\Unit{shushu-037.16}{37.16}{按：此法今名和數比列，即用合解為率亦可，増一約分，取其數簡也。}{[Siku editors: This method is now called sum-number ratio listing. Using the amounts due for remittance directly as the rates would also work. Adding a reduction is to keep the numbers simple.]}
\Problem{43}{Reducing Garrison-Farm Rent}
\UnitHead{shushu-037.17}{37.17}{寛減屯租}{Reducing Garrison-Farm Rent}
\Unit{shushu-038.1}{38.1}{問屯租欲議寛減，仍聴以夏麥折納分數。官牛種者與減二分，私牛種者與減四分。每嵗租榖以三分之一許夏折二麥，内四分大、六分小。折色：每大麥三石折小麥二石，小麥二石折榖三石五斗。屯租舊額：官種一石納租五石，私種一石納租三石。今某州屯田，去年計官私種共九千七百八十二石，共合收租榖三萬九千五百八十六石。欲知官私種各數、原額、今減、合催、成年夏麥秋榖幾何？}{Question: A reduction in garrison-farm rent is under consideration, with a share still allowed to be paid instead in summer barley and wheat. Those using government oxen and seed are to get a reduction of 2 tenths, and those using their own oxen and seed a reduction of 4 tenths. Each year \(\tfrac{1}{3}\) of the unhusked grain due as rent may be commuted in summer, 4 parts to barley and 6 parts to wheat. The rates of commutation are these: every 3 dan of barley counts as 2 dan of wheat, and 2 dan of wheat as 3 dan 5 dou of unhusked grain. Under the old garrison-farm rent quota, 1 dan of government seed pays 5 dan in rent, and 1 dan of private seed pays 3 dan. Last year the garrison farms of a certain prefecture used 9,782 dan of government and private seed in all, and 39,586 dan of unhusked grain was due for collection as rent. One wishes to know how much seed there was of each kind, what the original quotas were, how much is now to be taken off, how much is to be collected, and how much summer barley and wheat and autumn unhusked grain there will be for the whole year.}
\Unit{shushu-038.2}{38.2}{按：此題有官私共種數、租數，有種一石租數，求各種數、租數，古謂之差分，今謂之和較比例。折色亦差分也，今謂之和數比例。大小麥與榖相易，古謂之異乗同乗，今謂之和率比列。}{[Siku editors: This problem gives the combined official and private amounts of seed and of rent, as well as the amount of rent per 1 dan of seed, and seeks each amount of seed and of rent. Anciently this was called sharing by grades, and today it is called sum-and-difference proportion. Commutation is also sharing by grades, and today it is called sum-number proportion. Exchanging barley and wheat with unhusked grain was anciently called multiplying by the different and multiplying by the same {\zhsmall [this edition: divide by the same]}, and today is called sum-rate ratio listing.]}
\Unit{shushu-038.3}{38.3}{答曰：請官種五千一百二十石，私出種四千六百六十二石。原租額共三萬九千五百八十六石：官種二萬五千六百石，私種一萬三千九百八十六石。今減一萬七百一十四石四斗：官種五千一百二十石，私種五千五百九十四石四斗。合催二萬八千八百七十一石六斗。官種租二萬四百八十石：一分折麥，計榖六千八百二十六石六斗六升零三分升之二；四分折大麥二千三百四十石五斗七升七分升之一，係折榖二千七百三十石六斗六升三分升之二；六分折小麥二千三百四十石五斗七升七分升之一，係折榖四千九十六石；二分正色榖一萬三千六百五十三石三斗三升之一。}{Answer: 5,120 dan of seed was requested from the government, and 4,662 dan was supplied privately. The original rent quota was 39,586 dan in all: 25,600 dan on government seed and 13,986 dan on private seed. The reduction now comes to 10,714 dan 4 dou: 5,120 dan on government seed and 5,594 dan 4 dou on private seed. The amount to collect is 28,871 dan 6 dou. The rent on government seed is 20,480 dan. The 1 share commuted to barley and wheat amounts to 6,826 dan 6 dou \(6\tfrac{2}{3}\) sheng of unhusked grain. The 4 parts paid in barley are 2,340 dan 5 dou \(7\tfrac{1}{7}\) sheng, in place of 2,730 dan 6 dou \(6\tfrac{2}{3}\) sheng of unhusked grain; the 6 parts paid in wheat are 2,340 dan 5 dou \(7\tfrac{1}{7}\) sheng, in place of 4,096 dan of unhusked grain. The 2 shares paid in unhusked grain itself come to 13,653 dan 3 dou \(\tfrac{1}{3}\) sheng {\zhsmall [this edition: 3 sheng and \(\tfrac{1}{3}\) sheng]}.}
\Unit{shushu-038.4}{38.4}{私種租八千三百九十一石六斗：一分折麥，計榖二千七百九十七石二斗；四分折大麥九百五十九石四升，係折榖一千一百一十八石八斗八升；六分折小麥九百五十九石四升，係折榖一千六百七十八石三斗二升；二分正色榖五千五百九十四石四斗。成年共收夏折榖{\zhsmall 按：即官種、私種一分折榖共數。}九千六百二十三石八斗六升三分升之二：大麥三千二百九十九石六斗一升七分升之一，小麥三千二百九十九石六斗一升七分升之一。秋正榖一萬九千二百四十七石七斗三升三分升之一。}{The rent on private seed is 8,391 dan 6 dou. The 1 share commuted to barley and wheat amounts to 2,797 dan 2 dou of unhusked grain. The 4 parts paid in barley are 959 dan 4 sheng, in place of 1,118 dan 8 dou 8 sheng of unhusked grain; the 6 parts paid in wheat are 959 dan 4 sheng, in place of 1,678 dan 3 dou 2 sheng of unhusked grain. The 2 shares paid in unhusked grain itself come to 5,594 dan 4 dou. For the whole year, the unhusked grain commuted for summer collection [Siku editors: This is the sum of the 1 share commuted on government seed and the 1 share commuted on private seed, reckoned in unhusked grain.] totals 9,623 dan 8 dou \(6\tfrac{2}{3}\) sheng: 3,299 dan 6 dou \(1\tfrac{1}{7}\) sheng of barley and 3,299 dan 6 dou \(1\tfrac{1}{7}\) sheng of wheat. The autumn payment in unhusked grain itself is 19,247 dan 7 dou \(3\tfrac{1}{3}\) sheng.}
\Unit{shushu-038.5}{38.5}{術曰：以粟米求之，互易入之。列共租、共種，各以租、種率數依本色對之。先以各種率互乗諸租，騐租數之少者，以乗共種，得數覆減共租，餘為實。以二租數相減，餘為官種法。實如法而一，得官種。以減共種，餘為私種。各以租率對乗官、私種，各得官、私種所納租。次以減分對乗各納租，乃得各減數。以減所納，餘為合催租。乃分别之：先以總折分子乗之，各為實；並以總分母除之，各得折色、正色數。次置折色數二位，用夏折大小麥乗之，各得，與毎折諸率如雁翅列；常以多一事者相乗為實，以少一事者相乗為法，各得所折大小麥。其正色數如故，為併本色，得成年夏折二麥、秋收正榖。}{Method: Seek it by Millet and Hulled Grain, entering it by mutual exchange. Set out the total rent and total seed, and put the rates for rent and seed opposite the totals of their own kind. First cross-multiply the rent numbers by the seed rates. Find the smaller rent number and multiply the total seed by it. Reverse the subtraction, taking the product from the total rent. The remainder is the dividend. Subtract one of the 2 rent numbers from the other; the remainder is the divisor for government seed. Divide the dividend by the divisor to get the government seed. Subtract this from the total seed, leaving the private seed. Multiply the amounts of government and private seed by their corresponding rent rates to get the rent payable on each. Next multiply each rent payable by its reduction fraction to get each reduction. Subtract these from the rents payable. The remainders are the rents to collect. Now divide them up. First multiply by the numerators of the overall division to make the dividends. Divide them all by the overall denominator to get the amounts to be commuted and the amounts payable in the original commodity. Next set out each amount to be commuted in 2 places and multiply by the summer shares for barley and wheat. Set out the results with the rates for each commutation in goose-wing formation. Always multiply together the entries on the side with 1 more entry for the dividend, and those on the side with 1 fewer for the divisor. This gives each amount to be paid in barley or wheat. Leave the amounts in the original commodity as they are. Add the quantities of each kind to get the whole year's summer payments in barley and wheat and autumn receipts in unhusked grain itself.}
\Unit{shushu-038.6}{38.6}{草曰：列共租三萬九千五百八十六石，併共種九千七百八十二石。次各以官種一石納租五石、私種實石納租三石，各為率，對租、種本色列之。先以種率各一石互乗租數，只得共榖。次騐租數率三石係少者，以乗共種九千七百八十二石，得二萬九千三百四十六石，為種；覆減共租，餘一萬二百四十石，為種實。以租率三減租率五，餘二石，係官租者，為官種法。除種實，得五千一百二十石，為官種。以減共種九千七百八十二，餘四千六百六十二石，為私出種。以官租率五石、私租率三石各對乗官、私種：得二萬五千六百石，為官租所納租；得一萬三千九百八十六石，為私種所納租。併之，得原額租。次列官牛種與減二分、私牛種與減四分，各對乗所納租數：得五千一百二十石，為官種減租數；得五千五百九十四石四斗，為私種減租數。併之，得一萬七百一十四石四斗，為今減數。乃以官種減租五千一百二十石減官種租二萬五千六百，餘二萬四百八十石，為合催。次以私種減租五千五百九十四石四斗減私種租一萬三千九百八十六石，餘八千三百九十一石六斗，亦是合催租。}{Working: Set out the total rent, 39,586 dan, together with the total seed, 9,782 dan. Next take as rates 1 dan of government seed paying 5 dan in rent, and a full dan {\zhsmall [this edition: 1 dan]} of private seed paying 3 dan in rent. Set them out opposite the rent and seed, according to kind. First cross-multiply the rent numbers by the seed rates, each 1 dan. Both results are simply in unhusked grain. Next check which rent rate is smaller. It is 3 dan. Multiply the total seed, 9,782 dan, by it to get 29,346 dan as the figure for seed. Reverse the subtraction, taking this from the total rent. The remainder, 10,240 dan, is the seed dividend. Subtract the rent rate 3 from the rent rate 5. The remainder, 2 dan, belongs to the government rent and is the divisor for government seed. Divide the seed dividend to get 5,120 dan of government seed. Subtract this from the total seed, 9,782, leaving 4,662 dan of privately supplied seed. Multiply the amounts of government and private seed by their corresponding rent rates, 5 dan and 3 dan. This gives 25,600 dan as the rent payable on government seed and 13,986 dan as the rent payable on private seed. Add them to get the original rent quota. Next set out the reduction of 2 tenths for government oxen and seed and the reduction of 4 tenths for private oxen and seed. Multiply each by the corresponding rent payable. This gives a reduction of 5,120 dan on government seed and 5,594 dan 4 dou on private seed. Add them to get 10,714 dan 4 dou as the present reduction. Now subtract the reduction on government seed, 5,120 dan, from the rent on government seed, 25,600. The remainder, 20,480 dan, is to be collected. Next subtract the reduction on private seed, 5,594 dan 4 dou, from the rent on private seed, 13,986 dan. The remainder, 8,391 dan 6 dou, is also rent to be collected.}
\Unit{shushu-038.7}{38.7}{乃以二等合催租分列之。先以毎嵗三分之一，以子一減分母三，得二。乃以一及二皆為子，各乗各催租：其官種者，一分租得二萬四百八十石，二分租得四萬九百六十石；其私種者，一分租得八千三百九十一石六斗，二分租得一萬六千七百八十三石二斗。並為實。此四實並如母三而一：其官種一分折，得六千八百二十六石六斗六升零三分升之二，及二分正色榖，得一萬三千六百五十三石三斗三升三分升之一；其私種一分折色，得二千七百九十七石二斗，二分正色榖，得五千五百九十四石四斗。}{Now set out separately the rents to be collected for the 2 classes. Start with the yearly \(\tfrac{1}{3}\). Subtract the numerator, 1, from the denominator, 3, to get 2. Take both 1 and 2 as numerators and multiply each rent to be collected by each of them. For government seed the 1-share rent gives 20,480 dan and the 2-share rent gives 40,960 dan. For private seed the 1-share rent gives 8,391 dan 6 dou and the 2-share rent gives 16,783 dan 2 dou. All are dividends. Divide these 4 dividends by the denominator, 3. For government seed the 1 share to be commuted gives 6,826 dan 6 dou \(6\tfrac{2}{3}\) sheng, and the 2 shares in unhusked grain itself give 13,653 dan 3 dou \(3\tfrac{1}{3}\) sheng. For private seed the 1 share to be commuted gives 2,797 dan 2 dou, and the 2 shares in unhusked grain itself give 5,594 dan 4 dou.}
\Unit{shushu-038.8}{38.8}{次置官、私種各一分折色數，各二位，乃用夏折四分大、六分小對乗之，通係四位。乃並四、六，得一十分，約之，是並退一位。其官種四分大麥者：置折榖六千八百二十六石六斗六升三分升之二，通分内子，得二萬四百八十，列二位：頭位以四分折之，得八千一百九十二石，為大麥實；下位以六分折之，得一萬二千二百八十八石，為小麥實。次置私種折榖二千七百九十七石二斗，列二位：頭位以四分折之，得一千一百一十八石八斗八升，為大麥率；下位以六分折之，得一千六百七十八石三斗二升，為小麥率。其圖如後。次列折色：每大麥三石折小麥二石，小麥二石折榖三石五斗，為諸率，與大小麥實、率四數如雁翅列之。其六分折小麥，勿置大麥折率。有母者列母。}{Next set out the quantity for the 1 share to be commuted on government seed and on private seed, in 2 places each. Multiply them in their places by the summer shares, 4 parts for barley and 6 parts for wheat. There are 4 places in all. Add 4 and 6 to get 10 parts and divide by that. This moves them all back 1 place. For the 4 parts in barley on government seed, set out the 6,826 dan 6 dou \(6\tfrac{2}{3}\) sheng of unhusked grain to be commuted. Convert into parts and add in the numerator to get 20,480. Set it out in 2 places. In the first place take 4 parts of it to get 8,192 dan for the barley dividend; in the bottom place take 6 parts of it to get 12,288 dan for the wheat dividend. Next set out the 2,797 dan 2 dou of unhusked grain to be commuted on private seed in 2 places. In the first place take 4 parts of it to get 1,118 dan 8 dou 8 sheng for the barley rate; in the bottom place take 6 parts of it to get 1,678 dan 3 dou 2 sheng for the wheat rate. The diagram follows. Next set out the rates of commutation: every 3 dan of barley counts as 2 dan of wheat, and 2 dan of wheat as 3 dan 5 dou of unhusked grain. Set these rates out in goose-wing formation with the 4 numbers, the dividends and rates for barley and wheat. For the 6 parts commuted to wheat, do not set out the barley commutation rate. Where there is a denominator, set it out.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardLine{r0.1.2}{l0.0.3}{o0}\BoardLine{r0.2.0}{l0.1.2}{o0}\BoardLine{r0.2.2}{l0.1.3}{o0}\BoardLine{r0.2.1}{l0.2.2}{o0}\BoardLine{r0.5.0}{l0.3.3}{o0}\BoardLine{r0.6.2}{l0.4.3}{o0}\BoardLine{r0.8.2}{l0.7.3}{o0}\BoardLine{r0.9.0}{l0.8.2}{o0}\BoardLine{r0.9.2}{l0.8.3}{o0}\BoardLine{r0.11.0}{l0.10.3}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&&&&&&&\BoardMark{l0.0.3}\RodInt{3}&&\BoardMark{r0.0.3}&&&&&&&&&&3&&\cr
&&&&&&\BoardMark{l0.1.2}\RodInt{2}&&\BoardMark{r0.1.2}&\BoardMark{l0.1.3}\RodInt{2}&&\BoardMark{r0.1.3}&&&&&&&2&&&2&&\cr
\BoardMark{l0.2.0}\RodInt{8192}&&\BoardMark{r0.2.0}&\BoardMark{l0.2.1}\RodInt{3}&&\BoardMark{r0.2.1}&\BoardMark{l0.2.2}\RodInt{35}&&\BoardMark{r0.2.2}&&&&8,192&&&3&&&35&&&&&\cr
&&&&&&&&&\BoardMark{l0.3.3}\RodInt{2}&&\BoardMark{r0.3.3}&&&&&&&&&&2&&\cr
&&&&&&&&&\BoardMark{l0.4.3}\RodInt{35}&&\BoardMark{r0.4.3}&&&&&&&&&&35&&\cr
\BoardMark{l0.5.0}\RodInt{2788}&&\BoardMark{r0.5.0}&&&&&&&&&&2,788&&&&&&&&&&&\cr
&&&&&&\BoardMark{l0.6.2}\RodInt{3}&&\BoardMark{r0.6.2}&&&&&&&&&&3&&&&&\cr
&&&&&&&&&\BoardMark{l0.7.3}\RodInt{3}&&\BoardMark{r0.7.3}&&&&&&&&&&3&&\cr
&&&&&&\BoardMark{l0.8.2}\RodInt{2}&&\BoardMark{r0.8.2}&\BoardMark{l0.8.3}\RodInt{2}&&\BoardMark{r0.8.3}&&&&&&&2&&&2&&\cr
\BoardMark{l0.9.0}\RodInt{111888}&&\BoardMark{r0.9.0}&&&&\BoardMark{l0.9.2}\RodInt{35}&&\BoardMark{r0.9.2}&&&&111,888&&&&&&35&&&&&\cr
&&&&&&&&&\BoardMark{l0.10.3}\RodInt{2}&&\BoardMark{r0.10.3}&&&&&&&&&&2&&\cr
\BoardMark{l0.11.0}\RodInt{167832}&&\BoardMark{r0.11.0}&&&&&&&\RodInt{35}&&&167,832&&&&&&&&&35&&\cr
}{190pt}{}}%
}{{[this edition: row 6: the calculation gives 12,288]}}
\Unit{shushu-038.9}{38.9}{官種者：先以大麥率三乗小麥率二，得六，又乗榖實八千一百九十二石，得四萬九千一百二十五石，為大麥實。乃以小麥率二乗榖率三石五斗，得七石，又乗母，得二十一石，為法。除實，得二千三百四十石五斗七升七分升之一，為官種折大麥數。仍以母三約本實八千一百九十二石，得二千七百三十石六斗六升三分升之二，為所折上得大麥榖數。次以小麥折二乗榖實一萬二千二百八十八石，得二萬四千五百七十六石，為小麥實。乃以榖率三石五斗乗母三，得十石五斗，為法。除實，得二千三百四十石五斗七升七分升之一，為官種折小麥榖。仍以母三約本實一萬二千二百八十八石，得四千九十六石，為所折上得小麥榖數。私種者：先以大麥三乗小麥率二，得六，又乗榖數一千一百一十八石八斗八升，得六千七百一十三石二斗八升，為實。乃以小麥率二乗榖率三石五斗，得七石，為法。除之，得九百五十九石四升，為私種折大麥數。次以小麥率二乗榖率一千六百七十八石三斗二升，得三千三百五十六石六斗四升，為實。以榖率三石五斗為法，除之，得九百五十九石四升，為私種榖折小麥數。}{For government seed: First multiply the wheat rate, 2, by the barley rate, 3, to get 6. Multiply the unhusked-grain dividend, 8,192 dan, by this to get 49,125 dan {\zhsmall [this edition: the calculation gives 49{,}152]} for the barley dividend. Then multiply the unhusked-grain rate, 3 dan 5 dou, by the wheat rate, 2, to get 7 dan. Multiply this by the denominator to get 21 dan for the divisor. Divide the dividend to get 2,340 dan 5 dou \(7\tfrac{1}{7}\) sheng, the amount to be paid in barley on government seed. Also divide the original dividend, 8,192 dan, by the denominator, 3, to get 2,730 dan 6 dou \(6\tfrac{2}{3}\) sheng, the amount of unhusked grain for the barley just found. Next multiply the unhusked-grain dividend, 12,288 dan, by the wheat commutation rate, 2, to get 24,576 dan for the wheat dividend. Then multiply the denominator, 3, by the unhusked-grain rate, 3 dan 5 dou, to get 10 dan 5 dou for the divisor. Divide the dividend to get 2,340 dan 5 dou \(7\tfrac{1}{7}\) sheng, the unhusked grain commuted to wheat on government seed. Also divide the original dividend, 12,288 dan, by the denominator, 3, to get 4,096 dan, the amount of unhusked grain for the wheat just found. For private seed: First multiply the wheat rate, 2, by the barley rate, 3, to get 6. Multiply the amount of unhusked grain, 1,118 dan 8 dou 8 sheng, by this to get 6,713 dan 2 dou 8 sheng for the dividend. Then multiply the unhusked-grain rate, 3 dan 5 dou, by the wheat rate, 2, to get 7 dan for the divisor. Divide to get 959 dan 4 sheng, the amount to be paid in barley on private seed. Next multiply the unhusked-grain rate, 1,678 dan 3 dou 2 sheng, by the wheat rate, 2, to get 3,356 dan 6 dou 4 sheng for the dividend. Divide by the unhusked-grain rate of 3 dan 5 dou as divisor to get 959 dan 4 sheng, the amount of wheat in commutation for unhusked grain on private seed.}
\Unit{shushu-038.10}{38.10}{次以官種四分大麥二千三百四十石五斗七升七分升之一，併私種四分大麥九百五十九石四升，得三千二百九十九石六斗一升七分升之一，為成年夏折大麥數。次以官種六分小麥二千三百四十石五斗七分七分升之一，併私種六分小麥九百五十九石四升，得三千二百九十九石六斗一升七分升之一，為成年夏折小麥數。次以官種二分正色榖一萬三千六百五十三石三斗三升三分升之一，併私種正色榖五千五百九十四石四斗，得一萬九千二百四十七石七斗三升三分升之一。合問。}{Next add the 2,340 dan 5 dou \(7\tfrac{1}{7}\) sheng of barley for the 4 parts on government seed to the 959 dan 4 sheng of barley for the 4 parts on private seed. This gives 3,299 dan 6 dou \(1\tfrac{1}{7}\) sheng, the whole year's summer payment in barley. Next add the 2,340 dan 5 dou 7 fen \(\tfrac{1}{7}\) sheng {\zhsmall [this edition: 7 sheng and \(\tfrac{1}{7}\)]} of wheat for the 6 parts on government seed to the 959 dan 4 sheng of wheat for the 6 parts on private seed. This gives 3,299 dan 6 dou \(1\tfrac{1}{7}\) sheng, the whole year's summer payment in wheat. Next add the 13,653 dan 3 dou \(3\tfrac{1}{3}\) sheng of unhusked grain itself for the 2 shares on government seed to the 5,594 dan 4 dou of unhusked grain itself on private seed. This gives 19,247 dan 7 dou \(3\tfrac{1}{3}\) sheng. This agrees with the question.}
\Problem{44}{Equal Relief on Household Taxes}
\UnitHead{shushu-038.11}{38.11}{户税均寛}{Equal Relief on Household Taxes}
\Unit{shushu-039.1}{39.1}{問：州郡寛恤，近将某縣下三等税户秋科餘欠錢米，已與蠲放，共錢一千三百五十五貫七百六文，米五千二百七十二石一斗九升。某本縣下三等物力，計三萬七千六百五十八貫五百文。今來官員陳述：本縣多有樂輸無欠之户，今䝉蠲放税尾，似反寛潤頑輸之户，於理未均。遂議将樂輸三等户，於明年兩税，與照昨來體例減免。契勘得三等無欠户物力二十二萬八百一十五貫三百二十一文。欲知每百文合減免錢米，及共減各幾何？}{Question: In granting relief, the prefectures and commanderies have lately remitted the unpaid balance in cash and rice on the autumn levy for taxpaying households in the lowest 3 grades of a certain county. The totals were 1,355 guan 706 wen in cash and 5,272 dan 1 dou 9 sheng in rice. The property assessment of the lowest 3 grades in that county came to 37,658 guan 500 wen. The officials now make this case: ``Many households in this county pay willingly and are not in arrears. Now that remission has been granted on the unpaid tax, the relief seems to go instead to households that resist paying. That is not fair.'' They therefore propose to give the households of the 3 grades that pay willingly a reduction in next year's two taxes on the same terms as before. A check of the records shows that the property assessment of the households in the 3 grades with no arrears is 220,815 guan 321 wen. One wishes to know how much cash and rice should be remitted for every 100 wen, and how much of each in all.}
\Unit{shushu-039.2}{39.2}{答曰：毎物力一百文，放錢三文六分，放米一升四合。明年兩税放免錢七千九百四十九貫三百五十一文五分五釐六毫，米三萬九百一十四石一斗四升四合九勺四抄。}{Answer: For every 100 wen of property assessment, remit 3 wen 6 fen in cash and 1 sheng 4 ge in rice. In next year's two taxes remit 7,949 guan 351 wen 5 fen 5 li 6 hao in cash and 30,914 dan 1 dou 4 sheng 4 ge 9 shao 4 chao in rice.}
\Unit{shushu-039.3}{39.3}{術曰：以《粟米》《衰分》求之。置原物力為法，除原放錢米，得毎百文物力所放錢米率。以各率乗今來物力，各得錢米，為明年兩税合放數。}{Method: Seek it by Millet and Hulled Grain and Sharing by Grades. Set out the original property assessment as the divisor. Divide the cash and rice originally remitted by it to get the rates of remission in cash and rice per 100 wen of property assessment. Multiply the present property assessment by each rate to get the amounts of cash and rice to be remitted in next year's two taxes.}
\Unit{shushu-039.4}{39.4}{草曰：以原物力三萬七千六百五十八貫五百文為法，先除原放錢一千三百五十五貫七百六文，定法百文上得一文為商，除得三文六分，為物力百文所放錢率；次除原放米五千二百七十二石一斗九升，得一升四合，為物力百文所放米率。以今三等户物力二十二萬八千一十五貫三百二十一文，徧乗所放錢米二率，得錢七千九百四十九貫三百五十一文五分五釐六毫，得米三萬九百一十四石一斗四升四合九勺四抄，為明年兩税合放數。}{Working: Take the original property assessment of 37,658 guan 500 wen as the divisor. First divide the cash originally remitted, 1,355 guan 706 wen. Set the divisor so that, for 100 wen, 1 wen is the unit of the quotient. The division gives 3 wen 6 fen, the rate of remission in cash per 100 wen of property assessment. Next divide the rice originally remitted, 5,272 dan 1 dou 9 sheng. This gives 1 sheng 4 ge, the rate of remission in rice per 100 wen of property assessment. Multiply both rates, for cash and rice, by the present property assessment of the households in the 3 grades, 228,015 guan 321 wen {\zhsmall [this edition: 220{,}815 guan, as in the question]}. This gives 7,949 guan 351 wen 5 fen 5 li 6 hao in cash and 30,914 dan 1 dou 4 sheng 4 ge 9 shao 4 chao in rice, the amounts to be remitted in next year's two taxes.}
\Problem{45}{Apportioning Rice and Unhusked Grain by Kernel Count}
\UnitHead{shushu-039.5}{39.5}{米榖粒分}{Apportioning Rice and Unhusked Grain by Kernel Count}
\Unit{shushu-039.6}{39.6}{問：開倉受約，有甲户米一千五百三十四石到廊，驗得米内夾榖，乃於様内取米一捻，數計二百五十四粒，内有榖二十八顆。凡粒米率每勺三百。今欲知米内雜榖多少，以折米數科貴，及粒各幾何？}{Question: When the granary opens to take in the contracted deliveries, household A brings 1,534 dan of rice to the gallery. Inspection shows unhusked grain mixed into the rice, so they take a pinch of rice from the sample. They count 254 kernels, of which 28 are unhusked grain. In every case the rate for rice is 300 kernels per shao. One now wishes to know how much unhusked grain is mixed into the rice, to assess its value by the amount of rice it counts for, and how many kernels there are of each.}
\Unit{shushu-039.7}{39.7}{答曰：米一千三百六十四石八斗九升七合六勺一百二十七分勺之四十八，榖一百六十九石一斗二合三勺一百二十七分勺之七十九，合折米八十四石五斗五升一合一勺一百二十七分勺之一百三；原米、折米共計四十三億四千八百三十四萬六千四百五十六粒。}{Answer: There are 1,364 dan 8 dou 9 sheng 7 ge \(6\tfrac{48}{127}\) shao of rice and 169 dan 1 dou 2 ge \(3\tfrac{79}{127}\) shao of unhusked grain. The latter counts as 84 dan 5 dou 5 sheng 1 ge \(1\tfrac{103}{127}\) shao of rice. The original rice and the rice equivalent together come to 4,348,346,456 kernels.}
\Unit{shushu-039.8}{39.8}{術曰：以《粟米》求之，《衰分》入之。置様米粒數為法，以常榖顆數減之，餘與榖為列衰，可約約之。以共米乗列衰為各實，實如法而一，各得米數、榖數。置榖數，以粟率折之，為榖所折米。次以勺率遍乗米數、折米，得粒數。}{Method: Seek it by Millet and Hulled Grain, entering it by Sharing by Grades. Set out the kernel count in the rice sample as the divisor. Subtract the count of ordinary unhusked grain {\zhsmall [this edition: the grain contained, as in the working]}. The remainder and the unhusked-grain count are the weights to be set out. Reduce if they can be reduced. Multiply the weights by the total amount of rice for the dividends. Divide each dividend by the divisor to get the amounts of rice and unhusked grain. Set out the amount of unhusked grain and commute it at the millet rate to get its rice equivalent. Next multiply both amounts, the rice itself and the rice equivalent, by the rate per shao to get the kernel count.}
\Unit{shushu-039.9}{39.9}{草曰：置一捻様粒數二百五十四為法，以帶榖二十八顆為榖衰，以減法，餘二百二十六為米衰。此二衰與法皆可約，求等得二，俱以約之：法得一百二十七，米衰得一百一十三，榖衰得一十四。以米米一千五百三十四石遍乗二衰，得一十七萬三千三百四十二石為米實，得二萬一千四百七十六石為榖實，皆如法一百二十七而一：米得一千三百六十四石八斗九升七合六勺一百二十七分勺之四十八，榖得一百六十九石一斗二合三勺一百二十七分勺之七十九。以粟率五十折之，得八十四石五斗五升一合一勺一百二十七分勺之一百三，為榖折納米數。併二米，得一千四百四十九石四斗四升八合八勺一百二十七分勺之二十四。先通分納子，一十八萬四千八十石，以勺率三百粒乗之，得五千五百二十二億四千萬粒為實，以母一百二十七除之，得四十十億四千八百三十四萬六千四百五十六粒，不盡八十八，棄之。合問。}{Working: Set out the kernel count of the pinch taken as a sample, 254, for the divisor. Take the 28 kernels of unhusked grain mixed in as the weight for unhusked grain. Subtract this from the divisor, leaving 226 as the weight for rice. The 2 weights and the divisor can all be reduced. Seek the common measure, 2, and divide them all by it. The divisor becomes 127, the weight for rice 113, and the weight for unhusked grain 14. Multiply both weights by the rice, 1,534 dan. This gives 173,342 dan as the dividend for rice and 21,476 dan as the dividend for unhusked grain. Divide both by the divisor, 127. For rice this gives 1,364 dan 8 dou 9 sheng 7 ge \(6\tfrac{48}{127}\) shao, and for unhusked grain 169 dan 1 dou 2 ge \(3\tfrac{79}{127}\) shao. Commute the latter at the millet rate of 50 to get 84 dan 5 dou 5 sheng 1 ge \(1\tfrac{103}{127}\) shao, the amount of rice payable in place of the unhusked grain. Add the 2 amounts of rice to get 1,449 dan 4 dou 4 sheng 8 ge \(8\tfrac{24}{127}\) shao. First convert into parts and add in the numerator: 184,080 dan. Multiply by the rate of 300 kernels per shao to get 552,240,000,000 kernels for the dividend. Divide by the denominator, 127, to get 40,048,346,456 kernels {\zhsmall [this edition: 4,348,346,456]}. Discard the remainder, 88. This agrees with the question.}
\UnitEnd{shushu-039.10}{39.10}{數學九章卷五下}{Mathematical Treatise in Nine Sections, Volume 5, Part 2}
\Chapter{12}{卷六上}{Volume 6, Part 1. Money and Grain (\emph{qiangu})}{Volume 6, Part 1. Money and Grain (qiangu)}{Volume 6, Part 1. Money and Grain (\emph{qiangu})}
\Unit{shushu-040.1}{40.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-040.2}{40.2}{數學九章卷六上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 6, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-040.3}{40.3}{錢榖}{Money and Grain}
\Problem{46}{Assessing Grain Purchases}
\UnitHead{shushu-040.4}{40.4}{課糴}{Assessing Grain Purchases}
\Unit{shushu-040.5}{40.5}{問：差人五路和糴，據浙西平江府石價三十五貫文，一百三十五合，至鎮江水脚錢每石九百文；安吉州石價二十九貫五百文，一百一十合，至鎮江水脚錢每石一貫二百文；江西隆興府石價二十八貫一百文，一百一十五合，至建康水脚錢每石一貫七百文；吉州石價二十五貫八百五十文，一百二十合，至建康水脚錢每石二貫九百文；湖南潭州石價二十七貫三百文，一百一十八合，至鄂州水脚錢每石一貫七百文{\zhsmall 按：草中係二貫一百文，此此訛。}。其錢並十七界官㑹，其米並用文思院斛交量紐數。欲皆以官解計石錢，相比貴賤幾何？{\zhsmall 文思院解每斗八十三合。}答曰：文思院斛石錢：安吉州二十三貫一百六十四文一十一分文之六；平江府二十二貫七十一文二十七分文之二十三；隆興府二十一貫五百七文二十三分文之一十九；潭州二十貫六百七十九文五十九分文之四十九{\zhsmall 按：三十九訛四十九。}；吉州一十九貫八百八十五文十二分文之五。}{Question: Agents are sent out on 5 routes for ``harmonious purchase.'' The figures are these: In the superior prefecture of Pingjiang in Western Zhejiang the price per dan is 35 guan, the dou holds 135 ge, and water freight to Zhenjiang costs 900 wen per dan. In Anji prefecture the price per dan is 29 guan 500 wen, the dou holds 110 ge, and water freight to Zhenjiang costs 1 guan 200 wen per dan. In the superior prefecture of Longxing in Jiangxi the price per dan is 28 guan 100 wen, the dou holds 115 ge, and water freight to Jiankang costs 1 guan 700 wen per dan. In Ji prefecture the price per dan is 25 guan 850 wen, the dou holds 120 ge, and water freight to Jiankang costs 2 guan 900 wen per dan. In Tan prefecture in Hunan the price per dan is 27 guan 300 wen, the dou holds 118 ge, and water freight to E prefecture costs 1 guan 700 wen per dan [Siku editors: The working has 2 guan 100 wen; this here is wrong]. All the cash is in government notes of the 17th issue. For all the rice, use the hu of the Wensi Institute to measure at delivery and convert the quantities. One wishes to reckon the cash per dan for all of them by the official delivery measure {\zhsmall [this edition: hu]}. How much does each cost in comparison with the others? (The Wensi Institute's delivery measure is 83 ge per dou.) Answer: The cash per dan by the hu of the Wensi Institute is 23 guan \(164\tfrac{6}{11}\) wen for Anji prefecture; 22 guan \(71\tfrac{23}{27}\) wen for the superior prefecture of Pingjiang; 21 guan \(507\tfrac{19}{23}\) wen for the superior prefecture of Longxing; 20 guan \(679\tfrac{49}{59}\) wen for Tan prefecture [Siku editors: 39 is misprinted as 49]; and 19 guan \(885\tfrac{5}{12}\) wen for Ji prefecture.}
\Unit{shushu-040.6}{40.6}{術曰：以粟米互換求之。置石價，併水脚，乗石數，又乗官斗合數為實，各如本州合數而一，各得官解石錢，以課貴賤。}{Method: Seek it by mutual exchange in Millet and Hulled Grain. Set out the price per dan, add the water freight, multiply by the number of dan, and then multiply by the number of ge in the official dou to make the dividend. Divide each by the number of ge in its own prefecture's dou. This gives the cash per dan at the official delivery measure for each, to compare which is dearer and which is cheaper.}
\Unit{shushu-040.7}{40.7}{草曰：置安吉州石價二十九貫五百文，平江石價三十五貫文，隆興石價二十八貫一百文，吉州石價二十五貫八百五十文，潭州石價二十七貫三百文，列右行。次置水脚：安吉一貫二百文，平江九百文，隆興一貫七百文，吉州二貫九百文，潭州二貫一百文，列左行，各對本州石價。以兩行數併之，得數：安吉三十貫七百文，平江三十五貫九百，隆興二十九貫八百，潭州二十九貫四百，吉州二十八貫七百五十，仍於右行。次以文思院官斗八十三合遍乗之：安吉州得二千五百四十八貫一百文，平江府得二千九百七十九貫七百文，江西隆興得二千四百七十三貫四百文，湖南潭州得二千四百四十貫二百文，江南吉州得二千三百八十六貫二百五十文，各為實於右得。}{Working: Set out the prices per dan in the right column: Anji prefecture, 29 guan 500 wen; Pingjiang, 35 guan; Longxing, 28 guan 100 wen; Ji prefecture, 25 guan 850 wen; Tan prefecture, 27 guan 300 wen. Next set out the water freight in the left column, each opposite its prefecture's price per dan: Anji, 1 guan 200 wen; Pingjiang, 900 wen; Longxing, 1 guan 700 wen; Ji prefecture, 2 guan 900 wen; Tan prefecture, 2 guan 100 wen. Add the numbers in the 2 columns and leave the results in the right column: Anji, 30 guan 700 wen; Pingjiang, 35 guan 900 wen; Longxing, 29 guan 800 wen; Tan prefecture, 29 guan 400 wen; Ji prefecture, 28 guan 750 wen. Next multiply them all by the 83 ge of the Wensi Institute's official dou. Anji prefecture gives 2,548 guan 100 wen; the superior prefecture of Pingjiang, 2,979 guan 700 wen; Longxing in Jiangxi, 2,473 guan 400 wen; Tan prefecture in Hunan, 2,440 guan 200 wen; Ji prefecture in Jiangnan, 2,386 guan 250 wen. Each gives a dividend on the right {\zhsmall [this edition: column]}.}
\Unit{shushu-040.8}{40.8}{次列安吉斗一百一十合，平江斗一百三十五合，隆興斗一百一十五合，潭州斗一百一十八合，吉州斗一百二十合，於左行為法，以對除右行之實：安吉得二十三貫一百六十四文一十一分之六，平江得二十三貫七十一文二十七分文之二十三，除興得二十一貫五百七文二十三分文之一十九，潭州得二十貫六百七十九文五十九文分之四十九{\zhsmall 按：三十九訛四十九。}，吉州得一十九貫八百八十五文一十二分文之五。相課石價，其安吉州最貴，平江次之，隆興又次之，潭州又次之，吉州最賤。}{Next set out in the left column, as divisors, the dou of Anji, 110 ge; of Pingjiang, 135 ge; of Longxing, 115 ge; of Tan prefecture, 118 ge; and of Ji prefecture, 120 ge. Divide each dividend in the right column by the divisor opposite it. Anji comes to 23 guan \(164\tfrac{6}{11}\) wen; Pingjiang to 23 guan \(71\tfrac{23}{27}\) wen {\zhsmall [this edition: 22 guan]}; Chuxing {\zhsmall [this edition: Longxing]} to 21 guan \(507\tfrac{19}{23}\) wen; Tan prefecture to 20 guan \(679\tfrac{49}{59}\) wen [Siku editors: 39 is misprinted as 49]; Ji prefecture to 19 guan \(885\tfrac{5}{12}\) wen. On comparing the prices per dan, Anji prefecture is dearest, then Pingjiang, then Longxing, then Tan prefecture, and Ji prefecture is cheapest.}
\Problem{47}{Commuting Remittances to Lighten the Load}
\UnitHead{shushu-040.9}{40.9}{折解輕齎}{Commuting Remittances to Lighten the Load}
\Unit{shushu-040.10}{40.10}{問：有甲、乙、丙、丁四郡，各合起上供銀絹。甲郡銀三千二百兩，每兩二貫二百文足；絹六萬四千匹，每匹二貫文足；去京一千里，每擔一里傭錢六文足；其時舊㑹每貫五十四文足。乙郡銀二千七百兩，每兩二貫三百文足；絹四萬九千二百匹，每匹二貫四百二十文足；云京九百八十里，每擔一里傭錢四文二分足；舊㑹價五十九文足。丙郡銀四千兩，每兩新㑹九貫三百文；絹七萬三千六百匹，每匹新㑹一十貫三百文；去京二千里，每擔一里傭錢八十文舊㑹。丁郡銀二千六百兩，每兩五十一貫文舊㑹；絹三萬二千三十五匹，每匹五十八貫文舊㑹；去京一千五百里，每擔一里傭錢一百文舊㑹。諸郡銀每五百兩、絹每六十匹、新㑹每五千貫為擔。欲並折新㑹，均作三限起解，求各郡每限及本色原理、折解實用、寛餘傭錢，各新㑹幾何？}{Question: There are 4 commanderies, A, B, C, and D, each due to send silver and silk as supplies for the court. Commandery A has 3,200 liang of silver, at 2 guan 200 wen in full cash per liang, and 64,000 pi of silk, at 2 guan in full cash per pi. It is 1,000 li from the capital. For each load carried 1 li the charge is 6 wen in full cash. At the time every guan in old notes is worth 54 wen in full cash. Commandery B has 2,700 liang of silver, at 2 guan 300 wen in full cash per liang, and 49,200 pi of silk, at 2 guan 420 wen in full cash per pi. The capital is said to be 980 li away {\zhsmall [this edition: distant from]}. For each load carried 1 li the charge is 4 wen 2 fen in full cash. The price of old notes is 59 wen in full cash. Commandery C has 4,000 liang of silver, at 9 guan 300 wen in new notes per liang, and 73,600 pi of silk, at 10 guan 300 wen in new notes per pi. It is 2,000 li from the capital. For each load carried 1 li the charge is 80 wen in old notes. Commandery D has 2,600 liang of silver, at 51 guan in old notes per liang, and 32,035 pi of silk, at 58 guan in old notes per pi. It is 1,500 li from the capital. For each load carried 1 li the charge is 100 wen in old notes. In all the commanderies, every 500 liang of silver, every 60 pi of silk, and every 5,000 guan in new notes count as a load. One wishes to commute all the remittances into new notes and send them off in 3 equal installments. For each commandery, how much in new notes is each installment, and how much is the carrying charge originally reckoned for the goods themselves, the actual expense for the commuted remittance, and the saving in carrying charges?}
\Unit{shushu-040.11}{40.11}{按：此題貫數分三項：其一足數，每千文為一貫；其一舊㑹數，如甲以五十四文為一貫，乙以五十九文為一貫是也；其一新㑹數，為舊㑹數之五倍，如甲以二百七十文為一貫，乙以二百九十五文為一貫是也。四郡或言足數，或言舊㑹數、新㑹數，並折新㑹數。傭錢原以銀五百兩或絹六十匹各為一擔，今皆折新㑹數，以五千貫為一擔，故有寛餘錢數。題語多未詳，而併為一擔句尤混，略為分析，而術草之意大概可見矣。}{[Siku editors: In this problem guan are reckoned in 3 ways. One is in full cash: every 1,000 wen make 1 guan. One is in old notes: for example, for A 54 wen make 1 guan, and for B 59 wen make 1 guan. One is in new notes, at 5 times the rate for old notes: for example, for A 270 wen make 1 guan, and for B 295 wen make 1 guan. The 4 commanderies give some amounts in full cash, some in old notes, and some in new notes. All are converted to new notes. The carrying charges were originally reckoned with 500 liang of silver or 60 pi of silk each making 1 load. Now all is converted to new notes, with 5,000 guan making 1 load, so there is a saving in cash. Much of the wording of the question is unclear, and the line about making 1 load together is especially muddled. Sort it out a little, and one can see roughly what the method and the working mean.]}
\Unit{shushu-040.12}{40.12}{答曰：甲郡合解五十萬一百四十八貫一百四十八文；初限一十六萬六千七百一十六貫四十九文，次限一十六萬六千七百一十六貫四十九文，未限一十六萬六千七百一十六貫五十文；傭錢原理二萬三千八百四十五貫九百二十五文二十七分文之二十五，實用二千二百二十二貫八百七十七文二十七分文之二十一，寛餘二萬一千六百二十三貫四十八文二十七分文之四。}{Answer: Commandery A is to remit 500,148 guan 148 wen: 166,716 guan 49 wen in the first installment, 166,716 guan 49 wen in the next, and 166,716 guan 50 wen in the installment not yet due {\zhsmall [this edition: last (\emph{mo})]}. The carrying charge originally reckoned is 23,845 guan \(925\tfrac{25}{27}\) wen; the actual expense is 2,222 guan \(877\tfrac{21}{27}\) wen, leaving a saving of 21,623 guan \(48\tfrac{4}{27}\) wen.}
\Unit{shushu-040.13}{40.13}{乙郡合解四十二萬四千六百五十七貫六百二十七文；初限一十四萬一千五百五十二貫五百四十二文，初限一十四萬一千五百五十二貫五百四十二文，末限一十四萬一千五百五十二貫五百四十三文；傭錢原理一萬一千五百一十六貫四百二十八文五十九分文之二十八，實用一千一百八十五貫一十文二百九十五分文之五，寛餘一萬三百三十一貫四百一十八文五十九分文之二十七{\zhsmall 按：實用分子五十訛為五，寛餘分子一十八訛為二十七。}。}{Commandery B is to remit 424,657 guan 627 wen: 141,552 guan 542 wen in the first installment, 141,552 guan 542 wen in the first installment {\zhsmall [this edition: second]}, and 141,552 guan 543 wen in the last. The carrying charge originally reckoned is 11,516 guan \(428\tfrac{28}{59}\) wen; the actual expense is 1,185 guan \(10\tfrac{5}{295}\) wen, leaving a saving of 10,331 guan \(418\tfrac{27}{59}\) wen [Siku editors: In the actual expense, the numerator 50 is misprinted as 5; in the saving, the numerator 18 is misprinted as 27].}
\Unit{shushu-040.14}{40.14}{丙郡合解七十九萬五千二百八十貫文；初限二十六萬五千九十三貫三百三十三文，次限二十六萬五千九十三貫三百三十三文，末限二十六萬五千九十三貫三百三十四文；傭錢原理三萬九千五百九貫三百三十三文三分文之一，實用五千八十九貫七百九十二文，寛餘三萬四千四百一十九貫五百四十一文三分文之一。}{Commandery C is to remit 795,280 guan: 265,093 guan 333 wen in the first installment, 265,093 guan 333 wen in the next, and 265,093 guan 334 wen in the last. The carrying charge originally reckoned is 39,509 guan \(333\tfrac{1}{3}\) wen; the actual expense is 5,089 guan 792 wen, leaving a saving of 34,419 guan \(541\tfrac{1}{3}\) wen.}
\Unit{shushu-040.15}{40.15}{丁郡合解三十九萬八千一百二十六貫文；初限一十三萬二千七百八貫六百六十六文，次限一十三萬二千七百八貫六百六十六文，末限一十三萬二千七百八貫六百六十八文；傭錢原理一萬四千一百七十三貫五百文，實用二千三百八十八貫七百五十六文，寛餘一萬一千七百八十四貫七百四十四文{\zhsmall 按：傭錢原理六千訛為四千，寛餘三千訛為一千。}。}{Commandery D is to remit 398,126 guan: 132,708 guan 666 wen in the first installment, 132,708 guan 666 wen in the next, and 132,708 guan 668 wen in the last. The carrying charge originally reckoned is 14,173 guan 500 wen; the actual expense is 2,388 guan 756 wen, leaving a saving of 11,784 guan 744 wen [Siku editors: In the carrying charge originally reckoned, 6,000 is misprinted as 4,000; in the saving, 3,000 is misprinted as 1,000].}
\Unit{shushu-040.16}{40.16}{術曰：以均輸求之。置各郡銀絹，乗各價，併之，歸足，原展足為舊㑹；次以五約舊㑹為新㑹，各得合解錢；以限數除之，得每限錢，不盡，併歸末限。次置里數，乗每里傭價為率；以率乗原銀及原絹，各為傭實；以每擔銀絹率各為法，實如法而一，不滿者亦為擔，併之為原理傭錢。次以率乗合觧錢為實，乃以錢物毎擔率為法，實如法而一，各得實用傭錢；以減原理傭錢，餘為寛餘傭錢，合問。}{Method: Seek it by Fair Transport. Set out the silver and silk of each commandery, multiply each by its price, and add the values. Bring the sums to full cash and expand the original full-cash amounts into old notes. Then divide the old notes by 5 to make new notes, giving the cash to be remitted in each case. Divide by the number of installments to get the cash for each installment, adding any remainder to the last. Next set out the distance in li and multiply it by the carrying charge per li to make the rate. Multiply the original quantities of silver and silk by this rate, each for a dividend for the carrying charge. Use the rates of silver and silk per load as the divisors, each for its own kind. Divide each dividend by its divisor, counting even what falls short of a load toward the loads. Add the results for the carrying charge originally reckoned. Next multiply the cash to be remitted by the rate to make the dividend. Use the rate for each load of cash and goods as the divisor and divide the dividend by the divisor. This gives the actual carrying charge for each. Subtract it from the carrying charge originally reckoned. The remainder is the saving in carrying charges. This agrees with the question.}
\UnitHead{shushu-040.17}{40.17}{數圖}{Number Diagram}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3200}&&\kern4pt\BoardZh{甲郡銀兩}&3,200&&\kern4pt\BoardEn{commandery A, silver in liang}\cr
\RodInt{2200}&&\kern4pt\BoardZh{銀價足}&2,200&&\kern4pt\BoardEn{price of the silver, full cash}\cr
\RodInt{64000}&&\kern4pt\BoardZh{絹匹}&64,000&&\kern4pt\BoardEn{silk in pi}\cr
\RodInt{2000}&&\kern4pt\BoardZh{絹價足匹}&2,000&&\kern4pt\BoardEn{price of a pi of silk, full cash}\cr
\RodInt{1000}&&\kern4pt\BoardZh{里}&1,000&&\kern4pt\BoardEn{li}\cr
\RodInt{6}&&\kern4pt\BoardZh{傭錢足}&6&&\kern4pt\BoardEn{carrying charges, full cash}\cr
\RodInt{54}&&\kern4pt\BoardZh{舊㑹陌}&54&&\kern4pt\BoardEn{value of the old notes}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2700}&&\kern4pt\BoardZh{乙郡銀兩}&2,700&&\kern4pt\BoardEn{commandery B, silver in liang}\cr
\RodInt{2300}&&\kern4pt\BoardZh{銀價足文}&2,300&&\kern4pt\BoardEn{price of the silver, wen in full cash}\cr
\RodInt{49200}&&\kern4pt\BoardZh{絹匹}&49,200&&\kern4pt\BoardEn{silk in pi}\cr
\RodInt{2420}&&\kern4pt\BoardZh{絹價足文}&2,420&&\kern4pt\BoardEn{price of the silk, wen in full cash}\cr
\RodInt{980}&&\kern4pt\BoardZh{里}&980&&\kern4pt\BoardEn{li}\cr
\RodInt{42}&&\kern4pt\BoardZh{傭錢舊㑹}&42&&\kern4pt\BoardEn{carrying charges, old notes}\cr
\RodInt{54}&&\kern4pt\BoardZh{舊㑹陌}&54&&\kern4pt\BoardEn{value of the old notes}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4000}&&\kern4pt\BoardZh{丙郡銀兩}&4,000&&\kern4pt\BoardEn{commandery C, silver in liang}\cr
\RodInt{4300}&&\kern4pt\BoardZh{銀價新㑹文}&4,300&&\kern4pt\BoardEn{price of the silver, wen in new notes}\cr
\RodInt{73600}&&\kern4pt\BoardZh{絹匹}&73,600&&\kern4pt\BoardEn{silk in pi}\cr
\RodInt{10300}&&\kern4pt\BoardZh{絹價新㑹文}&10,300&&\kern4pt\BoardEn{price of the silk, wen in new notes}\cr
\RodInt{2000}&&\kern4pt\BoardZh{里}&2,000&&\kern4pt\BoardEn{li}\cr
\RodInt{80}&&\kern4pt\BoardZh{傭錢舊㑹}&80&&\kern4pt\BoardEn{carrying charges, old notes}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2600}&&\kern4pt\BoardZh{丁郡銀兩}&2,600&&\kern4pt\BoardEn{commandery D, silver in liang}\cr
\RodInt{51035}&&\kern4pt\BoardZh{銀價舊㑹文}&51,035&&\kern4pt\BoardEn{price of the silver, wen in old notes}\cr
\RodInt{32035}&&\kern4pt\BoardZh{絹匹}&32,035&&\kern4pt\BoardEn{silk in pi}\cr
\RodInt{58000}&&\kern4pt\BoardZh{絹價舊㑹文}&58,000&&\kern4pt\BoardEn{price of the silk, wen in old notes}\cr
\RodInt{1500}&&\kern4pt\BoardZh{里}&1,500&&\kern4pt\BoardEn{li}\cr
\RodInt{100}&&\kern4pt\BoardZh{傭錢舊㑹}&100&&\kern4pt\BoardEn{carrying charges, old notes}\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 7: the question has 59; frame 3, row 2: 9,300; frame 4, row 2: 51,000; in frame 2, 傭錢舊㑹 is a slip for 傭錢足]}}
\Unit{shushu-041.1}{41.1}{草曰：置各郡銀絹，乗各價。甲郡銀三千二百兩，乙郡銀二千七百兩，郡銀四千兩，丁郡銀二千六百兩貫，於右行；甲郡銀兩價二貫二百足，乙郡銀兩價二貫三百足，丙郡銀兩價九貫三百新㑹，丁郡銀兩價五十一貫舊㑹，於左行，對乗之：甲得七千四十貫足，乙得六千二百一十貫足，丙得三萬七千二百貫新㑹，丁得十三萬二千六百貫舊㑹。又列置各郡絹：甲六萬四千匹，乙四萬九千二百匹，丙七萬三千六百匹，丁三萬二千三十五匹，於右行；各郡絹匹價：甲二貫足，乙二貫四百二十足，丙新㑹十貫三百，丁五十八貫舊㑹，於左行，亦對乗之：甲得一十二萬八千貫足，乙得一十一萬九千六十四貫足，丙得七十五萬八千八十貫新㑹，丁得一百八十五萬八千三十貫舊㑹。}{Working: Set out the silver and silk of each commandery and multiply each by its price. In the right column set out the silver: commandery A, 3,200 liang; commandery B, 2,700 liang; commandery {\zhsmall [this edition: commandery C]}, 4,000 liang; commandery D, 2,600 liang guan {\zhsmall [this edition: guan is one word too many]}. Put the prices per liang of silver in the left column: commandery A, 2 guan 200 wen in full cash; commandery B, 2 guan 300 wen in full cash; commandery C, 9 guan 300 wen in new notes; commandery D, 51 guan in old notes. Multiply each amount by the price opposite it. A gives 7,040 guan in full cash; B, 6,210 guan in full cash; C, 37,200 guan in new notes; D, 132,600 guan in old notes. Now set out the silk of each commandery in the right column: A, 64,000 pi; B, 49,200 pi; C, 73,600 pi; D, 32,035 pi. Put the prices per pi of silk for each commandery in the left column: A, 2 guan in full cash; B, 2 guan 420 wen in full cash; C, 10 guan 300 wen in new notes; D, 58 guan in old notes. Again multiply each amount by the price opposite it. A gives 128,000 guan in full cash; B, 119,064 guan in full cash; C, 758,080 guan in new notes; D, 1,858,030 guan in old notes.}
\Unit{shushu-041.2}{41.2}{乃併各郡銀絹價：甲共一十三萬五千四十貫足，乙共一十二萬五千二百七十四貫足，丙共七十九萬五千二百八十貫新㑹，丁共一百九十九萬六百三十貫舊㑹。甲以舊㑹價五十四文展足錢，得二百五十萬七百四十貫七百四十文；乙以舊㑹價五十九文展足錢，得二百一十二萬三千二百八十八貫一百三十六文；丙係新㑹；丁係舊㑹。今甲、乙、丁俱以五除之，皆為新㑹：甲得五十萬一百四十八貫一百四十八文，乙得四十二萬四千六百五十七貫六百二十七文，丙得七十九萬五千二百八十貫文，丁得三十九萬八千一百二十六貫，各為合解錢。}{Now add the values of the silver and silk for each commandery. A totals 135,040 guan in full cash; B, 125,274 guan in full cash; C, 795,280 guan in new notes; D, 1,990,630 guan in old notes. For A, expand the full cash at the old-note price of 54 wen to get 2,500,740 guan 740 wen. For B, expand the full cash at the old-note price of 59 wen to get 2,123,288 guan 136 wen. C is already in new notes; D is in old notes. Now divide A, B, and D all by 5 to put them in new notes. A gives 500,148 guan 148 wen; B, 424,657 guan 627 wen; C, 795,280 guan; D, 398,126 guan. These are the amounts of cash each is to remit.}
\Unit{shushu-041.3}{41.3}{以限數三除之：甲得一十六萬六千七百一十六貫四十九文，為初限、次限數，不盡一文，増入次限數内，共得一十六萬六千七百一十六貫五十文，為末限數；乙得一十四萬一千五百五十二貫五百四十二文，為初限、次限數，不盡一文，増入，得一十四萬一千五百五十二貫五百四十三文，為末限數；丙得二十六萬五千九十三貫三百三十三文，為初限、次限數，不盡一文，増入，得二十六萬五千九十三貫三百三十四文，為末限數；丁舊一十三萬二千七百八貫六百六十六文，為初限、次限數，不盡二文，増入，得一十三萬二千七百八貫六百六十八文，為末限數。}{Divide by 3, the number of installments. For A this gives 166,716 guan 49 wen as the amount of the first and second installments, with a remainder of 1 wen. Add it to the amount of the second installment, giving 166,716 guan 50 wen in all for the final installment. For B this gives 141,552 guan 542 wen as the amount of the first and second installments, with a remainder of 1 wen. Add it in, giving 141,552 guan 543 wen for the final installment. For C this gives 265,093 guan 333 wen as the amount of the first and second installments, with a remainder of 1 wen. Add it in, giving 265,093 guan 334 wen for the final installment. For D, in old notes, {\zhsmall [this edition: D obtains]} there are 132,708 guan 666 wen for the first and second installments, with a remainder of 2 wen. Add it in, giving 132,708 guan 668 wen for the final installment.}
\Unit{shushu-041.4}{41.4}{各以里數乗傭錢，各為率。置甲郡一千里，乙郡九百八十里，丙郡二千里，丁郡一千五百里，於右行；次置甲郡傭錢六文足，乙郡傭錢四文二分足，丙郡傭錢八十文舊㑹，丁郡傭錢一百舊㑹，於左行，與右行對乗之：甲得率六置足，乙得率四貫一百一十六足，丙得率一百六十貫舊，丁得率一百五十貫舊，於右行。}{Multiply each distance in li by its carrying charge to get its rate. Set out 1,000 li for commandery A, 980 li for commandery B, 2,000 li for commandery C, and 1,500 li for commandery D in the right column. Next set out the carrying charges in the left column: 6 wen in full cash for commandery A, 4 wen 2 fen in full cash for commandery B, 80 wen in old notes for commandery C, and 100 in old notes for commandery D. Multiply them by the corresponding entries in the right column. A gives a rate of 6, set out {\zhsmall [this edition: guan]} in full cash; B gives a rate of 4 guan 116 wen in full cash; C gives a rate of 160 guan in old notes; D gives a rate of 150 guan in old notes. Put them in the right column.}
\Unit{shushu-041.5}{41.5}{以率乗原銀數，各為傭實。次置甲原銀三千二百兩，乙銀二千七百，丙銀四千，丁銀二千六百兩，於左行，與右行對乗之：甲得一萬九千二百貫，乙得一萬一千一百一十三貫二百文，丙得六十四萬貫舊，丁得三十九萬貫舊，皆銀傭，置於右行。次置甲、乙、丙、丁每擔率銀五百兩為法，遍除左行：甲得三十八貫四百足，乙得二十二貫二百二十六文四分足，丙得一千二百八十貫舊，丁得七百八十貫舊，為各郡銀傭錢，列實寄别行。}{Multiply the original amounts of silver by their rates, each giving a dividend for the carrying charge. Next set out A's original 3,200 liang of silver, B's 2,700, C's 4,000, and D's 2,600 liang in the left column and multiply them by the corresponding entries in the right column. A gives 19,200 guan; B gives 11,113 guan 200 wen; C gives 640,000 guan in old notes; D gives 390,000 guan in old notes. These are all for the carrying charge on silver. Set them out in the right column. Next set out the rate for A, B, C, and D, 500 liang of silver per load, as the divisor, and divide every entry in the left column {\zhsmall [this edition: right]} by it. A gives 38 guan 400 wen in full cash; B gives 22 guan 226 wen 4 fen in full cash; C gives 1,280 guan in old notes; D gives 780 guan in old notes. These are the carrying charges on silver for the commanderies. Set out the dividends in a separate column and hold them in reserve.}
\Unit{shushu-041.6}{41.6}{次置甲原絹六萬四千匹，乙絹四萬九千二百匹，丙絹七萬三千六百匹，丁絹三萬二千三十五匹，為左行，與右行各率對乗之：甲得三十八萬四千貫足，乙得二十萬二千五百七貫二百足，丙得一千一百七十七萬六千貫舊，丁得四百八十萬五千二百五十貫，各為絹傭實。次以四郡每擔絹率六十匹為法除之：甲得六千四百貫足，乙得三千三百七十五貫一百二十足，丙得一十九萬六千二百六十六貫六百六十六文三分文之二舊，丁得八萬八十七貫五百舊，為各郡絹傭錢。併入寄别行：甲得六千四百三十八貫四百足，乙得三千三百九十七貫三百四十六文四分足，丙得一十九萬七千五百四十六貫六百六十六文三分文之二舊，丁得八萬八百六十七貫五百舊，列右行。}{Next set out A's original 64,000 pi of silk, B's 49,200 pi, C's 73,600 pi, and D's 32,035 pi in the left column, and multiply each by the corresponding rate in the right column. A gives 384,000 guan in full cash; B gives 202,507 guan 200 wen in full cash; C gives 11,776,000 guan in old notes; D gives 4,805,250 guan. Each is a dividend for the carrying charge on silk. Next divide by the rate of 60 pi of silk per load for the four commanderies, taking it as the divisor. A gives 6,400 guan in full cash; B gives 3,375 guan 120 wen in full cash; C gives 196,266 guan \(666\tfrac{2}{3}\) wen in old notes; D gives 80,087 guan 500 wen in old notes. These are the carrying charges on silk for the commanderies. Add them into the separate column held in reserve. A gives 6,438 guan 400 wen in full cash; B gives 3,397 guan 346 wen 4 fen in full cash; C gives 197,546 guan \(666\tfrac{2}{3}\) wen in old notes; D gives 80,867 guan 500 wen in old notes. Set them out in the right column.}
\Unit{shushu-041.7}{41.7}{其甲舊㑹價五十四文，五因之，得二百七十文足；乙舊㑹價五十九文，亦五因之，得二百九十五文；丙以五；丁亦以五：於左行。以對約右行，皆為新㑹：甲得二萬三千八百四十五貫九百二十五文二十七分文之二十五，乙得一萬一千五百一十六貫四百二十八文五十九分文之二十八，丙得三萬九千五百九貫三百三十三文三分文之一，丁得一萬六千一百七十三貫五百文，並新㑹，係四郡原傭價錢。}{For A multiply the value of old notes, 54 wen, by 5 to get 270 wen in full cash; for B likewise multiply the value of old notes, 59 wen, by 5 to get 295 wen. For C use 5, and for D use 5 as well. Put these in the left column. Divide each entry in the right column by the one opposite it, and all are in new notes. A gives 23,845 guan \(925\tfrac{25}{27}\) wen; B gives 11,516 guan \(428\tfrac{28}{59}\) wen; C gives 39,509 guan \(333\tfrac{1}{3}\) wen; D gives 16,173 guan 500 wen. These are all in new notes and are the original carrying charges for the four commanderies.}
\Unit{shushu-041.8}{41.8}{次以原四郡率對乗四郡合解新㑹，各為實：其甲率六貫足，乗甲合解錢五十萬一百四十八貫一百四十八文，得三十億八十八萬八千八百八十貫；其乙率四貫一百一十六足，乗乙合解錢四十二萬四千六百五十七貫六百二十七文，得一十七億四千七百八十九萬七百九十二貫七百三十二文足；其丙率一百六十貫舊，乗丙合解錢七十九萬五千二百八十貫，得一千二百七十二億四千四百八十萬貫舊；其丁率一百五十貫舊，乗丁合解錢三十九萬八千一百二十六貫，得五百九十七億一千八百九十萬貫舊：各為實。}{Next multiply the amounts due for remittance in new notes for the four commanderies by their corresponding original rates, making a dividend for each. A's rate is 6 guan in full cash; multiply A's cash due for remittance, 500,148 guan 148 wen, by it to get 3,000,888,880 guan {\zhsmall [this edition: 3{,}000{,}888{,}888]}. B's rate is 4 guan 116 wen in full cash; multiply B's cash due for remittance, 424,657 guan 627 wen, by it to get 1,747,890,792 guan 732 wen in full cash. C's rate is 160 guan in old notes; multiply C's cash due for remittance, 795,280 guan, by it to get 127,244,800,000 guan in old notes. D's rate is 150 guan in old notes; multiply D's cash due for remittance, 398,126 guan, by it to get 59,718,900,000 guan in old notes. Each is a dividend.}
\Unit{shushu-041.9}{41.9}{乃以每擔率五千貫為法而一：甲得六百貫一百七十七文足，不盡三千八百八十貫文；乙得三百四十九貫五百七十八文足，不盡七百九十二貫七百三十二文；丙得二萬五千四百四十八貫九百六十文舊㑹；丁得一萬一千九百四十三貫七百八十文舊㑹：為各郡實用。}{Then divide by the divisor, the rate of 5,000 guan per load. A gives 600 guan 177 wen in full cash, with a remainder of 3,880 guan {\zhsmall [this edition: 3{,}888 guan]} of cash; B gives 349 guan 578 wen in full cash, with a remainder of 792 guan 732 wen; C gives 25,448 guan 960 wen in old notes; D gives 11,943 guan 780 wen in old notes. These are the actual expenses for the commanderies.}
\Unit{shushu-041.10}{41.10}{甲以二百七十文約，乙以二百九十五文約，丙、丁皆五約，為新㑹：甲二千二百二十二貫八百七十七文，不盡二百一十文；乙一千一百八十五貫一十文，不盡五百；丙五千八十九貫七百九十二文；丁二千三百八十八貫七百五十六文。各減原理：甲餘二萬一千六百二十三貫四十八文，乙餘一萬三百三十一貫四百一十八文，丙餘三萬四千四百一十九貫五百四十一文，丁餘一萬一{\zhsmall 按二訛一}千七百八十四貫七百四十四文。合問。}{Divide A by 270 wen and B by 295 wen, and divide C and D both by 5, to put them in new notes. A gives 2,222 guan 877 wen, with a remainder of 210 wen; B gives 1,185 guan 10 wen, with a remainder of 500 {\zhsmall [this edition: 50]}; C gives 5,089 guan 792 wen; D gives 2,388 guan 756 wen. Subtract each from the original reckoning. For A there remain 21,623 guan 48 wen; for B, 10,331 guan 418 wen; for C, 34,419 guan 541 wen; for D, 11 [Siku editors: 2 {\zhsmall [this edition: 3: 13{,}784 guan 744 wen]} is misprinted as 1],784 guan 744 wen. This agrees with the question.}
\UnitTag{shushu-041.11}{41.11}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2200}&&&\RodInt{3200}&&&2,200&&&3,200&&\cr
\RodInt{2300}&&&\RodInt{2700}&&&2,300&&&2,700&&\cr
\RodInt{9300}&&&\RodInt{4000}&&&9,300&&&4,000&&\cr
\RodInt{51000}&&&\RodInt{2600}&&&51,000&&&2,600&&\cr
}{190pt}{{\color{black!70}兩行對乗。}\par Multiply the two columns, entry by entry.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7040000}&&&7,040,000&&\cr
\RodInt{6210000}&&&6,210,000&&\cr
\RodInt{37200000}&&&37,200,000&&\cr
\RodInt{132600000}&&&132,600,000&&\cr
}{150pt}{{\color{black!70}得四郡銀價，為寄行。}\par This gives the price of the silver of the 4 commanderies, the column held in reserve.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2000}&&&\RodInt{64000}&&&2,000&&&64,000&&\cr
\RodInt{2420}&&&\RodInt{49200}&&&2,420&&&49,200&&\cr
\RodInt{10300}&&&\RodInt{73600}&&&10,300&&&73,600&&\cr
\RodInt{58000}&&&\RodInt{32035}&&&58,000&&&32,035&&\cr
}{190pt}{{\color{black!70}兩行亦對乗。}\par Again multiply the two columns, entry by entry.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{128000000}&&&128,000,000&&\cr
\RodInt{119064000}&&&119,064,000&&\cr
\RodInt{758080000}&&&758,080,000&&\cr
\RodInt{1858030000}&&&1,858,030,000&&\cr
}{150pt}{{\color{black!70}得四郡絹價，併前寄行。}\par This gives the price of the silk of the 4 commanderies. Add it into the column held in reserve before.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{128000000}&&&\RodInt{7040000}&&&128,000,000&&&7,040,000&&\cr
\RodInt{119064000}&&&\RodInt{6210000}&&&119,064,000&&&6,210,000&&\cr
\RodInt{758080000}&&&\RodInt{37200000}&&&758,080,000&&&37,200,000&&\cr
\RodInt{1858030000}&&&\RodInt{132600000}&&&1,858,030,000&&&132,600,000&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{135040000}&&&135,040,000&&\cr
\RodInt{54}&&&54&&\cr
\RodInt{125274000}&&&125,274,000&&\cr
\RodInt{59}&&&59&&\cr
\RodInt{795280000}&&&795,280,000&&\cr
\RodInt{1840630000}&&&1,840,630,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2500740740}&&&2,500,740,740&&\cr
\RodInt{2123288136}&&&2,123,288,136&&\cr
\RodInt{795280000}&&&795,280,000&&\cr
\RodInt{1990630000}&&&1,990,630,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{500148148}&&&500,148,148&&\cr
\RodInt{424657627}&&&424,657,627&&\cr
\RodInt{795280000}&&&795,280,000&&\cr
\RodInt{398126000}&&&398,126,000&&\cr
}{150pt}{{\color{black!70}四郡合解新㑹，各以三限約之。}\par What each of the 4 commanderies is to remit in new notes. Divide each by the 3 installments.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{166716049}&&&166,716,049&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{141552542}&&&141,552,542&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{265093333}&&&265,093,333&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{132708666}&&&132,708,666&&\cr
\RodInt{2}&&&2&&\cr
}{150pt}{{\color{black!70}得三限錢。}\par This gives the money for the 3 installments.}}%
}{{[this edition: frame 6, row 6: the calculation gives 1,990,630,000]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&&\RodInt{1000}&&&6&&&1,000&&\cr
\RodInt{42}&&&\RodInt{980}&&&42&&&980&&\cr
\RodInt{80}&&&\RodInt{2000}&&&80&&&2,000&&\cr
\RodInt{100}&&&\RodInt{1500}&&&100&&&1,500&&\cr
}{190pt}{{\color{black!70}兩行對乗。}\par Multiply the two columns, entry by entry.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3200}&&&\RodInt{6000}&&&3,200&&&6,000&&\cr
\RodInt{2700}&&&\RodInt{4116}&&&2,700&&&4,116&&\cr
\RodInt{4000}&&&\RodInt{160000}&&&4,000&&&160,000&&\cr
\RodInt{2600}&&&\RodInt{150000}&&&2,600&&&150,000&&\cr
}{190pt}{{\color{black!70}兩行對乗。}\par Multiply the two columns, entry by entry.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19200000}&&&19,200,000&&\cr
\RodInt{11113200}&&&11,113,200&&\cr
\RodInt{64000000}&&&64,000,000&&\cr
\RodInt{390000000}&&&390,000,000&&\cr
\RodInt{500}&&\kern4pt\BoardZh{銀兩}&500&&\kern4pt\BoardEn{liang of silver}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{38400}&&&38,400&&\cr
\RodInt{222264}&&&222,264&&\cr
\RodInt{1280000}&&&1,280,000&&\cr
\RodInt{780000}&&&780,000&&\cr
}{150pt}{{\color{black!70}銀傭錢，寄别行。}\par The carrying charges on silver, held in a separate column.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{64000}&&&\RodInt{6000}&&&64,000&&&6,000&&\cr
\RodInt{49200}&&&\RodInt{4116}&&&49,200&&&4,116&&\cr
\RodInt{73600}&&&\RodInt{160000}&&&73,600&&&160,000&&\cr
\RodInt{32035}&&&\RodInt{150000}&&&32,035&&&150,000&&\cr
}{190pt}{{\color{black!70}兩行對乗。}\par Multiply the two columns, entry by entry.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{384000000}&&&384,000,000&&\cr
\RodInt{222507200}&&&222,507,200&&\cr
\RodInt{11776000000}&&&11,776,000,000&&\cr
\RodInt{3805250000}&&&3,805,250,000&&\cr
\RodInt{60}&&&60&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip19.6pt\hfil#&#\hfil&#\hfil\hskip19.6pt&\hskip14pt\hskip14.4pt\hfil#&#\hfil&#\hfil\hskip14.4pt}{\RodInt{38400}&&&\RodInt{6400000}&&&38,400&&&6,400,000&&\cr
\RodInt{222264}&&&\RodInt{3375120}&&&222,264&&&3,375,120&&\cr
\RodInt{1280000}&&&\RodInt{196266666}&&&1,280,000&&&196,266,666&&\cr
&&&\RodInt{2}&&&&&&2&&\cr
&&&\RodInt{3}&&&&&&3&&\cr
\RodInt{780000}&&&\RodInt{80087500}&&&780,000&&&80,087,500&&\cr
\multispan3\BoardStrut\hfil\BoardZh{銀傭錢}\hfil&\multispan3\kern14pt\hfil\BoardZh{絹傭錢}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{carrying charges on silver}\hfil&\multispan3\kern14pt\hfil\BoardEn{carrying charges on silk}\hfil\cr
}{190pt}{{\color{black!70}兩行併之。}\par Add the two columns.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip13.8pt\hfil#&#\hfil&#\hfil\hskip13.8pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{270}&&&\RodInt{6438400}&&&270&&&6,438,400&&\cr
\RodInt{295}&&&\RodInt{33973464}&&&295&&&33,973,464&&\cr
\RodInt{5}&&&\RodInt{197546666}&&&5&&&197,546,666&&\cr
&&&\RodInt{2}&&&&&&2&&\cr
&&&\RodInt{3}&&&&&&3&&\cr
\RodInt{5}&&&\RodInt{80867500}&&&5&&&80,867,500&&\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}左行除右行。}\par Divide the right column by the left.}}%
}{{[this edition: frame 6, row 2: the calculation gives 202,507,200; frame 6, row 4: 4,805,250,000]}}
\Unit{shushu-041.12}{41.12}{今欲變右行足錢、舊㑹皆為新㑹，故以五遍乗：甲陌五十四，得二百七十；乙陌五十九，得二百九十五。}{We now want to convert all the full cash and old notes in the right column into new notes, so multiply throughout by 5. A's hundred rate is 54, giving 270; B's hundred rate is 59, giving 295.}
\UnitTag{shushu-041.13}{41.13}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{23845925}&&&23,845,925&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{27}&&&27&&\cr
\RodInt{11516428}&&&11,516,428&&\cr
\RodInt{28}&&&28&&\cr
\RodInt{54}&&&54&&\cr
\RodInt{39509332}&&&39,509,332&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{16173500}&&&16,173,500&&\cr
}{150pt}{{\color{black!70}併新㑹原傭。}\par The original carrying charges, added up in new notes.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{500148148}&&&500,148,148&&\cr
\RodInt{424657627}&&&424,657,627&&\cr
\RodInt{795280000}&&&795,280,000&&\cr
\RodInt{398126000}&&&398,126,000&&\cr
}{150pt}{{\color{black!70}皆係新㑹合解錢。}\par All of this is money to be remitted in new notes.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3000888888000}&&&\RodInt{6000}&&&3,000,888,888,000&&&6,000&&\cr
\RodInt{1747890792732}&&&\RodInt{4116}&&&1,747,890,792,732&&&4,116&&\cr
\RodInt{127244800000000}&&&\RodInt{160000}&&&127,244,800,000,000&&&160,000&&\cr
\RodInt{59718900000000}&&&\RodInt{150000}&&&59,718,900,000,000&&&150,000&&\cr
\RodInt{5000000}&&&&&&5,000,000&&&&&\cr
}{190pt}{{\color{black!70}兩行對乗。}\par Multiply the two columns, entry by entry.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{600177}&&&&&&600,177&&&&&\cr
\RodInt{349578}&&&\RodInt{3888000}&&&349,578&&&3,888,000&&\cr
\RodInt{25443960}&&&\RodInt{792732}&&&25,443,960&&&792,732&&\cr
\RodInt{11943780}&&&&&&11,943,780&&&&&\cr
}{190pt}{{\color{black!70}其甲、乙有不盡者，不滿擔，不計傭錢。所得各約為新舊。}\par The remainders for A and B do not make up a full load, so no carrying charge is reckoned on them. Convert each of the results into new and old notes.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip13.8pt\hfil#&#\hfil&#\hfil\hskip13.8pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{270}&&&\RodInt{600177}&&&270&&&600,177&&\cr
\RodInt{295}&&&\RodInt{349578}&&&295&&&349,578&&\cr
\RodInt{5}&&&\RodInt{25448960}&&&5&&&25,448,960&&\cr
\RodInt{5}&&&\RodInt{11943780}&&&5&&&11,943,780&&\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}左行除右行。}\par Divide the right column by the left.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip1.0pt\hfil#&#\hfil&#\hfil\hskip1.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip17.0pt\hfil#&#\hfil&#\hfil\hskip17.0pt&\hskip14pt\hskip19.6pt\hfil#&#\hfil&#\hfil\hskip19.6pt}{\RodInt{23845925}&&&\RodInt{2222877}&&&23,845,925&&&2,222,877&&\cr
\RodInt{25}&&&\RodInt{21}&&&25&&&21&&\cr
\RodInt{22}&&&\RodInt{27}&&&22&&&27&&\cr
\RodInt{11516428}&&&\RodInt{1185010}&&&11,516,428&&&1,185,010&&\cr
\RodInt{28}&&&\RodInt{5}&&&28&&&5&&\cr
\RodInt{59}&&&\RodInt{295}&&&59&&&295&&\cr
\RodInt{39509333}&&&\RodInt{5089792}&&&39,509,333&&&5,089,792&&\cr
\RodInt{1}&&&&&&1&&&&&\cr
\RodInt{3}&&&&&&3&&&&&\cr
\RodInt{14173500}&&&\RodInt{2388756}&&&14,173,500&&&2,388,756&&\cr
\multispan3\BoardStrut\hfil\BoardZh{原理新㑹傭錢}\hfil&\multispan3\kern14pt\hfil\BoardZh{實用新㑹傭錢}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{original carrying charges in new notes}\hfil&\multispan3\kern14pt\hfil\BoardEn{carrying charges actually spent, in new notes}\hfil\cr
}{190pt}{{\color{black!70}兩行相減。}\par Subtract one column from the other.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21623048}&&&21,623,048&&\cr
\RodInt{4}&&&4&&\cr
\RodInt{27}&&&27&&\cr
\RodInt{10331418}&&&10,331,418&&\cr
\RodInt{27}&&&27&&\cr
\RodInt{59}&&&59&&\cr
\RodInt{34419541}&&&34,419,541&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{11784744}&&&11,784,744&&\cr
}{150pt}{{\color{black!70}寛餘傭錢。}\par The saving in carrying charges.}}%
}{{[this edition: frame 1, row 6: the calculation gives 59; frame 1, rows 7 and 8: 39,509,333 and \(\frac{1}{3}\); frame 4, row 3, left number: 25,448,960; frame 6, row 3, left number: 27; frame 6, row 5, right number: 50; frame 6, row 10, left number: 16,173,500; frame 7, row 5: 18; frame 7, row 10: 13,784,744]}}
\Unit{shushu-041.14}{41.14}{按：右數實用傭錢内第二層乙條下子數\Tian{50}訛\Tian{5}；原理傭錢内末層丁條左第二數\Tian{6}訛\Tian{4}；寛餘傭錢内第二層乙條下子數\Tian{13}訛\Tian{27}，末層丁條左第二數\Tian{3}訛\Tian{1}。餘數俱合。}{[Siku editors: In the figures at the right, under the actual carrying charges, the numerator below the entry for B on the second tier, \(50\), is misprinted as \(5\). Under the carrying charges originally reckoned, the second digit from the left in the entry for D on the last tier, \(6\), is misprinted as \(4\). Under the saving in carrying charges, the numerator below the entry for B on the second tier, \(13\) {\zhsmall [this edition: 18]}, is misprinted as \(27\), and the second digit from the left in the entry for D on the last tier, \(3\), is misprinted as \(1\). All the other numbers agree.]}
\UnitEnd{shushu-041.15}{41.15}{《數學九章》卷六上}{Mathematical Treatise in Nine Sections, Volume 6, Part 1}
\Chapter{13}{卷六下}{Volume 6, Part 2. Money and Grain (\emph{qiangu})}{Volume 6, Part 2. Money and Grain (qiangu)}{Volume 6, Part 2. Money and Grain (\emph{qiangu})}
\Unit{shushu-042.1}{42.1}{欽定四庫全書 數學九章卷六下 宋 秦九韶 撰}{Imperially Commissioned Complete Library of the Four Treasuries. Mathematical Treatise in Nine Sections, Volume 6, Part 2. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-042.2}{42.2}{錢穀}{Money and Grain}
\Problem{48}{Working Back to the Original Rent}
\UnitHead{shushu-042.3}{42.3}{僦直推原}{Working Back to the Original Rent}
\Unit{shushu-042.4}{42.4}{問房廊數内一户，日納一百五十六文八分足。為準指揮：未曽經減者減三分，已曽經減三分者減二分，已曽經減二分者更減二分。今本户累經減者，欲知原額房錢幾何？答曰：原額三百五十文。}{Question: One household on the rental rolls pays 156 wen 8 fen in full cash a day. The directive to be followed is this: those who have never had a reduction are to have 3 tenths taken off; those who have already had 3 tenths taken off are to have 2 tenths taken off; those who have already had 2 tenths taken off are to have a further 2 tenths taken off. Now this household has had the reductions one after another. One wishes to know how much the original rent was. Answer: The original amount was 350 wen.}
\Unit{shushu-042.5}{42.5}{術曰：以衰分求之。列一十分兩行，各三位；列減分，對減右行；以餘者相乘為法。以左行原列相乘，得納錢為實。實如法而一，得原額錢。}{Method: Seek it by Sharing by Grades. Set out 10 tenths in 2 columns, with 3 places in each. Set out the reductions in tenths and subtract them from the corresponding entries in the right column. Multiply the remainders together for the divisor. Multiply together the original entries in the left column, giving the cash paid as the dividend. Divide the dividend by the divisor to get the original amount of cash.}
\Unit{shushu-042.6}{42.6}{草曰：列一十三位於左行，又列一十分三位於右行。其右上減去初減三分，右中減去次減二分，右下減去更減二分，右行餘七、八、八，以相乗，得四百四十八，為法。乃以左行三位一十分相乘，得一千，為乗率，以乘見日納錢一百五十六文八分，得一百五十六貫八百文，為實。實如法而一，得三百五十文，為本户原額戸錢。}{Working: Set out 10 in 3 places in the left column, and set out 10 tenths in 3 places in the right column. Subtract the first reduction of 3 tenths from the top entry on the right, the second reduction of 2 tenths from the middle entry, and the further reduction of 2 tenths from the bottom entry. The right column has 7, 8, and 8 left; multiply them together to get 448 as the divisor. Then multiply together the 3 entries of 10 tenths in the left column, giving 1,000 as the multiplier. Multiply the 156 wen 8 fen now paid each day by it to get 156 guan 800 wen as the dividend. Divide the dividend by the divisor, giving 350 wen as the original rent for this household.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip1.1pt\hfil#&#\hfil&#\hfil\hskip1.1pt&\hskip14pt\hskip1.1pt\hfil#&#\hfil&#\hfil\hskip1.1pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip16.4pt\hfil#&#\hfil&#\hfil\hskip16.4pt&\hskip14pt\hskip18.6pt\hfil#&#\hfil&#\hfil\hskip18.6pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&\kern4pt\BoardZh{分}&\RodInt{10}&&\kern4pt\BoardZh{分}&\RodInt{3}&&\kern4pt\BoardZh{分\ 減}&10&&\kern4pt\BoardEn{fen; parts}&10&&\kern4pt\BoardEn{fen; parts}&3&&\kern4pt\BoardEn{fen; parts, take away}\cr
\RodInt{10}&&\kern4pt\BoardZh{分}&\RodInt{10}&&\kern4pt\BoardZh{分}&\RodInt{2}&&\kern4pt\BoardZh{分\ 減}&10&&\kern4pt\BoardEn{fen; parts}&10&&\kern4pt\BoardEn{fen; parts}&2&&\kern4pt\BoardEn{fen; parts, take away}\cr
\RodInt{10}&&\kern4pt\BoardZh{分}&\RodInt{10}&&\kern4pt\BoardZh{分}&\RodInt{2}&&\kern4pt\BoardZh{分\ 減}&10&&\kern4pt\BoardEn{fen; parts}&10&&\kern4pt\BoardEn{fen; parts}&2&&\kern4pt\BoardEn{fen; parts, take away}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip22.6pt\hfil#&#\hfil&#\hfil\hskip22.6pt&\hskip14pt\hskip22.2pt\hfil#&#\hfil&#\hfil\hskip22.2pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip37.8pt\hfil#&#\hfil&#\hfil\hskip37.8pt&\hskip14pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt}{\RodInt{10}&&&\RodInt{7}&&&10&&&7&&\cr
\RodInt{10}&&&\RodInt{8}&&&10&&&8&&\cr
\RodInt{10}&&&\RodInt{7}&&&10&&&7&&\cr
\multispan3\BoardStrut\hfil\BoardZh{左行相乗為因率}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行相乗為法}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{the left column multiplied together is the multiplying rate}\hfil&\multispan3\kern14pt\hfil\BoardEn{the right column multiplied together is the divisor}\hfil\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1000}&&\kern4pt\BoardZh{乗率}&\RodInt{448}&&\kern4pt\BoardZh{法}&1,000&&\kern4pt\BoardEn{multiplying rate}&448&&\kern4pt\BoardEn{divisor}\cr
\RodInt{156}&\RodFrac{8}&\kern4pt\BoardZh{見納文}&&&&156&.8&\kern4pt\BoardEn{wen now paid}&&&\cr
}{190pt}{{\color{black!70}以因率乗見納為實。}\par Multiply the amount now paid by the multiplying rate for the dividend.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{350}&&\kern4pt\BoardZh{文\ 得原額}&350&&\kern4pt\BoardEn{wen, found: the original amount}\cr
\RodInt{1568000}&&\kern4pt\BoardZh{文\ 實}&1,568,000&&\kern4pt\BoardEn{wen, dividend}\cr
\RodInt{448}&&\kern4pt\BoardZh{法}&448&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 3, right number: the calculation gives 8]}}
\Problem{49}{Finding Principal and Interest}
\UnitHead{shushu-042.7}{42.7}{推求本息}{Finding Principal and Interest}
\Unit{shushu-042.8}{42.8}{問三庫息例：萬貫以上一釐，千貫以上二釐五毫，百貫以上三釐。甲庫本四十九萬三千八百貫，乙庫本三十七萬三百貫，丙庫本二十四萬六千八百貫。今三庫共約到息錢二萬五千六百四十四貫二百文。其典率：甲反錐差，乙方錐差，丙蒺藜差。欲知原典三例本息各幾何？}{Question: The three treasuries charge interest as follows: on 10,000 guan or more, 1 li; on 1,000 guan or more, 2 li 5 hao; on 100 guan or more, 3 li. Treasury A has 493,800 guan in principal, treasury B 370,300 guan, and treasury C 246,800 guan. The three treasuries have now reckoned 25,644 guan 200 wen in interest altogether. Their rates for loans on pledges are the inverted-cone gradation for A, the square-pyramid gradation for B, and the caltrop gradation for C. One wishes to know how much the principal and interest were in each of the three original classes of loans.}
\Unit{shushu-042.9}{42.9}{按此即衰分題也。其差有反錐、方錐、蒺藜之名，蓋以一、二、三遞減如立錐為反錐，以一、四、九平方遞加為方錐，以一、三、六三數遞加為蒺藜，是必古有其名也。至以各差求各本，則因各本原依各差入之也。}{[Siku editors: This is simply a sharing-by-grades problem. Its differences have the names inverted-awl, square-pyramid, and caltrop, because decreasing successively by 1, 2, 3 like an upright awl is called an inverted awl, increasing successively by the squares 1, 4, 9 is called a square pyramid, and increasing successively by the three numbers 1, 3, 6 is called a caltrop. These names must have existed in antiquity. As for finding each principal from each difference, that is because each principal was originally entered according to each difference.]}
\Unit{shushu-042.10}{42.10}{答曰：甲庫共納息九千五十三貫文，一釐息二千四百六十九貫文，二釐半息四千一百一十五貫文，三釐息二千四百六十九貫文；乙庫共納息一萬五十一貫文，一釐息二百六十四貫五百文，二釐半息二千六百四十五貫文，三釐息七千一百四十一貫五百文；丙庫共納息六千五百四十貫二百文，一釐息二百四十六貫八百文，二釐半息一千八百五十一貫文，三釐息四千四百四十二貫四百文。}{Answer: The interest paid into treasury A totals 9,053 guan of cash: 2,469 guan of cash at 1 li, 4,115 guan of cash at \(2\tfrac{1}{2}\) li, and 2,469 guan of cash at 3 li. For treasury B the total is 10,051 guan of cash: 264 guan 500 wen at 1 li, 2,645 guan of cash at \(2\tfrac{1}{2}\) li, and 7,141 guan 500 wen at 3 li. For treasury C the total is 6,540 guan 200 wen: 246 guan 800 wen at 1 li, 1,851 guan of cash at \(2\tfrac{1}{2}\) li, and 4,442 guan 400 wen at 3 li.}
\Unit{shushu-042.11}{42.11}{術曰：置諸庫諸色之差，照釐率為三行，縱併之為約率，横命之為乗率。以約率各約自庫之本，各得，以遍乗未併乗率。然後各以釐率横乗之，次以縱併之，為各庫共息。}{Method: Set out the gradations for all the classes in all the treasuries in 3 columns, aligned by the rates in li. Add them down the columns to get divisor rates, and assign the entries across the rows as multipliers. Divide the principal of each treasury by its own divisor rate, and use each result to multiply all its multipliers as they stood before addition. Then multiply across each row by its rate in li. Next add down the columns for the total interest of each treasury.}
\Unit{shushu-042.12}{42.12}{草曰：置甲庫反錐差，自下置三、二、一於右行；次置乙庫方錐差，自上置一、四、九於中行；次置丙庫蒺藜差，自上置一、三、六於左行，各為三庫上中下三等乘率。乃縱併甲差三、二、一，得六，為甲約率；縱併乙差一、四、九，得一十四，為乙約率；縱併丙差一、三、六，得一十，為丙約率。直命九位數，各為上中下乗率。乃先以約率各約自庫之本：乃以甲約率六約甲本四十九萬三千八百貫，得八萬二千三百貫，為甲得；次以乙約率一十四約乙本三十七萬三百貫，得二萬六千四百五十貫，為乙得；次以丙約率一十約丙本二十四萬六千八百貫，得二萬四千六百八十貫，為丙得。}{Working: For the inverted-cone gradation of treasury A, set out 3, 2, and 1 from the bottom {\zhsmall [this edition: from the top, as on the board]} in the right column. Next, for the square-pyramid gradation of treasury B, set out 1, 4, and 9 from the top in the middle column. Next, for the caltrop gradation of treasury C, set out 1, 3, and 6 from the top in the left column. These are the multipliers for the 3 grades, top, middle, and bottom, in each of the three treasuries. Then add down A's gradation, 3, 2, and 1, to get 6 as A's divisor rate; add down B's gradation, 1, 4, and 9, to get 14 as B's divisor rate; and add down C's gradation, 1, 3, and 6, to get 10 as C's divisor rate. Take the 9 entries as they stand, each as the multiplier in its top, middle, or bottom place. First divide each treasury's principal by its own divisor rate. So divide A's principal of 493,800 guan by A's divisor rate of 6, giving 82,300 guan as A's result. Next divide B's principal of 370,300 guan by B's divisor rate of 14, giving 26,450 guan as B's result. Next divide C's principal of 246,800 guan by C's divisor rate of 10, giving 24,680 guan as C's result.}
\Unit{shushu-042.13}{42.13}{以各得乗未併乗率：其甲所得八萬二千三百貫，乘反錐乗率三、二、一，得二十四萬六千九百貫為上率，得一十六萬四千六百貫為中率，得八萬二千三百貫為下率；其乙所得二萬六千四百五十貫，以乗方錐差一、四、九，得二萬六千四百五十貫為上率，得一十萬五千八百貫為中率，得二十三萬八千五十貫為下率；其丙所得二萬四千六百八十貫，以乗蒺藜差一、三、六，得二萬四千六百八十貫，以乘蒺藜七萬四千四十貫為中率，得一十四萬八千八十貫為下率。}{Use each result to multiply its multipliers as they stood before addition. Multiply A's result, 82,300 guan, by the inverted-cone multipliers, 3, 2, and 1, giving 246,900 guan as the top rate, 164,600 guan as the middle rate, and 82,300 guan as the bottom rate. Multiply B's result, 26,450 guan, by the square-pyramid gradation, 1, 4, and 9, giving 26,450 guan as the top rate, 105,800 guan as the middle rate, and 238,050 guan as the bottom rate. Multiply C's result, 24,680 guan, by the caltrop gradation, 1, 3, and 6, giving 24,680 guan; by multiplying the caltrop, take 74,040 guan {\zhsmall [this edition: as the upper rate, and 74{,}040 guan]} as the middle rate, and get 148,080 guan as the bottom rate.}
\Unit{shushu-042.14}{42.14}{然後各以息釐數乘各庫三乗{\zhsmall 此是變文為庫}：其甲以一釐乗上率二十四萬六千九百貫，得二千四百六十九貫，為上息；以二釐五毫乘中率一十六萬四千六百貫，得四千一百一十五貫，為中息；以三釐乘下率八萬二千三百貫，得二千四百六十九貫，為下息。併上中下三息，得九千五十三貫文，為甲庫共息。其乙庫以一釐乗上率二萬六千四百五十貫，得二百六十四貫五百文，為上息；以二釐五毫乗中率一十萬五千八百貫，得二千六百四十五貫，為中息；以三釐乗下率二十三萬八千五十貫，得七千一百四十一貫五百，為下息。併上中下三息，得一萬五十一貫文，為乙庫共息。}{Then use the corresponding interest rates in li to multiply the 3 multipliers of each treasury (here the wording changes to ``treasury''): For A multiply the top rate, 246,900 guan, by 1 li to get 2,469 guan as the top interest; multiply the middle rate, 164,600 guan, by 2 li 5 hao to get 4,115 guan as the middle interest; multiply the bottom rate, 82,300 guan, by 3 li to get 2,469 guan as the bottom interest. Add the 3 amounts of interest, top, middle, and bottom, giving 9,053 guan of cash as treasury A's total interest. For treasury B multiply the top rate, 26,450 guan, by 1 li to get 264 guan 500 wen as the top interest; multiply the middle rate, 105,800 guan, by 2 li 5 hao to get 2,645 guan as the middle interest; multiply the bottom rate, 238,050 guan, by 3 li to get 7,141 guan 500 wen as the bottom interest. Add the 3 amounts of interest, top, middle, and bottom, giving 10,051 guan of cash as treasury B's total interest.}
\Unit{shushu-042.15}{42.15}{其丙庫以一釐乗上率二萬四千六百八十貫，得二百四十六貫八百，為上息；以二釐五毫乘中率七萬四千四十貫，得一千八百五十一貫，為中息；以三釐乗下率一十四萬八千八十貫，得四千四百四十二貫四百文，為下息。併上中下三息，得六千五百四十貫二百文，為丙庫共息。併三庫共息，得二萬五千六百四十四貫二百文，為總息。}{For treasury C multiply the top rate, 24,680 guan, by 1 li to get 246 guan 800 wen as the top interest; multiply the middle rate, 74,040 guan, by 2 li 5 hao to get 1,851 guan as the middle interest; multiply the bottom rate, 148,080 guan, by 3 li to get 4,442 guan 400 wen as the bottom interest. Add the 3 amounts of interest, top, middle, and bottom, giving 6,540 guan 200 wen as treasury C's total interest. Add the total interest of the three treasuries, giving 25,644 guan 200 wen as the total interest.}
\UnitTag{shushu-042.16}{42.16}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt&\hskip14pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt&\hskip14pt\hskip40.4pt\hfil#&#\hfil&#\hfil\hskip40.4pt&\hskip14pt\hskip8.8pt\hfil#&#\hfil&#\hfil\hskip8.8pt}{\multispan3\BoardStrut\hfil\BoardEn{divisor rate of A}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{treasury D, inverted-caltrop gradation}\hfil&\multispan3\kern14pt\hfil\BoardEn{treasury B, inverted-cone gradation}\hfil&\multispan3\kern14pt\hfil\BoardEn{treasury A, inverted-cone gradation}\hfil\cr
6&&&\multispan3\kern14pt\hfil\BoardEn{top}\hfil&1&&&1&&&3&&\kern4pt\BoardEn{multiplying rate}\cr
14&&\kern4pt\BoardEn{divisor rate of B}&\multispan3\kern14pt\hfil\BoardEn{middle}\hfil&3&&&4&&&2&&\kern4pt\BoardEn{multiplying rate}\cr
10&&\kern4pt\BoardEn{divisor rate of C}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil&6&&&9&&&1&&\kern4pt\BoardEn{multiplying rate}\cr
&&&&&&\multispan3\kern14pt\hfil\BoardEn{this column added gives 10}\hfil&\multispan3\kern14pt\hfil\BoardEn{this column added gives 14}\hfil&\multispan3\kern14pt\hfil\BoardEn{this column added gives 6}\hfil\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip22.4pt\hfil#&#\hfil&#\hfil\hskip22.4pt&\hskip14pt\hskip25.8pt\hfil#&#\hfil&#\hfil\hskip25.8pt&\hskip14pt\hskip8.1pt\hfil#&#\hfil&#\hfil\hskip8.1pt}{\multispan3\BoardStrut\hfil\BoardZh{甲約率}\hfil&&&&\multispan3\kern14pt\hfil\BoardZh{丁庫反蔾差}\hfil&\multispan3\kern14pt\hfil\BoardZh{乙庫反錐差}\hfil&\multispan3\kern14pt\hfil\BoardZh{甲庫反錐差}\hfil\cr
\RodInt{6}&&&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&\RodInt{1}&&&\RodInt{1}&&&\RodInt{3}&&\kern4pt\BoardZh{乗率}\cr
\RodInt{14}&&\kern4pt\BoardZh{乙約率}&\multispan3\kern14pt\hfil\BoardZh{中}\hfil&\RodInt{3}&&&\RodInt{4}&&&\RodInt{2}&&\kern4pt\BoardZh{乗率}\cr
\RodInt{10}&&\kern4pt\BoardZh{丙約率}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&\RodInt{6}&&&\RodInt{9}&&&\RodInt{1}&&\kern4pt\BoardZh{乗率}\cr
&&&&&&\multispan3\kern14pt\hfil\BoardZh{併此行得一十}\hfil&\multispan3\kern14pt\hfil\BoardZh{併此行得一十四}\hfil&\multispan3\kern14pt\hfil\BoardZh{併此行得六}\hfil\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{82300000}&&\kern4pt\BoardZh{甲得文}&82,300,000&&\kern4pt\BoardEn{found for A, in wen}\cr
\RodInt{493800000}&&\kern4pt\BoardZh{甲本文}&493,800,000&&\kern4pt\BoardEn{capital of A, in wen}\cr
\RodInt{6}&&\kern4pt\BoardZh{甲約}&6&&\kern4pt\BoardEn{divisor rate of A}\cr
}{150pt}{{\color{black!70}下除中得上。}\par Divide the middle by the bottom to get the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{26450000}&&\kern4pt\BoardZh{乙得文}&26,450,000&&\kern4pt\BoardEn{found for B, in wen}\cr
\RodInt{370300000}&&\kern4pt\BoardZh{乙本文}&370,300,000&&\kern4pt\BoardEn{capital of B, in wen}\cr
\RodInt{14}&&\kern4pt\BoardZh{乙約}&14&&\kern4pt\BoardEn{divisor rate of B}\cr
}{150pt}{{\color{black!70}下除中得上。}\par Divide the middle by the bottom to get the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{24680000}&&&24,680,000&&\cr
\RodInt{246800000}&&&246,800,000&&\cr
\RodInt{10}&&&10&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{3}&&&&&&3&&\cr
&&&\RodInt{2}&&&&&&2&&\cr
&&&\RodInt{1}&&&&&&1&&\cr
\RodInt{82300000}&&&&&&82,300,000&&&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{246900000}&&&246,900,000&&\cr
\RodInt{164600000}&&&164,600,000&&\cr
\RodInt{82300000}&&&82,300,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{1}&&&&&&1&&\cr
&&&\RodInt{4}&&&&&&4&&\cr
&&&\RodInt{9}&&&&&&9&&\cr
\RodInt{26450000}&&&&&&26,450,000&&&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{26450000}&&&26,450,000&&\cr
\RodInt{105800000}&&&105,800,000&&\cr
\RodInt{238050000}&&&238,050,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{1}&&&&&&1&&\cr
&&&\RodInt{3}&&&&&&3&&\cr
&&&\RodInt{6}&&&&&&6&&\cr
\RodInt{24680000}&&&&&&24,680,000&&&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{24680000}&&&24,680,000&&\cr
\RodInt{74040000}&&&74,040,000&&\cr
\RodInt{148080000}&&&148,080,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&\RodInt{246900000}&&&1&&&246,900,000&&\cr
\RodInt{25}&&&\RodInt{164600000}&&&25&&&164,600,000&&\cr
\RodInt{3}&&&\RodInt{82300000}&&&3&&&82,300,000&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2469000}&&&2,469,000&&\cr
\RodInt{4115000}&&&4,115,000&&\cr
\RodInt{2469000}&&&2,469,000&&\cr
\RodInt{9053000}&&&9,053,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&\RodInt{26450000}&&&1&&&26,450,000&&\cr
\RodInt{25}&&&\RodInt{105800000}&&&25&&&105,800,000&&\cr
\RodInt{3}&&&\RodInt{338050000}&&&3&&&338,050,000&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{264500}&&&264,500&&\cr
\RodInt{2645000}&&&2,645,000&&\cr
\RodInt{2141500}&&&2,141,500&&\cr
\RodInt{10051000}&&&10,051,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&&\RodInt{24680000}&&&1&&&24,680,000&&\cr
\RodInt{25}&&&\RodInt{74040000}&&&25&&&74,040,000&&\cr
\RodInt{3}&&&\RodInt{148080000}&&&3&&&148,080,000&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{246800}&&\kern4pt\BoardZh{丙上息}&246,800&&\kern4pt\BoardEn{C, top interest}\cr
\RodInt{1851000}&&\kern4pt\BoardZh{中息}&1,851,000&&\kern4pt\BoardEn{middle interest}\cr
\RodInt{4442400}&&\kern4pt\BoardZh{下息}&4,442,400&&\kern4pt\BoardEn{bottom interest}\cr
\RodInt{6540200}&&\kern4pt\BoardZh{文\ 丙共息}&6,540,200&&\kern4pt\BoardEn{wen, total interest of C}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9053000}&&\kern4pt\BoardZh{文\ 甲共息}&9,053,000&&\kern4pt\BoardEn{wen, total interest of A}\cr
\RodInt{10051000}&&\kern4pt\BoardZh{文\ 乙共息}&10,051,000&&\kern4pt\BoardEn{wen, total interest of B}\cr
\RodInt{6540200}&&\kern4pt\BoardZh{文\ 丙共息}&6,540,200&&\kern4pt\BoardEn{wen, total interest of C}\cr
}{150pt}{{\color{black!70}併此三項共息，得問題總息數。}\par Add these 3 amounts of total interest to get the total interest in the question.}}%
}{{[this edition: frame 13, row 3, right number: the calculation gives 238,050,000; frame 14, row 3: 7,141,500; in frame 1, 乙庫反錐差 is a slip for 乙庫方錐差 and 丁庫反蔾差 for 丙庫蒺藜差]}}
\Problem{50}{Exchanging Vouchers to Know the Original [Siku editors: In the old edition this problem had no title. We have now added it.]}
\UnitHead{shushu-042.17}{42.17}{易牒知原{\zhsmall 按舊本此問無題，今増入}}{Exchanging Vouchers to Know the Original [Siku editors: In the old edition this problem had no title. We have now added it.]}
\Unit{shushu-043.1}{43.1}{問：出度牒差人營運，毎三道易鹽一十三袋，鹽二袋易布八十四疋，布一十五疋易絹三疋半，絹六疋易銀七兩二錢。今趂到銀九千一百七十二兩八錢，欲知原闗度牒道數幾何？答曰：度牒一百八十道。}{Question: Ordination certificates are issued, and someone is sent out to trade with them. Every 3 certificates are exchanged for 13 sacks of salt, 2 sacks of salt for 84 pi of cloth, 15 pi of cloth for \(3\tfrac{1}{2}\) pi of silk, and 6 pi of silk for 7 liang 2 qian of silver. The trading has now brought in 9,172 liang 8 qian of silver. One wishes to know how many ordination certificates were originally drawn. Answer: 180 ordination certificates.}
\Unit{shushu-043.2}{43.2}{術曰：以粟米互乘易法求之。列各數，以本色相對如鴈翅，以多一事者相乗為實，以少一事者相乘為法，除之。}{Method: Seek it by the Millet and Hulled Grain method of exchange by cross-multiplication. Set out the numbers, putting entries of the same kind opposite each other, like the wings of a wild goose. Multiply together the numbers in the group with one more entry for the dividend, and multiply together those in the group with one fewer entry for the divisor. Divide.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardLine{r0.1.3}{l0.0.4}{o0}\BoardLine{r0.2.2}{l0.1.3}{o0}\BoardLine{r0.3.1}{l0.2.2}{o0}\BoardLine{r0.4.0}{l0.3.1}{o0}\BoardLine{r0.2.3}{l0.1.4}{o0}\BoardLine{r0.3.2}{l0.2.3}{o0}\BoardLine{r0.4.1}{l0.3.2}{o0}\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&&&&&&&&&&3&&\kern4pt\BoardEn{ordination certificates}\cr
&&&&&&&&&2&&\kern4pt\BoardEn{salt}&13&&\kern4pt\BoardEn{salt}\cr
&&&&&&15&&\kern4pt\BoardEn{cloth}&84&&\kern4pt\BoardEn{cloth}&&&\cr
&&&6&&&35&&\kern4pt\BoardEn{silk}&&&&&&\cr
91,728&&&72&&\kern4pt\BoardEn{silver}&&&&&&&&&\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&&&&&&&&&&\BoardMark{l0.0.4}\RodInt{3}&&\kern4pt\BoardZh{度牒}\BoardMark{r0.0.4}\cr
&&&&&&&&&\BoardMark{l0.1.3}\RodInt{2}&&\kern4pt\BoardZh{鹽}\BoardMark{r0.1.3}&\BoardMark{l0.1.4}\RodInt{13}&&\kern4pt\BoardZh{鹽}\BoardMark{r0.1.4}\cr
&&&&&&\BoardMark{l0.2.2}\RodInt{15}&&\kern4pt\BoardZh{布}\BoardMark{r0.2.2}&\BoardMark{l0.2.3}\RodInt{84}&&\kern4pt\BoardZh{布}\BoardMark{r0.2.3}&&&\cr
&&&\BoardMark{l0.3.1}\RodInt{6}&&\BoardMark{r0.3.1}&\BoardMark{l0.3.2}\RodInt{35}&&\kern4pt\BoardZh{絹}\BoardMark{r0.3.2}&&&&&&\cr
\BoardMark{l0.4.0}\RodInt{91728}&&\BoardMark{r0.4.0}&\BoardMark{l0.4.1}\RodInt{72}&&\kern4pt\BoardZh{銀}\BoardMark{r0.4.1}&&&&&&&&&\cr
}{190pt}{{\color{black!70}上五事相乗為實。下四事相乗。}\par Multiply the upper 5 items together for the dividend. Multiply the lower 4 items together.}}%
}{}
\Unit{shushu-043.3}{43.3}{草曰：先以度牒三道乗鹽二袋，得六；以乘布一十五，得九十；文乗絹六疋，得五百四十；乃乗銀九萬一千七百二十八錢，得四千九百五十三萬三千一百二十錢，為實。次以鹽一十三袋乗布八十四，得一千九十二；以乗絹三疋五分，得三千八百二十二；乃乘銀七兩二錢，得二十七萬五千一百八十四錢，為法。除實，得一百八十道，為原闗度牒。}{Working: First multiply the 3 ordination certificates by the 2 sacks of salt, giving 6. Multiply that by the 15 pi of cloth, giving 90; multiply in wen {\zhsmall [this edition: again]} by the 6 pi of silk, giving 540. Then multiply by 91,728 qian of silver, giving 49,533,120 qian as the dividend. Next multiply 13 sacks of salt by 84 pi of cloth, giving 1,092. Multiply that by 3 pi 5 fen of silk, giving 3,822; then multiply by 7 liang 2 qian of silver, giving 275,184 qian as the divisor. Divide the dividend, giving 180 as the number of ordination certificates originally drawn.}
\Problem{51}{Grain Exchanges [Siku editors: This question has no title in the old edition; we have now added one.]}
\UnitHead{shushu-043.4}{43.4}{粟米交易{\zhsmall 按：舊本此問無題，今増。}}{Grain Exchanges [Siku editors: This question has no title in the old edition; we have now added one.]}
\Unit{shushu-043.5}{43.5}{問：菽三升易小麥二升，小麥一升五合易油麻八合，油麻一升二合易粳米一升八合。今將菽一十四石四斗欲易油麻，又將小麥二十一石六斗欲易粳米，問各幾何？答曰：油麻五石一斗二升；粳米一十七石二斗八升。}{Question: Exchange 3 sheng of beans for 2 sheng of wheat, 1 sheng 5 ge of wheat for 8 ge of sesame, and 1 sheng 2 ge of sesame for 1 sheng 8 ge of non-glutinous rice. Now one wants to exchange 14 dan 4 dou of beans for sesame, and also to exchange 21 dan 6 dou of wheat for non-glutinous rice. How much does one get of each? Answer: 5 dan 1 dou 2 sheng of sesame; 17 dan 2 dou 8 sheng of non-glutinous rice.}
\Unit{shushu-043.6}{43.6}{術曰：以粟米換易求之。置原易率，本色對列如鴈翅，以多一事者相乘為實，以少一事者相乗為法，除之，各得。或問數不干其率者，不置。}{Method: Seek it by exchange in Millet and Hulled Grain. Set out the original exchange rates, putting entries of the same kind opposite each other, like the wings of a wild goose. Multiply together the numbers in the group with one more entry for the dividend, and multiply together those in the group with one fewer entry for the divisor. Divide to get each result. If the quantity asked for does not involve a rate, do not set it out.}
\Unit{shushu-043.7}{43.7}{草曰：置四色六數，列六位率如鴈翅，皆化為合。先將菽一十四石四斗化作一萬四千四百合，乃對前二句率數四位如鴈翅，至欲易油麻止，共五事，為上圖。次將小麥二十一石六斗化為二萬一千六百合，乃對後兩句率四位鴈翅，至欲粳米止，共五事，為下圖。下圖。其上圖：以菽一萬四千四百合乘麥二十，得二十八萬八千；又乗油麻八合，得二百三十萬四千合，為油麻實。次以菽三十合乘麥一十五合，得四百五十合，為法。除之，得五千一百二十合，展為五石一斗二升，為油麻。其下圖：以小麥二萬一千六百合乗油麻八合，得一十七萬二千八百合；又乗粳米一十八合，得三百一十一萬四百合，為粳米實。以小麥一以五合乗油麻一十二合，得一百八十合，為法。除之，得一萬七千二百八十，展作一十七石二斗八升，為粳米。}{Working: Set out the 6 numbers for the 4 kinds. Arrange the rates in 6 places, like the wings of a wild goose, and convert them all to ge. First convert the 14 dan 4 dou of beans to 14,400 ge. Set that opposite the 4 rate entries in the first two clauses, like the wings of a wild goose, stopping at the sesame wanted in exchange. There are 5 entries in all, making the upper diagram. Next convert the 21 dan 6 dou of wheat to 21,600 ge. Set that opposite the 4 rate entries in the last two clauses, like the wings of a wild goose, stopping at the non-glutinous rice wanted. There are 5 entries in all, making the lower diagram. The lower diagram. {\zhsmall [this edition: the words stand twice]} In the upper diagram, multiply the 14,400 ge of beans by the 20 of wheat, giving 288,000; multiply again by the 8 ge of sesame, giving 2,304,000 ge as the dividend for sesame. Next multiply the 30 ge of beans by the 15 ge of wheat, giving 450 ge as the divisor. Divide to get 5,120 ge, which comes to 5 dan 1 dou 2 sheng of sesame. In the lower diagram, multiply the 21,600 ge of wheat by the 8 ge of sesame, giving 172,800 ge; multiply again by the 18 ge of non-glutinous rice, giving 3,110,400 ge as the dividend for non-glutinous rice. Multiply the 1 with 5 ge {\zhsmall [this edition: 15 ge]} of wheat by 12 ge of sesame, giving 180 ge as the divisor. Divide to get 17,280, which comes to 17 dan 2 dou 8 sheng of non-glutinous rice.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardLine{r0.1.0}{l0.0.1}{o0}\BoardLine{r0.1.1}{l0.0.2}{o0}\BoardLine{r0.2.0}{l0.1.1}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\BoardMark{l0.0.1}\RodInt{30}&&\BoardMark{r0.0.1}&\BoardMark{l0.0.2}\RodInt{14400}&&\kern4pt\BoardZh{菽}\BoardMark{r0.0.2}&&&&30&&&14,400&&\kern4pt\BoardEn{beans}\cr
\BoardMark{l0.1.0}\RodInt{15}&&\BoardMark{r0.1.0}&\BoardMark{l0.1.1}\RodInt{20}&&\kern4pt\BoardZh{麥}\BoardMark{r0.1.1}&&&&15&&&20&&\kern4pt\BoardEn{wheat}&&&\cr
\BoardMark{l0.2.0}\RodInt{8}&&\kern4pt\BoardZh{油麻}\BoardMark{r0.2.0}&&&&&&&8&&\kern4pt\BoardEn{sesame}&&&&&&\cr
}{190pt}{{\color{black!70}上二事相乗為法，下三事相乗為實。}\par Multiply the upper 2 items together for the divisor. Multiply the lower 3 items together for the dividend.}}%
\BoardFit{\BoardMark{o1}\BoardLine{r1.1.0}{l1.0.1}{o1}\BoardLine{r1.1.1}{l1.0.2}{o1}\BoardLine{r1.2.0}{l1.1.1}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\BoardMark{l1.0.1}\RodInt{15}&&\BoardMark{r1.0.1}&\BoardMark{l1.0.2}\RodInt{21600}&&\kern4pt\BoardZh{麥}\BoardMark{r1.0.2}&&&&15&&&21,600&&\kern4pt\BoardEn{wheat}\cr
\BoardMark{l1.1.0}\RodInt{12}&&\BoardMark{r1.1.0}&\BoardMark{l1.1.1}\RodInt{8}&&\kern4pt\BoardZh{油麻}\BoardMark{r1.1.1}&&&&12&&&8&&\kern4pt\BoardEn{sesame}&&&\cr
\BoardMark{l1.2.0}\RodInt{18}&&\kern4pt\BoardZh{粳米}\BoardMark{r1.2.0}&&&&&&&18&&\kern4pt\BoardEn{non-glutinous rice}&&&&&&\cr
}{190pt}{{\color{black!70}上二事相乗為法，下三事相乗為實。}\par Multiply the upper 2 items together for the divisor. Multiply the lower 3 items together for the dividend.}}%
}{}
\Problem{52}{Reckoning Rice to Exchange for Starter [Siku editors: This question has no title in the old edition; we have now added one.]}
\UnitHead{shushu-043.8}{43.8}{計米易麴{\zhsmall 按：舊本此問無題，今增。}}{Reckoning Rice to Exchange for Starter [Siku editors: This question has no title in the old edition; we have now added one.]}
\Unit{shushu-043.9}{43.9}{問：庫率粳榖七石出米三石，糯米一斗易小麥一斗七升，小麥五升踏麴二斤四兩，麴一百一十斤醞糯米一石三斗。今有糯穀一千七百五十九石三斗八升，欲出穀做米，易麥踏麴，還自醞餘穀之米，須令適足，各合幾何？答曰：共穀一千七百五十九石三斗八升；出穀九百二十四石，得米三百九十六石；易麥六百七十三石二斗；踏麴三萬二百九十四斤；餘榖八百三十五石三斗八升，醞米三百五十八石二升。}{Question: At the storehouse rates, 7 dan of unhusked non-glutinous grain {\zhsmall [this edition: glutinous]} yield 3 dan of rice; 1 dou of glutinous rice exchanges for 1 dou 7 sheng of wheat; 5 sheng of wheat are trodden into 2 jin 4 liang of starter; and 110 jin of starter are used in brewing with 1 dan 3 dou of glutinous rice. Suppose there is 1,759 dan 3 dou 8 sheng of unhusked glutinous grain. One wants to take out some of the grain and make it into rice, exchange it for wheat and tread the wheat into starter, then use that very starter to brew with the rice from the grain left over. There must be exactly enough. How much should there be of each? Answer: There are 1,759 dan 3 dou 8 sheng of unhusked grain in all. Take out 924 dan of grain, yielding 396 dan of rice; get 673 dan 2 dou of wheat in exchange; tread 30,294 jin of starter. There are 835 dan 3 dou 8 sheng of unhusked grain left, with 358 dan 2 sheng of rice for brewing.}
\Unit{shushu-043.10}{43.10}{術曰：以粟米換易求之。置諸率，隨本色對列如鴈翅。有分者通之，異類者變之。以頭位者進乗之，以下位退乗之，得合數。有對者相乗之，無對者直命之，為諸率。併上下無對者，為法率{\zhsmall 諸率可約者，又約之}。以今有物徧乘諸率{\zhsmall 不乗法率}，各為實。諸實並如法而一，各得。其已變者，復互易乗除之，即得所求。}{Method: Seek it by exchange in Millet and Hulled Grain. Set out the rates, putting entries of the same kind opposite each other, like the wings of a wild goose. Where there are fractions, convert them; where the kinds differ, change them. Starting with the entry at the head, multiply as you advance; starting with the entry at the bottom, multiply as you move back. This gives the combined numbers. Multiply the matched entries together and take the unmatched ones as they stand. These are the rates. Add the unmatched top and bottom entries for the divisor rate (if the rates can be reduced, reduce them as well). Multiply all the rates by the quantity at hand (Do not multiply the divisor rate), each giving a dividend. Divide all the dividends by the divisor to get each result. For what has already been converted, exchange it back by multiplying and dividing. That gives what is sought.}
\Unit{shushu-043.11}{43.11}{草曰：置糯穀七、出米三於右行上、副兩位；次置糯米一斗、麥一斗七升於副行副、中兩位；次置小麥五升、踏麥二斤四兩於次行中、次兩位；次置麥一百一十觔、醞米一石三斗於左行次、下兩位，隨本色對列如鴈翅。訖，乃驗次行二斤四兩是四分斤之一，以母四通次行兩位，以子一内次行次位，具中位得二，次位得九。又驗左行下位是糯米，是異類，於糯米合變為糯穀。乃以問中首句率穀七、米三變之：以七因米一石三斗，得九石一斗，於左下，為穀；却以米三因麴一百一十斤，為三百三十斤麴，於左行。得變圖數。}{Working: Set out 7 for unhusked glutinous grain and 3 for the rice it yields in the top and side places of the right column. Next set out 1 dou of glutinous rice and 1 dou 7 sheng of wheat in the side and middle places of the side column. Next set out 5 sheng of wheat and 2 jin 4 liang of trodden wheat {\zhsmall [this edition: starter]} in the middle and next places of the next column. Next set out 110 jin of wheat {\zhsmall [this edition: starter]} and 1 dan 3 dou of rice for brewing in the next and bottom places of the left column. Put entries of the same kind opposite each other, like the wings of a wild goose. Once that is done, check the 2 jin 4 liang in the next column: the fractional part is \(\tfrac{1}{4}\) jin. Use the denominator 4 to convert the 2 entries of the next column, and add the numerator 1 into the next place of that column. This gives 2 in the middle place and 9 in the next place. Now check the bottom place of the left column: it is glutinous rice, a different kind, and the glutinous rice must be converted to unhusked glutinous grain. So convert it by the rates in the first clause of the question, 7 for unhusked grain and 3 for rice. Multiply the 1 dan 3 dou of rice by 7, giving 9 dan 1 dou at the bottom left as unhusked grain. In turn multiply the 110 jin of starter by the 3 for rice, giving 330 jin of starter in the left column. This gives the numbers for the conversion diagram.}
\Unit{shushu-043.12}{43.12}{以左行三百三十乗次行二，得六百六十；次以六百六十乘副行一十，得六千六百；次以六千六百乗右上七，得四萬六千二百：各於原位。却以右行副位三因副行一斗七升，得五斗一升；又以五斗一升乗次行九，得四百五十九；又以四百五十九乗左下九十一，得四萬一千七百六十九。列為合圖數。乃驗合圖四行：其副、中、次三位有對，以對相乗合之；其右上、左下無對者，直命之：皆為率。列右行上得四萬六千二百，為出糯穀率；副位得一萬九千八百，為得糯米率；中得三萬三千六百六十，為易得麥率；次得一萬五千一百四十七，為踏到麴率；下得四萬一千七百六十九，為餘下糯榖率。併上下率，共得八萬七千九百六十九，為法率。今六率共求等，得一，約之，只得原率，為率圖。}{Multiply the 2 in the next column by the 330 in the left column, giving 660. Next multiply the 10 in the side column by 660, giving 6,600. Next multiply the 7 at the top right by 6,600, giving 46,200. Put each in its original place. In turn multiply the 1 dou 7 sheng in the side column by the 3 in the side place of the right column, giving 5 dou 1 sheng. Multiply the 9 in the next column by 5 dou 1 sheng, giving 459; then multiply the 91 at the bottom left by 459, giving 41,769. Set these out as the numbers of the combination diagram. Now examine its 4 columns. The 3 places, side, middle, and next, have matches; combine them by multiplying the entries in each pair together. The top right and bottom left have no matches, so take them as they stand. These are all rates. Set them out in the right column: the top gives 46,200 as the rate for unhusked glutinous grain taken out; the side place gives 19,800 as the rate for glutinous rice yielded; the middle gives 33,660 as the rate for wheat received in exchange; the next gives 15,147 as the rate for starter trodden; the bottom gives 41,769 as the rate for unhusked glutinous grain left over. Add the top and bottom rates, giving 87,969 in all as the divisor rate. Now seek the common measure of all 6 rates together. It is 1 {\zhsmall [this edition: it is 3; the results are the same]}. Reduce them by it and one gets only the original rates, making the rate diagram.}
\Unit{shushu-043.13}{43.13}{始用今有穀一千七百五十九石三斗八升，皆化為升，徧乘五率，不乗法率：得八十一億二千八百三十三萬五千六百升，為出穀實；得三十四億八千三百五十七萬二千四百升，為糯米實；得五十九億二千二百七萬三千八十升，為易麥實；得二十六億六千四百九十三萬二千八百八十六，為踏麴實；得七十三億四千八百七十五萬四千三百二十二升，為餘穀實。其五實皆如法八萬七千九百六十九而一：得九百二十四石，為出穀；得三百九十六石，為做到糯米；得六百七十三石二斗，為易到小麥；得三萬二百九十四斤，為踏到麴；得八百三十五石三斗八升，為餘下穀。今將餘下穀變為米，乃以乗率三因餘穀八百三十五石三斗八升，得二千五百六石一斗四升，為實；以糯穀率七為法，除之，得三百五十八石二升，為醞米。}{Only now use the 1,759 dan 3 dou 8 sheng of unhusked grain at hand. Convert it all to sheng and multiply each of the 5 rates by it, but do not multiply the divisor rate. This gives 8,128,335,600 sheng as the dividend for unhusked grain taken out; 3,483,572,400 sheng as the dividend for glutinous rice; 5,922,073,080 sheng as the dividend for wheat received in exchange; 2,664,932,886 as the dividend for starter trodden; and 7,348,754,322 sheng as the dividend for unhusked grain left over. Divide all 5 dividends by the divisor, 87,969. This gives 924 dan as the unhusked grain taken out; 396 dan as the glutinous rice made; 673 dan 2 dou as the wheat received in exchange; 30,294 jin as the starter trodden; and 835 dan 3 dou 8 sheng as the unhusked grain left over. Now to convert the grain left over to rice, multiply the 835 dan 3 dou 8 sheng of grain left over by the multiplier 3, giving 2,506 dan 1 dou 4 sheng as the dividend. Take 7, the rate for unhusked glutinous grain, as the divisor. Divide to get 358 dan 2 sheng as the rice for brewing.}
\Board{}{\BoardFit{\BoardMark{o0}\BoardLine{r0.5.0}{l0.1.3}{o0}\BoardLine{r0.4.0}{l0.2.3}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip16.6pt\hfil#&#\hfil&#\hfil\hskip16.6pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{原圖}\hfil&&&&&&&&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{original diagram}\hfil&&&&&&&&&&&&\cr
&&&&&&&&&\BoardMark{l0.1.3}\RodInt{7}&&\kern4pt\BoardZh{穀}\BoardMark{r0.1.3}&&&&&&&&&&&&&7&&\kern4pt\BoardEn{grain}&&&\cr
&&&&&&\RodInt{10}&&&\BoardMark{l0.2.3}\RodInt{3}&&\kern4pt\BoardZh{米}\BoardMark{r0.2.3}&&&&&&&&&&10&&&3&&\kern4pt\BoardEn{rice}&&&\cr
&&&\RodInt{5}&&&\RodInt{17}&&\kern4pt\BoardZh{麥}&&&&&&&&&&5&&&17&&\kern4pt\BoardEn{wheat}&&&&&&\cr
\BoardMark{l0.4.0}\RodInt{11}&&\BoardMark{r0.4.0}&\RodInt{204}&&\kern4pt\BoardZh{麴}&&&&&&&&&&11&&&204&&\kern4pt\BoardEn{starter}&&&&&&&&&\cr
\BoardMark{l0.5.0}\RodInt{13}&&\kern4pt\BoardZh{米}\BoardMark{r0.5.0}&&&&&&&&&&&&&13&&\kern4pt\BoardEn{rice}&&&&&&&&&&&&\cr
}{190pt}{{\color{black!70}右上穀因左下米，右下米因左上麴，得三百三十斤麴，與九石一斗穀。分母四因麴二斤，内子一，得九斤；四因麥五升，得二斗。}\par Multiply the rice at the bottom left by the unhusked grain at the top right, and the starter at the top left by the rice at the bottom right. This gives 330 jin of starter and 9 dan 1 dou of unhusked grain. Multiply the 2 jin of starter by the denominator 4 and add in the numerator 1 to get 9 jin; multiply the 5 sheng of wheat by 4 to get 2 dou.}}%
\BoardFit{\BoardMark{o1}\BoardLine{r1.2.2}{l1.1.3}{o1}\BoardLine{r1.3.1}{l1.2.2}{o1}\BoardLine{r1.4.0}{l1.3.1}{o1}\BoardLine{r1.3.2}{l1.2.3}{o1}\BoardLine{r1.4.1}{l1.3.2}{o1}\BoardLine{r1.5.0}{l1.4.1}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip20.9pt\hfil#&#\hfil&#\hfil\hskip20.9pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{變圖}\hfil&&&&&&&&&&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{conversion diagram}\hfil&&&&&&&&&&&&\cr
&&&&&&&&&\BoardMark{l1.1.3}\RodInt{7}&&\kern4pt\BoardZh{穀}\BoardMark{r1.1.3}&&&&&&&&&&&&&7&&\kern4pt\BoardEn{grain}&&&\cr
&&&&&&\BoardMark{l1.2.2}\RodInt{10}&&\BoardMark{r1.2.2}&\BoardMark{l1.2.3}\RodInt{3}&&\kern4pt\BoardZh{米}\BoardMark{r1.2.3}&&&&&&&&&&10&&&3&&\kern4pt\BoardEn{rice}&&&\cr
&&&\BoardMark{l1.3.1}\RodInt{20}&&\BoardMark{r1.3.1}&\BoardMark{l1.3.2}\RodInt{17}&&\kern4pt\BoardZh{麥}\BoardMark{r1.3.2}&&&&&&&&&&20&&&17&&\kern4pt\BoardEn{wheat}&&&&&&\cr
\BoardMark{l1.4.0}\RodInt{33}&&\BoardMark{r1.4.0}&\BoardMark{l1.4.1}\RodInt{9}&&\kern4pt\BoardZh{麴}\BoardMark{r1.4.1}&&&&&&&&&&33&&&9&&\kern4pt\BoardEn{starter}&&&&&&&&&\cr
\BoardMark{l1.5.0}\RodInt{91}&&\kern4pt\BoardZh{穀}\BoardMark{r1.5.0}&&&&&&&&&&&&&91&&\kern4pt\BoardEn{grain}&&&&&&&&&&&&\cr
}{190pt}{{\color{black!70}上四位進乗，下四位退乗。}\par Multiply the upper 4 places going forward and the lower 4 places going back.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip24.0pt\hfil#&#\hfil&#\hfil\hskip24.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{合圖}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{combination diagram}\hfil&&&\cr
\RodInt{46200}&&&&&&46,200&&&&&\cr
\RodInt{6600}&&&\RodInt{3}&&&6,600&&&3&&\cr
\RodInt{660}&&&\RodInt{51}&&&660&&&51&&\cr
\RodInt{33}&&&\RodInt{459}&&&33&&&459&&\cr
&&&\RodInt{41769}&&&&&&41,769&&\cr
}{190pt}{{\color{black!70}四層相對，有者乗之。}\par The 4 rows face each other. Multiply those that have a match.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{率圖}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{rate diagram}\hfil\cr
\RodInt{46200}&&\kern4pt\BoardZh{出率}&46,200&&\kern4pt\BoardEn{rate for the grain taken out}\cr
\RodInt{19800}&&\kern4pt\BoardZh{米率}&19,800&&\kern4pt\BoardEn{rate of the rice}\cr
\RodInt{33660}&&\kern4pt\BoardZh{麥率}&33,660&&\kern4pt\BoardEn{rate of the wheat}\cr
\RodInt{15147}&&\kern4pt\BoardZh{麴率}&15,147&&\kern4pt\BoardEn{rate of the starter}\cr
\RodInt{41769}&&\kern4pt\BoardZh{餘率}&41,769&&\kern4pt\BoardEn{rate of the remainder}\cr
\RodInt{175938}&&\kern4pt\BoardZh{問數}&175,938&&\kern4pt\BoardEn{number in the question}\cr
}{150pt}{{\color{black!70}以問數各乗上五率，得後五實。}\par Multiply each of the 5 rates above by the number in the question to get the 5 dividends that follow.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{定升}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{fixed in sheng}\hfil\cr
\RodInt{8128335600}&&\kern4pt\BoardZh{出實}&8,128,335,600&&\kern4pt\BoardEn{dividend for the grain taken out}\cr
\RodInt{3493572400}&&\kern4pt\BoardZh{米實}&3,493,572,400&&\kern4pt\BoardEn{dividend for the rice}\cr
\RodInt{5922073080}&&\kern4pt\BoardZh{麥實}&5,922,073,080&&\kern4pt\BoardEn{dividend for the wheat}\cr
\RodInt{2664932886}&&\kern4pt\BoardZh{麴實}&2,664,932,886&&\kern4pt\BoardEn{dividend for the starter}\cr
\RodInt{2348754322}&&\kern4pt\BoardZh{餘實}&2,348,754,322&&\kern4pt\BoardEn{remaining dividend}\cr
\RodInt{87969}&&\kern4pt\BoardZh{法}&87,969&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{升}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{sheng}\hfil\cr
\RodInt{92400}&&\kern4pt\BoardZh{出穀}&92,400&&\kern4pt\BoardEn{grain taken out}\cr
\RodInt{34600}&&\kern4pt\BoardZh{得米}&34,600&&\kern4pt\BoardEn{rice found}\cr
\RodInt{67320}&&\kern4pt\BoardZh{易麥}&67,320&&\kern4pt\BoardEn{wheat received in exchange}\cr
\RodInt{30294}&&\kern4pt\BoardZh{踏麴}&30,294&&\kern4pt\BoardEn{starter trodden}\cr
\RodInt{83538}&&\kern4pt\BoardZh{餘穀}&83,538&&\kern4pt\BoardEn{grain left over}\cr
\RodInt{3}&&\kern4pt\BoardZh{米}&3&&\kern4pt\BoardEn{rice}\cr
\RodInt{35802}&&\kern4pt\BoardZh{醖米}&35,802&&\kern4pt\BoardEn{rice for brewing}\cr
\RodInt{7}&&\kern4pt\BoardZh{穀}&7&&\kern4pt\BoardEn{grain}\cr
\RodInt{250614}&&\kern4pt\BoardZh{實}&250,614&&\kern4pt\BoardEn{dividend}\cr
}{150pt}{{\color{black!70}以米三乗餘穀，得下實；以穀七為法除之，得醖米。}\par Multiply the unhusked grain left over by the 3 of rice to get the bottom dividend. Divide by the 7 of unhusked grain to get the rice for brewing.}}%
}{{[this edition: frame 5, row 3: the calculation gives 3,483,572,400; frame 5, row 6: 7,348,754,322; frame 6, row 3: 39,600]}}
\Unit{shushu-043.14}{43.14}{按：術中互乗、進乗、退乗、對乗，皆通分法也。張邱建云：「學者不患乗除之為難，而患通分之為難。」此術曲盡其妙，今各釋於後。}{[Siku editors: The cross-multiplying, forward-multiplying, backward-multiplying, and pairwise-multiplying in the method are all methods of converting fractions. Zhang Qiujian said, ``Learners do not worry about multiplication and division being hard, but about converting fractions being hard.'' This method exhausts its subtleties. We now explain each below.]}
\Unit{shushu-043.15}{43.15}{第一圖互乗：以右上穀七乗左下米一十三，得九十一，應以右下米三除之，方得穀數；今不除，便如得穀數又以米三乗之矣。故以米三乗麴一十一，得三十三，與穀數九十一相當，仍同於麴一十一與米一十三相當也。}{[Siku editors: Diagram 1, cross-multiplication: Multiply the 13 for rice at the bottom left by the 7 for unhusked grain at the top right, giving 91. One should divide by the 3 for rice at the bottom right; only then does one get the amount of unhusked grain. Here we do not divide, so it is just as if we had got the amount of unhusked grain and then multiplied it by the 3 for rice. So multiply the 11 for starter by the 3 for rice, giving 33, which corresponds to the 91 for unhusked grain just as the 11 for starter corresponded to the 13 for rice before.]}
\Unit{shushu-043.16}{43.16}{第二圖：左進乗，自下而上；右退乗，自上而下。左四位連乗至穀，應以右上三位連乗之數除之，得踏麴三十三所用穀數；今不除，為寄右上三位連乗之數為分母。右四位連乘至穀，即如麴三十三所醞穀數，同寄右上三位連乗之數為分母也。併之，即如踏麴用穀、麴所醞穀總數，同寄右上三位連乗之分也。}{[Siku editors: Diagram 2: On the left, multiply as you advance, from bottom to top; on the right, multiply as you move back, from top to bottom. Multiply the 4 entries on the left in succession as far as the unhusked grain. To get the amount of unhusked grain used to tread 33 of starter, one should divide by the product of the 3 upper entries on the right. Here we do not divide, but hold that product of the 3 upper entries on the right in reserve as the denominator. Multiply the 4 entries on the right in succession as far as the unhusked grain, and it is just as if we had the amount of unhusked grain to brew with 33 of starter, with the product of the 3 upper entries on the right likewise held in reserve as the denominator. Add them and it is just as if we had the total of the unhusked grain used in treading the starter and the unhusked grain to brew with it, with the product of the 3 upper entries on the right again held in reserve as their common denominator.]}
\Unit{shushu-043.17}{43.17}{第三圖對乗：左下一位麴數，以前寄分母右上三位連乗之數乗之，即同寄一分母也。左下二位相乗，應以右上第三位除之，得踏麴所用麥數；不除，為寄右上第三位麴數，又以右上二位相乘之數乗之，是應用麥數内同寄右上三位連乘之分母也。左下三位連乘，應以右中二位相乗之數除之，得易麥應用米數；不除，為寄右中二位相乗之數，又以右上第一位米數乗之，是應用米數内同寄右上三位連乗之分母也。右總穀、出穀、餘穀、易米、易麥、踏麴六數，皆同寄一分母，則用以乗除求得數，即與本數無異。故以題中總穀數乗寄分母各數，以寄分母總數除之，即得所求各數也。}{[Siku editors: Diagram 3, multiplying opposite entries: Multiply the amount of starter in the lowest place on the left by the denominator previously held in reserve, the product of the 3 upper entries on the right. Now it too has the same denominator held in reserve. Multiply the 2 lowest entries on the left together. To get the amount of wheat used to tread the starter, one should divide by the third entry from the top on the right. Not dividing holds the amount of starter in that third entry in reserve. Multiply also by the product of the 2 upper entries on the right, and the amount of wheat needed now has the product of the 3 upper entries on the right held in reserve as its denominator too. Multiply the 3 lowest entries on the left in succession. To get the amount of rice needed to exchange for wheat, one should divide by the product of the 2 middle entries on the right. Not dividing holds the product of the 2 middle entries on the right in reserve. Multiply also by the amount of rice in the first entry from the top on the right, and the amount of rice needed now has the product of the 3 upper entries on the right held in reserve as its denominator too. Thus the 6 numbers above, the total unhusked grain, unhusked grain taken out, unhusked grain left over, rice for exchange, wheat received in exchange, and starter trodden, all have one and the same denominator held in reserve. So using them to multiply and divide to find the amounts gives no different result than using the original numbers. Therefore multiply each number whose denominator is held in reserve by the total amount of unhusked grain in the question, and divide by the total whose denominator is held in reserve. That gives each of the quantities sought.]}
\Unit{shushu-043.18}{43.18}{再，此術不獨法之巧，即圖式布置亦皆皆具精義，熟玩之，可以得其往來變通之故。原第三合圖仍斜排，為上圖；第四率圖即各寄寄母數直列，為下圖。今合圖改為正圖，列於右；各得寄母數並列於左。}{[Siku editors: Further, in this method not only is the procedure clever, even the layout and arrangement of the diagrams all, all embody refined meaning. If you study them thoroughly, you can grasp the reasons behind their back-and-forth conversions and transformations. Originally, the third combined diagram was still arranged obliquely as the upper diagram, while the fourth rate diagram simply listed each held, held denominator number vertically as the lower diagram. Now the combined diagram has been changed into an upright diagram and set on the right, and each resulting held-denominator number is set side by side on the left.]}
\Problem{53}{Reckoning the Freight to Be Recovered}
\UnitHead{shushu-043.19}{43.19}{𮅕囘運費}{Reckoning the Freight to Be Recovered}
\Unit{shushu-044.1}{44.1}{問：有江西水運米一十二萬三千四百石，原係鎮江交卸，計水程二千一百三十里，每石水脚錢一貫二百文。今截上件米就池州安頓，池州至鎮江八百八十里。欲收囘不該水脚錢幾何？答曰：收囘錢六萬一千一百七十八貫五百九十一文。}{Question: There are 123,400 dan of rice shipped by water from Jiangxi, originally to be unloaded and handed over at Zhenjiang. The journey by water comes to 2,130 li, and the water freight charge is 1 guan 200 wen per dan. Now the rice just mentioned is stopped short and stored at Chizhou. From Chizhou to Zhenjiang is 880 li. One wishes to recover the water freight charges that are not due. How much is that? Answer: The cash to be recovered is 61,178 guan 591 wen.}
\Unit{shushu-044.2}{44.2}{術曰：以粟米互易求之。置池州至鎮江里數，乗水脚錢，得數又乗運米，為實；以原至鎮江水程為法；除實，得收囘錢。}{Method: Seek it by mutual exchange in Millet and Hulled Grain. Set out the distance in li from Chizhou to Zhenjiang and multiply it by the water freight charge. Multiply that result again by the amount of rice shipped, giving the dividend. Take the original distance by water to Zhenjiang as the divisor. Divide the dividend to get the cash to be recovered.}
\Unit{shushu-044.3}{44.3}{草曰：置池州至鎮江八百八十里，乗毎石水脚錢一貫二百，得一千五十六貫文；又乗運米一十二萬三千四百石，得一億三千三十一萬四百貫文，為實；以原至鎮江水程二千一百三十里為法；除實，得六萬一千一百七十八貫五百九十一文，為收囘錢。}{Working: Set out the 880 li from Chizhou to Zhenjiang and multiply by the water freight charge per dan, 1 guan 200 wen, giving 1,056 guan of cash. Multiply again by the 123,400 dan of rice shipped, giving 130,310,400 guan of cash as the dividend. Take the original distance by water to Zhenjiang, 2,130 li, as the divisor. Divide the dividend, giving 61,178 guan 591 wen as the cash to be recovered.}
\Problem{54}{A Common Price for Three Kinds Combined [Siku editors: This question has no title in the old edition; we have now added one.]}
\UnitHead{shushu-044.4}{44.4}{三合均價{\zhsmall 按舊本此問無題，今増。}}{A Common Price for Three Kinds Combined [Siku editors: This question has no title in the old edition; we have now added one.]}
\Unit{shushu-044.5}{44.5}{問：庫有三色金共五千兩，内八分金一千二百五十兩，兩價四百貫文；七分五釐金一千六百兩，兩價三百七十五貫文；八分五釐金二千一百五十兩，兩價四百二十五貫文。並欲煉為足色，每兩工食藥炭錢三貫文，耗金九百七十二兩五錢。欲知色分及兩價各幾何？答曰：色十分，兩價五百三貫七百二十四文五百三十七分文之二百一十二。}{Question: A treasury has 5,000 liang of gold of three grades in all. Of this, 1,250 liang is gold of 8 fen, priced at 400 guan of cash per liang; 1,600 liang is gold of 7 fen 5 li, priced at 375 guan of cash per liang; and 2,150 liang is gold of 8 fen 5 li, priced at 425 guan of cash per liang. One wants to refine it all to full fineness. Labor, food, refining agents, and charcoal cost 3 guan of cash per liang, and 972 liang 5 qian of gold is lost. One wishes to know what the fineness and the price per liang are. Answer: The fineness is 10 fen, and the price per liang is 503 guan \(724\tfrac{212}{537}\) wen.}
\Unit{shushu-044.6}{44.6}{術曰：以方田及粟米求之。置共數，以耗減之，餘為法；以三色分數各乗兩數，併之，為色分實；以三色價數各乗兩數，為寄；以工藥價乗共金，併寄，共為價實。二實皆如法而一，即各得。}{Method: Seek it by Rectangular Fields and Millet and Hulled Grain. Set out the total and subtract the loss from it. The remainder is the divisor. Multiply the amount in liang of each of the 3 grades by its fineness in fen and add the products for the dividend for fineness. Multiply the amount in liang of each of the 3 grades by its price and hold the products in reserve. Multiply the total gold by the price of labor and refining agents and add it to what is held in reserve. The sum is the dividend for price. Divide the 2 dividends by the divisor, and that gives each result.}
\Unit{shushu-044.7}{44.7}{草曰：置共金五千兩，減耗九百七十二兩五錢外，餘四千二十七兩五錢，為法。次置一千二百五十兩，乘八分，得一萬分於上；置一千六百兩，以七分五釐乗之，得一萬二千分，加上；置二千一百五十兩，乗八分五釐，得一萬八千二百七十五分，又加上；共得四萬二百七十五分，為分實。次置一千二百五十兩，乗四百貫，得五十萬貫，為寄；次置一千六百兩，乘價三百七十五貫，得六十萬貫，加寄；次置二千一百五十兩，乗價四百二十五貫，得九十一萬三千七百五十貫，又加寄；次置共金五千兩，乗工藥錢三貫，得一萬五千貫，又加寄；共得二百二萬八千七百五十貫，為貫實。二實並如法四千二十七兩五錢而一，得其色一十分；其價每兩得五百三貫七百二十四文，不盡一貫五百九十，與法求等，得七十五，俱約之，為五百三十七文之二百一十二。}{Working: Set out the total of 5,000 liang of gold. Subtract the loss of 972 liang 5 qian, leaving 4,027 liang 5 qian as the divisor. Next set out 1,250 liang and multiply by 8 fen, giving 10,000 fen at the top. Set out 1,600 liang and multiply by 7 fen 5 li, giving 12,000 fen, which you add at the top. Set out 2,150 liang and multiply by 8 fen 5 li, giving 18,275 fen, which you also add at the top. This gives 40,275 fen in all as the dividend in fen. Next set out 1,250 liang and multiply by 400 guan, giving 500,000 guan, to hold in reserve. Next set out 1,600 liang and multiply by the price of 375 guan, giving 600,000 guan, which you add to what is held in reserve. Next set out 2,150 liang and multiply by the price of 425 guan, giving 913,750 guan, which you also add to what is held in reserve. Next set out the total of 5,000 liang of gold and multiply by the charge of 3 guan for labor and refining agents, giving 15,000 guan, which you also add to what is held in reserve. This gives 2,028,750 guan in all as the dividend in guan. Divide the 2 dividends by the divisor, 4,027 liang 5 qian. The fineness comes to 10 fen. The price per liang comes to 503 guan 724 wen, with a remainder of 1 guan 590 wen. Seek the common measure with the divisor, giving 75, and reduce both by it, making 212 out of 537 wen.}
\UnitTag{shushu-044.8}{44.8}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{上}\hfil&\RodInt{5000}&&\kern4pt\BoardZh{共金}&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{top}\hfil&5,000&&\kern4pt\BoardEn{all the gold}\cr
\multispan3\BoardStrut\hfil\BoardZh{中}\hfil&\RodInt{972}&\RodFrac{5}&\kern4pt\BoardZh{兩\ 耗}&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{middle}\hfil&972&.5&\kern4pt\BoardEn{liang, loss}\cr
\multispan3\BoardStrut\hfil\BoardZh{下}\hfil&\RodInt{4027}&\RodFrac{5}&\kern4pt\BoardZh{兩\ 法}&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{bottom}\hfil&4,027&.5&\kern4pt\BoardEn{liang, divisor}\cr
}{190pt}{{\color{black!70}中減上，得下法。}\par Subtract the middle from the top to get the divisor at the bottom.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10000}&&\kern4pt\BoardZh{上分}&10,000&&\kern4pt\BoardEn{fen at the top}\cr
\RodInt{1250}&&\kern4pt\BoardZh{兩\ 八分金}&1,250&&\kern4pt\BoardEn{liang, gold of 8 fen}\cr
\RodInt{8}&&\kern4pt\BoardZh{分\ 下}&8&&\kern4pt\BoardEn{fen; parts, bottom}\cr
}{150pt}{{\color{black!70}中乗下得上。}\par Multiply the bottom by the middle to get the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10000}&&\kern4pt\BoardZh{上分}&10,000&&\kern4pt\BoardEn{fen at the top}\cr
\RodInt{12000}&&\kern4pt\BoardZh{分\ 得}&12,000&&\kern4pt\BoardEn{fen; parts, found}\cr
\RodInt{1600}&&\kern4pt\BoardZh{兩\ 七分半金}&1,600&&\kern4pt\BoardEn{liang, gold of 7 \(\frac{1}{2}\) fen}\cr
\RodInt{75}&&\kern4pt\BoardZh{分}&75&&\kern4pt\BoardEn{fen; parts}\cr
}{150pt}{{\color{black!70}次乗下得副，以併上。}\par Multiply the bottom by the next to get the side, and add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{22000}&&\kern4pt\BoardZh{上分}&22,000&&\kern4pt\BoardEn{fen at the top}\cr
\RodInt{18275}&&\kern4pt\BoardZh{分\ 得}&18,275&&\kern4pt\BoardEn{fen; parts, found}\cr
\RodInt{2150}&&\kern4pt\BoardZh{兩\ 八分半金}&2,150&&\kern4pt\BoardEn{liang, gold of 8 \(\frac{1}{2}\) fen}\cr
\RodInt{85}&&\kern4pt\BoardZh{分}&85&&\kern4pt\BoardEn{fen; parts}\cr
}{150pt}{{\color{black!70}次乗下得副，以併上。}\par Multiply the bottom by the next to get the side, and add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{40275}&&\kern4pt\BoardZh{分\ 色分實}&40,275&&\kern4pt\BoardEn{fen; parts, dividend of the fineness}\cr
\RodInt{500000000}&&\kern4pt\BoardZh{文\ 寄}&500,000,000&&\kern4pt\BoardEn{wen, reserve}\cr
\RodInt{1250}&&\kern4pt\BoardZh{兩\ 八分金}&1,250&&\kern4pt\BoardEn{liang, gold of 8 fen}\cr
\RodInt{400000}&&\kern4pt\BoardZh{文\ 八分價}&400,000&&\kern4pt\BoardEn{wen, price of the 8 fen}\cr
}{150pt}{{\color{black!70}次乗下得副。}\par Multiply the bottom by the next to get the side.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{500000000}&&\kern4pt\BoardZh{文\ 寄}&500,000,000&&\kern4pt\BoardEn{wen, reserve}\cr
\RodInt{600000000}&&\kern4pt\BoardZh{文\ 得}&600,000,000&&\kern4pt\BoardEn{wen, found}\cr
\RodInt{1600}&&\kern4pt\BoardZh{七分半金}&1,600&&\kern4pt\BoardEn{gold of 7 \(\frac{1}{2}\) fen}\cr
\RodInt{375000}&&\kern4pt\BoardZh{文\ 七分價}&375,000&&\kern4pt\BoardEn{wen, price of the 7 fen}\cr
}{150pt}{{\color{black!70}次乗下得副，併上。}\par Multiply the bottom by the next to get the side. Add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1100000000}&&\kern4pt\BoardZh{寄}&1,100,000,000&&\kern4pt\BoardEn{reserve}\cr
\RodInt{96375000}&&\kern4pt\BoardZh{文\ 得}&96,375,000&&\kern4pt\BoardEn{wen, found}\cr
\RodInt{2150}&&\kern4pt\BoardZh{兩\ 八分半金}&2,150&&\kern4pt\BoardEn{liang, gold of 8 \(\frac{1}{2}\) fen}\cr
\RodInt{425000}&&\kern4pt\BoardZh{文\ 八分半價}&425,000&&\kern4pt\BoardEn{wen, price of the 8 \(\frac{1}{2}\) fen}\cr
}{150pt}{{\color{black!70}次乗下得副，併上。}\par Multiply the bottom by the next to get the side. Add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2023750000}&&\kern4pt\BoardZh{寄}&2,023,750,000&&\kern4pt\BoardEn{reserve}\cr
\RodInt{15000000}&&\kern4pt\BoardZh{文\ 得}&15,000,000&&\kern4pt\BoardEn{wen, found}\cr
\RodInt{5000}&&\kern4pt\BoardZh{共金}&5,000&&\kern4pt\BoardEn{all the gold}\cr
\RodInt{3000}&&\kern4pt\BoardZh{文\ 工藥錢}&3,000&&\kern4pt\BoardEn{wen, charge for labor and refining agents}\cr
}{150pt}{{\color{black!70}次乗下得副，併上。}\par Multiply the bottom by the next to get the side. Add it to the top.}}%
\BoardFit{\BoardMark{o8}\BoardBend{l8.0.0}{l8.2.0}{o8}\BoardBend{l8.1.0}{l8.2.0}{o8}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l8.0.0}\RodInt{40275}&&\kern4pt\BoardZh{分\ 色實}\BoardMark{r8.0.0}&40,275&&\kern4pt\BoardEn{fen; parts, dividend of the fineness}\cr
\BoardMark{l8.1.0}\RodInt{2038750000}&&\kern4pt\BoardZh{文\ 價實}\BoardMark{r8.1.0}&2,038,750,000&&\kern4pt\BoardEn{wen, dividend for the price}\cr
\BoardMark{l8.2.0}\RodInt{4027}&\RodFrac{5}&\kern4pt\BoardZh{兩\ 法}\BoardMark{r8.2.0}&4,027&.5&\kern4pt\BoardEn{liang, divisor}\cr
\RodInt{10}&&\kern4pt\BoardZh{分\ 金色}&10&&\kern4pt\BoardEn{fen; parts, fineness of the gold}\cr
\RodInt{503724}&&\kern4pt\BoardZh{文\ 兩價}&503,724&&\kern4pt\BoardEn{wen, price of a liang}\cr
\RodInt{1590}&&\kern4pt\BoardZh{文\ 不盡}&1,590&&\kern4pt\BoardEn{wen, remainder}\cr
\RodInt{40275}&&\kern4pt\BoardZh{法}&40,275&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{}}%
}{{[this edition: frame 7, row 2: the calculation gives 913,750,000; frame 8, row 1: 2,013,750,000; frame 9, row 2: 2,028,750,000]}}
\Unit{shushu-044.10}{44.10}{其色實餘盡，得一十分，為金色；其價除得五百三貫七百二十四文，為十分金毎兩價；不盡一貫五百九十文，與法求等，得七半，俱以約之，為五百三十七分文之二百一十二。}{The dividend for fineness divides without remainder, giving 10 fen as the fineness of the gold. Dividing for the price gives 503 guan 724 wen as the price per liang of gold of 10 fen. There is a remainder of 1 guan 590 wen. Seek the common measure with the divisor, giving \(7\tfrac{1}{2}\), and reduce both by it to get \(\tfrac{212}{537}\) wen.}
\UnitEnd{shushu-044.11}{44.11}{《數學九章》卷六下}{Mathematical Treatise in Nine Sections, Volume 6, Part 2}
\Chapter{14}{卷七上}{Volume 7, Part 1. Construction (\emph{yingjian})}{Volume 7, Part 1. Construction (yingjian)}{Volume 7, Part 1. Construction (\emph{yingjian})}
\Unit{shushu-045.1}{45.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-045.2}{45.2}{《數學九章》卷七上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 7, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-045.3}{45.3}{營建}{Construction}
\Problem{55}{Reckoning the Construction of an Observatory}
\UnitHead{shushu-045.4}{45.4}{計作清臺}{Reckoning the Construction of an Observatory}
\Unit{shushu-045.5}{45.5}{問：剏築清臺一所，正高一十二丈，上廣五丈，袤七丈，下廣一十五丈，袤一十七丈，其袤當東西，廣當南北。秋程人日行六十里，里法三百六十步。钁土、鍬土每工各二百尺，築土每工九十尺。每擔土壤一尺三寸，徃來一百六十步，内四十步上下棚道。築高至少半，其棚道三當平道五；至中半，三當七；至太半，二當五。踟蹰之間，十加一；載輸之間，二十步，定一返。今甲、乙、丙三縣差夫：甲縣附郭，税力一十三萬三千八百六十六；乙縣去臺所一百二十里，税力二十三萬七千九百八十四；丙縣去臺所一百八十里，税力三十一萬二千三百五十四。俱以道里逺近、税力多少均科之。}{Question: A new observatory is to be built, 12 zhang in vertical height. Its upper breadth is 5 zhang and its upper length 7 zhang; its lower breadth is 15 zhang and its lower length 17 zhang. The length runs east to west, and the breadth south to north. The autumn travel quota is 60 li per person per day; the li conversion factor is 360 bu. Breaking up earth with a mattock and shoveling it have quotas of 200 cubic chi each per workday; ramming earth has a quota of 90 cubic chi per workday. Each load of loose earth is 1 chi 3 cun. The round trip is 160 bu, of which 40 bu are up and down a scaffold ramp. When construction reaches the lesser half of the height, 3 on the scaffold ramp count as 5 on the level way; when it reaches the middle half, 3 count as 7; when it reaches the greater half, 2 count as 5. For delays, add 1 for every 10; for loading and unloading, allow 20 bu. This fixes the length of one round trip. Laborers are now to be levied from the 3 counties A, B, and C. County A is attached to the prefectural seat and has a tax assessment weight of 133,866. County B is 120 li from the site and has a tax assessment weight of 237,984. County C is 180 li from the site and has a tax assessment weight of 312,354. Apportion the levy fairly among them all according to their distances and assessment weights.}
\Unit{shushu-045.6}{45.6}{臺下舖石脚七層。先用甎砌臺身，次用甎疊砌轉道，周圍五帶，並濶六尺。須令南北二平道、東西三峻道相間。始自臺之艮隅，於東外道向南順升，由巽隅以西左轉，週迴厯北，復東，再升東裏道，至巽隅，乃登臺頂。其東裏道艮隅與北平道兩隅及西道乾隅之高，皆以強半；其西道坤隅與南道兩隅、東外道巽隅之高，皆以五分之二。峻道毎級履高六寸。其東裏道級數取弱半，東外道級數取五分之二，西道級數取強半。石長五尺，濶二尺，厚五寸；甎長一尺二寸，濶六寸，厚二寸五分。欲知土積、定一返步、毎工人到土及總用功、各縣起夫、甎石、峻平道髙長、級數、踏蹤各幾何？}{Lay 7 courses of stone footing under the platform. First face the body of the platform with brick, then build the winding way in courses of brick, in 5 stretches around the platform, all 6 chi wide. The 2 level ways on the south and north must alternate with the 3 steep ways on the east and west. Start at the northeast corner of the platform and go up the outer east way heading south. From the southeast corner, turn left toward the west, go around by the north, and then head east again. Climb the inner east way to the southeast corner, and so reach the top of the platform. The heights at the northeast corner of the inner east way, at both corners of the north level way, and at the northwest corner of the west way are all the strong half. The heights at the southwest corner of the west way, at both corners of the south way, and at the southeast corner of the outer east way are all \(\tfrac{2}{5}\). Every step on a steep way has a rise of 6 cun. For the number of steps take the weak half on the inner east way, \(\tfrac{2}{5}\) on the outer east way, and the strong half on the west way. Each stone is 5 chi long, 2 chi wide, and 5 cun thick; each brick is 1 chi 2 cun long, 6 cun wide, and 2 cun 5 fen thick. One wishes to know how much earth there is, how many bu make up the adjusted round trip, how much earth each laborer delivers per workday and how much labor is needed in all, how many laborers each county must raise, how many bricks and stones are needed, and what the heights and lengths, numbers of steps, and tread depths of the steep and level ways are.}
\Unit{shushu-045.7}{45.7}{答曰：土積一百五十四萬尺。定一返二百步一十八分步之五。{\zhsmall 按：此條起共十一條數皆誤。}毎工人到土一百四十尺七百二十一分尺之一百四十八。總用工四萬五千六百八十六工。甲縣差一萬七千一百三十二工，乙縣差一萬五千二百二十九工，丙縣差一萬三千三百二十五工。石四千三百一十七片。甎一百一十四萬二千二十四片。東裏道峻，艮隅高九丈，巽隅高一十一丈九尺四寸，級五十踏，踏蹤二尺二寸九分。東外道峻，艮隅高六寸，巽隅高四丈八尺，級八十踏，踏蹤二尺一寸五分。西峻道坤隅高四丈八尺，乾隅高九丈，級七十踏，踏蹤二尺一寸四分寸之九。南平道高四丈八尺。北平道九丈。}{Answer: The volume of earth is 1,540,000 cubic chi. The adjusted round trip is \(200\tfrac{5}{18}\) bu. [Siku editors: This entry and the 10 that follow it are all in error.] A laborer delivers \(140\tfrac{148}{721}\) cubic chi of earth per workday. The total labor is 45,686 workdays. County A supplies 17,132 workdays, county B 15,229 workdays, and county C 13,325 workdays. There are 4,317 stone slabs and 1,142,024 bricks. On the inner east steep way the northeast corner is 9 zhang high and the southeast corner 11 zhang 9 chi 4 cun high. There are 50 steps, with a tread depth of 2 chi 2 cun 9 fen. On the outer east steep way the northeast corner is 6 cun high and the southeast corner 4 zhang 8 chi high. There are 80 steps, with a tread depth of 2 chi 1 cun 5 fen. On the west steep way the southwest corner is 4 zhang 8 chi high and the northwest corner 9 zhang high. There are 70 steps, with a tread depth of 2 chi 1 cun, and \(\tfrac{9}{4}\) cun {\zhsmall [this edition: 2 chi and \(\tfrac{9}{14}\) cun, as on the board of the treads]}. The south level way is 4 zhang 8 chi high. The north level way is 9 zhang high.}
\Unit{shushu-045.8}{45.8}{按：右答數中，惟第一條土積、未二條南北平道高三數無誤，餘數俱有誤處。其所以不合之故，具詳草後。}{[Siku editors: Among the preceding answer numbers, only three numbers are without error: the first item, the volume of earth, and the last two items {\zhsmall [this edition: print: \mbox{未,} for \mbox{末,} last]}, the heights of the south and north flat roadways. All the remaining numbers have errors. The reasons why they fail to agree are set out in full detail after the working.]}
\Unit{shushu-045.9}{45.9}{術曰：以啇功求之，均輸入之。倍臺上袤，加下袤，乗上廣，為寄；倍下袤，加上袤，乗下廣，併寄，乗高，為土率；如六而一，得堅積。以築工尺為法，除堅積，得築工。以穿率乗堅積為實，以堅率乗钁鍬工尺，半之，為鍬法，除實，得钁鍬共工。以壤率因堅積，如堅率而一，為壤積。}{Method: Seek it by Assessing Labor, entering it by Fair Transport. Double the upper length of the platform, add the lower length, multiply by the upper breadth, and set the result aside. Double the lower length, add the upper length, multiply by the lower breadth, add what was set aside, and multiply by the height. This is the earth rate. Divide by 6 to get the volume of rammed earth. Take the ramming quota in cubic chi as the divisor and divide the volume of rammed earth by it to get the workdays for ramming. Multiply the volume of rammed earth by the excavation rate for the dividend. Multiply the mattock and shovel quota in cubic chi by the rammed-earth rate and halve the result for the shoveling divisor. Divide the dividend by it to get the workdays for mattock and shovel together. Multiply the volume of rammed earth by the loose-earth rate and divide by the rammed-earth rate to get the volume of loose earth.}
\Unit{shushu-045.10}{45.10}{求負土者：先列全分及等至高諸母子，以母互乗諸子，為寄左行；以諸母相乗，為寄母。次列棚道全分及所當鮮母衍子，以鮮母互乗衍子，為左行；以鮮母相乗，以乗寄，得數，又以列位乗之，為總母。以左右兩行諸子對乗之，併之，為總子。其總母求等約之，為定母子。以定子乘棚道為次，以定母乗平道，加次，又以踟蹰之數身下加之；又以載輸步乗定母，併次，為統數。以定母除統，得定一返步，亦為列土法。{\zhsmall 有分復通為法。}置程里通步，乗擔土尺，有歩母則又以步母乗之，為到實。實如法而一，得每工人到土，亦為壤法。以除壤積，得負土工。併前鍬、築二工，為總用工。}{To find the labor for carrying the earth, first set out the fraction for the whole and the denominators and numerators for the heights reached at the different stages. Cross-multiply the denominators with the numerators and set the results aside in the left column. Multiply the denominators together for the denominator set aside. Next set out the fraction for the whole scaffold ramp and the corresponding reduced denominators and extension numerators. Cross-multiply the reduced denominators with the extension numerators to make the left column. Multiply the reduced denominators together, multiply the result by the denominator set aside, then multiply by the number of places for the total denominator. Multiply the numerators in the left and right columns in pairs and add the products for the total numerator. Seek the common measure for the total denominator and reduce to get the definite denominator and numerator. Multiply the scaffold-ramp distance by the definite numerator and put the result in the next place. Multiply the level distance by the definite denominator and add it to the next place; then add the allowance for delays under the number itself. Multiply the bu for loading and unloading by the definite denominator as well, and add the result into the next place for the combined number. Divide the combined number by the definite denominator to get the bu in an adjusted round trip. This is also the divisor for reckoning the earth. (If there is a fraction, convert it back for the divisor.) Set out the travel quota in li, convert it to bu, and multiply by the chi of earth per load. If the bu have a denominator, multiply by that denominator as well for the delivery dividend. Divide the dividend by the divisor to get the earth delivered by one laborer per workday, which is also the loose-earth divisor. Divide the volume of loose earth by it to get the workdays for carrying earth. Add the two earlier kinds of work, shoveling and ramming, to get the total labor needed.}
\Unit{shushu-045.11}{45.11}{以各縣日程數約税力，各得力率，副併為科法。以共用工乗未併者，各為科實。實如法而一，各得縣夫。}{Divide each county's tax assessment weight by its number of days' journey to get each assessment-weight rate. Set them out on the side and sum them as the levy divisor. Multiply the unsummed rates by the combined workdays to make each levy dividend. Divide each dividend by the divisor to get each county's laborers.}
\Unit{shushu-045.12}{45.12}{求甎者：倍轉道濶，遍加臺上下廣袤，變名上下濶長。以甎厚加臺高，為臺直。次列甎石長濶厚，各相乗，為甎石積法。通廣袤如法，乃倍上長，加下長，乗上濶，為寄；次倍下長，加上長，乗濶，併寄，共乗直，得數減土率，除如六而一，為泛。}{To find the bricks, double the width of the winding way and add it to each of the upper and lower breadths and lengths of the platform. Rename the results the upper and lower widths and lengths. Add the brick thickness to the platform height for the platform's vertical height. Next set out the lengths, widths, and thicknesses of the bricks and stones. Multiply each set together for the brick and stone volume divisors. Convert the breadths and lengths to match the divisors. Then double the upper length, add the lower length, multiply by the upper width, and set the result aside. Next double the lower length, add the upper length, multiply by the width, add what was set aside, and multiply the sum by the vertical height. Subtract the earth rate from the result and divide by 6 for the preliminary volume.}
\Unit{shushu-045.13}{45.13}{置南北道高子，各乗臺高為實，如各母而一，得五道諸隅高。以北道高減臺，餘為上停高；以南道高減北道高，餘為中停高；命南道高為下停高。以履寸除諸高，得級數。以上長減下長，餘半之，為勾。以勾乗南道高為實，如臺高而一，得底率。以底率減下長，餘為底股。以外道級數約底股，得外道踏蹤。又以底率減底股，餘為中股。以勾乗中停高為實，如臺高而一，得中率。以中率減中股，餘為上股。以西道級除上股，得西道踏蹤。以勾乗上停高為實，如臺高而一，得中率。以中率減中股，餘為上股。以西道級除上股，得西道踏級。以勾乗上停高為實，如臺高而一，得上率。以上率併中率，共減上股，餘為實，如裏道級而一，得裏道踏蹤。}{Set out the height numerators for the south and north ways. Multiply each by the platform height for its dividend and divide by its own denominator to get the corner heights of the 5 ways. Subtract the height of the north way from the platform height. The remainder is the upper stage height. Subtract the height of the south way from that of the north way. The remainder is the middle stage height. Call the height of the south way the lower stage height. Divide the heights by the step rise in cun to get the numbers of steps. Subtract the upper length from the lower length and halve the remainder for the base. Multiply the base by the height of the south way for the dividend and divide by the platform height to get the bottom rate. Subtract the bottom rate from the lower length, leaving the bottom altitude. Divide the bottom altitude by the number of steps on the outer way to get its tread depth. Now subtract the bottom rate from the bottom altitude, leaving the middle altitude. Multiply the base by the middle stage height for the dividend and divide by the platform height to get the middle rate. Subtract the middle rate from the middle altitude, leaving the upper altitude. Divide the upper altitude by the number of steps on the west way to get its tread depth. Multiply the base by the upper stage height for the dividend and divide by the platform height to get the middle rate. Subtract the middle rate from the middle altitude, leaving the upper altitude. Divide the upper altitude by the number of steps on the west way to get the tread of a step on that way. {\zhsmall [this edition: the last three steps stand twice in the print]} Multiply the base by the upper stage height for the dividend and divide by the platform height to get the upper rate. Add the upper and middle rates and subtract their sum from the upper altitude. Take the remainder as the dividend and divide by the number of steps on the inner way to get its tread depth.}
\Unit{shushu-045.14}{45.14}{次以道濶併下長為補，以南北道高併臺高乗補，為需。次上廣減下廣，餘為址。以址乗南道高為實，以臺高除之，得數減下廣，餘為南道長。以南長併下廣，乗南道高，加需。又以址乗北道高為實，以臺高除之，得數減下廣，餘為北道長。以北道長併下廣，乗北道高，又加需，共乗半道濶，得數併泛，為共率。以基脚層數乗石版厚，為基高。次倍道濶，併下濶，乗下長，為基率。次以下廣乗下袤，減基率，餘乗基高，為石率。以石率減共率，餘為甎率。以甎積法除甎率，得甎數；以石級積法除石率，得石版數。臺圖{\zhsmall 按：此圖舊本在術前，今移於術後。}}{Next add the width of the way to the lower length for the supplement. Add the heights of the south and north ways to the platform height and multiply the supplement by the sum for the requirement. Next subtract the upper breadth from the lower breadth, leaving the breadth difference. Multiply the breadth difference by the south way's height for the dividend and divide by the platform height. Subtract the result from the lower breadth, leaving the length of the south way. Add the south length to the lower breadth, multiply by the height of the south way, and add this into the requirement. Multiply the breadth difference by the north way's height for the dividend and divide by the platform height. Subtract the result from the lower breadth, leaving the length of the north way. Add the length of the north way to the lower breadth and multiply by the height of the north way. Add this into the requirement as well and multiply the whole by half the width of the way. Add the result to the preliminary volume for the combined rate. Multiply the number of courses in the footing by the thickness of a stone slab for the footing height. Next double the width of the way, add the lower width, and multiply by the lower length for the footing rate. Then multiply the lower breadth by the lower length, subtract this from the footing rate, and multiply the remainder by the footing height for the stone rate. Subtract the stone rate from the combined rate, leaving the brick rate. Divide the brick rate by the brick volume divisor to get the number of bricks; divide the stone rate by the stone-course volume divisor to get the number of slabs. Diagram of the platform [Siku editors: In the old edition this diagram stood before the method. We have now moved it after the method.]}
\Diagram{\begin{tikzpicture}[x=3mm,y=3mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.8pt] (-0.6,0) -- (17,0) -- (12.8105,8.6625) -- (12.6125,9.1125) -- (2.5125,9.1125);
\draw[line width=.8pt] (12.8105,8.6625) -- (2.1105,8.6625) -- (0,0);
\draw[line width=.8pt] (12.0125,9.1125) -- (10.35,12.15) -- (3.35,12.15) -- (2.5125,9.1125);
\draw[line width=.8pt] (3.35,12.15) -- (1.7,15.9) -- (8.7,15.9) -- (10.35,12.15);
\draw[line width=.8pt] (2.1105,8.6625) -- (1.1,15.9) -- (1.7,15.9);
\draw[line width=.8pt] (2.5125,9.1125) -- (1.898,15.45);
\draw[line width=.8pt] (1.298,15.45) -- (1.898,15.45);
\draw[line width=.8pt] (-0.6,0) -- (-3.088,13.56) -- (-5.748,11.7) -- (-0.6,0);
\draw[line width=.8pt] (-0.2,0) -- (-2.29,13.11) -- (1.1,15.9);
\draw[line width=.8pt] (-3.088,13.56) -- (-2.488,13.56) -- (-2.29,13.11);
\draw[line width=.8pt] (-2.89,13.11) -- (-2.29,13.11);
\node at (5.2,16.8) {南};
\node at (6.85,12.95) {北};
\node at (10.425,14.025) {西};
\node at (3.275,14.025) {東};
\end{tikzpicture}}{The platform, seen from the north and from above. 南 south, 北 north, 東 east, 西 west. The outer way rises along the east side to the level way on the south; the west way, not seen, leads on to the level way on the north, and the inner way rises along the east side to the top.}
\Unit{shushu-045.15}{45.15}{草曰：倍上袤七丈，得一十四；加下袤一十七丈，得三十四丈；加上袤七丈，得四十一；乗下廣一十五丈，得六百一十五；併寄，得七百七十；乗高一十二丈，得九千二百四十丈，為土率。以六除率，一千五百四十丈。以千尺通之{\zhsmall 按：舊本誤為十八通之，今改正。}，為一百五十四萬尺，堅積。以築工九十尺除之，得一萬七千一百一十一工九分工之一，為築工。次以穿率四因堅積，得六百一十六萬尺，為實；以堅率三因钁鍬工二百尺，得六百尺，為法；除實，得一萬二百六十六工三分工之二，為穿工。次以壤率五因堅積，得七百七十萬尺，為壤積，以三為母。具圖如後。}{Working: Double the upper length of 7 zhang, giving 14. Add the lower length of 17 zhang, giving 34 zhang {\zhsmall [this edition: words are missing: 14 and 17 are 31, times the upper breadth 5 gives 155, kept; twice the lower length 17 gives 34]}. Add the upper length of 7 zhang, giving 41, and multiply by the lower breadth of 15 zhang, giving 615. Add what was set aside to get 770 and multiply by the height of 12 zhang, giving 9,240 cubic zhang for the earth rate. Divide the rate by 6, giving 1,540 cubic zhang. Convert it at 1,000 cubic chi to the cubic zhang [Siku editors: The old edition mistakenly had it converted at 18; we have now corrected it.] to get 1,540,000 cubic chi, the volume of rammed earth. Divide it by the ramming quota of 90 cubic chi to get \(17{,}111\tfrac{1}{9}\) workdays for ramming. Next multiply the volume of rammed earth by the excavation rate of 4, giving 6,160,000 cubic chi for the dividend. Multiply the 200 cubic chi per workday for mattock and shovel by the rammed-earth rate of 3, giving 600 cubic chi for the divisor {\zhsmall [this edition: the method halves this, for digging and shovelling]}. Divide the dividend to get \(10{,}266\tfrac{2}{3}\) workdays for excavation. Next multiply the volume of rammed earth by the loose-earth rate of 5, giving 7,700,000 cubic chi for the volume of loose earth, with 3 as denominator. The diagrams follow.}
\Board{土積圖\quad\emph{Diagram of the earth volumes}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9240}&&\kern4pt\BoardZh{丈\ 土率}&9,240&&\kern4pt\BoardEn{zhang, earth rate}\cr
\RodInt{1540000}&&\kern4pt\BoardZh{尺\ 堅積}&1,540,000&&\kern4pt\BoardEn{chi, volume of rammed earth}\cr
\RodInt{7700000}&&\kern4pt\BoardZh{尺\ 壤積}&7,700,000&&\kern4pt\BoardEn{chi, volume of loose earth}\cr
\RodInt{3}&&\kern4pt\BoardZh{壤母}&3&&\kern4pt\BoardEn{denominator of the loose earth}\cr
}{150pt}{}}%
}{}
\Board{土工圖\quad\emph{Diagram of the workdays for the earthwork}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17111}&&\kern4pt\BoardZh{築上}&17,111&&\kern4pt\BoardEn{ramming, above}\cr
\RodInt{1}&&\kern4pt\BoardZh{子}&1&&\kern4pt\BoardEn{numerator}\cr
\RodInt{9}&&\kern4pt\BoardZh{母}&9&&\kern4pt\BoardEn{denominator}\cr
\RodInt{10266}&&\kern4pt\BoardZh{穿下}&10,266&&\kern4pt\BoardEn{excavation, below}\cr
\RodInt{2}&&\kern4pt\BoardZh{子}&2&&\kern4pt\BoardEn{numerator}\cr
\RodInt{3}&&\kern4pt\BoardZh{母}&3&&\kern4pt\BoardEn{denominator}\cr
}{150pt}{}}%
}{}
\UnitCont{求負土者，先列全分一分之一{\zhsmall 按：法自此誤。}，及築至高少半係三分之一，中半係二分之一，大半係三分之二，作兩行。}{To find the labor for carrying earth, first set out the fraction for the whole, \(\tfrac{1}{1}\) [Siku editors: The method is wrong from this point], along with the heights reached in building: the lesser half, which is \(\tfrac{1}{3}\), the middle half, which is \(\tfrac{1}{2}\), and the greater half, which is \(\tfrac{2}{3}\). Set them out in two columns.}
\Board{築高分母圖\quad\emph{Diagram of the denominators for the ramming heights}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&\kern4pt\BoardZh{上子}&\RodInt{3}&&\kern4pt\BoardZh{太半母}&2&&\kern4pt\BoardEn{top, numerator}&3&&\kern4pt\BoardEn{denominator of the greater half}\cr
\RodInt{1}&&\kern4pt\BoardZh{副子}&\RodInt{2}&&\kern4pt\BoardZh{中半母}&1&&\kern4pt\BoardEn{side, numerator}&2&&\kern4pt\BoardEn{denominator of the middle half}\cr
\RodInt{1}&&\kern4pt\BoardZh{次子}&\RodInt{3}&&\kern4pt\BoardZh{少半母}&1&&\kern4pt\BoardEn{next, numerator}&3&&\kern4pt\BoardEn{denominator of the lesser half}\cr
\RodInt{1}&&\kern4pt\BoardZh{下子}&\RodInt{1}&&\kern4pt\BoardZh{全分母}&1&&\kern4pt\BoardEn{bottom, numerator}&1&&\kern4pt\BoardEn{denominator of the whole}\cr
}{190pt}{}}%
}{}
\Unit{shushu-045.16}{45.16}{乃以右行母互乗左行子：左上得一十二，副位得九，次得六，下得一十八。乃變右行名為寄子。以諸母相乗，得一十八，為寄母。具圖如後。}{Now cross-multiply the denominators in the right column with the numerators in the left. On the left the top gives 12, the side place 9, the next 6, and the bottom 18. Now rename the right column the numerators set aside. Multiply the denominators together to get 18 for the denominator set aside. The diagram follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&\RodInt{18}&&\kern4pt\BoardZh{寄母}&12&&&18&&\kern4pt\BoardEn{denominator set aside}\cr
\RodInt{9}&&&&&&9&&&&&\cr
\RodInt{6}&&&&&&6&&&&&\cr
\RodInt{18}&&&&&&18&&&&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-045.17}{45.17}{次以棚道全分及所當鮮母衍子：三當五，及三當七，并二當五。}{Next take the fraction for the whole scaffold ramp and the corresponding reduced denominators and extension numerators: 3 counts as 5, 3 counts as 7, and 2 counts as 5.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip3.8pt\hfil#&#\hfil&#\hfil\hskip3.8pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip27.1pt\hfil#&#\hfil&#\hfil\hskip27.1pt}{\multispan3\BoardStrut\hfil\BoardZh{上}\hfil&\RodInt{5}&&&\RodInt{2}&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{top}\hfil&5&&&2&&\cr
\multispan3\BoardStrut\hfil\BoardZh{副}\hfil&\RodInt{7}&&&\RodInt{3}&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{side}\hfil&7&&&3&&\cr
\multispan3\BoardStrut\hfil\BoardZh{次}\hfil&\RodInt{5}&&&\RodInt{3}&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{next}\hfil&5&&&3&&\cr
\multispan3\BoardStrut\hfil\BoardZh{下}\hfil&\RodInt{1}&&\kern4pt\BoardZh{衍子}&\RodInt{1}&&\kern4pt\BoardZh{全分}&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{bottom}\hfil&1&&\kern4pt\BoardEn{extension numerators}&1&&\kern4pt\BoardEn{whole}\cr
&&&\multispan3\kern14pt\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{鮮母右行}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{reduced denominators, right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-045.18}{45.18}{乃以右行鮮母互乗左行衍子：上得四十五，副得四十二，次得三十，下得一十八，為右行。以鮮母相乗，得一十八。乃對寄左圖列之。}{Now cross-multiply the reduced denominators in the right column with the extension numerators in the left. The top gives 45, the side place 42, the next 30, and the bottom 18. Make these the right column. Multiply the reduced denominators together to get 18. Then set this out opposite the left diagram that was set aside.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&&&\RodInt{45}&&&12&&&45&&\cr
\RodInt{9}&&&\RodInt{42}&&&9&&&42&&\cr
\RodInt{18}&&\kern4pt\BoardZh{寄母}&\RodInt{18}&&\kern4pt\BoardZh{鮮母}&18&&\kern4pt\BoardEn{denominator set aside}&18&&\kern4pt\BoardEn{reduced denominator}\cr
\RodInt{6}&&&\RodInt{30}&&&6&&&30&&\cr
\RodInt{18}&&\kern4pt\BoardZh{寄子}&\RodInt{18}&&\kern4pt\BoardZh{衍子}&18&&\kern4pt\BoardEn{numerators set aside}&18&&\kern4pt\BoardEn{extension numerators}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-045.19}{45.19}{乃以左右兩行母子對乗之：上得五百四十，副得三百七十八，次得一百八十，下得三百二十四，母得三百二十四。}{Now multiply the denominators and numerators in the left and right columns in pairs. The top gives 540, the side place 378, the next 180, the bottom 324, and the denominator 324.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{540}&&&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&\RodInt{324}&&\kern4pt\BoardZh{乗母}&540&&&\multispan3\kern14pt\hfil\BoardEn{top}\hfil&324&&\kern4pt\BoardEn{multiplied denominator}\cr
\RodInt{378}&&&\multispan3\kern14pt\hfil\BoardZh{副}\hfil&&&&378&&&\multispan3\kern14pt\hfil\BoardEn{side}\hfil&&&\cr
\RodInt{180}&&&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&&&&180&&&\multispan3\kern14pt\hfil\BoardEn{next}\hfil&&&\cr
\RodInt{324}&&&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&&&&324&&&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil&&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-045.20}{45.20}{今以平分術入之，併四子，得一千四百二十二，為總子；以列位四乗乗母三百二十四，得一千二百九十六，為總母。}{Now bring in the equal division method. Add the 4 numerators to get 1,422 for the total numerator. Use the 4 places as the multiplier for the denominator of 324, giving 1,296 for the total denominator.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1422}&&\kern4pt\BoardZh{總子}&1,422&&\kern4pt\BoardEn{total numerator}\cr
\RodInt{1296}&&\kern4pt\BoardZh{總母}&1,296&&\kern4pt\BoardEn{total denominator}\cr
\RodInt{79}&&\kern4pt\BoardZh{定子}&79&&\kern4pt\BoardEn{definite numerator}\cr
\RodInt{77}&&\kern4pt\BoardZh{定母}&77&&\kern4pt\BoardEn{definite denominator}\cr
}{150pt}{}}%
}{{[this edition: row 4: the calculation gives 72]}}
\Unit{shushu-046.1}{46.1}{乃以總母、子求等，得一十八，俱約之：總子得七十九，為定子；總母得七十二，為定母。以定子七十九乗棚道四十步，得三千一百六十，於次。以棚道四十步減徃來一百六十步，餘一百二十，為平道，以乗定七十二，得八千六百四十，加次，共得一萬一千八百。又以踟蹰十加一，放身下加一，得一萬二千九百八十，仍於次。又以載二十歩乗定母七十二，得一千四百四十，併次，得一萬四千四百二十，為統數。以定母七十二除統數，得二百步，不盡約為一十八分步之五，為定一返步。乃復通分内子，得三千六百五，為到法。}{Now seek the common measure of the total denominator and numerator. It is 18. Reduce both by it: the total numerator gives 79 for the definite numerator, and the total denominator gives 72 for the definite denominator. Multiply the 40 bu of scaffold ramp by the definite numerator of 79 to get 3,160 in the next place. Subtract the 40 bu of scaffold ramp from the 160 bu of the round trip, leaving 120 for the level way. Multiply the definite 72 by this to get 8,640, and add it to the next place, making 11,800 in all. Then for delays add 1 for every 10: set a copy one place down from the number itself and add the 1, giving 12,980, still in the next place. Multiply the 20 bu for loading by the definite denominator of 72 to get 1,440. Add this into the next place to get 14,420 for the combined number. Divide the combined number by the definite denominator of 72 to get 200 bu, with a remainder that reduces to \(\tfrac{5}{18}\) bu. This is the adjusted round-trip distance. Now convert back into parts and add in the numerator, giving 3,605 for the delivery divisor.}
\Unit{shushu-046.2}{46.2}{乃置程里六十，以三百六十通之，得二萬一千六百步，乗擔上一尺三寸，得二萬八千八十尺，以到母一十八乗之，得五十萬五千四百四十尺，為到實。實如法除，得一百四十尺，不盡七百四十，與法求等，得五，約之，為七百二十一分尺之一百四十八，為到土。復通分内子，得一十萬一千八十八，又以壤母三因，得三十萬二千二百六十四尺，為壤法。次以到土母七百二十一乗壤積七百七十萬尺，得五十五億五千一百七十萬尺，為壤實。實如法而一，得一萬八千三百六工，不盡一十四萬九千二百一十六，與法求等，得三十二，俱約之，為一萬八千三百六工九千四百七十七分工之四千六百六十三，為擔土工。}{Now set out the travel quota of 60 li and convert it at 360, giving 21,600 bu. Multiply by the load of 1 chi 3 cun to get 28,080 cubic chi. Multiply by the delivery denominator of 18 to get 505,440 cubic chi for the delivery dividend. Divide the dividend by the divisor, giving 140 cubic chi with a remainder of 740. Seek its common measure with the divisor to get 5, and reduce by it to get \(\tfrac{148}{721}\) cubic chi, for the earth delivered. Convert back into parts and add in the numerator to get 101,088. Multiply this by 3, the loose-earth denominator, giving 302,264 cubic chi {\zhsmall [this edition: 303{,}264]} for the loose-earth divisor. Next multiply the volume of loose earth, 7,700,000 cubic chi, by 721, the denominator of the earth delivered, giving 5,551,700,000 cubic chi for the loose-earth dividend. Divide the dividend by the divisor to get 18,306 workdays, with a remainder of 149,216. Seek its common measure with the divisor, giving 32. Reduce both by it to get \(18{,}306\tfrac{4{,}663}{9{,}477}\) workdays for carrying earth.}
\Unit{shushu-046.3}{46.3}{次列前土工圖：築一萬七千一百一十一工九分工之一，及穿工一萬二百六十六工三分工之二，各通分内子：築率得一十五萬四千，穿率得三萬八百，擔率一億七千三百四十九萬六百二十五。按術當以通率圖諸母互乗諸率，令騐擔母九千四百七十七可用築母九約，亦可用穿母三約，故從省：以築母九約擔母九千四百七十七，得一千五十三，為築率乗數；又以穿母三約擔母九千四百七十七，得三千一百五十九，為穿率乗數。各以乗數乗本率，名曰就母圖。乃以九千四百七十七變名曰就母。先以築率一十五萬四千乗乗數一千五十三，得一億六千二百一十六萬二千，為築分；次以穿率三萬八百乗乗率三千一百五十九，得九千七百二十九萬七千二百，為穿分；就以擔率一億七千三百四十九萬六百二十五為擔分。併三分，共得四億三千二百九十四萬九千八百二十五，為總工分實。以就母九千四百七十七除之，得四萬九千六百八十五工九千四百七十七分工之三千八十，為總用功。具圖如後。}{Next set out the diagram for the earlier earthwork: \(17{,}111\tfrac{1}{9}\) workdays for ramming and \(10{,}266\tfrac{2}{3}\) workdays for excavation. Convert each into parts and add in the numerator. The ramming rate is 154,000, the excavation rate 30,800, and the carrying rate 173,490,625. By the method we should cross-multiply the rates in the conversion diagram by the denominators. But check the carrying denominator, 9,477: it can be divided by the ramming denominator, 9, and also by the excavation denominator, 3. So take the shorter way. Divide the carrying denominator of 9,477 by the ramming denominator of 9 to get 1,053 for the ramming multiplier. Divide the carrying denominator of 9,477 by the excavation denominator of 3 to get 3,159 for the excavation multiplier. Multiply each rate by its multiplier and call this the adopted-denominator diagram. Now rename 9,477 the adopted denominator. First multiply the ramming rate of 154,000 by its multiplier of 1,053 to get 162,162,000 parts for ramming. Then multiply the excavation rate of 30,800 by its multiplier of 3,159 to get 97,297,200 parts for excavation. Take the carrying rate of 173,490,625 as it stands for the carrying parts. Add the 3 amounts to get 432,949,825 parts in all, the dividend for the total labor. Divide by the adopted denominator of 9,477 to get \(49{,}685\tfrac{3{,}080}{9{,}477}\) workdays {\zhsmall [this edition: 45{,}684 and \(\tfrac{2{,}557}{9{,}477}\); the board has 45{,}685]} for the total labor needed. The diagram follows.}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardEn{diagram of the common parts}\hfil&&&&&&\cr
18,306&&\kern4pt\BoardEn{carrying workdays}&0266&&\kern4pt\BoardEn{excavation workdays}&17,111&&\kern4pt\BoardEn{ramming workdays}\cr
4,664&&&2&&\kern4pt\BoardEn{numerator}&1&&\kern4pt\BoardEn{numerator}\cr
9,477&&\kern4pt\BoardEn{denominator}&3&&\kern4pt\BoardEn{denominator}&9&&\kern4pt\BoardEn{denominator}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{通分圖}\hfil&&&&&&\cr
\RodInt{18306}&&\kern4pt\BoardZh{擔工}&\RodInt{0266}&&\kern4pt\BoardZh{穿工}&\RodInt{17111}&&\kern4pt\BoardZh{築工}\cr
\RodInt{4664}&&&\RodInt{2}&&\kern4pt\BoardZh{子}&\RodInt{1}&&\kern4pt\BoardZh{子}\cr
\RodInt{9477}&&\kern4pt\BoardZh{母}&\RodInt{3}&&\kern4pt\BoardZh{母}&\RodInt{9}&&\kern4pt\BoardZh{母}\cr
}{190pt}{}}%
\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{173,490,625&&\kern4pt\BoardEn{carrying rate}&30,800&&\kern4pt\BoardEn{excavation rate}&154,000&&\kern4pt\BoardEn{ramming rate}\cr
9,477&&\kern4pt\BoardEn{denominator}&3&&\kern4pt\BoardEn{denominator}&9&&\kern4pt\BoardEn{denominator}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{173490625}&&\kern4pt\BoardZh{擔率}&\RodInt{30800}&&\kern4pt\BoardZh{穿率}&\RodInt{154000}&&\kern4pt\BoardZh{築率}\cr
\RodInt{9477}&&\kern4pt\BoardZh{母}&\RodInt{3}&&\kern4pt\BoardZh{母}&\RodInt{9}&&\kern4pt\BoardZh{母}\cr
}{190pt}{}}%
\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardEn{adopted-denominator diagram}\hfil&&&&&&\cr
173,490,625&&\kern4pt\BoardEn{carrying rate}&30,800&&\kern4pt\BoardEn{excavation rate}&154,000&&\kern4pt\BoardEn{ramming rate}\cr
\multispan3\BoardStrut\hfil\BoardEn{adopting the denominator above}\hfil&3,159&&&1,053&&\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{就母圖}\hfil&&&&&&\cr
\RodInt{173490625}&&\kern4pt\BoardZh{擔率}&\RodInt{30800}&&\kern4pt\BoardZh{穿率}&\RodInt{154000}&&\kern4pt\BoardZh{築率}\cr
\multispan3\BoardStrut\hfil\BoardZh{就上母}\hfil&\RodInt{3159}&&&\RodInt{1053}&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{45685}&&\kern4pt\BoardZh{總用工}&45,685&&\kern4pt\BoardEn{total workdays used}\cr
\RodInt{3080}&&\kern4pt\BoardZh{子}&3,080&&\kern4pt\BoardEn{numerator}\cr
\RodInt{9477}&&\kern4pt\BoardZh{就母}&9,477&&\kern4pt\BoardEn{adopted denominator}\cr
\RodInt{432949825}&&\kern4pt\BoardZh{總分}&432,949,825&&\kern4pt\BoardEn{total parts}\cr
}{150pt}{}}%
}{{[this edition: frame 1, row 2, middle number: the calculation gives 10,266; frame 1, row 3, left number: 4,663; frame 4, row 1: 45,684; frame 4, row 2: 2,557]}}
\Unit{shushu-046.4}{46.4}{置各縣日程約税力，得力率，副併為科法工。置甲縣力一十三萬三千八百六十六，以一日程為之，只得此，為甲率；又置乙縣力二十三萬七千九百八十四，以二日約，得一十一萬八千九百九十二，為乙率；又置丙縣力三十一萬二千三百五十四，以三日約，得一十萬四千一百一十八，為内率。}{Set out the journey in days for each county and divide its tax assessment weight by it to get its assessment-weight rate. Set them out on the side and add them for the divisor for levying workdays. Set out A's assessment weight of 133,866. With a journey of 1 day, it just gives the same number, for A's rate. Set out B's assessment weight of 237,984 and divide by 2 days to get 118,992 for B's rate. Set out C's assessment weight of 312,354 and divide by 3 days to get 104,118 for the inner rate {\zhsmall [this edition: C]}.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{133866}&&\kern4pt\BoardZh{甲力}&133,866&&\kern4pt\BoardEn{assessment weight of A}\cr
\RodInt{1}&&&1&&\cr
\RodInt{237984}&&\kern4pt\BoardZh{乙力}&237,984&&\kern4pt\BoardEn{assessment weight of B}\cr
\RodInt{2}&&\kern4pt\BoardZh{日}&2&&\kern4pt\BoardEn{days}\cr
\RodInt{312353}&&\kern4pt\BoardZh{丙力}&312,353&&\kern4pt\BoardEn{assessment weight of C}\cr
\RodInt{3}&&\kern4pt\BoardZh{日}&3&&\kern4pt\BoardEn{days}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{133866}&&\kern4pt\BoardZh{甲率}&133,866&&\kern4pt\BoardEn{rate of A}\cr
\RodInt{118992}&&\kern4pt\BoardZh{乙率}&118,992&&\kern4pt\BoardEn{rate of B}\cr
\RodInt{104118}&&\kern4pt\BoardZh{丙率}&104,118&&\kern4pt\BoardEn{rate of C}\cr
}{150pt}{}}%
}{{[this edition: frame 1, row 5: the text has 312,354]}}
\Unit{shushu-046.5}{46.5}{列三，求等，得一萬四千八百七十四，俱約之：甲得九，乙得八，丙得七，各為定率；副併，得二十四。具圖如後。}{Set out the 3 rates and seek their common measure, giving 14,874. Reduce them all by it: A gives 9, B gives 8, and C gives 7, each its definite rate. Set them out on the side and add them to get 24. The diagram follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{9}&&\kern4pt\BoardZh{甲定率}&&&&9&&\kern4pt\BoardEn{definite rate of A}\cr
\RodInt{432949825}&&&\RodInt{8}&&\kern4pt\BoardZh{乙定率}&432,949,825&&&8&&\kern4pt\BoardEn{definite rate of B}\cr
&&&\RodInt{7}&&\kern4pt\BoardZh{丙定率}&&&&7&&\kern4pt\BoardEn{definite rate of C}\cr
\RodInt{9477}&&&\RodInt{24}&&\kern4pt\BoardZh{併率}&9,477&&&24&&\kern4pt\BoardEn{combined rate}\cr
}{190pt}{}}%
}{}
\Unit{shushu-046.6}{46.6}{乃以總分四億三千二百九十四萬九千八百二十五遍乗三縣定率，為各實；以就母九千四百七十七乗併率二十四，為科法。甲得三十八億九千六百五十四萬八千四百二十五，乙得三十四億六千三百五十九萬八千六百，丙得三十億三千六十四萬八千七百七十五，各為實；法得二十二萬七千四百四十八，為科法，除各實。具圖如後。}{Now multiply the total of 432,949,825 parts by the definite rate of each of the 3 counties for its dividend. Multiply the sum of the rates, 24, by the adopted denominator of 9,477 for the levy divisor. A gives 3,896,548,425, B gives 3,463,598,600, and C gives 3,030,648,775, each its dividend. The divisor comes to 227,448. Use this as the levy divisor to divide each dividend. The diagram follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3896548425}&&\kern4pt\BoardZh{甲實}&3,896,548,425&&\kern4pt\BoardEn{dividend of A}\cr
\RodInt{3463598600}&&\kern4pt\BoardZh{乙實}&3,463,598,600&&\kern4pt\BoardEn{dividend of B}\cr
\RodInt{3030647775}&&\kern4pt\BoardZh{丙實}&3,030,647,775&&\kern4pt\BoardEn{dividend of C}\cr
\RodInt{227448}&&\kern4pt\BoardZh{科法}&227,448&&\kern4pt\BoardEn{levy divisor}\cr
}{150pt}{}}%
}{{[this edition: row 3: the calculation gives 3,030,648,775]}}
\Unit{shushu-046.7}{46.7}{乃以科法除各實：甲得一萬七千一百三十一工，不盡一十三萬六千七百三十七，為甲縣工；乙得一萬五千二百二十八，不盡二萬四百五十六，為乙縣工；丙得一萬三千三百二十四，不盡一十三萬一千六百二十三，為丙縣工。諸縣不盡皆輩為一工：甲合科一萬七千一百三十二工，乙合科一萬五千二百二十九工，丙合科一萬三千三百二十五工。}{Now divide each dividend by the levy divisor. A gives 17,131 workdays, with a remainder of 136,737, for the workdays of county A. B gives 15,228, with a remainder of 20,456, for the workdays of county B. C gives 13,324, with a remainder of 131,623, for the workdays of county C. Count each county's remainder as 1 workday. The levy comes to 17,132 workdays for county A, 15,229 workdays for county B, and 13,325 workdays for county C.}
\Unit{shushu-046.8}{46.8}{按：此以上所求擔土定一返數誤，其到土、工數及總用工數、三縣合科工數皆誤。盖題言築臺至少半、至中半、至太半，當自平地至三分之一，三分之一至二分之一，二分之一至三分之二，三分之二至臺頂，共四段，其分數自下而上逐層數，應取兩分數之較。草中所列諸分子，下設一數，上即列三分數，其段數既不確，又即用各分子全數，故求得棚道七十二僅當平道七十九，與題中所言二當五、三當七、當五之數顯然不合矣。今推歩改正於後。}{[Siku editors: The adjusted round-trip distance found above for carrying earth is wrong, and so the earth delivered, the workdays for carrying, the total number of workdays, and the workdays to be levied on the 3 counties are all wrong. The question speaks of building the platform to the lesser half, to the middle half, and to the greater half. The stages should run from level ground to \(\tfrac{1}{3}\), from \(\tfrac{1}{3}\) to \(\tfrac{1}{2}\), from \(\tfrac{1}{2}\) to \(\tfrac{2}{3}\), and from \(\tfrac{2}{3}\) to the platform top, 4 stages in all. The fractions run from the bottom up, stage by stage, so one should take the difference between each pair of fractions. Among the numerators set out in the working, a single number is set at the bottom, with the 3 fractions set directly above it. The amounts for the stages are already inexact, and then each numerator is used in full. That is why 72 on the scaffold ramp count as only 79 on the level way, plainly at odds with the figures in the question: 2 for 5, 3 for 7, and for 5 {\zhsmall [this edition: 3 to 5, 3 to 7 and 2 to 5]}. We now work out the correction below.]}
\Unit{shushu-046.9}{46.9}{法：先求分子較。以三之一為第一段分數。以三之一與二之一分母對乗，得六；分母互乗分子，三之一得六之二，二之一得六之三，相減，餘六之一，得第二段分數。以二之一與三之二分母對乗，得六；分母互乗分子，二之一得三，三之二得四，相減，餘六之一，為第三段分數。以三分之二與全臺三分之三相減，餘三之一，為第四段分數。然後列四段母數於右，子數於左，以各分母連乗，又互乗分子，得三百二十四為總分母，第一段一百零八，第二段五十四，第三段五十四，第四段一百零八，為各分子。求等數，得五十四，徧約之：總母得六；分子第一段得二，第二段得一，第三段得一，第四段得二，為各段分母子。}{[Siku editors: Method: First find the differences of the numerators. Take \(\tfrac{1}{3}\) as the fraction for the first stage. Multiply the denominators of \(\tfrac{1}{3}\) and \(\tfrac{1}{2}\) together to get 6. Cross-multiply the denominators with the numerators. The \(\tfrac{1}{3}\) gives \(\tfrac{2}{6}\) and the \(\tfrac{1}{2}\) gives \(\tfrac{3}{6}\). Subtract, leaving \(\tfrac{1}{6}\) as the fraction for the second stage. Multiply the denominators of \(\tfrac{1}{2}\) and \(\tfrac{2}{3}\) together to get 6. Cross-multiply the denominators with the numerators. The \(\tfrac{1}{2}\) gives 3 and the \(\tfrac{2}{3}\) gives 4. Subtract, leaving \(\tfrac{1}{6}\) as the fraction for the third stage. Subtract \(\tfrac{2}{3}\) from the \(\tfrac{3}{3}\) of the whole platform, leaving \(\tfrac{1}{3}\) as the fraction for the fourth stage. Then set out the denominators of the 4 stages on the right and the numerators on the left. Multiply the denominators together and cross-multiply them with the numerators. This gives 324 as the total denominator and 108 for the first stage, 54 for the second, 54 for the third, and 108 for the fourth as the numerators. Seek the common measure, giving 54. Reduce them all by it. The total denominator gives 6; the numerators give 2 for the first stage, 1 for the second, 1 for the third, and 2 for the fourth. These are the denominators and numerators for the stages.]}
\Board{}{\BoardFit{\BoardMark{o0}\BoardLine{r0.0.0}{l0.1.2}{o0}\BoardLine{r0.1.0}{l0.0.2}{o0}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l0.0.0}\RodInt{2}&&\BoardMark{r0.0.0}&\RodInt{6}&&&\BoardMark{l0.0.2}\RodInt{3}&&\kern4pt\BoardZh{母}\BoardMark{r0.0.2}&2&&&6&&&3&&\kern4pt\BoardEn{denominator}\cr
\BoardMark{l0.1.0}\RodInt{1}&&\BoardMark{r0.1.0}&\RodInt{3}&&&\BoardMark{l0.1.2}\RodInt{1}&&\kern4pt\BoardZh{子}\BoardMark{r0.1.2}&1&&&3&&&1&&\kern4pt\BoardEn{numerator}\cr
\RodInt{3}&&&\RodInt{2}&&&\RodInt{2}&&&3&&&2&&&2&&\cr
&&&\RodInt{1}&&&&&&&&&1&&&&&\cr
}{190pt}{}}%
\BoardFit{\BoardMark{o1}\BoardLine{r1.0.0}{l1.1.2}{o1}\BoardLine{r1.1.0}{l1.0.2}{o1}\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\BoardMark{l1.0.0}\RodInt{3}&&\BoardMark{r1.0.0}&\RodInt{6}&&&\BoardMark{l1.0.2}\RodInt{2}&&\kern4pt\BoardZh{母}\BoardMark{r1.0.2}&3&&&6&&&2&&\kern4pt\BoardEn{denominator}\cr
\BoardMark{l1.1.0}\RodInt{2}&&\BoardMark{r1.1.0}&\RodInt{4}&&&\BoardMark{l1.1.2}\RodInt{1}&&\kern4pt\BoardZh{子}\BoardMark{r1.1.2}&2&&&4&&&1&&\kern4pt\BoardEn{numerator}\cr
\RodInt{4}&&&\RodInt{3}&&&\RodInt{3}&&&4&&&3&&&3&&\cr
&&&\RodInt{1}&&&&&&&&&1&&&&&\cr
}{190pt}{}}%
}{\(\frac{1}{2}\) less \(\frac{1}{3}\) and \(\frac{2}{3}\) less \(\frac{1}{2}\). The lines join each denominator with the numerator it multiplies; the products stand under the numerators and again in the middle, below the common denominator 6, with their difference, 1. The print has these numbers in Chinese figures.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{108}&&&\RodInt{1}&&&108&&&1&&\cr
\RodInt{54}&&&\RodInt{1}&&&54&&&1&&\cr
\RodInt{54}&&&\RodInt{1}&&&54&&&1&&\cr
\RodInt{108}&&&\RodInt{1}&&&108&&&1&&\cr
}{190pt}{}}%
}{The four sections, the lowest below. To the right of the numerators the print leaves the place of the denominators empty: 3, 6, 6 and 3, with their product 324. The print has these numbers in Chinese figures.}
\Unit{shushu-046.10}{46.10}{次列棚道一當平道一為下第一段，三當五為第二段，三當七為第三段，二當五為第四段。以棚道數為分母，以平道數為分子，分母連乗，又互乗分子，得一十八為總分母，第一段得一十八，第二段得三十，第三段得四十二，第四段得四十五，為各分子。求等數，得三，徧約之：總母得六；分子第一段得六，第二段得十，第三段得一十四，第四段得一十五。}{[Siku editors: Next set out 1 on the scaffold ramp for 1 on the level way for the lowest, first stage, 3 for 5 for the second stage, 3 for 7 for the third stage, and 2 for 5 for the fourth stage. Use the scaffold-ramp numbers as denominators and the level-way numbers as numerators. Multiply the denominators together and cross-multiply them with the numerators. This gives 18 as the total denominator and 18 for the first stage, 30 for the second, 42 for the third, and 45 for the fourth as the numerators. Seek the common measure, giving 3, and reduce them all by it. The total denominator gives 6; the numerators give 6 for the first stage, 10 for the second, 14 for the third, and 15 for the fourth.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{45}&&&\RodInt{5}&&&\RodInt{2}&&&45&&&5&&&2&&\cr
\RodInt{42}&&&\RodInt{7}&&&\RodInt{3}&&&42&&&7&&&3&&\cr
\RodInt{30}&&&\RodInt{5}&&&\RodInt{3}&&&30&&&5&&&3&&\cr
\RodInt{18}&&&\RodInt{1}&&&\RodInt{1}&&&18&&&1&&&1&&\cr
&&&&&&\RodInt{18}&&&&&&&&&18&&\cr
}{190pt}{}}%
}{The four sections, the lowest below: from the right the parts of scaffold ramp, those of level way and the products, and under them the common denominator 18. The print has these numbers in Chinese figures.}
\Unit{shushu-046.11}{46.11}{次列前後兩分母分子{\zhsmall 已約之數}各對乗，得總母三十六；分子第一段得一十二，第二段得一十，第三段得一十四，第四段得三十。併諸子，得六十六，為總子。又求等，得六，各約之，得定母六，為棚道數；定子一十一，為平道數。此即合全臺數總計，凡棚道六當平道一十一也。}{[Siku editors: Next set out the two sets of denominators and numerators (the numbers already reduced) and multiply the corresponding numbers in pairs. This gives a total denominator of 36 and numerators of 12 for the first stage, 10 for the second, 14 for the third, and 30 for the fourth. Add the numerators to get 66 for the total numerator. Again seek the common measure, giving 6. Reduce each by it to get a definite denominator of 6 for the scaffold ramp and a definite numerator of 11 for the level way. This is the reckoning for the entire platform taken together: for every 6 on the scaffold ramp, count 11 on the level way.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&\RodInt{15}&&&\RodInt{2}&&&30&&&15&&&2&&\cr
\RodInt{14}&&&\RodInt{14}&&&\RodInt{1}&&&14&&&14&&&1&&\cr
\RodInt{10}&&&\RodInt{10}&&&\RodInt{1}&&&10&&&10&&&1&&\cr
\RodInt{12}&&&\RodInt{6}&&&\RodInt{2}&&&12&&&6&&&2&&\cr
\RodInt{36}&&&\RodInt{6}&&&\RodInt{64}&&&36&&&6&&&64&&\cr
}{190pt}{}}%
}{The products of the two sets of numerators, and in the last row the denominators. The print has these numbers in Chinese figures. {[this edition: row 5, right number: the calculation gives 6]}}
\Unit{shushu-046.12}{46.12}{乃以定子一十一乗棚道四十步，得四百四十步，為次。以棚道四十步減一百六十步，餘一百二十步，為平道，以定母六乗之，得七百二十步，加次，共得一千一百六十步。以踟蹰加一於身，得一千二百七十六步。又以載輸二十步乗定母六，得一百二十步，又加次，共得一千三百九十六歩，為統數。以定母六除之，得二百三十二步又三分步之二，為定一返步。乃復通分内子，得六百九十八，為到法。}{[Siku editors: Now multiply the 40 bu of scaffold ramp by the definite numerator of 11, giving 440 bu for the next place. Subtract the 40 bu of scaffold ramp from the 160 bu, leaving 120 bu for the level way. Multiply by the definite denominator of 6 to get 720 bu. Add this to the next place to get 1,160 bu in all. Add the 1 for delays to the number itself, giving 1,276 bu. Then multiply the 20 bu for loading and unloading by the definite denominator of 6 to get 120 bu, and add it to the next place as well. This gives 1,396 bu in all for the combined number. Divide by the definite denominator of 6 to get \(232\tfrac{2}{3}\) bu for the adjusted round-trip distance. Now convert back into parts and add in the numerator, giving 698 for the delivery divisor.]}
\Unit{shushu-046.13}{46.13}{乃置程里六十，以三百六十步通之，得二萬一千六百步，乗上一尺三寸，得二萬八千零八十尺，以到法分母三乗之，得八萬四千二百四十尺，為到實。以到法除之，得一百二十尺，不盡四百八十，約之為三百四十九分尺之二百四十，舊名到土復。到土復者，一工每日所擔之堅土數也。通分内子，得四萬二千一百二十，以壤母三因之，得一十二萬六千□百六十尺，為壤法。次以到土復母乗壤積七百七十萬尺，得二十六億八千七百三十萬尺，為壤實。實如法而一，得二萬一千二百六十七工，不盡一千八百八十，約之得三千一百五十九分工之四十七，為擔土工。}{[Siku editors: Now set out the travel quota of 60 li and convert it at 360 bu, giving 21,600 bu. Multiply by the 1 chi 3 cun above to get 28,080 cubic chi. Multiply by 3, the denominator of the delivery divisor, to get 84,240 cubic chi for the delivery dividend. Divide by the delivery divisor, giving 120 cubic chi with a remainder of 480, which reduces to \(\tfrac{240}{349}\) cubic chi. The old name for this result is the repeated earth-delivery number. The repeated earth-delivery number is the amount of rammed earth carried by one laborer in a day. Convert into parts and add in the numerator, giving 42,120. Multiply by 3, the loose-earth denominator, to get 126,□60 {\zhsmall [this edition: 126{,}360; the print has an empty place]} cubic chi for the loose-earth divisor. Next multiply the loose-earth volume of 7,700,000 cubic chi by the denominator of the repeated earth-delivery number to get 2,687,300,000 cubic chi for the loose-earth dividend. Divide the dividend by the divisor to get 21,267 workdays, with a remainder of 1,880. Reduce it to \(\tfrac{47}{3{,}159}\) of a workday, for the workdays for carrying earth.]}
\Unit{shushu-046.14}{46.14}{次列築工、穿工、擔工三數及分母分子，互乗以齊之。}{[Siku editors: Next set out the 3 numbers of workdays for ramming, excavation, and carrying, with their denominators and numerators, and cross-multiply to bring them to a common denominator.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17111}&&\kern4pt\BoardZh{築工}&17,111&&\kern4pt\BoardEn{ramming workdays}\cr
\RodInt{1}&&\kern4pt\BoardZh{子}&1&&\kern4pt\BoardEn{numerator}\cr
\RodInt{9}&&\kern4pt\BoardZh{母}&9&&\kern4pt\BoardEn{denominator}\cr
\RodInt{154000}&&\kern4pt\BoardZh{築率}&154,000&&\kern4pt\BoardEn{ramming rate}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10266}&&\kern4pt\BoardZh{穿工}&10,266&&\kern4pt\BoardEn{excavation workdays}\cr
\RodInt{1}&&\kern4pt\BoardZh{子}&1&&\kern4pt\BoardEn{numerator}\cr
\RodInt{3}&&\kern4pt\BoardZh{母}&3&&\kern4pt\BoardEn{denominator}\cr
\RodInt{30800}&&\kern4pt\BoardZh{穿率}&30,800&&\kern4pt\BoardEn{excavation rate}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21267}&&\kern4pt\BoardZh{擔工}&21,267&&\kern4pt\BoardEn{carrying workdays}\cr
\RodInt{47}&&\kern4pt\BoardZh{子}&47&&\kern4pt\BoardEn{numerator}\cr
\RodInt{3159}&&\kern4pt\BoardZh{母}&3,159&&\kern4pt\BoardEn{denominator}\cr
\RodInt{67182300}&&\kern4pt\BoardZh{擔率}&67,182,300&&\kern4pt\BoardEn{carrying rate}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{154000}&&\kern4pt\BoardZh{築率}&154,000&&\kern4pt\BoardEn{ramming rate}\cr
\RodInt{351}&&\kern4pt\BoardZh{乗率}&351&&\kern4pt\BoardEn{multiplying rate}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{54054000}&&\kern4pt\BoardZh{分}&54,054,000&&\kern4pt\BoardEn{fen; parts}\cr
\RodInt{30800}&&\kern4pt\BoardZh{穿率}&30,800&&\kern4pt\BoardEn{excavation rate}\cr
\RodInt{053}&&\kern4pt\BoardZh{乗率}&053&&\kern4pt\BoardEn{multiplying rate}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{32432400}&&\kern4pt\BoardZh{分}&32,432,400&&\kern4pt\BoardEn{fen; parts}\cr
\RodInt{7182500}&&\kern4pt\BoardZh{擔分}&7,182,500&&\kern4pt\BoardEn{carrying parts}\cr
\RodInt{3159}&&\kern4pt\BoardZh{同母}&3,159&&\kern4pt\BoardEn{common denominator}\cr
\RodInt{153668900}&&\kern4pt\BoardZh{總分}&153,668,900&&\kern4pt\BoardEn{total parts}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{48644}&&\kern4pt\BoardZh{總工}&48,644&&\kern4pt\BoardEn{total workdays}\cr
\RodInt{504}&&\kern4pt\BoardZh{不盡子}&504&&\kern4pt\BoardEn{numerator of the remainder}\cr
}{150pt}{}}%
}{The working of the Siku editors; the print has these numbers in Chinese figures. {[this edition: frame 2, row 2: the calculation gives 2; frame 3, row 4: 67,182,500; frame 5, row 3: 1,053; frame 6, row 2: 67,182,500; frame 7, row 2: 2,504]}}
\Unit{shushu-047.1}{47.1}{列三工數，各通分内子，得築率一十五萬四千，穿率三萬零八百，擔率六千七百一十八萬二千五百。驗擔母數，築、穿二母數皆可度盡，用就母法：以築母除擔母，得三百五十一，為築東率；以穿母除擔母，得一千零五十三，為穿乗率。各以乗率乗本率，得築分五千四百零五萬四千，穿分三千二百四十三萬二千四百，擔率六千七百一十萬二千五百即為擔分。同以擔分母為總分母。乃併三分數，得一億五千三百六十六萬八千九百分，為實；以總分母為法除之，得四萬八千六百四十四工，不盡二千五百零四，約之不變，即命為三千一百五十九分二之二千五百零四，為總用工數。}{[Siku editors: Set out the 3 numbers of workdays. Convert each into parts and add in the numerator, giving 154,000 for the ramming rate, 30,800 for the excavation rate, and 67,182,500 for the carrying rate. Check the carrying denominator: both the ramming and the excavation denominators divide it exactly. Use the method of adopting the denominator. Divide the carrying denominator by the ramming denominator to get 351 for the east rate {\zhsmall [this edition: multiplying]} for ramming. Divide the carrying denominator by the excavation denominator to get 1,053 for the excavation multiplier. Multiply each original rate by its multiplier, giving 54,054,000 parts for ramming and 32,432,400 parts for excavation. The carrying rate of 67,102,500 {\zhsmall [this edition: 67{,}182{,}500]} is itself the number of parts for carrying. Use the carrying denominator as the total denominator for all. Now add the 3 amounts to get 153,668,900 parts for the dividend. Divide by the total denominator as divisor, giving 48,644 workdays with a remainder of 2,504. Reduction leaves it unchanged, so write it as \(\tfrac{2{,}504}{3{,}159}\) of 2 {\zhsmall [this edition: of a workday]}, for the total number of workdays.]}
\Unit{shushu-047.2}{47.2}{次置三縣力役，以里數遠近通之。先以乙、丙二里數求等，得六十，各約之，乙得二，丙得三。以乙二徧乗甲、丙，以丙三徧乗甲、乙，得甲率八十萬零三千一百六十九，乙率七十一萬三千九百五十二，丙率六十二萬四千七百零八。三率求等，得八萬九千二百四十四，徧約之，甲得，乙得八，丙得七，各為率。併率，得二十四。乃以工總分一億五千三百六十六萬八千九百分乗三縣各率，得甲實一十三億八千三百零二萬零一百，乙實一十二億二千九百三十五萬一千二百，丙實一十億零七千五百六十八萬二千三百。以就母三千一百五十九乗併率二十四，得七萬五千八百一十六，為科法。除各實，不盡者各進一工，得甲縣合科一萬八千二百四十二工，乙縣合科一萬六千二百一十五工，丙縣合科一萬四千一百八十九工。}{[Siku editors: Next set out the labor assessment weights of the 3 counties and bring them to a common basis by their distances in li. First seek the common measure of the 2 distances, for B and C. It is 60. Reduce each by it, giving 2 for B and 3 for C. Multiply both A and C by B's 2 and both A and B by C's 3. This gives 803,169 {\zhsmall [this edition: 803{,}196]} for A's rate, 713,952 for B's rate, and 624,708 for C's rate. Seek the common measure of the 3 rates, giving 89,244. Reduce them all by it. A gives {\zhsmall [this edition: 9]}, B gives 8, and C gives 7, each as its rate. Add the rates, giving 24. Now multiply the total of 153,668,900 workday parts by the rate of each of the 3 counties. This gives 1,383,020,100 for A's dividend, 1,229,351,200 for B's, and 1,075,682,300 for C's. Multiply the adopted denominator of 3,159 by the sum of the rates, 24, giving 75,816 for the levy divisor. Divide each dividend. Wherever there is a remainder, add 1 workday. This gives levies of 18,242 workdays for county A, 16,215 workdays for county B, and 14,189 workdays for county C.]}
\Unit{shushu-047.3}{47.3}{求甎者，倍轉道並濶六尺，得一丈二尺，遍加臺上下廣袤，變各為上下濶長；以甎厚六寸加臺高。}{To find the bricks, double the common width of the winding way, 6 chi, giving 1 zhang 2 chi. Add this to each of the platform's upper and lower breadths and lengths, changing them into the upper and lower widths and lengths. Add the brick thickness of 6 cun {\zhsmall [this edition: in the question 2 cun 5 fen; 6 cun is the width]} to the platform height.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7}&&\kern4pt\BoardZh{文\ 上袤}&\RodInt{12}&&\kern4pt\BoardZh{文\ 臺高}&\RodInt{5}&&\kern4pt\BoardZh{文\ 上廣}&7&&\kern4pt\BoardEn{zhang, upper length}&12&&\kern4pt\BoardEn{zhang, platform height}&5&&\kern4pt\BoardEn{zhang, upper breadth}\cr
\RodInt{16}&&\kern4pt\BoardZh{文\ 下袤}&&&&\RodInt{15}&&\kern4pt\BoardZh{文\ 下廣}&16&&\kern4pt\BoardEn{zhang, lower length}&&&&15&&\kern4pt\BoardEn{zhang, lower breadth}\cr
}{190pt}{}}%
\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{820&&\kern4pt\BoardEn{upper length}&1,206&&\kern4pt\BoardEn{platform's vertical height}&620&&\kern4pt\BoardEn{upper width}\cr
1,720&&\kern4pt\BoardEn{lower length}&&&&1,620&&\kern4pt\BoardEn{lower width}\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{820}&&\kern4pt\BoardZh{上長}&\RodInt{1206}&&\kern4pt\BoardZh{臺直}&\RodInt{620}&&\kern4pt\BoardZh{上濶}\cr
\RodInt{1720}&&\kern4pt\BoardZh{下長}&&&&\RodInt{1620}&&\kern4pt\BoardZh{下濶}\cr
}{190pt}{}}%
}{The first frame is in zhang, the second in cun. {[this edition: frame 1, row 2, left number: the question has 17; frame 2, row 2, left number: the calculation gives 1,820; 文 is a slip for 丈]}}
\Unit{shushu-047.4}{47.4}{先以甎長一尺二寸、濶六寸、厚二寸五分相乗之，得一百八十寸，為甎積法。次列石版長五尺、濶二尺、厚五寸，相乗，得五千寸，為石積法。具圖如後。}{First multiply together the brick length of 1 chi 2 cun, the width of 6 cun, and the thickness of 2 cun 5 fen, giving 180 cubic cun for the brick volume divisor. Next set out the stone slab length of 5 chi, width of 2 chi, and thickness of 5 cun. Multiply them together, giving 5,000 cubic cun for the stone volume divisor. The diagram follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{50}&&\kern4pt\BoardZh{石長}&\RodInt{12}&&\kern4pt\BoardZh{甎長}&50&&\kern4pt\BoardEn{length of the stone}&12&&\kern4pt\BoardEn{length of the brick}\cr
\RodInt{20}&&\kern4pt\BoardZh{石濶}&\RodInt{6}&&\kern4pt\BoardZh{甎濶}&20&&\kern4pt\BoardEn{width of the stone}&6&&\kern4pt\BoardEn{width of the brick}\cr
\RodInt{5}&&\kern4pt\BoardZh{石厚}&\RodInt{25}&&\kern4pt\BoardZh{甎厚}&5&&\kern4pt\BoardEn{thickness of the stone}&25&&\kern4pt\BoardEn{thickness of the brick}\cr
\RodInt{5000}&&\kern4pt\BoardZh{石法}&\RodInt{180}&&\kern4pt\BoardZh{甎法}&5,000&&\kern4pt\BoardEn{divisor for the stone}&180&&\kern4pt\BoardEn{divisor for the brick}\cr
}{190pt}{}}%
}{}
\Unit{shushu-047.5}{47.5}{騐得諸法皆寸。乃以變各圖上下長、濶、直，按術求率：倍上長八百二十寸，得一千六百四十寸，加下長一千八百二十寸，得三千四百六十，乗上濶六百二十，得二百一十四萬五千二百，為寄。次倍下長一千八百二十，得三千六百四十，加上長八百二十，得四千四百六十，乗下濶一千六百二十，得七百二十二萬五千二百，併寄，得九百三十七萬四百，乗臺直一千二百六寸，得一百一十三億七十萬二千四百寸，仍為寄。乃騐土積圖，土率九千二百四十丈，以一百萬寸通之，得九十二億四千萬寸，以減寄，餘二十億六千七十萬二千四百寸，如六而一，得三億四千三百四十五萬四百寸，為泛。}{Check that all the divisors are in cubic cun. Now take the upper and lower lengths, widths, and vertical height from the diagram of the changed dimensions and follow the method to find the rate. Double the upper length of 820 cun, giving 1,640 cun. Add the lower length of 1,820 cun to get 3,460, and multiply by the upper width of 620 to get 2,145,200. Set this aside. Next double the lower length of 1,820 to get 3,640. Add the upper length of 820 to get 4,460, and multiply by the lower width of 1,620 to get 7,225,200. Add what was set aside to get 9,370,400. Multiply by the platform's vertical height of 1,206 cun, giving 11,300,702,400 cubic cun, and again set it aside. Now check the diagram for the earth volume. The earth rate is 9,240 cubic zhang. Convert it at 1,000,000 cubic cun to get 9,240,000,000 cubic cun, and subtract this from what was set aside. The remainder is 2,060,702,400 cubic cun. Divide by 6 to get 343,450,400 cubic cun for the preliminary volume.}
\Unit{shushu-047.6}{47.6}{次置南道高五分之二，北道高强半，係四分之三，及臺原高一千二百寸。具圖如後。}{Next set out the height of the south way, \(\tfrac{2}{5}\), the height of the north way, the strong half, which is \(\tfrac{3}{4}\), and the original platform height, 1,200 cun. The diagram follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{344450400}&&\kern4pt\BoardZh{泛}&&&&344,450,400&&\kern4pt\BoardEn{general volume}\cr
\RodInt{2}&&\kern4pt\BoardZh{子}&\RodInt{5}&&\kern4pt\BoardZh{南道高母}&2&&\kern4pt\BoardEn{numerator}&5&&\kern4pt\BoardEn{south way height, denominator}\cr
\RodInt{3}&&\kern4pt\BoardZh{子}&\RodInt{4}&&\kern4pt\BoardZh{北道高母}&3&&\kern4pt\BoardEn{numerator}&4&&\kern4pt\BoardEn{north way height, denominator}\cr
&&&\RodInt{1200}&&\kern4pt\BoardZh{原臺高}&&&&1,200&&\kern4pt\BoardEn{original platform height}\cr
}{190pt}{}}%
}{{[this edition: row 1: the calculation gives 343,450,400]}}
\Unit{shushu-047.7}{47.7}{乃以南道高子二乗原臺高，得二千四百寸，為南寔；以南道高子三乗原臺高，得三千六百寸，為北寔。各如本母而一，得四百八十寸，約為四丈八尺，為南道兩隅，又為東外道巽隅高，又為西道坤隅高；所得九百寸，約為九丈，為北道兩隅高，又為西道乾隅高，又為東裏道艮隅高。具圖如後。}{Now multiply the original platform height by 2, the height numerator for the south way, giving 2,400 cun for the south dividend. Multiply the original platform height by 3, the height numerator for the south way {\zhsmall [this edition: north]}, giving 3,600 cun for the north dividend. Divide each by its own denominator. This gives 480 cun, or 4 zhang 8 chi, for the heights at both corners of the south way, also the height at the southeast corner of the outer east way and that at the southwest corner of the west way. It gives 900 cun, or 9 zhang, for the heights at both corners of the north way, also the height at the northwest corner of the west way and that at the northeast corner of the inner east way. The diagram follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{480}&&\kern4pt\BoardZh{南道高}&480&&\kern4pt\BoardEn{height of the south way}\cr
\multispan3\BoardStrut\hfil\BoardZh{東外道巽隅高}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{height of the southeast corner of the outer east way}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{西道坤隅高}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{height of the southwest corner of the west way}\hfil\cr
\RodInt{900}&&\kern4pt\BoardZh{西道乾隅高}&900&&\kern4pt\BoardEn{height of the northwest corner of the west way}\cr
\multispan3\BoardStrut\hfil\BoardZh{東裏道艮隅高}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{height of the northeast corner of the inner east way}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-047.8}{47.8}{以北道高九丈減臺高一十二丈，餘三丈，為上停高；以南道高四丈八尺減北道高九丈，餘四丈二尺，為中停髙；命南道高四丈八尺為下停高。}{Subtract the north way's height of 9 zhang from the platform height of 12 zhang, leaving 3 zhang for the upper stage height. Subtract the south way's height of 4 zhang 8 chi from the north way's height of 9 zhang, leaving 4 zhang 2 chi for the middle stage height. Call the south way's height of 4 zhang 8 chi the lower stage height.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{50}&&\kern4pt\BoardZh{東裏道級}&\RodInt{300}&&\kern4pt\BoardZh{上停高}&50&&\kern4pt\BoardEn{steps of the inner east way}&300&&\kern4pt\BoardEn{height of the upper stage}\cr
\RodInt{70}&&\kern4pt\BoardZh{西道級}&\RodInt{420}&&\kern4pt\BoardZh{中停高}&70&&\kern4pt\BoardEn{steps of the west way}&420&&\kern4pt\BoardEn{height of the middle stage}\cr
\RodInt{80}&&\kern4pt\BoardZh{東外道級}&\RodInt{480}&&\kern4pt\BoardZh{下停高}&80&&\kern4pt\BoardEn{steps of the outer east way}&480&&\kern4pt\BoardEn{height of the lower stage}\cr
&&&\RodInt{6}&&\kern4pt\BoardZh{履級寸}&&&&6&&\kern4pt\BoardEn{cun of rise of a step}\cr
}{190pt}{}}%
}{}
\Unit{shushu-047.9}{47.9}{三停高皆如履級寸而一，得五十，為東裏道級數；得七十，為西道級數；得八十，為東外道級數。次以上長八百二十寸減下長一千八百二十寸，餘一千寸，以半之，得五百寸，為勾。以乗南道高四百八十寸，得二十四萬寸，為實；如臺高一千二百寸而一，半之{\zhsmall 按上下長較已半得數，又半之，誤。}，得一百寸，為底率。以率減下長一千八百二十，餘一千七百二十寸，為底股。以外道級八十約之，得二尺一寸五分，為外道踏蹤。}{Divide each of the 3 stage heights by the step rise in cun. This gives 50 steps for the inner east way, 70 for the west way, and 80 for the outer east way. Next subtract the upper length of 820 cun from the lower length of 1,820 cun, leaving 1,000 cun. Halve it, giving 500 cun for the base. Multiply it by the south way's height of 480 cun, giving 240,000 square cun for the dividend. Divide by the platform height of 1,200 cun and halve it [Siku editors: The difference between the upper and lower lengths was already halved to get the number. Halving it again is a mistake], giving 100 cun for the bottom rate. Subtract the rate from the lower length of 1,820, leaving 1,720 cun for the bottom altitude. Divide by the 80 steps of the outer way, giving 2 chi 1 cun 5 fen for its tread depth.}
\Unit{shushu-047.10}{47.10}{又以底率一百寸減底股一千七百二十寸，餘一千六百二十寸，為中股。乃以勾五百寸乗中停高四丈二尺，得二十一萬寸，為實；如臺高一千二百寸而一，得一百七十五寸，為中率。以中率減中股一千六百二十寸，餘一千四百四十五寸，為上股。以西道級七十除上股一千四百四十五寸，得二尺一寸四分寸之九，為西道踏蹤。又以勾五百寸乗上停高三百寸，得一十五萬寸，為實；如臺高一千二百寸而一，得一百二十五寸，為上率。併中率一百七十五寸，得三百，減上股一千四百四十五寸，餘一千一百四十五寸，為實；如裏道級五十而一，得二尺二寸九分，為裏道踏蹤。各得，具圖以見如後。}{Now subtract the bottom rate of 100 cun from the bottom altitude of 1,720 cun, leaving 1,620 cun for the middle altitude. Then multiply the base of 500 cun by the middle stage height of 4 zhang 2 chi, giving 210,000 square cun for the dividend. Divide by the platform height of 1,200 cun to get 175 cun for the middle rate. Subtract the middle rate from the middle altitude of 1,620 cun, leaving 1,445 cun for the upper altitude. Divide the upper altitude of 1,445 cun by the 70 steps of the west way, giving 2 chi 1 cun, and \(\tfrac{9}{4}\) cun {\zhsmall [this edition: 2 chi and \(\tfrac{9}{14}\) cun, as on the board]} for the west way's tread depth. Also multiply the base of 500 cun by the upper stage height of 300 cun to get 150,000 square cun for the dividend. Divide by the platform height of 1,200 cun to get 125 cun for the upper rate. Add it to the middle rate of 175 cun, giving 300. Subtract this from the upper altitude of 1,445 cun, leaving 1,145 cun for the dividend. Divide by the 50 steps of the inner way, giving 2 chi 2 cun 9 fen for its tread depth. Each result can be seen in the diagram that follows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&\RodFrac{14}&\kern4pt\BoardZh{尺\ 東外道踏蹤}&2&.14&\kern4pt\BoardEn{chi, tread of the outer east way}\cr
\RodInt{2}&\RodFrac{0}&\kern4pt\BoardZh{尺}&2&.0&\kern4pt\BoardEn{chi}\cr
\RodInt{9}&&\kern4pt\BoardZh{子}&9&&\kern4pt\BoardEn{numerator}\cr
\RodInt{14}&&\kern4pt\BoardZh{母西道踏蹤}&14&&\kern4pt\BoardEn{denominator; tread of the west way}\cr
\RodInt{2}&\RodFrac{29}&\kern4pt\BoardZh{尺\ 東裏道踏蹤}&2&.29&\kern4pt\BoardEn{chi, tread of the inner east way}\cr
}{150pt}{}}%
}{{[this edition: row 1: the text has 2.15]}}
\Unit{shushu-047.11}{47.11}{次以道濶六尺併下長一千八百二十寸，得一千八百八十寸，為補。以南北道高併臺高，共得二千五百八十寸，乗補，得四百八十五萬四百寸，為需。{\zhsmall 按此二數不合，其法太疎故也。}次以上廣五百寸減下廣一千五百寸，餘一千寸，為址，乗南道高四百八十寸，得四十八萬寸，為實；以臺高一千二百寸除之，得四百寸，為減率。以減下廣一千五百寸，餘一千一百寸，為南道長。併下廣一千五百寸，得二千六百，乗南道高四百八十寸，得一百二十四萬八千寸，加需。又以址一千寸乗北道高九百寸，得九十萬寸，為實；亦如臺高一千二百而一，得七百五十。以減下廣一千五百寸，餘七百五十寸，為北道長。併下廣一千五百，得二千二百五十寸，乗北道九百寸，得二百二萬五千寸，又加需，共得八百一十二萬三千四百。以半道濶三尺乗之，得二億四千三百七十萬二千寸，併泛三億四千三百四十五萬四百，得五億八千七百一十五萬二千四百寸，為共率。}{Next add the way's width of 6 chi to the lower length of 1,820 cun, giving 1,880 cun for the supplement. Add the heights of the south and north ways to the platform height, giving 2,580 cun in all. Multiply the supplement by this to get 4,850,400 square cun for the requirement. [Siku editors: These two numbers do not fit, because the method is too crude.] Next subtract the upper breadth of 500 cun from the lower breadth of 1,500 cun, leaving 1,000 cun for the breadth difference. Multiply by the south way's height of 480 cun to get 480,000 square cun for the dividend. Divide by the platform height of 1,200 cun, giving 400 cun for the deduction rate. Subtract it from the lower breadth of 1,500 cun, leaving 1,100 cun for the length of the south way. Add it to the lower breadth of 1,500 cun to get 2,600. Multiply by the south way's height of 480 cun to get 1,248,000 square cun, and add this into the requirement. Also multiply the breadth difference of 1,000 cun by the north way's height of 900 cun, giving 900,000 square cun for the dividend. Again divide by the platform height of 1,200, giving 750. Subtract this from the lower breadth of 1,500 cun, leaving 750 cun for the length of the north way. Add it to the lower breadth of 1,500, giving 2,250 cun, and multiply by the north way's height of 900 cun to get 2,025,000 square cun. Add this into the requirement as well, giving 8,123,400 in all. Multiply by half the way's width, 3 chi, to get 243,702,000 cubic cun. Add the preliminary volume of 343,450,400, giving 587,152,400 cubic cun for the combined rate.}
\Unit{shushu-047.12}{47.12}{次以基脚七層乗石版厚五寸，得三十五寸，為基高。次倍道濶，得一百二十，併下濶一千六百二十寸，得一千七百四十，乗下長一千八百二十，得二百一十六萬六千八百，為基率。次以下廣一千五百寸乗下袤一千七百寸，得二百五十五萬，減基率，餘六十一萬六千八百寸，乗基高三十五寸，得二千一百五十八萬八千寸，為石率。以石率減共率，餘五億六千五百五十六萬四千四百寸，為甎率。以甎積法一百八十寸除之，得一{\zhsmall 按三訛一}百一十四萬二千二十四片九分片之四。乃以石積法五千寸除石率二千一百五十八萬八千寸，得四千三百一十七片，為石版；不盡三十寸，棄之不輩。合問。}{Next multiply the thickness of a stone slab, 5 cun, by the 7 footing courses, giving 35 cun for the footing height. Then double the way's width, giving 120. Add the lower width of 1,620 cun to get 1,740, and multiply by the lower length of 1,820 to get 2,166,800 {\zhsmall [this edition: 3{,}166{,}800]} for the footing rate. Next multiply the lower breadth of 1,500 cun by the lower length of 1,700 cun to get 2,550,000, and subtract this from the footing rate. Multiply the remainder of 616,800 square cun by the footing height of 35 cun, giving 21,588,000 cubic cun for the stone rate. Subtract the stone rate from the combined rate, leaving 565,564,400 cubic cun for the brick rate. Divide it by the brick volume divisor of 180 cubic cun, giving 1 [Siku editors: 3 has been misprinted as 1],\(142{,}024\tfrac{4}{9}\) bricks. Now divide the stone rate of 21,588,000 cubic cun by the stone volume divisor of 5,000 cubic cun to get 4,317 stone slabs. Discard the remainder of 30 cubic cun {\zhsmall [this edition: 3,000]} without counting it as another slab. This agrees with the question.}
\Unit{shushu-048.1}{48.1}{按：右草自求甎砌臺身積至級數，皆無誤；求踏蹤數有誤；至求補數、需數，其法更多未合。如題内云：先用甎砌臺身，次用甎砌轉道，周圍五帶，並濶六尺，南北二平道，東西三峻道。如自臺下艮隅南升至巽，西折行至坤，北升至乾，東折行至艮，復南升至巽，乃登臺頂。是南北二平道至臺址，皆如一面平堆形；西峻道至臺址、東裏峻道至臺址，皆上如一面三角斜堆，下如一面平堆形；東外峻道至臺址，如一面三角斜堆形。法當按各形取積。}{[Siku editors: The working above is free of error from the volume of the platform's brick facing through the numbers of steps. The tread depths are wrong. When it comes to the supplement and the requirement, still more of the method fails to fit. As the question says: ``First face the body of the platform with brick, then build the winding way of brick, in 5 stretches around the platform, all 6 chi wide, with 2 level ways on the south and north and 3 steep ways on the east and west.'' Suppose one starts at the foot of the platform at the northeast corner and climbs south to the southeast corner, turns west and goes to the southwest corner, climbs north to the northwest corner, turns east and goes to the northeast corner, and climbs south again to the southeast corner. Only then does one reach the top of the platform. Thus the 2 level ways on the south and north, taken down to the platform base, are each shaped like one face of a level-topped mound. The west steep way and the inner east steep way, taken down to the platform base, are each shaped above like one face of a triangular sloping mound and below like one face of a level-topped mound. The outer east steep way, taken down to the platform base, is shaped like one face of a triangular sloping mound. The method should find the volume of each according to its shape.]}
\Unit{shushu-048.2}{48.2}{草中取二平道，皆如法；至取峻道，乃以道濶併下長為補，以南北道高、臺高三數併乗之為需，然後以半道濶乗之為積，其意殊不可解；然以數考之，有差至三之一者。又臺身外四面甎砌各加六尺，轉道東面加二層，三面各加一層，是臺基長一十九丈四尺，濶一十八丈；草中以下濶為一千七百四十寸，差少六尺；下長仍用一千八百二十寸，差少一丈二尺：皆疎漏之誤。}{[Siku editors: The working treats both level ways as it should. But for the steep ways it adds the width of a way to the lower length for the supplement, then adds the 3 heights of the south way, the north way, and the platform, and multiplies the supplement by their sum for the requirement. Finally it multiplies this by half the width of the way to get the volume. What this is meant to do is quite impossible to make out. But check the figures, and the discrepancy is as much as \(\tfrac{1}{3}\) in some cases. Again, the brick facing adds 6 chi on each of the 4 outer faces of the platform body. The winding way adds 2 layers on the east face and 1 each on the other 3 faces. So the platform footing is 19 zhang 4 chi long and 18 zhang wide. The working uses 1,740 cun for the lower width, which is 6 chi too little, and still uses 1,820 cun for the lower length, which is 1 zhang 2 chi too little. These errors are all oversights.]}
\Unit{shushu-048.3}{48.3}{今自求踏蹤至末，皆另步之。法：以臺上長減下長，餘一千寸，半之，得五百寸，為勾率。以乗南道高四百八十寸，得二十四萬寸，為實；如臺高一千二百寸而一，得二百寸，為底率。以減下長，得一千六百二十寸，為底股。以外道級八十約之，得二尺零二分半，為東外道踏蹤。又以底率減底股，餘一千四百二十寸，為中底。以勾率五百乗中停高四百二十寸，得二十一萬寸，如臺高寸而一，得一百七十五寸，為中率。以減中底，餘一千二百四十五寸，為中股。以西道級七十約之，得一尺七寸七分又七分分之六，為西道踏蹤。以中率減中股，餘一千零七十寸，為上底。以勾率五百乗上停高三百寸，得一十五萬寸，如臺高而一，得一百二十五寸，為上率。以減上底，餘九百四十五寸，為上股。以裏道五十約之，得一尺八寸九分，為裏道踏蹤。次以道濶加下長，與下停高相乗，得九十萬二千四百寸，為倍東外峻道三角形立面。中底與中停高相乗，得五十九萬六千四百寸，為倍}{[Siku editors: We now work everything out afresh from the tread depths to the end. Method: Subtract the platform's upper length from the lower length, leaving 1,000 cun. Halve it, giving 500 cun for the base rate. Multiply by the south way's height of 480 cun, giving 240,000 square cun for the dividend. Divide by the platform height of 1,200 cun to get 200 cun for the bottom rate. Subtract it from the lower length to get 1,620 cun for the bottom altitude. Divide it by the 80 steps of the outer way, giving 2 chi and \(2\tfrac{1}{2}\) fen for the outer east way's tread depth. Then subtract the bottom rate from the bottom altitude, leaving 1,420 cun for the middle base. Multiply the middle stage height of 420 cun by the base rate of 500, giving 210,000 square cun. Divide by the platform height in cun, giving 175 cun for the middle rate. Subtract it from the middle base, leaving 1,245 cun for the middle altitude. Divide it by the 70 steps of the west way, giving 1 chi 7 cun \(7\tfrac{6}{7}\) fen for the west way's tread depth. Subtract the middle rate from the middle altitude, leaving 1,070 cun for the upper base. Multiply the upper stage height of 300 cun by the base rate of 500, giving 150,000 square cun. Divide by the platform height to get 125 cun for the upper rate. Subtract it from the upper base, leaving 945 cun for the upper altitude. Divide by the 50 steps of the inner way, giving 1 chi 8 cun 9 fen for its tread depth. Next add the width of the way to the lower length and multiply by the lower stage height, giving 902,400 square cun for twice the vertical face area of the triangular shape of the outer east steep way. Multiply the middle base by the middle stage height, giving 596,400 square cun for twice {\zhsmall [this edition: the print has the next two passages in the wrong order: this goes on in 48.5]}]}
\Unit{shushu-048.4}{48.4}{上下外濶相減，餘一千寸，以北道高乗之，得九十萬，以臺高寸數除之，得七百五十寸，以減北下外濶，得九百九十寸，為北道上濶；與北下外濶相加，以北道乗之，得二百四十五萬七千寸，為倍北道至臺址平堆形立面。併倍二面數，得三百九十九萬三千寸。又併前五數之共數，得九百九十六萬九千寸。以半道濶三十寸乗之，得二億九千九百零七萬寸，為共道峻道積。又併前砌臺身積三億四千三百四十五萬零四百寸，得總積六億四千二百五十二萬零四百寸，為共率。次二因道濶，與下長相加，得一千九百四十寸，與南道下外濶一千八百寸相乗，得三百四十九萬二千寸。又以原下廣一千五百寸、下袤一千七百寸相乗，得二百五十五萬寸，以減外長濶相乗，餘九十四萬二千寸，以石基三十五寸乗之，得三千二百九十七萬寸，為}{[Siku editors: subtract the upper outer width from the lower outer width, leaving 1,000 cun. Multiply it by the north way's height to get 900,000. Divide by the platform height in cun to get 750 cun. Subtract this from the north lower outer width to get 990 cun for the upper width of the north way. Add it to the north lower outer width and multiply by the north way's height, giving 2,457,000 square cun for twice the vertical face area of the level-topped mound from the north way down to the platform base. Add the doubled areas of the 2 faces, giving 3,993,000 square cun. Add the sum of the earlier 5 numbers as well to get 9,969,000 square cun. Multiply by half the way's width, 30 cun, giving 299,070,000 cubic cun for the combined volume of the ways and the steep ways. Add the earlier volume of the platform's brick facing, 343,450,400 cubic cun, giving a total volume of 642,520,400 cubic cun for the combined rate. Next multiply the width of a way by 2 and add it to the lower length, giving 1,940 cun. Multiply it by the south way's lower outer width of 1,800 cun to get 3,492,000. Multiply the original lower breadth of 1,500 cun by the lower length of 1,700 cun to get 2,550,000 square cun and subtract this from the product of the outer length and width. Multiply the remainder of 942,000 square cun by the stone footing's 35 cun, giving 32,970,000 cubic cun for the {\zhsmall [this edition: goes on in 48.6]}]}
\Unit{shushu-048.5}{48.5}{西峻道上三角形立面。中底、下底併，與下停高相乗，得一百五十五萬五千二百寸，為倍西峻道下平堆形立面。上底、上停高相乗，得三十二萬一千寸，為倍東裏道上三角形立面。上底、下底併，與中停高、下停高併相乗，得二百六十萬零一千寸，為倍東裏道下平堆形立面。倂五數，共得五百九十七萬六千寸，比舊草所用需數大一百一十二萬五千六百寸。次求南北平道立面：先以上下濶俱加三道濶，得上外濶八百寸，下外濶一千八百寸。上下外濶相減，餘一千寸，以南道高乗之，得四十八萬寸，以臺高寸除之，得四百寸，為減率。以減下外濶，得一千四百寸，為南道上濶；與下外濶相併，以南道高乗之，得一百五十三萬六千寸，為倍南道至臺址平堆形立面。又以上下濶各加倍道濶，得北上外濶七百四十寸，北下外濶一千七百四十寸。北}{[Siku editors: the vertical face area of the upper triangle of the west steep way. Add the middle and lower bases and multiply their sum by the lower stage height, giving 1,555,200 square cun for twice the vertical face area of the lower level-topped mound of the west steep way. Multiply the upper base by the upper stage height, giving 321,000 square cun for twice the vertical face area of the upper triangle of the inner east way. Add the upper and lower bases and multiply their sum by the sum of the middle and lower stage heights, giving 2,601,000 square cun for twice the vertical face area of the lower level-topped mound of the inner east way. Add all 5 numbers to get 5,976,000 square cun, which is 1,125,600 square cun more than the requirement used in the old working. Next find the vertical face areas of the south and north level ways. First add the widths of 3 ways to each of the upper and lower widths, giving an upper outer width of 800 cun and a lower outer width of 1,800 cun. Subtract the upper outer width from the lower, leaving 1,000 cun. Multiply it by the south way's height to get 480,000 square cun and divide by the platform height in cun, giving 400 cun for the deduction rate. Subtract it from the lower outer width, giving 1,400 cun for the upper width of the south way. Add this to the lower outer width and multiply by the south way's height, giving 1,536,000 square cun for twice the vertical face area of the level-topped mound from the south way down to the platform base. Now add twice the width of a way to each of the upper and lower widths, giving a north upper outer width of 740 cun and a north lower outer width of 1,740 cun. On the north, {\zhsmall [this edition: goes on in 48.4]}]}
\Unit{shushu-048.6}{48.6}{石率。以石率減共率，餘六億零九百五十五萬零四百寸，為甎率。以甎長、濶、厚連乗，得一百八十寸，為甎法；以石長、濶、厚連乗，得五千寸，為石法。以甎法除甎率，得三百三十八萬六千三百九十一片九分片之一，為共用甎數；以石法除石率，得六千五百九十四片，為共用石數。}{[Siku editors: stone rate. Subtract the stone rate from the combined rate, leaving 609,550,400 cubic cun for the brick rate. Multiply the brick length, width, and thickness together to get 180 cubic cun for the brick divisor. Multiply the stone length, width, and thickness together to get 5,000 cubic cun for the stone divisor. Divide the brick rate by the brick divisor, giving \(3{,}386{,}391\tfrac{1}{9}\) bricks for the total number of bricks needed. Divide the stone rate by the stone divisor, giving 6,594 slabs for the total number of stone slabs needed.]}
\Problem{56}{Work Quota for Ramming a Hall Foundation}
\UnitHead{shushu-048.7}{48.7}{堂隍程築}{Work Quota for Ramming a Hall Foundation}
\Unit{shushu-048.8}{48.8}{問：有營造地基，長二十一丈，濶一十七丈。先令七人築堅三丈，計功二日。今涓吉立木有日，欲限三日築了，每日合收杵手幾何？答曰：日收五百五十五工三分工之一。}{Question: There is a building foundation 21 zhang long and 17 zhang wide. First, 7 people were set to ram 3 square zhang solid, and the work took 2 days. Now an auspicious day has been set for raising the timbers, and the ramming is to be finished within 3 days. How many rammers should be taken on each day? Answer: Take on \(555\tfrac{1}{3}\) workdays a day.}
\Unit{shushu-048.9}{48.9}{術曰：以長乗濶，又乗原日、原人，為實；以限日乗築丈數，為法；除之，得人夫。}{Method: Multiply the length by the width, then multiply by the original number of days and the original number of people for the dividend. Multiply the allotted days by the number of square zhang rammed for the divisor. Divide to get the number of laborers.}
\Unit{shushu-048.10}{48.10}{草曰：以長二十一丈乗濶一十七丈，得三百五十七丈；又乗原二日，得七百一十四；又乗原七人，得四千九百九十八，為工實。以限三日乗原築三丈，得九，為法。除實，得五百五十五工，不盡三，與法俱三約之，為三分工之一。為日收五百五十五工三分工之一。合問。}{Working: Multiply the length, 21 zhang, by the width, 17 zhang, to get 357 square zhang. Multiply this by the original 2 days to get 714, and again by the original 7 people to get 4,998, the labor dividend. Multiply the allotted 3 days by the 3 square zhang originally rammed to get 9, the divisor. Divide the dividend to get 555 workdays with a remainder of 3. Reduce the remainder and the divisor together by 3 to get \(\tfrac{1}{3}\) of a workday. Thus take on \(555\tfrac{1}{3}\) workdays a day. This agrees with the question.}
\Problem{57}{Reckoning Area and Volume for Brick Paving}
\UnitHead{shushu-048.11}{48.11}{砌甎計積}{Reckoning Area and Volume for Brick Paving}
\Unit{shushu-049.1}{49.1}{問有交到六門甎一十五垜，每垜高五尺，濶八尺，長一丈；其甎毎片長八寸，濶四寸，厚一寸。欲砌地面使用：堂屋三間，各深三丈，共濶五丈二尺；書院六間，各深一丈五尺，各濶一丈二尺；後閤四間，各深一丈三尺，内二間濶一丈，次二間濶一丈五尺；亭子地面之長濶幾何？答曰：見有一十八萬七千五百片，今用一萬六千四百六片四分片之一，外餘一十七萬一千九十三片四分片之三。}{Question: 15 stacks of bricks have been delivered to the six gates. Each stack is 5 chi high, 8 chi wide, and 1 zhang long. Each brick is 8 cun long, 4 cun wide, and 1 cun thick. The bricks are to be used to pave the floors: 3 bays of the main hall, each 3 zhang deep and together 5 zhang 2 chi wide; 6 bays of the study hall, each 1 zhang 5 chi deep and 1 zhang 2 chi wide; 4 bays of the rear quarters, each 1 zhang 3 chi deep, 2 of them 1 zhang wide and the other 2 each 1 zhang 5 chi wide. How long and how wide is the pavilion floor {\zhsmall [this edition: words are missing; the working counts 10 pavilions, each 1 zhang 4 chi square]}? Answer: There are 187,500 bricks on hand; \(16{,}406\tfrac{1}{4}\) are used now, and \(171{,}093\tfrac{3}{4}\) are left over.}
\Unit{shushu-049.2}{49.2}{術曰：以少廣求之。置各地面深濶相乗，以間數若所數乗之，共為實；甎長濶相乗為甎平法，除，得今用甎數。次以甎垜高、長、濶相乗為實，却以甎法乗厚，得數為甎積法，除之，得毎垜甎數。次以垜數乗之，得見有甎，以減今用甎，得餘甎。}{Method: Seek it by Small Width. Set out the depth and width of each floor and multiply them together, then multiply by the number of bays or sites. Add all the products for the dividend. Multiply the brick length by the width for the brick area divisor. Divide to get the number of bricks used now. Next multiply the height, length, and width of a stack for the dividend. Now multiply the brick divisor by the thickness, and take the result as the brick volume divisor. Divide to get the number of bricks in each stack. Then multiply by the number of stacks to get the bricks on hand. Subtract this from the bricks used now {\zhsmall [this edition: the other way round, as in the working]} to get the bricks left over.}
\Unit{shushu-049.3}{49.3}{草曰：置堂濶五丈二尺，乗深三丈，得一十五萬六千寸於上。又置書院深一丈五尺，乗濶一丈二尺，得一萬八千寸，又以六間乗之，得一十萬八千寸，加上，共得二十六萬四千寸，併上。又置後閤濶一丈，併濶一丈五尺，得二丈五尺，又以各二間乗之，得五百寸，以乗各深一丈三尺，得六萬五千寸，加上，得三十二萬九千寸，併上。次置亭基一丈四尺，自乗，得一萬九千六百寸，以一十所乗之，得一十九萬六千寸，又併上，共得五十二萬五千寸，為實。以甎長八寸乗濶四寸，得三十二寸，為甎平法，除之，得一萬六千四百六片四分片之一，為共用甎。次置毎垜高五尺，乗濶八尺，得四千寸，又乗長一丈，得四十萬寸，為毎垜實；却以甎平法三十二寸乗厚一寸，只得三十二寸，為甎積法，除之，得一萬二千五百片，又以十五垜乗之，得一十八萬七千五百片，為見有甎；内減今用甎，餘有一十七萬一千九十三片四分片之三，為外餘瓦數。合問。}{Working: Set out the width of the main hall, 5 zhang 2 chi, and multiply by its depth, 3 zhang, to get 156,000 square cun at the top. Next set out the depth of the study hall, 1 zhang 5 chi, and multiply by its width, 1 zhang 2 chi, to get 18,000 square cun. Multiply by the 6 bays to get 108,000 square cun. Add this at the top, making 264,000 square cun in all, and enter the sum there. Next set out the width of the rear quarters, 1 zhang, and add the width of 1 zhang 5 chi to get 2 zhang 5 chi. Multiply by the 2 bays of each width to get 500 cun, then multiply by their common depth, 1 zhang 3 chi, to get 65,000 square cun. Add this at the top to get 329,000 square cun and enter the sum there. Then set out 1 zhang 4 chi for the pavilion base and multiply it by itself to get 19,600 square cun. Multiply by the 10 sites to get 196,000 square cun and add this at the top as well, making 525,000 square cun in all for the dividend. Multiply the brick length, 8 cun, by the width, 4 cun, to get 32 square cun as the brick area divisor. Divide to get \(16{,}406\tfrac{1}{4}\) bricks used in all. Next set out the height of each stack, 5 chi, and multiply by the width, 8 chi, to get 4,000 square cun. Multiply again by the length, 1 zhang, to get 400,000 cubic cun for the dividend for each stack. Now multiply the brick area divisor, 32 square cun, by the thickness, 1 cun, to get just 32 cubic cun for the brick volume divisor. Divide to get 12,500 bricks, then multiply by the 15 stacks to get 187,500 bricks on hand. Subtract the bricks now used from this, leaving \(171{,}093\tfrac{3}{4}\) as the number of tiles {\zhsmall [this edition: bricks]} left over. This agrees with the question.}
\UnitEnd{shushu-049.4}{49.4}{《數學九章》卷七上}{Mathematical Treatise in Nine Sections, Volume 7, Part 1}
\Chapter{15}{卷七下}{Volume 7, Part 2. Construction (\emph{yingjian})}{Volume 7, Part 2. Construction (yingjian)}{Volume 7, Part 2. Construction (\emph{yingjian})}
\Unit{shushu-050.1}{50.1}{《欽定四庫全書》 《數學九章》卷七下 宋·秦九韶撰 營廷}{Imperially Commissioned Complete Library of the Four Treasuries. Mathematical Treatise in Nine Sections, Volume 7, Part 2. Written by Qin Jiushao of the Song. Construction {\zhsmall [this edition: the print has 營廷 here, by mistake for \mbox{營建]}}}
\Problem{58}{Reckoning the Construction of a City Wall}
\UnitHead{shushu-050.2}{50.2}{計定城築}{Reckoning the Construction of a City Wall}
\Unit{shushu-050.3}{50.3}{問：郡築一城，圍長一千五百一十丈；外築羊馬墻、𨳩壕，長與城同。城身髙三丈，靣闊三丈，下闊七丈五尺。羊馬墻髙一丈，靣闊五尺，下闊一丈。𨳩壕靣闊三十丈，下闊二十五丈。女頭鵲䑓共髙五尺五寸，共闊三尺六寸，共長一丈。鵲臺長一丈，髙五寸，闊五尺四寸。座子長一丈，髙二尺二寸五分，闊三尺六寸。肩子髙一尺二寸五分，闊三尺六寸，長八尺四寸。㡌子髙一尺五寸，闊三尺六寸，長六尺六寸。箭窻三眼，各闊六寸，長七寸五分，外眼比内眼斜低三寸。}{Question: A commandery is building a city wall with a circuit of 1,510 zhang. Outside it a sheep-and-horse wall is to be built and a moat dug, each the same length as the city wall. The body of the city wall is 3 zhang high, 3 zhang wide at the top, and 7 zhang 5 chi wide at the bottom. The sheep-and-horse wall is 1 zhang high, 5 chi wide at the top, and 1 zhang wide at the bottom. The moat is to be dug 30 zhang wide at the top and 25 zhang wide at the bottom. The battlement and magpie platform together are 5 chi 5 cun high, 3 chi 6 cun wide, and 1 zhang long. The magpie platform is 1 zhang long, 5 cun high, and 5 chi 4 cun wide. The base is 1 zhang long, 2 chi 2 cun 5 fen high, and 3 chi 6 cun wide. The shoulder is 1 chi 2 cun 5 fen high, 3 chi 6 cun wide, and 8 chi 4 cun long. The cap is 1 chi 5 cun high, 3 chi 6 cun wide, and 6 chi 6 cun long. There are 3 arrow slits, each 6 cun wide and 7 cun 5 fen long, sloping down so that the outer opening is 3 cun lower than the inner one.}
\Unit{shushu-050.4}{50.4}{取土用穿四堅三為率。週廻石版鋪城脚三層，每片長五尺，闊二尺，厚五寸。通身用甎包砌：下一丈九幅{\zhsmall 按：九幅即九層。}，中一丈七幅，上一丈五幅。甎每片長一尺二寸，闊六寸，厚二寸五分。䕶嶮牆髙三尺，闊一尺二寸{\zhsmall 按：此句贅。盖下既論幅，則不用闊，下當云每幅之闊為甎之長數。}，下脚髙一尺五寸，鋪甎三幅；上一尺五寸，鋪甎二幅。}{In taking earth, use the rate of 4 excavated to 3 compacted. Lay 3 layers of stone slabs all around the foot of the city wall, each slab 5 chi long, 2 chi wide, and 5 cun thick. Face the whole body with brick: 9 wythes in the bottom 1 zhang [Siku editors: 9 wythes are simply 9 layers], 7 in the middle 1 zhang, and 5 in the top 1 zhang. Each brick is 1 chi 2 cun long, 6 cun wide, and 2 cun 5 fen thick. The guard wall is 3 chi high and 1 chi 2 cun wide [Siku editors: This clause is redundant. Since what follows counts wythes, the width is not needed. What it should say below is that each wythe is as wide as a brick is long], with 3 wythes of brick laid in the bottom 1 chi 5 cun and 2 wythes laid in the top 1 chi 5 cun.}
\Unit{shushu-050.5}{50.5}{每長一丈，用木物料：永定柱二十條，長三丈五尺，徑一尺，每條栽埋工七分，串鑿工三分；爬頭拽後木共八十條，長二丈，徑七寸，每條作工三分，串鑿工二分；搏子木二百條，長一丈，徑三寸，每條作工二分，搬扛工二分；絍橛二千個，每個長一尺，方一寸，每個工七毫；絍索二千條，長一丈，徑五分，每條工九毫；石版一十片，匠一工，搬一工，每片灰一十觔；搬灰千觔用一工；甎匠每工砌七百片；石灰每甎一觔；蘆蓆一百五十領；青茅五百束；絲竿筀竹五十條；笍子水竹一十把，每把二尺圍；钁手、鍬手、擔土、杵手每工各六十尺；火頭一名受六十工；部押壕寨一名管一百二十工；每工日支新會一百文，米二升五合。欲知城牆堅積、壕積、壕深，共用木、竹、橛、索、甎、石、灰、蘆、茅、人工、錢、米數各㡬何？}{For each 1 zhang of length, the timbers and materials used are: 20 permanent posts, 3 zhang 5 chi long and 1 chi in diameter, each taking 7 fen of a workday to set in the ground and 3 fen to bore through; 80 head-grip and rear-pull timbers in all, 2 zhang long and 7 cun in diameter, each taking 3 fen of a workday to make and 2 fen to bore through; 200 clamping poles, 1 zhang long and 3 cun in diameter, each taking 2 fen of a workday to make and 2 fen to lift and carry; 2,000 lashing pegs, each 1 chi long and 1 cun square, at 7 hao of a workday each; 2,000 lashing ropes, each 1 zhang long and 5 fen in diameter, at 9 hao of a workday each; 10 stone slabs, with 1 workday for the mason and 1 workday for hauling, and 10 jin of lime for each slab. Hauling 1,000 jin of lime takes 1 workday. A bricklayer lays 700 bricks per workday, and each brick takes 1 jin of lime. There are 150 reed mats, 500 bundles of green thatch grass, 50 thread poles of gui bamboo, and 10 bundles of ruizi water bamboo, each bundle 2 chi around. The mattock hands, shovelers, earth carriers, and rammers each do 60 cubic chi per workday. 1 cook serves 60 workers, and 1 moat-and-stockade overseer is in charge of 120 workers. For each workday, pay out 100 wen in new notes and 2 sheng 5 ge of rice. One wishes to know the volumes of rammed earth in the city wall and the outer wall, the volume and depth of the moat, and how much of each is used in all: timber, bamboo, pegs, ropes, bricks, stone, lime, reeds, thatch grass, labor, cash, and rice.}
\Unit{shushu-050.6}{50.6}{按：題意掘土為壕以築城，城身及羊馬牆身共積即壕身積，語中未詳。羊馬牆及壕周遶城外，當長于城周，題中未載距城尺數。城牆用甎包砌，當計三靣，題中只計一靣。皆屬疎漏。䕶險牆應以甎長為闊，題中復言闊之尺數；柱、木、䋲、橛等徑、方、長短，術草不用其數，題中亦皆𨳩載，未免冗繁。然古啇功之略猶可見焉，故于草中就其所問之意而改正之。}{[Siku editors: The intent of the problem is to dig earth to make the moat in order to build the city wall, so that the combined volume of the body of the city wall and the body of the sheep-and-horse wall equals the volume of the body of the moat, which is not stated in detail in the wording. The sheep-and-horse wall and the moat run around the outside of the city wall, so they ought to be longer than the city's perimeter, yet the problem does not record how many chi they are from the city wall. The city wall is faced with bricks, so three faces ought to be counted, yet the problem counts only one face. All of these are oversights. The parapet wall ought to take the length of a brick as its width, yet the problem states its width in chi as well. And as for the diameters, square sections, and lengths of the posts, timbers, ropes, stakes, and the like, the method and working do not use their numbers, yet the problem lists them all as well, which is unavoidably redundant. Still, the outline of the ancient construction-work methods can be seen here, so in the working we have made corrections in accordance with the intent of what was asked.]}
\Unit{shushu-050.7}{50.7}{答曰：城積二千三百七十八萬二千五百尺，堅積；牆積一百一十三萬二千五百尺，堅積；壕積三千三百二十二萬尺，穿積；壕深八丈；永定柱三萬二百條，每條長三丈五尺，徑一尺；爬頭拽後木一十二萬八百條，每條長二丈，徑七寸；搏子木三十萬二千條，毎條長一丈，徑三寸；絍橛子三百二萬個，每個長一尺，方一寸；絍索三百二萬條，每條長一丈，徑五分；蘆蓆二十二萬六千五百領；青茅七十五萬五千束，每束六尺圍；筀竹七萬五千五百竿；水竹一萬五千一百把，毎把二寸圍；石版一萬五千一百片；城甎一千二百八十三萬三千四百九十片；石灰一千二百九十八萬四千四百九十觔；用工二百萬三千七百七十工；新會二十萬三百七十七貫文；支米五萬九十四石二斗五升。}{Answer: The city wall has 23,782,500 cubic chi of rammed earth; the outer wall has 1,132,500 cubic chi of rammed earth; the moat has an excavated volume of 33,220,000 cubic chi and a depth of 8 zhang {\zhsmall [this edition: 8 chi]}. There are 30,200 permanent posts, each 3 zhang 5 chi long and 1 chi in diameter; 120,800 head-grip and rear-pull timbers, each 2 zhang long and 7 cun in diameter; 302,000 clamping poles, each 1 zhang long and 3 cun in diameter; 3,020,000 lashing pegs, each 1 chi long and 1 cun square; 3,020,000 lashing ropes, each 1 zhang long and 5 fen in diameter; 226,500 reed mats; 755,000 bundles of green thatch grass, each bundle 6 chi around; 75,500 poles of gui bamboo; 15,100 bundles of water bamboo, each bundle 2 cun around {\zhsmall [this edition: 2 chi, as in the question]}; 15,100 stone slabs; 12,833,490 city-wall bricks; and 12,984,490 jin of lime. The work takes 2,003,770 workdays. The pay is 200,377 guan in new notes, and the rice to be issued is 50,094 dan 2 dou 5 sheng.}
\Unit{shushu-050.8}{50.8}{按：右答數石版、城甎、石灰三數俱誤，餘數亦多偶合，具詳草後。}{[Siku editors: Among the preceding answer numbers, all three numbers for stone slabs, city bricks, and lime are wrong, and many of the remaining numbers agree only by coincidence. The details are set out in full after the working.]}
\Unit{shushu-050.9}{50.9}{術曰：以啇功求之。置城及牆上下廣，各併之，乘髙，進位，半之，各得每丈積率；併之，為共率。先以每功尺除之，又以諸色工各數乘之，為土功丈率。次置柱、木、橛、索，乘其每條叚功，得各共功。次置城方一丈，自之，乘用甎總幅數，為實；以甎長乘厚，為則法；除實，得城身用甎。次置鵲臺、座子、肩子、㡌子各髙、闊、長相乘，為寄，併之于上。次箭窻眼髙依差寸求斜深虚積，減寄，餘為女頭甎實；以則法乘甎闊，為甎積法；除之，得女頭臺用磚。}{Method: Seek it by Assessing Labor. Set out the upper and lower breadths of the city wall and the outer wall, and add each pair. Multiply each by its height, advance a place, and halve to get each volume rate per zhang. Add them for the combined rate. First divide by the cubic chi per workday, then multiply by the number of kinds of labor for the earthwork rate per zhang. Next set out the posts, timbers, pegs, and ropes, and multiply each count by the workdays per piece to get each total. Then set out 1 zhang as the side of a square on the city wall, multiply it by itself, and multiply by the total number of wythes of brick for the dividend. Multiply the brick length by the thickness for the standard divisor. Divide the dividend to get the bricks used for the body of the city wall. Next multiply the height, width, and length of each of the magpie platform, base, shoulder, and cap, holding the products in reserve and adding them at the top. Then use the height of the arrow-slit opening and the difference in cun to find the void volume along the sloping depth. Subtract this from the amount in reserve, leaving the brick dividend for the battlement. Multiply the standard divisor by the brick width for the brick volume divisor. Divide to get the bricks used for the battlement platform.}
\Unit{shushu-050.10}{50.10}{又置䕶險牆髙，以丈乘而半之，又乘上下幅共數，為實；以磚闊、厚相乘，為法；除之，得䕶險牆用甎。併三項用甎，為都實；以毎功片為法，除之，得甎匠功。以每丈用石叚數求石匠工；以搬每丈石求搬石工。以片用灰數乘都甎，得甎用灰；以每丈石版數乘片用灰，得石用灰；併之，為甎石共灰；以每工搬灰數除之，得搬灰工。併諸作工，為實；以火頭、壕寨每管人數各為法；除之，得各數；又併之，為都工。然後以城圍通長偏乘諸項毎丈率積、灰、各工料，得共數。}{Then set out the height of the guard wall, multiply by a zhang, and halve. Multiply again by the total number of wythes above and below for the dividend. Multiply the brick width by the thickness for the divisor. Divide to get the bricks used for the guard wall. Add the bricks for the 3 items for the total dividend. Take the number of bricks per workday for the divisor and divide to get the bricklayers' workdays. Find the masons' workdays from the number of pieces of stone used per zhang, and the stone-hauling workdays from the hauling needed for the stone per zhang. Multiply the total number of bricks by the lime per brick to get the lime for the bricks. Multiply the number of stone slabs per zhang by the lime per slab to get the lime for the stone. Add them to get the lime for brick and stone together. Divide by the lime hauled per workday to get the workdays for hauling lime. Add the workdays for all the trades for the dividend. Take the number of people served by each cook and the number in each moat-and-stockade overseer's charge as the divisors. Divide to get the number for each, then add them in for the total workdays. Only then multiply the volume rates per zhang for the various items, the lime, and the amounts of labor and materials, each by the full circuit of the city wall, to get the totals.}
\Unit{shushu-050.11}{50.11}{女頭圍{\zhsmall 按：舊圖在術前，其尺數多未合，今改正，移于此。}}{Battlement circumference {\zhsmall [this edition: \mbox{圖,} diagram]} [Siku editors: The old diagram stood before the method, and many of its measurements in chi did not agree. Now it is corrected and moved here.]}
\Diagram{\begin{tikzpicture}[x=5.6mm,y=5.6mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\filldraw[fill=white,line width=.3pt] (0,0) -- (-1.728,4.158) -- (-1.728,4.658) -- (0,0.5) -- cycle;
\filldraw[fill=white,line width=.3pt] (0,0) -- (10,0) -- (10,0.5) -- (0,0.5) -- cycle;
\filldraw[fill=white,line width=.3pt] (0,0.5) -- (10,0.5) -- (8.272,4.658) -- (-1.728,4.658) -- cycle;
\filldraw[fill=white,line width=.3pt] (-0.288,1.193) -- (-1.44,3.965) -- (-1.44,6.215) -- (-0.288,3.443) -- cycle;
\filldraw[fill=white,line width=.3pt] (-0.288,1.193) -- (9.712,1.193) -- (9.712,3.443) -- (-0.288,3.443) -- cycle;
\filldraw[fill=white,line width=.3pt] (-0.288,3.443) -- (9.712,3.443) -- (8.56,6.215) -- (-1.44,6.215) -- cycle;
\filldraw[fill=white,line width=.3pt] (0.512,3.443) -- (-0.64,6.215) -- (-0.64,7.465) -- (0.512,4.693) -- cycle;
\filldraw[fill=white,line width=.3pt] (0.512,3.443) -- (8.912,3.443) -- (8.912,4.693) -- (0.512,4.693) -- cycle;
\filldraw[fill=white,line width=.3pt] (0.512,4.693) -- (8.912,4.693) -- (7.76,7.465) -- (-0.64,7.465) -- cycle;
\filldraw[fill=white,line width=.3pt] (1.412,4.693) -- (0.26,7.465) -- (0.26,8.965) -- (1.412,6.193) -- cycle;
\filldraw[fill=white,line width=.3pt] (1.412,4.693) -- (8.012,4.693) -- (8.012,6.193) -- (1.412,6.193) -- cycle;
\filldraw[fill=white,line width=.3pt] (1.412,6.193) -- (8.012,6.193) -- (6.86,8.965) -- (0.26,8.965) -- cycle;
\draw[line width=.3pt] (2.187,3.443) -- (2.187,4.043) -- (2.937,4.043) -- (2.937,3.443) -- cycle;
\draw[line width=.3pt] (6.487,3.443) -- (6.487,4.043) -- (7.237,4.043) -- (7.237,3.443) -- cycle;
\draw[line width=.3pt] (4.337,4.093) -- (4.337,4.693) -- (5.087,4.693) -- (5.087,4.093) -- cycle;
\end{tikzpicture}}{The battlement. From below: the magpie platform \mbox{(鵲臺),} the base \mbox{(座子),} the shoulder \mbox{(肩子)} with the 3 arrow slits \mbox{(箭窻),} and the cap \mbox{(㡌子).}}
\Unit{shushu-050.12}{50.12}{草曰：置城上廣三丈，併下廣七丈五尺，得一十丈五尺；乘髙三丈，得三千一百五十尺；進位{\zhsmall 按：即十尺乘之。}，得三萬一千五百尺，半之，得一萬五千七百五十尺，為每丈城積率。置羊馬牆闊五尺，併下闊一丈，得一十五尺，乘髙一丈，得一百五十尺，進位，得一千五百尺，以半之，得七百五十尺，為羊馬牆每丈積率。併城牆二率，得一萬六千五百尺，為共率，以為實。以钁、鍬、擔工、杵手各六十尺為法，除實，得二百七十五工，以四色因之，得一千一百工，為钁、鍬、擔土、杵手工。}{Working: Set out the upper breadth of the city wall, 3 zhang, and add the lower breadth, 7 zhang 5 chi, to get 10 zhang 5 chi. Multiply by the height, 3 zhang, to get 3,150 square chi. Advance a place [Siku editors: That is, multiply by 10 chi.] to get 31,500 cubic chi, and halve to get 15,750 cubic chi, the volume rate for each zhang of city wall. Set out the width of the sheep-and-horse wall, 5 chi, and add the lower width, 1 zhang, to get 15 chi. Multiply by the height, 1 zhang, to get 150 square chi. Advance a place to get 1,500 cubic chi, and halve to get 750 cubic chi, the volume rate for each zhang of sheep-and-horse wall. Add the 2 rates for the city wall and outer wall to get 16,500 cubic chi, and take this combined rate as the dividend. Take the 60 cubic chi each for mattock hands, shovelers, earth carriers, and rammers as the divisor. Divide the dividend to get 275 workdays, then multiply by the 4 kinds of labor to get 1,100 workdays for mattocking, shoveling, carrying earth, and ramming.}
\Unit{shushu-051.2}{51.2}{置永定柱二十條，乘每條栽埋工七分，得一十四工；又乘串鑿工三分，得六工；計二十工，為永定柱工。置爬頭拽後木八十條，乘作工三分，得二十四工；又乘串鑿工二分，得一十六工；計四十工，為爬頭拽後木工。置搏子木二百條，乘作工二分，得四十工；又乘搬扛工二分，得四十工；計八十工，為搏子木工。置絍撅二千箇，乘作工七毫，得一十四工；絍索二千條，乘作工九毫，得一十八工；計三十二工，為橛索共工。}{Set out the 20 permanent posts and multiply by the 7 fen of a workday to set each in the ground, giving 14 workdays. Multiply the count again by the 3 fen for boring through, giving 6 workdays. Reckon 20 workdays for the permanent posts. Set out the 80 head-grip and rear-pull timbers and multiply by the 3 fen of a workday to make each, giving 24 workdays. Multiply the count again by the 2 fen for boring through, giving 16 workdays. Reckon 40 workdays for the head-grip and rear-pull timbers. Set out the 200 clamping poles and multiply by the 2 fen of a workday to make each, giving 40 workdays. Multiply the count again by the 2 fen for lifting and carrying, giving 40 workdays. Reckon 80 workdays for the clamping poles. Set out the 2,000 lashing pegs and multiply by the 7 hao of a workday to make each, giving 14 workdays. Multiply the 2,000 lashing ropes by the 9 hao of a workday to make each, giving 18 workdays. Reckon 32 workdays for pegs and ropes together.}
\Unit{shushu-051.3}{51.3}{乃以城牆女頭甎積求甎匠工。置城身方一丈自乘，一百尺于上；次置下九幅、中七幅、上五幅，併之，得二十一幅，乘上，得二千一百尺。甎長有寸，以寸通之，為二十一萬寸，為實。{\zhsmall 按：此條誤，應減去三層石脚積，餘為甎實，方合。}以甎長一十二寸乘厚二寸五分，得三十寸，為則法{\zhsmall 按：則法即甎立長靣數，葢論幅數，則不用求積也。}，除實，得七千片，為城身甎數。}{Now find the bricklayers' workdays from the volume of brickwork in the city wall and battlement. Set out 1 zhang as the side of a square on the body of the city wall and multiply it by itself, putting 100 square chi at the top. Next set out the 9 bottom wythes, the 7 middle wythes, and the 5 top wythes. Add them to get 21 wythes, and multiply the number at the top by this to get 2,100 square chi. The brick length includes cun, so convert to cun, giving 210,000 square cun for the dividend. [Siku editors: This step is wrong. The area of the 3 stone layers at the foot should be taken away. Only with the remainder as the brick dividend will it agree.] Multiply the brick length, 12 cun, by the thickness, 2 cun 5 fen, to get 30 square cun for the standard divisor [Siku editors: The standard divisor is just the measure of the brick's long vertical face. Since one is reckoning in wythes, there is no need to find the volume], and divide the dividend to get 7,000 bricks for the body of the city wall.}
\Unit{shushu-051.4}{51.4}{又置鵲臺髙五寸，乘闊五尺四寸，得二百七十寸；又乘長一丈，得二萬七千寸，寄上。又置座子髙二尺二寸五分，乘闊三尺六寸，得八百一十寸；又乘長一丈，得八萬一千寸，加寄。又置肩子髙一尺二寸五分，乘闊三尺六寸，得四百五十寸；又乘長八尺四寸，得三萬七千八百寸，又加寄。又置㡌子髙一尺五寸，乘闊三尺六寸，又乘長六尺六寸，得三萬五千六百四十寸，又加寄，共得一十八萬一千四百四十寸，共為寄。}{Next set out the height of the magpie platform, 5 cun, and multiply by its width, 5 chi 4 cun, to get 270 square cun. Multiply again by the length, 1 zhang, to get 27,000 cubic cun, and hold this in reserve at the top. Next set out the height of the base, 2 chi 2 cun 5 fen, and multiply by its width, 3 chi 6 cun, to get 810 square cun. Multiply again by the length, 1 zhang, to get 81,000 cubic cun, and add this to the amount in reserve. Next set out the height of the shoulder, 1 chi 2 cun 5 fen, and multiply by its width, 3 chi 6 cun, to get 450 square cun. Multiply again by the length, 8 chi 4 cun, to get 37,800 cubic cun, and add this to the amount in reserve as well. Then set out the height of the cap, 1 chi 5 cun, multiply by its width, 3 chi 6 cun, and again by its length, 6 chi 6 cun, to get 35,640 cubic cun. Add this too, making 181,440 cubic cun in all, to be held in reserve.}
\Unit{shushu-051.5}{51.5}{其箭窻内外眼雖差三寸，于斜深虚積将盈補虧，與直深等。以窻闊六寸乘長七寸五分，得四十五寸；又乘座闊三尺六寸，得一千六百二十寸，為窻積。{\zhsmall 按：箭眼三，當三因之，此用一眼數，誤。}以減寄，餘一十七萬九千八百二十寸，為實。置甎則法三十寸，乘甎闊六寸，得一百八十寸，為甎則法，除實，得九百九十九片，為女頭鵲臺共甎。}{Although the inner and outer openings of the arrow slit differ by 3 cun, use the excess in the void along the sloping depth to fill the shortfall, and the volume is the same as for a straight depth. Multiply the slit width, 6 cun, by the length, 7 cun 5 fen, to get 45 square cun. Multiply again by the width of the base, 3 chi 6 cun, to get 1,620 cubic cun, the volume of the slit. [Siku editors: There are 3 arrow slits, so this should be multiplied by 3. It is wrong to use the number for 1 slit here.] Subtract this from the amount in reserve, leaving 179,820 cubic cun for the dividend. Set out the brick standard divisor, 30 square cun, and multiply by the brick width, 6 cun, to get 180 cubic cun for the brick standard divisor. Divide the dividend to get 999 bricks for the battlement and magpie platform together.}
\Unit{shushu-051.6}{51.6}{又置䕶險牆髙三尺，乘每丈，得三千寸，以牆法當半折之，得一千五百寸；又乘上下五幅，得七千五百寸，為實。次以甎厚二寸五分乘闊六寸，得一十五寸，為甎法，除實，得五百片，為䕶險牆甎。次併三項甎八千四百九十九片，為毎丈用甎都實。以每工七百片為法，除實，得一十二工七百分工之九十九，為甎工。}{Next set out the height of the guard wall, 3 chi, and multiply by a zhang of length to get 3,000 square cun. The rule for the wall calls for halving this, giving 1,500 square cun. Multiply again by the 5 wythes above and below to get 7,500 square cun for the dividend. Then multiply the brick thickness, 2 cun 5 fen, by the width, 6 cun, to get 15 square cun for the brick divisor. Divide the dividend to get 500 bricks for the guard wall. Next add the bricks for the 3 items to get 8,499 bricks, the total dividend for the bricks used per zhang. Take 700 bricks per workday as the divisor. Divide the dividend to get \(12\tfrac{99}{700}\) workdays for bricklaying.}
\Unit{shushu-051.7}{51.7}{每丈用石版十片{\zhsmall 按：此條誤，應用一十六片二分。}，計一工；搬石十片，計一工。甎每片用灰一觔，命都甎，即甎用灰之數。又置每丈用石版一十片，每片用灰一十觔，相乘之，得一百觔，為石版用灰；併甎用灰八千四百九十九，得八千五百九十九觔，為甎石用灰數，為實。以毎工搬一千觔為法，除之，得八工一千分工之四百九十九，為搬灰工。}{For the 10 stone slabs used per zhang [Siku editors: This step is wrong. It should use 16 slabs and 2 fen of a slab], reckon 1 workday; for hauling 10 slabs of stone, reckon 1 workday. Each brick takes 1 jin of lime, so read the total brick count as the amount of lime used for the bricks. Then set out the 10 stone slabs used per zhang and the 10 jin of lime for each slab. Multiply them to get 100 jin of lime for the stone slabs. Add the 8,499 for the lime used on the bricks to get 8,599 jin, the lime for brick and stone, and take that as the dividend. Take the 1,000 jin hauled per workday as the divisor and divide to get \(8\tfrac{499}{1{,}000}\) {\zhsmall [this edition: 599]} workdays for hauling lime.}
\Unit{shushu-051.8}{51.8}{并石匠搬石二工，通前列土工一千一百、定柱工二十、爬頭拽後木工四十、搏子木工八十、橛索工三十二、甎工一十二工七百分工之九十九{\zhsmall 按：此數誤。}、搬灰八工千分工之四百九十九{\zhsmall 按：此數誤。}、石匠搬石共二工{\zhsmall 按：此數誤。}，併諸作工，餘分不同者，合分術入之，共得一千二百九十四工七千分工之一千四百八十九。{\zhsmall 按：甎工差多一工，石工差少一工，故相併之工數無差；分子則差少四千八百五十二分。}}{Add in the 2 workdays for the mason and for hauling stone, bringing together the workdays set out above: 1,100 for earthwork, 20 for permanent posts, 40 for head-grip and rear-pull timbers, 80 for clamping poles, 32 for pegs and ropes, \(12\tfrac{99}{700}\) for bricklaying [Siku editors: This number is wrong], \(8\tfrac{499}{1{,}000}\) for hauling lime [Siku editors: This number is wrong], and 2 in all for the mason and for hauling stone [Siku editors: This number is wrong]. Add the workdays for all the trades, entering the unlike remainder fractions by the method of adding fractions. This gives \(1{,}294\tfrac{1{,}489}{7{,}000}\) workdays in all. [Siku editors: The bricklaying is high by 1 workday and the stonework is low by 1 workday, so when they are added the number of whole workdays is not off. The numerator, though, is 4,852 parts too low.]}
\Unit{shushu-051.9}{51.9}{通分内子，得一百二十九萬五千四百八十九，為衆工實。置火頭每管六十人，分母乘之，得六萬，為法{\zhsmall 按：數誤，分母七千乘六十，應得四十二萬。}，除都工實，得火頭二十一人六萬分之三萬五千四百八十九。壕寨每部一百二十人，就倍火頭法六萬為十二萬，亦除衆工實，得壕寨十人十萬分之九萬五千四百八十九。}{Convert into parts and add in the numerator to get 1,295,489, the dividend for all the workdays. Set out the 60 people each cook is in charge of, multiply by the denominator to get 60,000 for the divisor [Siku editors: This number is wrong. The denominator, 7,000, multiplied by 60 should give 420,000], and divide the total labor dividend to get \(21\tfrac{35{,}489}{60{,}000}\) cooks. A moat-and-stockade overseer has charge of a crew of 120 people. Simply double the cook divisor of 60,000 to get 120,000 and divide the dividend for all the workdays by that too. This gives \(10\tfrac{95{,}489}{100{,}000}\) {\zhsmall [this edition: 120{,}000]} moat-and-stockade overseers.}
\Unit{shushu-051.10}{51.10}{列兩餘分及前諸作工餘七千分之一千四百八十九，三項，以合分術入之，得一工，不盡五十萬四十億分之三十萬二千三百六十九億四千萬分；求等，又約之，為八十四萬分之五十萬三千九百四十九分。乃又併之，共得一千三百二十六工，其餘分大約百分中之五十九，在半以上，收為一工，共定得一千三百二十七工{\zhsmall 按：此數偶合。}，為每丈都工。}{Set out the 2 remainder fractions and the earlier remainder of \(\tfrac{1{,}489}{7{,}000}\) for all the trades, 3 items in all. Enter them by the method of adding fractions to get 1 workday with a remainder of \(\tfrac{30{,}236{,}940{,}000{,}000}{50{,}004{,}000{,}000{,}000}\) {\zhsmall [this edition: 50{,}400{,}000{,}000{,}000]} of a workday. Seek the common measure, then reduce to \(\tfrac{503{,}949}{840{,}000}\). Now add them in to get 1,326 whole workdays in all. The remaining fraction is about \(\tfrac{59}{100}\). It is \(\tfrac{1}{2}\) or more, so count it as 1 workday, fixing the total at 1,327 workdays [Siku editors: This number agrees by chance.] for each zhang.}
\Unit{shushu-051.11}{51.11}{然後以城通長徧乘乘諸項。置城長一千五百一十丈，乘城率一萬五千七百五十尺，得二千三百七十八萬二千五百尺，為城堅積。又以城長乘牆率七百五十尺，得一百一十三萬二千五百尺，為牆堅積。併城牆二積，得二千四百九十一萬五千尺；又以墟率四因之，得九千九百六十六萬尺，為實；以堅率三約，得三千三百二十二萬尺，為壕積，以為實。以壕闊三十丈併下闊二十五丈，得五十五丈，以半之，得二百七十五尺，乘壕長一千五百一十丈，得四十一萬五千二百五十尺，為壕法，除實，得八丈，為壕深。}{Then multiply all through, multiplying each item by the full length of the city wall. Set out the city-wall length, 1,510 zhang, and multiply by the city-wall rate, 15,750 cubic chi, to get 23,782,500 cubic chi, the volume of rammed earth in the city wall. Again multiply the city-wall length by the outer-wall rate, 750 cubic chi, to get 1,132,500 cubic chi, the volume of rammed earth in the outer wall. Add the 2 volumes, for the city wall and the outer wall, to get 24,915,000 cubic chi. Multiply by the rate for the hollow, 4, to get 99,660,000 cubic chi for the dividend. Divide by the compacted rate, 3, to get 33,220,000 cubic chi, the volume of the moat, and take that as the dividend. Add the moat width of 30 zhang and the lower width of 25 zhang to get 55 zhang. Halve to get 275 chi, and multiply by the moat length of 1,510 zhang to get 415,250 square chi {\zhsmall [this edition: 4{,}152{,}500, so that the depth is 8 chi]} for the moat divisor. Divide the dividend to get 8 zhang for the moat depth.}
\Unit{shushu-051.12}{51.12}{求工料共數：如術，以城通長徧乘丈率工、永定柱、爬頭拽後木、搏子木、橛子木、絍索、蘆蓆、筀竹、水竹、青茅、城甎、石版、石灰，各得。以共工乘日支錢米，得共錢米。更不立草。}{To find the totals for labor and materials, follow the method and multiply the rates per zhang each by the full length of the city wall. This gives each total: workdays, permanent posts, head-grip and rear-pull timbers, clamping poles, wooden pegs, lashing ropes, reed mats, gui bamboo, water bamboo, green thatch grass, city-wall bricks, stone slabs, and lime. Multiply the total workdays by the daily allowances of cash and rice to get the total cash and rice. No further working is set out.}
\Unit{shushu-051.13}{51.13}{按：草中法數有不合者，逐條改正如左。}{[Siku editors: Where the methods and numbers in the working fail to agree, we correct them item by item as follows.]}
\Unit{shushu-051.14}{51.14}{一、題言城脚週廻鋪石版三層，通身用甎包砌。應于先求得一丈自乘幅數再乘之二十一萬寸數内，減去三層石脚之一萬三千五百寸，餘一十九萬六千五百寸，為甎實；以甎則三十寸除之，得六千五百五十觔，為甎數。草中即以全積為甎實，故得數差多四百五十片。}{[Siku editors: Item: The question says to lay 3 layers of stone slabs around the foot of the city wall and face the whole body with brick. First multiply 1 zhang by itself and then by the number of wythes, giving 210,000 square cun. From this one should subtract 13,500 square cun for the 3 stone layers at the foot, leaving 196,500 square cun as the brick dividend. Divide by the brick standard of 30 square cun, giving 6,550 jin {\zhsmall [this edition: pieces]} for the number of bricks. The working simply takes the entire area for the brick dividend, so its result is 450 bricks too high.]}
\Unit{shushu-051.15}{51.15}{一、女頭鵲臺全積一十八萬一千四百四十寸，一箭窻虚積一千六百二十寸，三眼應三因之，得四千八百六十寸，以減全積，餘一十七萬六千五百八十寸，為實；以一甎積一百八十寸除之，得九百八十一片，為甎數。草中只減一眼虚積，故得數差多一十八片。}{[Siku editors: Item: The full volume of the battlement and magpie platform is 181,440 cubic cun. The void volume of 1 arrow slit is 1,620 cubic cun. For 3 slits this should be multiplied by 3, giving 4,860 cubic cun. Subtract this from the full volume, leaving 176,580 cubic cun for the dividend. Divide by the volume of 1 brick, 180 cubic cun, to get 981 bricks. The working subtracts the void volume of only 1 slit, so its result is 18 bricks too high.]}
\Unit{shushu-051.16}{51.16}{一、併城牆、鵲臺、䕶險牆三甎數，得共用甎八千零三十一片，草中差多四百六十八片。}{[Siku editors: Item: Add the 3 brick counts for the city wall, the magpie platform, and the guard wall to get 8,031 bricks used in all. The working is 468 bricks too high.]}
\Unit{shushu-051.17}{51.17}{一、題言城脚鋪石版三層，應以甎闊六寸乘九幅，得五十四寸，以一丈乘之，得五千四百寸，三因之，得一萬六千二百寸，為實；以石之長闊相乘，得一千寸，為法，除之，得一十六片二分。草中並無求法，但云毎丈用石版十片，差少六片二分。}{[Siku editors: Item: The question says to lay 3 layers of stone slabs at the foot of the city wall. One should multiply the brick width, 6 cun, by 9 wythes to get 54 cun, then multiply by 1 zhang to get 5,400 square cun. Multiply by 3 to get 16,200 square cun for the dividend. Multiply the stone length by the width to get 1,000 square cun for the divisor, and divide to get 16 slabs and 2 fen of a slab. The working gives no way of finding this at all. It just says 10 slabs per zhang, which is 6 slabs and 2 fen too few.]}
\Unit{shushu-051.18}{51.18}{一、石每片用灰十觔，甎每片用灰一觔，毎丈石用灰一百六十二觔，甎用灰八千零三十一觔，二共用灰八千一百九十三觔。草中石用灰差少六十二觔，甎用灰差多四百六十八觔，二共用灰差多四百零六觔。}{[Siku editors: Item: Each stone slab takes 10 jin of lime, and each brick takes 1 jin. Per zhang the stone takes 162 jin of lime, the bricks take 8,031 jin, and the two together take 8,193 jin. In the working the lime for the stone is 62 jin too low, and the lime for the bricks is 468 jin too high. For the two together the lime is 406 jin too high.]}
\Unit{shushu-051.19}{51.19}{一、石十片二工，甎七百片一工，灰千觔一工。每丈應用石工三工二分四釐，甎工一十一工七百分工之三百三十一，灰工八工千分工之一百九十三；併之，又併土工一千一百工、定柱工二十工、爬頭木工四十工、搏子木工八十工、橛索工三十二工，共得一千二百九十四工七千分之六千三百四十一。草中分子為一千四百八十九，差少四千八百五十二分。}{[Siku editors: Item: For 10 stone slabs, 2 workdays; for 700 bricks, 1 workday; for 1,000 jin of lime, 1 workday. Each zhang should take 3 workdays 2 fen 4 li for stone, \(11\tfrac{331}{700}\) workdays for bricklaying, and \(8\tfrac{193}{1{,}000}\) workdays for lime. Add them, and add the 1,100 workdays for earthwork, 20 for permanent posts, 40 for head-grip timbers, 80 for clamping poles, and 32 for pegs and ropes. The total is \(1{,}294\tfrac{6{,}341}{7{,}000}\) workdays. The numerator in the working is 1,489, which is 4,852 parts too low.]}
\Unit{shushu-051.20}{51.20}{一、求大頭工，應以共工分母通工數，内子，為實；以分母通所受六十人，為法；除實，得火頭二十一工又一十四萬分工之八萬一千四百四十七。草中誤以千分通之，故分母子數不合。求壕寨，應仍用前實，以分母七千通所管一百二十人，為法，除實，得壕寨十工又二十八萬分之二十二萬一千四百四十七。草中同前誤，分母子數不合。}{[Siku editors: Item: To find the big head's {\zhsmall [this edition: cooks]} workdays, use the denominator of the total workdays to convert the whole workdays, then add in the numerator for the dividend. Use the denominator to convert the 60 people served, for the divisor. Divide the dividend to get \(21\tfrac{81{,}447}{140{,}000}\) workdays for the cooks. The working mistakenly converts to thousandths, so the denominator and numerator do not agree. To find the workdays for the moat-and-stockade overseers, keep the previous dividend and use the denominator of 7,000 to convert the 120 people supervised, for the divisor. Divide the dividend to get \(10\tfrac{221{,}447}{280{,}000}\) workdays for the overseers. The working makes the same mistake as before, so the denominator and numerator do not agree.]}
\Unit{shushu-052.1}{52.1}{一、前共工、火頭、壕寨三分數通而併之，得二工又二十八萬分之七萬七千九百八十一；然後總併之，得一千三百二十七工又二十八萬分工之七萬七千九百八十一。其分子不及分母十之三，棄之，即以一千三百二十七工為定數。草中分子僅進一工，餘數及十之六，又進一工，故所得定工數亦同。}{[Siku editors: Item: Convert the 3 fractions for the previous labor total, the cooks, and the moat-and-stockade overseers and add them to get \(2\tfrac{77{,}981}{280{,}000}\) workdays. Then add everything together to get \(1{,}327\tfrac{77{,}981}{280{,}000}\) workdays. The numerator is less than \(\tfrac{3}{10}\) of the denominator, so discard it and take 1,327 workdays as the definite number. In the working the numerator carries only 1 workday into the total. The remainder reaches \(\tfrac{6}{10}\), so another workday is added, and the definite number of workdays comes out the same.]}
\Unit{shushu-052.2}{52.2}{一、共用石版二萬四千四百六十二觔，答數内差少九千三百六十二觔。一、共用甎一千二百一十二萬六千八百一十觔，答數内差多七萬零六百六十八觔。一、共用灰一千二百三十七萬一千四百三十觔，答數内差多六十一萬三千六十觔。右十餘條，皆依舊草正其舛訛；至立法之疎密，未暇論也。}{[Siku editors: Item: The stone slabs used come to 24,462 jin {\zhsmall [this edition: pieces, and so with the bricks]} in all. The answer is 9,362 jin too low. Item: The bricks used come to 12,126,810 jin in all. The answer is 70,668 jin {\zhsmall [this edition: 706{,}680]} too high. Item: The lime used comes to 12,371,430 jin in all. The answer is 613,060 jin too high. The more than ten items above all follow the old working and correct its errors. As for where the method itself is loose or exact, we have had no time to discuss it.]}
\Problem{59}{Labor and Materials for Watchtowers}
\UnitHead{shushu-052.3}{52.3}{樓櫓功料}{Labor and Materials for Watchtowers}
\Unit{shushu-052.4}{52.4}{問：築城合葢樓櫓六十處，每處一十間。䕶險髙四尺，長三丈，厚隨甎長。卧牛木一十一條，長一丈六尺，徑一尺一寸；搭腦木一十一條，長二丈，徑一尺；㸔壕柱一十一條，長一丈六尺，徑一尺二寸；副壕柱一十一條，長一丈五尺，徑一尺二寸；掛甲柱一十一條，長一丈三尺，徑一尺一寸；虎蹲柱一十一條，長七尺五寸，徑一尺；仰艎板木四十五條，長一丈，徑一尺二寸；平靣板木三十五條，長一丈，徑一尺二寸；串掛枋木七十三條，長五尺，徑一尺。仰板四八甎結砌三層，計六千片，每片用灰半觔。共用紙觔一百觔。牆甎長一尺二寸，闊六寸，厚二寸半。中板瓦七千五百片。一尺釘八箇，八寸釘二百七十箇，五寸釘一百箇，四寸釘五十箇，丁環二十箇。用工三百九十六人。欲知共用工料各幾何？{\zhsmall 按：䕶險牆每甎一片用灰一觔，題内缺。}}{Question: In building a city wall, watchtowers are to be put up at 60 sites, with 10 bays at each. The parapet is 4 chi high and 3 zhang long, and its thickness is the length of a brick. There are 11 recumbent-ox timbers, 1 zhang 6 chi long and 1 chi 1 cun in diameter; 11 cap timbers, 2 zhang long and 1 chi in diameter; 11 moat-watch posts, 1 zhang 6 chi long and 1 chi 2 cun in diameter; 11 auxiliary moat posts, 1 zhang 5 chi long and 1 chi 2 cun in diameter; 11 armor-hanging posts, 1 zhang 3 chi long and 1 chi 1 cun in diameter; 11 crouching-tiger posts, 7 chi 5 cun long and 1 chi in diameter; 45 upturned-hull board timbers, 1 zhang long and 1 chi 2 cun in diameter; 35 flat-faced board timbers, 1 zhang long and 1 chi 2 cun in diameter; and 73 through-hung beam timbers, 5 chi long and 1 chi in diameter. Lay 3 courses of four-eight bricks on the upturned boards, 6,000 bricks in all, using \(\tfrac{1}{2}\) jin of lime for each. Use 100 jin of paper fiber in all. The wall bricks are 1 chi 2 cun long, 6 cun wide, and \(2\tfrac{1}{2}\) cun thick. There are 7,500 medium pan tiles. There are 8 nails 1 chi long, 270 nails 8 cun long, 100 nails 5 cun long, 50 nails 4 cun long, and 20 nail rings. The work takes 396 people. One wishes to know: How much labor and how much of each material are needed in all? [Siku editors: Each brick in the parapet takes 1 jin of lime. The question leaves this out.]}
\Unit{shushu-052.5}{52.5}{答曰：卧牛木六百六十條，搭腦木六百六十條，㸔壕柱六百六十條，副壕柱六百六十條，挂甲柱六百六十條，虎蹲柱六百六十條，串挂枋四千三百八十條，仰板木二千七百條，平板木二千一百條，城甎四萬八千片，四八甎三十六萬片，石灰二十萬八千觔，紙觔六千觔，中板瓦四十五萬片，丁環一千二百箇，一尺釘四百八十箇，八寸釘一萬六千二百箇，五寸釘六千箇，四寸釘三千箇，用工二萬三千七百六十人。}{Answer: 660 recumbent-ox timbers, 660 cap timbers, 660 moat-watch posts, 660 auxiliary moat posts, 660 armor-hanging posts, 660 crouching-tiger posts, 4,380 through-hung beams, 2,700 upturned-board timbers, 2,100 flat-board timbers, 48,000 city-wall bricks, 360,000 four-eight bricks, 208,000 jin {\zhsmall [this edition: 228{,}000]} of lime, 6,000 jin of paper fiber, 450,000 medium pan tiles, 1,200 nail rings, 480 nails 1 chi long, 16,200 nails 8 cun long, 6,000 nails 5 cun long, 3,000 nails 4 cun long, and 23,760 people for the work.}
\Unit{shushu-052.6}{52.6}{術曰：以啇功求之。置牆髙乘長，得寸為實；以甎闊乘厚為法，除之，得用甎及用灰。以處數並乘諸工料，得總用工料。}{Method: Seek it by Assessing Labor. Set out the height of the wall and multiply it by the length. Take the result in cun as the dividend. Multiply the brick's width by its thickness for the divisor. Divide to get the bricks and lime needed. Multiply each amount of labor and materials by the number of sites to get the total labor and materials.}
\Unit{shushu-052.7}{52.7}{草曰：置牆髙四尺，通為四十寸；置長三丈，通為三百寸；相乘，得一萬二千寸為實。以甎闊六寸乗厚二寸五分，得一十五寸為法，除之，得八百片為牆甎，又為灰。并四八甎灰三千觔，共灰三千八百觔。乃以六十處徧乗總用工料：卧牛木、搭腦木、㸔壕柱、副壕柱、挂甲柱、虎蹲柱、仰板木、平板木、串挂枋木、四八甎、城甎、石灰、紙觔、中板瓦、一尺釘、八寸釘、五寸釘、四寸釘、釘環、工數，各項總數在前。}{Working: Set out the wall height of 4 chi and convert it to 40 cun. Set out the length of 3 zhang and convert it to 300 cun. Multiply them together, giving 12,000 cun for the dividend. Multiply the brick's width of 6 cun by its thickness of 2 cun 5 fen, giving 15 cun for the divisor. Divide to get 800 wall bricks and the same number for the lime. Add the 3,000 jin of lime for the four-eight bricks, giving 3,800 jin of lime in all. Now multiply every amount of labor and materials by the 60 sites: recumbent-ox timbers, cap timbers, moat-watch posts, auxiliary moat posts, armor-hanging posts, crouching-tiger posts, upturned-board timbers, flat-board timbers, through-hung beam timbers, four-eight bricks, city-wall bricks, lime, paper fiber, medium pan tiles, 1-chi nails, 8-cun nails, 5-cun nails, 4-cun nails, nail rings, and the number of workers. The totals for each item are given above.}
\Problem{60}{Reckoning for Building a Stone Dam}
\UnitHead{shushu-052.8}{52.8}{計造石壩}{Reckoning for Building a Stone Dam}
\Unit{shushu-052.9}{52.9}{問：創石壩一座，長三十丈，水深四丈二尺，令靣闊三丈。石版每片長五尺，闊二尺，厚五寸，用灰一十觔。每層髙二尺，差闊一尺。石匠每工九片；搬扛五片，用工四人；搬灰兼用，每工一百一十觔。火頭每名管六十人，部押每名管一百二十人。所用石湏依原叚，不許鑿動。欲知壩下闊及用石并灰、共工各幾何？}{Question: Build a stone dam 30 zhang long in water 4 zhang 2 chi deep, with a top 3 zhang wide. Each stone slab is 5 chi long, 2 chi wide, and 5 cun thick, and takes 10 jin of lime. Each course is 2 chi high, with a difference of 1 chi in width from one course to the next. A mason does 9 slabs per workday. Carrying 5 slabs takes 4 people. For carrying and using the lime, the amount is 110 jin per workday. Each crew chief is in charge of 60 people and each section overseer of 120. The stone must be used in its original pieces; none may be altered with a chisel. One wishes to know: How wide is the dam at the bottom, how much stone and lime does it take, and how many workdays in all?}
\Unit{shushu-052.10}{52.10}{答曰：壩下闊五丈，石版一十萬八千片，石灰一百萬八千觔，用夫一十萬三千五百二十八工十一分工之八。}{Answer: The dam is 5 zhang wide at the bottom. It takes 108,000 stone slabs {\zhsmall [this edition: 100{,}800]}, 1,008,000 jin of lime, and \(103{,}528\tfrac{8}{11}\) workdays of labor.}
\Unit{shushu-052.11}{52.11}{術曰：以啇功求之，招法入之。置層髙尺數，乗靣闊及長，為初率；次以差闊尺數乗髙，又乗長，為次率；却以石版長、闊、厚相乗為法，以除二率，各得石版，為上積及次積。置深，以層髙尺數約之，得層數，對二積列之一行，各添一撥天地數，各以累乗對約之，得乗率，以對上次積，併之為石版。以每觔用灰乗石為灰數。以匠工片數約版，得石匠。以搬夫數乗石版為實，以扛片數為法，除之，得人數。以搬用灰數除灰，得人數。併諸工，以火頭管數約之，為火頭；半之，為部押。石壩圖{\zhsmall 按：此圖舊本在答數後，今移此。}}{Method: Seek it by Assessing Labor, entering it by the summation method. Set out the course height in chi and multiply it by the top width and the length for the initial rate. Next multiply the difference in width in chi by the height and then by the length for the next rate. Now multiply the stone slab's length, width, and thickness together for the divisor. Divide each of the 2 rates by it to get the numbers of slabs for the top and next accumulations. Set out the depth and divide by the course height in chi to get the number of courses. Set this out in a column opposite the 2 accumulations and add a set of heaven and earth numbers for each. In each set, multiply in succession and divide by the corresponding numbers opposite to get the multipliers. Apply them to the top and next accumulations and add the products for the slab count. Multiply the stone count by the amount of lime used per jin {\zhsmall [this edition: slab]} for the amount of lime. Divide the slab count by the number of slabs per mason's workday to get the number of masons. Multiply the number of people carrying by the number of slabs for the dividend. Take the number of slabs they carry as the divisor and divide to get the number of people. Divide the lime by the amount of lime carried and used to get the number of people. Add the workdays for the various tasks and divide by the number a crew chief oversees to get the crew chiefs. Halve this for the section overseers. Diagram of the stone dam [Siku editors: In the old edition this diagram came after the answer. We have moved it here.]}
\Diagram{\begin{tikzpicture}[x=0.86mm,y=0.86mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\filldraw[fill=white,line width=.3pt] (-25,0) -- (-55,66) -- (-55,68) -- (-25,2) -- cycle;
\filldraw[fill=white,line width=.3pt] (-25,0) -- (25,0) -- (25,2) -- (-25,2) -- cycle;
\filldraw[fill=white,line width=.3pt] (-25,2) -- (25,2) -- (-5,68) -- (-55,68) -- cycle;
\filldraw[fill=white,line width=.3pt] (-24.5,2) -- (-54.5,68) -- (-54.5,70) -- (-24.5,4) -- cycle;
\filldraw[fill=white,line width=.3pt] (-24.5,2) -- (24.5,2) -- (24.5,4) -- (-24.5,4) -- cycle;
\filldraw[fill=white,line width=.3pt] (-24.5,4) -- (24.5,4) -- (-5.5,70) -- (-54.5,70) -- cycle;
\filldraw[fill=white,line width=.3pt] (-24,4) -- (-54,70) -- (-54,72) -- (-24,6) -- cycle;
\filldraw[fill=white,line width=.3pt] (-24,4) -- (24,4) -- (24,6) -- (-24,6) -- cycle;
\filldraw[fill=white,line width=.3pt] (-24,6) -- (24,6) -- (-6,72) -- (-54,72) -- cycle;
\filldraw[fill=white,line width=.3pt] (-23.5,6) -- (-53.5,72) -- (-53.5,74) -- (-23.5,8) -- cycle;
\filldraw[fill=white,line width=.3pt] (-23.5,6) -- (23.5,6) -- (23.5,8) -- (-23.5,8) -- cycle;
\filldraw[fill=white,line width=.3pt] (-23.5,8) -- (23.5,8) -- (-6.5,74) -- (-53.5,74) -- cycle;
\filldraw[fill=white,line width=.3pt] (-23,8) -- (-53,74) -- (-53,76) -- (-23,10) -- cycle;
\filldraw[fill=white,line width=.3pt] (-23,8) -- (23,8) -- (23,10) -- (-23,10) -- cycle;
\filldraw[fill=white,line width=.3pt] (-23,10) -- (23,10) -- (-7,76) -- (-53,76) -- cycle;
\filldraw[fill=white,line width=.3pt] (-22.5,10) -- (-52.5,76) -- (-52.5,78) -- (-22.5,12) -- cycle;
\filldraw[fill=white,line width=.3pt] (-22.5,10) -- (22.5,10) -- (22.5,12) -- (-22.5,12) -- cycle;
\filldraw[fill=white,line width=.3pt] (-22.5,12) -- (22.5,12) -- (-7.5,78) -- (-52.5,78) -- cycle;
\filldraw[fill=white,line width=.3pt] (-22,12) -- (-52,78) -- (-52,80) -- (-22,14) -- cycle;
\filldraw[fill=white,line width=.3pt] (-22,12) -- (22,12) -- (22,14) -- (-22,14) -- cycle;
\filldraw[fill=white,line width=.3pt] (-22,14) -- (22,14) -- (-8,80) -- (-52,80) -- cycle;
\filldraw[fill=white,line width=.3pt] (-21.5,14) -- (-51.5,80) -- (-51.5,82) -- (-21.5,16) -- cycle;
\filldraw[fill=white,line width=.3pt] (-21.5,14) -- (21.5,14) -- (21.5,16) -- (-21.5,16) -- cycle;
\filldraw[fill=white,line width=.3pt] (-21.5,16) -- (21.5,16) -- (-8.5,82) -- (-51.5,82) -- cycle;
\filldraw[fill=white,line width=.3pt] (-21,16) -- (-51,82) -- (-51,84) -- (-21,18) -- cycle;
\filldraw[fill=white,line width=.3pt] (-21,16) -- (21,16) -- (21,18) -- (-21,18) -- cycle;
\filldraw[fill=white,line width=.3pt] (-21,18) -- (21,18) -- (-9,84) -- (-51,84) -- cycle;
\filldraw[fill=white,line width=.3pt] (-20.5,18) -- (-50.5,84) -- (-50.5,86) -- (-20.5,20) -- cycle;
\filldraw[fill=white,line width=.3pt] (-20.5,18) -- (20.5,18) -- (20.5,20) -- (-20.5,20) -- cycle;
\filldraw[fill=white,line width=.3pt] (-20.5,20) -- (20.5,20) -- (-9.5,86) -- (-50.5,86) -- cycle;
\filldraw[fill=white,line width=.3pt] (-20,20) -- (-50,86) -- (-50,88) -- (-20,22) -- cycle;
\filldraw[fill=white,line width=.3pt] (-20,20) -- (20,20) -- (20,22) -- (-20,22) -- cycle;
\filldraw[fill=white,line width=.3pt] (-20,22) -- (20,22) -- (-10,88) -- (-50,88) -- cycle;
\filldraw[fill=white,line width=.3pt] (-19.5,22) -- (-49.5,88) -- (-49.5,90) -- (-19.5,24) -- cycle;
\filldraw[fill=white,line width=.3pt] (-19.5,22) -- (19.5,22) -- (19.5,24) -- (-19.5,24) -- cycle;
\filldraw[fill=white,line width=.3pt] (-19.5,24) -- (19.5,24) -- (-10.5,90) -- (-49.5,90) -- cycle;
\filldraw[fill=white,line width=.3pt] (-19,24) -- (-49,90) -- (-49,92) -- (-19,26) -- cycle;
\filldraw[fill=white,line width=.3pt] (-19,24) -- (19,24) -- (19,26) -- (-19,26) -- cycle;
\filldraw[fill=white,line width=.3pt] (-19,26) -- (19,26) -- (-11,92) -- (-49,92) -- cycle;
\filldraw[fill=white,line width=.3pt] (-18.5,26) -- (-48.5,92) -- (-48.5,94) -- (-18.5,28) -- cycle;
\filldraw[fill=white,line width=.3pt] (-18.5,26) -- (18.5,26) -- (18.5,28) -- (-18.5,28) -- cycle;
\filldraw[fill=white,line width=.3pt] (-18.5,28) -- (18.5,28) -- (-11.5,94) -- (-48.5,94) -- cycle;
\filldraw[fill=white,line width=.3pt] (-18,28) -- (-48,94) -- (-48,96) -- (-18,30) -- cycle;
\filldraw[fill=white,line width=.3pt] (-18,28) -- (18,28) -- (18,30) -- (-18,30) -- cycle;
\filldraw[fill=white,line width=.3pt] (-18,30) -- (18,30) -- (-12,96) -- (-48,96) -- cycle;
\filldraw[fill=white,line width=.3pt] (-17.5,30) -- (-47.5,96) -- (-47.5,98) -- (-17.5,32) -- cycle;
\filldraw[fill=white,line width=.3pt] (-17.5,30) -- (17.5,30) -- (17.5,32) -- (-17.5,32) -- cycle;
\filldraw[fill=white,line width=.3pt] (-17.5,32) -- (17.5,32) -- (-12.5,98) -- (-47.5,98) -- cycle;
\filldraw[fill=white,line width=.3pt] (-17,32) -- (-47,98) -- (-47,100) -- (-17,34) -- cycle;
\filldraw[fill=white,line width=.3pt] (-17,32) -- (17,32) -- (17,34) -- (-17,34) -- cycle;
\filldraw[fill=white,line width=.3pt] (-17,34) -- (17,34) -- (-13,100) -- (-47,100) -- cycle;
\filldraw[fill=white,line width=.3pt] (-16.5,34) -- (-46.5,100) -- (-46.5,102) -- (-16.5,36) -- cycle;
\filldraw[fill=white,line width=.3pt] (-16.5,34) -- (16.5,34) -- (16.5,36) -- (-16.5,36) -- cycle;
\filldraw[fill=white,line width=.3pt] (-16.5,36) -- (16.5,36) -- (-13.5,102) -- (-46.5,102) -- cycle;
\filldraw[fill=white,line width=.3pt] (-16,36) -- (-46,102) -- (-46,104) -- (-16,38) -- cycle;
\filldraw[fill=white,line width=.3pt] (-16,36) -- (16,36) -- (16,38) -- (-16,38) -- cycle;
\filldraw[fill=white,line width=.3pt] (-16,38) -- (16,38) -- (-14,104) -- (-46,104) -- cycle;
\filldraw[fill=white,line width=.3pt] (-15.5,38) -- (-45.5,104) -- (-45.5,106) -- (-15.5,40) -- cycle;
\filldraw[fill=white,line width=.3pt] (-15.5,38) -- (15.5,38) -- (15.5,40) -- (-15.5,40) -- cycle;
\filldraw[fill=white,line width=.3pt] (-15.5,40) -- (15.5,40) -- (-14.5,106) -- (-45.5,106) -- cycle;
\filldraw[fill=white,line width=.3pt] (-15,40) -- (-45,106) -- (-45,108) -- (-15,42) -- cycle;
\filldraw[fill=white,line width=.3pt] (-15,40) -- (15,40) -- (15,42) -- (-15,42) -- cycle;
\filldraw[fill=white,line width=.3pt] (-15,42) -- (15,42) -- (-15,108) -- (-45,108) -- cycle;
\end{tikzpicture}}{The stone dam: 21 courses, each 1 chi wider than the one above it; the length of 30 zhang is drawn shortened.}
\Unit{shushu-052.12}{52.12}{草曰：置層髙二尺、靣闊三丈，相乘，得六十尺；又乘長三十，又得一萬八千尺，為初率。次以差闊一尺乘髙二尺，又乘長三十丈，得六百尺，為次率。却以石版長五尺、闊二尺、厚五寸相乘，得五尺為法，以除二率，得三千六百片為初積，一百二十片為次積，列右行。置深四丈二尺，以每層二尺約之，得二十一層，乘初積三千六百片，得七萬五千六百片于上。次置二十一層，減一，餘二十，以乘二十一層，得四百二十，半之，得二百一十，乗次積一百二十觔，得二萬五千二百片，加入上，共得一十萬八百片，為石版數。次置二十一層，減去一，餘二十，以差闊一尺乗之，得二丈，併上闊三丈，共得五丈，為下闊之數。}{Working: Set out the course height of 2 chi and the top width of 3 zhang. Multiply them to get 60 chi, then multiply by the length, 30 {\zhsmall [this edition: 30 zhang \mbox{(丈,} printed \mbox{又,} again)]}, to get 18,000 chi for the initial rate. Next multiply the difference in width of 1 chi by the height of 2 chi and then by the length of 30 zhang to get 600 chi for the next rate. Now multiply the slab length of 5 chi, width of 2 chi, and thickness of 5 cun together to get 5 chi for the divisor. Divide the 2 rates by it, giving 3,600 slabs for the initial accumulation and 120 slabs for the next accumulation. Set them out in the right column. Set out the depth of 4 zhang 2 chi and divide by 2 chi per course to get 21 courses. Multiply the initial accumulation of 3,600 slabs by this, giving 75,600 slabs at the top. Next set out 21 courses and subtract 1, leaving 20. Multiply 21 courses by this to get 420, and halve it for 210. Multiply the 120 jin {\zhsmall [this edition: slabs]} of the next accumulation by this to get 25,200 slabs. Add these at the top for 100,800 slabs in all, the slab count. Next set out 21 courses and subtract 1, leaving 20. Multiply by the difference in width of 1 chi to get 2 zhang, and add the top width of 3 zhang, giving 5 zhang in all for the bottom width.}
\Unit{shushu-052.13}{52.13}{又置石一十萬八百片，以每工九約，得一萬一千二百。置石版數，以搬扛四人乗之，得四十萬三千二百為實，以五片為法，除之，得八萬六百四十工。又置石版數，以每片用灰一十觔乗之，得一百萬八千觔為灰實，以毎人擔用一百一十觔約之，得九千一百六十三工一十一分工之七，為灰工，于上。又併石版工一萬一千二百，及併搬扛工八萬六百四十工，加上，共得一十萬一千三工一十一分工之七。}{Now set out the 100,800 slabs of stone and divide by 9 per workday to get 11,200. Set out the slab count and multiply by the 4 people who carry them, giving 403,200 for the dividend. Take 5 slabs as the divisor and divide, giving 80,640 workdays. Set out the slab count again and multiply by the 10 jin of lime used per slab to get 1,008,000 jin for the lime dividend. Divide by the 110 jin each person carries and uses, giving \(9{,}163\tfrac{7}{11}\) workdays for the lime, at the top. Add in the 11,200 workdays on the slabs and the 80,640 workdays of carrying, giving \(101{,}003\tfrac{7}{11}\) workdays in all.}
\Unit{shushu-052.14}{52.14}{通分内子，得一百一十一萬一千四十為實。置火頭每名管六十工，以乗分母一十一，得六百六十為法，除實，得一千六百八十三工，不盡二百六十，與法約之，為三十三分工之一十三，為火頭工數。半之，得八百四十一工三十三分工之二十三，為部押壕寨數。今衆工下十一分工之七，以母十一除火頭分母三十三，得三，以三因衆工下母子，為一十萬一千三工三十分工之二十一。併三項母子，得一十萬三千五百二十九工，分子五十七，滿母三十三，收一工，餘二十四，與母各三約，為十一分工之八，為共用一十萬三千五百二十八工十一分工之八。}{Convert into parts and add in the numerator to get 1,111,040 for the dividend. Set out the 60 workdays each crew chief oversees and multiply by the denominator, 11, giving 660 for the divisor. Divide the dividend, giving 1,683 workdays with a remainder of 260. Reduce the remainder and divisor to \(\tfrac{13}{33}\) of a workday, for the crew chiefs' workdays. Halve this to get \(841\tfrac{23}{33}\) workdays for the section overseers of moats and stockades. Now, with \(\tfrac{7}{11}\) under the workers' total, divide the crew chiefs' denominator of 33 by its denominator, 11, to get 3. Multiply the denominator and numerator under the workers' total by 3, giving \(101{,}003\tfrac{21}{30}\) {\zhsmall [this edition: \(\tfrac{21}{33}\)]} workdays. Add the 3 amounts with their denominators and numerators, giving 103,529 workdays {\zhsmall [this edition: 103{,}527]} with a numerator of 57. The denominator of 33 fits, so collect 1 workday. The remainder is 24. Divide it and the denominator each by 3 to get \(\tfrac{8}{11}\) of a workday, for \(103{,}528\tfrac{8}{11}\) workdays in all.}
\UnitTag{shushu-052.15}{52.15}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&&2&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{300}&&&300&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{18000}&&&18,000&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{300}&&&300&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{600}&&&600&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{05}&&&05&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{18000}&&&18,000&&\cr
\RodInt{600}&&&600&&\cr
\RodInt{5}&&&5&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3600}&&&3,600&&\cr
\RodInt{120}&&&120&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21}&&&21&&\cr
\RodInt{42}&&&42&&\cr
\RodInt{2}&&&2&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{75600}&&&75,600&&\cr
\RodInt{3600}&&&3,600&&\cr
\RodInt{21}&&&21&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21}&&&21&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{21}&&&21&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{420}&&&420&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{210}&&&210&&\cr
\RodInt{120}&&&120&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{75600}&&&75,600&&\cr
\RodInt{25200}&&&25,200&&\cr
\RodInt{100800}&&&100,800&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{50}&&&50&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{100800}&&&100,800&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{11200}&&&11,200&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{100800}&&&100,800&&\cr
\RodInt{4}&&&4&&\cr
\RodInt{403200}&&&403,200&&\cr
\RodInt{5}&&&5&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{80640}&&&80,640&&\cr
\RodInt{1008}&&&1,008&&\cr
\RodInt{10}&&&10&&\cr
\RodInt{1008000}&&&1,008,000&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1008000}&&&1,008,000&&\cr
\RodInt{110}&&&110&&\cr
\RodInt{9163}&&&9,163&&\cr
\RodInt{7}&&&7&&\cr
\RodInt{11}&&&11&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9163}&&&9,163&&\cr
\RodInt{7}&&&7&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{11200}&&&11,200&&\cr
\RodInt{80640}&&&80,640&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{101003}&&&101,003&&\cr
\RodInt{7}&&&7&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{111104}&&&111,104&&\cr
\RodInt{60}&&&60&&\cr
\RodInt{11}&&&11&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1111050}&&&1,111,050&&\cr
\RodInt{660}&&&660&&\cr
\RodInt{1683}&&&1,683&&\cr
\RodInt{260}&&&260&&\cr
\RodInt{660}&&&660&&\cr
\RodInt{20}&&&20&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1683}&&&1,683&&\cr
\RodInt{13}&&&13&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{1111040}&&&1,111,040&&\cr
\RodInt{1320}&&&1,320&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{841}&&&841&&\cr
\RodInt{920}&&&920&&\cr
\RodInt{1320}&&&1,320&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{841}&&&841&&\cr
\RodInt{23}&&&23&&\cr
\RodInt{33}&&&33&&\cr
}{150pt}{}}%
}{{[this edition: frame 1, row 1: the calculation gives 1,111,040; frame 3, row 4: 40]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{101003}&&&101,003&&\cr
\RodInt{7}&&&7&&\cr
\RodInt{11}&&&11&&\cr
\RodInt{1683}&&&1,683&&\cr
\RodInt{13}&&&13&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{841}&&&841&&\cr
\RodInt{23}&&&23&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{103428}&&&103,428&&\cr
\RodInt{24}&&&24&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
}{{[this edition: row 10: the calculation gives 103,528; row 12: 33]}}
\Problem{61}{Apportioning the Work of Building an Embankment}
\UnitHead{shushu-052.16}{52.16}{築埂均功}{Apportioning the Work of Building an Embankment}
\Unit{shushu-053.1}{53.1}{問曰：縣共興築圩埂，長三十六里半。甲縣出二千七百八十人，乙縣出一千九百九十人，丙縣出一千六百三十人，丁縣出一千三百二十人。其甲縣先差到一千五百四十四，丙縣先差到九百六十五夫。欲知各合賦役埂長幾何？{\zhsmall 里法三百六十歩。}築曰：甲先到人築二千六百二十八歩{\zhsmall 計七里一百八歩}；丙先到人築一千六百四十二歩半{\zhsmall 計四里二百二歩半}。}{Question: The counties are building a polder embankment together, \(36\tfrac{1}{2}\) li long. County A supplies 2,780 people, county B 1,990, county C 1,630, and county D 1,320. Of these, 1,544 people sent by county A and 965 laborers sent by county C have arrived ahead of the rest. One wishes to know: What length of embankment should each be assigned to build? (The li conversion factor is 360 bu.) Building {\zhsmall [this edition: \mbox{答,} Answer]}: The people from A who arrived first build 2,628 bu (Making 7 li 108 bu); those from C who arrived first build \(1{,}642\tfrac{1}{2}\) bu (Making 4 li \(202\tfrac{1}{2}\) bu).}
\Unit{shushu-053.2}{53.2}{術曰：以啇功求之。置里通歩作尺，為積率；併諸縣人數，為均法。法與率可約者約之。以科率各乗先到人為實，皆法而一，各得先築里歩，為先賦埂長。續到人合賦功，凖此求之。}{Method: Seek it by Assessing Labor. Set out the li and convert them to bu and then to chi for the rate for the whole length. Add the numbers of people from all the counties for the apportionment divisor. If the divisor and rate can be reduced, reduce them. Multiply the assessment rate by each number of early arrivals for a dividend. Divide each by the divisor for the li and bu each is to build first, the length of embankment assigned first. To find the work to assign to those who arrive later, follow this rule.}
\Unit{shushu-053.3}{53.3}{草曰：置三十六里五分，以里法三百六十歩通之，得一萬三千一百四十歩；又以歩五尺乗之，得六萬五千七百尺，為長率。併甲、乙、丙、丁縣四縣合科人，得七千七百二十，為均法。合法與率，可求等，得二十，以約之，率得三千二百八十五，法得三百八十六。以長率三千二百八十五尺乗甲縣先到人一千五百四十四夫，得五百七萬二千四十人，為甲實；實如法三百八十六而一，得一萬三千一百四十尺；以歩五尺約之，得二千六百二十八歩，為甲縣先到人所築積歩。又以長率三千二百八十五乗丙縣先到人九百六十五夫，得三百一十七萬二十五尺，為丙實；實如法三百八十六而一，得八千二百一十二尺五寸；以歩法五尺約之，得一千六百四十二歩半，為丙縣先到人所築歩。}{Working: Set out \(36\tfrac{5}{10}\) li and convert by the li conversion factor of 360 bu to get 13,140 bu. Then multiply by the 5 chi per bu to get 65,700 chi for the length rate. Add the people assessed from the 4 counties A, B, C, and D, giving 7,720 for the apportionment divisor. Take the divisor and rate together. A common measure can be found; seek it and you get 20. Reduce by it, giving 3,285 for the rate and 386 for the divisor. Multiply the length rate of 3,285 chi by the 1,544 laborers from county A who arrived first, giving 5,072,040 people {\zhsmall [this edition: chi]} for A's dividend. Divide the dividend by the divisor, 386, to get 13,140 chi. Divide by the 5 chi per bu to get 2,628 bu, the total in bu built by the people from county A who arrived first. Now multiply the length rate of 3,285 by the 965 laborers from county C who arrived first, giving 3,170,025 chi for C's dividend. Divide the dividend by the divisor, 386, to get 8,212 chi 5 cun. Divide by the bu conversion factor of 5 chi to get \(1{,}642\tfrac{1}{2}\) bu, the bu built by the people from county C who arrived first.}
\Problem{62}{Reckoning for Dredging a Canal}
\UnitHead{shushu-053.4}{53.4}{計浚河渠}{Reckoning for Dredging a Canal}
\Unit{shushu-053.5}{53.5}{問𨳩通運河，就土築堤。令面廣六丈，底廣四丈，上流深八尺，下流深一丈六尺，長四十八里。其堤下廣二丈四尺，上廣一丈八尺，與河等，未知髙。以墟四堅三為率。秋程入功，每名自𨳩、運、築，墟堅共積常六十尺。築堤至半為棚道，取土上下，工減五分之一。限一月畢。欲知河積及堤積尺、共用工并日役工數及堤髙各幾何？答曰：河積六千二百二十萬八千尺；堤積四千六百六十五萬六千尺；堤髙二丈一尺七分尺之三；共用工二十四萬四千九百四十四；日役工八千一百六十四五分工之四。}{Question: Open up a transport canal and use the earth to build a dike. Make the surface breadth 6 zhang and the bottom breadth 4 zhang, with a depth of 8 chi upstream and 1 zhang 6 chi downstream, and a length of 48 li. The dike has a lower breadth of 2 zhang 4 chi and an upper breadth of 1 zhang 8 chi. It is as long as the canal, but its height is unknown. Take 4 for the excavation and 3 for rammed earth as the rates. In reckoning by the fall work quota, each worker does their own digging, hauling, and building, at a standard of 60 chi for the combined volume of excavation and rammed earth. When the dike is built halfway up, put in a scaffolded path. Carrying earth up and down cuts the work done by \(\tfrac{1}{5}\). It must be finished within 1 month. One wishes to know: What are the volumes of the canal and dike in chi, the total workdays and the workdays assigned each day, and the height of the dike? Answer: The canal volume is 62,208,000 chi; the dike volume is 46,656,000 chi; the dike height is 2 zhang \(1\tfrac{3}{7}\) chi; the total work is 244,944 workdays; the work assigned each day is \(8{,}164\tfrac{4}{5}\) workdays.}
\Unit{shushu-053.6}{53.6}{按：共用工、日用工二數俱誤。若以共工分工積，則每工各得四百四十四尺餘，其不合明矣。辨詳草後。}{[Siku editors: Both figures are wrong, the total workdays and the workdays per day. If you divide the volume of work by the total workdays, each workday comes to more than 444 chi. It plainly does not fit. The full argument comes after the working.]}
\Unit{shushu-053.7}{53.7}{術曰：以啇功求之。併河上下廣于上，併河上下流深乗之，又以長乗為實，以四為法除，得河積。以堅率乗河積為實，以墟率為法除，得堤積。併堤上下廣，乗堤長，半之為法，除堤積，得堤髙。併河堤二積，以棚道母半之，副置；以棚道減工子乗之，以棚道減工母除之，得數以併其副，共為寄。以子減母，餘乗常尺，為増子；以母乗常尺，為増分。併増分、増子，乗寄，倍為用工實。以増分乗増子，又乗限月日，為法，除實，得用人工數。}{Method: Seek it by Assessing Labor. Add the upper and lower breadths of the canal at the top. Add the upstream and downstream depths of the canal and multiply by that sum, then multiply by the length for the dividend. Divide by 4 as the divisor to get the canal volume. Multiply the canal volume by the packed-earth rate for the dividend. Divide by the excavation rate as divisor to get the dike volume. Add the upper and lower breadths of the dike, multiply by the dike length, and halve for the divisor. Divide the dike volume by it to get the dike height. Add the canal and dike volumes, halve the sum by the denominator for the scaffolded path, and set out a duplicate on the side. Multiply by the numerator of the work reduction on the scaffolded path, divide by the denominator of that reduction, and add the result to the duplicate. Take the sum as the number set aside. Subtract the numerator from the denominator and multiply the remainder by the standard number of chi for the increased numerator. Multiply the denominator by the standard number of chi for the increased part. Add the increased part and the increased numerator, multiply by the number set aside, and double for the dividend for the required labor. Multiply the increased part by the increased numerator and then by the number of days in the month allowed for the divisor. Divide the dividend to get the number of people needed for the work.}
\Unit{shushu-053.8}{53.8}{草曰：置河上廣六丈，併底廣四丈，通之，折半，得五十尺，于上。又置河上流深八尺，併下流深一丈六尺，併之，折半，得一十二尺，以乗上數，得六百尺，為次。置長四十八里，以尺里法二千一百六十通之，得一十萬三千六百八十尺，得堤河長；以乗次，得六千二百二十萬八千尺，為河積。以堅率三因河積，得一億八千六百六十二萬四千尺，為實；以穿率四為法除之，得四千六百六十五萬六千尺，為堤積。置上廣一丈八尺、下廣二丈四尺，併之，為四十二尺，以乗堤長一十萬三千六百八十尺，得四百三十五萬四千五百六十尺，以半之，得二百一十七萬七千二百八十尺，為法；除堤積，得二十一尺，為堤髙；不盡九十三萬三千一百二十，與法求等，得三十一萬一千四十，俱約之，為七分尺之三。}{Working: Set out the canal's upper breadth of 6 zhang, add the bottom breadth of 4 zhang, convert, and halve, giving 50 chi at the top. Then set out the canal's upstream depth of 8 chi along with the downstream depth of 1 zhang 6 chi. Add and halve them to get 12 chi, then multiply by the top number, giving 600 chi at the next place. Set out the length of 48 li and convert by the chi-per-li conversion factor of 2,160 to get 103,680 chi for the length of the dike and canal. Multiply by the number at the next place to get 62,208,000 chi for the canal volume. Multiply the canal volume by the packed-earth rate, 3, giving 186,624,000 chi for the dividend. Divide by the excavation rate, 4, as divisor, giving 46,656,000 chi for the dike volume. Set out the upper breadth of 1 zhang 8 chi and the lower breadth of 2 zhang 4 chi and add them, giving 42 chi. Multiply by the dike length of 103,680 chi to get 4,354,560 chi. Halve it, giving 2,177,280 chi for the divisor. Divide the dike volume to get 21 chi for the dike height. The remainder is 933,120. Seek the common measure of this and the divisor, giving 311,040, and reduce both by it to get \(\tfrac{3}{7}\) chi.}
\Unit{shushu-053.9}{53.9}{次置河積六千二百二十萬八十尺，併堤積四千六百六十五萬六千尺，得一億八百八十六萬四千尺。以棚道築至半是二除之，得五千四百四十三萬二千尺，副之。先以減工之子一{\zhsmall 按此以下法皆誤}乗之，只得此數，為實；乃後以減工母五為法除之，得一千八十八萬六千四百尺；併副五千四百四十三萬二千尺，共得六千五百三十一萬八千四百尺，為寄。}{Next set out the canal volume of 62,200,080 chi {\zhsmall [this edition: 62{,}208{,}000]} and add the dike volume of 46,656,000 chi, giving 108,864,000 chi. The scaffolded path comes halfway up the dike, so divide by 2 to get 54,432,000 chi and set out a duplicate on the side. First take the numerator of the work reduction, 1 [Siku editors: From here on the method is all wrong], and multiply by it. This gives just the same number for the dividend. Only then divide by the denominator of the work reduction, 5, as divisor, giving 10,886,400 chi. Add the duplicate of 54,432,000 chi, giving 65,318,400 chi in all for the number set aside.}
\Unit{shushu-053.10}{53.10}{以折減工五分之一，以子一減母五，餘四，以乗常尺六十，得二百四十尺，為増子；以母五乗常尺六十，得三百尺，為増分。以二増併之，得五百四十，乗寄，得三百五十二億七千一百九十三萬六千尺；以半之，得一百七十億三千五百九十六萬八千尺，為用工實{\zhsmall 按此下又有脱誤}，得八千一百六十四，為每日人工數；不盡一百七十二萬八千，與法求等四十三萬二千，俱約之，為五分工之四。得每日用工八千一百六十四工五分工之四。復通分内子，得四萬七百二十四，以三十日乗之，得一百二十二萬一千七百二十，為寔；仍以母五約之，得二十四萬四千三百四十四工，為共用工。合問。}{With the work reduced by \(\tfrac{1}{5}\), subtract the numerator, 1, from the denominator, 5. The remainder is 4. Multiply it by the standard 60 chi, giving 240 chi for the increased numerator. Multiply the denominator, 5, by the standard 60 chi, giving 300 chi for the increased part. Add the 2 increased numbers to get 540, and multiply by the number set aside to get 35,271,936,000 chi. Halve it, giving 17,035,968,000 chi {\zhsmall [this edition: 17{,}635{,}968{,}000]} for the dividend for the required labor [Siku editors: After this, too, there are omissions and errors], and you get 8,164 for the number of people each day. The remainder is 1,728,000. Seek its common measure with the divisor, giving 432,000. Reduce both by it to get \(\tfrac{4}{5}\) of a workday. The daily work comes to \(8{,}164\tfrac{4}{5}\) workdays. Again convert into parts and add in the numerator, giving 40,724 {\zhsmall [this edition: 40{,}824]}. Multiply by 30 days to get 1,221,720 {\zhsmall [this edition: 1{,}224{,}720]} for the dividend. Divide by the denominator, 5, giving 244,344 workdays {\zhsmall [this edition: 244{,}944, as in the answer]} for the total work. This agrees with the question.}
\Unit{shushu-053.11}{53.11}{按：草中求堤積，至宻至㨗，誠數家之要法也。至減工子母乗除而下，則法與數皆有誤焉。葢題言棚道減工五分之一，是棚道為平道四分之五也。四為分母，五為分子。應以分子五乗上下積五千四百四十三萬二千尺，得二億七千二百一十六萬尺；以分母四乗副半積，得二億一千七百七十二萬八千尺；併之，得四億八千九百八十八萬八千尺，為實。以分母四乗常尺六十，得二百四十尺，為法，除實，得二百零四萬一千二百工，為共工數。以一月三十日除之，得六萬八千零四十工，為每日工數。}{[Siku editors: The working finds the dike volume as precisely and quickly as can be. This really is an essential method for anyone who works with numbers. But from the multiplication and division with the numerator and denominator of the work reduction on, both method and figures are wrong. The question says that the work done on the scaffolded path is reduced by \(\tfrac{1}{5}\). That makes the labor on the scaffolded path \(\tfrac{5}{4}\) of that on the level path. 4 is the denominator and 5 is the numerator. Use the numerator, 5, to multiply the volume for the up-and-down work, 54,432,000 chi, giving 272,160,000 chi. Use the denominator, 4, to multiply the duplicate of the half volume, giving 217,728,000 chi. Add them to get 489,888,000 chi for the dividend. Multiply the standard 60 chi by the denominator, 4, giving 240 chi for the divisor. Divide the dividend to get 2,041,200 workdays in all. Divide by the 30 days of 1 month to get 68,040 workdays for each day.]}
\Unit{shushu-053.12}{53.12}{或置分子五乗上半積之得數于上，又併分子母得九，乗常尺六十，得五百四十尺，乗上數，得一千四百六十九億六千六百四十萬尺，為實。以分母四乗六十尺，得二百四十尺，為增母；以分子五乗六十尺，得三百尺，為増子；増母子相乗，得七萬二千尺，為法，除實，得共工數，亦與前同。此特不用副半積數，然不若前法之省。草中以五為分母，以一為分子，母子既以顛倒，而又以餘分為分子；後雖易一為四，而母子之名未正，故其中累乗累除之數漫無可據，而所差甚逺也。}{[Siku editors: Or set out at the top the result of multiplying the upper half volume by the numerator, 5. Then add the numerator and denominator to get 9, multiply by the standard 60 chi to get 540 chi, and multiply by the number at the top, giving 146,966,400,000 chi for the dividend. Multiply 60 chi by the denominator, 4, to get 240 chi for the increased denominator. Multiply 60 chi by the numerator, 5, to get 300 chi for the increased numerator. Multiply the increased denominator and numerator together to get 72,000 chi for the divisor. Divide the dividend for the total workdays, which agree with the previous result. This merely dispenses with the duplicate of the half volume; it is not as economical as the first method. In the working, 5 is taken as the denominator and 1 as the numerator. The denominator and numerator are already the wrong way around, and then what remains of the fraction is taken as the numerator. Later, though 1 is changed to 4, what the working calls the denominator and numerator is still not right. So the numbers from all those successive multiplications and divisions have no basis at all, and the result is a long way off.]}
\Problem{63}{Preliminary Reckoning for Enclosing Fields}
\UnitHead{shushu-053.13}{53.13}{圍田先計}{Preliminary Reckoning for Enclosing Fields}
\Unit{shushu-054.1}{54.1}{問：有草蕩一所，廣三里，縱一百一十八里，夏日水深二尺五寸，與溪靣等平。溪闊一十三丈，流長一百三十五里入湖。冬日水深一尺，欲趁此時圍𥚃成田。于蕩中順縱𨳩大港一條，磬折通溪；順廣𨳩小港二十四條，其深同。其小港闊比大港六分之一，大港深比大港靣三分之一，大小港底各不及靣一尺。取土為埂，髙一丈，上廣六尺，下廣一丈二尺。蕩縱當溪，其岸髙廣倍其埂數。上下流各立斗門一所，湏令田内止容水八寸，遏餘水復溪入湖。里法三百六十歩，歩法五尺。欲知田積、埂土積、大小港底靣深闊、冬夏積水、田港容水、過水、溪靣泛髙幾何？}{Question: There is a grassy marsh, 3 li in breadth and 118 li lengthwise. In summer the water is 2 chi 5 cun deep, level with the surface of the stream. The stream is 13 zhang wide and runs for 135 li into a lake. In winter the water is 1 chi deep, and one wants to take this chance to enclose the marsh and make fields within. Open 1 large channel lengthwise through the marsh, bending like a chime stone to join the stream, and 24 small channels across its breadth, all of the same depth. A small channel is \(\tfrac{1}{6}\) as wide as the large channel, and the large channel is \(\tfrac{1}{3}\) as deep as it is wide at the top. At the bottom the large and small channels are each 1 chi narrower than at the top. Use the earth taken out to make an embankment 1 zhang high, 6 chi in upper breadth, and 1 zhang 2 chi in lower breadth. Where the length of the marsh faces the stream, the bank is twice the embankment's height and breadth. Put in 1 sluice gate upstream and 1 downstream. The fields inside must hold only 8 cun of water. Turn the excess away so it goes back into the stream and on into the lake. The li conversion factor is 360 bu and the bu conversion factor is 5 chi. One wishes to know: What are the field area, the volume of earth in the embankment, the bottom and top widths and the depths of the large and small channels, the volumes of water in winter and summer, the water the fields and channels can hold, the water that passes through, and the rise of the stream surface?}
\Unit{shushu-054.2}{54.2}{按：題意掘土為港，即以其土四邉為埂，當溪者髙闊倍之，餘三邉等，語皆未詳。}{[Siku editors: The intent of the problem is to dig earth to make canals and use that very earth to build dikes on all four sides, with the one facing the stream doubled in height and width and the remaining three sides equal. None of this is stated in detail in the wording.]}
\Unit{shushu-054.3}{54.3}{答曰：田積一千八百六十六頃八畆二十四歩。埂土積九百六十五億五千二百萬立方寸。大港靣闊六丈一尺七寸，底闊六丈七寸，深六尺八寸。小港靣闊一丈二寸六分寸之五，底闊九尺二寸六分寸之五，深六尺八寸。夏積水二萬八千六百七十四億立方寸。冬積水一萬一千四百六十九億六千萬立方寸。田容水九千七十二億六千九百一十二萬立方寸。港容水九百六十五億五千二百萬立方寸{\zhsmall 港上者在田内}。遏出水一萬八千六百三十五億七千八百八十八萬立方寸。溪靣泛髙一尺三寸一十三萬一千六百二十五分寸之一萬四千四百一十一。}{Answer: The field area is 1,866 qing 8 mu 24 bu. The volume of earth in the embankment is 96,552,000,000 cubic cun. The large channel is 6 zhang 1 chi 7 cun wide at the top, 6 zhang 7 cun wide at the bottom, and 6 chi 8 cun deep. A small channel is 1 zhang \(2\tfrac{5}{6}\) cun wide at the top, 9 chi \(2\tfrac{5}{6}\) cun wide at the bottom, and 6 chi 8 cun deep. The summer water volume is 2,867,400,000,000 cubic cun. The winter water volume is 1,146,960,000,000 cubic cun. The fields hold 907,269,120,000 cubic cun of water. The channels hold 96,552,000,000 cubic cun of water (the water above the channels is counted with the fields). The water turned away is 1,863,578,880,000 cubic cun. The stream surface rises by 1 chi \(3\tfrac{14{,}411}{131{,}625}\) cun.}
\Unit{shushu-054.4}{54.4}{按：題言大港深比大港靣三分之一，答數中大港靣六丈一尺七寸，深六尺八寸，是九之一不足，而非三之一矣。此數與題不合，以下俱誤。}{[Siku editors: The question says that the depth of the large channel is \(\tfrac{1}{3}\) of its top width. In the answer its top width is 6 zhang 1 chi 7 cun and its depth is 6 chi 8 cun. That is not even \(\tfrac{1}{9}\), much less \(\tfrac{1}{3}\). This number does not agree with the question, and all the figures that follow are wrong.]}
\UnitTag{shushu-054.5}{54.5}
\Diagram{\begin{tikzpicture}[x=4mm,y=4mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.8pt] (-0.45,27.5) -- (-3,27.5) -- (-3,0) -- (-0.45,0);
\draw[line width=.8pt] (0.45,27.5) -- (3,27.5) -- (3,0) -- (0.45,0);
\draw[line width=.3pt] (-0.45,27.34) -- (-2.84,27.34) -- (-2.84,0.16) -- (-0.45,0.16);
\draw[line width=.3pt] (0.45,27.34) -- (2.84,27.34) -- (2.84,0.16) -- (0.45,0.16);
\draw[line width=.3pt] (-0.45,27.2) -- (-2.7,27.2) -- (-2.7,0.3) -- (-0.45,0.3);
\draw[line width=.3pt] (0.45,27.2) -- (2.7,27.2) -- (2.7,0.3) -- (0.45,0.3);
\draw[line width=.3pt] (-0.45,26.98) -- (-2.48,26.98) -- (-2.48,0.52) -- (-0.45,0.52);
\draw[line width=.3pt] (0.45,26.98) -- (2.48,26.98) -- (2.48,0.52) -- (0.45,0.52);
\draw[line width=.3pt] (-0.45,0.52) -- (-0.45,2.18) -- (-2.2,2.18) -- (-2.2,2.62) -- (-0.45,2.62) -- (-0.45,4.7) -- (-2.2,4.7) -- (-2.2,5.14) -- (-0.45,5.14) -- (-0.45,7.22) -- (-2.2,7.22) -- (-2.2,7.66) -- (-0.45,7.66) -- (-0.45,9.74) -- (-2.2,9.74) -- (-2.2,10.18) -- (-0.45,10.18) -- (-0.45,12.26) -- (-2.2,12.26) -- (-2.2,12.7) -- (-0.45,12.7) -- (-0.45,14.78) -- (-2.2,14.78) -- (-2.2,15.22) -- (-0.45,15.22) -- (-0.45,17.3) -- (-2.2,17.3) -- (-2.2,17.74) -- (-0.45,17.74) -- (-0.45,19.82) -- (-2.2,19.82) -- (-2.2,20.26) -- (-0.45,20.26) -- (-0.45,22.34) -- (-2.2,22.34) -- (-2.2,22.78) -- (-0.45,22.78) -- (-0.45,24.86) -- (-2.2,24.86) -- (-2.2,25.3) -- (-0.45,25.3) -- (-0.45,26.98);
\draw[line width=.3pt] (0.45,0.52) -- (0.45,2.18) -- (2.2,2.18) -- (2.2,2.62) -- (0.45,2.62) -- (0.45,4.7) -- (2.2,4.7) -- (2.2,5.14) -- (0.45,5.14) -- (0.45,7.22) -- (2.2,7.22) -- (2.2,7.66) -- (0.45,7.66) -- (0.45,9.74) -- (2.2,9.74) -- (2.2,10.18) -- (0.45,10.18) -- (0.45,12.26) -- (2.2,12.26) -- (2.2,12.7) -- (0.45,12.7) -- (0.45,14.78) -- (2.2,14.78) -- (2.2,15.22) -- (0.45,15.22) -- (0.45,17.3) -- (2.2,17.3) -- (2.2,17.74) -- (0.45,17.74) -- (0.45,19.82) -- (2.2,19.82) -- (2.2,20.26) -- (0.45,20.26) -- (0.45,22.34) -- (2.2,22.34) -- (2.2,22.78) -- (0.45,22.78) -- (0.45,24.86) -- (2.2,24.86) -- (2.2,25.3) -- (0.45,25.3) -- (0.45,26.98);
\end{tikzpicture}}{The marsh with its embankment, the large channel in the middle and the small channels across it; not to scale, and the print has ten of the twenty-four small channels.}
\Unit{shushu-054.6}{54.6}{草曰：先通歩法為五十寸，通三百六十歩，得一萬八千寸，為里法。以里法通蕩廣三里，得五萬四千，為廣率。又通蕩縱一百一十八里，得二百一十二萬四千，為縱率。以縱併廣率，得二百一十七萬八千，為和。以縱率乗廣率，得一千一百四十六億九千六百萬，為寄。三因縱率二百一十二萬四千，得六百三十七萬二千于上；倍和二百一十七萬八千，得四百三十五萬六千，加上，得一千七十二萬八千，為叚。次以埂上廣六尺併下廣一丈二尺，得一十八尺，乗半埂髙五十寸，得九千寸，又乗叚一千七十二萬八千，得九百六十五億五千二百萬，為土積，亦為港容水。}{Working: First convert the bu conversion factor to 50 cun. Convert 360 bu by it to get 18,000 cun for the li conversion factor. Use the li conversion factor to convert the marsh's breadth of 3 li to 54,000 for the breadth rate. Convert its lengthwise extent of 118 li to 2,124,000 for the lengthwise rate. Add the lengthwise and breadth rates to get 2,178,000 for the sum. Multiply the lengthwise rate by the breadth rate, giving 114,696,000,000 for the number set aside. Multiply the lengthwise rate of 2,124,000 by 3 to get 6,372,000 at the top. Double the sum of 2,178,000 to get 4,356,000. Add this at the top to get 10,728,000 for the run. Next add the embankment's upper breadth of 6 chi and lower breadth of 1 zhang 2 chi to get 18 chi. Multiply by half the embankment height, 50 cun, to get 9,000 cun, then multiply by the run of 10,728,000 to get 96,552,000,000 for the earth volume, which is also the water the channels hold.}
\Unit{shushu-054.7}{54.7}{以港闊母六因土積，得五千七百九十三億一千二百萬，為實。以闊子一乗小港二十四條，又乗廣率五萬四千，得一百二十九萬六千，為泛。以闊母六因縱率二百一十二萬四千，得一千二百七十四萬四千，併泛，得一千四百四萬，為隅。𨳩平方{\zhsmall 按：大港闊六分差一尺，小港闊一分差一尺，故此法不免有差}，得二百三寸，不盡七百三十七萬六千四百，收為所得一寸，乃得二百四寸，為堢。以深子一乗之，以深母三除，得六尺八寸，為大小港等深。次以深母三因堢二百四寸，得六百一十二寸，為實，如深子一而一，得六丈一尺二寸，為中。以不及一尺半之，得五寸，加中，得六丈一尺七寸{\zhsmall 按：如此則不成分數矣}，為大港靣闊。如母六而一，得一丈二寸六分寸之五，為小港靣。以不及一尺各減大小港靣，得六丈七寸，為大港底；得九尺二寸六分寸之五，為小港底。}{Multiply the earth volume by the width denominator, 6, to get 579,312,000,000 for the dividend. Multiply the width numerator, 1, by the 24 small channels and then by the breadth rate of 54,000 to get 1,296,000 for the general number. Multiply the lengthwise rate of 2,124,000 by the width denominator, 6, to get 12,744,000. Add the general number to get 14,040,000 for the corner coefficient. Extract the square root [Siku editors: The large channel is 6 parts wide with a difference of 1 chi, and the small channel is 1 part wide with a difference of 1 chi, so this method is bound to give a discrepancy], giving 203 cun with a remainder of 7,376,400 {\zhsmall [this edition: 737{,}640{,}000]}. Count the remainder as another 1 cun, giving 204 cun for the bank. Multiply this by the depth numerator, 1, and divide by the depth denominator, 3, to get 6 chi 8 cun for the common depth of the large and small channels. Next multiply the bank of 204 cun by the depth denominator, 3, to get 612 cun for the dividend. Divide by the depth numerator, 1, to get 6 zhang 1 chi 2 cun for the middle. Halve the shortfall of 1 chi to get 5 cun and add it to the middle, giving 6 zhang 1 chi 7 cun [Siku editors: This way the proportion no longer holds.] for the top width of the large channel. Divide by the denominator, 6, to get 1 zhang \(2\tfrac{5}{6}\) cun for the top width of a small channel. Subtract the shortfall of 1 chi from each top width, large and small, giving 6 zhang 7 cun for the bottom of the large channel and 9 chi \(2\tfrac{5}{6}\) cun for the bottom of a small channel.}
\Unit{shushu-054.8}{54.8}{次以埂下廣一丈二尺乗叚一千七十二萬八千寸，得一十二億八千七百三十六萬，為址。以大港靣六丈一尺七寸乗隅一千四百四萬，得八十六億六千二百六十八萬，為實；以闊母六除之，得一十四億四千三百七十八萬，為港平。以併址一千二億八千七百三十六萬，得二十七億三千一百一十四萬，減寄一千一百四十六億九千六百萬，餘一千一百一十九億六千四百八十六萬，為田積寸。以歩法五十寸自乗，得二千五百，除積寸，得四千四百七十八萬五千九百四十四歩，為田積歩。以畆法二百四十歩約之，得一千八百六十六頃八畆，不盡二十四歩，為田積。}{Next multiply the embankment's lower breadth of 1 zhang 2 chi by the run of 10,728,000 cun to get 1,287,360,000 for the footprint {\zhsmall [this edition: 777,600,000; the segment counts the bank at the creek four times, but its ground is only twice as broad]}. Multiply the large channel's top width of 6 zhang 1 chi 7 cun by the corner coefficient of 14,040,000 to get 8,662,680,000 for the dividend. Divide by the width denominator, 6, to get 1,443,780,000 for the surface area of the channels. Add the footprint of 100,287,360,000 {\zhsmall [this edition: 1{,}287{,}360{,}000]} to it, giving 2,731,140,000. Subtract this from the number set aside, 114,696,000,000, leaving 111,964,860,000 for the field area in cun. Multiply the bu conversion factor of 50 cun by itself to get 2,500. Divide the area in cun by this to get 44,785,944 bu for the field area in bu. Divide by the mu conversion factor of 240 bu, giving 1,866 qing 8 mu with a remainder of 24 bu, for the field area.}
\Unit{shushu-054.9}{54.9}{以址一十二億八千七百三十六萬減寄一千一百四十六億九千六百萬，餘一千一百三十四億八百六十四萬，乗令容水八寸，得九千七十二億六千九百一十二萬，為田容水。次以夏水深二尺五寸乗寄一千一百四十六億九千六百萬，得二萬八千六百七十四億寸，為夏積水。次以冬水深一尺乗寄，得一萬一千四百六十九億六千萬寸，為冬積水。乃以田容水九千七十二億六千九百一十二萬併港容水九百六十五億五千二百萬，得一萬三十八億二千一百一十二萬，減夏積水二萬八千六百七十四億寸，餘一萬八千六百三十五億七千八百八十八萬，為遏出水。}{Subtract the footprint of 1,287,360,000 from the number set aside, 114,696,000,000, leaving 113,408,640,000. Multiply by the prescribed 8 cun of water to get 907,269,120,000 for the water the fields hold. Next multiply the summer water depth of 2 chi 5 cun by the number set aside, 114,696,000,000, giving 2,867,400,000,000 cun for the summer water volume. Next multiply the winter water depth of 1 chi by the number set aside, giving 1,146,960,000,000 cun for the winter water volume. Now add the 907,269,120,000 the fields hold to the 96,552,000,000 the channels hold, giving 1,003,821,120,000. Subtract this from the summer water volume of 2,867,400,000,000 cun, leaving 1,863,578,880,000 for the water turned away.}
\Unit{shushu-054.10}{54.10}{當以八節乗之，嵗日三百六十除之，為實；今從省，先以八節約嵗日三百六十，得四十五，為率。次以里法一萬八千寸通流長一百三十五里，得二百四十三萬，又乗溪闊一十三丈，得三十一億五千九百萬，以乗除率四十五，得一千四百二十一億五千五百萬，為法。除遏出水一萬八千六百三十五億七千八百八十八萬，得一尺三寸，為溪靣泛髙。不盡一百五十五億六千三百八十八萬，與法一千四百二十一億五千五百萬求等，得一百八萬，俱以約之，為一十三萬一千六百二十五分寸之一萬四千四百一十一，為泛髙寸下分母之數。合問。}{One should multiply it by the 8 seasonal nodes and divide by the 360 days of the year for the dividend. To save a step, first divide the 360 days of the year by the 8 seasonal nodes to get 45 for the rate. Next use the li conversion factor of 18,000 cun to convert the stream length of 135 li, giving 2,430,000. Multiply by the stream width of 13 zhang, giving 3,159,000,000, and then by the division rate of 45 to get 142,155,000,000 for the divisor. Divide the water turned away, 1,863,578,880,000, by this, giving 1 chi 3 cun for the rise of the stream surface. The remainder is 15,563,880,000. Seek the common measure of this and the divisor of 142,155,000,000, giving 1,080,000. Reduce both by it to get \(\tfrac{14{,}411}{131{,}625}\) cun, the fraction below the whole cun in the rise. This agrees with the question.}
\Unit{shushu-054.11}{54.11}{按：草中自求大小港闊深以後，既與題問不合，且法多疎漏。今以立天元一術推明求大小港闊深之法于後。至田積、水積等，不過冪積、體積相較，初無深義，可無論也。}{[Siku editors: In the working, from finding the widths and depths of the large and small canals onward, it both fails to agree with what the problem asks and has many oversights in its method. Now we derive and clarify below the method for finding the widths and depths of the large and small canals by the method of setting up the celestial element. As for the field area, water volume, and the like, they are merely comparisons of areas and solid volumes, with no deep meaning at all, and need not be discussed.]}
\Unit{shushu-054.12}{54.12}{法：立天元一為一分，六因之，得六元，為大港闊；減十寸，得六元少十寸，為大港底闊。併之，得十二元少十寸；以半深一元乗之，得十二平方少十元；以縱率因之，得二千五百四十八萬八千平方少二千一百二十四萬元。又以天元一為小港闊；減十寸，得一元少十分，為小港底闊。併之，得二元少十寸；以半深一元因之，得二平方少十元；以二十四廣率因之，得二百五十九萬二千平方少一千二百九十六萬元。併二數，得二千八百零八萬平方少三千四百二十萬元，與土埂共積等。而邉各以一萬除之，得二十八百零八平方少三千四百二十元，與九百六十五萬五千二百寸等。}{[Siku editors: Method: Set up the celestial element as 1 part. Multiply it by 6 to get 6 yuan for the width of the large channel. Subtract 10 cun, giving 6 yuan less 10 cun for the bottom width of the large channel. Add them to get 12 yuan less 10 cun. Multiply by half the depth, 1 yuan, to get 12 squares less 10 yuan. Multiply by the lengthwise rate to get 25,488,000 squares less 21,240,000 yuan. Now take 1 celestial element as the width of a small channel. Subtract 10 cun, giving 1 yuan less 10 fen {\zhsmall [this edition: 10 cun]} for the bottom width of a small channel. Add them to get 2 yuan less 10 cun. Multiply by half the depth, 1 yuan, to get 2 squares less 10 yuan. Multiply by the breadth rate taken 24 times to get 2,592,000 squares less 12,960,000 yuan. Add the 2 amounts, giving 28,080,000 squares less 34,200,000 yuan, which equals the total volume of earth in the embankment. Divide each side by 10,000, giving 2,808 squares less 3,420 yuan, equal to 9,655,200 cun.]}
\Unit{shushu-054.13}{54.13}{三數又求等，得三十六，徧約之，得七十八平方少九十五元，與二十六萬八千二百寸等。乃以寸數為實，以元數為縱，以方數為隅，𨳩帶縱平方，得方邉為一分數，五尺九寸{\zhsmall 二五○五三二九}，即小港闊；減一尺，得四尺九寸{\zhsmall 二五○五三二九}，為小港底闊。六因一分數，得三丈五尺五寸{\zhsmall 五三○一九七三}，為大港闊；減一尺，得三丈四尺五寸{\zhsmall 五○三一九七三}，為大港底闊。二因一分數，得一丈一尺八寸{\zhsmall 五○一○六五八}，為同深。以此轉求共港容水數，乃與共土埂原積數相合。}{[Siku editors: Again seek the common measure, this time of the 3 numbers, giving 36. Reduce them all by it to get 78 squares less 95 yuan, equal to 268,200 cun. Then take the number in cun as the dividend, the number of yuan as the linear coefficient, and the number of squares as the corner coefficient. Extract the square root with the linear term, and the side of the square gives the number for 1 part, 5 chi 9 cun (.2505329), which is the width of a small channel. Subtract 1 chi, giving 4 chi 9 cun (.2505329) for the bottom width of a small channel. Multiply the number for 1 part by 6, giving 3 zhang 5 chi 5 cun (.5301973) {\zhsmall [this edition: .5031974]} for the width of the large channel. Subtract 1 chi, giving 3 zhang 4 chi 5 cun (.5031973) for the bottom width of the large channel. Double the number for 1 part, giving 1 zhang 1 chi 8 cun (.5010658) for their common depth. Use these in turn to find the total water the channels hold, and it now agrees with the original total volume of earth in the embankment.]}
\UnitEnd{shushu-054.14}{54.14}{《數學九章》巻七下}{Mathematical Treatise in Nine Sections, Volume 7, Part 2}
\Chapter{16}{卷八上}{Volume 8, Part 1. Military Affairs (\emph{junlü})}{Volume 8, Part 1. Military Affairs (junlü)}{Volume 8, Part 1. Military Affairs (\emph{junlü})}
\Unit{shushu-055.1}{55.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-055.2}{55.2}{《數學九章》巻八上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 8, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-055.3}{55.3}{軍旅}{Military Affairs}
\Problem{64}{Calculating the Layout of a Square Camp}
\UnitHead{shushu-055.4}{55.4}{計立方營}{Calculating the Layout of a Square Camp}
\Unit{shushu-055.5}{55.5}{問：一軍三将，将三十三隊，隊一百二十五人。遇暮立營，人占立地方八尺，須令隊間容隊，師居中央。欲知營方幾何？答曰：方營一百七十一丈，隊方九丈。}{Question: An army has 3 commands, each command has 33 companies, and each company has 125 men. At nightfall the army makes camp. Each man takes up a square of ground 8 chi on a side. The gaps between companies must each be wide enough for a company, and the commander must be in the center. One wishes to know the side of the camp square. Answer: The side of the camp square is 171 zhang, and the side of a company square is 9 zhang.}
\Unit{shushu-055.6}{55.6}{術曰：以少廣求之。置人占方冪，乗每隊人，為隊實；以一為隅，開平方，所得為隊方圖{\zhsmall 或開不盡，就為全盡}。次置隊數，乗将數，又四因之，増三，為寔；以二為從隅，開平方，得率，以乗隊方面，為營方面{\zhsmall 開不盡為全數}。}{Method: Seek it by Small Width. Set out the square of the side taken up by each man and multiply it by the number of men in each company for the company dividend. Take 1 as the corner coefficient and extract the square root. What you get is the diagram {\zhsmall [this edition: \mbox{面,} the side of the company square]} of the company square (if the root does not come out exactly, round up to a whole number) Next set out the number of companies, multiply by the number of commands, multiply again by 4, and add 3 for the dividend. Take 2 as the appended corner coefficient {\zhsmall [this edition: 2 as the appended linear coefficient and 1 as the corner, as in the working]} and extract the square root to get the rate. Multiply the side of the company square by this rate to get the side of the camp square (if the extraction leaves a remainder, take a whole number)}
\Diagram{\begin{tikzpicture}[x=5mm,y=5mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (0,5.6) -- (4.85,5.6) -- (4.85,9.6) -- (0,9.6) -- cycle;
\draw[line width=.3pt] (5.5,4.5) -- (9.65,4.5) -- (9.65,9.6) -- (5.5,9.6) -- cycle;
\draw[line width=.3pt] (0,0) -- (4,0) -- (4,5.05) -- (0,5.05) -- cycle;
\draw[line width=.3pt] (4.55,0) -- (9.65,0) -- (9.65,4) -- (4.55,4) -- cycle;
\draw[line width=.3pt] (4.72,4.8) circle [radius=0.19];
\draw[line width=.3pt] (4.72,5.28) circle [radius=0.19];
\draw[line width=.3pt] (4.72,4.32) circle [radius=0.19];
\draw[line width=.3pt] (4.24,4.8) circle [radius=0.19];
\draw[line width=.3pt] (5.2,4.8) circle [radius=0.19];
\end{tikzpicture}}{Four companies, and in the middle the place that they leave free.}
\Diagram{\begin{tikzpicture}[x=3.2mm,y=3.2mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (0,0) -- (1,0) -- (1,1) -- (0,1) -- cycle;
\draw[line width=.3pt] (0,2) -- (1,2) -- (1,3) -- (0,3) -- cycle;
\draw[line width=.3pt] (0,4) -- (1,4) -- (1,5) -- (0,5) -- cycle;
\draw[line width=.3pt] (0,6) -- (1,6) -- (1,7) -- (0,7) -- cycle;
\draw[line width=.3pt] (0,8) -- (1,8) -- (1,9) -- (0,9) -- cycle;
\draw[line width=.3pt] (0,10) -- (1,10) -- (1,11) -- (0,11) -- cycle;
\draw[line width=.3pt] (0,12) -- (1,12) -- (1,13) -- (0,13) -- cycle;
\draw[line width=.3pt] (0,14) -- (1,14) -- (1,15) -- (0,15) -- cycle;
\draw[line width=.3pt] (0,16) -- (1,16) -- (1,17) -- (0,17) -- cycle;
\draw[line width=.3pt] (0,18) -- (1,18) -- (1,19) -- (0,19) -- cycle;
\draw[line width=.3pt] (2,0) -- (3,0) -- (3,1) -- (2,1) -- cycle;
\draw[line width=.3pt] (2,2) -- (3,2) -- (3,3) -- (2,3) -- cycle;
\draw[line width=.3pt] (2,4) -- (3,4) -- (3,5) -- (2,5) -- cycle;
\draw[line width=.3pt] (2,6) -- (3,6) -- (3,7) -- (2,7) -- cycle;
\draw[line width=.3pt] (2,8) -- (3,8) -- (3,9) -- (2,9) -- cycle;
\draw[line width=.3pt] (2,10) -- (3,10) -- (3,11) -- (2,11) -- cycle;
\draw[line width=.3pt] (2,12) -- (3,12) -- (3,13) -- (2,13) -- cycle;
\draw[line width=.3pt] (2,14) -- (3,14) -- (3,15) -- (2,15) -- cycle;
\draw[line width=.3pt] (2,16) -- (3,16) -- (3,17) -- (2,17) -- cycle;
\draw[line width=.3pt] (2,18) -- (3,18) -- (3,19) -- (2,19) -- cycle;
\draw[line width=.3pt] (4,0) -- (5,0) -- (5,1) -- (4,1) -- cycle;
\draw[line width=.3pt] (4,2) -- (5,2) -- (5,3) -- (4,3) -- cycle;
\draw[line width=.3pt] (4,4) -- (5,4) -- (5,5) -- (4,5) -- cycle;
\draw[line width=.3pt] (4,6) -- (5,6) -- (5,7) -- (4,7) -- cycle;
\draw[line width=.3pt] (4,8) -- (5,8) -- (5,9) -- (4,9) -- cycle;
\draw[line width=.3pt] (4,10) -- (5,10) -- (5,11) -- (4,11) -- cycle;
\draw[line width=.3pt] (4,12) -- (5,12) -- (5,13) -- (4,13) -- cycle;
\draw[line width=.3pt] (4,14) -- (5,14) -- (5,15) -- (4,15) -- cycle;
\draw[line width=.3pt] (4,16) -- (5,16) -- (5,17) -- (4,17) -- cycle;
\draw[line width=.3pt] (4,18) -- (5,18) -- (5,19) -- (4,19) -- cycle;
\draw[line width=.3pt] (6,0) -- (7,0) -- (7,1) -- (6,1) -- cycle;
\draw[line width=.3pt] (6,2) -- (7,2) -- (7,3) -- (6,3) -- cycle;
\draw[line width=.3pt] (6,4) -- (7,4) -- (7,5) -- (6,5) -- cycle;
\draw[line width=.3pt] (6,6) -- (7,6) -- (7,7) -- (6,7) -- cycle;
\draw[line width=.3pt] (6,8) -- (7,8) -- (7,9) -- (6,9) -- cycle;
\draw[line width=.3pt] (6,10) -- (7,10) -- (7,11) -- (6,11) -- cycle;
\draw[line width=.3pt] (6,12) -- (7,12) -- (7,13) -- (6,13) -- cycle;
\draw[line width=.3pt] (6,14) -- (7,14) -- (7,15) -- (6,15) -- cycle;
\draw[line width=.3pt] (6,16) -- (7,16) -- (7,17) -- (6,17) -- cycle;
\draw[line width=.3pt] (6,18) -- (7,18) -- (7,19) -- (6,19) -- cycle;
\draw[line width=.3pt] (8,0) -- (9,0) -- (9,1) -- (8,1) -- cycle;
\draw[line width=.3pt] (8,2) -- (9,2) -- (9,3) -- (8,3) -- cycle;
\draw[line width=.3pt] (8,4) -- (9,4) -- (9,5) -- (8,5) -- cycle;
\draw[line width=.3pt] (8,6) -- (9,6) -- (9,7) -- (8,7) -- cycle;
\draw[line width=.3pt] (8,8) -- (9,8) -- (9,9) -- (8,9) -- cycle;
\draw[line width=.3pt] (8,10) -- (9,10) -- (9,11) -- (8,11) -- cycle;
\draw[line width=.3pt] (8,12) -- (9,12) -- (9,13) -- (8,13) -- cycle;
\draw[line width=.3pt] (8,14) -- (9,14) -- (9,15) -- (8,15) -- cycle;
\draw[line width=.3pt] (8,16) -- (9,16) -- (9,17) -- (8,17) -- cycle;
\draw[line width=.3pt] (8,18) -- (9,18) -- (9,19) -- (8,19) -- cycle;
\draw[line width=.3pt] (10,0) -- (11,0) -- (11,1) -- (10,1) -- cycle;
\draw[line width=.3pt] (10,2) -- (11,2) -- (11,3) -- (10,3) -- cycle;
\draw[line width=.3pt] (10,4) -- (11,4) -- (11,5) -- (10,5) -- cycle;
\draw[line width=.3pt] (10,6) -- (11,6) -- (11,7) -- (10,7) -- cycle;
\draw[line width=.3pt] (10,8) -- (11,8) -- (11,9) -- (10,9) -- cycle;
\draw[line width=.3pt] (10,10) -- (11,10) -- (11,11) -- (10,11) -- cycle;
\draw[line width=.3pt] (10,12) -- (11,12) -- (11,13) -- (10,13) -- cycle;
\draw[line width=.3pt] (10,14) -- (11,14) -- (11,15) -- (10,15) -- cycle;
\draw[line width=.3pt] (10,16) -- (11,16) -- (11,17) -- (10,17) -- cycle;
\draw[line width=.3pt] (10,18) -- (11,18) -- (11,19) -- (10,19) -- cycle;
\draw[line width=.3pt] (12,0) -- (13,0) -- (13,1) -- (12,1) -- cycle;
\draw[line width=.3pt] (12,2) -- (13,2) -- (13,3) -- (12,3) -- cycle;
\draw[line width=.3pt] (12,4) -- (13,4) -- (13,5) -- (12,5) -- cycle;
\draw[line width=.3pt] (12,6) -- (13,6) -- (13,7) -- (12,7) -- cycle;
\draw[line width=.3pt] (12,8) -- (13,8) -- (13,9) -- (12,9) -- cycle;
\draw[line width=.3pt] (12,10) -- (13,10) -- (13,11) -- (12,11) -- cycle;
\draw[line width=.3pt] (12,12) -- (13,12) -- (13,13) -- (12,13) -- cycle;
\draw[line width=.3pt] (12,14) -- (13,14) -- (13,15) -- (12,15) -- cycle;
\draw[line width=.3pt] (12,16) -- (13,16) -- (13,17) -- (12,17) -- cycle;
\draw[line width=.3pt] (12,18) -- (13,18) -- (13,19) -- (12,19) -- cycle;
\draw[line width=.3pt] (14,0) -- (15,0) -- (15,1) -- (14,1) -- cycle;
\draw[line width=.3pt] (14,2) -- (15,2) -- (15,3) -- (14,3) -- cycle;
\draw[line width=.3pt] (14,4) -- (15,4) -- (15,5) -- (14,5) -- cycle;
\draw[line width=.3pt] (14,6) -- (15,6) -- (15,7) -- (14,7) -- cycle;
\draw[line width=.3pt] (14,8) -- (15,8) -- (15,9) -- (14,9) -- cycle;
\draw[line width=.3pt] (14,10) -- (15,10) -- (15,11) -- (14,11) -- cycle;
\draw[line width=.3pt] (14,12) -- (15,12) -- (15,13) -- (14,13) -- cycle;
\draw[line width=.3pt] (14,14) -- (15,14) -- (15,15) -- (14,15) -- cycle;
\draw[line width=.3pt] (14,16) -- (15,16) -- (15,17) -- (14,17) -- cycle;
\draw[line width=.3pt] (14,18) -- (15,18) -- (15,19) -- (14,19) -- cycle;
\draw[line width=.3pt] (16,0) -- (17,0) -- (17,1) -- (16,1) -- cycle;
\draw[line width=.3pt] (16,2) -- (17,2) -- (17,3) -- (16,3) -- cycle;
\draw[line width=.3pt] (16,4) -- (17,4) -- (17,5) -- (16,5) -- cycle;
\draw[line width=.3pt] (16,6) -- (17,6) -- (17,7) -- (16,7) -- cycle;
\draw[line width=.3pt] (16,8) -- (17,8) -- (17,9) -- (16,9) -- cycle;
\draw[line width=.3pt] (16,10) -- (17,10) -- (17,11) -- (16,11) -- cycle;
\draw[line width=.3pt] (16,12) -- (17,12) -- (17,13) -- (16,13) -- cycle;
\draw[line width=.3pt] (16,14) -- (17,14) -- (17,15) -- (16,15) -- cycle;
\draw[line width=.3pt] (16,16) -- (17,16) -- (17,17) -- (16,17) -- cycle;
\draw[line width=.3pt] (16,18) -- (17,18) -- (17,19) -- (16,19) -- cycle;
\draw[line width=.3pt] (18,0) -- (19,0) -- (19,1) -- (18,1) -- cycle;
\draw[line width=.3pt] (18,2) -- (19,2) -- (19,3) -- (18,3) -- cycle;
\draw[line width=.3pt] (18,4) -- (19,4) -- (19,5) -- (18,5) -- cycle;
\draw[line width=.3pt] (18,6) -- (19,6) -- (19,7) -- (18,7) -- cycle;
\draw[line width=.3pt] (18,8) -- (19,8) -- (19,9) -- (18,9) -- cycle;
\draw[line width=.3pt] (18,10) -- (19,10) -- (19,11) -- (18,11) -- cycle;
\draw[line width=.3pt] (18,12) -- (19,12) -- (19,13) -- (18,13) -- cycle;
\draw[line width=.3pt] (18,14) -- (19,14) -- (19,15) -- (18,15) -- cycle;
\draw[line width=.3pt] (18,16) -- (19,16) -- (19,17) -- (18,17) -- cycle;
\draw[line width=.3pt] (18,18) -- (19,18) -- (19,19) -- (18,19) -- cycle;
\end{tikzpicture}}{The whole camp: one small square is a company, and between two companies there is the room of one; 19 such sides are the side of the camp.}
\Unit{shushu-055.7}{55.7}{按：舊圖各隊四眼内，每人作一小圓為識，今去之。總圖内各隊仍畫四眼，今只以一小方為一隊。舊總圖太大，難於撿閲，今收入半頁内。又按：總圖内係百隊，筭内只有九十九隊，圖中應虚一隊，舊本未詳。}{[Siku editors: Inside the four eyes of each squad in the old diagram, a small circle was drawn as a mark for each man. We have now removed them. In the general diagram, each squad also had four eyes drawn in it. Now we simply use one small square for one squad. The old general diagram was too large and difficult to inspect. We have now fitted it within half a page. Further note: In the general diagram there are 100 squads, whereas in the calculation there are only 99 squads. One squad ought to be left empty in the diagram, which the old edition did not state in detail.]}
\Unit{shushu-055.8}{55.8}{草曰：置人占八尺，自乗得六十四尺，為人占方冪。以乗每隊一百二十五人，得八千尺，為寔。以一為隅，開平方。歩法常超一位，今隅超一度，至寔之百下。約寔，置啇八十尺。以啇八十生隅一，得八十，為方。乃命上啇除寔，訖，實餘一千六百。次以啇生隅入方，得一百六十。畢，方一退，隅再退之。復於上啇之次續啇九尺，乃以續啇九生隅一入方，得一百六十九。乃命續啇除寔，訖，得八十九尺，不盡七十九尺，就為九十尺，得隊方面。}{Working: Set out the 8 chi taken up by each man and multiply it by itself to get 64 chi for the square of his space. Multiply by the 125 men in each company to get 8,000 chi for the dividend. Take 1 as the corner coefficient and extract the square root. The rule for shifting is always to skip 1 place. Here the corner coefficient skips once, to below the hundreds place of the dividend. Estimate from the dividend and set out 80 chi as the quotient. Multiply the corner coefficient, 1, by the quotient, 80, to get 80 for the linear coefficient. Now use the quotient above to subtract from the dividend. This leaves 1,600 in the dividend. Next multiply the corner coefficient by the quotient and add into the linear coefficient to get 160. This done, move the linear coefficient back 1 place and the corner coefficient back 2. In the next place of the quotient above, set out 9 chi as the continued quotient. Multiply the corner coefficient, 1, by the continued quotient, 9, and add into the linear coefficient to get 169. Now use the continued quotient to subtract from the dividend. This gives 89 chi, with a remainder of 79 chi. Round up to 90 chi for the side of the company square.}
\Unit{shushu-055.9}{55.9}{次置三十三隊，乗三将，得九十九；又四因，得三百九十六；増三，得三百九十九，為寔。以二為從方，一為從隅，開平方。歩法以從方進一位，至寔之十下；隅隅超一位，至寔之百下。乃約寔，置啇一十，生隅一入方，得一十二。乃命上啇除寔，訖，餘二百七十九。又以啇一十生隅入方，得二十二。畢，方一退，隅再退之。續于寔上啇九隊，以續啇九生隅入方，得三十一。乃命續啇除寔，適盡，得一十九。乗隊方面九十，得一千七百十尺，展為營方一百七十一丈，合問。}{Next set out 33 companies and multiply by 3 commands to get 99. Multiply again by 4 to get 396, and add 3 to get 399 for the dividend. Take 2 as the appended linear coefficient and 1 as the appended corner coefficient and extract the square root. By the rule for shifting, advance the appended linear coefficient 1 place, to below the tens place of the dividend; have the corner coefficient skip 1 place, to below the hundreds place of the dividend. Now estimate from the dividend and set out 10 as the quotient. Multiply the corner coefficient, 1, by it and add into the linear coefficient to get 12. Use the quotient above to subtract from the dividend. This leaves 279. Again multiply the corner coefficient by the quotient, 10, and add into the linear coefficient to get 22. This done, move the linear coefficient back 1 place and the corner coefficient back 2. Continue the quotient above the dividend with 9 companies. Multiply the corner coefficient by the continued quotient, 9, and add into the linear coefficient to get 31. Now use the continued quotient to subtract from the dividend. It comes out exactly, giving 19. Multiply the side of the company square, 90, by it to get 1,710 chi. Convert this to 171 zhang for the side of the camp square. This agrees with the question.}
\UnitTag{shushu-055.10}{55.10}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8}&&&8&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{64}&&&64&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{64}&&&64&&\cr
\RodInt{125}&&&125&&\cr
\RodInt{8000}&&&8,000&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{80}&&&80&&\cr
\RodInt{8000}&&&8,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{80}&&&80&&\cr
\RodInt{8000}&&&8,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{80}&&&80&&\cr
\RodInt{8000}&&&8,000&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{80}&&&80&&\cr
\RodInt{1600}&&&1,600&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{80}&&&80&&\cr
\RodInt{1600}&&&1,600&&\cr
\RodInt{16}&&&16&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{89}&&&89&&\cr
\RodInt{1600}&&&1,600&&\cr
\RodInt{160}&&&160&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{89}&&&89&&\cr
\RodInt{1600}&&&1,600&&\cr
\RodInt{169}&&&169&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{89}&&&89&&\cr
\RodInt{79}&&&79&&\cr
\RodInt{169}&&&169&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{The rows are the root, the dividend, the linear coefficient and the corner coefficient. In the second frame the corner coefficient has moved to the hundreds; in frames 3 to 5 the linear coefficient, 8 and 16, stands in the hundreds, and in the last three both are back in the units.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{90}&&&90&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{3}&&&3&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{99}&&&99&&\cr
\RodInt{4}&&&4&&\cr
\RodInt{6}&&&6&&\cr
\RodInt{3}&&&3&&\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 3: the calculation gives 396]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{399}&&&399&&\cr
\RodInt{2}&&&2&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\RodInt{399}&&&399&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\RodInt{399}&&&399&&\cr
\RodInt{12}&&&12&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\RodInt{279}&&&279&&\cr
\RodInt{12}&&&12&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&&10&&\cr
\RodInt{279}&&&279&&\cr
\RodInt{22}&&&22&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&&&19&&\cr
\RodInt{279}&&&279&&\cr
\RodInt{22}&&&22&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&&&19&&\cr
\RodInt{279}&&&279&&\cr
\RodInt{22}&&&22&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&&&19&&\cr
\RodInt{278}&&&278&&\cr
\RodInt{31}&&&31&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&&&19&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{31}&&&31&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{The rows are the root, the dividend, the linear coefficient and the corner coefficient. In the second frame the linear coefficient 2 has moved to the tens and the corner coefficient to the hundreds; in frames 3 to 5 the 12 and the 22 count tens. {[this edition: frame 8, row 2: the calculation gives 279]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19}&&&19&&\cr
\RodInt{90}&&&90&&\cr
\RodInt{1710}&&&1,710&&\cr
\RodInt{171}&&&171&&\cr
}{150pt}{}}%
}{}
\Problem{65}{Changing a Square Formation into a Wedge}
\UnitHead{shushu-055.11}{55.11}{方變鋭陣}{Changing a Square Formation into a Wedge}
\Unit{shushu-055.12}{55.12}{問：歩兵五軍，軍一萬二千五百人，作方陣，人立地方八尺。欲變為前後鋭陣，陣後闊令多原方面半倍，陣間仍容騎路五丈以上，順鋭形出入。求方陣面、鋭陣長及前後鋭陣各布兵幾何？答曰：方面二百丈，方面布兵二百五十人；鋭後廣二百丈，鋭廣列共三百六十二人；鋭通正長三百丈；騎路二條，各闊五丈三尺；内鋭陣廣一百四十五丈六尺，列一百八十二人，長一百四十五丈六尺，計布兵一萬六千六百五十三人；外鋭兩廣各七十二丈，列九十人，計布兵四萬五千八百四十七人。}{Question: There are 5 armies of infantry, 12,500 men to an army, drawn up in a square formation. Each man stands on a square of ground 8 chi on a side. One wishes to change this into front and rear wedge formations, making the width at the rear half again the side of the original square, while still leaving room between the formations for cavalry lanes 5 zhang wide or more, so the cavalry can ride in and out along the wedge. Find the side of the square formation, the length of the wedge formation, and how many men are stationed in each of the front and rear wedges. Answer: The side of the square is 200 zhang, with 250 men along a side. The breadth at the rear of the wedge is 200 zhang {\zhsmall [this edition: 300, as in the working]}, with 362 men in all across its breadth. The full straight length of the wedge is 300 zhang. There are 2 cavalry lanes, each 5 zhang 3 chi {\zhsmall [this edition: 2 chi, as in the working]} wide. The inner wedge formation is 145 zhang 6 chi in breadth, with 182 men across, and 145 zhang 6 chi in length, with 16,653 men stationed in it in all. The 2 breadths of the outer wedge are each 72 zhang, with 90 men across each and 45,847 men stationed in it in all.}
\Unit{shushu-055.13}{55.13}{按：鋭陣數，惟内鋭數合；外鋭通廣丈數及布兵數皆不合。詳見草後。}{[Siku editors: Among the numbers for the pointed formations, only the numbers for the inner pointed formation agree. Both the total breadth in zhang and the number of troops deployed for the outer pointed formation fail to agree. For the details, see after the working.]}
\Unit{shushu-055.14}{55.14}{術曰：以少廣求之。置兵，開平方，得方面人數{\zhsmall 開不盡，方為補隊}；以人立尺數乗之，為原方面。置原方面，以欲多數加之，為鋭後闊，亦為通長。倍馬路減之，餘為實；以人立尺約為闊布兵，不盡半歸馬路。以四約闊布兵，得外鋭一邉人。倍一邉人，併不歸，為内鋭長闊人數。副置，減一，餘乗其副，得數半之，為内鋭布兵。以減總兵，餘為外鋭布兵。}{Method: Seek it by Small Width. Set out the number of soldiers and extract the square root to get the number of men along the side of the square (if the extraction leaves a remainder, make a supplementary company with it) Multiply by the number of chi each man takes up to get the side of the original square. Set out that side and add the amount by which it is to be increased. This gives the width at the rear of the wedge, which is also its full length. Double the width of the cavalry lane and subtract it; the remainder is the dividend. Divide by the number of chi each man takes up to get the number of men across the width, and assign half the remainder to each cavalry lane. Divide the number of men across the width by 4 to get the number on one side of the outer wedge. Double the number on one side and add the undistributed remainder to get the number of men along the length and across the width of the inner wedge. Set it out on the side, subtract 1 {\zhsmall [this edition: add, as in the working]}, and multiply what remains by the other copy. Halve the product to get the number of men stationed in the inner wedge. Subtract this from the total number of soldiers; what remains is the number stationed in the outer wedge.}
\Diagram{\begin{tikzpicture}[x=2.2mm,y=2.2mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (1,0) -- (1,25);
\draw[line width=.3pt] (2,0) -- (2,25);
\draw[line width=.3pt] (3,0) -- (3,25);
\draw[line width=.3pt] (4,0) -- (4,25);
\draw[line width=.3pt] (5,0) -- (5,25);
\draw[line width=.3pt] (6,0) -- (6,25);
\draw[line width=.3pt] (7,0) -- (7,25);
\draw[line width=.3pt] (8,0) -- (8,25);
\draw[line width=.3pt] (9,0) -- (9,25);
\draw[line width=.3pt] (10,0) -- (10,25);
\draw[line width=.3pt] (11,0) -- (11,25);
\draw[line width=.3pt] (12,0) -- (12,25);
\draw[line width=.3pt] (13,0) -- (13,25);
\draw[line width=.3pt] (14,0) -- (14,25);
\draw[line width=.3pt] (15,0) -- (15,25);
\draw[line width=.3pt] (16,0) -- (16,25);
\draw[line width=.3pt] (17,0) -- (17,25);
\draw[line width=.3pt] (18,0) -- (18,25);
\draw[line width=.3pt] (19,0) -- (19,25);
\draw[line width=.3pt] (20,0) -- (20,25);
\draw[line width=.3pt] (21,0) -- (21,25);
\draw[line width=.3pt] (22,0) -- (22,25);
\draw[line width=.3pt] (23,0) -- (23,25);
\draw[line width=.3pt] (24,0) -- (24,25);
\draw[line width=.3pt] (0,1) -- (25,1);
\draw[line width=.3pt] (0,2) -- (25,2);
\draw[line width=.3pt] (0,3) -- (25,3);
\draw[line width=.3pt] (0,4) -- (25,4);
\draw[line width=.3pt] (0,5) -- (25,5);
\draw[line width=.3pt] (0,6) -- (25,6);
\draw[line width=.3pt] (0,7) -- (25,7);
\draw[line width=.3pt] (0,8) -- (25,8);
\draw[line width=.3pt] (0,9) -- (25,9);
\draw[line width=.3pt] (0,10) -- (25,10);
\draw[line width=.3pt] (0,11) -- (25,11);
\draw[line width=.3pt] (0,12) -- (25,12);
\draw[line width=.3pt] (0,13) -- (25,13);
\draw[line width=.3pt] (0,14) -- (25,14);
\draw[line width=.3pt] (0,15) -- (25,15);
\draw[line width=.3pt] (0,16) -- (25,16);
\draw[line width=.3pt] (0,17) -- (25,17);
\draw[line width=.3pt] (0,18) -- (25,18);
\draw[line width=.3pt] (0,19) -- (25,19);
\draw[line width=.3pt] (0,20) -- (25,20);
\draw[line width=.3pt] (0,21) -- (25,21);
\draw[line width=.3pt] (0,22) -- (25,22);
\draw[line width=.3pt] (0,23) -- (25,23);
\draw[line width=.3pt] (0,24) -- (25,24);
\draw[line width=.8pt] (0,0) -- (0,25);
\draw[line width=.8pt] (0,0) -- (25,0);
\draw[line width=.8pt] (5,0) -- (5,25);
\draw[line width=.8pt] (0,5) -- (25,5);
\draw[line width=.8pt] (10,0) -- (10,25);
\draw[line width=.8pt] (0,10) -- (25,10);
\draw[line width=.8pt] (15,0) -- (15,25);
\draw[line width=.8pt] (0,15) -- (25,15);
\draw[line width=.8pt] (20,0) -- (20,25);
\draw[line width=.8pt] (0,20) -- (25,20);
\draw[line width=.8pt] (25,0) -- (25,25);
\draw[line width=.8pt] (0,25) -- (25,25);
\end{tikzpicture}}{The square formation: 250 men to a side, each small square 10 men by 10.}
\Diagram{\begin{tikzpicture}[x=0.2mm,y=0.2mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (-150,0) -- (0,300) -- (150,0);
\draw[line width=.3pt] (-78,0) -- (0,156) -- (78,0);
\draw[line width=.3pt] (-72.8,0) -- (0,145.6) -- (72.8,0);
\draw[line width=.3pt] (-150,0) -- (-78,0);
\draw[line width=.3pt] (-72.8,0) -- (72.8,0);
\draw[line width=.3pt] (78,0) -- (150,0);
\end{tikzpicture}}{The wedge formation: the outer wedge, the 2 cavalry lanes, and the inner wedge. Width and length are both 300 zhang; the print draws the triangle with three equal sides.}
\Unit{shushu-055.15}{55.15}{計立六萬二千五百人。鋭後廣、通長各三百丈。内鋭立一萬六千六百五十三人。外鋭立四萬五千八百四十七人。{\zhsmall 按：舊圖式不細，且在題後，今改正，移于此。}}{62,500 men stand in all. The breadth at the rear of the wedge and its full length are each 300 zhang. In the inner wedge stand 16,653 men. In the outer wedge stand 45,847 men. [Siku editors: The old diagram was not drawn in much detail, and it came after the problem. We have now corrected it and moved it here.]}
\Unit{shushu-055.16}{55.16}{草曰：置一軍一萬二千五百，以五軍因之，得總兵六萬二千五百人，為寔。開平方，得二百五十人；以人立八尺乗之，得方面二百丈。置二百丈，加半倍一百丈，得三百丈，為鋭陣後闊，亦為鋭陣道長。先倍騎路五丈，得一十丈，以減後闊三百丈，餘二百九十丈，為實。以人立八尺約之，得三百六十二，為鋭後闊布兵，不盡四尺；以半之，得二尺，軰歸騎路，作五丈二尺。以四約鋭後闊布兵三百六十二人，得九十人，為外鋭一邉人。倍一邉九十，得一百八十，併不盡二人，共得一百八十二人，為内鋭廣布兵數，亦為長布兵。副置，加一，得一百八十三，乗副一百八十二，得三萬三千三百六；以半之，得一萬六千六百五十三人，為内鋭陣布兵。以減總兵六萬二千五百，餘四萬五千八百四十七人，為外鋭兵。}{Working: Set out the 12,500 men in 1 army and multiply by 5 armies to get a total of 62,500 soldiers for the dividend. Extract the square root to get 250 men. Multiply by the 8 chi each man takes up to get 200 zhang for the side of the square. Set out 200 zhang and add half as much again, 100 zhang, to get 300 zhang for the width at the rear of the wedge formation, which is also the length through the formation. First double the 5 zhang of cavalry lane to get 10 zhang and subtract this from the width at the rear, 300 zhang. The remaining 290 zhang is the dividend. Divide by the 8 chi each man takes up to get 362 men across the width at the rear of the wedge, with a remainder of 4 chi. Halve the remainder to get 2 chi and assign this to each cavalry lane, making it 5 zhang 2 chi. Divide the 362 men across the width at the rear of the wedge by 4 to get 90 men on one side of the outer wedge. Double the 90 men on one side to get 180 and add the 2 men left over. This gives 182 men across the breadth of the inner wedge and the same number along its length. Set this out on the side, add 1 to get 183, and multiply by the copy of 182 to get 33,306. Halve this to get 16,653 men stationed in the inner wedge formation. Subtract this from the total of 62,500 soldiers. The 45,847 left are the men in the outer wedge.}
\Unit{shushu-055.17}{55.17}{按：草中以内鋭陣兵數减前方陣兵數，餘為外鋭陣兵數，非是，盖無以知兩總數為相等也。試以數明之：依束箭法，以總闊求得總三角數七萬零五百；以鋭闊求得内三角數一萬六千六百五十三；又以每人八尺除兩騎路濶十丈零四尺，得一十三人，與内鋭闊相加，得闊二百，求得内外間三角數二萬零一百。置總三角數，減内外間三角數，加内三角數，得六萬七千零五十三，與前方陣兵數相較，多四千五百五十三，安得謂之等乎？今另設歩法于後。}{[Siku editors: The working subtracts the number of men in the inner wedge from the number in the earlier square formation and takes what remains as the number in the outer wedge. This is wrong, for there is no way to know that the 2 totals are equal. Let us make this plain with numbers. By the arrow-bundle method, find the total triangular number from the overall width, 70,500, and the inner triangular number from the width of the inner wedge, 16,653. Then divide the width of the 2 cavalry lanes, 10 zhang 4 chi, by 8 chi per man to get 13 men. Add this to the width of the inner wedge to get a width of 200 {\zhsmall [this edition: 195, so that the last two numbers become 68{,}043 and 5,543]}, and find the triangular number at the boundary between the inner and outer wedges, 20,100. Set out the total triangular number, subtract the triangular number at the boundary between the inner and outer wedges, and add the inner triangular number. This gives 67,053, which is 4,553 more than the number of men in the earlier square formation. How can they be said to be equal? We now give another procedure below.]}
\Unit{shushu-055.18}{55.18}{法：設騎路之闊當二十人。先以總三角數與前方陣數相减，得今多八千人。乃倍騎路闊人數，得四十人，為截騎路上小三角之闊，求得小三角數八百二十，以减今多數，餘七千一百八十，為寔；以四十為法除之，得一百七十九人，為内鋭闊，餘二十人，依術内不盡者為補隊兵。次置總闊，減去内闊，餘一百九十六人；再減併騎闊四十人，餘一百五十六人；半之，得七十八人，為外後闊。是内鋭闊長皆為一百七十九人，外鋭長為三百七十五人，後兩闊共一百五十六人，騎路闊二十人。乃以内鋭闊求得内三角數一萬六千一百一十人；以内闊併兩騎闊，得二百一十九人，為闊，求得内外間三角數二萬四千零九十人。未置總三角數，内減去内外間三角數，餘四萬六千四百一十人；加内三角數，得六萬二千五百二十人；再減補隊兵二十人，得六萬二千五百人，與方陣總兵原數脗合。}{[Siku editors: Method: Suppose the width of a cavalry lane is 20 men. First take the difference between the total triangular number and the number in the earlier square formation. The excess now is 8,000 men. Double the number of men across a cavalry lane to get 40 men for the width of the little triangle cut off at the top of the cavalry lanes. Find the little triangular number, 820, and subtract it from the present excess, leaving 7,180 for the dividend. Divide by 40 as divisor to get 179 men for the width of the inner wedge, with 20 men left over. As in the method, the remainder are the men of a supplementary company. Next set out the total width and subtract the inner width, leaving 196 men. Subtract the combined width of the cavalry lanes, 40 men, to leave 156. Halve this to get 78 men for the rear width of the outer wedge. So the width and length of the inner wedge are both 179 men; the length of the outer wedge is 375 men, its 2 rear widths make 156 men together, and a cavalry lane is 20 men wide. Now from the width of the inner wedge find the inner triangular number, 16,110 men. Add the widths of the 2 cavalry lanes to the inner width to get 219 men for the width, and find the triangular number at the boundary between the inner and outer wedges, 24,090 men. Before {\zhsmall [this edition: \mbox{末,} finally]} setting out the total triangular number, subtract from it the triangular number at the boundary between the inner and outer wedges, leaving 46,410 men. Add the inner triangular number to get 62,520 men. Subtract the 20 men of the supplementary company and you get 62,500 men, which tallies exactly with the original total for the square formation.]}
\UnitTag{shushu-055.19}{55.19}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{12500}&&&12,500&&\cr
\RodInt{62500}&&&62,500&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{62500}&&&62,500&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{00}&&&00&&\cr
\RodInt{62500}&&&62,500&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{200}&&&200&&\cr
\RodInt{62500}&&&62,500&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{200}&&&200&&\cr
\RodInt{62500}&&&62,500&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{200}&&&200&&\cr
\RodInt{22500}&&&22,500&&\cr
\RodInt{20}&&&20&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{200}&&&200&&\cr
\RodInt{22500}&&&22,500&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{250}&&&250&&\cr
\RodInt{22500}&&&22,500&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{250}&&&250&&\cr
\RodInt{22500}&&&22,500&&\cr
\RodInt{45}&&&45&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{250}&&&250&&\cr
\RodInt{0000}&&&0000&&\cr
\RodInt{45}&&&45&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{The first frame has the men of the five armies. In the others the rows are the root, the dividend, the linear coefficient and the corner coefficient. The corner coefficient moves first to the ten-thousands and then back to the hundreds; the linear coefficient, 20 and 40, counts thousands up to frame 7, and from frame 8 on, 40 and 45, hundreds.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{250}&&&250&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{2000}&&&2,000&&\cr
\RodInt{1000}&&&1,000&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3000}&&&3,000&&\cr
\RodInt{10}&&&10&&\cr
\RodInt{2900}&&&2,900&&\cr
\RodInt{8}&&&8&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&&\RodInt{362}&&&2&&&362&&\cr
\RodInt{50}&&&\RodInt{4}&&&50&&&4&&\cr
\RodInt{52}&&&\RodInt{2}&&&52&&&2&&\cr
&&&\RodInt{2}&&&&&&2&&\cr
}{190pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{90}&&&90&&\cr
\RodInt{362}&&&362&&\cr
\RodInt{4}&&&4&&\cr
\RodInt{2}&&&2&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2}&&&2&&\cr
\RodInt{90}&&&90&&\cr
\RodInt{180}&&&180&&\cr
\RodInt{2}&&&2&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{182}&&&182&&\cr
\RodInt{182}&&&182&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{183}&&&183&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{183}&&&183&&\cr
\RodInt{182}&&&182&&\cr
\RodInt{33306}&&&33,306&&\cr
\RodInt{2}&&&2&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16653}&&&16,653&&\cr
\RodInt{62500}&&&62,500&&\cr
\RodInt{45847}&&&45,847&&\cr
}{150pt}{}}%
}{}
\Problem{66}{Laying Out a Circular Camp}
\UnitHead{shushu-055.20}{55.20}{圓營敷布}{Laying Out a Circular Camp}
\Unit{shushu-056.1}{56.1}{問：周制一軍，欲布圓營九重，毎卒立圓邉六尺，重間相去比立尺數倍之。于内摘差兵四分之一出竒，不可縮營示弱，須令仍用原營布滿餘兵。欲知原營内外周及立人數，並出竒後每卒數、立尺數、外周人數各幾何？}{Question: For an army under the Zhou regulations, one wishes to lay out a circular camp in 9 rings. Each soldier takes up 6 chi along a ring, and the distance between rings is twice the number of chi each soldier takes up. Pick out \(\tfrac{1}{4}\) of the soldiers to go out as a surprise detachment. The camp cannot be shrunk and so show weakness; the men left must still be spread out to fill the original camp. One wishes to know the original inner and outer circumferences and how many men stand on them, and, after the detachment goes out, how many soldiers there are in each ring, how many chi each takes up, and how many men stand on the outer circumference.}
\Unit{shushu-056.2}{56.2}{答曰：周制一軍一萬二千五百人，出竒三千一百二十五人。原内周八百四丈，立一千三百四十人；原外周八百六十一丈六尺，立一千四百三十六人。出竒後，原外周立一千八十九人，原内周立一千一十六人，内外周人立七尺九寸一分。}{Answer: Under the Zhou regulations an army has 12,500 men. Of these, 3,125 go out as the surprise detachment. The original inner circumference is 804 zhang, with 1,340 men standing on it; the original outer circumference is 861 zhang 6 chi, with 1,436 men standing on it. After the detachment goes out, 1,089 men stand on the original outer circumference and 1,016 on the original inner circumference. On the inner and outer circumferences each man takes up 7 chi 9 cun 1 fen.}
\Unit{shushu-056.3}{56.3}{術曰：以啇功求之。置重數，減一，餘為叚；以叚乗圓差為衰；以衰乗重數為率。求圓周：以率減兵，餘如重數而一，得内周人數，不滿為餘兵。以人立圓邉乗内周人，得内周尺。倍衰乗圓邉為泛。以泛併内周尺，得外周尺，為實，如圓邉而一，得外周人。求出竒後：以率加存兵，如重數而一，得外周人，不滿為餘兵。以外周人約原外周尺，得後立尺。以後立尺約原内周，得内周人。}{Method: Seek it by Assessing Labor. Set out the number of rings and subtract 1 for the number of intervals. Multiply the number of intervals by the circle difference for the weight, and multiply the weight by the number of rings for the rate. To find the circumferences: Subtract the rate from the number of soldiers and divide what is left by the number of rings to get the number of men on the inner circumference. Any remainder less than the divisor is surplus men. Multiply the number of men on the inner circumference by the length each man takes up along the ring to get the inner circumference in chi. Double the weight and multiply by the length along the ring for the general number. Add the general number to the inner circumference in chi to get the outer circumference in chi. Take this as the dividend and divide by the length along the ring to get the number of men on the outer circumference. To find the figures after the detachment goes out: Add the rate to the number of men who remain and divide by the number of rings to get the number of men on the outer circumference. Any remainder less than the divisor is surplus men. Divide the original outer circumference in chi by the number of men on the outer circumference to get the new number of chi per man. Divide the original inner circumference by the new number of chi per man to get the number of men on the inner circumference.}
\Diagram{\begin{tikzpicture}[x=2.1mm,y=2.1mm,line cap=round,line join=round,every node/.style={inner sep=0pt,outer sep=0pt,font=\fontsize{8}{8}\selectfont}]
\draw[line width=.3pt] (0,9.44) circle [radius=0.38];
\draw[line width=.3pt] (-1.0219,8.85) circle [radius=0.38];
\draw[line width=.3pt] (-2.0438,8.26) circle [radius=0.38];
\draw[line width=.3pt] (-3.0657,7.67) circle [radius=0.38];
\draw[line width=.3pt] (-4.0876,7.08) circle [radius=0.38];
\draw[line width=.3pt] (-5.1095,6.49) circle [radius=0.38];
\draw[line width=.3pt] (-6.1315,5.9) circle [radius=0.38];
\draw[line width=.3pt] (-7.1534,5.31) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,4.72) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,3.54) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,2.36) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,1.18) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,0) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,-1.18) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,-2.36) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,-3.54) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,-4.72) circle [radius=0.38];
\draw[line width=.3pt] (-7.1534,-5.31) circle [radius=0.38];
\draw[line width=.3pt] (-6.1315,-5.9) circle [radius=0.38];
\draw[line width=.3pt] (-5.1095,-6.49) circle [radius=0.38];
\draw[line width=.3pt] (-4.0876,-7.08) circle [radius=0.38];
\draw[line width=.3pt] (-3.0657,-7.67) circle [radius=0.38];
\draw[line width=.3pt] (-2.0438,-8.26) circle [radius=0.38];
\draw[line width=.3pt] (-1.0219,-8.85) circle [radius=0.38];
\draw[line width=.3pt] (0,-9.44) circle [radius=0.38];
\draw[line width=.3pt] (1.0219,-8.85) circle [radius=0.38];
\draw[line width=.3pt] (2.0438,-8.26) circle [radius=0.38];
\draw[line width=.3pt] (3.0657,-7.67) circle [radius=0.38];
\draw[line width=.3pt] (4.0876,-7.08) circle [radius=0.38];
\draw[line width=.3pt] (5.1095,-6.49) circle [radius=0.38];
\draw[line width=.3pt] (6.1315,-5.9) circle [radius=0.38];
\draw[line width=.3pt] (7.1534,-5.31) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,-4.72) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,-3.54) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,-2.36) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,-1.18) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,0) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,1.18) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,2.36) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,3.54) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,4.72) circle [radius=0.38];
\draw[line width=.3pt] (7.1534,5.31) circle [radius=0.38];
\draw[line width=.3pt] (6.1315,5.9) circle [radius=0.38];
\draw[line width=.3pt] (5.1095,6.49) circle [radius=0.38];
\draw[line width=.3pt] (4.0876,7.08) circle [radius=0.38];
\draw[line width=.3pt] (3.0657,7.67) circle [radius=0.38];
\draw[line width=.3pt] (2.0438,8.26) circle [radius=0.38];
\draw[line width=.3pt] (1.0219,8.85) circle [radius=0.38];
\draw[line width=.3pt] (0,11.8) circle [radius=0.38];
\draw[line width=.3pt] (-1.0219,11.21) circle [radius=0.38];
\draw[line width=.3pt] (-2.0438,10.62) circle [radius=0.38];
\draw[line width=.3pt] (-3.0657,10.03) circle [radius=0.38];
\draw[line width=.3pt] (-4.0876,9.44) circle [radius=0.38];
\draw[line width=.3pt] (-5.1095,8.85) circle [radius=0.38];
\draw[line width=.3pt] (-6.1315,8.26) circle [radius=0.38];
\draw[line width=.3pt] (-7.1534,7.67) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,7.08) circle [radius=0.38];
\draw[line width=.3pt] (-9.1972,6.49) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,5.9) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,4.72) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,3.54) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,2.36) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,1.18) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,0) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,-1.18) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,-2.36) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,-3.54) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,-4.72) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,-5.9) circle [radius=0.38];
\draw[line width=.3pt] (-9.1972,-6.49) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,-7.08) circle [radius=0.38];
\draw[line width=.3pt] (-7.1534,-7.67) circle [radius=0.38];
\draw[line width=.3pt] (-6.1315,-8.26) circle [radius=0.38];
\draw[line width=.3pt] (-5.1095,-8.85) circle [radius=0.38];
\draw[line width=.3pt] (-4.0876,-9.44) circle [radius=0.38];
\draw[line width=.3pt] (-3.0657,-10.03) circle [radius=0.38];
\draw[line width=.3pt] (-2.0438,-10.62) circle [radius=0.38];
\draw[line width=.3pt] (-1.0219,-11.21) circle [radius=0.38];
\draw[line width=.3pt] (0,-11.8) circle [radius=0.38];
\draw[line width=.3pt] (1.0219,-11.21) circle [radius=0.38];
\draw[line width=.3pt] (2.0438,-10.62) circle [radius=0.38];
\draw[line width=.3pt] (3.0657,-10.03) circle [radius=0.38];
\draw[line width=.3pt] (4.0876,-9.44) circle [radius=0.38];
\draw[line width=.3pt] (5.1095,-8.85) circle [radius=0.38];
\draw[line width=.3pt] (6.1315,-8.26) circle [radius=0.38];
\draw[line width=.3pt] (7.1534,-7.67) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,-7.08) circle [radius=0.38];
\draw[line width=.3pt] (9.1972,-6.49) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,-5.9) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,-4.72) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,-3.54) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,-2.36) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,-1.18) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,0) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,1.18) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,2.36) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,3.54) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,4.72) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,5.9) circle [radius=0.38];
\draw[line width=.3pt] (9.1972,6.49) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,7.08) circle [radius=0.38];
\draw[line width=.3pt] (7.1534,7.67) circle [radius=0.38];
\draw[line width=.3pt] (6.1315,8.26) circle [radius=0.38];
\draw[line width=.3pt] (5.1095,8.85) circle [radius=0.38];
\draw[line width=.3pt] (4.0876,9.44) circle [radius=0.38];
\draw[line width=.3pt] (3.0657,10.03) circle [radius=0.38];
\draw[line width=.3pt] (2.0438,10.62) circle [radius=0.38];
\draw[line width=.3pt] (1.0219,11.21) circle [radius=0.38];
\draw[line width=.3pt] (0,14.16) circle [radius=0.38];
\draw[line width=.3pt] (-1.0219,13.57) circle [radius=0.38];
\draw[line width=.3pt] (-2.0438,12.98) circle [radius=0.38];
\draw[line width=.3pt] (-3.0657,12.39) circle [radius=0.38];
\draw[line width=.3pt] (-4.0876,11.8) circle [radius=0.38];
\draw[line width=.3pt] (-5.1095,11.21) circle [radius=0.38];
\draw[line width=.3pt] (-6.1315,10.62) circle [radius=0.38];
\draw[line width=.3pt] (-7.1534,10.03) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,9.44) circle [radius=0.38];
\draw[line width=.3pt] (-9.1972,8.85) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,8.26) circle [radius=0.38];
\draw[line width=.3pt] (-11.241,7.67) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,7.08) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,5.9) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,4.72) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,3.54) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,2.36) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,1.18) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,0) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,-1.18) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,-2.36) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,-3.54) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,-4.72) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,-5.9) circle [radius=0.38];
\draw[line width=.3pt] (-12.2629,-7.08) circle [radius=0.38];
\draw[line width=.3pt] (-11.241,-7.67) circle [radius=0.38];
\draw[line width=.3pt] (-10.2191,-8.26) circle [radius=0.38];
\draw[line width=.3pt] (-9.1972,-8.85) circle [radius=0.38];
\draw[line width=.3pt] (-8.1753,-9.44) circle [radius=0.38];
\draw[line width=.3pt] (-7.1534,-10.03) circle [radius=0.38];
\draw[line width=.3pt] (-6.1315,-10.62) circle [radius=0.38];
\draw[line width=.3pt] (-5.1095,-11.21) circle [radius=0.38];
\draw[line width=.3pt] (-4.0876,-11.8) circle [radius=0.38];
\draw[line width=.3pt] (-3.0657,-12.39) circle [radius=0.38];
\draw[line width=.3pt] (-2.0438,-12.98) circle [radius=0.38];
\draw[line width=.3pt] (-1.0219,-13.57) circle [radius=0.38];
\draw[line width=.3pt] (0,-14.16) circle [radius=0.38];
\draw[line width=.3pt] (1.0219,-13.57) circle [radius=0.38];
\draw[line width=.3pt] (2.0438,-12.98) circle [radius=0.38];
\draw[line width=.3pt] (3.0657,-12.39) circle [radius=0.38];
\draw[line width=.3pt] (4.0876,-11.8) circle [radius=0.38];
\draw[line width=.3pt] (5.1095,-11.21) circle [radius=0.38];
\draw[line width=.3pt] (6.1315,-10.62) circle [radius=0.38];
\draw[line width=.3pt] (7.1534,-10.03) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,-9.44) circle [radius=0.38];
\draw[line width=.3pt] (9.1972,-8.85) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,-8.26) circle [radius=0.38];
\draw[line width=.3pt] (11.241,-7.67) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,-7.08) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,-5.9) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,-4.72) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,-3.54) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,-2.36) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,-1.18) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,0) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,1.18) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,2.36) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,3.54) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,4.72) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,5.9) circle [radius=0.38];
\draw[line width=.3pt] (12.2629,7.08) circle [radius=0.38];
\draw[line width=.3pt] (11.241,7.67) circle [radius=0.38];
\draw[line width=.3pt] (10.2191,8.26) circle [radius=0.38];
\draw[line width=.3pt] (9.1972,8.85) circle [radius=0.38];
\draw[line width=.3pt] (8.1753,9.44) circle [radius=0.38];
\draw[line width=.3pt] (7.1534,10.03) circle [radius=0.38];
\draw[line width=.3pt] (6.1315,10.62) circle [radius=0.38];
\draw[line width=.3pt] (5.1095,11.21) circle [radius=0.38];
\draw[line width=.3pt] (4.0876,11.8) circle [radius=0.38];
\draw[line width=.3pt] (3.0657,12.39) circle [radius=0.38];
\draw[line width=.3pt] (2.0438,12.98) circle [radius=0.38];
\draw[line width=.3pt] (1.0219,13.57) circle [radius=0.38];
\end{tikzpicture}}{The circular camp, drawn as hexagons: 3 rings of 48, 60, and 72 men, each ring 12 more than the one inside it.}
\Unit{shushu-056.4}{56.4}{按：求圓陣草中用圓束法。圓束實六等邉形，非圖形也。盖圓形重數相距等，則弧邉上相距不等；弧邉上相距等，則重數相距不等。惟圓束可並取相等，故用其法。至次陣減人數，不減營周尺數，則各重周上相距不能相等，故草中又以尺數求内周人數。然未免與圓束逐層相差數不合，亦僅取其大畧也。又舊用二圖，各㸃為圓周九重；今用一圖，㸃為六等邉形三重，惟取易見，則二圖九重，其理一也。}{[Siku editors: In the working for finding the circular formation, he uses the circular-bundle method. A circular bundle is in fact an equilateral hexagon, not a diagram shape {\zhsmall [this edition: \mbox{圓,} circular]}. For in a circular shape, if the spacing between the concentric rings is equal, then the spacing along the curved edges is unequal. If the spacing along the curved edges is equal, then the spacing between the rings is unequal. Only in a circular bundle can both be taken equal, so he uses its method. As for the second formation, where the number of men is reduced without reducing the camp perimeter in chi, the spacings along the perimeters of the various rings cannot be equal, so in the working he again finds the number of men on the inner perimeter from the number of chi. Yet this inevitably fails to agree with the layer-by-layer difference of a circular bundle. It merely takes an approximation. Further, the old edition used two diagrams, each dotted as nine circular rings. Now we use one diagram, dotted as three rings of an equilateral hexagon, solely to make it easy to see. As for two diagrams and nine rings, the principle is the same.]}
\Unit{shushu-056.5}{56.5}{草曰：置九重，減一，餘八，為叚；以乗圓束差六，得四十八，為衰{\zhsmall 按：圓束每層差不。今内外重數相距倍於人立相距，則每層差一十二，為倍差。常法：重數減一，與半差相乗為衰；今倍差，故即與差數相乗為衰也。}；九重得四百三十二，為率。}{Working: Set out 9 rings and subtract 1. The remainder, 8, is the intervals. Multiply this by the circular-bundle difference 6 to get 48 as the grade. [Siku editors: In a circular bundle, each layer's difference is not {\zhsmall [this edition: \mbox{六,} 6]}. Here the spacing between inner and outer rings is double the spacing between standing men, so each layer's difference is 12, which is double the difference. By the usual method, you subtract 1 from the number of rings and multiply by half the difference to make the grade. Here it is double the difference, so you simply multiply by the difference itself to make the grade.] 9 rings give 432 as the rate.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{48}&&&\RodInt{9}&&&48&&&9&&\cr
\RodInt{9}&&&\RodInt{1}&&&9&&&1&&\cr
\RodInt{432}&&&\RodInt{8}&&&432&&&8&&\cr
&&&\RodInt{6}&&&&&&6&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-056.6}{56.6}{求原周：以率四百三十二減周制一軍一萬二千五百，餘一萬二千六十八，為實；如重數九而一，得一千三百四十人，為内周人數；不滿八人，為餘兵。}{To find the original circumferences: Subtract the rate, 432, from the 12,500 men in an army under the Zhou regulations. The remaining 12,068 is the dividend. Divide by the number of rings, 9, to get 1,340 men on the inner circumference. The 8 men left, less than the divisor, are surplus men.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1340}&&&\RodInt{432}&&&1,340&&&432&&\cr
\RodInt{8}&&&\RodInt{12500}&&&8&&&12,500&&\cr
\RodInt{9}&&&\RodInt{12068}&&&9&&&12,068&&\cr
&&&\RodInt{9}&&&&&&9&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-056.7}{56.7}{次以人立圓邉六尺乗内周人一千三百四十，得八千四十尺，收作八百四丈，為内周尺數。}{Next multiply the 1,340 men on the inner circumference by the 6 chi each takes up along the ring to get 8,040 chi. Convert this to 804 zhang for the measure of the inner circumference.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1340}&&&1,340&&\cr
\RodInt{6}&&&6&&\cr
\RodInt{8040}&&&8,040&&\cr
\RodInt{804}&&&804&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-056.8}{56.8}{倍衰四十八，得九十六，乗圓邉六尺，得五百七十六尺，為泛。}{Double the weight, 48, to get 96. Multiply by the length along the ring, 6 chi, to get 576 chi for the general number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{96}&&&96&&\cr
\RodInt{6}&&&6&&\cr
\RodInt{576}&&&576&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-056.9}{56.9}{以泛五百七十六尺併内周八千四十尺，得八千六百一十六尺，為外周尺。}{Add the general number, 576 chi, to the inner circumference, 8,040 chi, to get 8,616 chi for the outer circumference.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{8716}&&&8,716&&\cr
\RodInt{8040}&&&8,040&&\cr
\RodInt{576}&&&576&&\cr
}{150pt}{}}%
}{{[this edition: row 1: the calculation gives 8,616]}}
\Unit{shushu-056.10}{56.10}{以外周尺八千六百一十六為實，如圓邉六尺而一，得一千四百三十六人，為外周人數。}{Take the 8,616 chi of the outer circumference as the dividend and divide by the length along the ring, 6 chi, to get 1,436 men on the outer circumference.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1436}&&&1,436&&\cr
\RodInt{8616}&&&8,616&&\cr
\RodInt{6}&&&6&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-056.11}{56.11}{求出竒後：以竒母四約一萬二千五百，得三千一百二十五，為竒兵；以減總軍，餘九千三百七十五，為存兵。次以率四百三十二加之，得九千八百七十，為實；加重數九而一，得一千八十九，為外周人，不盡六。}{To find the figures after the detachment goes out: Divide 12,500 by the denominator for the detachment, 4, to get 3,125 men for the surprise detachment. Subtract them from the whole army. The 9,375 left are the men who stay. Next add the rate, 432, to get 9,870 {\zhsmall [this edition: 9,807]} for the dividend. Add the number of rings, 9, and take it as 1 {\zhsmall [this edition: divide by the 9 layers]}, giving 1,089 men on the outer circumference, with a remainder of 6.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3125}&&&3,125&&\cr
\RodInt{12500}&&&12,500&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3125}&&&3,125&&\cr
\RodInt{12500}&&&12,500&&\cr
\RodInt{9375}&&&9,375&&\cr
\RodInt{432}&&&432&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{9807}&&&9,807&&\cr
\RodInt{9}&&&9&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1089}&&&1,089&&\cr
\RodInt{6}&&&6&&\cr
\RodInt{9}&&&9&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-056.12}{56.12}{次以原外周八千六百一十六尺為實，以外周人一千八十九約之，得七尺九寸一分，不盡二尺一分；與法求等，得三，俱約之，為分下三百六十三分之六十七。}{Next take the original outer circumference, 8,616 chi, as the dividend. Divide it by the 1,089 men on the outer circumference to get 7 chi 9 cun 1 fen, with a remainder of 2 chi 1 fen. Seek the common measure of the remainder and the divisor. It is 3. Reduce both by it to get \(\tfrac{67}{363}\) in the place below the fen.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{8616}&&&8,616&&\cr
\RodInt{1089}&&&1,089&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{791}&&&791&&\cr
\RodInt{201}&&&201&&\cr
\RodInt{1089}&&&1,089&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{791}&&&791&&\cr
\RodInt{67}&&&67&&\cr
\RodInt{363}&&&363&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-056.13}{56.13}{置原内周八千四十尺為實，以後立尺七尺九寸一分約之，得一千一十六，為内周人數；不盡三尺四寸四分，為寛地。}{Set out the original inner circumference, 8,040 chi, as the dividend. Divide by the new spacing of 7 chi 9 cun 1 fen for each man to get 1,016 men on the inner circumference. The remainder, 3 chi 4 cun 4 fen, is room to spare.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{8040}&&&8,040&&\cr
\RodInt{791}&&&791&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1016}&&&1,016&&\cr
\RodInt{344}&&&344&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-056.14}{56.14}{本術所求内外周之人數既定，不拘竒出竒入，皆以六人為重差，或累差加減，各得諸重圍數；或併九重人，課總軍存兵。}{Once this method has fixed the numbers of men on the inner and outer circumferences, whether the detachment goes out or comes back, always take 6 men as the difference between rings {\zhsmall [this edition: here 12]}. Either keep adding or subtracting the difference to find the numbers on the individual rings, or add up the men in the 9 rings to check the totals for the whole army and for the men who remain.}
\Problem{67}{Calculating the Layout of a Circular Formation}
\UnitHead{shushu-056.15}{56.15}{計布圓陣}{Calculating the Layout of a Circular Formation}
\Unit{shushu-056.16}{56.16}{問：歩率二千六百人為圖陣，人立圓九尺，形如車輻，無麗布陣。陣重間倍人立圓邉尺數，須合内徑七十二丈，圓法用周三徑一之率。欲知陣重幾數，及内外周、通徑，並所立人數各幾何？}{Question: An infantry contingent of 2,600 men is to make the formation drawn in the diagram {\zhsmall [this edition: \mbox{圓,} round]}. Each man takes up 9 chi along a circle. The shape is like the spokes of a wheel, and the men are drawn up without pairing {\zhsmall [this edition: perhaps \mbox{魚麗,} the fish-scale formation]}. The distance between the rings of the formation is twice the number of chi each man takes up along the ring. The inner diameter must come to 72 zhang. For the circle use the rate circumference 3, diameter 1. One wishes to know how many rings the formation has, how much the inner and outer circumferences and the full diameter measure, and how many men stand on each circumference.}
\Unit{shushu-056.17}{56.17}{答曰：内周二百一十六丈，立二百四十人；外周三百二丈四尺，立三百三十六人；通徑一百丈八尺；陣計九重{\zhsmall 不盡八人}。}{Answer: The inner circumference is 216 zhang, with 240 men standing on it; the outer circumference is 302 zhang 4 chi, with 336 men standing on it. The full diameter is 100 zhang 8 chi. The formation has 9 rings in all (with a remainder of 8 men).}
\Unit{shushu-056.18}{56.18}{術曰：以啇功求之。以圓率因内徑為内周，以人立尺約之，為内周人數。乃以圓求差率為隅。次置内周人，減隅，餘約從方。列兵數為寛，開平方，得重數，不盡為餘兵。置重數，減一，餘四因，又乗圓邉尺數，併内徑，共為通徑。以圓率因通徑，得外周。}{Method: Seek it by Assessing Labor. Multiply the inner diameter by the circle rate to get the inner circumference. Divide by the number of chi each man takes up to get the number of men on the inner circumference. Then take the difference rate found from the circle as the corner coefficient. Next set out the number of men on the inner circumference and subtract the corner coefficient. Use what remains to divide {\zhsmall [this edition: \mbox{為,} is]} the appended linear coefficient. Set out the number of soldiers as the width {\zhsmall [this edition: \mbox{實,} dividend]} and extract the square root to get the number of rings. The remainder is surplus men. Set out the number of rings and subtract 1. Multiply the remainder by 4, multiply again by the number of chi along the ring, and add the inner diameter. This gives the full diameter. Multiply the full diameter by the circle rate to get the outer circumference.}
\Unit{shushu-056.19}{56.19}{按：舊本有圖，前題同，今删去。}{[Siku editors: The old edition had a diagram like the one for the preceding problem. We have now taken it out.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&&3&&\cr
\RodInt{720}&&&720&&\cr
\RodInt{2160}&&&2,160&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{240}&&&240&&\cr
\RodInt{2160}&&&2,160&&\cr
\RodInt{9}&&&9&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{234}&&&234&&\cr
\RodInt{240}&&&240&&\cr
\RodInt{6}&&&6&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{2600}&&&2,600&&\cr
\RodInt{234}&&&234&&\cr
\RodInt{6}&&&6&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{2600}&&&2,600&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{6}&&&6&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{288}&&&288&&\cr
\RodInt{6}&&&6&&\cr
}{150pt}{}}%
}{The rows are the root, the dividend, the linear coefficient and the corner coefficient.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9}&&&9&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{4}&&&4&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{32}&&&32&&\cr
\RodInt{9}&&&9&&\cr
\RodInt{283}&&&283&&\cr
\RodInt{720}&&&720&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1008}&&&1,008&&\cr
\RodInt{3}&&&3&&\cr
\RodInt{3024}&&&3,024&&\cr
\RodInt{9}&&&9&&\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 3: the calculation gives 288]}}
\Unit{shushu-056.20}{56.20}{草曰：以圓率三因内徑七十二丈，得二千一百六十尺，為内周。以圓邉九尺約内周，得二百四十，為内周人數。乃以圓束差六為從隅。次置内周二百四十人，減隅，餘二百三十四，為從方。列兵二千六百為寔，開平方。歩法：從方進一位，隅法超一位；今方隅皆不可超進，乃于寔約啇，置九重。以啇生隅六，得五十四，増入從方内，共得二百八十八。乃命上啇九重，除寔訖，寔餘八人，為餘兵。副置九重，減一，餘八，以四因之{\zhsmall 按：九重八間，徑両端應二因之；間倍于立歩，又應二因之；今合為四因。}，得三十二；又乗圖邉九尺，得二百八十八尺；併内徑七百二十尺，得一千八尺，為通徑。又以圓率三因通徑，得三千二十四尺，為外周。次以圓邉九尺為法，除外周尺數，得三百三十六人，為外周人數。合問。}{Working: Multiply the inner diameter, 72 zhang, by the circle rate, 3, to get 2,160 chi for the inner circumference. Divide the inner circumference by the 9 chi along the ring to get 240 men on the inner circumference. Now take the circular-bundle difference, 6, as the appended corner coefficient. Next set out the 240 men on the inner circumference and subtract the corner coefficient, leaving 234 for the appended linear coefficient. Set out the 2,600 soldiers as the dividend and extract the square root. The rule for shifting is to advance the appended linear coefficient 1 place and, for the corner coefficient, to skip 1 place. Here the linear coefficient cannot advance and the corner coefficient cannot skip, so estimate the quotient from the dividend and set out 9 rings. Multiply the corner coefficient, 6, by the quotient to get 54 and add it into the appended linear coefficient to get 288 in all. Now use the quotient above, 9 rings, to subtract from the dividend. This leaves 8 men in the dividend, as surplus men. Set out the 9 rings on the side, subtract 1, and multiply the remaining 8 by 4 [Siku editors: There are 9 rings and 8 intervals. For the 2 ends of the diameter one must multiply by 2. The interval is twice the space each man takes up, so one must multiply by 2 again. Together these make a multiplication by 4], which gives 32. Multiply again by the 9 chi along the edge of the diagram {\zhsmall [this edition: \mbox{圓,} round]} to get 288 chi. Add the inner diameter, 720 chi, to get 1,008 chi for the full diameter. Multiply the full diameter by the circle rate, 3, to get 3,024 chi for the outer circumference. Next take the 9 chi along the ring as divisor and divide the number of chi in the outer circumference to get 336 men on the outer circumference. This agrees with the question.}
\Unit{shushu-056.21}{56.21}{按：圓束環積有内周求重數法：置積為寔，圓束差半之為從隅，又以半差減内周，餘為從方，開平方，得重數。此圓束環積每層為倍差，故即以圓束差為從隅，減内周為從方也。又按：周三徑一，正與六邉形相合，故人數、尺俱無竒零也。}{[Siku editors: The method for finding the number of rings from the ring accumulation and inner perimeter of a circular bundle is this. Set out the accumulation as the dividend, halve the circular-bundle difference as the appended corner coefficient, and also subtract half the difference from the inner perimeter, with the remainder as the appended linear coefficient. Extract the square root to get the number of rings. In the ring accumulation of this circular bundle, each layer has double the difference, so you directly take the circular-bundle difference as the appended corner coefficient and subtract it from the inner perimeter as the appended linear coefficient. Further note: Circumference 3, diameter 1 agrees exactly with a hexagon, so neither the number of men nor the chi have any fractional remainders.]}
\UnitEnd{shushu-056.22}{56.22}{數學九章卷八上}{Mathematical Treatise in Nine Sections, Volume 8, Part 1}
\Chapter{17}{卷八下}{Volume 8, Part 2. Military Affairs (\emph{junlü})}{Volume 8, Part 2. Military Affairs (junlü)}{Volume 8, Part 2. Military Affairs (\emph{junlü})}
\Unit{shushu-057.1}{57.1}{欽定四庫全書。數學九章卷八下。宋·秦九韶撰。}{Imperially Commissioned Complete Library of the Four Treasuries. Mathematical Treatise in Nine Sections, Volume 8, Part 2. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-057.2}{57.2}{軍旅}{Military Affairs}
\Problem{68}{Work Quotas for Arms}
\UnitHead{shushu-057.3}{57.3}{軍器功程}{Work Quotas for Arms}
\Unit{shushu-057.4}{57.4}{問：今欲造弓、刀各一萬副，箭一百萬隻。據工程：七人九日造弓八張，八人六日造刀五副，三人二日造箭一百五十隻。作院見管弓作二百人，刀作五百四十人，箭作二百七十六人。欲知畢日㡬何？答曰：造弓一萬張，三百九十三日四分日之三；造刀一萬副，一百七十七日九分日之七；造箭一百萬隻，一百四十四日二百七分日之一百八十二。{\zhsmall 按：六十九分之六十四，訛二百七分之一百八十二。}}{Question: We now wish to make 10,000 sets of bows, 10,000 sets of sabers, and 1,000,000 arrows. Under the work quotas, 7 workers make 8 bows in 9 days, 8 workers make 5 sets of sabers in 6 days, and 3 workers make 150 arrows in 2 days. The workshop now has 200 workers making bows, 540 making sabers, and 276 making arrows. One wishes to know how many days it will take to finish. Answer: To make 10,000 bows, \(393\tfrac{3}{4}\) days; to make 10,000 sets of sabers, \(177\tfrac{7}{9}\) days; to make 1,000,000 arrows, \(144\tfrac{182}{207}\) days. [Siku editors: \(\tfrac{64}{69}\) is misprinted as \(\tfrac{182}{207}\).]}
\Unit{shushu-057.5}{57.5}{術曰：以粟米求之，互換入之。置各功程原人率於右行，置原日數於中行，置欲求數為左行，以三行對之，為各實，列右行。置原物數於中行，置見𬋩人為左行，以左行乘中行，各為法。以對除右行，各得日數。}{Method: Seek it by Millet and Hulled Grain, entering it by mutual exchange. Set out the original rates for the numbers of workers in each work quota in the right column, the original numbers of days in the middle column, and the numbers wanted in the left column. Use the matching entries of the 3 columns to form the dividends and set them out in the right column. Set out the original numbers of articles in the middle column and the numbers of workers now on hand in the left column. Multiply the middle column by the left column, entry by entry, for the divisors. Divide the right column by the corresponding divisors to get the number of days for each.}
\Unit{shushu-057.6}{57.6}{草曰：置原造弓七人、造刀八人、造箭三人於右行；次置造弓九日、造刀六日、造箭二日，列中行；又置於造弓一萬、欲造刀一萬、欲造箭一百萬，列左行；以三行對乗。}{Working: Set out the original 7 workers for making bows, 8 for making sabers, and 3 for making arrows in the right column. Next set out the 9 days for making bows, 6 days for making sabers, and 2 days for making arrows in the middle column. Then set out in the left column the 10,000 bows to be made, the 10,000 sabers one wishes to make, and the 1,000,000 arrows one wishes to make. Multiply the matching entries of the 3 columns.}
\Board{}{\BoardFit{\FrameTwo{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{10,000&&\kern4pt\BoardEn{bows, bows in the quota}&9&&\kern4pt\BoardEn{days, bows in the quota}&7&&\kern4pt\BoardEn{men, bows in the quota}\cr
10,000&&\kern4pt\BoardEn{sets, sabers to be made}&6&&\kern4pt\BoardEn{days, sabers in the quota}&8&&\kern4pt\BoardEn{men, sabers in the quota}\cr
1,000,000&&\kern4pt\BoardEn{arrows, arrows to be made}&2&&\kern4pt\BoardEn{days, arrows in the quota}&3&&\kern4pt\BoardEn{men, arrows in the quota}\cr
\multispan3\BoardStrut\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{middle column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10000}&&\kern4pt\BoardZh{張\ 原造弓}&\RodInt{9}&&\kern4pt\BoardZh{日\ 原造弓}&\RodInt{7}&&\kern4pt\BoardZh{人\ 原造弓}\cr
\RodInt{10000}&&\kern4pt\BoardZh{副\ 欲造刀}&\RodInt{6}&&\kern4pt\BoardZh{日\ 原造刀}&\RodInt{8}&&\kern4pt\BoardZh{人\ 原造刀}\cr
\RodInt{1000000}&&\kern4pt\BoardZh{隻\ 欲造箭}&\RodInt{2}&&\kern4pt\BoardZh{日\ 原造箭}&\RodInt{3}&&\kern4pt\BoardZh{人\ 原造箭}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{中行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil\cr
}{190pt}{}}%
}{{[this edition: row 1, left number: 原造弓 is a slip for 欲造弓]}}
\UnitCont{上得六十三萬，中得四十八萬，下得六百萬，各為寔。}{This gives 630,000 at the top, 480,000 in the middle, and 6,000,000 at the bottom, each a dividend.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{630000}&&\kern4pt\BoardZh{日\ 弓寔}&630,000&&\kern4pt\BoardEn{days, dividend for the bows}\cr
\RodInt{480000}&&\kern4pt\BoardZh{日\ 刀寔}&480,000&&\kern4pt\BoardEn{days, dividend for the sabers}\cr
\RodInt{6000000}&&\kern4pt\BoardZh{日\ 箭寔}&6,000,000&&\kern4pt\BoardEn{days, dividend for the arrows}\cr
\multispan3\BoardStrut\hfil\BoardZh{寄右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{held in the right column}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-057.7}{57.7}{次列原造弓八張、刀五副、箭一百五十隻放中；又列見管弓作二百人、刀作五百四十人、箭作二百七十六人於左行。}{Next put the original 8 bows, 5 sets of sabers, and 150 arrows in the middle column. Then set out in the left column the workers now on hand: 200 for bows, 540 for sabers, and 276 for arrows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{200}&&\kern4pt\BoardZh{人\ 見造弓}&\RodInt{8}&&\kern4pt\BoardZh{張\ 原造弓}&200&&\kern4pt\BoardEn{men, now making bows}&8&&\kern4pt\BoardEn{bows, bows in the quota}\cr
\RodInt{540}&&\kern4pt\BoardZh{人\ 見造刀}&\RodInt{5}&&\kern4pt\BoardZh{副\ 原造刀}&540&&\kern4pt\BoardEn{men, now making sabers}&5&&\kern4pt\BoardEn{sets, sabers in the quota}\cr
\RodInt{276}&&\kern4pt\BoardZh{人\ 見造箭}&\RodInt{150}&&\kern4pt\BoardZh{隻\ 原造箭}&276&&\kern4pt\BoardEn{men, now making arrows}&150&&\kern4pt\BoardEn{arrows, arrows in the quota}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{中行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{middle column}\hfil\cr
}{190pt}{}}%
}{}
\Unit{shushu-057.8}{57.8}{以兩行對乗之，上得一千六百，中得二千七百，下得四萬一千四百，各為法。}{Multiply the matching entries of the 2 columns. This gives 1,600 at the top, 2,700 in the middle, and 41,400 at the bottom, each a divisor.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1600}&&\kern4pt\BoardZh{上}&1,600&&\kern4pt\BoardEn{top}\cr
\RodInt{2700}&&\kern4pt\BoardZh{中}&2,700&&\kern4pt\BoardEn{middle}\cr
\RodInt{41400}&&\kern4pt\BoardZh{下}&41,400&&\kern4pt\BoardEn{bottom}\cr
\multispan3\BoardStrut\hfil\BoardZh{各為法}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{each a divisor}\hfil\cr
}{150pt}{}}%
}{}
\Unit{shushu-057.9}{57.9}{先以上法一千六百除寄右行弓日實六十三萬日，得三百九十三日，為造弓一萬張日數。}{First divide the dividend for bow-making days, 630,000 days, held in the right column, by the top divisor, 1,600. This gives 393 days as the number of days to make 10,000 bows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{393}&&\kern4pt\BoardZh{造弓畢}&&&&393&&\kern4pt\BoardEn{bows finished}&&&\cr
\RodInt{1200}&&\kern4pt\BoardZh{不盡}&\RodInt{630000}&&\kern4pt\BoardZh{寔日}&1,200&&\kern4pt\BoardEn{remainder}&630,000&&\kern4pt\BoardEn{dividend in days}\cr
\RodInt{1600}&&\kern4pt\BoardZh{法}&\RodInt{1600}&&&1,600&&\kern4pt\BoardEn{divisor}&1,600&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-057.10}{57.10}{不盡一千二百，與法求等，得四百，俱約之，為四分日之三。}{The remainder is 1,200. Seek its common measure with the divisor. It is 400. Reduce both by it to get \(\tfrac{3}{4}\) of a day.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{393}&&\kern4pt\BoardZh{造弓日}&393&&\kern4pt\BoardEn{days for the bows}\cr
\RodInt{3}&&\kern4pt\BoardZh{子}&3&&\kern4pt\BoardEn{numerator}\cr
\RodInt{4}&&\kern4pt\BoardZh{母}&4&&\kern4pt\BoardEn{denominator}\cr
}{150pt}{}}%
}{}
\Unit{shushu-057.11}{57.11}{次以中得二千七百除寄右行刀日實四十八萬日，得一百七十七日，為造刀一萬副日數。}{Next divide the dividend for saber-making days, 480,000 days, held in the right column, by the middle result, 2,700. This gives 177 days as the number of days to make 10,000 sets of sabers.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{177}&&\kern4pt\BoardZh{造刀畢}&&&&177&&\kern4pt\BoardEn{sabers finished}&&&\cr
\RodInt{2100}&&\kern4pt\BoardZh{不盡}&\RodInt{480000}&&\kern4pt\BoardZh{刀日寔}&2,100&&\kern4pt\BoardEn{remainder}&480,000&&\kern4pt\BoardEn{dividend for the saber-making days}\cr
\RodInt{2700}&&\kern4pt\BoardZh{法}&\RodInt{2700}&&&2,700&&\kern4pt\BoardEn{divisor}&2,700&&\cr
}{190pt}{}}%
}{}
\Unit{shushu-057.12}{57.12}{不盡二千一百，與法求等，得三百，俱約之，為九分日之七。}{The remainder is 2,100. Seek its common measure with the divisor, which gives 300. Reduce both by it to get \(\tfrac{7}{9}\) of a day.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{177}&&\kern4pt\BoardZh{造刀}&177&&\kern4pt\BoardEn{sabers}\cr
\RodInt{7}&&\kern4pt\BoardZh{子}&7&&\kern4pt\BoardEn{numerator}\cr
\RodInt{9}&&\kern4pt\BoardZh{母}&9&&\kern4pt\BoardEn{denominator}\cr
}{150pt}{}}%
}{}
\Unit{shushu-057.13}{57.13}{次以下法四萬□□百除寄右行箭日實六百萬日，得一百四十四日，為造箭一百萬隻日數。}{Next divide the dividend for arrow-making days, 6,000,000 days, held in the right column, by the bottom divisor, 40,000 and □□ hundred {\zhsmall [this edition: 41{,}400]}. This gives 144 days as the number of days to make 1,000,000 arrows.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&&&&&&&&&\cr
\RodInt{6000000}&&\kern4pt\BoardZh{箭日寔}&&&&6,000,000&&\kern4pt\BoardEn{dividend for the arrow-making days}&&&\cr
\RodInt{41400}&&\kern4pt\BoardZh{法}&&&&41,400&&\kern4pt\BoardEn{divisor}&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{144}&&\kern4pt\BoardZh{商}&144&&\kern4pt\BoardEn{quotient}\cr
\RodInt{36400}&&\kern4pt\BoardZh{日\ 不盡}&36,400&&\kern4pt\BoardEn{days, remainder}\cr
\RodInt{41400}&&&41,400&&\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 2: the calculation gives 38,400]}}
\Unit{shushu-057.14}{57.14}{不盡三萬六千四百日，與法四萬一千四百求等，得二百，俱以約之，得二百七分日之一百八十二，為造箭日分。合問。{\zhsmall 按：不盡數三萬八千四百，誤為三萬六千四百；分母六十九，訛二百零七；分子六十四，訛一百八十二。}}{The remainder is 36,400 days. Seek its common measure with the divisor, 41,400. This gives 200. Reduce both by it to get \(\tfrac{182}{207}\) of a day, the fraction of a day for making the arrows. This agrees with the question. [Siku editors: The remainder, 38,400, is given in error as 36,400; the denominator, 69, is misprinted as 207, and the numerator, 64, as 182.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{144}&&\kern4pt\BoardZh{造箭日}&144&&\kern4pt\BoardEn{days for the arrows}\cr
\RodInt{182}&&\kern4pt\BoardZh{子}&182&&\kern4pt\BoardEn{numerator}\cr
\RodInt{207}&&\kern4pt\BoardZh{母}&207&&\kern4pt\BoardEn{denominator}\cr
}{150pt}{}}%
}{}
\Problem{69}{Reckoning the Materials for Army Clothing}
\UnitHead{shushu-057.15}{57.15}{計造軍衣}{Reckoning the Materials for Army Clothing}
\Unit{shushu-057.16}{57.16}{問：庫有布、綿、絮三色，計料欲製軍衣。其布，六人八疋，少一百六十疋；七人九疋，剰五百六十疋。其綿，八人一百五兩，剰一萬六千五百兩；九人一百七十兩，剰一萬四千四百兩。其絮，四人一十三斤，少六千八百四斤；五人一十四斤，適足。欲知軍士及布、綿、絮各幾何？答曰：兵士一萬五千一百二十人，布二萬疋，綿三十萬兩，絮四萬二十三百二十六斤。}{Question: The storehouse has 3 kinds of material, cloth, silk floss, and wadding. One wishes to reckon the materials for making army clothing. For the cloth, at 8 pi for 6 men there is a shortage of 160 pi; at 9 pi for 7 men there are 560 pi to spare. For the silk floss, at 105 liang {\zhsmall [this edition: 150, as in the working and on the board]} for 8 men there are 16,500 liang to spare; at 170 liang for 9 men there are 14,400 liang to spare. For the wadding, at 13 jin for 4 men there is a shortage of 6,804 jin; at 14 jin for 5 men there is exactly enough. One wishes to know how many soldiers there are and how much cloth, silk floss, and wadding there is. Answer: 15,120 soldiers, 20,000 pi of cloth, 300,000 liang of silk floss, and 42,326 jin {\zhsmall [this edition: 42{,}336]} of wadding.}
\Unit{shushu-057.17}{57.17}{術曰：以盈拙求之。置人數於左右之中，置所給物各於其上，置盈拙各於其下，令維乘之。先以人數互數乘其所給率，相減，餘為法。次以人數相乘為寄。後以盈拙互乘其上未減者，是謂未乘。騐其下係一盈一拙，以上下皆併之為物，其上併之實，其下併之乘寄為兵寔，如法而一，各得。騐其係兩盈或兩拙者，以上下皆相減之，其上減之餘為物寔，其下減之餘乘寄為兵寔，二寔皆如法而一，各得。騐其或一盈一足或一拙一足者，其適足乃以空互乘其上未減者，去之，只以所用盈拙數互乘其上為物寔，以盈或拙一數乘寄為兵寔，皆如法而一，各得。}{Method: Seek it by too much and not enough. Set out the numbers of men in the middle on the left and right, set out the goods given above each, and set out the excess and shortfall below each, and have them cross-multiply. First cross-multiply by numbers the numbers of men with their given rates and subtract them. The remainder is the divisor. Next multiply the numbers of men together as the held quantity. Then cross-multiply the excess and shortfall with the unsubtracted numbers above. This is called not-yet multiplying {\zhsmall [this edition: \mbox{維乘,} cross multiplication]}. Check if below there is one excess and one shortfall. Sum both top and bottom as goods: the sum of the top is the dividend, and the sum of the bottom multiplied by the held quantity is the soldier dividend. Divide by the divisor to get each. Check if there are two excesses or two shortfalls. Subtract both top and bottom: the remainder of the top subtraction is the goods dividend, and the remainder of the bottom subtraction multiplied by the held quantity is the soldier dividend. Divide both dividends by the divisor to get each. Check if there is either one excess and one exactly sufficient or one shortfall and one exactly sufficient. For the one that is exactly sufficient, cross-multiply the unsubtracted number above by zero and discard it. Only cross-multiply the excess or shortfall number used with the number above as the goods dividend, and multiply that single excess or shortfall number by the held quantity as the soldier dividend. Divide both by the divisor to get each.}
\Unit{shushu-057.18}{57.18}{求布草曰：置布於六人左中，八疋於左朏上，一百六十四疋於左下；置七人於右中，九疋於右上，盈百五六十於布下。先以左右之中六七互乘左右之上，訖，左上得五十五，右上得五十四，以相減之，餘二為法。次以左右中六七相乘，得四十二，為寄於中。次以左下虧一百六十乘右上未减五十四，得八十六百四十；又以右下盈五百六十乘左上未减五十六，得三萬一千三百六十。驗得左右之下係一盈一朏，當併之。以三萬一千三百六十併右上八千六百四十，得四萬，為布實。次以左下朏一百六十併左下盈五百六十，得七百二十，乗寄四十二，得三萬二百四十，為兵實。二實皆如法二而一，得二萬疋為布，得一萬五千一百二十為兵。}{Working for the cloth: For the cloth, set out 6 men at middle left, 8 pi at the top on the left above the shortfall, and 164 pi {\zhsmall [this edition: 160]} at bottom left. Set out 7 men at middle right, 9 pi at top right, and an excess of 150 or 160 {\zhsmall [this edition: 560]} below the cloth. First cross-multiply the entries at top left and right by the 6 and 7 in the middle on the left and right. This gives 55 {\zhsmall [this edition: 56]} at top left and 54 at top right. Take the difference, leaving 2 for the divisor. Next multiply the 6 and 7 at middle left and right to get 42 for the reserve in the middle. Now multiply the unsubtracted 54 at top right by the shortfall of 160 at bottom left to get 8,640. Multiply the unsubtracted 56 at top left by the excess of 560 at bottom right to get 31,360. The entries at bottom left and right prove to be 1 excess and 1 shortfall, so they must be added. Add 31,360 to the 8,640 at top right to get 40,000 for the cloth dividend. Next add the shortfall of 160 at bottom left to the excess of 560 at bottom left {\zhsmall [this edition: right]} to get 720. Multiply by the reserve, 42, to get 30,240 for the dividend for the soldiers. Divide both dividends by the divisor, 2, to get 20,000 pi of cloth and 15,120 soldiers.}
\Unit{shushu-057.19}{57.19}{求布圖。}{Diagram for finding the cloth.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.7pt\hfil#&#\hfil&#\hfil\hskip0.7pt}{\RodInt{8}&&\kern4pt\BoardZh{疋\ 布}&\RodInt{9}&&\kern4pt\BoardZh{疋\ 布}&8&&\kern4pt\BoardEn{pi, cloth}&9&&\kern4pt\BoardEn{pi, cloth}\cr
\RodInt{6}&&\kern4pt\BoardZh{人}&\RodInt{7}&&\kern4pt\BoardZh{人}&6&&\kern4pt\BoardEn{men}&7&&\kern4pt\BoardEn{men}\cr
\RodInt{160}&&\kern4pt\BoardZh{朏}&\RodInt{560}&&\kern4pt\BoardZh{疋\ 盈}&160&&\kern4pt\BoardEn{deficit}&560&&\kern4pt\BoardEn{pi, excess}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}右中乘左上，左中乘右上。}\par Multiply the top left by the middle right, and the top right by the middle left.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{56}&&&\RodInt{54}&&&56&&&54&&\cr
\RodInt{6}&&\kern4pt\BoardZh{人}&\RodInt{7}&&\kern4pt\BoardZh{人}&6&&\kern4pt\BoardEn{men}&7&&\kern4pt\BoardEn{men}\cr
\RodInt{160}&&\kern4pt\BoardZh{朏}&\RodInt{560}&&\kern4pt\BoardZh{盈}&160&&\kern4pt\BoardEn{deficit}&560&&\kern4pt\BoardEn{excess}\cr
}{190pt}{{\color{black!70}上對減之。}\par Subtract one top from the other.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{2}&&\kern4pt\BoardZh{法}&&&&&&&2&&\kern4pt\BoardEn{divisor}&&&\cr
\RodInt{56}&&\kern4pt\BoardZh{疋\ 未減}&&&&\RodInt{54}&&\kern4pt\BoardZh{疋\ 未減}&56&&\kern4pt\BoardEn{pi, not yet subtracted}&&&&54&&\kern4pt\BoardEn{pi, not yet subtracted}\cr
&&&\RodInt{42}&&\kern4pt\BoardZh{人}&&&&&&&42&&\kern4pt\BoardEn{men}&&&\cr
\RodInt{160}&&\kern4pt\BoardZh{朏}&&&&\RodInt{560}&&\kern4pt\BoardZh{盈}&160&&\kern4pt\BoardEn{deficit}&&&&560&&\kern4pt\BoardEn{excess}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&&&&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}右下乘左上，左下乘右上。}\par Multiply the top left by the bottom right, and the top right by the bottom left.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31360}&&&&&&\RodInt{8640}&&&31,360&&&&&&8,640&&\cr
&&&\RodInt{42}&&\kern4pt\BoardZh{人\ 寄}&&&&&&&42&&\kern4pt\BoardEn{men, reserve}&&&\cr
\RodInt{160}&&\kern4pt\BoardZh{朏}&&&&\RodInt{560}&&\kern4pt\BoardZh{盈}&160&&\kern4pt\BoardEn{deficit}&&&&560&&\kern4pt\BoardEn{excess}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&&&&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}兩行併之。}\par Add the two columns.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{40000}&&&40,000&&\cr
\RodInt{42}&&\kern4pt\BoardZh{人\ 寄}&42&&\kern4pt\BoardEn{men, reserve}\cr
\RodInt{720}&&&720&&\cr
}{150pt}{{\color{black!70}中乘下，得後中。}\par Multiply the bottom by the middle to get the next middle.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{40000}&&&40,000&&\cr
\RodInt{3024}&&\kern4pt\BoardZh{兵}&3,024&&\kern4pt\BoardEn{soldiers}\cr
\RodInt{2}&&\kern4pt\BoardZh{法}&2&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}下除上及中。}\par Divide the top and the middle by the bottom.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&\kern4pt\BoardZh{疋}&20,000&&\kern4pt\BoardEn{pi}\cr
\RodInt{15120}&&\kern4pt\BoardZh{人\ 兵}&15,120&&\kern4pt\BoardEn{men, soldiers}\cr
\RodInt{0}&&&0&&\cr
}{150pt}{{\color{black!70}荅數。}\par The answer.}}%
}{}
\Unit{shushu-057.20}{57.20}{求綿草曰：置八人於左中，綿一百五十兩於左上，餘一萬六千五百兩於左下；次置九人於右中，一百七十兩於右上，餘一萬四千四百兩於右下。以左右中八九五乘各上，訖，左上得一千三百五十，右上得一千三百六十，相減，餘一十為法。次以中八九相乘，得七萬二，為寄於中。次以左下一萬六千五百乘右上一千三百六萬，得二千二百四十四萬；却以右下一萬四千四百乘左上一千三百五十，得一千九百四十四萬。驗其下係兩盈，當相減之。其右上餘三百萬為綿實；其左右之下亦相減之，餘二千一百，乘寄七十二，得二十五萬一千二百，為兵實。二實皆如法一十而一，綿得三十萬兩，兵得一萬五千一百二十人。}{Working for the silk floss: Set out 8 men at middle left, 150 liang of silk floss at top left, and the surplus of 16,500 liang at bottom left. Next set out 9 men at middle right, 170 liang at top right, and the surplus of 14,400 liang at bottom right. Use the 8 and 9 in the middle on the left and right to multiply each entry above by 5 {\zhsmall [this edition: \mbox{互,} crosswise]}. This gives 1,350 at top left and 1,360 at top right. Take the difference, leaving 10 for the divisor. Next multiply the 8 and 9 in the middle to get 70,002 {\zhsmall [this edition: 72]} for the reserve in the middle. Multiply the 13,060,000 {\zhsmall [this edition: 1,360]} at top right by the 16,500 at bottom left to get 22,440,000. Then multiply the 1,350 at top left by the 14,400 at bottom right to get 19,440,000. The entries below prove to be 2 excesses, so take their difference. At top right 3,000,000 remains for the silk floss dividend. Take the difference between the entries at bottom left and right as well, leaving 2,100. Multiply by the reserve, 72, to get 251,200 {\zhsmall [this edition: 151{,}200]} for the dividend for the soldiers. Divide both dividends by the divisor, 10. This gives 300,000 liang of silk floss and 15,120 soldiers.}
\Unit{shushu-057.21}{57.21}{求綿圖。}{Diagram for finding the silk floss.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{150}&&\kern4pt\BoardZh{兩\ 綿}&\RodInt{170}&&\kern4pt\BoardZh{兩\ 綿}&150&&\kern4pt\BoardEn{liang, silk floss}&170&&\kern4pt\BoardEn{liang, silk floss}\cr
\RodInt{8}&&\kern4pt\BoardZh{人}&\RodInt{9}&&\kern4pt\BoardZh{人}&8&&\kern4pt\BoardEn{men}&9&&\kern4pt\BoardEn{men}\cr
\RodInt{16500}&&\kern4pt\BoardZh{餘綿}&\RodInt{14400}&&\kern4pt\BoardZh{兩\ 餘綿}&16,500&&\kern4pt\BoardEn{floss left over}&14,400&&\kern4pt\BoardEn{liang, floss left over}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}右中乘左上，左中乘右上。}\par Multiply the top left by the middle right, and the top right by the middle left.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1350}&&\kern4pt\BoardZh{兩}&\RodInt{136}&&\kern4pt\BoardZh{兩}&1,350&&\kern4pt\BoardEn{liang}&136&&\kern4pt\BoardEn{liang}\cr
\RodInt{8}&&\kern4pt\BoardZh{人}&\RodInt{8}&&\kern4pt\BoardZh{人}&8&&\kern4pt\BoardEn{men}&8&&\kern4pt\BoardEn{men}\cr
\RodInt{16500}&&\kern4pt\BoardZh{兩\ 餘}&\RodInt{14400}&&\kern4pt\BoardZh{兩\ 餘}&16,500&&\kern4pt\BoardEn{liang, left over}&14,400&&\kern4pt\BoardEn{liang, left over}\cr
}{190pt}{{\color{black!70}上對減，中對乘。}\par Subtract one top from the other, and multiply the middles together.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\RodInt{10}&&\kern4pt\BoardZh{兩\ 法}&&&&&&&10&&\kern4pt\BoardEn{liang, divisor}&&&\cr
\RodInt{350}&&\kern4pt\BoardZh{兩\ 未減}&&&&\RodInt{1360}&&\kern4pt\BoardZh{兩\ 未減}&350&&\kern4pt\BoardEn{liang, not yet subtracted}&&&&1,360&&\kern4pt\BoardEn{liang, not yet subtracted}\cr
&&&\RodInt{72}&&\kern4pt\BoardZh{人\ 寄}&&&&&&&72&&\kern4pt\BoardEn{men, reserve}&&&\cr
\RodInt{16500}&&\kern4pt\BoardZh{兩\ 餘}&&&&\RodInt{14400}&&\kern4pt\BoardZh{兩\ 餘}&16,500&&\kern4pt\BoardEn{liang, left over}&&&&14,400&&\kern4pt\BoardEn{liang, left over}\cr
}{190pt}{{\color{black!70}右下乘左上，左下乘右上。}\par Multiply the top left by the bottom right, and the top right by the bottom left.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19440000}&&\kern4pt\BoardZh{兩}&&&&\RodInt{22440000}&&\kern4pt\BoardZh{兩}&19,440,000&&\kern4pt\BoardEn{liang}&&&&22,440,000&&\kern4pt\BoardEn{liang}\cr
&&&\RodInt{72}&&\kern4pt\BoardZh{人\ 寄}&&&&&&&72&&\kern4pt\BoardEn{men, reserve}&&&\cr
\RodInt{16500}&&\kern4pt\BoardZh{兩\ 餘}&&&&\RodInt{14400}&&\kern4pt\BoardZh{兩\ 餘}&16,500&&\kern4pt\BoardEn{liang, left over}&&&&14,400&&\kern4pt\BoardEn{liang, left over}\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&&&&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}上下對減。}\par Subtract top from top and bottom from bottom.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3000000}&&\kern4pt\BoardZh{兩\ 綿實}&3,000,000&&\kern4pt\BoardEn{liang, dividend for the floss}\cr
\RodInt{72}&&\kern4pt\BoardZh{人\ 寄}&72&&\kern4pt\BoardEn{men, reserve}\cr
\RodInt{2100}&&\kern4pt\BoardZh{兩\ 餘}&2,100&&\kern4pt\BoardEn{liang, left over}\cr
}{150pt}{{\color{black!70}下乘中，為後中。}\par Multiply the middle by the bottom for the next middle.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3000000}&&\kern4pt\BoardZh{兩\ 綿實}&3,000,000&&\kern4pt\BoardEn{liang, dividend for the floss}\cr
\RodInt{151200}&&\kern4pt\BoardZh{人\ 兵實}&151,200&&\kern4pt\BoardEn{men, dividend for the soldiers}\cr
\RodInt{10}&&\kern4pt\BoardZh{法}&10&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}下除上中。}\par Divide the top and the middle by the bottom.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{300000}&&&300,000&&\cr
\RodInt{15120}&&\kern4pt\BoardZh{人\ 兵}&15,120&&\kern4pt\BoardEn{men, soldiers}\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 2, right number: the calculation gives 9; frame 3, row 2, left number: 1,350]}}
\Unit{shushu-057.22}{57.22}{求絮草曰：置四人於左中，一十三觔於左上，少六千八百四觔於左下；又置五人於右中，一十四觔於右上，適足為空於右下。以左右之中四五互乘其上，訖，左上得六十五，右上得五□六，利減，餘九為法。以中四五相乘，得二十，為寄於中。先以左下六千八百四互乘右上五十六，得三十八萬一千四百二十；却以右適足之空乘左上六十五，亦為空，乃去之。只以右上三十八萬一千二十四觔為絮實；只以左下六千八百四乘寄二千人，得一十三萬六千八十，為兵實。二實皆如法九而一，具絮得四萬二千三百三十六觔，其兵得一萬五千一百二十人。合問。}{Working for the wadding: Set out 4 men at middle left, 13 jin at top left, and the shortage of 6,804 jin at bottom left. Also set out 5 men at middle right and 14 jin at top right. It is exactly enough, so leave a blank at bottom right. Cross-multiply the entries above by the 4 and 5 in the middle on the left and right. This gives 65 at top left and 5□6 {\zhsmall [this edition: 56]} at top right. Subtract one from the other, leaving 9 for the divisor. Multiply the 4 and 5 in the middle to get 20 for the reserve in the middle. First cross-multiply the 56 at top right by the 6,804 at bottom left to get 381,420 {\zhsmall [this edition: 381{,}024]}. Then multiply the 65 at top left by the blank for the exact fit on the right. This too is blank, so remove it. Take only the 381,024 jin at top right as the wadding dividend. Multiply only the 6,804 at bottom left by the reserve of 2,000 men {\zhsmall [this edition: 20]} to get 136,080 for the dividend for the soldiers. Divide both dividends by the divisor, 9. This gives 42,336 jin of wadding and 15,120 soldiers. This agrees with the question.}
\Unit{shushu-057.23}{57.23}{求絮圖。}{Diagram for finding the wadding.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.9pt\hfil#&#\hfil&#\hfil\hskip0.9pt}{\RodInt{13}&&\kern4pt\BoardZh{絮}&\RodInt{14}&&\kern4pt\BoardZh{絮}&13&&\kern4pt\BoardEn{wadding}&14&&\kern4pt\BoardEn{wadding}\cr
\RodInt{4}&&\kern4pt\BoardZh{人}&\RodInt{5}&&\kern4pt\BoardZh{人}&4&&\kern4pt\BoardEn{men}&5&&\kern4pt\BoardEn{men}\cr
\RodInt{6304}&&\kern4pt\BoardZh{少}&\RodInt{0}&&\kern4pt\BoardZh{適足}&6,304&&\kern4pt\BoardEn{short}&0&&\kern4pt\BoardEn{exact}\cr
&&&\multispan3\kern14pt\hfil\BoardZh{空}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{empty}\hfil\cr
\multispan3\BoardStrut\hfil\BoardZh{左行}\hfil&\multispan3\kern14pt\hfil\BoardZh{右行}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{left column}\hfil&\multispan3\kern14pt\hfil\BoardEn{right column}\hfil\cr
}{190pt}{{\color{black!70}右中乘左上，左中乘右上。}\par Multiply the top left by the middle right, and the top right by the middle left.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{65}&&\kern4pt\BoardZh{上}&\RodInt{56}&&&65&&\kern4pt\BoardEn{top}&56&&\cr
\RodInt{4}&&\kern4pt\BoardZh{人\ 中}&\RodInt{5}&&\kern4pt\BoardZh{人}&4&&\kern4pt\BoardEn{men, middle}&5&&\kern4pt\BoardEn{men}\cr
\RodInt{6804}&&\kern4pt\BoardZh{少}&\RodInt{0}&&\kern4pt\BoardZh{空}&6,804&&\kern4pt\BoardEn{short}&0&&\kern4pt\BoardEn{empty}\cr
\multispan3\BoardStrut\hfil\BoardZh{下}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{bottom}\hfil&&&\cr
}{190pt}{{\color{black!70}上對減，中對乘。}\par Subtract one top from the other, and multiply the middles together.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip20.9pt\hfil#&#\hfil&#\hfil\hskip20.9pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip14.6pt\hfil#&#\hfil&#\hfil\hskip14.6pt}{&&&\RodInt{9}&&\kern4pt\BoardZh{法}&&&&&&&9&&\kern4pt\BoardEn{divisor}&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{未減}\hfil&&&&\multispan3\kern14pt\hfil\BoardZh{未減}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{not yet subtracted}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{not yet subtracted}\hfil\cr
&&&\RodInt{20}&&\kern4pt\BoardZh{人\ 寄}&&&&&&&20&&\kern4pt\BoardEn{men, reserve}&&&\cr
\RodInt{6804}&&&&&&\RodInt{0}&&\kern4pt\BoardZh{定}&6,804&&&&&&0&&\kern4pt\BoardEn{definite}\cr
&&&&&&\multispan3\kern14pt\hfil\BoardZh{空}\hfil&&&&&&&\multispan3\kern14pt\hfil\BoardEn{empty}\hfil\cr
}{190pt}{{\color{black!70}左下乘右上，為後實；右下空乘左上，為無，乃去。}\par Multiply the top right by the bottom left for the next dividend. The bottom right is empty, and multiplied by the top left it gives nothing, so leave it out.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{331024}&&\kern4pt\BoardZh{絮實}&331,024&&\kern4pt\BoardEn{dividend for the wadding}\cr
\RodInt{20}&&\kern4pt\BoardZh{人\ 寄}&20&&\kern4pt\BoardEn{men, reserve}\cr
\RodInt{6804}&&\kern4pt\BoardZh{少}&6,804&&\kern4pt\BoardEn{short}\cr
}{150pt}{{\color{black!70}以下乘中，為後中。}\par Multiply the middle by the bottom for the next middle.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{281024}&&\kern4pt\BoardZh{人\ 絮實}&281,024&&\kern4pt\BoardEn{men, dividend for the wadding}\cr
\RodInt{136080}&&\kern4pt\BoardZh{人\ 兵實}&136,080&&\kern4pt\BoardEn{men, dividend for the soldiers}\cr
\RodInt{9}&&\kern4pt\BoardZh{法}&9&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}以下除上中。}\par Divide the top and the middle by the bottom.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{42336}&&\kern4pt\BoardZh{絮}&42,336&&\kern4pt\BoardEn{wadding}\cr
\RodInt{15120}&&\kern4pt\BoardZh{人\ 兵}&15,120&&\kern4pt\BoardEn{men, soldiers}\cr
}{150pt}{{\color{black!70}荅數。}\par The answer.}}%
}{{[this edition: frame 1, row 3, left number: the question has 6,804; frame 4, row 1: the calculation gives 381,024; frame 5, row 1: 381,024]}}
\Unit{shushu-057.24}{57.24}{已上布、綿、絮三項，求人兵數皆同。今仍於各圖立算求之，以合本術。}{For the three items above, cloth, silk floss, and wadding, finding the number of troops gives the same result in all three. Here we still set up the calculation in each diagram to find it, so as to match the original method.}
\Problem{70}{Reckoning the Army’s March in Advance}
\UnitHead{shushu-057.25}{57.25}{先計軍程}{Reckoning the Army's March in Advance}
\Unit{shushu-058.1}{58.1}{問：一軍三將，三十隊，隊七十五人。每將分左右傔，作九行，爬頭拽行，每日六十里。明日路狹，以軍拽行，至晚。欲知先宿程里數幾何？答曰：六里二百四十歩。}{Question: An army has 3 commands and 30 companies, with 75 men to a company. Each command divides off escorts to the left and right, making 9 files. They march with the heads of the stretched-out files abreast and cover 60 li each day. The next day the road is narrow, so the army marches strung out until evening. One wishes to know in advance how many li the march to the night's quarters will be. Answer: 6 li 240 bu.}
\Unit{shushu-058.2}{58.2}{術曰：以均輸求之。置行數為法，以單數一行乘日程為寔，寔如法兩一，得宿程里歩。}{Method: Seek it by Fair Transport. Set out the number of files as the divisor. Multiply the daily march by the single count, 1 file, for the dividend. Divide the dividend by the divisor to get the march to the night's quarters in li and bu.}
\Unit{shushu-058.3}{58.3}{草曰：置行數九為法，以單傔數一行用乘六十里為寔，寔如法而一，得六十，不盡六里。以里法三百六十歩通之，得二千一百六十歩，又為寔，仍如法九而一，得二百四十歩，為六里二百四十歩宿程。}{Working: Set out the number of files, 9, as the divisor. Use the count for a single escort, 1 file, to multiply 60 li for the dividend. Divide the dividend by the divisor. This gives 60 {\zhsmall [this edition: 6]}, with a remainder of 6 li. Convert the remainder by the li conversion factor, 360 bu, to get 2,160 bu. Take this as a new dividend and again divide by the divisor, 9, to get 240 bu, making 6 li 240 bu for the march to the night's quarters.}
\Unit{shushu-058.4}{58.4}{按：此草易見，舊有算式，今刪。}{[Siku editors: This working is easy to follow. The old edition had a layout of the reckoning, which we have now removed.]}
\Problem{71}{Equalizing the Labor of Transport (Apportion the levy equitably by commandery, county, and township)}
\UnitHead{shushu-058.5}{58.5}{移運均勞{\zhsmall 分郡縣郷科均}}{Equalizing the Labor of Transport (Apportion the levy equitably by commandery, county, and township)}
\Unit{shushu-058.6}{58.6}{問：今起夫移運縣餉於某郡交納，合起一萬二千夫。甲州有三縣：上縣力五十七萬三千二百五十九貫五百文，至輸所九百二十五里；中縣力五十萬四千九百八十三貫七百八十文，至輸所六百五十二里；下縣力四十九萬八千七百六十貫九百五十文，至輸所四百六十五里。乙軍倚郭一縣五郷：仁郷力一百二萬八千三百七十一貫九百八十文，至輸所七百六里；義鄉力一□□□□□□□□□□□六百文，至輸所七百九十五里；禮郷力一十萬八千四百六十三貫五十文，至輸所七百九十里；智鄉力八萬四千千二百三十六貫二百八十五文，至輸所七百十九里；信鄉力九千三百四十五貫一百六十六文，至輸所八百四里。欲知以物力多寡、道里逺近均運之，令費勞等，各合科夫幾何？答曰：甲州上縣差二千四百三十夫，中縣差三千三十七夫，下縣差四千二百六夫；乙軍郭縣仁鄉七百一十三夫，義鄉五百八十九夫，禮鄉五百三十八夫，智鄉四百四十一夫，信郷四十六夫。}{Question: Laborers are now to be raised to carry the counties' provisions for delivery at a certain commandery. 12,000 laborers are to be raised in all. Prefecture A has 3 counties: the upper county has an assessment weight of 573,259 guan 500 wen and is 925 li from the delivery site; the middle county has an assessment weight of 504,983 guan 780 wen and is 652 li from the delivery site; the lower county has an assessment weight of 498,760 guan 950 wen and is 465 li from the delivery site. Military prefecture B has 1 county at its walled seat, with 5 townships: township Ren has an assessment weight of 1,028,371 guan 980 wen {\zhsmall [this edition: 128{,}371]} and is 706 li from the delivery site; township Yi has an assessment weight of 1□□□□□□□□□□□600 wen {\zhsmall [this edition: 119{,}472 guan 600 wen]} and is 795 li from the delivery site; township Li has an assessment weight of 108,463 guan 50 wen and is 790 li from the delivery site; township Zhi has an assessment weight of 84,236 guan 285 wen and is 719 li {\zhsmall [this edition: 749]} from the delivery site; township Xin has an assessment weight of 9,345 guan 166 wen {\zhsmall [this edition: 160]} and is 804 li from the delivery site. One wishes to know how many laborers should be levied from each if the transport is apportioned by the size of the property assessments and the length of the journeys, so that the cost in labor is equal. Answer: In prefecture A the upper county assigns 2,430 laborers, the middle county assigns 3,037 laborers, and the lower county assigns 4,206 laborers. In the county at the seat of military prefecture B, township Ren assigns 713 laborers, township Yi 589, township Li 538, township Zhi 441, and township Xin 46.}
\Unit{shushu-058.7}{58.7}{術曰：以均輸求之。置各縣及鄉力，皆如里而一，不盡者約之，復通分内子互乘之，或就母遷退之，各得變力。可約約之，為定力。副併為法。以合起夫徧乘未併定力，各得為實。並如前法而一，各得夫。其餘分軰之。}{Method: Seek it by fair transport. Set out the assessment weight of each county and township and divide each by its li. Reduce any remainders, then convert into parts, add in the numerators, and cross-multiply them, or shift and move back according to the denominators, to get each converted assessment weight. Reduce where reducible to get the definite assessment weights. Set them out on the side and sum them as the divisor. Multiply each of the unsummed definite assessment weights throughout by the laborers to be levied, and each becomes a dividend. Divide all by the preceding divisor to get each share of laborers. Rank the fractional remainders.}
\Unit{shushu-058.8}{58.8}{草曰：置甲州三縣及乙軍五鄉物力、里數，作八行列之，具圖于後。}{Working: Set out the property assessments and distances in li for the 3 counties of prefecture A and the 5 townships of military prefecture B in 8 rows. The diagram below shows them all.}
\UnitTag{shushu-058.9}{58.9}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{上縣}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{upper county}\hfil\cr
\RodInt{573259500}&&\kern4pt\BoardZh{文}&573,259,500&&\kern4pt\BoardEn{wen}\cr
\RodInt{925}&&\kern4pt\BoardZh{里}&925&&\kern4pt\BoardEn{li}\cr
\RodInt{619740}&&\kern4pt\BoardZh{力}&619,740&&\kern4pt\BoardEn{assessment weight}\cr
\RodInt{0}&&&0&&\cr
\RodInt{57635820}&&&57,635,820&&\cr
\RodInt{11527164}&&\kern4pt\BoardZh{上}&11,527,164&&\kern4pt\BoardEn{top}\cr
\multispan3\BoardStrut\hfil\BoardZh{定力}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite assessment weight}\hfil\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{中縣}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{middle county}\hfil&&&\cr
\RodInt{504983780}&&\kern4pt\BoardZh{文}&&&&504,983,780&&\kern4pt\BoardEn{wen}&&&\cr
\RodInt{652}&&\kern4pt\BoardZh{里}&&&&652&&\kern4pt\BoardEn{li}&&&\cr
\RodInt{774515}&&&&&&774,515&&&&&\cr
&&&&&&&&&&&\cr
\RodInt{72029895}&&&&&&72,029,895&&&&&\cr
\RodInt{14405979}&&\kern4pt\BoardZh{中}&&&&14,405,979&&\kern4pt\BoardEn{middle}&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{定力}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite assessment weight}\hfil&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip23.7pt\hfil#&#\hfil&#\hfil\hskip23.7pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\multispan3\kern14pt\hfil\BoardZh{下縣}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{lower county}\hfil\cr
&&&\RodInt{498760950}&&\kern4pt\BoardZh{文}&&&&498,760,950&&\kern4pt\BoardEn{wen}\cr
&&&\RodInt{465}&&\kern4pt\BoardZh{里}&&&&465&&\kern4pt\BoardEn{li}\cr
&&&\RodInt{1072604}&&\kern4pt\BoardZh{力}&&&&1,072,604&&\kern4pt\BoardEn{assessment weight}\cr
\multispan3\BoardStrut\hfil\BoardZh{子}\hfil&\RodInt{6}&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{numerator}\hfil&6&&\cr
\multispan3\BoardStrut\hfil\BoardZh{母}\hfil&\RodInt{31}&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{denominator}\hfil&31&&\cr
&&&\RodInt{99752190}&&\kern4pt\BoardZh{下}&&&&99,752,190&&\kern4pt\BoardEn{bottom}\cr
&&&\RodInt{19950338}&&&&&&19,950,338&&\cr
&&&\multispan3\kern14pt\hfil\BoardZh{定力}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{definite assessment weight}\hfil\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{仁鄉}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{Ren township}\hfil&&&\cr
\RodInt{128371980}&&\kern4pt\BoardZh{文}&&&&128,371,980&&\kern4pt\BoardEn{wen}&&&\cr
\RodInt{706}&&\kern4pt\BoardZh{里}&&&&706&&\kern4pt\BoardEn{li}&&&\cr
\RodInt{181830}&&\kern4pt\BoardZh{力}&&&&181,830&&\kern4pt\BoardEn{assessment weight}&&&\cr
&&&&&&&&&&&\cr
\RodInt{16910190}&&\kern4pt\BoardZh{仁}&&&&16,910,190&&\kern4pt\BoardEn{Ren}&&&\cr
\RodInt{3382058}&&&&&&3,382,058&&&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{定力}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite assessment weight}\hfil&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{義鄉}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{Yi township}\hfil\cr
\RodInt{119472600}&&\kern4pt\BoardZh{文}&119,472,600&&\kern4pt\BoardEn{wen}\cr
\RodInt{795}&&\kern4pt\BoardZh{里}&795&&\kern4pt\BoardEn{li}\cr
\RodInt{15028}&&\kern4pt\BoardZh{力}&15,028&&\kern4pt\BoardEn{assessment weight}\cr
\RodInt{0}&&&0&&\cr
\RodInt{13476040}&&\kern4pt\BoardZh{義}&13,476,040&&\kern4pt\BoardEn{Yi}\cr
\RodInt{2795208}&&&2,795,208&&\cr
\multispan3\BoardStrut\hfil\BoardZh{定力}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite assessment weight}\hfil\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{禮鄉}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{Li township}\hfil\cr
\RodInt{108463040}&&\kern4pt\BoardZh{文}&108,463,040&&\kern4pt\BoardEn{wen}\cr
\RodInt{740}&&\kern4pt\BoardZh{里}&740&&\kern4pt\BoardEn{li}\cr
\RodInt{137294}&&\kern4pt\BoardZh{力}&137,294&&\kern4pt\BoardEn{assessment weight}\cr
\RodInt{0}&&&0&&\cr
\RodInt{12768435}&&\kern4pt\BoardZh{禮}&12,768,435&&\kern4pt\BoardEn{Li}\cr
\RodInt{2553687}&&&2,553,687&&\cr
\multispan3\BoardStrut\hfil\BoardZh{定力}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite assessment weight}\hfil\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{智鄉}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{Zhi township}\hfil&&&\cr
\RodInt{84236285}&&\kern4pt\BoardZh{文}&&&&84,236,285&&\kern4pt\BoardEn{wen}&&&\cr
\RodInt{749}&&\kern4pt\BoardZh{里}&&&&749&&\kern4pt\BoardEn{li}&&&\cr
\RodInt{112465}&&\kern4pt\BoardZh{力}&&&&112,465&&\kern4pt\BoardEn{assessment weight}&&&\cr
&&&&&&&&&&&\cr
\RodInt{10459245}&&\kern4pt\BoardZh{智}&&&&10,459,245&&\kern4pt\BoardEn{Zhi}&&&\cr
\RodInt{2091849}&&&&&&2,091,849&&&&&\cr
\multispan3\BoardStrut\hfil\BoardZh{定力}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{definite assessment weight}\hfil&&&\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip23.7pt\hfil#&#\hfil&#\hfil\hskip23.7pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&\multispan3\kern14pt\hfil\BoardZh{信鄉}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{Xin township}\hfil\cr
&&&\RodInt{9345160}&&\kern4pt\BoardZh{文}&&&&9,345,160&&\kern4pt\BoardEn{wen}\cr
&&&\RodInt{804}&&\kern4pt\BoardZh{里}&&&&804&&\kern4pt\BoardEn{li}\cr
&&&\RodInt{11623}&&\kern4pt\BoardZh{力}&&&&11,623&&\kern4pt\BoardEn{assessment weight}\cr
\multispan3\BoardStrut\hfil\BoardZh{子}\hfil&\RodInt{1}&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{numerator}\hfil&1&&\cr
\multispan3\BoardStrut\hfil\BoardZh{母}\hfil&&&&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{denominator}\hfil&&&\cr
&&&\RodInt{1080970}&&\kern4pt\BoardZh{信}&&&&1,080,970&&\kern4pt\BoardEn{Xin}\cr
&&&\RodInt{216194}&&&&&&216,194&&\cr
&&&\multispan3\kern14pt\hfil\BoardZh{定力}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{definite assessment weight}\hfil\cr
}{190pt}{}}%
}{From the top: the property assessment, the distance, the assessment divided by the distance with its remainder, the same times 93, and the definite assessment weight, a fifth of that. {[this edition: frame 3, row 8: the calculation gives 19,950,438; frame 4, row 7: 3,382,038; frame 5, row 6: 13,976,040; frame 6, row 2: the text has 108,463,050; frame 6, row 3: 790; frame 6, row 4: 137,295]}}
\Unit{shushu-058.10}{58.10}{置上縣力五十七萬三千二百五十九貫五百文，如九百二十五里而一，得力六十一萬九千七百四十。置中縣五十萬四千九百八十三貫七百八十文，如六百五十二里而一，得力七十七萬四千五百一十五。置下縣四十九萬八千七百六十貫九百五十，如四百六十五里而一，得力一百七萬二千六百四，不盡九十文，與法求等，得十五，約之，得三十一分之六。}{Set out the upper county's assessment weight of 573,259 guan 500 wen and divide by 925 li to get an assessment weight of 619,740. Set out the middle county's 504,983 guan 780 wen and divide by 652 li to get an assessment weight of 774,515. Set out the lower county's 498,760 guan 950 wen and divide by 465 li to get an assessment weight of 1,072,604, with a remainder of 90 wen. Seek its common measure with the divisor. This gives 15; reduce by it to get \(\tfrac{6}{31}\).}
\Unit{shushu-058.11}{58.11}{置仁郷一十二萬八千三百七十一貫九百八十，如七百里而一，得力一十八萬一千八百三十。置義鄉鄉一十一萬九千四百七十二貫六百文，如七百九十五里而一，得力一十五萬二百八十。置禮鄉一十萬八千四百六十三貫五十文，如七百九十而一，得力一十三萬七千二百九十五。置智鄉八萬四千二百三十六貫二百八十五文，如七百四十九里而一，得力一十一萬二千六百四十五。置信鄉九千三百四十五貫一百六十文，如八百四里而一，得力一萬一千二百六十三，不盡二百六十八文，與法求等，得二百六十八，約為三分之一。}{Set out 128,371 guan 980 wen for township Ren and divide by 700 li {\zhsmall [this edition: 706]} to get an assessment weight of 181,830. Set out 119,472 guan 600 wen for township Yi and divide by 795 li to get an assessment weight of 150,280. Set out 108,463 guan 50 wen for township Li and divide by 790 to get an assessment weight of 137,295. Set out 84,236 guan 285 wen for township Zhi and divide by 749 li to get an assessment weight of 112,645 {\zhsmall [this edition: 112{,}465, as on the board]}. Set out 9,345 guan 160 wen for township Xin and divide by 804 li to get an assessment weight of 11,263 {\zhsmall [this edition: 11{,}623, as on the board]}, with a remainder of 268 wen. Seek its common measure with the divisor. This gives 268; reduce by it to get \(\tfrac{1}{3}\).}
\Unit{shushu-058.12}{58.12}{其下縣、信鄉二處帶母子者，各以母互徧乘八處所得，畢，二處各内本子。上得五千七百六十三萬五千八百二十，中得七千二百二萬九千八百九十五，下得九千九百七十五萬二千一百九十，仁得一千六百九十一萬一百九十，義得一千三百九十七萬六千四十，禮得一千二百七十六萬八千四百三十五，智得一千四十五萬九千二百四十五，信得一百八萬九百七十。已上為三郷五縣變力率。}{The lower county and township Xin are the 2 places that have denominators and numerators. Cross-multiply the results for all 8 places by each of these denominators. When that is done, add in the corresponding numerator at each of the 2 places. The upper county gives 57,635,820; the middle county 72,029,895; the lower county 99,752,190; Ren 16,910,190; Yi 13,976,040; Li 12,768,435; Zhi 10,459,245; and Xin 1,080,970. These are the adjusted assessment weight rates for the 3 townships and 5 counties {\zhsmall [this edition: 3 counties and 5 townships]}.}
\Unit{shushu-058.13}{58.13}{可約者，復求等約之，求得五，故俱以五約之。上得一千一百五十二萬七千一百六十四，中得一千一百四十萬五千九百七十九，下得一千九百九十五萬四百三十八，仁得三十八萬二千五十八{\zhsmall 按：三十八訛五十八。}，義得二百七十九萬五千二百八，禮得二百五十五萬三千六百七十八，智得二百九萬一千八百四十九，信得二十一萬六千一百九十四。已上並為定力。}{If the numbers can be reduced, seek the common measure again and reduce them. The common measure is 5, so divide them all by 5. The upper county gives 11,527,164; the middle county 11,405,979 {\zhsmall [this edition: 14{,}405{,}979, as on the board]}; the lower county 19,950,438; Ren 382,058 {\zhsmall [this edition: 3{,}382{,}038]} [Siku editors: 38 is misprinted as 58]; Yi 2,795,208; Li 2,553,678 {\zhsmall [this edition: 2{,}553{,}687, as on the board]}; Zhi 2,091,849; and Xin 216,194. These are all definite assessment weights.}
\Unit{shushu-058.14}{58.14}{副併八處定力，得五千六百九十二萬二千五百七十七，為法{\zhsmall 按：法多二十，仁鄉定力多二十故也。}。以合起一萬二千夫遍乘定力訖，上得一千三百八十三億二千五百九十六萬八千為實，中得一千七百二十八億七千一百四十七萬八千為中實，下得二千三百九十四億五百二十五萬六千為下實，{\zhsmall 按}得四百五億八千四百六十九萬六千{\zhsmall 按：多二十四萬，定力多二十故也。}為仁實，義得三百三十五億四千二百四十九萬六千為義寔，禮得三百六億四千四百二十萬萬四千為禮寔，智得三百五十一億二百一十八萬八千為智寔，信得二十五億九千四百三十二萬八千為信寔。已上八寔皆如前法而一，餘分軰之，各得夫數，合。}{Add the definite assessment weights of the 8 places on the side to get 56,922,577 for the divisor [Siku editors: The divisor is 20 too high because the definite assessment weight for township Ren is 20 too high]. Multiply every definite assessment weight by the full levy of 12,000 laborers. This gives 138,325,968,000 as the dividend for the upper county, 172,871,478,000 {\zhsmall [this edition: 172{,}871{,}748{,}000]} as the dividend for the middle county, and 239,405,256,000 as the dividend for the lower county; [Note:] {\zhsmall [this edition: printed \mbox{按,} as if a note began]} it gives 40,584,696,000 [Siku editors: This is 240,000 too high because the definite assessment weight is 20 too high.] as the dividend for Ren. Yi gives 33,542,496,000 for its dividend; Li gives 30,644,204,000 {\zhsmall [this edition: 30{,}644{,}244{,}000]} for its dividend; Zhi gives 35,102,188,000 {\zhsmall [this edition: 25{,}102{,}188{,}000]} for its dividend; and Xin gives 2,594,328,000 for its dividend. Divide all 8 dividends by the divisor as before and take the fractional remainders in order of rank. This gives the number of laborers for each. The figures agree.}
\Problem{72}{Apportioning Route Duty Evenly}
\UnitHead{shushu-058.15}{58.15}{均敷徑役}{Apportioning Route Duty Evenly}
\Unit{shushu-059.1}{59.1}{問：軍戍差坐烽、擺舖，切慮差徑不均。今諸軍共合差一千二百六十人，契勘諸軍見管：前軍六千一百七十人，右軍四千九百三十六人，中軍七千四百四人，左軍三千七百二人，後軍二千四六十八人。各軍合差幾何？答曰：前軍差三百一十五人，右軍差二百五十二人，中軍差三百七十八人，□軍差一百八十九人，後軍差一百二十六人。}{Question: The garrisons detail soldiers to stand watch at the beacons and staff the relay posts, and take particular care that route duty not be assigned unevenly. The divisions are now to detail 1,260 soldiers in all. A check of their current rolls shows 6,170 soldiers in the front division, 4,936 in the right division, 7,404 in the center division, 3,702 in the left division, and 2,000 4 68 {\zhsmall [this edition: 2,468]} in the rear division. How many is each division to detail? Answer: The front division is to detail 315 soldiers, the right division 252, the center division 378, the □ {\zhsmall [this edition: Left]} division 189, and the rear division 126.}
\Unit{shushu-059.2}{59.2}{術曰：以均輸求之。置各軍見管人，騐可求約等，以約之為衰，副併為法。以共合差數乘列衰，各為寔。寔如法而一，各得。}{Method: Seek it by Fair Transport. Set out the numbers of soldiers on the rolls of the divisions and see whether there is a common measure by which they can be reduced. Divide by it to get the proportional weights and add them on the side for the divisor. Multiply each weight as set out by the total number to be detailed, to get a dividend for each. Divide the dividends by the divisor to get each share.}
\Unit{shushu-059.3}{59.3}{草曰：置諸軍見管，求等，得一千二百三十四。俱以約見管，前軍得五，右軍得四，中軍得六，左軍得三，後軍二，列為各衰。副併諸衰，得二十，為法。以共差一千得二百六十人乘諸衰，前軍得六千三百，右軍得五千四十，中軍得七千五百六十，左軍得三千七百八十，後軍得二千五百二十，各為寔。皆如法二十而一，前軍合差三百一十五人，右軍合差二百五十二人，中軍合差三百七十二人，左軍合差一百八十九人，後軍合差一百二十六人。}{Working: Set out the numbers on the rolls of all the divisions and seek their common measure. It is 1,234. Divide every number on the rolls by it. The front division gives 5, the right division 4, the center division 6, the left division 3, and the rear division 2. Set these out as the proportional weights. Add the weights on the side to get 20 for the divisor. Take the total detail, 1,000 gives 260 soldiers {\zhsmall [this edition: 1,260]}, and multiply the weights by it. The front division gives 6,300, the right division 5,040, the center division 7,560, the left division 3,780, and the rear division 2,520. These are the dividends. Divide them all by the divisor of 20. The front division is to detail 315 soldiers, the right division 252, the center division 372 {\zhsmall [this edition: 378]}, the left division 189, and the rear division 126.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{見管人}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{soldiers on the rolls}\hfil\cr
\RodInt{6170}&&&6,170&&\cr
\RodInt{4936}&&\kern4pt\BoardZh{右軍}&4,936&&\kern4pt\BoardEn{right division}\cr
\RodInt{7404}&&\kern4pt\BoardZh{中軍}&7,404&&\kern4pt\BoardEn{center division}\cr
\RodInt{3702}&&\kern4pt\BoardZh{左軍}&3,702&&\kern4pt\BoardEn{left division}\cr
\RodInt{2468}&&\kern4pt\BoardZh{後軍}&2,468&&\kern4pt\BoardEn{rear division}\cr
}{150pt}{{\color{black!70}求等。}\par Seek the common measure.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6170}&&\kern4pt\BoardZh{前軍}&6,170&&\kern4pt\BoardEn{front division}\cr
\RodInt{4936}&&\kern4pt\BoardZh{右軍}&4,936&&\kern4pt\BoardEn{right division}\cr
\RodInt{7404}&&\kern4pt\BoardZh{中軍}&7,404&&\kern4pt\BoardEn{center division}\cr
\RodInt{3702}&&\kern4pt\BoardZh{左軍}&3,702&&\kern4pt\BoardEn{left division}\cr
\RodInt{2468}&&\kern4pt\BoardZh{後軍}&2,468&&\kern4pt\BoardEn{rear division}\cr
\RodInt{1234}&&\kern4pt\BoardZh{等數}&1,234&&\kern4pt\BoardEn{common measure}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&\RodInt{5}&&\kern4pt\BoardZh{前衰}&5&&&5&&\kern4pt\BoardEn{front weight}\cr
\RodInt{4}&&&\RodInt{4}&&\kern4pt\BoardZh{右衰}&4&&&4&&\kern4pt\BoardEn{right weight}\cr
\RodInt{6}&&&\RodInt{6}&&\kern4pt\BoardZh{中衰}&6&&&6&&\kern4pt\BoardEn{middle weight}\cr
\RodInt{3}&&&\RodInt{3}&&\kern4pt\BoardZh{左軍}&3&&&3&&\kern4pt\BoardEn{left division}\cr
\RodInt{2}&&&\RodInt{2}&&&2&&&2&&\cr
\RodInt{1260}&&&\RodInt{20}&&\kern4pt\BoardZh{法}&1,260&&&20&&\kern4pt\BoardEn{divisor}\cr
}{190pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6300}&&\kern4pt\BoardZh{前寔}&6,300&&\kern4pt\BoardEn{front dividend}\cr
\RodInt{5040}&&\kern4pt\BoardZh{右寔}&5,040&&\kern4pt\BoardEn{right dividend}\cr
\RodInt{7560}&&\kern4pt\BoardZh{中實}&7,560&&\kern4pt\BoardEn{middle dividend}\cr
\RodInt{3780}&&\kern4pt\BoardZh{左實}&3,780&&\kern4pt\BoardEn{left dividend}\cr
\RodInt{2520}&&\kern4pt\BoardZh{後寔}&2,520&&\kern4pt\BoardEn{rear dividend}\cr
\RodInt{20}&&\kern4pt\BoardZh{法}&20&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip3.9pt\hfil#&#\hfil&#\hfil\hskip3.9pt}{\RodInt{315}&&\kern4pt\BoardZh{前軍}&315&&\kern4pt\BoardEn{front division}\cr
\RodInt{252}&&\kern4pt\BoardZh{右軍}&252&&\kern4pt\BoardEn{right division}\cr
\RodInt{378}&&\kern4pt\BoardZh{中軍}&378&&\kern4pt\BoardEn{center division}\cr
\RodInt{189}&&\kern4pt\BoardZh{左軍}&189&&\kern4pt\BoardEn{left division}\cr
\RodInt{126}&&\kern4pt\BoardZh{後軍}&126&&\kern4pt\BoardEn{rear division}\cr
\multispan3\BoardStrut\hfil\BoardZh{合差人}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{soldiers to be detailed}\hfil\cr
}{150pt}{}}%
}{}
\UnitEnd{shushu-059.4}{59.4}{《數學九章》卷八下}{Mathematical Treatise in Nine Sections, Volume 8, Part 2}
\Chapter{18}{卷九上}{Volume 9, Part 1. Market Exchange (\emph{shiyi})}{Volume 9, Part 1. Market Exchange (shiyi)}{Volume 9, Part 1. Market Exchange (\emph{shiyi})}
\Unit{shushu-060.1}{60.1}{欽定四庫全書}{Imperially Commissioned Complete Library of the Four Treasuries}
\UnitHead{shushu-060.2}{60.2}{數學九章卷九上 宋 秦九韶 撰}{Mathematical Treatise in Nine Sections, Volume 9, Part 1. Written by Qin Jiushao of the Song.}
\UnitHead{shushu-060.3}{60.3}{市易}{Market Exchange}
\Problem{73}{Counting the Logs Left in a Stack}
\UnitHead{shushu-060.4}{60.4}{積木計餘}{Counting the Logs Left in a Stack}
\Unit{shushu-060.5}{60.5}{問：原管杉木一尖垜，偶不記數。從上取用至中間，見存九條為靣。問原木及見存各幾何？荅曰：原木一百五十三條，見存木一百一十七條。}{Question: There was one pointed stack of fir logs to begin with, and it happens that no count was kept. Logs have been taken for use from the top down to the middle, and 9 of those left now form the face. How many logs were there at first, and how many are left? Answer: There were 153 logs at first, and 117 logs are left.}
\Unit{shushu-060.6}{60.6}{術曰：商功求之，堆積入之。倍中靣，副置，減一，以乘其副，得數半之，為原木。副置上層，減一，以乘其副，得數半之，用減原木，餘為見存。{\zhsmall 其非中一層數者，各以自地上至面層數立數求之。}}{Method: Seek it by Assessing Labor, entering it by stack summation. Double the count at the middle face and set it out on the side. Subtract 1, multiply by the copy, and halve the result for the original number of logs. Set out the top layer on the side. Subtract 1, multiply by the copy, and halve the result. Subtract this from the original number of logs; the remainder is the number still there. [Note: If the count is not that of the middle layer, set up the number of layers from the ground to the face in each case and calculate from that.]}
\Unit{shushu-060.7}{60.7}{草曰：倍中靣九條，得一十八。副置，減一，餘一十七，以乘副一十八，得三百六條，以半之，得一百五十三條，為原木之數。副置中靣九條，減一，餘八，以乘副九，得七十二，以半之，得三十六，以減原木一百五十三，餘一百一十七條，為見存木數。合問。}{Working: Double the 9 logs at the middle face to get 18. Set it out on the side. Subtract 1, leaving 17, and multiply by the 18 on the side to get 306 logs. Halve the result to get 153 logs, the original number. Set out the 9 logs at the middle face on the side. Subtract 1, leaving 8, and multiply by the 9 on the side to get 72. Halve this to get 36 and subtract it from the original 153 logs. That leaves 117 logs, the number still there. This agrees with the question.}
\Unit{shushu-060.8}{60.8}{按：此即一靣平堆形。中層為九，上下必各有八層，共十七層，即原尖堆形；上八層，即用過尖堆形。其義甚明。舊餘木圖今刪。}{[Siku editors: This is simply a single-face flat stack shape. Since the middle layer is 9, there must be 8 layers each above and below, making 17 layers in all, which is the original pointed-stack shape. The upper 8 layers are the pointed-stack shape already used. The meaning is very clear. The old diagram of the remaining timber is now deleted.]}
\Problem{74}{Bamboo Girths and Reed Bundles}
\UnitHead{shushu-060.9}{60.9}{竹圍蘆束}{Bamboo Girths and Reed Bundles}
\Unit{shushu-060.10}{60.10}{問：受給場交收竹二千三百七十四把，内筀竹一千一百五十一把，每把外圍三十六竿；水竹一千二百二十三把，每把外圍四十二竿；蘆三千六十五束，每束圍五尺。其蘆原様五尺五寸，今納到圍小。合凖原蘆幾束？及水、筀竹各幾何？荅曰：筀竹一十四萬六千一百七十七竿，水竹二十萬六千六百八十七竿，合凖原蘆二千五百三十三束{\zhsmall 一百二十一分束之七}。}{Question: The receiving and issuing depot takes delivery of 2,374 bundles of bamboo. They include 1,151 bundles of gui bamboo, each with 36 canes around the outside, and 1,223 bundles of water bamboo, each with 42 canes around the outside. There are also 3,065 bundles of reeds, each 5 chi around. The original standard for the reeds was 5 chi 5 cun around, but the bundles now delivered are smaller around. How many bundles of the original size should they count as? And how many canes are there of each, water bamboo and gui bamboo? Answer: 146,177 canes of gui bamboo and 206,687 canes of water bamboo. The reeds count as 2,533 bundles (and \(\tfrac{7}{121}\) of a bundle) at the original standard.}
\Unit{shushu-060.11}{60.11}{術曰：以方田及圓率求之。置原束差，併竹外圍竹數，以乘外圍，又乘把數，為竹實；倍圓束差，為竹法，除之，各得二竹數，皆以把數為心加入，各得竹條數。置蘆圍尺數自乘，以乘蘆束，為蘆實；以蘆原尺數自乘，為蘆法，除實，得所凖蘆束數。}{Method: Seek it by Rectangular Fields and the circle rate. Set out the original bundle difference and add the number of canes around the outside. Multiply by that outside count and again by the number of bundles for the bamboo dividend. Double the circular-bundle difference for the bamboo divisor. Divide by it to get the count for each of the 2 kinds of bamboo. In each case add the number of bundles for the centers to get the number of canes. Set out the girth of the reeds in chi and square it. Multiply by the number of reed bundles for the reed dividend. Square the original reed girth in chi for the reed divisor. Divide the dividend by it to get the equivalent number of reed bundles.}
\Unit{shushu-060.12}{60.12}{草曰：置圍束差六，併筀竹外圍三十六竿，得四十二竿，以乘外圍三十六竿，得一千五百一十二竿，又乘筀竹一千一百五十一把，得一百七十四萬三百一十二竿，為筀竹實；倍圓束差六，得一十二，為竹法，除實，得一十四萬五千二十六竿，以把數一千一百五十一併之，得一十四萬六千一百七十七竿，為筀竹。又置原差六，併水竹外圍四十二竿，得四十八竿，以乘水外圍四十二竿，得二千一十六竿，又乘水竹一千二百二十三把，得二百四十六萬五千五百六十八竿，為水竹實；亦以竹法一十二除之，得二十萬五千四百六十四竿，以水竹把數一千二百二十三併之，得二十萬六千六百八十七竿，為水竹數。次置蘆圍五尺，通為五十寸，以自乘，得二千五百寸，又乘蘆束數三千六十五，得七百六十六萬二千五百寸，為蘆實；以原様蘆圍五尺五寸，亦通為五十五寸，以自乗，得三千二十五寸，為蘆法，除實，得二千五百三十三束，不盡一百七十五寸，與法求等，得二十五，俱以約之，得一百二十一分束之七，為蘆二千五百三十三束一百二十一分束之七。合問。}{Working: Set out the bundle-girth difference of 6 and add the 36 canes around the outside of a bundle of gui bamboo to get 42 canes. Multiply by the 36 canes around the outside to get 1,512 canes, and then by the 1,151 bundles of gui bamboo to get 1,740,312 canes for the gui bamboo dividend. Double the circular-bundle difference of 6 to get 12 for the bamboo divisor. Divide the dividend by it to get 145,026 canes. Add the bundle count of 1,151 to get 146,177 canes of gui bamboo. Now set out the original difference of 6 and add the 42 canes around the outside of a bundle of water bamboo to get 48 canes. Multiply by the 42 canes around the outside to get 2,016 canes, and then by the 1,223 bundles of water bamboo to get 2,465,568 canes for the water bamboo dividend. Divide this dividend too by the bamboo divisor of 12 to get 205,464 canes. Add the 1,223 bundles of water bamboo to get 206,687 canes of water bamboo. Next set out the reed girth of 5 chi and convert it to 50 cun. Square it to get 2,500 cun, then multiply by the 3,065 reed bundles to get 7,662,500 cun for the reed dividend. Convert the original reed girth of 5 chi 5 cun to 55 cun as well, and square it to get 3,025 cun for the reed divisor. Divide the dividend to get 2,533 bundles, with a remainder of 175 cun. Seek its common measure with the divisor. This gives 25; divide both by it to get \(\tfrac{7}{121}\) of a bundle. This makes \(2{,}533\tfrac{7}{121}\) bundles of reeds. This agrees with the question.}
\Problem{75}{Finding the Total in Temporary Storage [Siku editors: This question had no title in the old edition. We have now added one.]}
\UnitHead{shushu-060.13}{60.13}{寄倉知總{\zhsmall 按：舊本此問無題，今増。}}{Finding the Total in Temporary Storage [Siku editors: This question had no title in the old edition. We have now added one.]}
\Unit{shushu-060.14}{60.14}{問：和糴米運，借倉權頓，計五十厫，毎厫濶一丈五尺，深三丈，米高一丈二尺；又借寺屋四十間，内二十五間濶一丈二尺，深二丈五尺，米高一丈；内一十五間各濶一丈三尺，深三丈，米高一丈二尺。欲知寺屋及倉容米共計幾何？答曰：共計米一十六萬六千八十石。倉五十厫，米一十萬八千石；寺屋四十間，米五萬八千八十石。}{Question: A shipment of rice from a ``harmonious purchase'' is put in a borrowed granary for the time being. There are 50 bins, each 1 zhang 5 chi wide and 3 zhang deep, with the rice 1 zhang 2 chi high. Another 40 rooms are borrowed at a temple. Of these, 25 are 1 zhang 2 chi wide and 2 zhang 5 chi deep, with the rice 1 zhang high. Each of the other 15 is 1 zhang 3 chi wide and 3 zhang deep, with the rice 1 zhang 2 chi high. One wishes to know how much rice the temple rooms and granary hold in all. Answer: 166,080 dan of rice in all. The 50 granary bins hold 108,000 dan of rice, and the 40 temple rooms hold 58,080 dan of rice.}
\Unit{shushu-060.15}{60.15}{術曰：啇功求之。置厫并屋深、濶、米高相乗，併之為實，如斛法而一。}{Method: Seek it by Assessing Labor. Set out the depths and widths of the bins and rooms and the heights of the rice, and multiply the dimensions together. Add the results for the dividend and divide by the hu conversion factor.}
\Unit{shushu-060.16}{60.16}{草曰：先以厫深三丈，通為三十尺，乗濶十五尺，得四百五十尺，又乗高一十二尺，得五千四百尺，以乗五十厫，得二十七萬尺，為實；以斛法二尺五寸除之，得一十萬八千石，為倉五寸厫共容米。次置寺屋深二十五尺，乗濶一十二尺，得三百尺，乗米高一十尺，得三千尺，以二十五間乗之，得七萬五千尺，於上。次置深三十尺，乗濶一十三尺，得三百九十尺，又乗米高十十二尺，得四千六百八十尺，以乗一十五間，得七萬二百尺，加上，共得一十四萬五千二百尺，以斛法二尺五寸除之，得五萬八千八十石，為寺屋四十間共容米。以併厫米，共得一十六萬六千八十石，為共和糴到米。}{Working: First convert the bin depth of 3 zhang to 30 chi and multiply by the width of 15 chi to get 450 chi. Then multiply by the height of 12 chi to get 5,400 chi, and by the 50 bins to get 270,000 chi for the dividend. Divide by the hu conversion factor of 2 chi 5 cun to get 108,000 dan, the total rice the granary's 5 cun {\zhsmall [this edition: 50]} bins hold. Next set out the temple room depth of 25 chi. Multiply by the width of 12 chi to get 300 chi and by the rice height of 10 chi to get 3,000 chi. Multiply by the 25 rooms and put the result, 75,000 chi, at the top. Next set out the depth of 30 chi, multiply by the width of 13 chi to get 390 chi, and then by the rice height of 10 12 {\zhsmall [this edition: 12]} chi to get 4,680 chi. Multiply by the 15 rooms to get 70,200 chi. Add this to the number at the top to get 145,200 chi in all. Divide by the hu conversion factor of 2 chi 5 cun to get 58,080 dan, the total rice the 40 temple rooms hold. Add this to the rice in the bins to get 166,080 dan in all, the full amount of rice delivered under the ``harmonious purchase.''}
\Problem{76}{Equal Volumes, Square and Round [Siku editors: This question had no title in the old edition. We have now added one.]}
\UnitHead{shushu-060.17}{60.17}{方圓同積{\zhsmall 按：舊本此問無題，今増。}}{Equal Volumes, Square and Round [Siku editors: This question had no title in the old edition. We have now added one.]}
\Unit{shushu-060.18}{60.18}{問：有圓囤米二十五箇，内有大囤一十二箇，上徑一丈，下徑九尺，高一丈二尺；小囤一十三箇，上徑九尺，下徑八尺，高一丈。今出租斗一隻，口方九寸六分，底方七寸，正深四寸，並裹明凖尺。令凖數造五斗方斛及圓斛各二隻，湏令二斛口徑、正深大小不同。各得多少？及囤積米幾何？答曰：方斛一隻，口方六寸四分，底方一尺二寸，深一尺五寸九分二厘；又一隻，口方一尺，底方一尺二寸，深一尺一寸四分五厘。圓斛一隻，口徑一尺二寸七分，底徑一尺二寸，深一尺二寸一分四厘；又一隻，口徑一尺三寸，底徑一尺二寸，深一尺一寸八分五厘。囤米計八千六十七石四升七合四勺一抄八撮。}{Question: There are 25 round bins of rice. Of these, 12 are large, with an upper diameter of 1 zhang, a lower diameter of 9 chi, and a height of 1 zhang 2 chi. The 13 small bins have an upper diameter of 9 chi, a lower diameter of 8 chi, and a height of 1 zhang. Now bring out a rent dou with a mouth 9 cun 6 fen on a side, a base 7 cun on a side, and a vertical depth of 4 cun, all clear inside dimensions taken by the standard rule. Using it as the standard, have 2 square hu and 2 round hu made, each holding 5 dou. The 2 hu of each kind must differ in mouth diameter and vertical depth. What are the dimensions of each? And how much rice is in the bins? Answer: One square hu has a mouth 6 cun 4 fen on a side, a base 1 chi 2 cun on a side, and a depth of 1 chi 5 cun 9 fen 2 li. The other has a mouth 1 chi on a side, a base 1 chi 2 cun on a side, and a depth of 1 chi 1 cun 4 fen 5 li. One round hu has a mouth diameter of 1 chi 2 cun 7 fen, a base diameter of 1 chi 2 cun, and a depth of 1 chi 2 cun 1 fen 4 li. The other has a mouth diameter of 1 chi 3 cun, a base diameter of 1 chi 2 cun, and a depth of 1 chi 1 cun 8 fen 5 li. The rice in the bins comes to 8,067 dan 4 sheng 7 ge 4 shao 1 chao 8 cuo.}
\Unit{shushu-060.19}{60.19}{按：共囤米數誤，應得二千零一十六石七斗六升一合八勺五抄。草内少一四歸，故差多三倍。}{[Siku editors: The total for the rice in the bins is wrong. It should be 2,016 dan 7 dou 6 sheng 1 ge 8 shao 5 chao {\zhsmall [this edition: 6,050 dan 2 dou 8 sheng 5 ge 5 shao 6 chao, for the hu volume by which the working divides is three times the true one]}. The working leaves out a division by 4, so the excess is 3 times the right amount.]}
\Unit{shushu-060.20}{60.20}{術曰：以啇功及少廣求之。置出斗上下方相乗之，又各自乗，併之，乗深，又以五斗乗之，為積于上。求方斛：先自如意立數為斛深，又如意立數為底方，置深為從隅，以底方乗隅為從方，又以底乗從方為減率，以減上積，餘為實，開連枝平方，得方斛口方。不盡，以所得數為基，增損求之，以口底方相乗，又各自求，併之為法，除前上積，得深。餘分収棄之。求圖斛：置四數，以因前積為寄，如意立數為斛深，别如意立數為底徑，以三因深為從隅，以底徑乗隅為從方，以底徑乗從方為減率，以減寄，餘為實，開連枝平方，得口徑。不盡，以所得數為基，如意求差，以口底徑相乗，又各自乗，併之為法，除寄，得深。餘分収棄之。求囤米：置各囤上徑、下徑相乗，又各自乗，併之，乗高，又乗囤數，所得之數為積{\zhsmall 囤有大小，以類}，併之為共積，如四而一為實，以斛求之，得米。}{Method: Seek it by Assessing Labor and Small Width. Set out the sides of the upper and lower squares of the rent dou and multiply them together. Square each side too. Add the products, multiply by the depth, and then by 5 dou, to get the volume at the top. To find the square hu: First set up a number as you please for the depth of the hu, and another as you please for the side of its base. Set out the depth as the appended corner coefficient. Multiply the corner coefficient by the side of the base for the appended linear coefficient, and multiply the appended linear coefficient by the base again for the subtraction rate. Subtract this from the volume at the top and use the remainder as the dividend. Extract the linked-branch square root to get the side of the mouth of the square hu. If there is a remainder, use the number found as a starting value and adjust it up or down. Multiply the sides of the mouth and base together, and find each square as well {\zhsmall [this edition: \mbox{乗,} multiply]}. Add the results for the divisor and divide the earlier volume at the top by it to get the depth. Round up or discard the fractional remainder. To find the diagram {\zhsmall [this edition: \mbox{圓,} round]} hu: Set out 4 and multiply the earlier volume by it for the reserve. Set up a number as you please for the depth of the hu, and another as you please for the base diameter. Multiply the depth by 3 for the appended corner coefficient, multiply the corner coefficient by the base diameter for the appended linear coefficient, and multiply the appended linear coefficient by the base diameter for the subtraction rate. Subtract this from the reserve and use the remainder as the dividend. Extract the linked-branch square root to get the mouth diameter. If there is a remainder, use the number found as a starting value and choose a difference as you please. Multiply the mouth and base diameters together and square each as well. Add the results for the divisor and divide the reserve by it {\zhsmall [this edition: by three times the sum, as in the working]} to get the depth. Round up or discard the fractional remainder. To find the rice in the bins: Set out the upper and lower diameters of each bin and multiply them together. Square each as well. Add the results, multiply by the height, and then by the number of bins. The result is the volume (the bins are large and small; take each kind together). Add these for the combined volume and divide by 4 for the dividend. Use the hu to find the amount of rice.}
\Unit{shushu-061.1}{61.1}{草曰：置出租斗口方九寸六分，與底方七寸相乗，得六十七寸二分於上。又於口方九寸六分自乗之，得九十二寸一分六厘，加上。又以底方七寸自乗，得四十九寸，又加上，共得二百八寸三分六厘。乗深四寸，得八百三十三寸四分四厘。又以五斗乗之，得四千一百六十七寸二分，為三叚斛積于上。}{Working: Set out the side of the mouth of the rent dou, 9 cun 6 fen, and multiply it by the side of the base, 7 cun. Put the result, 67 cun 2 fen, at the top. Then square the side of the mouth, 9 cun 6 fen, to get 92 cun 1 fen 6 li, and add it at the top. Square the side of the base, 7 cun, to get 49 cun, and add it at the top as well. That makes 208 cun 3 fen 6 li in all. Multiply by the depth of 4 cun to get 833 cun 4 fen 4 li, and then multiply by 5 dou to get 4,167 cun 2 fen. Put this at the top as 3 times the volume of a hu.}
\Unit{shushu-061.2}{61.2}{求方斛：如意立一尺六寸為斛深，又加意立一尺二寸為斛底。以深一十六寸為從隅，以底一十二寸乗隅，得一百九十二寸，為從方。又以底一十二寸乗從方一百九十二寸，得二千三百四寸，為減率。以減上積四千一百六十七寸二分，餘一千八百六十三寸二分，為實。開連枝平方，得六寸三分五厘，為基。其積不及一寸一分六厘，係有虧數，其基數為米可用，湏合損益基數。今益作六寸四分為口方，以原立一尺二寸為底方。以口方乗底方，得七十六寸八分以上；又以口方六寸四分自乗，得四十寸九分六厘；又以底方十二寸自乗，得一百四十四寸；併以上，共得二百六十一寸七分六厘，為法。以除前積四千一百六十七寸二分，得一尺五寸九分二厘，為方斛深。其積不及一厘九毫二絲，収為閏。}{To find the square hu: Set up 1 chi 6 cun as you please for the depth of the hu, then choose with care and set up 1 chi 2 cun for the base. Use the depth of 16 cun for the appended corner coefficient. Multiply it by the base of 12 cun to get 192 cun for the appended linear coefficient. Then multiply the appended linear coefficient of 192 cun by the base of 12 cun to get 2,304 cun for the subtraction rate. Subtract it from the volume of 4,167 cun 2 fen at the top, leaving 1,863 cun 2 fen for the dividend. Extract the linked-branch square root to get 6 cun 3 fen 5 li for the starting value. The volume falls short by 1 cun 1 fen 6 li, so there is a shortfall. That starting value can be used for rice {\zhsmall [this edition: \mbox{未,} cannot yet be used]}; it must be adjusted up or down. Now increase it to 6 cun 4 fen for the side of the mouth, with the 1 chi 2 cun originally set up as the side of the base. Multiply the side of the mouth by the side of the base and put the result, 76 cun 8 fen, at the top. Square the side of the mouth, 6 cun 4 fen, to get 40 cun 9 fen 6 li, and square the side of the base, 12 cun, to get 144 cun. Add these to the number at the top to get 261 cun 7 fen 6 li in all for the divisor. Divide the earlier volume of 4,167 cun 2 fen by it to get 1 chi 5 cun 9 fen 2 li for the depth of the square hu. The volume falls short by 1 li 9 hao 2 si; keep this as an intercalary amount.}
\Unit{shushu-061.3}{61.3}{又累増至一十寸為口方，仍以一十二寸為底方。乃以口方一十寸乗底方一十二寸，得一百二十寸於上；又口方自乗，得一百寸，加上；又以底方自乗，得一百四十四寸，又加上，共得三百六十四寸，為法。亦除前實積四千一百六十七寸二分，得一十一寸四分五厘，為方斛深。其積不及六分，収為閏。此是求出両等斛數，在人擇而用之。}{Now keep increasing the side of the mouth until it is 10 cun, keeping 12 cun for the side of the base. Multiply the 10 cun side of the mouth by the 12 cun side of the base and put the result, 120 cun, at the top. Square the side of the mouth to get 100 cun and add it at the top. Square the side of the base too, to get 144 cun, and add it at the top as well. This makes 364 cun in all for the divisor. Use it too to divide the earlier dividend of 4,167 cun 2 fen of volume, to get 11 cun 4 fen 5 li for the depth of the square hu. The volume falls short by 6 fen; keep this as an intercalary amount. These are the dimensions for 2 kinds of hu. You can choose which one to use.}
\Unit{shushu-061.4}{61.4}{求圓斛：置四數，以因前積四千一百六十七寸二分，得一萬六千六百六十八寸八分，為寄。如意立一尺二寸為圓斛深，又如意立一尺為底徑。以三因深，得三十六寸，為從隅；以底一十寸乗隅，得三百六十寸，為從方；又以底一十寸乗從方，得三千六百寸，為减率。以減寄一萬六千六百六十八寸八分，餘一萬三千六十八寸八分，為實。開連枝平方，得一尺四寸七分，為基。其實不及二寸四分四厘，収為閏。}{To find the round hu: Set out 4 and multiply the earlier volume, 4,167 cun 2 fen, by it to get 16,668 cun 8 fen for the reserve. Set up 1 chi 2 cun as you please for the depth of the round hu, and, again as you please, 1 chi for the base diameter. Multiply the depth by 3 to get 36 cun for the appended corner coefficient. Multiply the corner coefficient by the base of 10 cun to get 360 cun for the appended linear coefficient. Then multiply the appended linear coefficient by the base of 10 cun to get 3,600 cun for the subtraction rate. Subtract this from the reserve of 16,668 cun 8 fen, leaving 13,068 cun 8 fen for the dividend. Extract the linked-branch square root to get 1 chi 4 cun 7 fen for the starting value. The dividend falls short by 2 cun 4 fen 4 li; keep this as an intercalary amount.}
\Unit{shushu-061.5}{61.5}{次以原立底徑一尺併基一尺四寸七分，得二尺四寸七分，只減七分為差，以餘三尺四寸以半之，得一尺二寸，為底徑。以差七分併底徑，得一尺二寸七分，為口徑。始以口徑一尺二寸七分乗底徑一尺二寸，得一百五十二寸四分於上；次以口徑自乗，得一百六十一寸二分九厘，加上；又以底徑自乗，得一百四十四寸，又加上，共得四百五十七寸六分九厘。以三因之，得一千三百七十三寸七厘，為法。除前寄一萬六千六百六十八寸八分，得一尺二寸一分四厘，為圓斛正深。其實不及二毫六絲九忽八微，収為閏。}{Next add the base diameter originally set up, 1 chi, to the starting value of 1 chi 4 cun 7 fen to get 2 chi 4 cun 7 fen. Subtract just 7 fen for the difference and halve the remaining 3 chi 4 cun {\zhsmall [this edition: 2 chi 4 cun]} to get 1 chi 2 cun for the base diameter. Add the difference of 7 fen to the base diameter to get 1 chi 2 cun 7 fen for the mouth diameter. First multiply the mouth diameter of 1 chi 2 cun 7 fen by the base diameter of 1 chi 2 cun and put the result, 152 cun 4 fen, at the top. Next square the mouth diameter to get 161 cun 2 fen 9 li and add it at the top. Then square the base diameter to get 144 cun and add it at the top as well. This makes 457 cun 6 fen 9 li in all. Multiply by 3 to get 1,373 cun 7 li for the divisor. Divide the earlier reserve of 16,668 cun 8 fen to get 1 chi 2 cun 1 fen 4 li for the vertical depth of the round hu. The dividend falls short by 2 hao 6 si 9 hu 8 wei {\zhsmall [this edition: 2 fen 6 li 9 hao 8 si, as on the board]}; keep this as an intercalary amount.}
\Unit{shushu-061.6}{61.6}{又以基一尺四寸七分增三分，得一尺五寸，併底徑一尺，得二尺五寸，減一寸為差，餘二尺四寸，以半之，得一尺二寸，為底徑。以差一寸併底徑一尺二寸，得一尺三寸，為口徑。始以口徑一十三寸乗底徑一尺二寸，得一百五十六寸於上；又以口徑一十三寸自乗，得一百六十九寸，加上；又以底徑一十二寸自乗，得一百四十四寸，又加上，共得四百六十九寸。以三因之，得一千四百七寸，為法。除前寄一萬六千六百六十八寸八分，得一尺一寸八分四厘七毫，為圓斛深。寄餘七厘一毫，却収深七毫作一厘，通得一尺一寸八分五厘，為圓斛深。此是求出両等圓斛，在人擇而用之。}{Now increase the starting value, 1 chi 4 cun 7 fen, by 3 fen to get 1 chi 5 cun. Add the base diameter of 1 chi to get 2 chi 5 cun, then subtract 1 cun for the difference. Halve the remaining 2 chi 4 cun to get 1 chi 2 cun for the base diameter. Add the difference of 1 cun to the base diameter to get 1 chi 3 cun for the mouth diameter. First multiply the mouth diameter of 13 cun by the base diameter of 1 chi 2 cun and put the result, 156 cun, at the top. Square the mouth diameter of 13 cun to get 169 cun and add it at the top. Then square the base diameter of 12 cun to get 144 cun and add it at the top, making 469 cun in all. Multiply by 3 to get 1,407 cun for the divisor. Divide the earlier reserve of 16,668 cun 8 fen to get 1 chi 1 cun 8 fen 4 li 7 hao for the depth of the round hu. There is 7 li 1 hao left of the reserve, but round the 7 hao in the depth up to 1 li instead. This makes 1 chi 1 cun 8 fen 5 li for the depth of the round hu. This gives 2 kinds of round hu. You can choose which one to use.}
\Unit{shushu-061.7}{61.7}{求囤米：置大囤上徑一丈，通為百寸，乗下徑九十寸，得九千於上；又以上徑自乗，得一萬寸，加上；又以下徑九十寸自乗，得八千一百寸，加上，共得二萬七千一百寸。乗高一百二十寸，得三百二十五萬二千寸。又乗大囤一十二個，得三千九百二萬四千寸，為寄。}{To find the rice in the bins: Set out the upper diameter of a large bin, 1 zhang, convert it to 100 cun, and multiply by the lower diameter of 90 cun. Put the result, 9,000, at the top. Square the upper diameter to get 10,000 cun and add it at the top. Then square the lower diameter of 90 cun to get 8,100 cun and add it at the top, making 27,100 cun in all. Multiply by the height of 120 cun to get 3,252,000 cun. Then multiply by the 12 large bins to get 39,024,000 cun for the reserve.}
\Unit{shushu-061.8}{61.8}{次置小囤上徑九十寸、下徑八十寸，相乗，得七千二百寸於次；又上徑自乗，得八千一百寸，加次；又下徑自乗，得六千四百寸，加次，共得二萬一千七百寸。又乗高一百寸，得二百一十七萬寸。又乗小囤一十三箇，得二千八百二十一萬寸。併寄，共得六千七百二十三萬四千寸，為實{\zhsmall 按：應四歸為實，草中遺漏，故得數誤。}。倍前斛積四千一百六十七寸二分為法，除之，得八千六十七石四升七合四勺一抄四撮。}{Next set out the upper diameter of 90 cun and the lower diameter of 80 cun for a small bin. Multiply them together and put the result, 7,200 cun, in the next place. Square the upper diameter to get 8,100 cun and add it there. Then square the lower diameter to get 6,400 cun and add it there too, making 21,700 cun in all. Multiply by the height of 100 cun to get 2,170,000 cun, and then by the 13 small bins to get 28,210,000 cun. Add the reserve to get 67,234,000 cun in all for the dividend [Siku editors: This should be divided by 4 for the dividend. The working leaves this out, so the result is wrong]. Double the earlier hu volume of 4,167 cun 2 fen for the divisor. Divide by it to get 8,067 dan 4 sheng 7 ge 4 shao 1 chao 4 cuo {\zhsmall [this edition: 8, as in the answer]}.}
\Unit{shushu-061.9}{61.9}{按：求方斛積法，以上下徑相乗，又各自乗，併，而以深再乗，三除之，得積。求徑深法：三因積。有二徑，以二徑相乗、各自乗數併而除之，得深。有一深一徑，以深除積，得數内減徑自來，餘為實，徑為縱，開帶縱平方，得又一徑。或徑自乗，深再乗，减積除為實，以深為縱隅，深徑相乗為縱方，開連枝平方，得又一徑。}{[Siku editors: To find the volume of a square hu, multiply the upper and lower diameters together, and square each as well. Add the results, multiply again by the depth, and divide by 3 to get the volume. To find a diameter or the depth, multiply the volume by 3. If you have both diameters, multiply them together, square each, and add the results. Divide by this sum to get the depth. If you have the depth and one diameter, divide the volume by the depth. Subtract what comes from the diameter itself {\zhsmall [this edition: \mbox{自乗,} multiplied by itself]} from the result. Use the remainder as the dividend and the diameter as the linear coefficient. Extract the square root with a linear term to get the other diameter. Or square the diameter, multiply again by the depth, and subtract the result from the volume for the dividend. Use the depth as the appended corner coefficient and the product of the depth and diameter as the appended linear coefficient. Extract the linked-branch square root to get the other diameter.]}
\Unit{shushu-061.10}{61.10}{草中求斗積不加三除，為三倍斗積；五因之，為三倍斛積。故設正深、底徑二數，開連枝平方，以求口徑；既得口徑，復設二徑數，以求正深也。求圓斛徑，即如求圓外切方邊，當以方圓冪率變圓積為方積，故四因前積，而以三因正深代三除也。求圓囤米尺積，先用方斛求積法，次變方為圓。方斛法用三除，變圓法用三因四除，合之則三因四除，合之則三除並可省，惟以四除之，卽得圓囤積。術中詳言之，而草中歩算遺漏四除，故得數誤為四倍也。}{[Siku editors: In the working, finding the volume of a dou without dividing by 3 gives three times the volume of a dou. Multiplying it by 5 gives three times the volume of a hu. So, setting the two numbers for the true depth and the base diameter, he extracts the linked-branch square root to find the mouth diameter. Once he has the mouth diameter, he again sets the two diameter numbers to find the true depth. Finding the diameter of the round hu is just like finding the side of the square circumscribing the circle, so you should convert the round volume into a square volume by the area rates of the square and the circle. That is why he multiplies the preceding volume by 4 and multiplies the true depth by 3 in place of dividing by 3. To find the volume in chi of the rice in the round grain bin, you first use the method for the volume of a square hu and then convert square to round. The square-hu method divides by 3, and the method for converting square to round multiplies by 3 and divides by 4. Combining them, you multiply by 3 and divide by 4, and combining them, dividing by 3 can both be omitted, so you divide only by 4 to get the volume of the round grain bin. The method explains this in detail, yet in the step-by-step calculation of the working he omitted dividing by 4, so the number he gets is erroneously four times as large {\zhsmall [this edition: four thirds of the true one, for the divisor is three times too great]}.]}
\UnitTag{shushu-061.11}{61.11}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip8.6pt\hfil#&#\hfil&#\hfil\hskip8.6pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip15.8pt\hfil#&#\hfil&#\hfil\hskip15.8pt}{&&&\multispan3\kern14pt\hfil\BoardZh{出斗}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{rent dou}\hfil\cr
\RodInt{9}&\RodFrac{6}&\kern4pt\BoardZh{寸\ 口方}&&&&9&.6&\kern4pt\BoardEn{cun, side of the mouth}&&&\cr
\RodInt{7}&&\kern4pt\BoardZh{寸\ 底方}&&&&7&&\kern4pt\BoardEn{cun, side of the base}&&&\cr
\RodInt{4}&&\kern4pt\BoardZh{正深}&&&&4&&\kern4pt\BoardEn{vertical depth}&&&\cr
}{190pt}{{\color{black!70}出斗為率。}\par The rent dou gives the rate.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt}{\RodInt{67}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 上得}&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&67&.2&\kern4pt\BoardEn{cun, top, found}&\multispan3\kern14pt\hfil\BoardEn{top}\hfil\cr
\RodInt{9}&\RodFrac{6}&\kern4pt\BoardZh{寸\ 口方}&\multispan3\kern14pt\hfil\BoardZh{中}\hfil&9&.6&\kern4pt\BoardEn{cun, side of the mouth}&\multispan3\kern14pt\hfil\BoardEn{middle}\hfil\cr
\RodInt{7}&&\kern4pt\BoardZh{寸\ 底方}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&7&&\kern4pt\BoardEn{cun, side of the base}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}中乘下得上。}\par Multiply the bottom by the middle to get the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip8.6pt\hfil#&#\hfil&#\hfil\hskip8.6pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip21.4pt\hfil#&#\hfil&#\hfil\hskip21.4pt}{\RodInt{67}&\RodFrac{2}&\kern4pt\BoardZh{寸}&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&67&.2&\kern4pt\BoardEn{cun}&\multispan3\kern14pt\hfil\BoardEn{top}\hfil\cr
\RodInt{92}&\RodFrac{16}&\kern4pt\BoardZh{寸}&\multispan3\kern14pt\hfil\BoardZh{副得}\hfil&92&.16&\kern4pt\BoardEn{cun}&\multispan3\kern14pt\hfil\BoardEn{side, found}\hfil\cr
\RodInt{9}&\RodFrac{6}&\kern4pt\BoardZh{口方}&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&9&.6&\kern4pt\BoardEn{side of the mouth}&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
\RodInt{9}&\RodFrac{6}&\kern4pt\BoardZh{寸\ 口方}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&9&.6&\kern4pt\BoardEn{cun, side of the mouth}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}次乘下得副，以併上。}\par Multiply the bottom by the next to get the side, and add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip8.6pt\hfil#&#\hfil&#\hfil\hskip8.6pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip21.4pt\hfil#&#\hfil&#\hfil\hskip21.4pt}{\RodInt{159}&\RodFrac{36}&\kern4pt\BoardZh{寸\ 上併}&&&&159&.36&\kern4pt\BoardEn{cun, top, added}&&&\cr
\RodInt{49}&&\kern4pt\BoardZh{寸}&\multispan3\kern14pt\hfil\BoardZh{副得}\hfil&49&&\kern4pt\BoardEn{cun}&\multispan3\kern14pt\hfil\BoardEn{side, found}\hfil\cr
\RodInt{7}&&\kern4pt\BoardZh{寸\ 底方}&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&7&&\kern4pt\BoardEn{cun, side of the base}&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
\RodInt{7}&&\kern4pt\BoardZh{寸\ 底方}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&7&&\kern4pt\BoardEn{cun, side of the base}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}次乘下得副，以併上。}\par Multiply the bottom by the next to get the side, and add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt}{\RodInt{208}&\RodFrac{36}&\kern4pt\BoardZh{寸\ 上得}&&&&208&.36&\kern4pt\BoardEn{cun, top, found}&&&\cr
\RodInt{4}&&\kern4pt\BoardZh{寸\ 深}&\multispan3\kern14pt\hfil\BoardZh{副}\hfil&4&&\kern4pt\BoardEn{cun, depth}&\multispan3\kern14pt\hfil\BoardEn{side}\hfil\cr
\RodInt{833}&\RodFrac{44}&\kern4pt\BoardZh{寸\ 得}&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&833&.44&\kern4pt\BoardEn{cun, found}&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
\RodInt{5}&&\kern4pt\BoardZh{斗}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&5&&\kern4pt\BoardEn{dou}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}上積副得次，次乘下得斛積。}\par Multiply the side by the top to get the next. Multiply the bottom by the next to get the volume of the hu.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4167}&\RodFrac{2}&\kern4pt\BoardZh{斛積}&4,167&.2&\kern4pt\BoardEn{volume of the hu}\cr
\RodInt{3}&&\kern4pt\BoardZh{母}&3&&\kern4pt\BoardEn{denominator}\cr
\RodInt{16}&&\kern4pt\BoardZh{如意寸斛深}&16&&\kern4pt\BoardEn{depth of the hu, set at will}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 斛底方}&12&&\kern4pt\BoardEn{cun, side of the base of the hu}\cr
}{150pt}{{\color{black!70}如意立此二數。}\par Set these 2 numbers at will.}}%
}{{[this edition: in the sentence of frame 5, the first 積 is a slip for 乘]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt}{\RodInt{2304}&&\kern4pt\BoardZh{寸\ 減積}&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&2,304&&\kern4pt\BoardEn{cun, volume to subtract}&\multispan3\kern14pt\hfil\BoardEn{top}\hfil\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底方}&\multispan3\kern14pt\hfil\BoardZh{副}\hfil&12&&\kern4pt\BoardEn{cun, side of the base}&\multispan3\kern14pt\hfil\BoardEn{side}\hfil\cr
\RodInt{192}&&\kern4pt\BoardZh{從方}&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&192&&\kern4pt\BoardEn{appended linear coefficient}&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
\RodInt{16}&&\kern4pt\BoardZh{從隅}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&16&&\kern4pt\BoardEn{appended corner coefficient}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}副乘次得上之減積數。}\par Multiply the next by the side to get the volume to subtract, at the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1863}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 實}&1,863&.2&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{192}&&\kern4pt\BoardZh{從方}&192&&\kern4pt\BoardEn{appended linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{從隅}&16&&\kern4pt\BoardEn{appended corner coefficient}\cr
}{150pt}{{\color{black!70}方隅皆不可超進，乃約實，置商六寸。}\par Neither the linear nor the corner coefficient can skip or advance, so estimate from the dividend and set out 6 cun as the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{寸\ 商}&6&&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{1863}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 實}&1,863&.2&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{192}&&\kern4pt\BoardZh{從方}&192&&\kern4pt\BoardEn{appended linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{從隅}&16&&\kern4pt\BoardEn{appended corner coefficient}\cr
}{150pt}{{\color{black!70}約實至首，商六寸，生隅入方。}\par Estimate from the first place of the dividend. The quotient is 6 cun. Multiply the corner coefficient by it and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{寸\ 商}&6&&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{1813}&\RodFrac{2}&\kern4pt\BoardZh{實}&1,813&.2&\kern4pt\BoardEn{dividend}\cr
\RodInt{288}&&\kern4pt\BoardZh{方}&288&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以方命商除實。}\par Apply the quotient to the linear coefficient and subtract from the dividend.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{寸\ 商}&6&&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{135}&\RodFrac{2}&\kern4pt\BoardZh{實}&135&.2&\kern4pt\BoardEn{dividend}\cr
\RodInt{288}&&\kern4pt\BoardZh{方}&288&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}又以商生隅入方。}\par Again multiply the corner coefficient by the quotient and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&&\kern4pt\BoardZh{寸\ 商}&6&&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{135}&\RodFrac{2}&\kern4pt\BoardZh{實}&135&.2&\kern4pt\BoardEn{dividend}\cr
\RodInt{384}&&\kern4pt\BoardZh{方}&384&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}方一退，隅再退。}\par The linear coefficient moves back once, the corner coefficient twice.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{3}&\kern4pt\BoardZh{寸\ 商}&6&.3&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{135}&\RodFrac{2}&\kern4pt\BoardZh{實}&135&.2&\kern4pt\BoardEn{dividend}\cr
\RodInt{383}&&\kern4pt\BoardZh{方}&383&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}約實，續商三分，以續商生隅八分。}\par Estimate from the dividend. The continued quotient is 3 fen. Multiply the corner coefficient by the continued quotient and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{3}&\kern4pt\BoardZh{寸\ 商}&6&.3&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{135}&\RodFrac{2}&\kern4pt\BoardZh{實}&135&.2&\kern4pt\BoardEn{dividend}\cr
\RodInt{3888}&&\kern4pt\BoardZh{方}&3,888&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以方命續商除實。}\par Apply the continued quotient to the linear coefficient and subtract from the dividend.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{3}&\kern4pt\BoardZh{寸\ 商}&6&.3&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{18}&\RodFrac{56}&\kern4pt\BoardZh{寸}&18&.56&\kern4pt\BoardEn{cun}\cr
\RodInt{3888}&&\kern4pt\BoardZh{寸}&3,888&&\kern4pt\BoardEn{cun}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以續商又生隅入方。}\par Again multiply the corner coefficient by the continued quotient and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{3}&\kern4pt\BoardZh{寸\ 商}&6&.3&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{18}&\RodFrac{56}&\kern4pt\BoardZh{實}&18&.56&\kern4pt\BoardEn{dividend}\cr
\RodInt{3936}&&\kern4pt\BoardZh{方}&3,936&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}方一退，隅再退。}\par The linear coefficient moves back once, the corner coefficient twice.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{3}&\kern4pt\BoardZh{寸\ 商}&6&.3&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{18}&\RodFrac{56}&\kern4pt\BoardZh{實}&18&.56&\kern4pt\BoardEn{dividend}\cr
\RodInt{3436}&&\kern4pt\BoardZh{方}&3,436&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}約實，又續商五厘。}\par Estimate from the dividend. The next continued quotient is 5 li.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{35}&\kern4pt\BoardZh{寸\ 商}&6&.35&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{18}&\RodFrac{56}&\kern4pt\BoardZh{實}&18&.56&\kern4pt\BoardEn{dividend}\cr
\RodInt{3936}&&\kern4pt\BoardZh{方}&3,936&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以續商生隅入方。}\par Multiply the corner coefficient by the continued quotient and add it into the linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{35}&\kern4pt\BoardZh{寸\ 商}&6&.35&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{18}&\RodFrac{56}&\kern4pt\BoardZh{實}&18&.56&\kern4pt\BoardEn{dividend}\cr
\RodInt{1}&\RodFrac{16}&\kern4pt\BoardZh{寸\ 不及}&1&.16&\kern4pt\BoardEn{cun, falls short by}\cr
\RodInt{3944}&&\kern4pt\BoardZh{方}&3,944&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{16}&&\kern4pt\BoardZh{隅}&16&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}以續商命方除實。}\par Apply the continued quotient to the linear coefficient and subtract from the dividend.}}%
}{The rows are the root, the dividend, the linear coefficient and the corner coefficient. Of the last two the rods give only the figures, and their places move with the root. {[this edition: frame 4, row 2: the calculation gives 1,863.2; frame 7, row 3: 384; frame 11, row 3: 3,936; in the sentence of frame 7, 八分 is a slip for 入方]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{6}&\RodFrac{35}&\kern4pt\BoardZh{益}&6&.35&\kern4pt\BoardEn{made up}\cr
\RodInt{5}&&\kern4pt\BoardZh{益厘}&5&&\kern4pt\BoardEn{li made up}\cr
\RodInt{6}&\RodFrac{4}&\kern4pt\BoardZh{基}&6&.4&\kern4pt\BoardEn{starting value}\cr
\RodInt{12}&&\kern4pt\BoardZh{原底寸}&12&&\kern4pt\BoardEn{original base, in cun}\cr
}{150pt}{{\color{black!70}造斛盡無厘，又益厘為分，基乘底得後上。}\par In making a hu no li are left over, so add li to make up a fen. Multiply the base by the starting value to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip8.6pt\hfil#&#\hfil&#\hfil\hskip8.6pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip36.3pt\hfil#&#\hfil&#\hfil\hskip36.3pt}{\RodInt{76}&\RodFrac{8}&&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&76&.8&&\multispan3\kern14pt\hfil\BoardEn{top}\hfil\cr
\RodInt{6}&\RodFrac{4}&&\multispan3\kern14pt\hfil\BoardZh{副基}\hfil&6&.4&&\multispan3\kern14pt\hfil\BoardEn{side, starting value}\hfil\cr
\RodInt{6}&\RodFrac{4}&&\multispan3\kern14pt\hfil\BoardZh{次基}\hfil&6&.4&&\multispan3\kern14pt\hfil\BoardEn{next, starting value}\hfil\cr
}{190pt}{{\color{black!70}副次基自乘得下，上下相併，得後圖上數。}\par Square the starting value, at the side and next, to get the bottom. Add the top and bottom to get the top number in the next diagram.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt}{\RodInt{117}&\RodFrac{76}&&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&117&.76&&\multispan3\kern14pt\hfil\BoardEn{top}\hfil\cr
\RodInt{144}&&\kern4pt\BoardZh{底方}&\multispan3\kern14pt\hfil\BoardZh{副}\hfil&144&&\kern4pt\BoardEn{side of the base}&\multispan3\kern14pt\hfil\BoardEn{side}\hfil\cr
\RodInt{12}&&&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&12&&&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
\RodInt{12}&&&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&12&&&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}底方自乘得底方冪，併上為法。}\par Square the side of the base to get the square of the base side. Add it to the top for the divisor.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{4167}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 實}&4,167&.2&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{261}&\RodFrac{76}&\kern4pt\BoardZh{法}&261&.76&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}實如法除之，得泛深。}\par Divide the dividend by the divisor to get the general depth.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15}&\RodFrac{42}&\kern4pt\BoardZh{得深之寸}&15&.42&\kern4pt\BoardEn{cun of the depth found}\cr
\RodInt{6}&\RodFrac{4}&\kern4pt\BoardZh{方口}&6&.4&\kern4pt\BoardEn{side of the mouth}\cr
\RodInt{36}&&\kern4pt\BoardZh{寸冪加}&36&&\kern4pt\BoardEn{square cun, added}\cr
}{150pt}{{\color{black!70}自基數變至此，除得一尺五寸九分二厘為深，尚在加意數十六寸以下，故累加口方又求。}\par The numbers have been changed from the starting value up to this point. The division gives 1 chi 5 cun 9 fen 2 li for the depth, still under the 16 cun set at will. So add to the side of the mouth step by step and seek again.}}%
}{{[this edition: frame 5, row 1: the calculation gives 15.92; in its sentence, 加意 is a slip for 如意]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10}&&\kern4pt\BoardZh{寸\ 口方}&10&&\kern4pt\BoardEn{cun, side of the mouth}\cr
\RodInt{10}&&\kern4pt\BoardZh{寸\ 口方}&10&&\kern4pt\BoardEn{cun, side of the mouth}\cr
\RodInt{10}&&\kern4pt\BoardZh{寸\ 口方}&10&&\kern4pt\BoardEn{cun, side of the mouth}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底方}&12&&\kern4pt\BoardEn{cun, side of the base}\cr
}{150pt}{{\color{black!70}累加得口方，自乘得後圖上，方乘底方得後圖副。}\par Adding step by step gives the side of the mouth. Square it to get the top of the next diagram. Multiply it by the side of the base to get the side of the next diagram.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.5pt\hfil#&#\hfil&#\hfil\hskip12.5pt}{\RodInt{100}&&\kern4pt\BoardZh{寸}&&&&100&&\kern4pt\BoardEn{cun}&&&\cr
\RodInt{120}&&\kern4pt\BoardZh{寸}&\multispan3\kern14pt\hfil\BoardZh{副}\hfil&120&&\kern4pt\BoardEn{cun}&\multispan3\kern14pt\hfil\BoardEn{side}\hfil\cr
\RodInt{12}&&\kern4pt\BoardZh{底}&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&12&&\kern4pt\BoardEn{base}&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
\RodInt{12}&&\kern4pt\BoardZh{底}&\multispan3\kern14pt\hfil\BoardZh{下}\hfil&12&&\kern4pt\BoardEn{base}&\multispan3\kern14pt\hfil\BoardEn{bottom}\hfil\cr
}{190pt}{{\color{black!70}上併副得後圖副，底自乘得後圖上。}\par Add the top to the side to get the side of the next diagram. Square the base to get the top of the next diagram.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip4.3pt\hfil#&#\hfil&#\hfil\hskip4.3pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip7.9pt\hfil#&#\hfil&#\hfil\hskip7.9pt}{\RodInt{144}&&&\multispan3\kern14pt\hfil\BoardZh{上}\hfil&144&&&\multispan3\kern14pt\hfil\BoardEn{top}\hfil\cr
\RodInt{22}&&&\multispan3\kern14pt\hfil\BoardZh{副}\hfil&22&&&\multispan3\kern14pt\hfil\BoardEn{side}\hfil\cr
\RodInt{364}&&\kern4pt\BoardZh{法}&\multispan3\kern14pt\hfil\BoardZh{次}\hfil&364&&\kern4pt\BoardEn{divisor}&\multispan3\kern14pt\hfil\BoardEn{next}\hfil\cr
}{190pt}{{\color{black!70}上併副得次為法。}\par Add the top to the side to get the next, the divisor.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{11}&\RodFrac{44}&\kern4pt\BoardZh{寸\ 商}&11&.44&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{4167}&\RodFrac{2}&\kern4pt\BoardZh{實}&4,167&.2&\kern4pt\BoardEn{dividend}\cr
\RodInt{364}&&\kern4pt\BoardZh{法}&364&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}以法除前斛積圖內實，得商為斛深。}\par Divide the dividend in the earlier diagram of the hu volume by the divisor. The quotient is the depth of the hu.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15}&\RodFrac{92}&\kern4pt\BoardZh{寸\ 深}&15&.92&\kern4pt\BoardEn{cun, depth}\cr
\RodInt{1}&\RodFrac{44}&\kern4pt\BoardZh{寸}&1&.44&\kern4pt\BoardEn{cun}\cr
}{150pt}{{\color{black!70}兩等斛深。}\par The depths of the 2 kinds of hu.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip17.2pt\hfil#&#\hfil&#\hfil\hskip17.2pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip22.4pt\hfil#&#\hfil&#\hfil\hskip22.4pt}{&&&\multispan3\kern14pt\hfil\BoardZh{方斛一隻}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{a square hu}\hfil\cr
\RodInt{14}&&\kern4pt\BoardZh{寸\ 口方}&&&&14&&\kern4pt\BoardEn{cun, side of the mouth}&&&\cr
\RodInt{14}&\RodFrac{92}&\kern4pt\BoardZh{寸\ 深}&&&&14&.92&\kern4pt\BoardEn{cun, depth}&&&\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底方}&&&&12&&\kern4pt\BoardEn{cun, side of the base}&&&\cr
}{190pt}{{\color{black!70}答數。}\par The answer.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip21.5pt\hfil#&#\hfil&#\hfil\hskip21.5pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip34.8pt\hfil#&#\hfil&#\hfil\hskip34.8pt}{&&&\multispan3\kern14pt\hfil\BoardZh{方斛又一隻}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{another square hu}\hfil\cr
\RodInt{10}&&\kern4pt\BoardZh{寸\ 口方}&&&&10&&\kern4pt\BoardEn{cun, side of the mouth}&&&\cr
\RodInt{1}&\RodFrac{45}&\kern4pt\BoardZh{寸\ 深}&&&&1&.45&\kern4pt\BoardEn{cun, depth}&&&\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底方}&&&&12&&\kern4pt\BoardEn{cun, side of the base}&&&\cr
}{190pt}{{\color{black!70}答數。}\par The answer.}}%
}{{[this edition: frame 4, row 1: the calculation gives 11.45; frame 5, row 2: 11.45; frame 6, row 2: 6.4; frame 6, row 3: 15.92; frame 7, row 3: 11.45]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip12.9pt\hfil#&#\hfil&#\hfil\hskip12.9pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip37.3pt\hfil#&#\hfil&#\hfil\hskip37.3pt}{&&&\multispan3\kern14pt\hfil\BoardZh{求圓斛}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{to find the round hu}\hfil\cr
\RodInt{4}&&\kern4pt\BoardZh{因數}&&&&4&&\kern4pt\BoardEn{multiplier}&&&\cr
\RodInt{4166}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 前積}&&&&4,166&.2&\kern4pt\BoardEn{cun, earlier volume}&&&\cr
\RodInt{16668}&\RodFrac{3}&\kern4pt\BoardZh{奇寸}&&&&16,668&.3&\kern4pt\BoardEn{reserve, in cun}&&&\cr
}{190pt}{{\color{black!70}因數乘前積為寄。}\par Multiply the earlier volume by the multiplier for the reserve.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3}&&\kern4pt\BoardZh{常用因率}&3&&\kern4pt\BoardEn{constant multiplying rate}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 如意深}&12&&\kern4pt\BoardEn{cun, depth set at will}\cr
\RodInt{10}&&\kern4pt\BoardZh{寸\ 如意底徑}&10&&\kern4pt\BoardEn{cun, base diameter set at will}\cr
}{150pt}{{\color{black!70}因率乘如意深數為從隅。}\par Multiply the depth set at will by the multiplying rate for the appended corner coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{36}&&\kern4pt\BoardZh{從隅}&36&&\kern4pt\BoardEn{appended corner coefficient}\cr
\RodInt{10}&&\kern4pt\BoardZh{底}&10&&\kern4pt\BoardEn{base}\cr
}{150pt}{{\color{black!70}從隅乘如意底數為從方。}\par Multiply the base set at will by the appended corner coefficient for the appended linear coefficient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{360}&&\kern4pt\BoardZh{寸\ 從方}&360&&\kern4pt\BoardEn{cun, appended linear coefficient}\cr
\RodInt{10}&&\kern4pt\BoardZh{底}&10&&\kern4pt\BoardEn{base}\cr
}{150pt}{{\color{black!70}從方乘底為減積。}\par Multiply the base by the appended linear coefficient for the volume to subtract.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3600}&&\kern4pt\BoardZh{減積}&3,600&&\kern4pt\BoardEn{volume to subtract}\cr
\multispan3\BoardStrut\hfil\BoardZh{寸率}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{rate in cun}\hfil\cr
\RodInt{16663}&\RodFrac{8}&\kern4pt\BoardZh{圓寄}&16,663&.8&\kern4pt\BoardEn{reserve for the round hu}\cr
}{150pt}{{\color{black!70}以減積損圖奇，得寸實。}\par Subtract the volume to subtract from the reserve for the round hu to get the dividend in cun.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13068}&\RodFrac{8}&\kern4pt\BoardZh{寸\ 實}&13,068&.8&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{360}&&\kern4pt\BoardZh{寸\ 從方}&360&&\kern4pt\BoardEn{cun, appended linear coefficient}\cr
\RodInt{36}&&\kern4pt\BoardZh{從隅}&36&&\kern4pt\BoardEn{appended corner coefficient}\cr
}{150pt}{{\color{black!70}進退開除得商。}\par Advance, move back, extract, and subtract to get the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{14}&\RodFrac{7}&\kern4pt\BoardZh{寸\ 商}&14&.7&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{972}&\RodFrac{8}&\kern4pt\BoardZh{實}&972&.8&\kern4pt\BoardEn{dividend}\cr
\RodInt{2}&\RodFrac{44}&\kern4pt\BoardZh{不及}&2&.44&\kern4pt\BoardEn{falls short by}\cr
\RodInt{13932}&&\kern4pt\BoardZh{方}&13,932&&\kern4pt\BoardEn{linear coefficient}\cr
\RodInt{36}&&\kern4pt\BoardZh{隅}&36&&\kern4pt\BoardEn{corner coefficient}\cr
}{150pt}{{\color{black!70}益不及以就商為基。}\par Make up what falls short to bring the quotient to a round number for the starting value.}}%
}{In the last frame the rows are the root, the dividend left after 14 cun, what falls short, the linear coefficient and the corner coefficient, of which the rods give only the figures. {[this edition: frame 1, row 3: the text has 4,167.2; frame 1, row 4: the calculation gives 16,668.8; frame 5, row 3: 16,668.8; 奇 is a slip for 寄, and in the sentence of frame 5, 圖 for 圓]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{14}&\RodFrac{7}&\kern4pt\BoardZh{口徑基}&14&.7&\kern4pt\BoardEn{mouth diameter, starting value}\cr
\RodInt{10}&&\kern4pt\BoardZh{寸\ 底徑}&10&&\kern4pt\BoardEn{cun, base diameter}\cr
\RodInt{24}&\RodFrac{7}&\kern4pt\BoardZh{口底和}&24&.7&\kern4pt\BoardEn{sum of mouth and base}\cr
\RodInt{0}&\RodFrac{7}&\kern4pt\BoardZh{寸\ 如意}&0&.7&\kern4pt\BoardEn{cun, set at will}\cr
}{150pt}{{\color{black!70}基併底為和，如意差減和得餘。}\par Add the base to the starting value for the sum. Subtract the difference set at will from the sum to get the remainder.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{24}&&\kern4pt\BoardZh{寸\ 餘}&24&&\kern4pt\BoardEn{cun, remainder}\cr
\RodInt{2}&&\kern4pt\BoardZh{半法}&2&&\kern4pt\BoardEn{divisor for halving}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底徑}&12&&\kern4pt\BoardEn{cun, base diameter}\cr
\RodInt{0}&\RodFrac{7}&\kern4pt\BoardZh{差}&0&.7&\kern4pt\BoardEn{difference}\cr
}{150pt}{{\color{black!70}半餘為底徑，差併底徑為口徑。}\par Halve the remainder for the base diameter. Add the difference to the base diameter for the mouth diameter.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{152}&\RodFrac{4}&\kern4pt\BoardZh{寸\ 上}&152&.4&\kern4pt\BoardEn{cun, top}\cr
\RodInt{12}&&\kern4pt\BoardZh{底徑}&12&&\kern4pt\BoardEn{base diameter}\cr
\RodInt{12}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 口徑}&12&.2&\kern4pt\BoardEn{cun, mouth diameter}\cr
}{150pt}{{\color{black!70}口底相乘得上。}\par Multiply the mouth and base together to get the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{152}&\RodFrac{4}&\kern4pt\BoardZh{寸\ 上}&152&.4&\kern4pt\BoardEn{cun, top}\cr
\RodInt{161}&\RodFrac{29}&\kern4pt\BoardZh{寸\ 口冪}&161&.29&\kern4pt\BoardEn{cun, square of the mouth}\cr
\RodInt{12}&\RodFrac{2}&\kern4pt\BoardZh{口徑}&12&.2&\kern4pt\BoardEn{mouth diameter}\cr
\RodInt{12}&\RodFrac{7}&\kern4pt\BoardZh{口徑}&12&.7&\kern4pt\BoardEn{mouth diameter}\cr
}{150pt}{{\color{black!70}口徑自乘得口冪，口冪併上得後上。}\par Square the mouth diameter to get the mouth square. Add the mouth square to the top to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{313}&\RodFrac{69}&\kern4pt\BoardZh{寸\ 上}&313&.69&\kern4pt\BoardEn{cun, top}\cr
\RodInt{123}&&\kern4pt\BoardZh{寸\ 底冪}&123&&\kern4pt\BoardEn{cun, square of the base}\cr
\RodInt{12}&&\kern4pt\BoardZh{底徑}&12&&\kern4pt\BoardEn{base diameter}\cr
\RodInt{12}&&\kern4pt\BoardZh{底徑}&12&&\kern4pt\BoardEn{base diameter}\cr
}{150pt}{{\color{black!70}底得自乘得底冪，底冪併上得後。}\par Square the base diameter to get the base square. Add the base square to the top to get the next.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{457}&\RodFrac{69}&\kern4pt\BoardZh{寸\ 上}&457&.69&\kern4pt\BoardEn{cun, top}\cr
\RodInt{3}&&\kern4pt\BoardZh{因率}&3&&\kern4pt\BoardEn{multiplying rate}\cr
\RodInt{1373}&\RodFrac{07}&\kern4pt\BoardZh{法}&1,373&.07&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}三因上得法。}\par Multiply the top by 3 to get the divisor.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{17688}&&\kern4pt\BoardZh{寸\ 圓寄}&17,688&&\kern4pt\BoardEn{cun, reserve for the round hu}\cr
\RodInt{1373}&\RodFrac{07}&\kern4pt\BoardZh{寸\ 法}&1,373&.07&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{{\color{black!70}法除實得商。}\par Divide the dividend by the divisor to get the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&\RodFrac{1}&\kern4pt\BoardZh{寸\ 商}&12&.1&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{054}&\RodFrac{653}&\kern4pt\BoardZh{寸\ 餘實}&054&.653&\kern4pt\BoardEn{cun, remaining dividend}\cr
\RodInt{1373}&\RodFrac{07}&\kern4pt\BoardZh{寸\ 法}&1,373&.07&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{{\color{black!70}法退續商。}\par The divisor moves back. Continue the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&\RodFrac{14}&\kern4pt\BoardZh{寸\ 商}&12&.14&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{054}&\RodFrac{643}&\kern4pt\BoardZh{寸\ 餘實}&054&.643&\kern4pt\BoardEn{cun, remaining dividend}\cr
\RodInt{0}&\RodFrac{2698}&\kern4pt\BoardZh{寸\ 不及}&0&.2698&\kern4pt\BoardEn{cun, falls short by}\cr
\RodInt{1373}&\RodFrac{07}&\kern4pt\BoardZh{寸\ 法}&1,373&.07&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{{\color{black!70}實不及，收就續商四為斛深。}\par The dividend falls short. Round the continued quotient up to 4 for the depth of the hu.}}%
}{{[this edition: frame 3, row 3: the calculation gives 12.7; frame 4, row 3: 12.7; frame 5, row 2: 144; frame 7, row 1: 16,668.8; frame 9, row 2: 54.653; in the sentence of frame 5, 底得 is a slip for 底徑]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12}&\RodFrac{14}&\kern4pt\BoardZh{斛深}&12&.14&\kern4pt\BoardEn{depth of the hu}\cr
\RodInt{14}&\RodFrac{7}&\kern4pt\BoardZh{寸\ 基}&14&.7&\kern4pt\BoardEn{cun, starting value}\cr
\RodInt{0}&\RodFrac{3}&\kern4pt\BoardZh{寸\ 如意}&0&.3&\kern4pt\BoardEn{cun, set at will}\cr
\RodInt{15}&&\kern4pt\BoardZh{寸\ 口徑}&15&&\kern4pt\BoardEn{cun, mouth diameter}\cr
}{150pt}{{\color{black!70}如意益分，入基為口徑。}\par Add some fen at will into the starting value for the mouth diameter.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1}&&\kern4pt\BoardZh{寸\ 如意差}&1&&\kern4pt\BoardEn{cun, difference set at will}\cr
\RodInt{25}&&\kern4pt\BoardZh{寸\ 和}&25&&\kern4pt\BoardEn{cun, sum}\cr
\RodInt{10}&&\kern4pt\BoardZh{寸\ 底徑}&10&&\kern4pt\BoardEn{cun, base diameter}\cr
\RodInt{15}&&\kern4pt\BoardZh{寸\ 口徑}&15&&\kern4pt\BoardEn{cun, mouth diameter}\cr
}{150pt}{{\color{black!70}底徑併口徑為和，如意立差，損和得餘。}\par Add the base diameter to the mouth diameter for the sum. Set a difference at will and subtract it from the sum to get the remainder.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{24}&&\kern4pt\BoardZh{寸\ 餘}&24&&\kern4pt\BoardEn{cun, remainder}\cr
\RodInt{2}&&\kern4pt\BoardZh{半法}&2&&\kern4pt\BoardEn{divisor for halving}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 得中}&12&&\kern4pt\BoardEn{cun, middle, found}\cr
\RodInt{1}&&\kern4pt\BoardZh{寸\ 差}&1&&\kern4pt\BoardEn{cun, difference}\cr
}{150pt}{{\color{black!70}半餘得中，以差併中為口徑。}\par Halve the remainder to get the middle. Add the difference to the middle for the mouth diameter.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{156}&&\kern4pt\BoardZh{寸\ 上}&156&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{13}&&\kern4pt\BoardZh{寸\ 口徑}&13&&\kern4pt\BoardEn{cun, mouth diameter}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底徑}&12&&\kern4pt\BoardEn{cun, base diameter}\cr
}{150pt}{{\color{black!70}口底相乘得上。}\par Multiply the mouth and base together to get the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{325}&&\kern4pt\BoardZh{寸\ 上}&325&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{169}&&\kern4pt\BoardZh{寸\ 併上}&169&&\kern4pt\BoardEn{cun, added to the top}\cr
\RodInt{13}&&\kern4pt\BoardZh{寸\ 口徑}&13&&\kern4pt\BoardEn{cun, mouth diameter}\cr
\RodInt{13}&&\kern4pt\BoardZh{寸\ 口徑}&13&&\kern4pt\BoardEn{cun, mouth diameter}\cr
}{150pt}{{\color{black!70}口徑自乘得併加上。}\par Square the mouth diameter and add it to the top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{469}&&\kern4pt\BoardZh{寸\ 上}&469&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{144}&&\kern4pt\BoardZh{寸\ 併上}&144&&\kern4pt\BoardEn{cun, added to the top}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底徑}&12&&\kern4pt\BoardEn{cun, base diameter}\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底徑}&12&&\kern4pt\BoardEn{cun, base diameter}\cr
}{150pt}{{\color{black!70}底徑自乘得併又加上。}\par Square the base diameter and add it to the top as well.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{469}&&\kern4pt\BoardZh{寸\ 併得}&469&&\kern4pt\BoardEn{cun, sum found}\cr
\RodInt{3}&&\kern4pt\BoardZh{因率}&3&&\kern4pt\BoardEn{multiplying rate}\cr
\RodInt{1407}&&\kern4pt\BoardZh{法}&1,407&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}三因得數為法。}\par Multiply the result by 3 for the divisor.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16668}&\RodFrac{8}&\kern4pt\BoardZh{寸\ 圓徑}&16,668&.8&\kern4pt\BoardEn{cun, round diameter}\cr
\RodInt{1407}&&\kern4pt\BoardZh{寸\ 法}&1,407&&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{{\color{black!70}以法除圓寄，相商。}\par Divide the reserve for the round hu by the divisor and estimate the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{11}&\RodFrac{847}&\kern4pt\BoardZh{寸\ 商}&11&.847&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{0}&\RodFrac{071}&\kern4pt\BoardZh{寸\ 餘}&0&.071&\kern4pt\BoardEn{cun, remainder}\cr
\RodInt{1407}&&\kern4pt\BoardZh{法}&1,407&&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}餘釐棄之。}\par Discard the li left over.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{11}&\RodFrac{847}&\kern4pt\BoardZh{寸\ 商}&11&.847&\kern4pt\BoardEn{cun, quotient}\cr
\RodInt{0}&\RodFrac{003}&\kern4pt\BoardZh{收}&0&.003&\kern4pt\BoardEn{rounded up}\cr
\RodInt{11}&\RodFrac{34}&\kern4pt\BoardZh{寸\ 圓斛深}&11&.34&\kern4pt\BoardEn{cun, depth of the round hu}\cr
}{150pt}{{\color{black!70}收餘毫得斛深。}\par Round up the hao left over to get the depth of the hu.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip17.2pt\hfil#&#\hfil&#\hfil\hskip17.2pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip20.2pt\hfil#&#\hfil&#\hfil\hskip20.2pt}{&&&\multispan3\kern14pt\hfil\BoardZh{圓斛一隻}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{a round hu}\hfil\cr
\RodInt{12}&\RodFrac{2}&\kern4pt\BoardZh{寸\ 口徑}&&&&12&.2&\kern4pt\BoardEn{cun, mouth diameter}&&&\cr
\RodInt{12}&\RodFrac{14}&\kern4pt\BoardZh{寸\ 深}&&&&12&.14&\kern4pt\BoardEn{cun, depth}&&&\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底徑}&&&&12&&\kern4pt\BoardEn{cun, base diameter}&&&\cr
}{190pt}{{\color{black!70}答數。}\par The answer.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip21.5pt\hfil#&#\hfil&#\hfil\hskip21.5pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip14pt\hskip32.5pt\hfil#&#\hfil&#\hfil\hskip32.5pt}{&&&\multispan3\kern14pt\hfil\BoardZh{圓斛又一隻}\hfil&&&&\multispan3\kern14pt\hfil\BoardEn{another round hu}\hfil\cr
\RodInt{13}&&\kern4pt\BoardZh{寸\ 口徑}&&&&13&&\kern4pt\BoardEn{cun, mouth diameter}&&&\cr
\RodInt{11}&\RodFrac{85}&\kern4pt\BoardZh{寸\ 深}&&&&11&.85&\kern4pt\BoardEn{cun, depth}&&&\cr
\RodInt{12}&&\kern4pt\BoardZh{寸\ 底徑}&&&&12&&\kern4pt\BoardEn{cun, base diameter}&&&\cr
}{190pt}{{\color{black!70}答數。}\par The answer.}}%
}{{[this edition: frame 8: 圓徑 is a slip for 圓寄; frame 10, row 3: the calculation gives 11.85; frame 11, row 2: 12.7]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{100}&&\kern4pt\BoardZh{寸\ 囷上}&100&&\kern4pt\BoardEn{cun, bin, above}\cr
\RodInt{90}&&\kern4pt\BoardZh{寸\ 囷下}&90&&\kern4pt\BoardEn{cun, bin, below}\cr
}{150pt}{{\color{black!70}上下徑相乘得後上。}\par Multiply the upper and lower diameters together to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{9000}&&\kern4pt\BoardZh{寸\ 上}&9,000&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{1000}&&\kern4pt\BoardZh{寸\ 下徑冪}&1,000&&\kern4pt\BoardEn{cun, square of the lower diameter}\cr
\RodInt{100}&&\kern4pt\BoardZh{寸\ 下徑}&100&&\kern4pt\BoardEn{cun, lower diameter}\cr
\RodInt{100}&&\kern4pt\BoardZh{寸\ 上徑}&100&&\kern4pt\BoardEn{cun, upper diameter}\cr
}{150pt}{{\color{black!70}上徑自乘為徑冪，併上得得上。}\par Square the upper diameter for the diameter square. Add it to the top to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{19000}&&\kern4pt\BoardZh{寸\ 上}&19,000&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{8100}&&\kern4pt\BoardZh{下徑冪}&8,100&&\kern4pt\BoardEn{square of the lower diameter}\cr
\RodInt{90}&&\kern4pt\BoardZh{寸\ 下徑}&90&&\kern4pt\BoardEn{cun, lower diameter}\cr
\RodInt{90}&&\kern4pt\BoardZh{寸\ 下徑}&90&&\kern4pt\BoardEn{cun, lower diameter}\cr
}{150pt}{{\color{black!70}下徑自乘為徑冪，併上得後上。}\par Square the lower diameter for the diameter square. Add it to the top to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{27100}&&\kern4pt\BoardZh{寸\ 上得}&27,100&&\kern4pt\BoardEn{cun, top, found}\cr
\RodInt{120}&&\kern4pt\BoardZh{寸\ 囷高}&120&&\kern4pt\BoardEn{cun, height of the bin}\cr
\RodInt{3252000}&&\kern4pt\BoardZh{寸\ 次得}&3,252,000&&\kern4pt\BoardEn{cun, next, found}\cr
\RodInt{12}&&\kern4pt\BoardZh{囷數}&12&&\kern4pt\BoardEn{number of bins}\cr
}{150pt}{{\color{black!70}上乘囷高得得次，次乘囷數後後寄。}\par Multiply the height of the bin by the top to get the next. Multiply the number of bins by the next to get the reserve that follows.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{39024000}&&\kern4pt\BoardZh{寸\ 寄}&39,024,000&&\kern4pt\BoardEn{cun, reserve}\cr
\RodInt{90}&&\kern4pt\BoardZh{寸\ 上徑}&90&&\kern4pt\BoardEn{cun, upper diameter}\cr
\RodInt{80}&&\kern4pt\BoardZh{寸\ 下徑}&80&&\kern4pt\BoardEn{cun, lower diameter}\cr
}{150pt}{{\color{black!70}小囷上下徑相乘得後上。}\par Multiply the upper and lower diameters of the small bin together to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{7200}&&\kern4pt\BoardZh{寸\ 上}&7,200&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{8100}&&\kern4pt\BoardZh{寸\ 副得}&8,100&&\kern4pt\BoardEn{cun, side, found}\cr
\RodInt{90}&&\kern4pt\BoardZh{寸\ 上徑}&90&&\kern4pt\BoardEn{cun, upper diameter}\cr
\RodInt{90}&&\kern4pt\BoardZh{寸\ 上徑}&90&&\kern4pt\BoardEn{cun, upper diameter}\cr
}{150pt}{{\color{black!70}上徑自乘得副，以副併上得後上。}\par Square the upper diameter to get the side. Add the side to the top to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15300}&&\kern4pt\BoardZh{寸\ 上}&15,300&&\kern4pt\BoardEn{cun, top}\cr
\RodInt{6400}&&\kern4pt\BoardZh{寸\ 副得}&6,400&&\kern4pt\BoardEn{cun, side, found}\cr
\RodInt{80}&&\kern4pt\BoardZh{寸\ 下徑}&80&&\kern4pt\BoardEn{cun, lower diameter}\cr
\RodInt{80}&&\kern4pt\BoardZh{寸\ 下徑}&80&&\kern4pt\BoardEn{cun, lower diameter}\cr
}{150pt}{{\color{black!70}下徑自乘得副，併上得後上。}\par Square the lower diameter to get the side. Add it to the top to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21700}&&\kern4pt\BoardZh{上}&21,700&&\kern4pt\BoardEn{top}\cr
\RodInt{100}&&\kern4pt\BoardZh{副}&100&&\kern4pt\BoardEn{side}\cr
\RodInt{2170000}&&\kern4pt\BoardZh{次}&2,170,000&&\kern4pt\BoardEn{next}\cr
\RodInt{13}&&\kern4pt\BoardZh{下}&13&&\kern4pt\BoardEn{bottom}\cr
}{150pt}{{\color{black!70}以上乘副得次，次乘下得後上。}\par Multiply the side by the top to get the next. Multiply the bottom by the next to get the next top.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{28210000}&&\kern4pt\BoardZh{寸\ 上得}&28,210,000&&\kern4pt\BoardEn{cun, top, found}\cr
\RodInt{39024000}&&\kern4pt\BoardZh{寸\ 寄}&39,024,000&&\kern4pt\BoardEn{cun, reserve}\cr
\RodInt{67234000}&&\kern4pt\BoardZh{寸\ 實}&67,234,000&&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{4167}&\RodFrac{1}&\kern4pt\BoardZh{寸\ 斛積}&4,167&.1&\kern4pt\BoardEn{cun, volume of the hu}\cr
\RodInt{2}&&&2&&\cr
}{150pt}{{\color{black!70}上併寄為實，二因斛為法。}\par Add the reserve to the top for the dividend. Twice the hu is the divisor.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&\kern4pt\BoardZh{石\ 商}&0&&\kern4pt\BoardEn{dan, quotient}\cr
\RodInt{67234000}&\RodFrac{0}&\kern4pt\BoardZh{寸\ 實}&67,234,000&.0&\kern4pt\BoardEn{cun, dividend}\cr
\RodInt{8334}&\RodFrac{4}&\kern4pt\BoardZh{寸\ 法}&8,334&.4&\kern4pt\BoardEn{cun, divisor}\cr
}{150pt}{{\color{black!70}法除實得商。}\par Divide the dividend by the divisor to get the quotient.}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\multispan3\BoardStrut\hfil\BoardZh{大小二十五囷米總數}\hfil&\multispan3\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hfil\BoardEn{total of the rice of the 25 bins, large and small}\hfil\cr
\RodInt{8067}&\RodFrac{047417}&\kern4pt\BoardZh{商}&8,067&.047417&\kern4pt\BoardEn{quotient}\cr
\RodInt{0}&\RodFrac{0005792}&\kern4pt\BoardZh{寸\ 不及}&0&.0005792&\kern4pt\BoardEn{cun, falls short by}\cr
\RodInt{8334}&\RodFrac{4}&\kern4pt\BoardZh{法}&8,334&.4&\kern4pt\BoardEn{divisor}\cr
}{150pt}{{\color{black!70}其商即囷米，方圓四斛皆同得此數。}\par This quotient is the rice in the bins. The 4 hu, square and round, all give this same number.}}%
}{What falls short in the last frame belongs to the quotient 8,067.047418, the answer of the problem. {[this edition: frame 2: 下徑冪 is a slip for 上徑冪; frame 9, row 4: the text has 4,167.2]}}
\UnitEnd{shushu-061.12}{61.12}{《數學九章》卷九上}{Mathematical Treatise in Nine Sections, Volume 9, Part 1}
\Chapter{19}{卷九下}{Volume 9, Part 2. Market Exchange (\emph{shiyi})}{Volume 9, Part 2. Market Exchange (shiyi)}{Volume 9, Part 2. Market Exchange (\emph{shiyi})}
\Unit{shushu-062.1}{62.1}{欽定四庫全書。《數學九章》卷九下，宋·秦九韶撰。市易。}{Imperially Commissioned Complete Library of the Four Treasuries. Mathematical Treatise in Nine Sections, Volume 9, Part 2. Written by Qin Jiushao of the Song. Market Exchange}
\Problem{77}{Finding the Principal of a Pawn Loan}
\UnitHead{shushu-062.2}{62.2}{推求典本}{Finding the Principal of a Pawn Loan}
\Unit{shushu-062.3}{62.3}{問：典庫今年二月二十九日，有人取觧一號。主家聽得當事共筭本息一百六十貫八百三十二文，稱係前嵗頭臘月半觧去，月息二分二釐。欲知原本幾何？答曰：本一百二十貫文。}{Question: At a pawnshop, on the 29th day of the 2nd month this year, someone redeems one numbered pledge. The owner hears the clerk reckon the principal and interest together at 160 guan 832 wen. The clerk says the loan was taken out midway through the next-to-last month of the year before last, at a monthly interest of 2 fen 2 li. One wishes to know how much the original principal was. Answer: The principal was 120 guan of cash.}
\Unit{shushu-062.4}{62.4}{術曰：以粟米求之。置積日，乘息分數，增三百，為法；以三百乘共錢，為寔。寔如法而一，得本。}{Method: Seek it by Millet and Hulled Grain. Set out the accumulated days, multiply by the fractional interest rate, and add 300 for the divisor. Multiply the total cash by 300 for the dividend. Divide the dividend by the divisor to get the principal.}
\Unit{shushu-062.5}{62.5}{草曰：置前年頭臘月半，係四十五日，并去年三百六十，又加今年五十九日，共得四百六十四日，為積日。乘息二分二釐，得一百二十文八釐；增三百文，得四百二文八釐，為法。以三百文乘共錢一百六十貫八百三十二文，得四萬八千二百四十九貫六百文，為寔。如法而一，得一百二十貫文，為原本。}{Working: Set out the time from the middle of the next-to-last month of the year before last, which is 45 days. Add last year's 360 days and this year's 59 days to get 464 accumulated days. Multiply by the interest of 2 fen 2 li to get 120 wen 8 li {\zhsmall [this edition: 102 wen 8 li]}. Add 300 wen to get 402 wen 8 li for the divisor. Multiply the total cash, 160 guan 832 wen, by 300 wen to get 48,249 guan 600 wen for the dividend. Divide by the divisor to get 120 guan of cash for the original principal.}
\Unit{shushu-062.6}{62.6}{按：題意謂前年十一月半典錢，去年未取，今年二月二十九日取去，按日計利，共合本息錢一十六千八百三十二文，月息每千二十二文，問本錢若干。法當以積日乗息二十二文，以三十日除之，得一千文之共息；加一千文，為一千文之本息共数。然後置今本息共數，以一千乗之，一千之本息共數除之，即得今本錢數。草中以十文為本，以二分二厘為息，不以三十除之為共息，而以三十乗十文，得三百為本，其理一也。}{[Siku editors: The question means that someone borrowed cash on a pledge in the middle of the 11th month of the year before last, did not redeem it last year, and redeemed it on the 29th day of the 2nd month this year. Interest is reckoned by the day. Principal and interest together come to 16,832 wen {\zhsmall [this edition: 160,832]}, and the monthly interest is 22 wen on every 1,000. The question is how much the principal was. Multiply the accumulated days by the interest of 22 wen and divide by 30 days to get the total interest on 1,000 wen. Add 1,000 wen for the total principal and interest on 1,000 wen. Then set out the present total of principal and interest, multiply it by 1,000, and divide by the total principal and interest on 1,000. This gives the amount of the principal here. The working takes 10 wen as the principal and 2 fen 2 li as the interest. Instead of dividing by 30 for the total interest, it multiplies 10 wen by 30 to get 300 for the principal. The reasoning is the same.]}
\UnitTag{shushu-062.7}{62.7}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{15}&&&15&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{360}&&&360&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{29}&&&29&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{464}&&&464&&\cr
\RodInt{0}&\RodFrac{22}&&0&.22&\cr
\RodInt{102}&\RodFrac{08}&&102&.08&\cr
\RodInt{300}&&&300&&\cr
\RodInt{402}&\RodFrac{08}&&402&.08&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{300}&&&300&&\cr
\RodInt{160832}&&&160,832&&\cr
\RodInt{43249100}&&&43,249,100&&\cr
\RodInt{402}&\RodFrac{09}&&402&.09&\cr
}{150pt}{}}%
}{First the days: of the eleventh and twelfth months, of the year between, and of the first and second months. Then the 464 days, the interest, their product, the 300 and the sum. Then the 300, the money in wen, their product and the divisor. {[this edition: frame 3, row 3: the text has 48,249,600; frame 3, row 4: 402.08]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{00}&&&00&&\cr
\RodInt{48249600}&&&48,249,600&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{000}&&&000&&\cr
\RodInt{48249600}&&&48,249,600&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0000}&&&0000&&\cr
\RodInt{48249600}&&&48,249,600&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{00000}&&&00000&&\cr
\RodInt{48249600}&&&48,249,600&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{100000}&&&100,000&&\cr
\RodInt{48249600}&&&48,249,600&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{100000}&&&100,000&&\cr
\RodInt{8041600}&&&8,041,600&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{120000}&&&120,000&&\cr
\RodInt{8041600}&&&8,041,600&&\cr
\RodInt{40203}&&&40,203&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{120000}&&&120,000&&\cr
\RodInt{000000}&&&000000&&\cr
\RodInt{40208}&&&40,208&&\cr
}{150pt}{}}%
}{The rows are the quotient, the dividend and the divisor. The divisor is 402.08; its rods move to the left and back with the quotient. {[this edition: frame 7, row 3: the calculation gives 40,208]}}
\Problem{78}{Finding How Much Rice Was Bought}
\UnitHead{shushu-062.8}{62.8}{推知糴數}{Finding How Much Rice Was Bought}
\Unit{shushu-062.9}{62.9}{問：和糴三百萬貫，求石數。聞每石牙錢三十文，糴埸量米折支牙人所得；毎石出牽錢八百，牙人量米四石六斗八合，折與牽頭。欲知米數、石價、牙錢、米、牽錢各幾何？}{Question: 3,000,000 guan go to a ``harmonious purchase.'' Find the number of dan. It is said that the broker's fee is 30 wen per dan. The purchasing depot measures out rice in payment of what the broker is due. The carrier's fee is 800 per dan, and the broker measures out 4 dan 6 dou 8 ge of rice to pay the head carrier in kind. One wishes to know how much each comes to: the amount of rice bought, the price per dan, the broker's fee in cash, the rice for that fee, and the carrier's fee.}
\Unit{shushu-062.10}{62.10}{按：題意買米共用錢三十億，每石牙錢三十文，共牙錢折米給之；共折米每石牽錢八百文，共牽錢牙人又折米四石六斗零八合給之。求各數。}{[Siku editors: The question means that 3,000,000,000 in cash is spent on the rice. The broker's fee is 30 wen per dan, and the full fee is paid to the broker in an equivalent amount of rice. On the rice paid in this way, the carrier's fee is 800 wen per dan. The broker in turn pays the full carrier's fee in an equivalent amount of rice, 4 dan 6 dou 0 sheng 8 ge. Find each of the amounts.]}
\Unit{shushu-062.11}{62.11}{答曰：糴到米一十二萬石，石價二十五貫文，牙錢三千六百貫文，折米一百四十四石，牽錢一百一十五貫二百文。}{Answer: 120,000 dan of rice is bought, at 25 guan of cash per dan. The broker's fee is 3,600 guan of cash, equivalent to 144 dan of rice, and the carrier's fee is 115 guan 200 wen.}
\Unit{shushu-062.12}{62.12}{術曰：以商功求之，率變入之。置糴本、牙錢、牽錢相乘，為寔；以牽米為隅，開連枝立方，得石價。以價除本，得糴到米。以牙錢乘米，得縂牙錢；以價除之，得牙米。以牽錢乘牙米，得共牽錢。}{Method: Seek it by Assessing Labor, entering it by rate conversion. Set out the purchase principal, the broker's fee, and the carrier's fee, and multiply them together for the dividend. Use the carrier's rice for the corner coefficient and extract the linked-branch cube root to get the price per dan. Divide the principal by the price to get the amount of rice bought. Multiply that amount by the broker's fee to get the total broker's fee. Divide this by the price to get the broker's rice. Multiply the broker's rice by the carrier's fee to get the total carrier's fee.}
\Unit{shushu-062.13}{62.13}{草曰：置糴本三百萬貫，乘牙錢三十文，得九千萬貫文；乘牽錢八百文，得七百二十億萬貫{\zhsmall 按：七百二十億貫，萬字誤。後餘寔内萬字同此。}，為價寔。置牽米四石六斗八合於寔數零文之下，為立方從隅，起歩。歩法常超二位，每超一度，商進之。今隅凡超四度，當於寔上約定首商二十貫。乃以商生隅超四石六斗八合，得九十二貫一百六十文，乃以為亷。又以商生亷，得一百八十四萬三千二百貫，為方。乃以方命上商二十貫除寔，訖，寔餘三百五十一億三千六百萬貫。復以商生隅四石六斗八合入亷，得一百八十四貫三百二十文；又以商生亷加入方内，得五百五十二萬九千六百貫，為方法；復以商又生隅四石六斗八合加入亷，得二百七十六貫四百八十文，為亷法。其方法一退，亷法二退，從隅三退。乃於首商之次約寔，續商五貫。以續商生隅四石六斗八合入亷，得二百九十九貫五百二十文；又以續商生亷入方，得七百二萬七千二百貫。乃命續商五貫除寔，適盡。}{Working: Set out the purchase principal of 3,000,000 guan and multiply by the broker's fee of 30 wen to get 90,000,000 guan of cash. Multiply by the carrier's fee of 800 wen to get 720,000,000,000,000 guan [Siku editors: It should be 72,000,000,000 guan. The character for 10,000 is a mistake. The same applies to the character for 10,000 in the remaining dividend below {\zhsmall [this edition: there it is right]}.] for the price dividend. Set out the carrier's rice, 4 dan 6 dou 8 ge, beneath the single-wen place of the dividend as the appended corner coefficient for the cube, and begin the shifts. The rule for shifting is always to skip 2 places; at each skip, advance the quotient. Here the corner coefficient skips 4 times in all, so estimate 20 guan above the dividend for the first quotient. Multiply the corner coefficient after the skips, 4 dan 6 dou 8 ge, by the quotient to get 92 guan 160 wen, and use it as the edge coefficient. Then multiply the edge coefficient by the quotient to get 1,843,200 guan for the linear coefficient. Multiply this by the upper quotient of 20 guan and subtract from the dividend. This leaves 35,136,000,000 guan in the dividend. Again multiply the corner coefficient of 4 dan 6 dou 8 ge by the quotient and add it into the edge coefficient to get 184 guan 320 wen. Then multiply the edge coefficient by the quotient and add it into the linear coefficient to get 5,529,600 guan for the linear divisor. Once again multiply the corner coefficient of 4 dan 6 dou 8 ge by the quotient and add it into the edge coefficient to get 276 guan 480 wen for the edge divisor. Move the linear divisor back 1 place, the edge divisor 2 places, and the appended corner coefficient 3 places. Then, in the place next to the first quotient, estimate from the dividend a continued quotient of 5 guan. Multiply the corner coefficient of 4 dan 6 dou 8 ge by the continued quotient and add it into the edge coefficient to get 299 guan 520 wen. Then multiply the edge coefficient by the continued quotient and add it into the linear coefficient to get 7,027,200 guan. Use this with the continued quotient of 5 guan to subtract from the dividend. It comes out exactly.}
\Unit{shushu-062.14}{62.14}{所得二十五貫，為毎石米價，以為法；以糴本三百萬貫為寔。寔如法而一，得一十二萬石，為糴到米數。以米數乘牙錢三十，得三千六百貫，為牙錢。以石價二十五貫除牙錢三千六百貫文，得一百四十四石，為糴埸量米折牙錢。以牽錢八百乘牙米一百四十四石，得一百一十五貫二百文，為牽頭得牙人所與牽錢之數。以石價二十五貫文約牽錢一百一十五貫二百文，得四石六斗八合，為牽米折錢。合問。}{The 25 guan found is the price of rice per dan. Use it as the divisor and take the purchase principal of 3,000,000 guan as the dividend. Divide the dividend by the divisor to get 120,000 dan, the amount of rice bought. Multiply that amount by the broker's fee of 30 to get 3,600 guan as the broker's fee. Divide the broker's fee of 3,600 guan of cash by the price of 25 guan per dan to get 144 dan, the rice the purchasing depot measures out in place of the cash fee. Multiply the broker's 144 dan of rice by the carrier's fee of 800 to get 115 guan 200 wen, the amount of the carrier's fee the head carrier receives from the broker. Divide the carrier's fee of 115 guan 200 wen by the price of 25 guan of cash per dan to get 4 dan 6 dou 8 ge, the rice paid to the carrier in place of cash. This agrees with the question.}
\Unit{shushu-062.15}{62.15}{按：此術之意，以立天元一觧之。法：立天元一為米每石之價，以折牽米四石六斗零八合乘之，得四元{\zhsmall 六○八}，為共牽錢。應以每石牽錢八百除之，寄分母代除，得八百分元之四分{\zhsmall 六○八}，為共折給牙人米數。又以天元一乘之，得八百分平方之四分{\zhsmall 六○八}，為共牙錢。應以每石牙錢三十除之，寄分母代除，得三十分又八百分平方之四分{\zhsmall 六○八}，為共米數。又以天元一乗之，得三十分又八百分立方之四分{\zhsmall 六○八}，為共米價，與三百萬貫相等。兩邉各以三十乗之，又以八百乗之，得四立方{\zhsmall 六○八}，與七百二十億貫等。以立方數除兩邉，得一立方，與一百五十六億二千五百萬貫等。置貫數為寔，開立方，得二十五貫，為米每石價數。草中不除，開連枝立方，為除之不能盡者，便於用也。}{[Siku editors: The idea of this method can be explained by setting up the celestial element. The rule is to set up the celestial element as the price of rice per dan. Multiply it by the rice paid to the carrier in place of cash, 4 dan 6 dou 0 sheng 8 ge, to get 4 yuan (608) for the total carrier's fee. This should be divided by the carrier's fee of 800 per dan. Instead of dividing, set that aside as a denominator. This gives 4 parts (608) of the yuan with denominator 800, the total amount of rice paid to the broker in kind. Multiply again by the celestial element to get 4 parts (608) of the square with denominator 800, the total broker's fee. This should be divided by the broker's fee of 30 per dan. Instead of dividing, set that aside as a denominator. This gives 4 parts (608) of the square with denominators 30 and 800, the total amount of rice. Multiply again by the celestial element to get 4 parts (608) of the cube with denominators 30 and 800, the total price of the rice, which equals 3,000,000 guan. Multiply each side by 30 and then by 800 to get 4 cubes (608) equal to 72,000,000,000 guan. Divide both sides by the number of cubes to get 1 cube equal to 15,625,000,000 guan. Set out the amount in guan as the dividend and extract the cube root to get 25 guan, the price of rice per dan. The working does not divide, but extracts the linked-branch cube root. This is handy when the division does not come out evenly.]}
\UnitTag{shushu-062.16}{62.16}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3000000000}&&&3,000,000,000&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{90000000000}&&&90,000,000,000&&\cr
\RodInt{800}&&&800&&\cr
}{150pt}{}}%
}{The money for the rice in wen, the broker's fee, their product, and the carrier's fee.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{&&&&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0}&&&0&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{00}&&&00&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{000}&&&000&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
&&&&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{0000}&&&0000&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{92160}&&&92,160&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{72000000000000}&&&72,000,000,000,000&&\cr
\RodInt{1843200000}&&&1,843,200,000&&\cr
\RodInt{92160}&&&92,160&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{35136000000000}&&&35,136,000,000,000&&\cr
\RodInt{1853200000}&&&1,853,200,000&&\cr
\RodInt{92160}&&&92,160&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{34136000000000}&&&34,136,000,000,000&&\cr
\RodInt{1843200000}&&&1,843,200,000&&\cr
\RodInt{184320}&&&184,320&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{35136000000000}&&&35,136,000,000,000&&\cr
\RodInt{5529600000}&&&5,529,600,000&&\cr
\RodInt{184320}&&&184,320&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{35136000000000}&&&35,136,000,000,000&&\cr
\RodInt{5529600000}&&&5,529,600,000&&\cr
\RodInt{276480}&&&276,480&&\cr
\RodInt{4603}&&&4,603&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{20000}&&&20,000&&\cr
\RodInt{35136000000000}&&&35,136,000,000,000&&\cr
\RodInt{5529600000}&&&5,529,600,000&&\cr
\RodInt{276480}&&&276,480&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25000}&&&25,000&&\cr
\RodInt{3513600000000}&&&3,513,600,000,000&&\cr
\RodInt{5529600000}&&&5,529,600,000&&\cr
\RodInt{276480}&&&276,480&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{24000}&&&24,000&&\cr
\RodInt{35136000000000}&&&35,136,000,000,000&&\cr
\RodInt{5529600000}&&&5,529,600,000&&\cr
\RodInt{294520}&&&294,520&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25000}&&&25,000&&\cr
\RodInt{35136000000000}&&&35,136,000,000,000&&\cr
\RodInt{7027200000}&&&7,027,200,000&&\cr
\RodInt{294520}&&&294,520&&\cr
\RodInt{4608}&&&4,608&&\cr
}{150pt}{}}%
}{The rows are the root, the price of one dan in wen, the dividend, the linear coefficient, the edge coefficient and the corner coefficient, 4.608. Of the last three the rods give only the figures; their places move with the root. {[this edition: frame 9, row 3: the calculation gives 1,843,200,000; frame 10, row 2: 35,136,000,000,000; frame 12, row 5: 4,608; frame 15, row 1: 25,000; frames 15 and 16, row 4: 299,520]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3000000000}&&&3,000,000,000&&\cr
\RodInt{25000}&&&25,000&&\cr
\RodInt{120000}&&&120,000&&\cr
\RodInt{30}&&&30&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{3600000}&&&3,600,000&&\cr
\RodInt{25000}&&&25,000&&\cr
\RodInt{144}&&&144&&\cr
\RodInt{800}&&&800&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{115200}&&&115,200&&\cr
\RodInt{25000}&&&25,000&&\cr
}{150pt}{}}%
}{The money divided by the price gives the rice in dan. Times 30 it is the broker's fee, which divided by the price is the broker's rice; times 800 that is the carrier's fee, which divided by the price gives the 4.608 dan.}
\Problem{79}{Collecting the Treasury Principal in Installments}
\UnitHead{shushu-062.17}{62.17}{累收庫本}{Collecting the Treasury Principal in Installments}
\Unit{shushu-063.1}{63.1}{問：有庫本錢五十萬貫，月息六厘半。今令掌事每月帶本約息共還一十萬，欲知幾何月而納足，并末復畸錢多少？答曰：本息納足共七箇月，末後一月畸錢二萬四千七百六貫二百七十九文三分四厘八毫四絲六忽七微七沙三莽一輕二清五烟。}{Question: A treasury has 500,000 guan in cash as principal, at a monthly interest rate of \(6\tfrac{1}{2}\) li. Now have the person in charge repay a total of 100,000 each month, reckoning the interest along with the principal. One wishes to know how many months it takes to pay in full, and how much cash is due in the odd payment at the end. Answer: It takes 7 months in all to pay principal and interest in full. In the last month the odd amount of cash is 24,706 guan 279 wen 3 fen 4 li 8 hao 4 si 6 hu 7 wei 7 sha 3 mang 1 qing 2 qing 5 yan.}
\Unit{shushu-063.2}{63.2}{術曰：以盈朏變法求之。置原本，以息數退位乗，歸本位，每出共納，累得月數，以末後不及數為足月錢數。}{Method: Seek it by a variant of the method of Too Much and Not Enough. Set out the original principal. Move the interest figure back a place and multiply by it, then return the product to the principal's place. Take out the total payment each time and count up the months. Take the final amount that falls short as the cash due in the month that completes payment.}
\Unit{shushu-063.3}{63.3}{草曰：置本五十萬貫，以六釐五毫乘之，入共本内，得五十三萬二千五百貫文。内减初月一十萬，餘四十三萬二千五百貫文。又以六釐五毫乘之，餘本内得四十六萬六百一十二貫五百文。又减次月一十萬貫，餘三十六萬六百一十二貫五百文。又以六釐五毫乘之，入餘本内，得三十八萬四千五十二貫三百一十二文五分。又减第三月錢一十萬貫文，餘二十八萬四千五十二貫三百一十二文五分。又以六釐五毫乘之，得三十萬二千五百一十五貫七百一十二文八分一釐二毫五絲。内减第四月錢一十萬貫，餘二十萬二千五百一十五貫七百一十二文二分一釐二毫五絲。}{Working: Set out the principal, 500,000 guan. Multiply by 6 li 5 hao and add into the whole principal, giving 532,500 guan of cash. Subtract the first month's 100,000 from it, leaving 432,500 guan of cash. Multiply again by 6 li 5 hao, and the remaining principal comes to 460,612 guan 500 wen. Then subtract 100,000 guan for month 2, leaving 360,612 guan 500 wen. Multiply again by 6 li 5 hao and add into the remaining principal, giving 384,052 guan 312 wen 5 fen. Then subtract the cash for month 3, 100,000 guan of cash, leaving 284,052 guan 312 wen 5 fen. Multiply again by 6 li 5 hao, giving 302,515 guan 712 wen 8 fen 1 li 2 hao 5 si. Subtract the cash for month 4, 100,000 guan, leaving 202,515 guan 712 wen 2 fen {\zhsmall [this edition: 8 fen]} 1 li 2 hao 5 si.}
\Unit{shushu-063.4}{63.4}{又以六釐五毫乘之，入餘本内，得二十一萬五千六百七十九貫二百三十四文一分四釐五毫三絲一忽二微五塵。内减第五月錢一十萬貫，餘一十一萬五千六百七十九貫二百三十四文一分四釐五毫三絲一忽二微五塵。又以六釐五毫乘之，入餘本内，得一十二萬三千一百九十八貫三百八十四文三分六釐四毫七絲五忽七微八塵一沙二𣺌五莾。减第六月錢一十萬貫，餘二萬三千一百九十八貫三百八十四文三分六釐四毫七絲五忽七微八塵一沙二𣺌五莾。又以六釐五毫乘之，入餘本内，得二萬四千七百六貫二百七十九文三分四釐八毫四絲六忽七微無塵七沙無𣺌三莾一輕二清五烟，為第七月納足本息畸錢。}{Multiply again by 6 li 5 hao and add into the remaining principal, giving 215,679 guan 234 wen 1 fen 4 li 5 hao 3 si 1 hu 2 wei 5 chen. Subtract the cash for month 5, 100,000 guan, leaving 115,679 guan 234 wen 1 fen 4 li 5 hao 3 si 1 hu 2 wei 5 chen. Multiply again by 6 li 5 hao and add into the remaining principal, giving 123,198 guan 384 wen 3 fen 6 li 4 hao 7 si 5 hu 7 wei 8 chen 1 sha 2 miao 5 mang. Subtract the cash for month 6, 100,000 guan, leaving 23,198 guan 384 wen 3 fen 6 li 4 hao 7 si 5 hu 7 wei 8 chen 1 sha 2 miao 5 mang. Multiply again by 6 li 5 hao and add into the remaining principal, giving 24,706 guan 279 wen 3 fen 4 li 8 hao 4 si 6 hu 7 wei 0 chen 7 sha 0 miao 3 mang 1 qing 2 qing 5 yan, the odd amount of cash due in month 7 to pay principal and interest in full.}
\Problem{80}{Apportioning the Goods and Working Back to the Principal}
\UnitHead{shushu-063.5}{63.5}{均貨推本}{Apportioning the Goods and Working Back to the Principal}
\Unit{shushu-063.6}{63.6}{問：海舶赴務抽畢，除納主家貨物外，有沉香五千八十八兩，胡椒一萬四百三十包{\zhsmall 包四十觔}，象牙二百一十二合{\zhsmall 以大小為合，觔兩俱等}，係甲、乙、丙、丁四人合本博到。縁昨來凑本，互有假借，甲分到官供稱：甲本金二百兩，鹽四袋鈔一十道；乙本銀八百兩，鹽三袋鈔八十八道；丙本銀一千六百七十兩，度蝶一十五道；丁本度蝶五十二道，金五十八兩八銖。已上共估值四十二萬四千貫。甲借乙鈔，乙借丙銀，丙借丁度蝶，丁借甲金。今合撥各借物歸原主名下為率，均分上件貨物。欲知金、銀、袋鹽、度牒原價，及四人各合得香、椒、牙幾何？}{Question: A seagoing ship has reported to the office, and the duty has been taken. Apart from the goods handed over to the owner, there are 5,088 liang of agarwood, 10,430 packages of pepper (40 jin to a package), and 212 pairs of ivory tusks (Pair large with small; the weights in jin and liang are all equal). These are what 4 people, A, B, C, and D, got in trade by pooling their principal. Since they had borrowed from one another when putting the principal together earlier, A came before the authorities about the shares and stated: A's principal was 200 liang of gold, 4 sacks of salt and 10 vouchers; B's was 800 liang of silver, 3 sacks of salt and 88 vouchers; C's was 1,670 liang of silver and 15 ordination certificates; D's was 52 ordination certificates and 58 liang 8 zhu of gold. All of this was valued at 424,000 guan. A borrowed B's vouchers, B borrowed C's silver, C borrowed D's ordination certificates, and D borrowed A's gold. Now each thing borrowed should be put back under its original owner's name, to serve as a rate for dividing the above goods in proportion. One wishes to know the original prices of gold, silver, salt by the sack, and ordination certificates, and how much agarwood, pepper, and ivory each of the 4 should receive.}
\Unit{shushu-063.7}{63.7}{按：題意謂甲金、乙鹽、丙銀、丁牒原本不同，互借為同本，買得香、椒、牙三色。今有互借各物及同本貫數，求原本以分所買之物，葢方程而亷衰分之法也。甲、乙二條内鹽、鈔二色，寔即一色：先言鹽袋數，乃一鈔之數，以鈔數乘之，始為鹽數。是鈔數既贅，又不明言其故，皆故為隠晦也。}{[Siku editors: The intent of the problem is that A's gold, B's salt, C's silver, and D's ordination certificates originally differed in principal, and by borrowing from one another they made equal principals to buy the three commodities of aloeswood, pepper, and ivory. Now, given the various items borrowed from one another and the number of guan of the equal principal, you seek the original principals in order to divide the commodities bought. This is a method of measures side by side and edge sharing by grades. In the two entries for A and B, the two items of salt and certificates are in reality one item. The number of bags of salt stated first is the amount per certificate, and multiplying it by the number of certificates finally gives the amount of salt. So the number of certificates is both superfluous and unexplained as to its reason. All of this is deliberate obscurity.]}
\Unit{shushu-063.8}{63.8}{答曰：甲金每兩四百八十貫文，本一十二萬四十貫文，合得沉香一千四百八十八兩，胡椒三千五十包一十一觔五兩五十三分兩之七，象牙六十二合。乙鹽每袋二百五十貫文，本七萬六千貫文，合得沉香九百一十二兩，胡椒一千八百六十九包二十一觔二兩五十三分兩之六，象牙三十八合。丙銀每兩五十貫文，本一十二萬三千五百貫文，合得沉香一千四百八十二兩，胡椒三千三十七包三十九觔五兩五十三分兩之二十三，象牙六十一合四分合之三。丁度牒每道一千五百貫文，本一十萬五百貫文，合得沉香一千二百六兩，胡椒二千四百七十二包八觔三兩五十三分兩之十七，象牙五十合分合之一。}{Answer: A's gold is 480 guan of cash per liang, and A's principal is 120,040 guan of cash {\zhsmall [this edition: 124,000]}. A should receive 1,488 liang of agarwood, 3,050 packages 11 jin \(5\tfrac{7}{53}\) liang of pepper, and 62 pairs of ivory tusks. B's salt is 250 guan of cash per sack, and B's principal is 76,000 guan of cash. B should receive 912 liang of agarwood, 1,869 packages 21 jin \(2\tfrac{6}{53}\) liang of pepper, and 38 pairs of ivory tusks. C's silver is 50 guan of cash per liang, and C's principal is 123,500 guan of cash. C should receive 1,482 liang of agarwood, 3,037 packages 39 jin \(5\tfrac{23}{53}\) liang of pepper, and \(61\tfrac{3}{4}\) pairs of ivory tusks. D's ordination certificates are 1,500 guan of cash apiece, and D's principal is 100,500 guan of cash. D should receive 1,206 liang of agarwood, 2,472 packages 8 jin \(3\tfrac{17}{53}\) liang of pepper, and 50 pairs and 1 fractional part of a pair {\zhsmall [this edition: a quarter of a he]} of ivory tusks.}
\Unit{shushu-063.9}{63.9}{術曰：以方程求之，衰分入之，正負入之。置共錢，以人數約之，得數列入人數，各為行積。次置諸色各物數為叚子，對本色。有分者通之，可約者約之，為定率。以第一行為右，以第二行為副，以第三行為次，第四行為左。每以下位互遍乘之，每騐其積，以少减多。如同名相减，異名相加，正無人負之，負無人正之；如同名相加，異名相减，正無人正之，負無人負之。得一叚為法，以餘積為寔，除之，各得諸價。以諸價列右行，以各物數列左行，以兩行對乘，各得本率。以諸色求等約之，得列衰。併諸衰為總法。以列衰遍乘各物諸數，各為寔。諸寔並如總法而一，各得其物。除不盡者，以觔兩通而除之，或又分母命之。}{Method: Seek it by Measures Side by Side, entering it by Sharing by Grades and by positives and negatives. Set out the total cash and divide it by the number of people. Set out the result for each person as the total for that column. Next set out the quantities of goods of each kind as entries opposite their own kind. Where there are fractions, convert them; where they can be reduced, reduce them. These are the definite rates. Let column 1 be the right column, column 2 the side column, column 3 the next column, and column 4 the left column. Each time cross-multiply the columns throughout by the entries in the bottom places. Each time check the totals and subtract the smaller from the larger. For subtraction, subtract for like signs and add for unlike signs. A positive with nothing to take it from is entered as negative; a negative with nothing to take it from is entered as positive. For addition, add for like signs and subtract for unlike signs. A positive with nothing to add it to is entered as positive; a negative with nothing to add it to is entered as negative. When there is a single entry, take it as the divisor and the remaining total as the dividend. Divide, and so find each of the prices. Set out the prices in the right column and the quantities of the goods in the left. Multiply the corresponding entries in the two columns to get each principal rate. Seek the common measure for the several kinds and reduce by it to get the weights set out in order. Add all the weights for the total divisor. Multiply each quantity of goods by each of the weights set out, taking each product as a dividend. Divide all the dividends by the total divisor to find each share of the goods. Where the division leaves a remainder, convert into jin and liang and divide, or go on to name the fraction by its denominator.}
\Unit{shushu-063.10}{63.10}{草曰：置估值四十二萬四千貫，以四人約之，得一十萬六千貫，為各積，以人數列四位。次置甲金二百兩於右上；以四袋乘鈔一十道，得四十袋{\zhsmall 按：此條以四袋為一鈔，相乘為塩數，是二色止為一色，不如即用塩為正}，於右副，為右行。次置乙鈔八十八道，以三袋乘之，得鹽二百六十四袋{\zhsmall 按：此條以三袋為一鈔}，及銀八百兩，為副行。次置丙銀一千六百七十兩、度牒一十五道，為次行。次置丁度牒五十二道、金五十八兩八銖，為左行。驗得首圖左行上叚金帶八銖，是三分兩之一，乃以分母遍乘左行諸數，只以分子一内入左上金内，其左積得三十一萬八千貫，左金得一百七十五兩，左度牒得一百五十六道，為次圖。驗次圖四行皆可求等：右行求得四十，約之；副行求得八，約之；次行求得五，約之；左行求得一，約之。各得數為定率圖。}{Working: Set out the estimated value of 424,000 guan. Divide by the 4 people to get 106,000 guan as each total, and set it out in 4 places, one for each person. Next set out A's 200 liang of gold at the top on the right. Multiply the 10 vouchers by 4 sacks to get 40 sacks [Siku editors: This entry takes 4 sacks to a voucher and multiplies to get the amount of salt. So the two kinds come to just one. It would be better simply to give salt as the entry], and put this in the side place on the right. This makes the right column. Next set out B's 88 vouchers and multiply by 3 sacks to get 264 sacks of salt [Siku editors: This entry takes 3 sacks to a voucher]; with the 800 liang of silver, this makes the side column. Next set out C's 1,670 liang of silver and 15 ordination certificates as the next column. Next set out D's 52 ordination certificates and 58 liang 8 zhu of gold as the left column. Check the top entry in the left column of the first diagram. The gold includes 8 zhu, which is \(\tfrac{1}{3}\) liang. So multiply all the numbers in the left column by the denominator, and add just the numerator, 1, into the gold at the top on the left. The left total comes to 318,000 guan, the gold on the left to 175 liang, and the ordination certificates on the left to 156, making the next diagram. Check this next diagram: a common measure can be found for each of the 4 columns. For the right column find 40 and reduce by it; for the side column find 8 and reduce by it; for the next column find 5 and reduce by it; for the left column find 1 and reduce by it. The numbers so found make up the Diagram of Definite Rates.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{200}&&&200&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{264}&&&264&&\cr
\RodInt{800}&&&800&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1670}&&&1,670&&\cr
\RodInt{15}&&&15&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{58}&&&58&&\cr
\RodInt{8}&&&8&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{52}&&&52&&\cr
}{150pt}{}}%
}{The first diagram. From right to left stand the right, the side, the next and the left column. The rows are the money in tens of guan, the gold, the salt, the silver and the certificates; in the left column the gold takes two places, 58 liang and 8 zhu.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{200}&&&200&&\cr
\RodInt{40}&&&40&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{264}&&&264&&\cr
\RodInt{800}&&&800&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{10600}&&&10,600&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1670}&&&1,670&&\cr
\RodInt{15}&&&15&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{The next diagram.}
\Unit{shushu-063.11}{63.11}{定率圖：右積得二千六百五十貫，金五兩，鹽一袋；副積得一萬三千二百五十貫，鹽三十三袋，銀一百兩；次積得二萬一千二百貫，銀三百三十四兩，度牒三道；左積得三十一萬八千貫，金一百七十五兩，度牒一百五十六道。乃以定圖次行度牒三因左行，左積得九十五萬四千貫，金五百二十五兩，度牒四百六十八道。次以定圖左下度牒一百五十六乗次行，積得三百三十萬七千二百貫，銀五萬二千一百四兩{\zhsmall 按：此下落「度牒四百六十八道」八字}。}{Diagram of Definite Rates: The right total is 2,650 guan, with 5 liang of gold and 1 sack of salt; the side total is 13,250 guan, with 33 sacks of salt and 100 liang of silver; the next total is 21,200 guan, with 334 liang of silver and 3 ordination certificates; the left total is 318,000 guan, with 175 liang of gold and 156 ordination certificates. Then multiply the left column by the 3 ordination certificates in the next column of the Definite Diagram. The left total comes to 954,000 guan, with 525 liang of gold and 468 ordination certificates. Next multiply the next column by the 156 ordination certificates at the bottom on the left in the Definite Diagram. The total comes to 3,307,200 guan, with 52,104 liang of silver [Siku editors: The 8 characters for ``468 ordination certificates'' have dropped out after this].}
\UnitTag{shushu-063.12}{63.12}
\Board{定率圖\quad\emph{Diagram of Definite Rates}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2120}&&&2,120&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{334}&&&334&&\cr
\RodInt{3}&&&3&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{From right to left stand the right, the side, the next and the left column. The rows are the money in tens of guan, the gold, the salt, the silver and the certificates.}
\Board{維圖\quad\emph{Cord Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{330720}&&&330,720&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{52104}&&&52,104&&\cr
\RodInt{468}&&&468&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{95400}&&&95,400&&\cr
\RodInt{525}&&&525&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{468}&&&468&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-063.13}{63.13}{乃驗維圖左及次行之下度牒等，當相減之。以積為端，當以左之少積減次之多積，按術曰「同名相減」。其次行之金空，而左行之金五百二十五兩有，為正；次空，為無，按術曰「正無人負之」，即以左行之金正加入次行金位，為負名，成音圖。仍置定圖左行諸數。乃驗音圖次行積得二百三十五萬三千二百貫正，金五百二十五兩負，銀五萬二千一百四兩為正，餘三行皆正。}{Now check the Cord Diagram. The ordination certificates at the bottom of the left and next columns are equal, so they should be subtracted from one another. Take the totals as the guide: subtract the smaller left total from the larger next total, as the method says, ``Subtract for like signs.'' The gold place in the next column is blank, while the left column has 525 liang of gold, positive. There is nothing in the next column to take it from, so follow the method, ``A positive with nothing to take it from is entered as negative.'' Thus add the positive gold from the left column into the gold place of the next column as a negative entry, making the Sound Diagram. Set out the numbers from the left column of the Definite Diagram again. Check the next column of the Sound Diagram: its total is 2,353,200 guan positive, its gold is 525 liang negative, and its silver is 52,104 liang positive. The other 3 columns are all positive.}
\UnitTag{shushu-063.14}{63.14}
\Board{音圖\quad\emph{Sound Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{235320}&&&235,320&&\cr
\RodInt{525}&&&525&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{5204}&&&5,204&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{The gold of the next column, 525, is negative. {[this edition: frame 3, row 4: the text has 52,104]}}
\Board{駁圖\quad\emph{Mottled Diagram [this edition: 爻圖, Line Diagram, as in the text]}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{27825}&&&27,825&&\cr
\RodInt{525}&&&525&&\cr
\RodInt{105}&&&105&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{235320}&&&235,320&&\cr
\RodInt{525}&&&525&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{52104}&&&52,104&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{The gold of the next column, 525, is negative.}
\Unit{shushu-063.15}{63.15}{今驗音次行之負金，當以右行之正金補之，而其數不等。先以右金五約次金五百二十五，得一百五，以乗音圖右行。畢，其右積得二十七萬八千二百五十貫，金二百五十五兩正，鹽一百五袋正；其副、次、左三行如音圖故，乃成爻圖。今視爻圖右行之金正與次行之金負適等，即用右行直加次行，按術以「同名相加」；乃以右之金正減其次之金負，為空，按術以「異名相減」之。其次鹽空，為無人，按術以「正無人正之」。乃以爻圖右積二十七萬八千二百五十貫加次積二百三十五萬三千二百貫内，得二百六十三萬一千四百五十貫；其次金空，次鹽一百五袋正，次銀五萬二千一百四兩正。仍置定圖右行數，而成政圖。}{Now check the negative gold in the next column of the Sound Diagram. The positive gold in the right column should offset it, but the numbers are not equal. First divide the 525 of gold in the next column by the 5 of gold in the right column to get 105. Multiply the right column of the Sound Diagram by this. When this is done, the right total is 278,250 guan, with 255 liang {\zhsmall [this edition: 525]} of gold positive and 105 sacks of salt positive. The side, next, and left columns stay as they were in the Sound Diagram. This makes the Hexagram Line Diagram. Now look at the Hexagram Line Diagram: the positive gold in the right column and the negative gold in the next column are just equal. So add the right column directly to the next, following the method, ``Add for like signs.'' Then subtract the positive gold in the right column from the negative gold in the next, leaving a blank, as the method says, ``Subtract for unlike signs.'' The salt place in the next column is blank, with nothing to add to, so follow the method, ``A positive with nothing to add it to is entered as positive.'' Then add the right total of 278,250 guan in the Hexagram Line Diagram into the next total of 2,353,200 guan, making 2,631,450 guan. The next column is blank for gold, with 105 sacks of salt positive and 52,104 liang of silver positive. Set out the numbers of the right column from the Definite Diagram again, making the Government Diagram.}
\UnitTag{shushu-063.16}{63.16}
\Board{政圖\quad\emph{Government Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{263145}&&&263,145&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{105}&&&105&&\cr
\RodInt{52104}&&&52,104&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{}
\Board{卜圖\quad\emph{Divination Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{46375}&&&46,375&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1155}&&&1,155&&\cr
\RodInt{3500}&&&3,500&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2894595}&&&2,894,595&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{155}&&&155&&\cr
\RodInt{573144}&&&573,144&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{21800}&&&21,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{{[this edition: frame 3, row 3: the text has 1,155; frame 4, row 1: 31,800]}}
\Unit{shushu-064.1}{64.1}{今視政圖從者，乃擇其諸行本色可求等：首金可，鹽亦可；盖金多鹽少，乃以政圖副、次兩行鹽數三十三與一百五求等，得三。故以三約三十三，得一十一，以乗次行；又以三約一百五，得三十五，以乗副行。畢，其副積得四十六萬三千七百五十貫，鹽一千一百五十五袋，銀三千五百兩；次積二千八百九十四萬五千九百五十貫，鹽一千一百五十五袋，銀五十七萬三千一百四十四兩，皆正。列成卜圖。}{Now look at the entries below the totals in the Government Diagram. Choose a kind whose entries in the columns admit a common measure. The gold at the top will do; so will the salt. But the gold numbers are larger and the salt numbers smaller, so seek the common measure of 33 and 105, the salt numbers in the side and next columns of the Government Diagram. It is 3. So divide 33 by 3 to get 11, and multiply the next column by it. Again divide 105 by 3 to get 35, and multiply the side column by it. When this is done, the side total comes to 463,750 guan, with 1,155 sacks of salt and 3,500 liang of silver; the next total comes to 28,945,950 guan, with 1,155 sacks of salt and 573,144 liang of silver. All are positive. Set them out to make the Divination Diagram.}
\UnitHead{shushu-064.2}{64.2}{宫圖}{Palace Diagram}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2848220}&&&2,848,220&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{519644}&&&519,644&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{{[this edition: frame 3, row 4: the text has 569,644]}}
\Unit{shushu-064.3}{64.3}{及視上圖，副行積少，次行積多，即以副行求減次行，皆是同名相減之。既畢，仍置定圖副行數，其次行乃得積二千八百四十八萬二千二百貫，銀得五十六萬九千六百四十四兩，列為宫圖。驗宫圖次行下，只有銀五十六萬九千六百四十四兩獨一數，以為法；以次積二千八百四十八萬二千二百貫為寔。寔如法而一，得五十貫，為銀一兩價，而成千圖。}{On looking at the diagram above, the side total is smaller and the next total larger. So work out the subtraction of the side column from the next, subtracting for like signs in every case. When that is done, set out the numbers of the side column from the Definite Diagram again. The next column now has a total of 28,482,200 guan and 569,644 liang of silver. Set this out as the Palace Diagram. Check below the total in the next column of the Palace Diagram: there is only the one entry, 569,644 liang of silver. Take it as the divisor and the next total of 28,482,200 guan as the dividend. Divide the dividend by the divisor to get 50 guan as the price of 1 liang of silver, making the Thousand Diagram.}
\UnitHead{shushu-064.4}{64.4}{千圖}{Thousand Diagram {\zhsmall [this edition: \mbox{干圖,} Stem Diagram, as in the next problem]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1325}&&&1,325&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{100}&&&100&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{The next column now says: 1 liang of silver is 50 guan.}
\Unit{shushu-064.5}{64.5}{乃以千圖副行銀一百兩乗兩價五十貫，得五千貫，以減千圖副行之積一萬三千二百五十貫。訖，副積餘八千二百五十貫，其下鹽得三十三袋，銀空，而成曜圖。}{Then multiply the price of 50 guan per liang by the 100 liang of silver in the side column of the Thousand Diagram, giving 5,000 guan. Subtract this from the side total of 13,250 guan in the Thousand Diagram. When this is done, the side total has 8,250 guan left; beneath it are 33 sacks of salt and a blank for silver. This makes the Luminary Diagram.}
\UnitTag{shushu-064.6}{64.6}
\Board{曜圖\quad\emph{Luminary Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{825}&&&825&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{33}&&&33&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{174}&&&174&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{{[this edition: frame 4, row 2: the calculation gives 175]}}
\Board{支圖\quad\emph{Branch Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{265}&&&265&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-064.7}{64.7}{乃以曜圖副行之積八千二百五十貫為鹽寔，以其下鹽三十三袋為法，除之，得二百五十貫，為鹽一袋價，而成支圖。乃以支圖右行鹽一袋徧乗副行，畢，其副積只得二百五十貫。次以副行直減右行，畢，右積餘二千四百貫，金五兩，鹽空，而成閏圖。乃以閏圖右積二千四百貫為寔，金五兩為法，除之，得四百八十貫，為金一兩價，成定圖。次以左金一百七十五兩徧乗右行，直減左行，訖，左積得二十三萬四千貫，度牒一百五十六道，左金空，而成定圖。}{Now take the side total of 8,250 guan in the Luminary Diagram as the dividend for salt, and the 33 sacks of salt beneath it as the divisor. Divide to get 250 guan as the price of 1 sack of salt, making the Branch Diagram. Then multiply the whole side column by the 1 sack of salt in the right column of the Branch Diagram. When this is done, the side total is just 250 guan. Next subtract the side column directly from the right. When this is done, the right total has 2,400 guan left, with 5 liang of gold and a blank for salt, making the Intercalation Diagram. Now take the right total of 2,400 guan in the Intercalation Diagram as the dividend and the 5 liang of gold as the divisor. Divide to get 480 guan as the price of 1 liang of gold, making the Definite Diagram. Next multiply the whole right column by the 175 liang of gold in the left column and subtract it directly from the left column. When this is done, the left total is 234,000 guan, with 156 ordination certificates and a blank for gold on the left. This makes the Definite Diagram.}
\UnitTag{shushu-064.8}{64.8}
\Board{閏圖\quad\emph{Intercalation Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{240}&&&240&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{31800}&&&31,800&&\cr
\RodInt{175}&&&175&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{}
\Board{定圖\quad\emph{Definite Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{48}&&&48&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{25}&&&25&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5}&&&5&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{23400}&&&23,400&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{156}&&&156&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-064.9}{64.9}{今驗定圖左積二十三萬四十貫為寔，以左下度牒一百五十六道為法，除之，得一千五百貫，為度牒一道價，而成終圖。既得金銀每兩、鈔鹽每袋、度牒每各色之價，次列甲乙丙丁四人乗之。}{Now check the Definite Diagram. Take the left total of 230,040 guan {\zhsmall [this edition: 234,000]} as the dividend and the 156 ordination certificates at the bottom on the left as the divisor. Divide to get 1,500 guan as the price of 1 ordination certificate, making the Final Diagram. Now that we have the prices of each kind---gold and silver per liang, salt covered by vouchers per sack, and ordination certificates apiece---set out the 4 people, A, B, C, and D, and multiply.}
\UnitHead{shushu-064.10}{64.10}{終圖}{Final Diagram}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{480000}&&&480,000&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{240000}&&&240,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{50000}&&&50,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1500000}&&&1,500,000&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
}{150pt}{}}%
}{Here the money is in wen: the price of a liang of gold, a sack of salt, a liang of silver and a certificate. {[this edition: frame 2, row 1: the calculation gives 250,000]}}
\Unit{shushu-064.11}{64.11}{後以首圖右金二百兩併左金五十八兩八銖，得二百五十八兩。以八銖為三分兩之一，通分内子，得七百七十五，於左甲。其右價四百八十貫，乃以左甲母三約之，為一百六十貫，於左甲。次以右鹽四千袋併副鹽二百六十四袋，得三百四袋，於左乙；以鹽價二百五十貫於右乙。次以副銀八百兩併銀一千六百七十兩，得二千四百七十兩，於左丙；以銀價五十貫於右丙。又以次行度牒一十五道併左度牒五十二道，得六十七道，於左丁；以度牒價一千五百貫於右丁。兩行對乗之。}{Then add the 200 liang of gold on the right in the first diagram to the 58 liang 8 zhu of gold on the left, giving 258 liang. Take the 8 zhu as \(\tfrac{1}{3}\) liang. Convert into parts and add in the numerator, giving 775, in A's place on the left. The price on the right is 480 guan. Divide it by 3, the denominator for A on the left, to get 160 guan, in A's place on the left {\zhsmall [this edition: right]}. Next add the 4,000 sacks {\zhsmall [this edition: 40]} of salt on the right to the 264 sacks in the side column, giving 304 sacks, in B's place on the left; put the price of salt, 250 guan, in B's place on the right. Next add the 800 liang of silver in the side column to the 1,670 liang of silver, giving 2,470 liang, in C's place on the left; put the price of silver, 50 guan, in C's place on the right. Then add the 15 ordination certificates in the next column to the 52 on the left, giving 67 certificates, in D's place on the left; put the price of an ordination certificate, 1,500 guan, in D's place on the right. Multiply the corresponding entries in the two columns.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{16}&&&16&&\cr
\RodInt{25}&&&25&&\cr
\RodInt{5}&&&5&&\cr
\RodInt{150}&&&150&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{775}&&&775&&\cr
\RodInt{304}&&&304&&\cr
\RodInt{2470}&&&2,470&&\cr
\RodInt{67}&&&67&&\cr
}{150pt}{}}%
}{On the right are the prices in tens of guan, on the left the amounts: the gold in thirds of a liang, the salt, the silver and the certificates.}
\Unit{shushu-064.12}{64.12}{以右甲一百六十乗左甲七百七十五兩，得一十二萬四千貫，為甲原本；以右乙二百五十貫乗左乙三百四袋，得七萬六千貫，為乙原本；以右丙五十貫乗左丙二千四百七十兩，得一十二萬三千五百貫，為丙原本；以右丁一千五百貫乗左丁六十七道，得一十萬五百貫，為丁原本。列四人各得原本，求等，得五百貫，皆以五百貫為法除之：甲行二百四十八，乙得一百五十二，丙得二百四十七，丁得二百一，各為列衰於右行。併右行列衰，得八百四十八，為總法。次置愽到沉香五千八十八兩，遍乗列衰，各為沉香寔；次置胡椒一萬四百三十包，亦遍乗列衰，為椒寔；次置象牙四百二十四條，以大小各半之，得二百一十二合，亦遍乗列衰，為牙寔。}{Multiply A's 775 liang on the left by A's 160 on the right, giving 124,000 guan as A's original principal. Multiply B's 304 sacks on the left by B's 250 guan on the right, giving 76,000 guan as B's original principal. Multiply C's 2,470 liang on the left by C's 50 guan on the right, giving 123,500 guan as C's original principal. Multiply D's 67 ordination certificates on the left by D's 1,500 guan on the right, giving 100,500 guan as D's original principal. Set out the original principal found for each of the 4 people and seek the common measure. It is 500 guan. Take 500 guan as the divisor for all of them: A's line has 248, B gets 152, C gets 247, and D gets 201. These are the weights set out in the right column. Add the weights set out in the right column, giving 848 as the total divisor. Next set out the 5,088 liang of agarwood acquired in trade and multiply each weight by it for the dividends for agarwood. Next set out the 10,430 packages of pepper and likewise multiply each weight by it for the dividends for pepper. Next set out the 424 ivory tusks and take half as large and half as small, giving 212 pairs. Likewise multiply each weight by this for the dividends for ivory.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{248}&&&248&&\cr
\RodInt{152}&&&152&&\cr
\RodInt{247}&&&247&&\cr
\RodInt{201}&&&201&&\cr
\RodInt{5088}&&&5,088&&\cr
\RodInt{848}&&&848&&\cr
}{150pt}{}}%
}{The four shares, the agarwood in liang and the total divisor.}
\Unit{shushu-064.13}{64.13}{甲得一百二十六萬一千八百二十四，乙得七十七萬三千三百七十六，丙得一百二十五萬六千七百二十六，丁得一百二萬三千六百八十八，各為沉香寔。以總法八百四十八除之：甲得沉香一千四百八十八兩，乙得沉香九百一十二兩，丙得沉香一千四百八十二兩，丁得沉香一千二百六兩。}{A gets 1,261,824, B gets 773,376, C gets 1,256,726 {\zhsmall [this edition: 1,256,736]}, and D gets 1,023,688 {\zhsmall [this edition: 1,022,688]}, each as the dividend for agarwood. Divide by the total divisor, 848. A gets 1,488 liang of agarwood, B gets 912 liang of agarwood, C gets 1,482 liang of agarwood, and D gets 1,206 liang of agarwood.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{248}&&&248&&\cr
\RodInt{152}&&&152&&\cr
\RodInt{247}&&&247&&\cr
\RodInt{21}&&&21&&\cr
\RodInt{143}&&&143&&\cr
\RodInt{848}&&&848&&\cr
}{150pt}{}}%
}{The four shares, the pepper in packages and the total divisor.}
\Unit{shushu-064.14}{64.14}{甲得二百五十八萬六千六百四十，乙得一百五十八萬五千三百六十，丙得二百五十七萬六千二百一十，丁得二百九萬六千四百三十，各為椒寔。以總法八百四十八除之：甲得三千五十包，不盡二百四十包，以包率四十觔乘之，得九千六百觔；又以法除之，得一十一觔，不盡二百七十二觔，以十六兩通之，得四千三百五十二兩；又以法除之，得五兩，不盡一百一十二，求等得一十六，約之，得五十三分兩之七。約甲得椒三千五十包一十一觔五兩五十三分兩之七。乙得一千八百六十九包，不盡四百四十八包，以四十觔乘之，得一萬七千九百二十；又以法除之，得二十一觔，不盡一百一十二觔，以十六兩通之，得一千七百九十二兩；又以法除，得二兩，不盡九十六兩，求等得十六，約之，得五十三分兩之六，為乙合得椒一千八百六十九包二十一觔二兩五十三分兩之六。}{A gets 2,586,640, B gets 1,585,360, C gets 2,576,210, and D gets 2,096,430, each as the dividend for pepper. Divide by the total divisor, 848. A gets 3,050 packages, with a remainder of 240 packages. Multiply by the package rate of 40 jin to get 9,600 jin. Divide again by the divisor to get 11 jin, with a remainder of 272 jin. Convert at 16 liang to the jin, giving 4,352 liang. Divide again by the divisor to get 5 liang, with a remainder of 112. Seek the common measure, 16, and reduce by it to get \(\tfrac{7}{53}\) of a liang. A's pepper thus comes to 3,050 packages 11 jin \(5\tfrac{7}{53}\) liang. B gets 1,869 packages, with a remainder of 448 packages. Multiply by 40 jin to get 17,920. Divide again by the divisor to get 21 jin, with a remainder of 112 jin. Convert at 16 liang to the jin, giving 1,792 liang. Divide again by the divisor to get 2 liang, with a remainder of 96 liang. Seek the common measure, 16, and reduce by it to get \(\tfrac{6}{53}\) of a liang. B's share of pepper is 1,869 packages 21 jin \(2\tfrac{6}{53}\) liang.}
\Unit{shushu-064.15}{64.15}{丙得三千三十七包，不盡八百三十四，以四十觔通之，得三萬三千三百六十觔；又以法除之，得三十九觔，不盡二百八十八，以十六兩通之，得四千六百八兩；又以法除之，得五兩，不盡三百六十八兩，求等得十六，約之，得五十三分兩之二十三，為丙合得椒三千三十七包三十九觔五兩五十三分兩之二十三。丁得二千四百七十二包，不盡一百七十四，以四十觔通之，得六千九百六十觔；又以法除之，得八觔，不盡一百七十六，以十六兩通之，得二千八百一十六；又以法除之，得三兩，不盡二百七十二，求等得十六，約之，得五十三分兩之一十七，為丁合得椒二千四百七十二包八觔三兩五十三分兩之一十七。}{C gets 3,037 packages, with a remainder of 834. Convert at 40 jin to the package, giving 33,360 jin. Divide again by the divisor to get 39 jin, with a remainder of 288. Convert at 16 liang to the jin, giving 4,608 liang. Divide again by the divisor to get 5 liang, with a remainder of 368 liang. Seek the common measure, 16, and reduce by it to get \(\tfrac{23}{53}\) of a liang. C's share of pepper is 3,037 packages 39 jin \(5\tfrac{23}{53}\) liang. D gets 2,472 packages, with a remainder of 174. Convert at 40 jin to the package, giving 6,960 jin. Divide again by the divisor to get 8 jin, with a remainder of 176. Convert at 16 liang to the jin, giving 2,816. Divide again by the divisor to get 3 liang, with a remainder of 272. Seek the common measure, 16, and reduce by it to get \(\tfrac{17}{53}\) of a liang. D's share of pepper is 2,472 packages 8 jin \(3\tfrac{17}{53}\) liang.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{248}&&&248&&\cr
\RodInt{152}&&&152&&\cr
\RodInt{247}&&&247&&\cr
\RodInt{201}&&&201&&\cr
\RodInt{212}&&&212&&\cr
\RodInt{349}&&&349&&\cr
}{150pt}{}}%
}{The four shares, the ivory in pairs of tusks and the total divisor. {[this edition: row 6: the text has 848]}}
\Unit{shushu-064.16}{64.16}{甲得五萬二千五百七十六合，乙得三萬二千二百二十四合，丙得五萬二千三百六十四合，丁得四萬二千六百一十二合，各為牙寔。皆以總法八百四十八除之：甲合得牙六十二合，乙合得牙三十八合，丙合得牙六十一合，不盡六百三十六，求等得二百一十二，約之，得四分合之三；丁合得牙五十合，不盡二百十二，求等得二百一十二，約之，得四分合之一。}{A gets 52,576 pairs, B gets 32,224 pairs, C gets 52,364 pairs, and D gets 42,612 pairs, each as the dividend for ivory. Divide all of them by the total divisor, 848. A's share of ivory is 62 pairs, and B's share is 38 pairs. C gets 61 pairs, with a remainder of 636. Seek the common measure, 212, and reduce by it to get \(\tfrac{3}{4}\) of a pair. D gets 50 pairs, with a remainder of 212. Seek the common measure, 212, and reduce by it to get \(\tfrac{1}{4}\) of a pair.}
\Unit{shushu-064.17}{64.17}{按此條於方程正負之用、通分乗除之變，多所發明；歩筭雖繁，寔有條而不紊也。}{[Siku editors: This entry illuminates much in the use of positive and negative in measures side by side and in the transformations of multiplication and division when converting fractions. Although the step-by-step calculation is elaborate, it is in truth orderly and without confusion.]}
\Problem{81}{Working Out the Prices of Goods}
\UnitHead{shushu-064.18}{64.18}{推求物價}{Working Out the Prices of Goods}
\Unit{shushu-065.1}{65.1}{問：推貨務三次支物，凖錢各一百四十七萬貫文。先撥沉香三千五百裹，瑇瑁二千二百觔，乳香三百七十五套；次撥沉香二千九百七十裹，瑇瑁二千一百三十觔，乳香三千五十六套四分套之一；後撥沉香三千二百裹，瑇瑁一千五百觔，乳香三千七百五十套。欲求沉、乳、瑇瑁裹、觔、套各價幾何？答曰：沉香每裹三百貫文；乳香毎套六十四貫文；瑇瑁每斤一百八十貫文。}{Question: The Goods Distribution Office {\zhsmall [this edition: \mbox{榷貨務,} the Quehuo Office]} issues goods 3 times, each issue reckoned at 1,470,000 guan of cash. First it issues 3,500 bundles of agarwood, 2,200 jin of tortoiseshell, and 375 sets of frankincense. Next it issues 2,970 bundles of agarwood, 2,130 jin of tortoiseshell, and \(3{,}056\tfrac{1}{4}\) sets of frankincense. Last it issues 3,200 bundles of agarwood, 1,500 jin of tortoiseshell, and 3,750 sets of frankincense. One wishes to find how much agarwood, frankincense, and tortoiseshell cost by the bundle, the jin, and the set. Answer: Agarwood is 300 guan of cash per bundle; frankincense is 64 guan of cash per set; tortoiseshell is 180 guan of cash per jin.}
\Unit{shushu-065.2}{65.2}{術曰：以方程求之，正負入之。列積及物數於下，布行數，各對本色，有分者通之，可約者約之，為定率。積、列數每以下項互徧乘之，毎視其積，以少减多，其下物數各随積正負之類：如同名相减，異名相加，正無人負之，負無人正之；其如同名相加，異名相减，正無人正之，負無人負之。使其下項物數得一數者為法，其積為寔，寔如法而一。所得，不計遍損或益諸積，各得法寔除之。餘倣此。}{Method: Seek it by Measures Side by Side, entering it by positives and negatives. Set out the totals and the quantities of goods beneath them in columns, each quantity opposite its own kind. Where there are fractions, convert them; where they can be reduced, reduce them. These are the definite rates. Each time cross-multiply the totals and all the numbers set out by the entries below. Each time check the totals and subtract the smaller from the larger. For each quantity of goods below, follow the rule for positives and negatives that goes with what was done to the totals. For subtraction, subtract for like signs and add for unlike signs. A positive with nothing to take it from is entered as negative; a negative with nothing to take it from is entered as positive. For addition, add for like signs and subtract for unlike signs. A positive with nothing to add it to is entered as positive; a negative with nothing to add it to is entered as negative. Bring the quantities below the total down to a single number. Take that number as the divisor and its total as the dividend. Divide the dividend by the divisor. Use what this gives throughout the totals, whether to subtract or to add. In each case find the divisor and dividend, and divide. Do the rest in the same way.}
\Unit{shushu-065.3}{65.3}{草曰：置凖錢一百四十七萬貫，為三次撥錢，為三行積數。次置先撥沉香三千五百裏，瑇瑁二千二百觔，乳香三百七十五觔，為右行物數。又列次撥沉香二千九百七十裹，瑇瑁二千一百三十觔，乳香三千五十六套四分套之一，為中行物。次列沉香三千二百裹，瑇瑁一千五百觔，乳香三千七百五十套，為左行之物。各以本色相對列之。}{Working: Set out the cash equivalent of 1,470,000 guan as the cash for the 3 issues, making the totals of the 3 columns. Next set out the first issue of 3,500 bundles of agarwood, 2,200 jin of tortoiseshell, and 375 jin {\zhsmall [this edition: tao]} of frankincense as the quantities in the right column. Then set out the second issue of 2,970 bundles of agarwood, 2,130 jin of tortoiseshell, and \(3{,}056\tfrac{1}{4}\) sets of frankincense as the goods in the middle column. Next set out 3,200 bundles of agarwood, 1,500 jin of tortoiseshell, and 3,750 sets of frankincense as the goods in the left column. Set them out with each kind opposite its own kind.}
\UnitTag{shushu-065.4}{65.4}
\Board{率圖\quad\emph{Rate Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{147000}&&&147,000&&\cr
\RodInt{3500}&&&3,500&&\cr
\RodInt{2200}&&&2,200&&\cr
\RodInt{375}&&&375&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{147000}&&&147,000&&\cr
\RodInt{2970}&&&2,970&&\cr
\RodInt{2130}&&&2,130&&\cr
\RodInt{3056}&&&3,056&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{147000}&&&147,000&&\cr
\RodInt{3200}&&&3,200&&\cr
\RodInt{1500}&&&1,500&&\cr
\RodInt{3750}&&&3,750&&\cr
}{150pt}{}}%
}{From right to left stand the right, the middle and the left column. The rows are the money in tens of guan, the agarwood, the tortoiseshell and the frankincense; of the frankincense of the middle column, 3,056 \(\frac{1}{4}\), the rods give the whole number.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{147000}&&&147,000&&\cr
\RodInt{3500}&&&3,500&&\cr
\RodInt{2200}&&&2,200&&\cr
\RodInt{375}&&&375&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{588000}&&&588,000&&\cr
\RodInt{11880}&&&11,880&&\cr
\RodInt{8520}&&&8,520&&\cr
\RodInt{12225}&&&12,225&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{147000}&&&147,000&&\cr
\RodInt{3200}&&&3,200&&\cr
\RodInt{1400}&&&1,400&&\cr
\RodInt{3750}&&&3,750&&\cr
}{150pt}{}}%
}{The middle column multiplied by 4. {[this edition: frame 3, row 3: the text has 1,500]}}
\Board{定率圖\quad\emph{Diagram of Definite Rates}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{5880}&&&5,880&&\cr
\RodInt{140}&&&140&&\cr
\RodInt{88}&&&88&&\cr
\RodInt{15}&&&15&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{39200}&&&39,200&&\cr
\RodInt{792}&&&792&&\cr
\RodInt{568}&&&568&&\cr
\RodInt{815}&&&815&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940}&&&2,940&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{}
\Unit{shushu-065.5}{65.5}{其中行乳香有四分套之一，便以母四通中行諸數，只内子一入乳香叚内：積得五百八十八萬貫，沉香得一萬一千八百八十裹，瑇瑁得八千五百二十觔，乳香得一萬二千二百二十五套。以右行求等，得二十五，俱約之：積得五萬八千八百貫，沉香得一百四十裹，瑇瑁得八十八觔，乳香得一十五套。以中行求等，得一十五，約之：積得三十九萬二千貫，沉香得七百九十二裹，瑇瑁得五百六十八觔，乳香得八百一十五套。以左行求等，得五，約之：積得二萬九千四百貫，沉香得六十四裹，瑇瑁得三十觔，乳香得七十五套。列為定率圖三行，副置求之。}{The frankincense in the middle column includes \(\tfrac{1}{4}\) of a set, so convert all the numbers in that column with the denominator, 4. Add the numerator, 1, into the frankincense entry only. This gives a total of 5,880,000 guan, 11,880 bundles of agarwood, 8,520 jin of tortoiseshell, and 12,225 sets of frankincense. Seek the common measure in the right column, getting 25, and reduce all the numbers by it. The total comes to 58,800 guan, agarwood to 140 bundles, tortoiseshell to 88 jin, and frankincense to 15 sets. Seek the common measure in the middle column, getting 15, and reduce by it. The total comes to 392,000 guan, agarwood to 792 bundles, tortoiseshell to 568 jin, and frankincense to 815 sets. Seek the common measure in the left column, getting 5 {\zhsmall [this edition: 50]}, and reduce by it. The total comes to 29,400 guan, agarwood to 64 bundles, tortoiseshell to 30 jin, and frankincense to 75 sets. Set them out as the 3 columns of the Diagram of Definite Rates. Set out a copy on the side and work it out.}
\Unit{shushu-065.6}{65.6}{今先欲去定圖下位乳香套數：一十五與左下七十五互乘左右兩行，右積得四百四十一萬貫，沉香一萬五百裹，瑇瑁得六千六百觔，乳香得一千一百二十五套；左積得四十四萬一千貫，沉香得九百六十一裹，瑇瑁得四百五十觔，乳香得一千一百二十五套。驗左積少，右積多，當以左行直減右行。畢，仍置定圖左行數。}{Now the first thing to remove is the number of sets of frankincense at the bottom of the Definite Diagram. Cross-multiply the left and right columns by 15 and the 75 at the bottom on the left. The right total comes to 4,410,000 guan, with 10,500 bundles of agarwood, 6,600 jin of tortoiseshell, and 1,125 sets of frankincense. The left total comes to 441,000 guan, with 961 bundles {\zhsmall [this edition: 960]} of agarwood, 450 jin of tortoiseshell, and 1,125 sets of frankincense. Check: the left total is smaller and the right total larger, so subtract the left column directly from the right. When that is done, set out the numbers of the left column from the Definite Diagram again.}
\Unit{shushu-065.7}{65.7}{維圖{\zhsmall 按：以上三圖名舊本未載，今依前題補之，以便檢閲。}}{Cross-Multiplication Diagram [Siku editors: The names of the three diagrams above were not recorded in the old edition. We have now supplied them after the preceding problem for ease of reference.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{441000}&&&441,000&&\cr
\RodInt{10500}&&&10,500&&\cr
\RodInt{6600}&&&6,600&&\cr
\RodInt{1125}&&&1,125&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{39200}&&&39,200&&\cr
\RodInt{792}&&&792&&\cr
\RodInt{568}&&&568&&\cr
\RodInt{815}&&&815&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{44100}&&&44,100&&\cr
\RodInt{960}&&&960&&\cr
\RodInt{450}&&&450&&\cr
\RodInt{1125}&&&1,125&&\cr
}{150pt}{}}%
}{The right column times 75, the left times 15.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{396900}&&&396,900&&\cr
\RodInt{9540}&&&9,540&&\cr
\RodInt{6150}&&&6,150&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{39200}&&&39,200&&\cr
\RodInt{792}&&&792&&\cr
\RodInt{568}&&&568&&\cr
\RodInt{815}&&&815&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940}&&&2,940&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{The left column subtracted from the right.}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{39690}&&&39,690&&\cr
\RodInt{9540}&&&9,540&&\cr
\RodInt{6150}&&&6,150&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940000}&&&2,940,000&&\cr
\RodInt{54400}&&&54,400&&\cr
\RodInt{42600}&&&42,600&&\cr
\RodInt{61125}&&&61,125&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2396100}&&&2,396,100&&\cr
\RodInt{52160}&&&52,160&&\cr
\RodInt{24450}&&&24,450&&\cr
\RodInt{61125}&&&61,125&&\cr
}{150pt}{}}%
}{The middle column times 75, the left times 815. {[this edition: frame 2, row 2: the text has 59,400]}}
\Unit{shushu-065.8}{65.8}{右積得三百九十六萬九千貫，沉香得九千五百四十裹，瑇瑁得六千一百五十觔。次驗中左兩行各有下位叚，又以左下七十五互乗中行，乃以中行下八百一十五互乗左行。畢，中積得二千九百四十萬貫，沉香得五萬九千四百裹，瑇瑁得四萬二千六百觔，乳香得六萬一千一百二十五套；左積得二千三百九十六萬一千貫，沉香得五萬二千一百六十觔，瑇瑁得二萬四千四百五十觔，乳香得六萬一千一百二十五套。驗左積少，中積多，以左行同名直減中行。畢，仍置定圖左行數。}{The right total comes to 3,969,000 guan, with 9,540 bundles of agarwood and 6,150 jin of tortoiseshell. Next check that the middle and left columns each have an entry at the bottom. Cross-multiply again, using the 75 at the bottom on the left to multiply the middle column and the 815 at the bottom of the middle column to multiply the left. When this is done, the middle total comes to 29,400,000 guan, with 59,400 bundles of agarwood, 42,600 jin of tortoiseshell, and 61,125 sets of frankincense. The left total comes to 23,961,000 guan, with 52,160 jin {\zhsmall [this edition: guo]} of agarwood, 24,450 jin of tortoiseshell, and 61,125 sets of frankincense. Check: the left total is smaller and the middle total larger. Subtract the left column directly from the middle, subtracting for like signs. When that is done, set out the numbers of the left column from the Definite Diagram again.}
\UnitTag{shushu-065.9}{65.9}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{396900}&&&396,900&&\cr
\RodInt{9540}&&&9,540&&\cr
\RodInt{6150}&&&6,150&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{543900}&&&543,900&&\cr
\RodInt{7240}&&&7,240&&\cr
\RodInt{18150}&&&18,150&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{294}&&&294&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{The left column subtracted from the middle.}
\Board{卜圖\quad\emph{Divination Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{13230}&&&13,230&&\cr
\RodInt{318}&&&318&&\cr
\RodInt{205}&&&205&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{54390}&&&54,390&&\cr
\RodInt{724}&&&724&&\cr
\RodInt{1815}&&&1,815&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940}&&&2,940&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{}
\Board{宫圖\quad\emph{Palace Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{24012450}&&&24,012,450&&\cr
\RodInt{577170}&&&577,170&&\cr
\RodInt{372075}&&&372,075&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{11149950}&&&11,149,950&&\cr
\RodInt{148420}&&&148,420&&\cr
\RodInt{372025}&&&372,025&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940}&&&2,940&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{{[this edition: frame 2, row 3: the text has 372,075]}}
\Unit{shushu-065.10}{65.10}{中積得五百四十三萬九千貫，沉香得七千二百四十裹，瑇瑁得一萬八千一百五十觔。今驗右中兩行數多，又求約之：其右行求得三十，約之，右積得一十三萬二千三百貫，沉香得三百一十八裹，瑇瑁得二百五觔；中行求得一十，約之，中積得五十四萬三千九百貫，沉香得七百二十四裹，瑇瑁得一千八百一一十五觔。}{The middle total comes to 5,439,000 guan, with 7,240 bundles of agarwood and 18,150 jin of tortoiseshell. Now check the right and middle columns: their numbers are large, so seek to reduce them again. For the right column find 30 and reduce by it, giving a right total of 132,300 guan, 318 bundles of agarwood, and 205 jin of tortoiseshell. For the middle column find 10 and reduce by it, giving a middle total of 543,900 guan, 724 bundles of agarwood, and 1,815 jin of tortoiseshell.}
\Unit{shushu-065.11}{65.11}{今又欲去中左行之瑇瑁，乃以中行瑇瑁一千八百一十五互乗右行：右積得二億四千一十二萬四千五百貫，沉香得五十七萬七千一百七十裹，瑇瑁得三十七萬二千七十五套。以卜右瑇瑁二百五觔互乗中行：中積一億一千一百四十九萬九千五百貫，沉香得一十四萬八千四百二十裹，瑇瑁得三十七萬二千七十五觔。今驗宫右積多，中積少，乃以中行直減右行。畢，仍置卜圖中行數。}{Now one also wishes to remove the tortoiseshell from the middle and left {\zhsmall [this edition: right]} columns. Cross-multiply, using the 1,815 of tortoiseshell in the middle column to multiply the right column. The right total comes to 240,124,500 guan, with 577,170 bundles of agarwood and 372,075 sets {\zhsmall [this edition: jin]} of tortoiseshell. Cross-multiply the middle column by the 205 jin of tortoiseshell on the right in the Divination Diagram. The middle total is 111,499,500 guan, with 148,420 bundles of agarwood and 372,075 jin of tortoiseshell. Now check the Palace Diagram: the right total is larger and the middle total smaller. So subtract the middle column directly from the right. When that is done, set out the numbers of the middle column from the Divination Diagram again.}
\UnitTag{shushu-065.12}{65.12}
\Board{干圖\quad\emph{Stem Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{12862500}&&&12,862,500&&\cr
\RodInt{423750}&&&423,750&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{54390}&&&54,390&&\cr
\RodInt{724}&&&724&&\cr
\RodInt{1815}&&&1,815&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940}&&&2,940&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{{[this edition: frame 1, row 2: the text has 428,750]}}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{54390}&&&54,390&&\cr
\RodInt{724}&&&724&&\cr
\RodInt{1815}&&&1,815&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{2940}&&&2,940&&\cr
\RodInt{64}&&&64&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{The right column divided by 428,750: 1 bundle of agarwood is 300 guan.}
\Board{支圖\quad\emph{Branch Diagram}}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{32670}&&&32,670&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1815}&&&1,815&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1020}&&&1,020&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{74}&&&74&&\cr
}{150pt}{}}%
}{{[this edition: frame 3, row 4: the calculation gives 75]}}
\Unit{shushu-065.13}{65.13}{今驗干圖右行叚數，只有沉香四十二萬八千七百五十裹，以為法；以右上積一億二千八百六十二萬五千貫為寔，寔如法而一，得三百貫，為沉香一裹價。便以中行沉香七百二十四乗三百貫，得二十一萬七千二百貫，減中行五十四萬三千九百貫，餘三十二萬六千七百貫，為中積，便減去中行沉香叚之數。次以左上沉香六十四乗三百貫，得一萬九千二百貫，減左積二萬九千四百貫，餘一萬二百貫，為左積，便減左上沉香裹數去之。今驗支圖中行，其下只有瑇瑁一千八百一十五觔，以為法；中積三十二萬六千七百貫為寔，寔如法而一，得一百八十貫，為瑇瑁價。}{Now check the entries in the right column of the Stem Diagram. There are only 428,750 bundles of agarwood. Take this as the divisor and the total at the top on the right, 128,625,000 guan, as the dividend. Divide the dividend by the divisor to get 300 guan as the price of 1 bundle of agarwood. Then multiply 300 guan by the 724 of agarwood in the middle column to get 217,200 guan. Subtract this from the middle column's 543,900 guan, leaving 326,700 guan as the middle total, and remove the number in the middle column's agarwood entry. Next multiply 300 guan by the 64 of agarwood at the top on the left to get 19,200 guan. Subtract this from the left total of 29,400 guan, leaving 10,200 guan as the left total, and remove the number of bundles of agarwood at the top on the left. Now check the middle column of the Branch Diagram. Under the total there are only 1,815 jin of tortoiseshell. Take this as the divisor and the middle total, 326,700 guan, as the dividend. Divide the dividend by the divisor to get 180 guan as the price of tortoiseshell.}
\Unit{shushu-065.14}{65.14}{閏圖{\zhsmall 按：此圖舊本亦未載名，今補。}}{Intercalation Diagram [Siku editors: The old edition did not give a name for this diagram either. We supply it now.]}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{18}&&&18&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{1020}&&&1,020&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{30}&&&30&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{}
\Board{}{\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{30}&&&30&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{18}&&&18&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{1}&&&1&&\cr
\RodInt{0}&&&0&&\cr
}{150pt}{}}%
\BoardFit{\Frame{\BoardStrut\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt&\hskip11pt{\color{Hairline}\vrule}\hskip9pt\hskip0.0pt\hfil#&#\hfil&#\hfil\hskip0.0pt}{\RodInt{480}&&&480&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{0}&&&0&&\cr
\RodInt{75}&&&75&&\cr
}{150pt}{}}%
}{The tortoiseshell subtracted from the left column: 75 sets of frankincense are 4,800 guan.}
\Unit{shushu-065.15}{65.15}{今驗閏圖左行有瑇瑁三十觔，以乘價一百八十貫，得五千四百貫，减左積一萬二百貫，餘四千八百貫，為左積。其下只有乳香七十五套，以為法；以積四千八百貫為寔，寔如法而一，得六十四貫，為乳香套價。此題並係俱正，補草。}{Now check the left column of the Intercalation Diagram. It has 30 jin of tortoiseshell. Multiply the price of 180 guan by this to get 5,400 guan. Subtract this from the left total of 10,200 guan, leaving 4,800 guan as the left total. Beneath it are only 75 sets of frankincense. Take this as the divisor and the total of 4,800 guan as the dividend. Divide the dividend by the divisor to get 64 guan as the price per set of frankincense. The entries in this problem are all positive. The working is supplied here.}
\UnitEnd{shushu-065.16}{65.16}{數學九章巻九下}{Mathematical Treatise in Nine Sections, Volume 9, Part 2}

%% file: appendix.tex
\clearpage\Drop{glossary}{0}{Chinese--English Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Chinese--English Glossary}
\noindent The terms of the text with the English used for them here. The numbers on the right lead to passages where the term stands. The references name a published English work that explains it; where none is given, the explanation rests on the text itself.\par
\GlossHead{The parts of a problem}
\TermRow{1}{問}{\Pinyin{FEFF007700E8006E}{w{\`e}n}}{question}{Each problem has a question with its answer \mbox{答曰,} a method 術曰 and a working \mbox{草曰.}}{\Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.10}{1.10}, \Go{u-shushu-002.7}{2.7}, \Go{u-shushu-002.8}{2.8} \dots}{Cullen 33}
\TermRow{2}{術曰}{\Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF007900750113}{yu{\=e}}}{method}{The rule in words. It often opens with the names of older methods: \mbox{以少廣求之,} seek it by Small Width; \mbox{連枝入之,} entering it by the linked-branch method.}{\Go{u-shushu-001.4}{1.4}, \Go{u-shushu-002.7}{2.7}, \Go{u-shushu-003.11}{3.11}, \Go{u-shushu-004.4}{4.4} \dots}{Cullen 33}
\TermRow{3}{草曰}{\Pinyin{FEFF006301CE006F}{c{\v a}o} \Pinyin{FEFF007900750113}{yu{\=e}}}{working}{The calculation in full, with its counting boards.}{\Go{u-shushu-003.13}{3.13}, \Go{u-shushu-004.8}{4.8}, \Go{u-shushu-005.9}{5.9}, \Go{u-shushu-006.7}{6.7} \dots}{}
\TermRow{4}{合問}{\Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF007700E8006E}{w{\`e}n}}{this agrees with the question}{Closes a working.}{\Go{u-shushu-004.19}{4.19}, \Go{u-shushu-006.3}{6.3}, \Go{u-shushu-006.15}{6.15}, \Go{u-shushu-009.8}{9.8} \dots}{}
\TermRow{5}{圖}{\Pinyin{FEFF007400FA}{t{\'u}}}{diagram}{A counting board as well as a drawing.}{\Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.10}{1.10}, \Go{u-shushu-001.13}{1.13}, \Go{u-shushu-001.17}{1.17} \dots}{}
\TermRow{6}{少廣\GlossSep 衰分\GlossSep 均輸\GlossSep 商功\GlossSep 方程\GlossSep 勾股}{\Pinyin{FEFF0073006801CE006F}{sh{\v a}o} \Pinyin{FEFF0067007501CE006E0067}{gu{\v a}ng}, \Pinyin{FEFF00630075012B}{cu{\={\i}}} \Pinyin{FEFF00660113006E}{f{\=e}n}, \Pinyin{FEFF006A016B006E}{j{\=u}n} \Pinyin{FEFF00730068016B}{sh{\=u}}, \Pinyin{FEFF007300680101006E0067}{sh{\=a}ng} \Pinyin{FEFF0067014D006E0067}{g{\=o}ng}, \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF0067014D0075}{g{\=o}u} \Pinyin{FEFF006701D4}{g{\v u}}}{Small Width; Sharing by Grades; Fair Transport; Assessing Labor; Measures Side by Side; Base and Altitude}{Chapters of the \emph{Nine Chapters}. Qin names them for their methods: roots, unequal shares, transport, volumes, linear equations, right triangles.}{\Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.5}{1.5}, \Go{u-shushu-002.5}{2.5}, \Go{u-shushu-010.4}{10.4}, \Go{u-shushu-032.3}{32.3} \dots}{Wylie 171--173}
\GlossHead{The Great Extension}
\TermRow{7}{大衍}{\Pinyin{FEFF006400E0}{d{\`a}} \Pinyin{FEFF007901CE006E}{y{\v a}n}}{the Great Extension}{Qin's method for finding a number from its remainders, after the Great Extension number 50 of the \emph{Book of Changes}.}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.5}{1.5}, \Go{u-shushu-001.8}{1.8} \dots}{Wylie 175, 177; Ho}
\TermRow{8}{大衍求一}{\Pinyin{FEFF006400E0}{d{\`a}} \Pinyin{FEFF007901CE006E}{y{\v a}n} \Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF0079012B}{y{\={\i}}}}{the Great Extension method of finding unity}{The part of it that finds the multiplier \(k\) with \(kg\equiv1\) for a residue \(g\) and its modulus.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.20}{2.20}, \Go{u-shushu-002.22}{2.22}, \Go{u-shushu-003.11}{3.11} \dots}{Wylie 176; Mikami 66, 68; Ho}
\TermRow{9}{元數}{\Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{original number}{A given divisor in whole numbers.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.7}{2.7}, \Go{u-shushu-002.9}{2.9}, \Go{u-shushu-002.10}{2.10} \dots}{Defined in \Go{u-shushu-002.7}{2.7}; Wylie 177; Mikami 65; Ho}
\TermRow{10}{收數\GlossSep 通數\GlossSep 復數}{\Pinyin{FEFF00730068014D0075}{sh{\=o}u} \Pinyin{FEFF0073006800F9}{sh{\`u}}, \Pinyin{FEFF0074014D006E0067}{t{\=o}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}, \Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{collected number; converted number; repeated number}{Divisors with decimals, with fractions, and ending in zeros.}{\Go{u-shushu-002.7}{2.7}, \Go{u-shushu-002.11}{2.11}, \Go{u-shushu-002.15}{2.15} \dots}{Defined in \Go{u-shushu-002.7}{2.7}}
\TermRow{11}{求等\GlossSep 等數}{\Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF0064011B006E0067}{d{\v e}ng}, \Pinyin{FEFF0064011B006E0067}{d{\v e}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{seek the common measure; common measure}{By taking the smaller number from the larger in turn.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.9}{2.9}, \Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.15}{2.15} \dots}{Cullen 39}
\TermRow{12}{連環求等}{\Pinyin{FEFF006C006900E1006E}{li{\'a}n} \Pinyin{FEFF0068007500E1006E}{hu{\'a}n} \Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF0064011B006E0067}{d{\v e}ng}}{seek the common measures in linked rings}{Of every two of the numbers in turn.}{\Go{u-shushu-002.9}{2.9}, \Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.16}{2.16}, \Go{u-shushu-003.11}{3.11} \dots}{Defined in \Go{u-shushu-002.10}{2.10}}
\TermRow{13}{總等\GlossSep 續等}{\Pinyin{FEFF007A01D2006E0067}{z{\v o}ng} \Pinyin{FEFF0064011B006E0067}{d{\v e}ng}, \Pinyin{FEFF007800F9}{x{\`u}} \Pinyin{FEFF0064011B006E0067}{d{\v e}ng}}{general common measure; continued common measure}{Of all the numbers together; of two numbers that have already been reduced.}{\Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.13}{2.13}, \Go{u-shushu-002.14}{2.14}, \Go{u-shushu-002.16}{2.16} \dots}{Defined in \Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.13}{2.13}}
\TermRow{14}{約竒弗約偶}{\Pinyin{FEFF007900750113}{yu{\=e}} \Pinyin{FEFF006A012B}{j{\={\i}}} \Pinyin{FEFF006600FA}{f{\'u}} \Pinyin{FEFF007900750113}{yu{\=e}} \Pinyin{FEFF01D20075}{{\v o}u}}{reduce the odd, not the even}{One number of the two is divided by the common measure, so that the two become prime to each other.}{\Go{u-shushu-002.9}{2.9}, \Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.16}{2.16}, \Go{u-shushu-003.11}{3.11} \dots}{Defined in \Go{u-shushu-002.10}{2.10}; Wylie 177}
\TermRow{15}{復乘}{\Pinyin{FEFF006600F9}{f{\`u}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{multiply back}{What is taken out of one number is multiplied into the other.}{\Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.16}{2.16}, \Go{u-shushu-004.4}{4.4}, \Go{u-shushu-006.6}{6.6} \dots}{Defined in \Go{u-shushu-002.10}{2.10}}
\TermRow{16}{定數\GlossSep 定母}{\Pinyin{FEFF006400EC006E0067}{d{\`{\i}}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}, \Pinyin{FEFF006400EC006E0067}{d{\`{\i}}ng} \Pinyin{FEFF006D01D4}{m{\v u}}}{definite number; definite modulus}{The divisors when every two of them are prime to each other.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.5}{2.5}, \Go{u-shushu-002.20}{2.20}, \Go{u-shushu-003.11}{3.11} \dots}{Wylie 176, 177; Mikami 66; Ho}
\TermRow{17}{衍母}{\Pinyin{FEFF007901CE006E}{y{\v a}n} \Pinyin{FEFF006D01D4}{m{\v u}}}{extension modulus}{The product \(M\) of the definite numbers.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.20}{2.20}, \Go{u-shushu-002.21}{2.21}, \Go{u-shushu-002.24}{2.24} \dots}{Wylie 176; Mikami 67; Ho}
\TermRow{18}{衍數}{\Pinyin{FEFF007901CE006E}{y{\v a}n} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{extension number}{\(M\) divided by one definite number.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.6}{2.6}, \Go{u-shushu-002.20}{2.20}, \Go{u-shushu-002.21}{2.21} \dots}{Wylie 176; Mikami 65; Ho}
\TermRow{19}{竒數}{\Pinyin{FEFF006A012B}{j{\={\i}}} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{residue}{What an extension number leaves when its definite number is taken away as often as it fits.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.5}{2.5}, \Go{u-shushu-002.21}{2.21}, \Go{u-shushu-002.22}{2.22} \dots}{Wylie 176; Mikami 66; Ho}
\TermRow{20}{乘率\GlossSep 乘數}{\Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{multiplier}{Times it, the residue leaves 1. In the calendar \mbox{因率,} \mbox{因數.}}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.5}{2.5}, \Go{u-shushu-002.20}{2.20}, \Go{u-shushu-002.22}{2.22} \dots}{Wylie 176; Mikami 66, 67; Ho}
\TermRow{21}{歸數}{\Pinyin{FEFF00670075012B}{gu{\={\i}}} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{returned number}{The number at the lower left of the board for finding unity.}{\Go{u-shushu-003.30}{3.30}}{Mikami 66; Ho}
\TermRow{22}{泛用\GlossSep 定用\GlossSep 正用}{\Pinyin{FEFF006600E0006E}{f{\`a}n} \Pinyin{FEFF007900F2006E0067}{y{\`o}ng}, \Pinyin{FEFF006400EC006E0067}{d{\`{\i}}ng} \Pinyin{FEFF007900F2006E0067}{y{\`o}ng}, \Pinyin{FEFF007A006800E8006E0067}{zh{\`e}ng} \Pinyin{FEFF007900F2006E0067}{y{\`o}ng}}{general, definite, correct use number}{Extension number times multiplier; the same, adjusted where common factors had been taken out.}{\Go{u-shushu-002.20}{2.20}, \Go{u-shushu-002.24}{2.24}, \Go{u-shushu-003.1}{3.1} \dots}{Defined in \Go{u-shushu-002.24}{2.24}; Wylie 177, 178; Mikami 67; Ho}
\TermRow{23}{總數}{\Pinyin{FEFF007A01D2006E0067}{z{\v o}ng} \Pinyin{FEFF0073006800F9}{sh{\`u}}}{total number}{The sum of the remainders times the use numbers.}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.5}{1.5}, \Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.7}{2.7} \dots}{Wylie 178}
\TermRow{24}{滿衍母去之}{\Pinyin{FEFF006D01CE006E}{m{\v a}n} \Pinyin{FEFF007901CE006E}{y{\v a}n} \Pinyin{FEFF006D01D4}{m{\v u}} \Pinyin{FEFF007100F9}{q{\`u}} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{remove the extension modulus as often as it fits}{\mbox{不滿:} what is left.}{\Go{u-shushu-003.1}{3.1}, \Go{u-shushu-003.2}{3.2}, \Go{u-shushu-003.11}{3.11}, \Go{u-shushu-003.42}{3.42} \dots}{Wylie 176; Mikami 67}
\TermRow{25}{所求率}{\Pinyin{FEFF0073007501D2}{su{\v o}} \Pinyin{FEFF0071006900FA}{qi{\'u}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{the rate sought}{The number that is left, the answer.}{\Go{u-shushu-003.1}{3.1}, \Go{u-shushu-004.17}{4.17}, \Go{u-shushu-006.3}{6.3}, \Go{u-shushu-006.15}{6.15}}{Defined in \Go{u-shushu-003.1}{3.1}}
\TermRow{26}{立天元一}{\Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF007400690101006E}{ti{\=a}n} \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF0079012B}{y{\={\i}}}}{set up one as the celestial element; set up the celestial element}{In the Great Extension the 1 that is put down at the start. In the algebra of the \emph{Siku} editors, as in Li Ye's \emph{Sea Mirror}, the unknown.}{\Go{u-shushu-001.5}{1.5}, \Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.5}{2.5}, \Go{u-shushu-002.20}{2.20} \dots}{Defined in \Go{u-shushu-002.5}{2.5}; Wylie 181; Mikami 65; Ho}
\GlossHead{The calendar}
\TermRow{27}{積年}{\Pinyin{FEFF006A012B}{j{\={\i}}} \Pinyin{FEFF006E006900E1006E}{ni{\'a}n}}{accumulated years}{The years since the epoch \mbox{上元,} when solstice, new moon and the cycle of 60 days began together.}{\Go{u-shushu-002.7}{2.7}, \Go{u-shushu-004.1}{4.1}, \Go{u-shushu-004.4}{4.4}, \Go{u-shushu-004.18}{4.18} \dots}{Ho; Theobald calendar}
\TermRow{28}{冬至}{\Pinyin{FEFF0064014D006E0067}{d{\=o}ng} \Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{winter solstice}{}{\Go{u-shushu-002.7}{2.7}, \Go{u-shushu-004.1}{4.1}, \Go{u-shushu-004.2}{4.2}, \Go{u-shushu-004.8}{4.8} \dots}{Wylie 179; Theobald calendar}
\TermRow{29}{氣\GlossSep 朔\GlossSep 閏}{\Pinyin{FEFF007100EC}{q{\`{\i}}}, \Pinyin{FEFF00730068007500F2}{shu{\`o}}, \Pinyin{FEFF007200F9006E}{r{\`u}n}}{qi, solar term; new moon; intercalation}{In these problems the qi is the winter solstice, and the intercalation the time from the new moon before it.}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.4}{1.4}, \Go{u-shushu-011.8}{11.8} \dots}{Wylie 180; Theobald calendar}
\TermRow{30}{甲子}{\Pinyin{FEFF006A006901CE}{ji{\v a}} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{jiazi}{The first day, or year, of the cycle of 60.}{\Go{u-shushu-002.7}{2.7}, \Go{u-shushu-004.1}{4.1}, \Go{u-shushu-004.4}{4.4}, \Go{u-shushu-004.6}{4.6} \dots}{Wylie 179; Ho; Theobald calendar}
\TermRow{31}{日法}{\Pinyin{FEFF007200EC}{r{\`{\i}}} \Pinyin{FEFF006601CE}{f{\v a}}}{day divisor}{The number of parts into which a calendar divides the day.}{\Go{u-shushu-005.1}{5.1}, \Go{u-shushu-011.10}{11.10}, \Go{u-shushu-011.11}{11.11}, \Go{u-shushu-011.14}{11.14} \dots}{Theobald calendar}
\TermRow{32}{氣骨\GlossSep 朔骨\GlossSep 閏骨}{\Pinyin{FEFF007100EC}{q{\`{\i}}} \Pinyin{FEFF006701D4}{g{\v u}}, \Pinyin{FEFF00730068007500F2}{shu{\`o}} \Pinyin{FEFF006701D4}{g{\v u}}, \Pinyin{FEFF007200F9006E}{r{\`u}n} \Pinyin{FEFF006701D4}{g{\v u}}}{qi-bone; new-moon bone; intercalary bone}{The time from the jiazi day to the solstice, from the jiazi day to the new moon, and from the new moon to the solstice.}{\Go{u-shushu-011.3}{11.3}, \Go{u-shushu-011.9}{11.9}, \Go{u-shushu-011.10}{11.10} \dots}{Defined in \Go{u-shushu-011.4}{11.4}, \Go{u-shushu-011.10}{11.10}}
\TermRow{33}{斗分}{\Pinyin{FEFF006401D20075}{d{\v o}u} \Pinyin{FEFF00660113006E}{f{\=e}n}}{Dipper fraction}{The part of a day by which the year is longer than 365 days.}{\Go{u-shushu-011.3}{11.3}, \Go{u-shushu-011.4}{11.4}, \Go{u-shushu-011.5}{11.5}, \Go{u-shushu-011.7}{11.7} \dots}{Defined in \Go{u-shushu-011.4}{11.4}}
\TermRow{34}{朔率\GlossSep 紀率\GlossSep 蔀率}{\Pinyin{FEFF00730068007500F2}{shu{\`o}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF006A00EC}{j{\`{\i}}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{new-moon rate; cycle rate; bu-cycle rate}{The parts in a month, 499,067; the parts in 60 days, 1,014,000; the day divisor 16,900 reduced by the common measure 52.}{\Go{u-shushu-011.14}{11.14}, \Go{u-shushu-011.15}{11.15}, \Go{u-shushu-011.16}{11.16} \dots}{Defined in \Go{u-shushu-011.16}{11.16}, \Go{u-shushu-011.17}{11.17}, \Go{u-shushu-012.3}{12.3}}
\TermRow{35}{入閏\GlossSep 元閏\GlossSep 閏縮}{\Pinyin{FEFF007200F9}{r{\`u}} \Pinyin{FEFF007200F9006E}{r{\`u}n}, \Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF007200F9006E}{r{\`u}n}, \Pinyin{FEFF007200F9006E}{r{\`u}n} \Pinyin{FEFF00730075014D}{su{\=o}}}{entering intercalation; epoch intercalation; intercalary contraction}{The time by which the solstice stands after a new moon, whole months taken away: for the years of the present epoch; for one epoch of 19,500 years; and what is still missing.}{\Go{u-shushu-011.14}{11.14}, \Go{u-shushu-011.15}{11.15}, \Go{u-shushu-011.17}{11.17} \dots}{Defined in \Go{u-shushu-011.16}{11.16}, \Go{u-shushu-011.17}{11.17}}
\GlossHead{Equations and their roots}
\TermRow{36}{實}{\Pinyin{FEFF0073006800ED}{sh{\'{\i}}}}{dividend}{The constant term. The editors print it as negative.}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.5}{1.5}, \Go{u-shushu-001.8}{1.8} \dots}{Wylie 183, 184; Mikami 74; Ho}
\TermRow{37}{法}{\Pinyin{FEFF006601CE}{f{\v a}}}{divisor}{}{\Go{u-shushu-001.2}{1.2}, \Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.5}{1.5} \dots}{Wylie 183; Cullen 27}
\TermRow{38}{從方\GlossSep 益方}{\Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{appended linear coefficient; augmenting linear coefficient}{The coefficient of \(x\). 從 marks a coefficient as positive, 益 as negative.}{\Go{u-shushu-017.9}{17.9}, \Go{u-shushu-017.12}{17.12}, \Go{u-shushu-020.7}{20.7}, \Go{u-shushu-020.8}{20.8} \dots}{Wylie 183, 184; Mikami 74}
\TermRow{39}{上亷\GlossSep 下亷}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng} \Pinyin{FEFF006C006900E1006E}{li{\'a}n}, \Pinyin{FEFF0078006900E0}{xi{\`a}} \Pinyin{FEFF006C006900E1006E}{li{\'a}n}}{upper edge coefficient; lower edge coefficient}{Coefficients between those of \(x\) and of the highest power. If there are more, they are counted: \mbox{二亷,} \mbox{三亷.} The print writes 亷 for \mbox{廉.}}{\Go{u-shushu-017.9}{17.9}, \Go{u-shushu-017.12}{17.12}, \Go{u-shushu-020.19}{20.19}, \Go{u-shushu-020.20}{20.20} \dots}{Wylie 183, 184; Mikami 74}
\TermRow{40}{從隅\GlossSep 益隅}{\Pinyin{FEFF007A00F2006E0067}{z{\`o}ng} \Pinyin{FEFF007900FA}{y{\'u}}, \Pinyin{FEFF007900EC}{y{\`{\i}}} \Pinyin{FEFF007900FA}{y{\'u}}}{appended corner coefficient; augmenting corner coefficient}{The coefficient of the highest power.}{\Go{u-shushu-020.7}{20.7}, \Go{u-shushu-020.8}{20.8}, \Go{u-shushu-020.17}{20.17}, \Go{u-shushu-020.19}{20.19} \dots}{Wylie 183, 184; Mikami 74}
\TermRow{41}{商\GlossSep 續商}{\Pinyin{FEFF007300680101006E0067}{sh{\=a}ng}, \Pinyin{FEFF007800F9}{x{\`u}} \Pinyin{FEFF007300680101006E0067}{sh{\=a}ng}}{quotient; continued quotient}{The root, digit by digit.}{\Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.15}{1.15}, \Go{u-shushu-020.11}{20.11}, \Go{u-shushu-020.21}{20.21} \dots}{Wylie 184}
\TermRow{42}{開平方\GlossSep 開立方}{\Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF007000ED006E0067}{p{\'{\i}}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF006B01010069}{k{\=a}i} \Pinyin{FEFF006C00EC}{l{\`{\i}}} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{extract the square root; extract the cube root}{Also said of equations of the second and third degree.}{\Go{u-shushu-016.9}{16.9}, \Go{u-shushu-016.11}{16.11}, \Go{u-shushu-062.15}{62.15} \dots}{Mikami 73, 74}
\TermRow{43}{三乗方\GlossSep 九乗方}{\Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}, \Pinyin{FEFF006A006901D4}{ji{\v u}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng} \Pinyin{FEFF00660101006E0067}{f{\=a}ng}}{third-multiplication power; ninth-multiplication power}{\(x^4\) and \(x^{10}\), after the number of multiplications.}{\Go{u-shushu-017.8}{17.8}, \Go{u-shushu-017.9}{17.9}, \Go{u-shushu-027.17}{27.17}, \Go{u-shushu-027.24}{27.24} \dots}{Mikami 72, 74; Ho}
\TermRow{44}{超\GlossSep 進\GlossSep 退}{\Pinyin{FEFF006300680101006F}{ch{\=a}o}, \Pinyin{FEFF006A00EC006E}{j{\`{\i}}n}, \Pinyin{FEFF0074007500EC}{tu{\`{\i}}}}{skip; advance; move back}{The coefficients move on the board by as many places as their power asks when the next digit of the root is sought.}{\Go{u-shushu-001.10}{1.10}, \Go{u-shushu-013.11}{13.11}, \Go{u-shushu-017.9}{17.9} \dots}{Mikami 75, 76}
\TermRow{45}{生}{\Pinyin{FEFF007300680113006E0067}{sh{\=e}ng}}{multiply}{\mbox{以商生隅:} multiply the corner coefficient by the quotient; the product goes into the coefficient above it.}{\Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.12}{1.12}, \Go{u-shushu-001.18}{1.18}, \Go{u-shushu-002.22}{2.22} \dots}{Mikami 75}
\TermRow{46}{消}{\Pinyin{FEFF007800690101006F}{xi{\=a}o}}{cancel}{Take a positive and a negative number from each other.}{\Go{u-shushu-010.11}{10.11}, \Go{u-shushu-011.17}{11.17}, \Go{u-shushu-020.10}{20.10}, \Go{u-shushu-020.13}{20.13} \dots}{}
\TermRow{47}{連枝\GlossSep 同休}{\Pinyin{FEFF006C006900E1006E}{li{\'a}n} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}, \Pinyin{FEFF007400F3006E0067}{t{\'o}ng} \Pinyin{FEFF007401D0}{t{\v{\i}}}}{linked-branch; same-body}{Root extraction when the corner coefficient is not 1. 休 is printed for \mbox{体.} The dividend is multiplied by the corner coefficient, and the root divided by it.}{\Go{u-shushu-017.8}{17.8}, \Go{u-shushu-019.2}{19.2}, \Go{u-shushu-025.21}{25.21}, \Go{u-shushu-026.3}{26.3} \dots}{Defined in \Go{u-shushu-022.9}{22.9}, \Go{u-shushu-025.21}{25.21}, \Go{u-shushu-026.18}{26.18}}
\TermRow{48}{玲瓏}{\Pinyin{FEFF006C00ED006E0067}{l{\'{\i}}ng} \Pinyin{FEFF006C00F3006E0067}{l{\'o}ng}}{openwork}{Root extraction when only the even powers stand on the board and the places between are empty.}{\Go{u-shushu-020.19}{20.19}, \Go{u-shushu-023.11}{23.11}, \Go{u-shushu-027.17}{27.17}, \Go{u-shushu-027.20}{27.20} \dots}{Defined in \Go{u-shushu-027.20}{27.20}; Wylie 184; Ho}
\TermRow{49}{翻法}{\Pinyin{FEFF00660101006E}{f{\=a}n} \Pinyin{FEFF006601CE}{f{\v a}}}{reversal method}{The dividend changes its sign after the first digit of the root.}{\Go{u-shushu-020.17}{20.17}, \Go{u-shushu-020.19}{20.19}, \Go{u-shushu-020.27}{20.27}}{Defined in \Go{u-shushu-020.19}{20.19}}
\TermRow{50}{投胎}{\Pinyin{FEFF007400F30075}{t{\'o}u} \Pinyin{FEFF007401010069}{t{\=a}i}}{entering the womb}{The dividend grows after the first digit, because the linear coefficient is negative.}{\Go{u-shushu-020.7}{20.7}}{Defined in \Go{u-shushu-020.7}{20.7}}
\TermRow{51}{不盡}{\Pinyin{FEFF006200F9}{b{\`u}} \Pinyin{FEFF006A00EC006E}{j{\`{\i}}n}}{remainder}{What is left when the root or the quotient does not come out. \mbox{命之:} name it as a fraction.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.21}{2.21}, \Go{u-shushu-011.5}{11.5}, \Go{u-shushu-011.9}{11.9} \dots}{Cullen 27}
\GlossHead{Words of calculation}
\TermRow{52}{列\GlossSep 置}{\Pinyin{FEFF006C006900E8}{li{\`e}}, \Pinyin{FEFF007A006800EC}{zh{\`{\i}}}}{set out}{Put numbers down in rods.}{\Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-002.7}{2.7}, \Go{u-shushu-002.20}{2.20} \dots}{Cullen 39}
\TermRow{53}{上\GlossSep 副\GlossSep 次\GlossSep 下}{\Pinyin{FEFF0073006800E0006E0067}{sh{\`a}ng}, \Pinyin{FEFF006600F9}{f{\`u}}, \Pinyin{FEFF006300EC}{c{\`{\i}}}, \Pinyin{FEFF0078006900E0}{xi{\`a}}}{top; side; next; bottom}{Four places of a column.}{\Go{u-shushu-001.5}{1.5}, \Go{u-shushu-001.9}{1.9}, \Go{u-shushu-002.5}{2.5}, \Go{u-shushu-003.18}{3.18} \dots}{}
\TermRow{54}{約}{\Pinyin{FEFF007900750113}{yu{\=e}}}{reduce}{Divide by a common measure.}{\Go{u-shushu-002.4}{2.4}, \Go{u-shushu-002.9}{2.9}, \Go{u-shushu-002.10}{2.10}, \Go{u-shushu-002.13}{2.13} \dots}{Cullen 38}
\TermRow{55}{通\GlossSep 通分内子}{\Pinyin{FEFF0074014D006E0067}{t{\=o}ng}, \Pinyin{FEFF0074014D006E0067}{t{\=o}ng} \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006E00E0}{n{\`a}} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{let pass into one another, convert; convert into parts and add in the numerator}{}{\Go{u-shushu-001.5}{1.5}, \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-002.13}{2.13}, \Go{u-shushu-004.8}{4.8} \dots}{Chemla 35}
\TermRow{56}{分母\GlossSep 分子}{\Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF006D01D4}{m{\v u}}, \Pinyin{FEFF00660113006E}{f{\=e}n} \Pinyin{FEFF007A01D0}{z{\v{\i}}}}{denominator; numerator}{Literally mother and child of the part.}{\Go{u-shushu-002.7}{2.7}, \Go{u-shushu-002.12}{2.12}, \Go{u-shushu-002.14}{2.14}, \Go{u-shushu-020.11}{20.11} \dots}{Cullen 27, 28}
\TermRow{57}{率}{\Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}}{rate}{A number that stands in proportion to others.}{\Go{u-shushu-001.15}{1.15}, \Go{u-shushu-002.20}{2.20}, \Go{u-shushu-002.22}{2.22}, \Go{u-shushu-002.24}{2.24} \dots}{Cullen 64}
\TermRow{58}{互乘\GlossSep 維乘}{\Pinyin{FEFF006800F9}{h{\`u}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007700E90069}{w{\'e}i} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{cross-multiply}{}{\Go{u-shushu-002.13}{2.13}, \Go{u-shushu-002.14}{2.14}, \Go{u-shushu-057.17}{57.17} \dots}{Cullen 83}
\TermRow{59}{互換}{\Pinyin{FEFF006800F9}{h{\`u}} \Pinyin{FEFF0068007500E0006E}{hu{\`a}n}}{mutual exchange}{A chain of the rule of three.}{\Go{u-shushu-040.6}{40.6}, \Go{u-shushu-057.5}{57.5}}{}
\TermRow{60}{自乘\GlossSep 自之}{\Pinyin{FEFF007A00EC}{z{\`{\i}}} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}, \Pinyin{FEFF007A00EC}{z{\`{\i}}} \Pinyin{FEFF007A0068012B}{zh{\={\i}}}}{multiply by itself, square}{}{\Go{u-shushu-017.2}{17.2}, \Go{u-shushu-017.10}{17.10}, \Go{u-shushu-020.7}{20.7}, \Go{u-shushu-020.8}{20.8} \dots}{Cullen 26}
\TermRow{61}{冪}{\Pinyin{FEFF006D00EC}{m{\`{\i}}}}{square}{Of a length. In a figure also the area.}{\Go{u-shushu-016.9}{16.9}, \Go{u-shushu-016.10}{16.10}, \Go{u-shushu-016.11}{16.11}, \Go{u-shushu-016.12}{16.12} \dots}{Mikami 24}
\TermRow{62}{如法而一}{\Pinyin{FEFF007200FA}{r{\'u}} \Pinyin{FEFF006601CE}{f{\v a}} \Pinyin{FEFF00E90072}{{\'e}r} \Pinyin{FEFF0079012B}{y{\={\i}}}}{divide by the divisor}{}{\Go{u-shushu-016.14}{16.14}, \Go{u-shushu-025.9}{25.9}, \Go{u-shushu-027.2}{27.2}, \Go{u-shushu-030.11}{30.11} \dots}{Cullen 27}
\TermRow{63}{反錐差\GlossSep 方錐差\GlossSep 蒺藜差}{\Pinyin{FEFF006601CE006E}{f{\v a}n} \Pinyin{FEFF007A00680075012B}{zhu{\={\i}}} \Pinyin{FEFF006300680101}{ch{\=a}}, \Pinyin{FEFF00660101006E0067}{f{\=a}ng} \Pinyin{FEFF007A00680075012B}{zhu{\={\i}}} \Pinyin{FEFF006300680101}{ch{\=a}}, \Pinyin{FEFF006A00ED}{j{\'{\i}}} \Pinyin{FEFF006C00ED}{l{\'{\i}}} \Pinyin{FEFF006300680101}{ch{\=a}}}{inverted-cone gradation; square-pyramid gradation; caltrop gradation}{The weights 3, 2, 1; 1, 4, 9; 1, 3, 6 in a division into unequal shares.}{\Go{u-shushu-042.8}{42.8}, \Go{u-shushu-042.12}{42.12}, \Go{u-shushu-042.13}{42.13}}{Defined in \Go{u-shushu-042.12}{42.12}}
\TermRow{64}{錐行}{\Pinyin{FEFF007A00680075012B}{zhu{\={\i}}} \Pinyin{FEFF007800ED006E0067}{x{\'{\i}}ng}}{awl formation}{Numbers set out in order of size.}{\Go{u-shushu-007.9}{7.9}, \Go{u-shushu-007.20}{7.20}, \Go{u-shushu-032.3}{32.3}, \Go{u-shushu-032.8}{32.8} \dots}{Defined in \Go{u-shushu-007.9}{7.9}}
\TermRow{65}{直減}{\Pinyin{FEFF007A006800ED}{zh{\'{\i}}} \Pinyin{FEFF006A006901CE006E}{ji{\v a}n}}{subtract directly}{One column of the measures side by side from another.}{\Go{u-shushu-022.7}{22.7}, \Go{u-shushu-064.7}{64.7}, \Go{u-shushu-065.6}{65.6}, \Go{u-shushu-065.8}{65.8} \dots}{Defined in \Go{u-shushu-064.7}{64.7}}
\GlossHead{Figures, heights and distances}
\TermRow{66}{廣\GlossSep 闊\GlossSep 長\GlossSep 袤}{\Pinyin{FEFF0067007501CE006E0067}{gu{\v a}ng}, \Pinyin{FEFF006B007500F2}{ku{\`o}}, \Pinyin{FEFF0063006800E1006E0067}{ch{\'a}ng}, \Pinyin{FEFF006D00E0006F}{m{\`a}o}}{breadth; width; length; length}{}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.13}{1.13}, \Go{u-shushu-007.4}{7.4} \dots}{Cullen 92, 111}
\TermRow{67}{高\GlossSep 深\GlossSep 厚}{\Pinyin{FEFF00670101006F}{g{\=a}o}, \Pinyin{FEFF007300680113006E}{sh{\=e}n}, \Pinyin{FEFF006800F20075}{h{\`o}u}}{height; depth; thickness}{}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.19}{1.19} \dots}{Cullen 101}
\TermRow{68}{大斜\GlossSep 中斜\GlossSep 小斜}{\Pinyin{FEFF006400E0}{d{\`a}} \Pinyin{FEFF0078006900E9}{xi{\'e}}, \Pinyin{FEFF007A0068014D006E0067}{zh{\=o}ng} \Pinyin{FEFF0078006900E9}{xi{\'e}}, \Pinyin{FEFF0078006901CE006F}{xi{\v a}o} \Pinyin{FEFF0078006900E9}{xi{\'e}}}{longest, middle, shortest oblique side}{Of a triangle. In a field with two points the longer and the shorter side.}{\Go{u-shushu-020.16}{20.16}, \Go{u-shushu-020.17}{20.17}, \Go{u-shushu-021.1}{21.1} \dots}{Mikami 70}
\TermRow{69}{積}{\Pinyin{FEFF006A012B}{j{\={\i}}}}{area; volume}{Literally what is piled up.}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.10}{1.10}, \Go{u-shushu-001.12}{1.12} \dots}{Cullen 92}
\TermRow{70}{尖田\GlossSep 蕉葉\GlossSep 環田\GlossSep 漂田}{\Pinyin{FEFF006A00690101006E}{ji{\=a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF006A00690101006F}{ji{\=a}o} \Pinyin{FEFF007900E8}{y{\`e}}, \Pinyin{FEFF0068007500E1006E}{hu{\'a}n} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}, \Pinyin{FEFF007000690101006F}{pi{\=a}o} \Pinyin{FEFF0074006900E1006E}{ti{\'a}n}}{pointed field; banana-leaf field; ring field; washed-away field}{Two triangles on one base; two segments of a circle on one chord; a ring; a triangle of which water has taken a corner.}{\Go{u-shushu-020.15}{20.15}, \Go{u-shushu-022.1}{22.1}, \Go{u-shushu-022.5}{22.5}, \Go{u-shushu-023.4}{23.4} \dots}{Defined in \Go{u-shushu-020.16}{20.16}, \Go{u-shushu-022.1}{22.1}, \Go{u-shushu-023.5}{23.5}, \Go{u-shushu-022.6}{22.6}; Mikami 70, 71}
\TermRow{71}{圓率\GlossSep 宻率\GlossSep 周三徑一}{\Pinyin{FEFF0079007500E1006E}{yu{\'a}n} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF006D00EC}{m{\`{\i}}} \Pinyin{FEFF006C01DC}{l{\leavevmode\rlap{\raise.62ex\hbox{\kern.04em\`{}}}\"u}}, \Pinyin{FEFF007A0068014D0075}{zh{\=o}u} \Pinyin{FEFF00730101006E}{s{\=a}n} \Pinyin{FEFF006A00EC006E0067}{j{\`{\i}}ng} \Pinyin{FEFF0079012B}{y{\={\i}}}}{circle rate; precise rate; circumference 3, diameter 1}{The precise rate is \(\frac{22}{7}\). In the ring of 23.6 the square of the circumference is ten times that of the diameter.}{\Go{u-shushu-018.1}{18.1}, \Go{u-shushu-027.20}{27.20}, \Go{u-shushu-056.16}{56.16} \dots}{Mikami 70; Ho}
\TermRow{72}{表\GlossSep 人目}{\Pinyin{FEFF0062006901CE006F}{bi{\v a}o}, \Pinyin{FEFF007200E9006E}{r{\'e}n} \Pinyin{FEFF006D00F9}{m{\`u}}}{sighting pole; the eye}{}{\Go{u-shushu-001.14}{1.14}, \Go{u-shushu-008.4}{8.4}, \Go{u-shushu-025.6}{25.6}, \Go{u-shushu-025.9}{25.9} \dots}{Mikami 7}
\TermRow{73}{重差}{\Pinyin{FEFF0063006800F3006E0067}{ch{\'o}ng} \Pinyin{FEFF006300680101}{ch{\=a}}}{double differences}{Heights and distances from two sightings, as in Liu Hui's \emph{Sea Island}.}{\Go{u-shushu-001.14}{1.14}, \Go{u-shushu-025.4}{25.4}, \Go{u-shushu-025.9}{25.9}, \Go{u-shushu-027.2}{27.2} \dots}{Defined in \Go{u-shushu-025.4}{25.4}}
\GlossHead{Works, trade and tax}
\TermRow{74}{工\GlossSep 功程}{\Pinyin{FEFF0067014D006E0067}{g{\=o}ng}, \Pinyin{FEFF0067014D006E0067}{g{\=o}ng} \Pinyin{FEFF0063006800E9006E0067}{ch{\'e}ng}}{workday; work quota}{The work of one person in a day, and how much of it is set.}{\Go{u-shushu-008.5}{8.5}, \Go{u-shushu-044.5}{44.5}, \Go{u-shushu-044.6}{44.6}, \Go{u-shushu-057.3}{57.3} \dots}{Cullen 61}
\TermRow{75}{物力\GlossSep 力}{\Pinyin{FEFF007700F9}{w{\`u}} \Pinyin{FEFF006C00EC}{l{\`{\i}}}, \Pinyin{FEFF006C00EC}{l{\`{\i}}}}{property assessment; assessment weight}{The wealth by which labor and taxes are shared out.}{\Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.15}{1.15}, \Go{u-shushu-008.1}{8.1}, \Go{u-shushu-008.2}{8.2} \dots}{Defined in \Go{u-shushu-008.1}{8.1}}
\TermRow{76}{和買\GlossSep 和糴}{\Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF006D01CE0069}{m{\v a}i}, \Pinyin{FEFF006800E9}{h{\'e}} \Pinyin{FEFF006400ED}{d{\'{\i}}}}{harmonious purchase}{Silk and grain that the government buys at its own price; by Qin's time a tax.}{\Go{u-shushu-031.13}{31.13}, \Go{u-shushu-032.2}{32.2}, \Go{u-shushu-040.5}{40.5}, \Go{u-shushu-060.14}{60.14} \dots}{Theobald hemai}
\TermRow{77}{舊㑹\GlossSep 新㑹}{\Pinyin{FEFF006A006900F9}{ji{\`u}} \Pinyin{FEFF0068007500EC}{hu{\`{\i}}}, \Pinyin{FEFF0078012B006E}{x{\={\i}}n} \Pinyin{FEFF0068007500EC}{hu{\`{\i}}}}{old notes; new notes}{Paper money of an earlier and a later issue. A new note was worth five old ones.}{\Go{u-shushu-040.10}{40.10}, \Go{u-shushu-040.11}{40.11}, \Go{u-shushu-040.16}{40.16}, \Go{u-shushu-041.1}{41.1} \dots}{Defined in \Go{u-shushu-040.11}{40.11}; Theobald huizi}
\TermRow{78}{貫\GlossSep 文}{\Pinyin{FEFF0067007500E0006E}{gu{\`a}n}, \Pinyin{FEFF007700E9006E}{w{\'e}n}}{guan; wen}{A string of 1,000 cash; one cash.}{\Go{u-shushu-001.2}{1.2}, \Go{u-shushu-001.3}{1.3}, \Go{u-shushu-001.17}{1.17}, \Go{u-shushu-005.4}{5.4} \dots}{Theobald huizi}
\TermRow{79}{足\GlossSep 陌}{\Pinyin{FEFF007A00FA}{z{\'u}}, \Pinyin{FEFF006D00F2}{m{\`o}}}{full cash; hundred rate}{Payments counted a smaller number of coins, often 77, as 100. Full cash counts 100 as 100.}{\Go{u-shushu-001.5}{1.5}, \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-005.4}{5.4}, \Go{u-shushu-005.5}{5.5} \dots}{Defined in \Go{u-shushu-005.5}{5.5}}
\TermRow{80}{度牒}{\Pinyin{FEFF006400F9}{d{\`u}} \Pinyin{FEFF0064006900E9}{di{\'e}}}{ordination certificate}{Sold by the government; it freed its owner from taxes.}{\Go{u-shushu-043.1}{43.1}, \Go{u-shushu-043.3}{43.3}, \Go{u-shushu-063.6}{63.6}, \Go{u-shushu-063.8}{63.8} \dots}{Theobald dudie}
\TermRow{81}{本\GlossSep 息}{\Pinyin{FEFF0062011B006E}{b{\v e}n}, \Pinyin{FEFF0078012B}{x{\={\i}}}}{principal; interest}{}{\Go{u-shushu-001.4}{1.4}, \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-002.7}{2.7}, \Go{u-shushu-005.4}{5.4} \dots}{Cullen 58}
\Subhead{Works cited in the glossary}
\begingroup\small\raggedright
\noindent\hangindent=1.2em A.~Wylie, Jottings on the science of the Chinese: arithmetic, \emph{North China Herald}, Shanghai, 1852; reprinted in his \emph{Chinese Researches}, Shanghai, 1897, 159--194. \href{https://archive.org/details/chineseresearche00wyliuoft}{Free to read}; cited by page of the reprint.\par\smallskip
\noindent\hangindent=1.2em Y.~Mikami, \emph{The Development of Mathematics in China and Japan}, Teubner, Leipzig, 1913; pages 63--78 describe this work. Cited by page.\par\smallskip
\noindent\hangindent=1.2em Ho Peng Yoke, Ch'in Chiu-shao, in \emph{Dictionary of Scientific Biography}, vol.~3, Scribner, New York, 1971. \href{https://mathshistory.st-andrews.ac.uk/DSB/Qin_Jiushao.pdf}{Free to read}, without page numbers.\par\smallskip
\noindent\hangindent=1.2em K.~Chemla, Reading instructions of the past, classifying them, and reclassifying them, \emph{BJHS Themes} 5 (2020), 15--37. \href{https://doi.org/10.1017/bjt.2020.2}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em C.~Cullen, \emph{The \emph{\Pinyin{FEFF0053007500E0006E}{Su{\`a}n} \Pinyin{FEFF0073006800F9}{sh{\`u}} \Pinyin{FEFF00730068016B}{sh{\=u}}} `Writings on reckoning'}, Needham Research Institute Working Papers, 2004. \href{https://www.nri.cam.ac.uk/wp-content/uploads/2026/01/SuanshushuC.Cullen2004.pdf}{Free to read}; cited by page.\par\smallskip
\noindent\hangindent=1.2em U.~Theobald, \emph{ChinaKnowledge.de: An Encyclopaedia on Chinese History, Literature and Art}. \href{http://www.chinaknowledge.de/History/Terms/calendar.html}{Free to read}; cited by article.\par\smallskip
\endgroup
\clearpage\Drop{measures}{0}{Measures and Numbers}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Measures and Numbers}
\Subhead{How to read a counting board}
\noindent A board shows the numbers as they lay in rods on the counting surface. On the left it has the rods with the Chinese words printed beside them, on the right the same numbers and words in English. A sentence beside or under a board belongs to the print; the small type under it is an explanation by this edition. The frames of the print follow one another from right to left; here they follow from left to right and downwards. Within a frame the columns stand as in the print. A line joins two numbers that are worked together.\par\smallskip
\noindent Units, hundreds and tens of thousands stand upright, tens and thousands lie. A circle is an empty place.\par\smallskip
\noindent\hbox to\linewidth{\small\hbox to .1\linewidth{upright\hfil}\Tian{1}\,1\hfil\Tian{2}\,2\hfil\Tian{3}\,3\hfil\Tian{4}\,4\hfil\Tian{5}\,5\hfil\Tian{6}\,6\hfil\Tian{7}\,7\hfil\Tian{8}\,8\hfil\Tian{9}\,9}\par\smallskip
\noindent\hbox to\linewidth{\small\hbox to .1\linewidth{lying\hfil}\Tian{10}\,10\hfil\Tian{20}\,20\hfil\Tian{30}\,30\hfil\Tian{40}\,40\hfil\Tian{50}\,50\hfil\Tian{60}\,60\hfil\Tian{70}\,70\hfil\Tian{80}\,80\hfil\Tian{90}\,90}\par\medskip
\noindent Three kinds of board come back throughout the work.\par\smallskip
\begingroup\leftskip=1.2em\parindent=0pt
\hskip-1.2em\hbox to1.2em{1.\hfil}\emph{Finding unity} (\Go{u-shushu-003.11}{3.11}). The residue stands at the upper right, the definite modulus at the lower right, and one rod, the celestial element, at the upper left. The two numbers on the right are divided into each other in turn, and the quotients carry the left side along, until the upper right has become 1. Then the upper left is the multiplier.\par\smallskip
\hskip-1.2em\hbox to1.2em{2.\hfil}\emph{Root extraction} (\Go{u-shushu-020.26}{20.26}). From the top: the root 商, the dividend 實, the coefficients of \(x\), \(x^2\) and so on, with the corner coefficient 隅 at the bottom. Each frame is one step: a coefficient is multiplied by the new digit and goes into the one above it. This is the scheme that Horner published in 1819. The words give the signs: 正 and 從 positive, 負 and 益 negative. The original had them in red and black (\Go{u-shushu-027.21}{27.21}).\par\smallskip
\hskip-1.2em\hbox to1.2em{3.\hfil}\emph{Measures side by side} (\Go{u-shushu-064.7}{64.7}). Each column is one linear equation; columns are multiplied and taken from each other until each holds one unknown.\par
\endgroup\medskip
\Subhead{Measures}
\noindent The measures are those of the Southern Song. The numbers on the right lead to a passage that uses the relation.\par\vskip 6pt
\noindent\begin{minipage}[t]{.48\linewidth}\small\raggedright
{\color{Ink}Length and area}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{\hskip .02\linewidth}>{\raggedright\arraybackslash}p{.2\linewidth}@{}}
分 \emph{fen}&10 釐 \emph{li}, 100 毫 \emph{hao}&\\
寸 \emph{cun}&10 \emph{fen}&\\
尺 \emph{chi}&10 \emph{cun}&\\
丈 \emph{zhang}&10 \emph{chi}&\Go{u-shushu-060.16}{60.16}\\
匹 \emph{pi}&4 \emph{zhang}, of cloth&\Go{u-shushu-032.5}{32.5}\\
步 \emph{bu}&5 \emph{chi}; in 8.1 it is 5.8&\Go{u-shushu-025.6}{25.6}, \Go{u-shushu-008.1}{8.1}\\
里 \emph{li}&360 \emph{bu}; in 21.1 it is 300&\Go{u-shushu-025.6}{25.6}, \Go{u-shushu-021.1}{21.1}\\
角 \emph{jiao}&60 square \emph{bu}&\Go{u-shushu-022.1}{22.1}\\
畝 \emph{mu}&240 square \emph{bu}&\Go{u-shushu-021.3}{21.3}\\
頃 \emph{qing}&100 \emph{mu}&\Go{u-shushu-021.3}{21.3}\\
\end{tabular}\par\vskip 8pt
{\color{Ink}Time and the circle}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{\hskip .02\linewidth}>{\raggedright\arraybackslash}p{.2\linewidth}@{}}
日 \emph{ri}&day, 100 刻 \emph{ke}&\Go{u-shushu-011.5}{11.5}\\
刻 \emph{ke}&100 分 \emph{fen}&\Go{u-shushu-011.5}{11.5}\\
分 \emph{fen}&100 杪 \emph{miao}, printed for 秒&\Go{u-shushu-011.5}{11.5}\\
紀 \emph{ji}&cycle of 60 days&\Go{u-shushu-011.5}{11.5}\\
度 \emph{du}&degree; a quarter of the circle has 91.3144&\Go{u-shushu-016.17}{16.17}\\
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.48\linewidth}\small\raggedright
{\color{Ink}Grain and goods}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{\hskip .02\linewidth}>{\raggedright\arraybackslash}p{.2\linewidth}@{}}
合 \emph{ge}&10 勺 \emph{shao}&\\
升 \emph{sheng}&10 \emph{ge}&\\
斗 \emph{dou}&10 \emph{sheng}&\Go{u-shushu-006.15}{6.15}\\
石 \emph{dan}&10 \emph{dou}; it fills 2.5 cubic \emph{chi}&\Go{u-shushu-060.16}{60.16}\\
斛 \emph{hu}&a measuring vessel: 5 \emph{dou}; in 6.6 it holds 83, 110 or 135 \emph{sheng}&\Go{u-shushu-060.18}{60.18}, \Go{u-shushu-006.6}{6.6}\\
兩 \emph{liang}&10 錢 \emph{qian} or 24 銖 \emph{zhu}&\Go{u-shushu-037.3}{37.3}, \Go{u-shushu-063.10}{63.10}\\
斤 \emph{jin}&16 \emph{liang}; also printed 觔&\Go{u-shushu-064.14}{64.14}\\
\end{tabular}\par\vskip 8pt
{\color{Ink}Money}\par\vskip 3pt\Rule\vskip 4pt
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}@{\hskip .03\linewidth}>{\raggedright\arraybackslash}p{.55\linewidth}@{\hskip .02\linewidth}>{\raggedright\arraybackslash}p{.2\linewidth}@{}}
文 \emph{wen}&one copper coin, cash 錢&\\
陌 \emph{mo}&a hundred of cash, officially counted with 77 coins&\Go{u-shushu-005.5}{5.5}\\
貫 \emph{guan}&1,000 \emph{wen}&\Go{u-shushu-040.11}{40.11}\\
新㑹&new notes, each worth 5 of the old notes 舊㑹&\Go{u-shushu-040.11}{40.11}\\
\end{tabular}
\end{minipage}\par

\clearpage\Drop{voice}{0}{Older English and Ours}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Older English and Ours}
\noindent Alexander Wylie wrote on Chinese arithmetic in the \emph{North China Herald} in 1852 (“Jottings on the Science of the Chinese”; reprinted in his \emph{Chinese Researches}, Shanghai, 1897, \href{https://archive.org/details/chineseresearche00wyliuoft}{pp.~159--194}). Two of the problems that he translated are from this book. Yoshio Mikami translated some more in \emph{The Development of Mathematics in China and Japan} (Leipzig: Teubner, 1913); three of them stand here, without the letters that he writes beside the numbers for his formulas. The older English stands above ours. In the third passage Mikami's rudder is a ladder (梯) in the Chinese.\par
\Subhead{The number of the Great Extension}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Wylie, 1852}\par\nobreak\vskip 1pt
\noindent In the Yih King it is said:---``The Great Extension Number is 50, and the Use Number is 49.'' Again it is said:---``It is divided into 2, to represent the 2 spheres; 1 is suspended to represent the 3 powers; they are drawn out by 4, to represent the 4 seasons; three changes complete a symbol, and eighteen changes perfect the diagram.'' What is the rule for the Extension and what are the several numbers?\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-shushu-003.5}{3.5})}}\par\nobreak\vskip 1pt
\noindent Question: The Changes says, ``The number of the Great Extension is 50; what it uses is 49.'' It also says, ``Divide in 2 to represent the Two, make 1 a hexagram {\zhsmall [this edition: \mbox{掛,} hang, for the \mbox{卦,} hexagram, of the print]} to represent the Three, and count off 4 at a time to represent the four seasons. In 3 changes a line is formed, and in 18 changes a hexagram is formed.'' One wishes to know the method of the extension and how much each of its numbers is.\par
\Subhead{The stolen rice}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Wylie, 1852}\par\nobreak\vskip 1pt
\noindent A report being raised that 3 rice bins each containing the same amount have been robbed, the original quantity is not known, but it is found that in the left hand one there is still 1 \emph{ho} left; in the middle one, there is 1 \emph{shing} 4 \emph{ho} left; in the right hand one there is 1 \emph{ho} remaining; the thieves being caught, A confesses that he took a horse-ladle at night and filled it several times out of the left hand bin, putting the contents in a bag; B confesses having hastily taken a wooden shoe several times full, out of the middle bin; C says he took a bowl and filled it successively out of the right hand bin. Examining the three vessels the horse-ladle is found to contain 1 \emph{shing} 9 \emph{ho}, the wooden shoe, 1 \emph{shing} 7 \emph{ho}, and the bowl, 1 \emph{shing} 2 \emph{ho}. What is the amount of rice lost, and how much did each take? Ans. Lost, 9 \emph{shih} 5 \emph{tow} 6 \emph{shing} 3 \emph{ho}. Stolen by A, 3 \emph{shih} 1 \emph{tow} 9 \emph{shing} 2 \emph{ho}; B, 3 \emph{shih} 1 \emph{tow} 7 \emph{shing} 9 \emph{ho}; C, 3 \emph{shih} 1 \emph{tow} 9 \emph{shing} 2 \emph{ho}.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-shushu-009.1}{9.1})}}\par\nobreak\vskip 1pt
\noindent Question: A rice shop reports a theft of rice from 3 baskets of the same kind. All were filled exactly, but the precise amounts were not recorded. Now the basket against the left wall has 1 ge left, the middle basket has 1 sheng 4 ge left, and the basket against the right wall has 1 ge left. Later the thieves are caught: 3 men, A, B, and C. A says, ``That night I felt around and found a horse ladle, and scooped from the basket against the left wall into a cloth bag''; B says, ``I kicked against a wooden clog and scooped from the middle basket into a bag''; C says, ``I felt around and found a lacquer bowl and scooped from the basket on the left {\zhsmall [this edition: \mbox{右,} right]} into a bag.'' They took the rice home to eat, and after so long they do not know the amounts. The 3 utensils are fetched. The horse ladle holds 1 sheng 9 ge when full, the wooden clog holds 1 sheng 7 ge, and the lacquer bowl holds 1 sheng 2 ge. One wishes to know how much rice was lost, to assess what was stolen and pass judgment. How much did each of the 3 thieves take? Answer: In all, 9 dan 5 dou 6 sheng 3 ge of rice was lost. Circle {\zhsmall [this edition: \mbox{環,} ring, stands here in the print and does not belong here]} A's rice: 3 dan 1 dou 9 sheng 2 ge; B's rice: 3 dan 1 dou 7 sheng 9 ge; C's rice: 3 dan 1 dou 9 sheng 2 ge.\par
\Subhead{The field of the three brothers}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There is a field, whose form is like a rudder; the south side is smaller and measures 34 paces, the north side is greater and measures 52 paces; the normal length is 150 paces. The field is possessed by three brothers, to whom it is to be equally divided. In the division a path is to be provided by a side. It is required to find the respective lengths, etc., of the distributed parts.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-shushu-024.1}{24.1})}}\par\nobreak\vskip 1pt
\noindent Question: A household owns a piece of land shaped like a ladder. Its breadth is smaller at the south, 34 bu, and greater at the north, 52 bu. Its perpendicular length is 150 bu. The 3 brothers are to divide the field equally. Each wants to come and go by the path along the edge, and the shape of the land makes it hard to divide. They petition the authorities for a division: A and B to the south, the inner part {\zhsmall [this edition: \mbox{丙,} C]} to the north. One wishes to know the total area of the field, how much land each is to get, and the perpendicular length and greater and lesser breadths of each section.\par
\Subhead{The circular city}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There is a circular castle, whose circumference and diameter are unknown; it is provided with four gates and three miles out of the north gate there is a large tree, which is visible from a point 9 miles east of the south gate. What will be the lengths of the circumference and the diameter of the castle? Here the old value of π is to be used.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-shushu-027.16}{27.16})}}\par\nobreak\vskip 1pt
\noindent Question: There is a circular city whose circumference and diameter are unknown. Each of its four gates opens at the middle of its quarter. There is a tall tree 3 li outside the north gate. Go out the south gate and turn at once toward the east gate for 9 li. Only then does the tree come into view. One wishes to know: What are the city's circumference and diameter? (Use the old method for the circle.) Answer: The diameter is 9 li and the circumference is 27 li.\par
\Subhead{The stack of logs}
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}Mikami, 1913}\par\nobreak\vskip 1pt
\noindent There is a pile of cedar timbers accumulated in a triangular form. The number in the pile not being known, it is only known that when the timbers are taken away to the middle part, the remaining layer will consist of 9 timbers. The original number and the remaining are required.\par
\par\addvspace{5pt}\Needspace{4\baselineskip}\noindent{\sffamily\footnotesize\bfseries\color{Ink}This book, 2026 \enspace\textmd{(\Go{u-shushu-060.5}{60.5})}}\par\nobreak\vskip 1pt
\noindent Question: There was one pointed stack of fir logs to begin with, and it happens that no count was kept. Logs have been taken for use from the top down to the middle, and 9 of those left now form the face. How many logs were there at first, and how many are left? Answer: There were 153 logs at first, and 117 logs are left.\par
\Subhead{What the old books say about some of the words}
\noindent Some words of Qin Jiushao’s preface have no English word of the same reach. They come out of older books, which every educated reader knew. So these words were settled by what those books say, by their commentators, and by the \emph{Shuowen}, a dictionary of the year 100. Here are the places, looked up on Chinese Wikisource, with an English translation of ours. After each word stand the passages where it occurs and our English for it there.\par
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}神}\enspace \Go{u-shushu-001.8}{1.8}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 陰陽不測之謂神。\ What cannot be measured in yin and yang is called \emph{shen}. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 利用出入，民咸用之謂之神。\ To use it going out and coming in, all the people using it, is called \emph{shen}. (The door is meant.) {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 神也者，妙萬物而為言者也。\ \emph{Shen} is the word for what is so wonderful in the ten thousand things. {\footnotesize(The \emph{Changes}, ``On the Trigrams'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 萬物各得其和以生，各得其養以成，不見其事，而見其功，夫是之謂神。\ Each of the ten thousand things gets what agrees with it and so is born, gets what feeds it and so is completed. One does not see it at work, one sees what it has done: that is called \emph{shen}. {\footnotesize(Xunzi (3rd century BC), ``On Heaven'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 聖而不可知之之謂神。\ To be a sage, and past what anyone can know, is called \emph{shen}. {\footnotesize(Mencius (4th century BC), 7B)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 原夫兩儀之運，萬物之動，豈有使之然哉！莫不獨化於大虛，欻爾而自造矣。……故不知所以然，而況之神。\ Go back to where the turning of the two and the moving of the ten thousand things begin: is there anything that makes them do it? Each of them changes by itself in the great void, and in a flash has made itself. … So we do not know why it is so, and we liken it to \emph{shen}. {\footnotesize(Han Kangbo (4th century) on the first of these sentences)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}通神明之德，類萬物之情}\enspace \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.10}{1.10}\enspace\emph{to get through to the bright and unseen powers at work in all things, and to sort the ten thousand things by what they are really like}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 仰則觀象於天，俯則觀法於地，觀鳥獸之文，與地之宜，近取諸身，遠取諸物；於是始作八卦，以通神明之德，以類萬物之情。\ Looking up, he observed the signs in the sky; looking down, he observed the patterns on the earth. He observed the markings of birds and beasts and what suits the land. Close at hand he took from himself, farther off from things. So he first made the eight trigrams, to get through to the bright and unseen powers and to sort the ten thousand things by what they are really like. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 乾坤為天地，離坎為日月，震巽為雷風，艮兌為山澤，此皆神明之德也。\ Qian and Kun are heaven and earth, Li and Kan sun and moon, Zhen and Xun thunder and wind, Gen and Dui mountain and marsh: all these are the powers of \emph{shenming}. {\footnotesize(Xun Shuang (128--190) on this sentence)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 心者，形之君也，而神明之主也。\ The mind is the lord of the body and the master of \emph{shenming}. {\footnotesize(Xunzi, ``Undoing Blindness'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 通於神明者，得其內者也。\ To get through to \emph{shenming} is to have got hold of what is within. {\footnotesize(\emph{Huainanzi} (2nd century BC), 1)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 往來不窮謂之通。\ To go and come without end is called getting through. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I, on 通)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 外得於人，內得於己也。\ From others, what one gets outwardly; from oneself, what one gets inwardly. {\footnotesize(Xu Shen, \emph{Shuowen jiezi} (100), on 德)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 方以類聚，物以羣分。\ Ways come together by kinds, things part into groups. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I, on 類)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 夫物之不齊，物之情也。\ That things are not alike: that is how things are. {\footnotesize(Mencius, 3A, on 情)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}氣}\enspace \Go{u-shushu-001.8}{1.8}\enspace\emph{qi}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天有六氣。……六氣曰陰、陽、風、雨、晦、明也。分為四時，序為五節。\ Heaven has six \emph{qi}. … The six are shade, sun, wind, rain, dark, and light. They divide into the four seasons and fall in order into the five parts of the year. {\footnotesize(\emph{Zuo Commentary}, Duke Zhao, year 1)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 陰陽之施化，萬物之終始，既類旅於律呂，又經歷於日辰，而變化之情可見矣。\ The giving and changing of yin and yang, the end and the beginning of the ten thousand things, are sorted by the pitch pipes and run through the days and hours, and so what their changes are really like can be seen. {\footnotesize(\emph{Book of Han}, treatise on pitch pipes and calendar)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}定律而知氣}\enspace \Go{u-shushu-001.8}{1.8}\enspace\emph{fixed the pitches to bring the qi into harmony}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天效以景，地效以響，即律也。陰陽和則景至，律氣應則灰除。\ Heaven shows itself in the shadow, earth in the sound: that is the pitch pipes. When yin and yang are in harmony, the shadow comes to its mark; when the \emph{qi} of a pipe answers, the ash in it is gone. {\footnotesize(\emph{Book of the Later Han}, treatise on pitch pipes and calendar)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}道}\enspace \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.10}{1.10}, \Go{u-shushu-001.11}{1.11}\enspace\emph{the Way}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 一陰一陽之謂道。\ One yin, one yang: that is called the Way. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 有物混成，先天地生。……吾不知其名，……字之曰道。\ There is something whole and unparted, born before heaven and earth. … I do not know its name; … I call it the Way. {\footnotesize(\emph{Laozi} 25)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}順性命}\enspace \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.10}{1.10}\enspace\emph{go along with our nature and what heaven has given us}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 昔者，聖人之作《易》也，將以順性命之理。\ When the sages of old made the \emph{Changes}, it was to go along with the pattern of our nature and of what heaven gives. {\footnotesize(The \emph{Changes}, ``On the Trigrams'')}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 天命之謂性，率性之謂道。\ What heaven gives is called our nature; to follow our nature is called the Way. {\footnotesize(\emph{Doctrine of the Mean})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}神情鬼狀；鬼神之情}\enspace \Go{u-shushu-001.8}{1.8}\enspace\emph{the hidden ways of spirits and shapes of ghosts; what ghosts and spirits are really like}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 精氣為物，遊魂為變，是故知鬼神之情狀。\ The finest \emph{qi} becomes things, the soul that wanders makes the changes; so one knows what ghosts and spirits are really like. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 鬼神，天地之功用，而造化之跡也。\ Ghosts and spirits are the work of heaven and earth, the traces of all making and changing. {\footnotesize(Master Cheng (11th century), quoted by Zhu Xi)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 鬼神者，二氣之良能也。\ Ghosts and spirits are what the two \emph{qi} do of themselves. {\footnotesize(Zhang Zai (1020--1077), quoted by Zhu Xi)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 以一氣言，則至而伸者為神，反而歸者為鬼，其實一物而已。\ If one speaks of a single \emph{qi}, then what comes and stretches out is the spirit, what turns back and goes home is the ghost; in truth they are one thing. {\footnotesize(Zhu Xi (1130--1200) on the \emph{Doctrine of the Mean})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}太虛}\enspace \Go{u-shushu-001.8}{1.8}\enspace\emph{the great void}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 太虛無形，氣之本體，其聚其散，變化之客形爾。\ The great void has no shape; it is \emph{qi} as it is in itself. Its gathering and its scattering are the passing shapes of change. {\footnotesize(Zhang Zai, \emph{Correcting the Unenlightened})}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}昆崙旁薄}\enspace \Go{u-shushu-001.11}{1.11}\enspace\emph{all round and whole, all broad and wide}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 「昆侖旁薄，幽。」何為也？曰：賢人天地，思而包群類也。昆諸中未形乎外。\ ``Round and whole, broad and wide: hidden.'' What does this mean? The worthy, like heaven and earth, embrace in thought all the kinds of things. It is whole within and has not yet taken shape outside. {\footnotesize(Yang Xiong (53 BC--AD 18), \emph{Supreme Mystery})}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 「昆侖旁薄」，大容也。\ ``Round and whole, broad and wide'': it holds everything. {\footnotesize(The same)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}大衍；虛一}\enspace \Go{u-shushu-001.8}{1.8}, \Go{u-shushu-001.11}{1.11}\enspace\emph{the Great Extension; the one that is left empty}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 演天地之數，所賴者五十也。其用四十有九，則其一不用也。不用而用以之通，非數而數以之成，斯易之太極也。\ To work out the numbers of heaven and earth, one relies on fifty. Forty-nine of them are used, and so one is not used. It is not used, and through it the use works; it is not a number, and through it the numbers come about. That is the great ultimate of the \emph{Changes}. {\footnotesize(Wang Bi (226--249) on the fifty stalks)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}皇極}\enspace \Go{u-shushu-001.8}{1.8}\enspace\emph{the August Ultimate}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 皇極：皇建其有極。\ The August Ultimate: the sovereign sets up what is the utmost. {\footnotesize(\emph{Documents}, ``Great Plan'')}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}聖人神之；常人昧之，由而莫之覺}\enspace \Go{u-shushu-001.8}{1.8}\enspace\emph{the sages knew that it works unseen; ordinary people are in the dark about it, they follow it without ever noticing}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 仁者見之謂之仁，知者見之謂之知；百姓日用而不知，故君子之道鮮矣。\ The humane see it and call it humane, the wise see it and call it wise; the people use it every day and do not know it. So the way of the noble is rare. {\footnotesize(The \emph{Changes}, ``Appended Statements'' I)}\par}
{\small\hangindent=1.3em\hangafter=0\noindent 行之而不著焉，習矣而不察焉，終身由之而不知其道者，眾也。\ To do it and not see clearly what one does, to be used to it and not look into it, to go by it all one's life and not know its Way: so it is with most people. {\footnotesize(Mencius, 7A)}\par}
\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\color{Ink}人謀鬼謀}\enspace \Go{u-shushu-001.9}{1.9}\enspace\emph{took counsel with people and took counsel with ghosts}\par\nobreak
{\small\hangindent=1.3em\hangafter=0\noindent 天地設位，聖人成能；人謀鬼謀，百姓與能。\ Heaven and earth set the places, the sages complete what can be done; people take counsel, ghosts take counsel, and everybody has a part in what can be done. {\footnotesize(The \emph{Changes}, ``Appended Statements'' II)}\par}

\Subhead{What the translators were asked}
\noindent Most of the English of this book was made by an AI model, OpenAI's GPT-6.2 Sol, at its highest effort. It was given the Chinese in whole paragraphs, a glossary, and rules: every sentence in full, nothing added, the numbers as they stand, a mistake of the original translated as it is and reported. About the voice it was told what follows.\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent The author's voice is the heart of the work: see THE VOICE below. Keep the original imagery. Be exactly as formal as the author intended to sound: if the English sounds more formal than the author would have sounded to their audience then, it is too formal; if it sounds less formal, it is not formal enough. The first person singular is ``I'', the plural is ``we''. What he calls obvious, he calls obvious in English. His notation, his letters, his numbering, his names of quantities and his historical expressions stay his.\par
\noindent Mathematicians read this book for pleasure. They know its theorems or can look them up; they come for the person who wrote it. Your translation is right when a reader who knows the original says: yes, that is how he talks.\par
\hangindent=1.3em\hangafter=1\noindent a. Listen first. Read the whole part before you translate a word. How long are his sentences, and where do they land? When does he say ``I''? When does he turn to the reader? What excites him, what bores him, whom does he admire, whom does he needle, where is he joking with a straight face?\par
\hangindent=1.3em\hangafter=1\noindent b. Imagine that he is speaking today. He is the same person, with the same temper, the same pace and the same jokes, and he uses the English that people use now: a reader of today takes in every sentence at first reading. What was ordinary in his language is ordinary in yours, and what was unusual in it stays unusual. No old-fashioned words to make him sound old, and no slang that would tie him to this year.\par
\hangindent=1.3em\hangafter=1\noindent c. His voice is what he chose. The grammar of Chinese and the learned manner of his time made everybody write certain things in a certain way; that is not his voice, and it becomes good English. What he could have said in another way and did not is his: the word he picked, the order in which he lets you learn things, the point where he stops, the aside he could have left out, the short sentence after a long one. That is kept.\par
\hangindent=1.3em\hangafter=1\noindent d. Before every paragraph, settle for yourself what he is doing in it: telling a story, boasting, confessing, warning, teasing, thanking, settling an account, losing patience, enjoying himself, or simply working. Then write it so that the English reader feels him do it.\par
\hangindent=1.3em\hangafter=1\noindent e. What he puts at the front or at the end of a sentence for force stands in a place of force in English too. A short sentence stays short. A long sentence that climbs has to climb, and to arrive; where English cannot carry it to the end, divide it at the point where he himself draws breath, with nothing lost.\par
\hangindent=1.3em\hangafter=1\noindent f. The small words carry his attitude: \mbox{夫,} \mbox{則,} \mbox{卽,} \mbox{故,} \mbox{乃,} \mbox{葢,} \mbox{哉,} \mbox{乎,} \mbox{焉,} \mbox{耳,} \mbox{矣,} \mbox{但,} \mbox{又,} \mbox{亦.} Give each its effect, by a word, by the word order or by the rhythm. None of them simply disappears.\par
\hangindent=1.3em\hangafter=1\noindent g. You are not playing him, and you are not removing him. Dry stays dry, proud stays proud, angry stays angry, a commandment stays a commandment, and what he felt while he wrote a sentence can be felt in yours. Do not polish him and do not act him: no joke, no warmth, no emphasis and no exclamation mark that he did not write.\par
\hangindent=1.3em\hangafter=1\noindent h. In proofs his voice is the pace: how he begins, how fast he moves, what he calls trivial, how he stops.\par
\hangindent=1.3em\hangafter=1\noindent i. Technical terms follow the glossary. Every other word is free, as long as meaning, strength and certainty stay the same.\par
\hangindent=1.3em\hangafter=1\noindent j. ``Der Leser ... er'' and ``le lecteur ... il'' are ``the reader ... they''. The pronoun follows the noun, as it does for a table, and says nothing about who is reading; the same goes for der Mathematiker, le géomètre, ein Wanderer. Put no man in where he did not write one. Where he does speak of men (Mann, Herr, homme, vir), it stays: that is what he said.\par
\noindent What makes a translation dead, and does not stand in yours: a noun where English has a verb (``the determination of x'', ``by application of''); ``possess'' for have, ``obtain'' in every other line, ``there results'', ``it is to be remarked that'', ``is to be regarded as'', ``with regard to'', ``in this manner''; thereby, whereby, therein, wherein, thereof, hereby, inasmuch as; the word order of the original taken over (``In this I succeeded''); ``respectively'' where English can do without it; the smooth tone of an advertisement (crucial, key, powerful, elegant, ``it is worth noting'') where he has a plain word; one sentence after another of the same length.\par
\noindent When you have finished, read your English aloud without the original. Where it goes dead, go back, see what he was doing there, and say it again in English.\par
\endgroup\smallskip
\noindent The passages in which somebody explains or argues, 129 of them, were translated once more from the Chinese by Google's Gemini 4 Neon, at extra high effort. It had a glossary in which the old books themselves say what their words mean, and it was first told this:\par
\smallskip\begingroup\small\setlength\parskip{2pt}
\noindent Translate these passages from an old Chinese book of mathematics into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.\par
\noindent Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.\par
\endgroup\smallskip
\noindent A second reader then said each of these passages once more, aloud, and held it against the Chinese again. Both instructions are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}.\par
\Subhead{What the first instruction gave}
\noindent The first English of this edition, of October 2026, was made by Claude Opus 5.5 without these words about the voice, and it kept close to the Chinese. This is its version of passage \Go{u-shushu-027.16}{27.16}.\par
\smallskip\noindent Question: There is a round city whose circumference and diameter are not known; its four gates open at the middle. Outside, 3 li to the north, there is a tall tree; going out of the south gate, turning east at once and walking 9 li, one then sees the tree. One wishes to know the circumference and diameter of the city: how much is each? [Note: For the circle use the old method.] Answer: Diameter 9 li; circumference 27 li.\par
\clearpage\Drop{edition}{0}{Text, Sources, and Credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Text, Sources, and Credits}
\noindent This reader contains the whole of the \emph{Shushu jiuzhang} (數書九章) of Qin Jiushao in Chinese and English: the abstract of the \emph{Siku quanshu} editors, Qin's preface with its nine odes, and the nine volumes, each in two parts, with their 81 problems, their counting boards, and the notes of the editors, in 1,100 numbered passages. Qin finished the work in 1247. In this print it is called \emph{Shuxue jiuzhang} (數學九章). The standard study is U.~Libbrecht, \emph{Chinese Mathematics in the Thirteenth Century}, MIT Press, 1973; this edition was made without it.

\Subhead{The Chinese text}
The text is that of the Wenyuange copy of the \emph{Siku quanshu}, volume 797 of the reprint; the \href{https://commons.wikimedia.org/wiki/File:\%E6\%96\%87\%E6\%B7\%B5\%E9\%96\%A3\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8_0797\%E5\%86\%8A.djvu}{scans} are on Wikimedia Commons. It was taken from the transcription on Chinese Wikisource, then punctuated and divided into passages. That transcription leaves out the counting boards and has empty boxes for characters it could not read. For this edition the 317 boards were read in the printed pages, with 4,951 numbers in 842 frames, and all that can be calculated were calculated. The missing characters and every other doubtful place were looked up in the print, and what the transcription had wrong was corrected. The drawings are made anew, in exact proportion where the problem gives the measures.

\Subhead{The faults of the print}
The print has many wrong figures. The \emph{Siku} editors name some of them in their notes. In 354 passages, or on their boards, this edition has found others: a figure or a word that is at odds with the calculation or the sense, in the text or in a note of the editors. The Chinese and the rods keep what is printed, and a note beginning ``this edition'' says what is needed. The \Go{faults}{last pages} list all these places.\par\smallskip\noindent 38 passages have a misprinted character that is kept in the Chinese and translated by the sense, without a note: \Go{u-shushu-007.5}{7.5} 未餘 for 末餘, \Go{u-shushu-013.19}{13.19} 衍衍 for 衍, \Go{u-shushu-015.4}{15.4} 積慶 for 積度, \Go{u-shushu-016.18}{16.18} 寸寸 for 寸, \Go{u-shushu-016.21}{16.21} 接 for 按, \Go{u-shushu-020.21}{20.21} 置置 for 置, \Go{u-shushu-022.7}{22.7} 閉 for 開, \Go{u-shushu-022.8}{22.8} 七十四百 for 七千四百, \Go{u-shushu-023.21}{23.21} 不遇 for 不過, \Go{u-shushu-024.8}{24.8} 五百四億 for 五百四, \Go{u-shushu-025.8}{25.8} 後入目 for 後人目, \Go{u-shushu-025.12}{25.12} 入立 for 人立, \Go{u-shushu-025.13}{25.13} 表問 and 表減 for 表間, \Go{u-shushu-025.17}{25.17} 求得 for 求等得, \Go{u-shushu-026.6}{26.6} 深實實 for 深實, \Go{u-shushu-026.10}{26.10} a single stroke for 乘, \Go{u-shushu-026.12}{26.12} 淺淺 for 淺, \Go{u-shushu-026.13}{26.13} 竿竿 for 竿, \Go{u-shushu-027.1}{27.1} 六 for 之, \Go{u-shushu-027.2}{27.2} 短, 人矩端 for 矩, 入矩端, \Go{u-shushu-027.3}{27.3} 緑 for 線, \Go{u-shushu-027.4}{27.4} 入目 for 人目, \Go{u-shushu-027.17}{27.17} 從從 for 從, \Go{u-shushu-029.11}{29.11} 和相乗得較三十五 for 和較相乗得三十五, \Go{u-shushu-029.12}{29.12} 大少股 for 大股, \Go{u-shushu-030.8}{30.8} 營陘 for 營徑, \Go{u-shushu-037.9}{37.9} 觀諭 for 勸諭, \Go{u-shushu-039.9}{39.9} 米米 for 米, \Go{u-shushu-055.9}{55.9} 隅隅 for 隅, \Go{u-shushu-057.18}{57.18} 八十六百四十 for 八千六百四十, \Go{u-shushu-057.22}{57.22} 利減 for 相減, \Go{u-shushu-058.2}{58.2} 兩一 for 而一, \Go{u-shushu-058.6}{58.6} 四千千 for 四千, \Go{u-shushu-058.11}{58.11} 鄉鄉 for 鄉, \Go{u-shushu-058.14}{58.14} 萬萬 for 萬, \Go{u-shushu-063.13}{63.13} 無人 for 無入, \Go{u-shushu-065.10}{65.10} 一一十五 for 一十五, and \Go{u-shushu-061.10}{61.10} the words 合之則三因四除, which stand there one time too many.

\Subhead{The English text}
The English is an AI translation of every passage, made anew in December 2026 from the corrected Chinese. It says in the words of today what the Chinese says, and keeps its images. The \Go{voice}{pages on the translation} show what the translator was asked and what the old books say about some of the words, and set older English versions of some passages beside this one. Old notes stand in square brackets; ``Note'' is a note in small print without a name, ``\emph{Siku} editors'' one of the editors of the 18th century. The persons, places, and numbers called 甲, 乙, 丙, 丁, 戊, 己, 庚, 辛, 壬 and 癸 are A to H, J, and K. In names of days and years these characters keep their sound.

\Subhead{Translation, Punctuation, and Editing}
\begingroup\small
\noindent Anthropic Claude Opus~5.5 (max) punctuated the Chinese and divided it into passages in October 2026. Claude Opus~5.6 recovered the counting boards, compared the text with the print, and drew the figures (extra high), and corrected the text (max). OpenAI GPT-6.2 Sol (reasoning effort max) then translated the whole anew from the corrected Chinese, and Claude Opus~5.6 (effort high) read that translation whole beside the Chinese. Google Gemini 4 Neon (extra high effort) then translated 129 passages once more from the Chinese, those in which somebody explains or argues, so that one hears him talking; a second reader of the same model read them beside the Chinese and said them over. Claude Opus~5.6 (max) chose the technical words, read samples of every part beside the Chinese, wrote the glossary, and made this reader in December 2026. Some words of the preface were settled by the old books from which they come. To see how well the first reading was done, 114 changes of meaning had been put into the copies that were read; all 114 were found. The first English of this edition, made by Claude Opus~5.5 (max) and corrected in November 2026 by OpenAI GPT-6 Astra (ChatGPT Pro mode), stays in the history of the repository.\par\smallskip
\noindent The work and its old notes are in the public domain. The project dedicates its rights in the punctuation, translation, editing, and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The outlines of the Chinese characters come from the fonts Noto Serif CJK (SIL Open Font License 1.1) and Jigmo (CC0). The list of corrections, the data files, the instruction for the translation, and the records of the reading are in the \href{https://github.com/KokunoYumeto/chinese-mathematical-classics}{project's repository}. Corrections and better words are welcome there, as an issue.\par\smallskip
\noindent Transcriptions used: Chinese Wikisource, \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29}{數書九章}, revision 619703; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B71\%E4\%B8\%8A}{卷一上}, revision 783952; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B71\%E4\%B8\%8B}{卷一下}, revision 619667; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B72\%E4\%B8\%8A}{卷二上}, revision 619669; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B72\%E4\%B8\%8B}{卷二下}, revision 619671; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B73\%E4\%B8\%8A}{卷三上}, revision 1497476; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B73\%E4\%B8\%8B}{卷三下}, revision 619675; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B74\%E4\%B8\%8A}{卷四上}, revision 783958; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B74\%E4\%B8\%8B}{卷四下}, revision 619679; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B75\%E4\%B8\%8A}{卷五上}, revision 619681; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B75\%E4\%B8\%8B}{卷五下}, revision 619683; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B76\%E4\%B8\%8A}{卷六上}, revision 619685; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B76\%E4\%B8\%8B}{卷六下}, revision 619687; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B77\%E4\%B8\%8A}{卷七上}, revision 619689; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B77\%E4\%B8\%8B}{卷七下}, revision 619691; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B78\%E4\%B8\%8A}{卷八上}, revision 619693; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B78\%E4\%B8\%8B}{卷八下}, revision 619695; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B79\%E4\%B8\%8A}{卷九上}, revision 619697; \href{https://zh.wikisource.org/wiki/\%E6\%95\%B8\%E5\%AD\%B8\%E4\%B9\%9D\%E7\%AB\%A0_\%28\%E5\%9B\%9B\%E5\%BA\%AB\%E5\%85\%A8\%E6\%9B\%B8\%E6\%9C\%AC\%29/\%E5\%8D\%B79\%E4\%B8\%8B}{卷九下}, revision 783961.\par\endgroup
\clearpage\Drop{faults}{0}{Faults of the Print}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Faults of the Print}
\noindent Every place marked “this edition” in the translation or under a board: the passage, what the print has, and after the arrow what the calculation or the sense needs. Each was looked up in the scan, so that the fault is in the print and not in our copy. The boards of a passage are counted in their order, the rows of a frame from the top, with a row of headings.\par\medskip
\begin{SlipList}
\SlipItem{\Go{u-shushu-001.8}{1.8}}{and measured the shadow \(\rightarrow\) \mbox{晷,} for the 咎 of the print}
\SlipItem{\Go{u-shushu-001.9}{1.9}}{have to do with \(\rightarrow\) \mbox{繫,} for the \mbox{擊,} strike, of the print}
\SlipItem{\Go{u-shushu-001.10}{1.10}}{there is nothing lost \(\rightarrow\) \mbox{夫物,} no thing at all, is meant}
\SlipItem{\Go{u-shushu-001.11}{1.11}}{numbers of the commanderies \(\rightarrow\) \mbox{羣,} the many, is meant}
\SlipItem{\Go{u-shushu-001.12}{1.12}}{at night and tracing \(\rightarrow\) \mbox{晝,} by day, is meant}
\SlipItem{}{the people take pity \(\rightarrow\) \mbox{閔焉,} are anxious about it, is meant}
\SlipItem{\Go{u-shushu-001.14}{1.14}}{lies beyond the ridges \(\rightarrow\) \mbox{罔越,} without overstepping, is meant}
\SlipItem{\Go{u-shushu-001.15}{1.15}}{and then the respite \(\rightarrow\) \mbox{勞逸,} toil and ease, is meant}
\SlipItem{}{as though they themselves \(\rightarrow\) \mbox{己,} oneself, is meant}
\SlipItem{\Go{u-shushu-001.16}{1.16}}{Clerks \(\rightarrow\) \mbox{吏,} clerks, is meant}
\SlipItem{\Go{u-shushu-001.17}{1.17}}{timber by the trunk \(\rightarrow\) \mbox{木,} timber, is meant}
\SlipItem{}{laid out the works \(\rightarrow\) \mbox{栽,} to set up the boards for a wall, is meant}
\SlipItem{\Go{u-shushu-001.19}{1.19}}{and the lesser trades \(\rightarrow\) \mbox{逐末,} the pursuit of trade, is meant}
\SlipItem{\Go{u-shushu-002.4}{2.4}}{definite, finding the method \(\rightarrow\) \mbox{求衍,} finding the extension numbers, is meant}
\SlipItem{\Go{u-shushu-002.7}{2.7}}{Second are mu numbers \(\rightarrow\) \mbox{收,} collected, as in 2.11}
\SlipItem{\Go{u-shushu-002.21}{2.21}}{The respective extension moduli \(\rightarrow\) \mbox{衍數,} extension numbers, are meant}
\SlipItem{\Go{u-shushu-003.5}{3.5}}{make 1 a hexagram \(\rightarrow\) \mbox{掛,} hang, for the \mbox{卦,} hexagram, of the print}
\SlipItem{\Go{u-shushu-003.19}{3.19}}{\emph{Board}: 天行 is a slip for 天元}
\SlipItem{\Go{u-shushu-003.34}{3.34}}{\emph{Board}: row 3, left number: the calculation gives 4; row 4, left number: 9}
\SlipItem{\Go{u-shushu-003.35}{3.35}}{4 \(\rightarrow\) 1, 1, 3, 4, the definite moduli}
\SlipItem{\Go{u-shushu-003.36}{3.36}}{\emph{Board}: row 2, left number: the calculation gives 24}
\SlipItem{\Go{u-shushu-004.11}{4.11}}{definite modulus for qi \(\rightarrow\) \mbox{朔定,} of the new moon}
\SlipItem{\Go{u-shushu-004.14}{4.14}}{1,598,150,410 \(\rightarrow\) 1,598,150,401, as on the board}
\SlipItem{\Go{u-shushu-004.15}{4.15}}{modulus for the method \(\rightarrow\) \mbox{衍母,} extension modulus, for the 術母 of the print}
\SlipItem{\Go{u-shushu-004.17}{4.17}}{559,336,000 \(\rightarrow\) 549,336,000, as in 4.14}
\SlipItem{\Go{u-shushu-004.19}{4.19}}{modulus for the method \(\rightarrow\) \mbox{衍母,} extension modulus, as in 4.15}
\SlipItem{}{9,252 \(\rightarrow\) 9,253}
\SlipItem{\Go{u-shushu-005.6}{5.6}}{20 guan 950 wen \(\rightarrow\) 26 guan 950 wen}
\SlipItem{}{read 500 5/6 wen \(\rightarrow\) 26,950 is 2,245 times 12 and 10 more, so 224 guan 500 wen in notes and 10 wen in cash; the numbers of the text are right, here and in the rest of the answer, where the editors correct them, but for the small months of B, F and G}
\SlipItem{\Go{u-shushu-005.7}{5.7}}{guan 833 1/3 wen \(\rightarrow\) 13,025 guan 802 wen}
\SlipItem{\Go{u-shushu-005.9}{5.9}}{11 for treasury C's \(\rightarrow\) 10}
\SlipItem{\Go{u-shushu-005.12}{5.12}}{\emph{Board}: frame 4, row 2: the calculation gives 11}
\SlipItem{\Go{u-shushu-005.13}{5.13}}{\emph{Board}: row 3, right number: the calculation gives 11; row 4, right number: 5}
\SlipItem{\Go{u-shushu-005.14}{5.14}}{3,800 \(\rightarrow\) 3,080, as on the board}
\SlipItem{\Go{u-shushu-005.17}{5.17}}{4 \(\rightarrow\) 3, as on the board}
\SlipItem{\Go{u-shushu-006.2}{6.2}}{4 treasuries A, Zi \(\rightarrow\) \mbox{丁,} D}
\SlipItem{\Go{u-shushu-006.3}{6.3}}{26 guan 9,050 wen \(\rightarrow\) 26 guan 950 wen}
\SlipItem{\Go{u-shushu-006.5}{6.5}}{to villagers in Ji'an \(\rightarrow\) \mbox{安吉,} Anji, as in the answer}
\SlipItem{\Go{u-shushu-006.6}{6.6}}{1 dou 1 sheng \(\rightarrow\) 1 dan 1 dou, as in 6.15}
\SlipItem{\Go{u-shushu-006.7}{6.7}}{measure of Ji'an Prefecture \(\rightarrow\) Anji}
\SlipItem{}{130 sheng \(\rightarrow\) 135, as on the board}
\SlipItem{\Go{u-shushu-006.13}{6.13}}{\emph{Board}: 周數 is a slip for 用數}
\SlipItem{\Go{u-shushu-006.14}{6.14}}{1,197,300 \(\rightarrow\) 1,917,300}
\SlipItem{\Go{u-shushu-007.4}{7.4}}{3 cun \(\rightarrow\) over by 3 cun}
\SlipItem{\Go{u-shushu-007.9}{7.9}}{\emph{Board}: row 7: the calculation gives 25}
\SlipItem{\Go{u-shushu-007.11}{7.11}}{Again, do not \(\rightarrow\) \mbox{以,} for the 不 of the print}
\SlipItem{\Go{u-shushu-007.12}{7.12}}{10 11 \(\rightarrow\) \mbox{一十一,} 11}
\SlipItem{\Go{u-shushu-007.14}{7.14}}{\emph{Board}: row 7, left number: the calculation gives 3,432}
\SlipItem{\Go{u-shushu-007.15}{7.15}}{55 \(\rightarrow\) \mbox{二十五,} 25}
\SlipItem{\Go{u-shushu-007.16}{7.16}}{4 \(\rightarrow\) 5, as on the board}
\SlipItem{}{residue 1, and Grass \(\rightarrow\) \mbox{革,} hide}
\SlipItem{\Go{u-shushu-007.17}{7.17}}{5, Silk 1, Hide \(\rightarrow\) \mbox{匏,} gourd}
\SlipItem{\Go{u-shushu-007.22}{7.22}}{51,480 \(\rightarrow\) the print has 一十 for 一千}
\SlipItem{\Go{u-shushu-007.24}{7.24}}{Earth 10, and Root \(\rightarrow\) \mbox{木,} wood}
\SlipItem{\Go{u-shushu-007.26}{7.26}}{\emph{Board}: row 9: the calculation gives 9,956,510}
\SlipItem{\Go{u-shushu-008.5}{8.5}}{the prescribed work quota \(\rightarrow\) \mbox{乘,} for the second 程 of the print}
\SlipItem{\Go{u-shushu-008.7}{8.7}}{giving 3 large units \(\rightarrow\) 3 zhang}
\SlipItem{\Go{u-shushu-008.14}{8.14}}{4,104 zhang \(\rightarrow\) the print has 四十 for 四千}
\SlipItem{\Go{u-shushu-009.1}{9.1}}{basket on the left \(\rightarrow\) \mbox{右,} right}
\SlipItem{}{Circle \(\rightarrow\) \mbox{環,} ring, stands here in the print and does not belong here}
\SlipItem{\Go{u-shushu-009.5}{9.5}}{in the other column \(\rightarrow\) \mbox{左,} for the 在 of the print}
\SlipItem{\Go{u-shushu-009.6}{9.6}}{Use column C \(\rightarrow\) \mbox{兩行,} for the 丙行 of the print}
\SlipItem{\Go{u-shushu-009.10}{9.10}}{arrived today at chen-wei \(\rightarrow\) \mbox{辰末,} the end of the chen double-hour}
\SlipItem{\Go{u-shushu-009.13}{9.13}}{there is a risk \(\rightarrow\) \mbox{慮,} for the 盧 of the print}
\SlipItem{}{14 \(\rightarrow\) \mbox{乙四,} B's 4}
\SlipItem{\Go{u-shushu-009.15}{9.15}}{of the method's numbers \(\rightarrow\) \mbox{衍數,} extension number}
\SlipItem{}{remove the extension modulus \(\rightarrow\) \mbox{定母,} definite modulus}
\SlipItem{\Go{u-shushu-009.18}{9.18}}{double hours marked off \(\rightarrow\) \mbox{晝,} for the 畫 of the print}
\SlipItem{}{of mao to chen-wei \(\rightarrow\) \mbox{辰末,} the end of chen}
\SlipItem{\Go{u-shushu-010.5}{10.5}}{200 \(\rightarrow\) 2 days}
\SlipItem{}{800 \(\rightarrow\) 8 days}
\SlipItem{\Go{u-shushu-010.6}{10.6}}{125, and 2 entries \(\rightarrow\) \mbox{丙,} C}
\SlipItem{\Go{u-shushu-010.8}{10.8}}{fits, giving the residue \(\rightarrow\) 7, as on the board}
\SlipItem{\Go{u-shushu-010.11}{10.11}}{22,001 \(\rightarrow\) 12,001}
\SlipItem{\Go{u-shushu-010.12}{10.12}}{1,000 li \(\rightarrow\) 2,000 li}
\SlipItem{\Go{u-shushu-011.5}{11.5}}{to the earlier year \(\rightarrow\) later}
\SlipItem{}{94 days \(\rightarrow\) 94 ke}
\SlipItem{\Go{u-shushu-011.6}{11.6}}{20 ke \(\rightarrow\) 24 ke}
\SlipItem{\Go{u-shushu-011.15}{11.15}}{7,848,108 \(\rightarrow\) 7,848,183, as in the question}
\SlipItem{\Go{u-shushu-012.4}{12.4}}{51 miao \(\rightarrow\) 54 miao}
\SlipItem{}{out the year □ \(\rightarrow\) \mbox{日;} its place is empty in the print}
\SlipItem{}{499,607 \(\rightarrow\) 499,067}
\SlipItem{}{1,087,320,720 \(\rightarrow\) 1,687,320,720, as on the board}
\SlipItem{\Go{u-shushu-012.6}{12.6}}{the epoch, epoch thousand \(\rightarrow\) \mbox{九,} 9}
\SlipItem{}{5,000 1 27 \(\rightarrow\) 5,127, as on the board}
\SlipItem{\Go{u-shushu-012.7}{12.7}}{1, a multiplier measure \(\rightarrow\) \mbox{因數,} multiplier}
\SlipItem{}{499,670 \(\rightarrow\) 499,067}
\SlipItem{}{years of the number \(\rightarrow\) \mbox{朔,} new-moon, accumulated years}
\SlipItem{\Go{u-shushu-012.12}{12.12}}{\emph{Board}: frame 2, row 7, left number: the calculation gives 21; row 8, left number: 23; row 9, left number: 26; frame 5, row 3: 507}
\SlipItem{\Go{u-shushu-012.13}{12.13}}{\emph{Board}: row 1, right number: the calculation gives 16,900}
\SlipItem{\Go{u-shushu-013.3}{13.3}}{\emph{Board 1}: frame 1, row 3: the calculation gives 474,260; row 6: 296,689,978; frame 6, row 1: 377,873}
\SlipItem{}{\emph{Board 2}: frame 1, row 2: the calculation gives 499,067; frame 8, row 2, left number: 2,689}
\SlipItem{\Go{u-shushu-013.7}{13.7}}{6,172,608 divisors \(\rightarrow\) \mbox{分,} parts}
\SlipItem{\Go{u-shushu-013.9}{13.9}}{the divisor for one \(\rightarrow\) \mbox{以,} for the 一 of the print}
\SlipItem{}{6,000 \(\rightarrow\) 60}
\SlipItem{}{\emph{Board}: frame 1, row 6, right number: the calculation gives 39,312; row 14, left number: 80; row 15, left number: 23; row 20, middle number: 142; 第數 is a slip for 等數}
\SlipItem{\Go{u-shushu-013.11}{13.11}}{\emph{Board 1}: row 6, right number: the calculation gives 20,199; row 15, middle number: 11; row 25, left number: 173; row 30, middle number: 239,920}
\SlipItem{\Go{u-shushu-013.12}{13.12}}{The respective new-moon \(\rightarrow\) \mbox{朔,} new moon, does not belong here}
\SlipItem{\Go{u-shushu-013.13}{13.13}}{810,983,875 \(\rightarrow\) 10,542,790,375}
\SlipItem{}{472,963 \(\rightarrow\) 450,727}
\SlipItem{}{\emph{Board}: row 1, left number: the calculation gives 10,542,790,375; row 3, left number: 10,030,488,000}
\SlipItem{\Go{u-shushu-013.14}{13.14}}{24,967 \(\rightarrow\) 249,067, as in the table}
\SlipItem{}{4,741,195,654,413,376 \(\rightarrow\) 4,741,195,653,413,376, as in the table}
\SlipItem{}{62,700,58□,488,000 \(\rightarrow\) the place of the last but six figure, a ○, is empty in the print}
\SlipItem{}{equals the extension modulus \(\rightarrow\) one more than it}
\SlipItem{}{\emph{Board}: row 1, right number: the calculation gives 450,727; row 3, left number: 62,700,580,488,000}
\SlipItem{\Go{u-shushu-013.15}{13.15}}{9,171,368,871,962,834,553,440 \(\rightarrow\) 917,136,887,196,283,453,440}
\SlipItem{\Go{u-shushu-013.16}{13.16}}{\emph{Board}: 衍定 is a slip for 衍母}
\SlipItem{\Go{u-shushu-013.17}{13.17}}{\emph{Board 1}: row 1, left number: the calculation gives 5,383,938,625; row 2, left number: 4,646,549,376}
\SlipItem{}{\emph{Board 2}: row 6, right number: the calculation gives 10,066; row 8, right number: 20,132; row 12, right number: 9,930; row 17, middle number: 2; row 30, middle number: 9,786; row 31, middle number: 1,553; row 32, middle number: 11,339}
\SlipItem{}{\emph{Board 3}: row 6, right number: the calculation gives 10; row 7, right number: 0}
\SlipItem{}{\emph{Board 4}: frame 1, row 4: the calculation gives 18,586,197,504; row 8: 898,828,511,293,440; frame 3, row 1: 1,055; row 2: 6,172,608; row 4: 339,493,440}
\SlipItem{\Go{u-shushu-013.19}{13.19}}{moon from the bright \(\rightarrow\) \mbox{朔,} new-moon}
\SlipItem{}{equals the extension modulus \(\rightarrow\) one more than it}
\SlipItem{\Go{u-shushu-013.20}{13.20}}{\emph{Board 1}: row 24, right number: the calculation gives 2,395; row 36, left number: 9,904,852,403; row 36, right number: 1; in row 5, 多 is a slip for 少}
\SlipItem{}{\emph{Board 2}: row 3: the calculation gives 2; row 10, middle number: 11}
\SlipItem{}{\emph{Board 3}: frame 2, row 3: the calculation gives 4,280,080,586,491,632,000; rows 5 and 6 of frame 2 do not belong here; frame 3, row 11: 6,172,608}
\SlipItem{\Go{u-shushu-014.4}{14.4}}{10 17 degrees 83 fen \(\rightarrow\) 17 du 83 fen}
\SlipItem{\Go{u-shushu-014.6}{14.6}}{3 degrees 90 degrees \(\rightarrow\) 3 du 90 fen}
\SlipItem{\Go{u-shushu-014.7}{14.7}}{this divisor and add \(\rightarrow\) \mbox{加,} for the 如 of the print}
\SlipItem{\Go{u-shushu-014.8}{14.8}}{by the return days \(\rightarrow\) \mbox{伏,} hidden}
\SlipItem{\Go{u-shushu-014.9}{14.9}}{get 23 fen (.76923) \(\rightarrow\) 23.076923}
\SlipItem{}{The 7 fen (.198162) \(\rightarrow\) 7.298162}
\SlipItem{\Go{u-shushu-014.12}{14.12}}{To find the final \(\rightarrow\) \mbox{末,} here and in 14.14}
\SlipItem{\Go{u-shushu-014.19}{14.19}}{motion, see the working \(\rightarrow\) \mbox{草中,} for the 常中 of the print}
\SlipItem{\Go{u-shushu-014.21}{14.21}}{\emph{Board}: row 6, middle number: the calculation gives 64.95; row 7, left number: 17.83}
\SlipItem{\Go{u-shushu-014.24}{14.24}}{440 days \(\rightarrow\) du}
\SlipItem{\Go{u-shushu-014.26}{14.26}}{miao 13 fine miao'' \(\rightarrow\) 13 wei fen}
\SlipItem{\Go{u-shushu-014.27}{14.27}}{3 miao 13 fen \(\rightarrow\) small fen}
\SlipItem{\Go{u-shushu-014.29}{14.29}}{23 fen 7 miao \(\rightarrow\) 22 fen 7 miao, as on the board}
\SlipItem{\Go{u-shushu-015.3}{15.3}}{11 degrees 16 fen 59 miao \(\rightarrow\) 11 du 26 fen 59 miao}
\SlipItem{\Go{u-shushu-015.11}{15.11}}{fen 20 small fen \(\rightarrow\) 20 small miao}
\SlipItem{}{\emph{Board}: frame 2, row 4: the calculation gives 0.0000098}
\SlipItem{\Go{u-shushu-016.5}{16.5}}{9 \(\rightarrow\) 79 miao, as in 16.13}
\SlipItem{\Go{u-shushu-016.8}{16.8}}{5,671 \(\rightarrow\) \mbox{五千,} for the 五十 of the print}
\SlipItem{}{9,664 \(\rightarrow\) \mbox{九千,} for the 九十 of the print}
\SlipItem{\Go{u-shushu-016.10}{16.10}}{Four \(\rightarrow\) 四 does not belong here}
\SlipItem{\Go{u-shushu-016.12}{16.12}}{81 cun 8,100 parts \(\rightarrow\) 82 cun, as in 16.9}
\SlipItem{}{7,368 \(\rightarrow\) 7,360 fen, as on the board}
\SlipItem{\Go{u-shushu-016.13}{16.13}}{2 chi 9 cun 7 fen 7,001 miao \(\rightarrow\) 71 miao}
\SlipItem{}{Heat shadow to get \(\rightarrow\) \mbox{併,} combine, here and in the next sentence}
\SlipItem{\Go{u-shushu-016.15}{16.15}}{day after Next Heat \(\rightarrow\) \mbox{大暑,} Major Heat}
\SlipItem{}{1 cun \(\rightarrow\) 2 chi 1 cun}
\SlipItem{\Go{u-shushu-016.16}{16.16}}{names of the Daxing \(\rightarrow\) \mbox{大衍,} Dayan}
\SlipItem{\Go{u-shushu-016.20}{16.20}}{miao for the heat \(\rightarrow\) \mbox{景,} shadow}
\SlipItem{\Go{u-shushu-017.6}{17.6}}{7 cun \(\rightarrow\) 6.8 cun}
\SlipItem{\Go{u-shushu-017.7}{17.7}}{9 764/3,429 \(\rightarrow\) 764/3,439, as in the working}
\SlipItem{\Go{u-shushu-017.10}{17.10}}{74 25/100 cun \(\rightarrow\) 73 cun and 25 hundredths}
\SlipItem{}{2 5,725/6,400 cun \(\rightarrow\) 5,725/6,500}
\SlipItem{\Go{u-shushu-017.11}{17.11}}{10 \(\rightarrow\) \mbox{寸,} cun}
\SlipItem{\Go{u-shushu-017.12}{17.12}}{gives the diagram sought \(\rightarrow\) \mbox{末圖,} last diagram}
\SlipItem{}{in the final circle \(\rightarrow\) \mbox{末圖,} last diagram}
\SlipItem{\Go{u-shushu-018.1}{18.1}}{1 chi 5 cun \(\rightarrow\) 1 chi 5 fen, as in the working}
\SlipItem{\Go{u-shushu-018.7}{18.7}}{44 \(\rightarrow\) 19,044}
\SlipItem{\Go{u-shushu-020.2}{20.2}}{Written by Zhang \(\rightarrow\) \mbox{秦,} Qin}
\SlipItem{\Go{u-shushu-020.11}{20.11}}{1,474 \(\rightarrow\) 1,472}
\SlipItem{\Go{u-shushu-020.12}{20.12}}{and 2 in 429ths \(\rightarrow\) 412/429}
\SlipItem{}{60 \(\rightarrow\) 7 chi 6 cun}
\SlipItem{\Go{u-shushu-020.21}{20.21}}{augmenting tenth edge coefficient \(\rightarrow\) \mbox{下,} lower}
\SlipItem{}{the appended linear coefficient \(\rightarrow\) \mbox{益,} augmenting}
\SlipItem{\Go{u-shushu-020.22}{20.22}}{of the base breadth \(\rightarrow\) \mbox{半,} half}
\SlipItem{}{that of the larger \(\rightarrow\) their squares}
\SlipItem{\Go{u-shushu-020.23}{20.23}}{\emph{Board}: frame 1, row 3: the calculation gives 15; frame 3, row 3: 1,296; row 4: 225; frame 4, row 6: 381,600}
\SlipItem{\Go{u-shushu-020.26}{20.26}}{\emph{Board}: frame 5, row 2: the calculation gives 40,642,560,000; frames 6, 8 and 11, row 3: 98,560,000; frame 9, row 2: 38,205,440,000; frame 13, row 4: 1,156,800; frame 16, row 4: 3,076,800; 圓方 in frame 12 is a slip for 負方, 績商 in frame 17 for 續商, 實 in row 3 of frame 18 for 方}
\SlipItem{\Go{u-shushu-021.10}{21.10}}{3,600 \(\rightarrow\) \mbox{三千,} for the 三十 of the print}
\SlipItem{}{area of the pond \(\rightarrow\) \mbox{地,} land}
\SlipItem{}{land is left over \(\rightarrow\) 203 qing 50 mu, 1,356 households, 10 mu left; see the root in 21.13}
\SlipItem{\Go{u-shushu-021.11}{21.11}}{oblique side to discard \(\rightarrow\) \mbox{乘,} multiply}
\SlipItem{\Go{u-shushu-021.13}{21.13}}{142,800 bu \(\rightarrow\) 1,428,000}
\SlipItem{\Go{u-shushu-022.1}{22.1}}{11 5,213/63,070 bu \(\rightarrow\) 5,213/126,140, see 22.3}
\SlipItem{\Go{u-shushu-022.3}{22.3}}{10,871 5,213/63,070 bu \(\rightarrow\) 5,213/126,140; to halve the whole, the numerator alone is halved}
\SlipItem{\Go{u-shushu-022.4}{22.4}}{30,426 bu \(\rightarrow\) 30,423}
\SlipItem{\Go{u-shushu-022.6}{22.6}}{side, the original middle \(\rightarrow\) \mbox{小,} shorter}
\SlipItem{}{12 18/11 bu \(\rightarrow\) 8/11}
\SlipItem{}{should be 1/11 bu \(\rightarrow\) 10/11 bu}
\SlipItem{\Go{u-shushu-022.7}{22.7}}{the original longer remainder \(\rightarrow\) \mbox{元大斜,} original longer side}
\SlipItem{\Go{u-shushu-023.17}{23.17}}{\emph{Board}: frame 5, row 2: the calculation gives 39}
\SlipItem{\Go{u-shushu-023.18}{23.18}}{have reached the diameter \(\rightarrow\) \mbox{周,} circumference}
\SlipItem{}{\emph{Board}: row 1: the calculation gives 100; row 4: 16}
\SlipItem{\Go{u-shushu-023.19}{23.19}}{\emph{Board}: frame 1, row 4: the calculation gives 70; frame 4, row 3: 149}
\SlipItem{\Go{u-shushu-023.20}{23.20}}{\emph{Board 1}: frame 2, row 2: the calculation gives 90; row 3: 0}
\SlipItem{\Go{u-shushu-023.21}{23.21}}{\emph{Board}: frame 1, row 1: the calculation gives 5,062.5}
\SlipItem{\Go{u-shushu-023.23}{23.23}}{\emph{Board 1}: 興 is a slip for 與}
\SlipItem{}{\emph{Board 2}: frame 1, row 2: the calculation gives 6,262,506.25; frames 7 and 8, row 4: 14,845; frame 17, row 3: 577,800; 超二位 is a slip for 超一位}
\SlipItem{\Go{u-shushu-024.1}{24.1}}{south, the inner part \(\rightarrow\) \mbox{丙,} C}
\SlipItem{}{is 57 □53/2,045 bu \(\rightarrow\) the hundreds of the numerator are empty in the print}
\SlipItem{}{49 20,276,319/412,406,209 bu \(\rightarrow\) the denominator is 412,406,319, see 24.5}
\SlipItem{\Go{u-shushu-024.3}{24.3}}{Divide by the □ \(\rightarrow\) \mbox{畆,} mu}
\SlipItem{}{105 \(\rightarrow\) 150}
\SlipItem{}{lesser and greater breadths \(\rightarrow\) this word is missing in the print}
\SlipItem{\Go{u-shushu-024.5}{24.5}}{412,406,309 \(\rightarrow\) 412,406,319; the numbers that follow, and those of the answer, rest on 412,406,309}
\SlipItem{}{1 \(\rightarrow\) it is 3}
\SlipItem{\Go{u-shushu-024.6}{24.6}}{773,347,128,700 \(\rightarrow\) the denominator of B's length by the common rate 4,300, 1,773,347,128,700}
\SlipItem{\Go{u-shushu-024.8}{24.8}}{57 856/2,045 bu \(\rightarrow\) 853/2,045; the numbers that follow, and those of the answer, rest on 856}
\SlipItem{\Go{u-shushu-025.11}{25.11}}{7,383 cun \(\rightarrow\) bu}
\SlipItem{\Go{u-shushu-025.13}{25.13}}{\emph{Board}: frame 2, row 3: the calculation gives 8,200}
\SlipItem{\Go{u-shushu-025.16}{25.16}}{\emph{Board}: frame 1, row 1: the calculation gives 462,213,360; frame 2, row 3: 27}
\SlipItem{\Go{u-shushu-025.19}{25.19}}{away sand, a bridge \(\rightarrow\) \mbox{椿,} piles, for 橋}
\SlipItem{\Go{u-shushu-025.21}{25.21}}{root by the same-body \(\rightarrow\) \mbox{同體,} for 同休}
\SlipItem{}{bank and the bank \(\rightarrow\) add the squared bank height}
\SlipItem{}{multiply the definite slope \(\rightarrow\) by the definite slope corner coefficient}
\SlipItem{\Go{u-shushu-026.3}{26.3}}{Multiply it in writing \(\rightarrow\) \mbox{又,} again}
\SlipItem{\Go{u-shushu-026.4}{26.4}}{246,490,000 \(\rightarrow\) 24,649}
\SlipItem{\Go{u-shushu-026.9}{26.9}}{distance from the pile \(\rightarrow\) the bank height}
\SlipItem{}{and F entering G \(\rightarrow\) FG}
\SlipItem{}{Find BH \(\rightarrow\) BE}
\SlipItem{}{and equal to CD \(\rightarrow\) BC}
\SlipItem{}{D, and draw BH \(\rightarrow\) draw line BH}
\SlipItem{}{D, construct point DJ \(\rightarrow\) draw line DJ}
\SlipItem{}{BDH, equal to BCDH \(\rightarrow\) BCD}
\SlipItem{}{the long base GH \(\rightarrow\) DH}
\SlipItem{}{with 3 small angles \(\rightarrow\) of triangle BDJ}
\SlipItem{\Go{u-shushu-026.13}{26.13}}{make the shallowness square \(\rightarrow\) to be left out}
\SlipItem{}{It is □ \(\rightarrow\) \mbox{即如小斜,} that is, the small oblique side}
\SlipItem{\Go{u-shushu-026.18}{26.18}}{\emph{Board 1}: frame 2, row 1: the calculation gives 1,494; frame 4, row 1, left number: 1,494; row 2, right number: 12; frame 6, row 1: 996; frames 8 and 9, row 3: 1,164,241; frame 10, row 1: 30}
\SlipItem{}{\emph{Board 2}: frame 4, row 2: the calculation gives 37}
\SlipItem{}{\emph{Board 3}: frame 3, row 3: the calculation gives 4,165,681}
\SlipItem{\Go{u-shushu-027.1}{27.1}}{It is mountain \(\rightarrow\) \mbox{三,} three}
\SlipItem{}{5 below the eye \(\rightarrow\) 5 cun}
\SlipItem{\Go{u-shushu-027.7}{27.7}}{Sight it \(\rightarrow\) \mbox{望,} looks at}
\SlipItem{}{of the two waters \(\rightarrow\) \mbox{木,} trees}
\SlipItem{}{on the east side \(\rightarrow\) \mbox{方廣,} side}
\SlipItem{\Go{u-shushu-027.8}{27.8}}{99 12/31 bu \(\rightarrow\) 11/31}
\SlipItem{\Go{u-shushu-027.9}{27.9}}{the bu walked west \(\rightarrow\) \mbox{西行步,} the bu walked westward}
\SlipItem{\Go{u-shushu-027.11}{27.11}}{60 bu \(\rightarrow\) \mbox{一百六十,} 160 bu}
\SlipItem{\Go{u-shushu-027.12}{27.12}}{the dividend for subtraction \(\rightarrow\) \mbox{實,} the dividend}
\SlipItem{\Go{u-shushu-027.19}{27.19}}{the li walked west \(\rightarrow\) \mbox{東行九里,} the 9 li walked east,}
\SlipItem{\Go{u-shushu-027.20}{27.20}}{the star edge coefficient \(\rightarrow\) \mbox{從七亷,} the appended seventh edge coefficient}
\SlipItem{}{into the fifth □ \(\rightarrow\) \mbox{亷,} edge coefficient}
\SlipItem{}{15,582 \(\rightarrow\) 15,552}
\SlipItem{}{\emph{Board}: frame 6, row 3: the calculation gives 162; frame 7, row 2: 3; row 3: 34,992}
\SlipItem{\Go{u-shushu-027.22}{27.22}}{\emph{Board}: frames 1, 5, 6, 7, 9, 10 and 12, row 2: the calculation gives 34,992; frames 2 and 6, row 4: 11,664; frames 9, 11 and 12, row 5: 5,184; frame 10, row 6: 5,184; row 7: 1,728; frame 11, row 4: 3,888}
\SlipItem{\Go{u-shushu-027.24}{27.24}}{the number aimed at \(\rightarrow\) \mbox{所求之數,} the number sought,}
\SlipItem{\Go{u-shushu-027.25}{27.25}}{plus 1 year power \(\rightarrow\) \mbox{平方,} square power}
\SlipItem{\Go{u-shushu-027.26}{27.26}}{1 cube \(\rightarrow\) 1 1/2 cubes}
\SlipItem{}{972 yuan \(\rightarrow\) less 972 yuan}
\SlipItem{\Go{u-shushu-027.27}{27.27}}{224 \(\rightarrow\) 324}
\SlipItem{\Go{u-shushu-029.6}{29.6}}{2,002 \(\rightarrow\) 22, 二十二}
\SlipItem{\Go{u-shushu-029.7}{29.7}}{645,241,281,560,000 \(\rightarrow\) 645,241,282,560,000, as on the board}
\SlipItem{\Go{u-shushu-029.8}{29.8}}{15,300,004,464 \(\rightarrow\) 15,344,640,000}
\SlipItem{\Go{u-shushu-029.9}{29.9}}{20,000 \(\rightarrow\) 2 li, 二里}
\SlipItem{}{\emph{Board 1}: frame 3, row 2: the calculation gives 2,520; frame 5, row 3: 35}
\SlipItem{}{\emph{Board 2}: frame 6, row 2: the calculation gives 526,727,577,600; frames 8, 9 and 13, row 2: 14,940,217,600; frame 9, row 3: 731,124,800; frames 13, 15 and 17, row 3: 776,249,600; frame 19, row 5: 2,820; 徐 in frame 7 is a slip for 除, 下亷 in row 4 of frame 12 for 上亷}
\SlipItem{\Go{u-shushu-029.11}{29.11}}{3 li \(\rightarrow\) 2 li}
\SlipItem{}{and hypotenuse in li \(\rightarrow\) the large base, 1 li, squared}
\SlipItem{}{10,040 bu \(\rightarrow\) \mbox{一百四十,} 140 bu}
\SlipItem{\Go{u-shushu-029.15}{29.15}}{4,291,56□ \(\rightarrow\) 4,291,560}
\SlipItem{}{3,□79,728 \(\rightarrow\) 3,079,728}
\SlipItem{}{1,321,683,745,968 \(\rightarrow\) 13,216,837,495,680}
\SlipItem{}{6□5,916 \(\rightarrow\) 605,916}
\SlipItem{}{367,134,199,□56 \(\rightarrow\) 367,134,199,056}
\SlipItem{}{52,867,349,982,72□ \(\rightarrow\) 52,867,349,982,720}
\SlipItem{\Go{u-shushu-030.3}{30.3}}{Altitude to multiply it \(\rightarrow\) \mbox{求,} seek, as in the other methods}
\SlipItem{\Go{u-shushu-030.5}{30.5}}{\emph{Board 6}: frame 5, row 2: the calculation gives 112}
\SlipItem{\Go{u-shushu-030.6}{30.6}}{sighting interval discard it \(\rightarrow\) 棄 for \mbox{乘:} and multiply it by the inward sighting interval}
\SlipItem{\Go{u-shushu-030.10}{30.10}}{4 chi 8 cun \(\rightarrow\) 4 chi 8 cun}
\SlipItem{\Go{u-shushu-030.14}{30.14}}{The original had □ \(\rightarrow\) a miswritten form of the same character}
\SlipItem{\Go{u-shushu-030.17}{30.17}}{422 chi \(\rightarrow\) 422 cun}
\SlipItem{}{307,004 cun \(\rightarrow\) 374 cun}
\SlipItem{\Go{u-shushu-031.8}{31.8}}{19,060 bu \(\rightarrow\) the total and the working need 19{,}066 mu 6 bu}
\SlipItem{\Go{u-shushu-031.15}{31.15}}{9 sheng 6 ge 9 shao \(\rightarrow\) rounded like the others, 9 sheng 7 ge}
\SlipItem{\Go{u-shushu-031.16}{31.16}}{3 dou 2 sheng 6 ge 9 shao \(\rightarrow\) rounded like the others, 3 dou 2 sheng 7 ge}
\SlipItem{\Go{u-shushu-032.4}{32.4}}{10 \(\rightarrow\) the middle}
\SlipItem{}{8 dou 4 sheng 4 ge 3 shao \(\rightarrow\) 103{,}567 dan, as in the question}
\SlipItem{\Go{u-shushu-032.12}{32.12}}{1 2/3 hao \(\rightarrow\) 4 hao 1 si and 2/3 si}
\SlipItem{\Go{u-shushu-032.15}{32.15}}{9 townships \(\rightarrow\) six townships}
\SlipItem{}{3 li \(\rightarrow\) by 7 hao 9 si}
\SlipItem{\Go{u-shushu-033.2}{33.2}}{4 gui too much \(\rightarrow\) by one gui; the same in the notes on D's rice below}
\SlipItem{\Go{u-shushu-033.5}{33.5}}{1 \(\rightarrow\) the working uses 10 down to 2}
\SlipItem{\Go{u-shushu-033.7}{33.7}}{1 cun 1 li 2 si 4 hu \(\rightarrow\) 1 chi 1 fen 1 li 2 si 4 hu}
\SlipItem{}{5 si too much \(\rightarrow\) too little}
\SlipItem{\Go{u-shushu-033.9}{33.9}}{2 \(\rightarrow\) 2 dou 9 sheng}
\SlipItem{\Go{u-shushu-034.1}{34.1}}{6 si too little \(\rightarrow\) 1 hao 1 si}
\SlipItem{\Go{u-shushu-034.2}{34.2}}{8 si too much \(\rightarrow\) too little}
\SlipItem{\Go{u-shushu-034.3}{34.3}}{9 dou \(\rightarrow\) 9 sheng}
\SlipItem{}{8 si too much \(\rightarrow\) too little}
\SlipItem{\Go{u-shushu-034.9}{34.9}}{7 fen 6 li 2 si 1 hu \(\rightarrow\) 3 si 1 hu}
\SlipItem{}{1 cun 1 fen 7 li 13 hao \(\rightarrow\) 7 li 3 hao}
\SlipItem{\Go{u-shushu-035.7}{35.7}}{by the upper area \(\rightarrow\) the upper rent}
\SlipItem{}{45,799,007 dan 40 bu \(\rightarrow\) 45{,}799{,}740 bu}
\SlipItem{\Go{u-shushu-036.5}{36.5}}{8 pi 3 zhang 9 cun 7 cun \(\rightarrow\) 3 zhang 9 chi 7 cun}
\SlipItem{}{fields, and the two \(\rightarrow\) C}
\SlipItem{}{For fields \(\rightarrow\) land}
\SlipItem{\Go{u-shushu-036.6}{36.6}}{has fields zhe land \(\rightarrow\) has fields and has land}
\SlipItem{\Go{u-shushu-036.8}{36.8}}{assessment rate per mu \(\rightarrow\) by the 32 guan that answer to one pi}
\SlipItem{\Go{u-shushu-036.10}{36.10}}{fields B is ordered \(\rightarrow\) now (jin) has}
\SlipItem{}{sheng, and the two \(\rightarrow\) C}
\SlipItem{\Go{u-shushu-036.11}{36.11}}{3 zhang fen chi \(\rightarrow\) 3 zhang 8 chi}
\SlipItem{}{1 \(\rightarrow\) B}
\SlipItem{}{2 zhang fen chi \(\rightarrow\) 2 zhang 8 chi}
\SlipItem{\Go{u-shushu-036.12}{36.12}}{the multiplied assessment weight \(\rightarrow\) property assessment}
\SlipItem{\Go{u-shushu-037.1}{37.1}}{2, this \(\rightarrow\) against the}
\SlipItem{\Go{u-shushu-037.7}{37.7}}{the divisor, the divisor \(\rightarrow\) the word stands twice}
\SlipItem{}{of the second grade \(\rightarrow\) the middle grade}
\SlipItem{\Go{u-shushu-037.9}{37.9}}{36 households \(\rightarrow\) 26}
\SlipItem{\Go{u-shushu-038.2}{38.2}}{multiplying by the same \(\rightarrow\) divide by the same}
\SlipItem{\Go{u-shushu-038.3}{38.3}}{13,653 dan 3 dou 1/3 sheng \(\rightarrow\) 3 sheng and \(\tfrac{1}{3}\) sheng}
\SlipItem{\Go{u-shushu-038.6}{38.6}}{and a full dan \(\rightarrow\) 1 dan}
\SlipItem{\Go{u-shushu-038.8}{38.8}}{\emph{Board}: row 6: the calculation gives 12,288}
\SlipItem{\Go{u-shushu-038.9}{38.9}}{49,125 dan \(\rightarrow\) the calculation gives 49{,}152}
\SlipItem{\Go{u-shushu-038.10}{38.10}}{2,340 dan 5 dou 7 fen 1/7 sheng \(\rightarrow\) 7 sheng and \(\tfrac{1}{7}\)}
\SlipItem{\Go{u-shushu-039.4}{39.4}}{228,015 guan 321 wen \(\rightarrow\) 220{,}815 guan, as in the question}
\SlipItem{\Go{u-shushu-039.8}{39.8}}{of ordinary unhusked grain \(\rightarrow\) the grain contained, as in the working}
\SlipItem{\Go{u-shushu-039.9}{39.9}}{40,048,346,456 kernels \(\rightarrow\) 4,348,346,456}
\SlipItem{\Go{u-shushu-040.5}{40.5}}{the official delivery measure \(\rightarrow\) hu}
\SlipItem{\Go{u-shushu-040.7}{40.7}}{dividend on the right \(\rightarrow\) column}
\SlipItem{\Go{u-shushu-040.8}{40.8}}{71 23/27 wen \(\rightarrow\) 22 guan}
\SlipItem{}{Chuxing \(\rightarrow\) Longxing}
\SlipItem{\Go{u-shushu-040.10}{40.10}}{be 980 li away \(\rightarrow\) distant from}
\SlipItem{\Go{u-shushu-040.12}{40.12}}{installment not yet due \(\rightarrow\) last (mo)}
\SlipItem{\Go{u-shushu-040.13}{40.13}}{in the first installment \(\rightarrow\) second}
\SlipItem{\Go{u-shushu-040.17}{40.17}}{\emph{Board}: frame 2, row 7: the question has 59; frame 3, row 2: 9,300; frame 4, row 2: 51,000; in frame 2, 傭錢舊㑹 is a slip for 傭錢足}
\SlipItem{\Go{u-shushu-041.1}{41.1}}{commandery \(\rightarrow\) commandery C}
\SlipItem{}{D, 2,600 liang guan \(\rightarrow\) guan is one word too many}
\SlipItem{\Go{u-shushu-041.3}{41.3}}{D, in old notes, \(\rightarrow\) D obtains}
\SlipItem{\Go{u-shushu-041.4}{41.4}}{of 6, set out \(\rightarrow\) guan}
\SlipItem{\Go{u-shushu-041.5}{41.5}}{in the left column \(\rightarrow\) right}
\SlipItem{\Go{u-shushu-041.8}{41.8}}{3,000,888,880 guan \(\rightarrow\) 3{,}000{,}888{,}888}
\SlipItem{\Go{u-shushu-041.9}{41.9}}{3,880 guan \(\rightarrow\) 3{,}888 guan}
\SlipItem{\Go{u-shushu-041.10}{41.10}}{500 \(\rightarrow\) 50}
\SlipItem{}{2 \(\rightarrow\) 3: 13{,}784 guan 744 wen}
\SlipItem{\Go{u-shushu-041.11}{41.11}}{\emph{Board 1}: frame 6, row 6: the calculation gives 1,990,630,000}
\SlipItem{}{\emph{Board 2}: frame 6, row 2: the calculation gives 202,507,200; frame 6, row 4: 4,805,250,000}
\SlipItem{\Go{u-shushu-041.13}{41.13}}{\emph{Board}: frame 1, row 6: the calculation gives 59; frame 1, rows 7 and 8: 39,509,333 and \(\frac{1}{3}\); frame 4, row 3, left number: 25,448,960; frame 6, row 3, left number: 27; frame 6, row 5, right number: 50; frame 6, row 10, left number: 16,173,500; frame 7, row 5: 18; frame 7, row 10: 13,784,744}
\SlipItem{\Go{u-shushu-041.14}{41.14}}{the second tier, \(13\) \(\rightarrow\) 18}
\SlipItem{\Go{u-shushu-042.6}{42.6}}{\emph{Board}: frame 2, row 3, right number: the calculation gives 8}
\SlipItem{\Go{u-shushu-042.12}{42.12}}{1 from the bottom \(\rightarrow\) from the top, as on the board}
\SlipItem{\Go{u-shushu-042.13}{42.13}}{74,040 guan \(\rightarrow\) as the upper rate, and 74{,}040 guan}
\SlipItem{\Go{u-shushu-042.16}{42.16}}{\emph{Board}: frame 13, row 3, right number: the calculation gives 238,050,000; frame 14, row 3: 7,141,500; in frame 1, 乙庫反錐差 is a slip for 乙庫方錐差 and 丁庫反蔾差 for 丙庫蒺藜差}
\SlipItem{\Go{u-shushu-043.3}{43.3}}{multiply in wen \(\rightarrow\) again}
\SlipItem{\Go{u-shushu-043.7}{43.7}}{The lower diagram. \(\rightarrow\) the words stand twice}
\SlipItem{}{1 with 5 ge \(\rightarrow\) 15 ge}
\SlipItem{\Go{u-shushu-043.9}{43.9}}{of unhusked non-glutinous grain \(\rightarrow\) glutinous}
\SlipItem{\Go{u-shushu-043.11}{43.11}}{liang of trodden wheat \(\rightarrow\) starter}
\SlipItem{}{110 jin of wheat \(\rightarrow\) starter}
\SlipItem{\Go{u-shushu-043.12}{43.12}}{1 \(\rightarrow\) it is 3; the results are the same}
\SlipItem{\Go{u-shushu-043.13}{43.13}}{\emph{Board}: frame 5, row 3: the calculation gives 3,483,572,400; frame 5, row 6: 7,348,754,322; frame 6, row 3: 39,600}
\SlipItem{\Go{u-shushu-044.8}{44.8}}{\emph{Board}: frame 7, row 2: the calculation gives 913,750,000; frame 8, row 1: 2,013,750,000; frame 9, row 2: 2,028,750,000}
\SlipItem{\Go{u-shushu-045.7}{45.7}}{cun, and 9/4 cun \(\rightarrow\) 2 chi and \(\tfrac{9}{14}\) cun, as on the board of the treads}
\SlipItem{\Go{u-shushu-045.8}{45.8}}{the last two items \(\rightarrow\) print: \mbox{未,} for \mbox{末,} last}
\SlipItem{\Go{u-shushu-045.13}{45.13}}{step on that way. \(\rightarrow\) the last three steps stand twice in the print}
\SlipItem{\Go{u-shushu-045.15}{45.15}}{34 zhang \(\rightarrow\) words are missing: 14 and 17 are 31, times the upper breadth 5 gives 155, kept; twice the lower length 17 gives 34}
\SlipItem{}{chi for the divisor \(\rightarrow\) the method halves this, for digging and shovelling}
\SlipItem{\Go{u-shushu-045.20}{45.20}}{\emph{Board}: row 4: the calculation gives 72}
\SlipItem{\Go{u-shushu-046.2}{46.2}}{giving 302,264 cubic chi \(\rightarrow\) 303{,}264}
\SlipItem{\Go{u-shushu-046.3}{46.3}}{49,685 3,080/9,477 workdays \(\rightarrow\) 45{,}684 and 2,557/9,477; the board has 45{,}685}
\SlipItem{}{\emph{Board}: frame 1, row 2, middle number: the calculation gives 10,266; frame 1, row 3, left number: 4,663; frame 4, row 1: 45,684; frame 4, row 2: 2,557}
\SlipItem{\Go{u-shushu-046.4}{46.4}}{for the inner rate \(\rightarrow\) C}
\SlipItem{}{\emph{Board}: frame 1, row 5: the text has 312,354}
\SlipItem{\Go{u-shushu-046.6}{46.6}}{\emph{Board}: row 3: the calculation gives 3,030,648,775}
\SlipItem{\Go{u-shushu-046.8}{46.8}}{5 \(\rightarrow\) 3 to 5, 3 to 7 and 2 to 5}
\SlipItem{\Go{u-shushu-046.11}{46.11}}{\emph{Board}: row 5, right number: the calculation gives 6}
\SlipItem{\Go{u-shushu-046.13}{46.13}}{126,□60 \(\rightarrow\) 126{,}360; the print has an empty place}
\SlipItem{\Go{u-shushu-046.14}{46.14}}{\emph{Board}: frame 2, row 2: the calculation gives 2; frame 3, row 4: 67,182,500; frame 5, row 3: 1,053; frame 6, row 2: 67,182,500; frame 7, row 2: 2,504}
\SlipItem{\Go{u-shushu-047.1}{47.1}}{for the east rate \(\rightarrow\) multiplying}
\SlipItem{}{67,102,500 \(\rightarrow\) 67{,}182{,}500}
\SlipItem{}{2 \(\rightarrow\) of a workday}
\SlipItem{\Go{u-shushu-047.2}{47.2}}{803,169 \(\rightarrow\) 803{,}196}
\SlipItem{}{A gives \(\rightarrow\) 9}
\SlipItem{\Go{u-shushu-047.3}{47.3}}{6 cun \(\rightarrow\) in the question 2 cun 5 fen; 6 cun is the width}
\SlipItem{}{\emph{Board}: frame 1, row 2, left number: the question has 17; frame 2, row 2, left number: the calculation gives 1,820; 文 is a slip for 丈}
\SlipItem{\Go{u-shushu-047.6}{47.6}}{\emph{Board}: row 1: the calculation gives 343,450,400}
\SlipItem{\Go{u-shushu-047.7}{47.7}}{for the south way \(\rightarrow\) north}
\SlipItem{\Go{u-shushu-047.10}{47.10}}{cun, and 9/4 cun \(\rightarrow\) 2 chi and \(\tfrac{9}{14}\) cun, as on the board}
\SlipItem{}{\emph{Board}: row 1: the text has 2.15}
\SlipItem{\Go{u-shushu-047.12}{47.12}}{2,166,800 \(\rightarrow\) 3{,}166{,}800}
\SlipItem{}{of 30 cubic cun \(\rightarrow\) 3,000}
\SlipItem{\Go{u-shushu-048.3}{48.3}}{square cun for twice \(\rightarrow\) the print has the next two passages in the wrong order: this goes on in 48.5}
\SlipItem{\Go{u-shushu-048.4}{48.4}}{cubic cun for the \(\rightarrow\) goes on in 48.6}
\SlipItem{\Go{u-shushu-048.5}{48.5}}{On the north, \(\rightarrow\) goes on in 48.4}
\SlipItem{\Go{u-shushu-049.1}{49.1}}{is the pavilion floor \(\rightarrow\) words are missing; the working counts 10 pavilions, each 1 zhang 4 chi square}
\SlipItem{\Go{u-shushu-049.2}{49.2}}{the bricks used now \(\rightarrow\) the other way round, as in the working}
\SlipItem{\Go{u-shushu-049.3}{49.3}}{the number of tiles \(\rightarrow\) bricks}
\SlipItem{\Go{u-shushu-050.1}{50.1}}{Construction \(\rightarrow\) the print has 營廷 here, by mistake for 營建}
\SlipItem{\Go{u-shushu-050.7}{50.7}}{8 zhang \(\rightarrow\) 8 chi}
\SlipItem{}{bundle 2 cun around \(\rightarrow\) 2 chi, as in the question}
\SlipItem{\Go{u-shushu-050.11}{50.11}}{Battlement circumference \(\rightarrow\) \mbox{圖,} diagram}
\SlipItem{\Go{u-shushu-051.7}{51.7}}{8 499/1,000 \(\rightarrow\) 599}
\SlipItem{\Go{u-shushu-051.9}{51.9}}{10 95,489/100,000 \(\rightarrow\) 120{,}000}
\SlipItem{\Go{u-shushu-051.10}{51.10}}{a remainder of 30,236,940,000,000/50,004,000,000,000 \(\rightarrow\) 50{,}400{,}000{,}000{,}000}
\SlipItem{\Go{u-shushu-051.11}{51.11}}{get 415,250 square chi \(\rightarrow\) 4{,}152{,}500, so that the depth is 8 chi}
\SlipItem{\Go{u-shushu-051.14}{51.14}}{6,550 jin \(\rightarrow\) pieces}
\SlipItem{\Go{u-shushu-051.20}{51.20}}{find the big head's \(\rightarrow\) cooks}
\SlipItem{\Go{u-shushu-052.2}{52.2}}{24,462 jin \(\rightarrow\) pieces, and so with the bricks}
\SlipItem{}{70,668 jin \(\rightarrow\) 706{,}680}
\SlipItem{\Go{u-shushu-052.5}{52.5}}{208,000 jin \(\rightarrow\) 228{,}000}
\SlipItem{\Go{u-shushu-052.10}{52.10}}{takes 108,000 stone slabs \(\rightarrow\) 100{,}800}
\SlipItem{\Go{u-shushu-052.11}{52.11}}{lime used per jin \(\rightarrow\) slab}
\SlipItem{\Go{u-shushu-052.12}{52.12}}{30 \(\rightarrow\) 30 zhang \mbox{(丈,} printed \mbox{又,} again)}
\SlipItem{}{120 jin \(\rightarrow\) slabs}
\SlipItem{\Go{u-shushu-052.14}{52.14}}{101,003 21/30 \(\rightarrow\) 21/33}
\SlipItem{}{103,529 workdays \(\rightarrow\) 103{,}527}
\SlipItem{\Go{u-shushu-052.15}{52.15}}{\emph{Board 9}: frame 1, row 1: the calculation gives 1,111,040; frame 3, row 4: 40}
\SlipItem{}{\emph{Board 10}: row 10: the calculation gives 103,528; row 12: 33}
\SlipItem{\Go{u-shushu-053.1}{53.1}}{Building \(\rightarrow\) \mbox{答,} Answer}
\SlipItem{\Go{u-shushu-053.3}{53.3}}{5,072,040 people \(\rightarrow\) chi}
\SlipItem{\Go{u-shushu-053.9}{53.9}}{62,200,080 chi \(\rightarrow\) 62{,}208{,}000}
\SlipItem{\Go{u-shushu-053.10}{53.10}}{17,035,968,000 chi \(\rightarrow\) 17{,}635{,}968{,}000}
\SlipItem{}{40,724 \(\rightarrow\) 40{,}824}
\SlipItem{}{1,221,720 \(\rightarrow\) 1{,}224{,}720}
\SlipItem{}{5, giving 244,344 workdays \(\rightarrow\) 244{,}944, as in the answer}
\SlipItem{\Go{u-shushu-054.7}{54.7}}{7,376,400 \(\rightarrow\) 737{,}640{,}000}
\SlipItem{\Go{u-shushu-054.8}{54.8}}{1,287,360,000 for the footprint \(\rightarrow\) 777,600,000; the segment counts the bank at the creek four times, but its ground is only twice as broad}
\SlipItem{}{100,287,360,000 \(\rightarrow\) 1{,}287{,}360{,}000}
\SlipItem{\Go{u-shushu-054.12}{54.12}}{10 fen \(\rightarrow\) 10 cun}
\SlipItem{\Go{u-shushu-054.13}{54.13}}{chi 5 cun (.5301973) \(\rightarrow\) .5031974}
\SlipItem{\Go{u-shushu-055.6}{55.6}}{get is the diagram \(\rightarrow\) \mbox{面,} the side of the company square}
\SlipItem{}{the appended corner coefficient \(\rightarrow\) 2 as the appended linear coefficient and 1 as the corner, as in the working}
\SlipItem{\Go{u-shushu-055.10}{55.10}}{\emph{Board 3}: frame 2, row 3: the calculation gives 396}
\SlipItem{}{\emph{Board 4}: frame 8, row 2: the calculation gives 279}
\SlipItem{\Go{u-shushu-055.12}{55.12}}{200 zhang \(\rightarrow\) 300, as in the working}
\SlipItem{}{5 zhang 3 chi \(\rightarrow\) 2 chi, as in the working}
\SlipItem{\Go{u-shushu-055.14}{55.14}}{1 \(\rightarrow\) add, as in the working}
\SlipItem{\Go{u-shushu-055.17}{55.17}}{200 \(\rightarrow\) 195, so that the last two numbers become 68{,}043 and 5,543}
\SlipItem{\Go{u-shushu-055.18}{55.18}}{Before \(\rightarrow\) \mbox{末,} finally}
\SlipItem{\Go{u-shushu-056.4}{56.4}}{not a diagram shape \(\rightarrow\) \mbox{圓,} circular}
\SlipItem{\Go{u-shushu-056.5}{56.5}}{layer's difference is not \(\rightarrow\) \mbox{六,} 6}
\SlipItem{\Go{u-shushu-056.9}{56.9}}{\emph{Board}: row 1: the calculation gives 8,616}
\SlipItem{\Go{u-shushu-056.11}{56.11}}{9,870 \(\rightarrow\) 9,807}
\SlipItem{}{1 \(\rightarrow\) divide by the 9 layers}
\SlipItem{\Go{u-shushu-056.14}{56.14}}{the difference between rings \(\rightarrow\) here 12}
\SlipItem{\Go{u-shushu-056.16}{56.16}}{drawn in the diagram \(\rightarrow\) \mbox{圓,} round}
\SlipItem{}{drawn up without pairing \(\rightarrow\) perhaps \mbox{魚麗,} the fish-scale formation}
\SlipItem{\Go{u-shushu-056.18}{56.18}}{what remains to divide \(\rightarrow\) \mbox{為,} is}
\SlipItem{}{soldiers as the width \(\rightarrow\) \mbox{實,} dividend}
\SlipItem{\Go{u-shushu-056.19}{56.19}}{\emph{Board 3}: frame 2, row 3: the calculation gives 288}
\SlipItem{\Go{u-shushu-056.20}{56.20}}{edge of the diagram \(\rightarrow\) \mbox{圓,} round}
\SlipItem{\Go{u-shushu-057.6}{57.6}}{\emph{Board 1}: row 1, left number: 原造弓 is a slip for 欲造弓}
\SlipItem{\Go{u-shushu-057.13}{57.13}}{40,000 and □□ hundred \(\rightarrow\) 41{,}400}
\SlipItem{}{\emph{Board}: frame 2, row 2: the calculation gives 38,400}
\SlipItem{\Go{u-shushu-057.16}{57.16}}{105 liang \(\rightarrow\) 150, as in the working and on the board}
\SlipItem{}{42,326 jin \(\rightarrow\) 42{,}336}
\SlipItem{\Go{u-shushu-057.17}{57.17}}{is called not-yet multiplying \(\rightarrow\) \mbox{維乘,} cross multiplication}
\SlipItem{\Go{u-shushu-057.18}{57.18}}{164 pi \(\rightarrow\) 160}
\SlipItem{}{160 \(\rightarrow\) 560}
\SlipItem{}{55 \(\rightarrow\) 56}
\SlipItem{}{560 at bottom left \(\rightarrow\) right}
\SlipItem{\Go{u-shushu-057.20}{57.20}}{5 \(\rightarrow\) \mbox{互,} crosswise}
\SlipItem{}{70,002 \(\rightarrow\) 72}
\SlipItem{}{13,060,000 \(\rightarrow\) 1,360}
\SlipItem{}{251,200 \(\rightarrow\) 151{,}200}
\SlipItem{\Go{u-shushu-057.21}{57.21}}{\emph{Board}: frame 2, row 2, right number: the calculation gives 9; frame 3, row 2, left number: 1,350}
\SlipItem{\Go{u-shushu-057.22}{57.22}}{5□6 \(\rightarrow\) 56}
\SlipItem{}{381,420 \(\rightarrow\) 381{,}024}
\SlipItem{}{2,000 men \(\rightarrow\) 20}
\SlipItem{\Go{u-shushu-057.23}{57.23}}{\emph{Board}: frame 1, row 3, left number: the question has 6,804; frame 4, row 1: the calculation gives 381,024; frame 5, row 1: 381,024}
\SlipItem{\Go{u-shushu-058.3}{58.3}}{60 \(\rightarrow\) 6}
\SlipItem{\Go{u-shushu-058.6}{58.6}}{1,028,371 guan 980 wen \(\rightarrow\) 128{,}371}
\SlipItem{}{1□□□□□□□□□□□600 wen \(\rightarrow\) 119{,}472 guan 600 wen}
\SlipItem{}{719 li \(\rightarrow\) 749}
\SlipItem{}{9,345 guan 166 wen \(\rightarrow\) 160}
\SlipItem{\Go{u-shushu-058.9}{58.9}}{\emph{Board}: frame 3, row 8: the calculation gives 19,950,438; frame 4, row 7: 3,382,038; frame 5, row 6: 13,976,040; frame 6, row 2: the text has 108,463,050; frame 6, row 3: 790; frame 6, row 4: 137,295}
\SlipItem{\Go{u-shushu-058.11}{58.11}}{700 li \(\rightarrow\) 706}
\SlipItem{}{112,645 \(\rightarrow\) 112{,}465, as on the board}
\SlipItem{}{11,263 \(\rightarrow\) 11{,}623, as on the board}
\SlipItem{\Go{u-shushu-058.12}{58.12}}{5 counties \(\rightarrow\) 3 counties and 5 townships}
\SlipItem{\Go{u-shushu-058.13}{58.13}}{11,405,979 \(\rightarrow\) 14{,}405{,}979, as on the board}
\SlipItem{}{382,058 \(\rightarrow\) 3{,}382{,}038}
\SlipItem{}{2,553,678 \(\rightarrow\) 2{,}553{,}687, as on the board}
\SlipItem{\Go{u-shushu-058.14}{58.14}}{172,871,478,000 \(\rightarrow\) 172{,}871{,}748{,}000}
\SlipItem{}{[Note:] \(\rightarrow\) printed \mbox{按,} as if a note began}
\SlipItem{}{30,644,204,000 \(\rightarrow\) 30{,}644{,}244{,}000}
\SlipItem{}{35,102,188,000 \(\rightarrow\) 25{,}102{,}188{,}000}
\SlipItem{\Go{u-shushu-059.1}{59.1}}{2,000 4 68 \(\rightarrow\) 2,468}
\SlipItem{}{division 378, the □ \(\rightarrow\) Left}
\SlipItem{\Go{u-shushu-059.3}{59.3}}{1,000 gives 260 soldiers \(\rightarrow\) 1,260}
\SlipItem{}{372 \(\rightarrow\) 378}
\SlipItem{\Go{u-shushu-060.16}{60.16}}{5 cun \(\rightarrow\) 50}
\SlipItem{}{10 12 \(\rightarrow\) 12}
\SlipItem{\Go{u-shushu-060.19}{60.19}}{6 sheng 1 ge 8 shao 5 chao \(\rightarrow\) 6,050 dan 2 dou 8 sheng 5 ge 5 shao 6 chao, for the hu volume by which the working divides is three times the true one}
\SlipItem{\Go{u-shushu-060.20}{60.20}}{each square as well \(\rightarrow\) \mbox{乗,} multiply}
\SlipItem{}{To find the diagram \(\rightarrow\) \mbox{圓,} round}
\SlipItem{}{the reserve by it \(\rightarrow\) by three times the sum, as in the working}
\SlipItem{\Go{u-shushu-061.2}{61.2}}{be used for rice \(\rightarrow\) \mbox{未,} cannot yet be used}
\SlipItem{\Go{u-shushu-061.5}{61.5}}{3 chi 4 cun \(\rightarrow\) 2 chi 4 cun}
\SlipItem{}{2 hao 6 si 9 hu 8 wei \(\rightarrow\) 2 fen 6 li 9 hao 8 si, as on the board}
\SlipItem{\Go{u-shushu-061.8}{61.8}}{7 ge 4 shao 1 chao 4 cuo \(\rightarrow\) 8, as in the answer}
\SlipItem{\Go{u-shushu-061.9}{61.9}}{from the diameter itself \(\rightarrow\) \mbox{自乗,} multiplied by itself}
\SlipItem{\Go{u-shushu-061.10}{61.10}}{four times as large \(\rightarrow\) four thirds of the true one, for the divisor is three times too great}
\SlipItem{\Go{u-shushu-061.11}{61.11}}{\emph{Board 1}: in the sentence of frame 5, the first 積 is a slip for 乘}
\SlipItem{}{\emph{Board 2}: frame 4, row 2: the calculation gives 1,863.2; frame 7, row 3: 384; frame 11, row 3: 3,936; in the sentence of frame 7, 八分 is a slip for 入方}
\SlipItem{}{\emph{Board 3}: frame 5, row 1: the calculation gives 15.92; in its sentence, 加意 is a slip for 如意}
\SlipItem{}{\emph{Board 4}: frame 4, row 1: the calculation gives 11.45; frame 5, row 2: 11.45; frame 6, row 2: 6.4; frame 6, row 3: 15.92; frame 7, row 3: 11.45}
\SlipItem{}{\emph{Board 5}: frame 1, row 3: the text has 4,167.2; frame 1, row 4: the calculation gives 16,668.8; frame 5, row 3: 16,668.8; 奇 is a slip for 寄, and in the sentence of frame 5, 圖 for 圓}
\SlipItem{}{\emph{Board 6}: frame 3, row 3: the calculation gives 12.7; frame 4, row 3: 12.7; frame 5, row 2: 144; frame 7, row 1: 16,668.8; frame 9, row 2: 54.653; in the sentence of frame 5, 底得 is a slip for 底徑}
\SlipItem{}{\emph{Board 7}: frame 8: 圓徑 is a slip for 圓寄; frame 10, row 3: the calculation gives 11.85; frame 11, row 2: 12.7}
\SlipItem{}{\emph{Board 8}: frame 2: 下徑冪 is a slip for 上徑冪; frame 9, row 4: the text has 4,167.2}
\SlipItem{\Go{u-shushu-062.5}{62.5}}{120 wen 8 li \(\rightarrow\) 102 wen 8 li}
\SlipItem{\Go{u-shushu-062.6}{62.6}}{16,832 wen \(\rightarrow\) 160,832}
\SlipItem{\Go{u-shushu-062.7}{62.7}}{\emph{Board 1}: frame 3, row 3: the text has 48,249,600; frame 3, row 4: 402.08}
\SlipItem{}{\emph{Board 2}: frame 7, row 3: the calculation gives 40,208}
\SlipItem{\Go{u-shushu-062.13}{62.13}}{the remaining dividend below \(\rightarrow\) there it is right}
\SlipItem{\Go{u-shushu-062.16}{62.16}}{\emph{Board 2}: frame 9, row 3: the calculation gives 1,843,200,000; frame 10, row 2: 35,136,000,000,000; frame 12, row 5: 4,608; frame 15, row 1: 25,000; frames 15 and 16, row 4: 299,520}
\SlipItem{\Go{u-shushu-063.3}{63.3}}{202,515 guan 712 wen 2 fen \(\rightarrow\) 8 fen}
\SlipItem{\Go{u-shushu-063.8}{63.8}}{120,040 guan of cash \(\rightarrow\) 124,000}
\SlipItem{}{part of a pair \(\rightarrow\) a quarter of a he}
\SlipItem{\Go{u-shushu-063.14}{63.14}}{\emph{Board 1}: frame 3, row 4: the text has 52,104}
\SlipItem{\Go{u-shushu-063.15}{63.15}}{255 liang \(\rightarrow\) 525}
\SlipItem{\Go{u-shushu-063.16}{63.16}}{\emph{Board 2}: frame 3, row 3: the text has 1,155; frame 4, row 1: 31,800}
\SlipItem{\Go{u-shushu-064.2}{64.2}}{\emph{Board}: frame 3, row 4: the text has 569,644}
\SlipItem{\Go{u-shushu-064.4}{64.4}}{Thousand Diagram \(\rightarrow\) \mbox{干圖,} Stem Diagram, as in the next problem}
\SlipItem{\Go{u-shushu-064.6}{64.6}}{\emph{Board 1}: frame 4, row 2: the calculation gives 175}
\SlipItem{\Go{u-shushu-064.9}{64.9}}{230,040 guan \(\rightarrow\) 234,000}
\SlipItem{\Go{u-shushu-064.10}{64.10}}{\emph{Board}: frame 2, row 1: the calculation gives 250,000}
\SlipItem{\Go{u-shushu-064.11}{64.11}}{place on the left \(\rightarrow\) right}
\SlipItem{}{4,000 sacks \(\rightarrow\) 40}
\SlipItem{\Go{u-shushu-064.13}{64.13}}{1,256,726 \(\rightarrow\) 1,256,736}
\SlipItem{}{1,023,688 \(\rightarrow\) 1,022,688}
\SlipItem{\Go{u-shushu-064.15}{64.15}}{\emph{Board}: row 6: the text has 848}
\SlipItem{\Go{u-shushu-065.1}{65.1}}{The Goods Distribution Office \(\rightarrow\) \mbox{榷貨務,} the Quehuo Office}
\SlipItem{\Go{u-shushu-065.3}{65.3}}{375 jin \(\rightarrow\) tao}
\SlipItem{\Go{u-shushu-065.4}{65.4}}{\emph{Board 2}: frame 3, row 3: the text has 1,500}
\SlipItem{\Go{u-shushu-065.5}{65.5}}{5 \(\rightarrow\) 50}
\SlipItem{\Go{u-shushu-065.6}{65.6}}{961 bundles \(\rightarrow\) 960}
\SlipItem{\Go{u-shushu-065.7}{65.7}}{\emph{Board 3}: frame 2, row 2: the text has 59,400}
\SlipItem{\Go{u-shushu-065.8}{65.8}}{52,160 jin \(\rightarrow\) guo}
\SlipItem{\Go{u-shushu-065.9}{65.9}}{\emph{Board 3}: frame 2, row 3: the text has 372,075}
\SlipItem{\Go{u-shushu-065.11}{65.11}}{the middle and left \(\rightarrow\) right}
\SlipItem{}{372,075 sets \(\rightarrow\) jin}
\SlipItem{\Go{u-shushu-065.12}{65.12}}{\emph{Board 1}: frame 1, row 2: the text has 428,750}
\SlipItem{}{\emph{Board 3}: frame 3, row 4: the calculation gives 75}
\end{SlipList}